\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\newif\ifanon
\anonfalse

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}

\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{array}
\usepackage{caption}
\usepackage{xcolor}

\numberwithin{equation}{section}

\definecolor{paperlink}{RGB}{0,0,114}
\definecolor{papercite}{RGB}{0,100,45}
\usepackage[
  colorlinks=true,
  linkcolor=paperlink,
  citecolor=papercite,
  urlcolor=paperlink,
  filecolor=paperlink,
  pdfstartview=Fit
]{hyperref}
\hypersetup{pdftitle={Tight Bounds for Online Forest Partitioning}}
\ifanon
  \hypersetup{pdfauthor={}}
\else
  \hypersetup{pdfauthor={Khanh Nguyen}}
\fi

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\definecolor{alglinenum}{gray}{0.45}
\definecolor{algcomment}{gray}{0.40}
\newcounter{algorithm}
\renewcommand{\thealgorithm}{\arabic{algorithm}}
\newcounter{algline}

\newlength{\algindent}
\newlength{\algnumwidth}
\newenvironment{algbox}[2]{%
  \begin{figure}[htbp!]
  \refstepcounter{algorithm}%
  \label{#1}%
  \setcounter{algline}{0}%
  \setlength{\algindent}{0pt}%
  \hrule height 0.9pt
  \vspace{4pt}%
  \noindent\textbf{Algorithm~\thealgorithm:} #2\par
  \vspace{3.5pt}%
  \hrule height 0.45pt
  \vspace{4.5pt}%
  \small
  \setlength{\parindent}{0pt}%
  \setlength{\parskip}{1.5pt}%
}{%
  \par
  \vspace{5pt}%
  \hrule height 0.9pt
  \end{figure}
}
\newcommand{\AlgHeader}[2]{%
  \par\noindent\hangindent=1.5em\hangafter=1%
  \textbf{#1:} #2\par
}
\newcommand{\AlgInput}[1]{\AlgHeader{Input}{#1}}
\newcommand{\AlgState}[1]{\AlgHeader{State}{#1}}
\newcommand{\AlgOutput}[1]{\AlgHeader{Output}{#1}}
\newcommand{\AlgRuleSep}{\par\vspace{3.5pt}}
\newcommand{\AlgLine}[1]{%
  \refstepcounter{algline}%
  \par\noindent
  \hangindent=\dimexpr\algnumwidth+\algindent+1.1em\relax\hangafter=1%
  \makebox[\algnumwidth][r]{\scriptsize\textcolor{alglinenum}{\thealgline}\hspace{0.55em}}%
  \hspace*{\algindent}#1\par
}
\newenvironment{algblock}{%
  \addtolength{\algindent}{1.35em}%
}{}
\newcommand{\kw}[1]{\textbf{#1}}
\newcommand{\AlgComment}[1]{{\unskip\nobreak\hfill\penalty50\hskip1em\hbox{}\nobreak\hfill\mbox{\footnotesize\textcolor{algcomment}{$\triangleright$\;#1}}}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\Exp}{\mathbb{E}}
\newcommand{\ind}{\mathbf{1}}
\DeclareMathOperator{\degop}{deg}
\DeclareMathOperator{\Pow}{Pow}
\DeclareMathOperator{\excop}{exc}

\newcommand{\exc}{\mathcal E}
\newcommand{\heavy}{\mathcal H}
\newcommand{\bad}{\mathcal F}
\newcommand{\specialset}{\mathcal J}
\newcommand{\obl}{\mathrm{CR}_{\mathrm{obl}}}
\newcommand{\adapt}{\mathrm{CR}_{\mathrm{ad}}}
\newcommand{\detcr}{\mathrm{CR}_{\mathrm{det}}}
\makeatletter
\renewcommand{\l@subsection}{\@dottedtocline{2}{1.5em}{2.9em}}
\makeatother

\title{Tight Bounds for Online Forest Partitioning\thanks{The proofs in this paper were found by AI models. The text was written by AI models.}}
\ifanon
  \author{}
\else
  \author{Khanh Nguyen\\EPFL}
\fi
\date{}

\begin{document}
\pagenumbering{Alph}
\begin{titlepage}
\maketitle
\thispagestyle{empty}
\begin{abstract}
We determine the tight asymptotic competitive ratio for online forest
partitioning in the edge-arrival model, under both oblivious and adaptive
adversaries. Edges of an $n$-vertex loopless multigraph of arboricity
$\alpha$---the minimum number of forests partitioning its edges---arrive one by
one with both endpoint identities revealed. Each arriving edge must immediately
receive a permanent color so that every color class remains a forest, and the
competitive ratio compares the number of colors used against $\alpha$. We prove
that the optimal oblivious randomized competitive ratio
$\mathrm{CR}_{\mathrm{obl}}(n)$ and the optimal adaptive
randomized---equivalently, deterministic---competitive ratio
$\mathrm{CR}_{\mathrm{ad}}(n)$ coincide up to absolute constant factors:
\[
  \mathrm{CR}_{\mathrm{obl}}(n) = \Theta\!\left(\sqrt{\frac{\log n}{\log\log n}}\right)
  \qquad\text{and}\qquad
  \mathrm{CR}_{\mathrm{ad}}(n) = \Theta\!\left(\sqrt{\frac{\log n}{\log\log n}}\right).
\]
Thus adaptive feedback costs at most an absolute constant factor over oblivious
streams. Persistent endpoint identities also strictly overcome the
$\Omega(\log n/\log\log n)$ adaptive lower bound of Faigle, Kern, and Tur\'an
(1989) in the independence-query model, where algorithms only test whether
subsets of arrived edges are acyclic. At the same time, our result sharpens
their $\Omega(\log^* n)$ edge-arrival lower bound to the exact asymptotic
order.

Our lower bound constructs simple bipartite graphs of arboricity $\alpha$ (for
any fixed $\alpha \ge 2$ or $\alpha = \lceil\log\log n\rceil$) by recursively
exposing stars and retaining subsets of their leaves. This forces a competitive
ratio of $(\sqrt{1 - 1/\alpha} - o(1))\sqrt{\log n/\log\log n}$ in expectation
against oblivious streams and on every play against adaptive adversaries. At
arboricity two, it pins down the minimum number of vertices
$N_{\mathrm{ad}}(q)$ needed for an adaptive adversary to force $q+1$ colors as
$\log N_{\mathrm{ad}}(q) = \Theta(q^2\log q)$. Against oblivious streams, a
randomized algorithm based on component-rank blocks, temporary color
reservations, and reversible edge orientations uses
$O(\alpha\sqrt{\log n/\log\log n})$ expected colors without advance knowledge
of $n$ or $\alpha$. Against adaptive adversaries, a deterministic algorithm
(allowing arbitrary computation) achieves one color on forests and
$O(\alpha\sqrt{\log n/\log\log n})$ colors uniformly for all $\alpha \ge 2$,
also without advance knowledge of $n$ or $\alpha$. Above a polylogarithmic
arboricity threshold, the algorithm routes edges through epoch-based matching
phases. Below that threshold, it maintains a shared component-rank clock and
splits arrivals by endpoint rank gap, combining bounded-delay voting and
multi-scale subdivisions at large gaps with multi-tier issue clocks and local
deterministic multiplicative-weights filters at small gaps.
\end{abstract}
\end{titlepage}

\pagenumbering{roman}
\thispagestyle{empty}
\tableofcontents
\clearpage
\pagenumbering{arabic}

\section{Introduction}
\label{sec:intro}

A star can have arbitrarily many edges and still fit in a single forest. The
online difficulty is that any two leaves joined through a star today may form
the endpoints of tomorrow's edge. If both spokes received the same color, the
new edge cannot reuse that color. An online algorithm must therefore decide
which connections to allow before learning which vertices will meet again.

This problem---online forest partitioning---sits between greedy graph coloring
and online matroid partitioning. First-Fit achieves an $O(\log n)$ competitive ratio~\cite{FKT89}, maintaining at
most $\alpha(\log n + 2)$ forests on every $n$-vertex graph of arboricity
$\alpha$, and at every fixed $\alpha \ge 2$ it requires $\Omega(\log n)$ colors. In the general graphic-matroid setting, Faigle, Kern, and
Tur\'an~\cite{FKT89} separated two information models. When an online algorithm
may only query whether subsets of arrived edges are acyclic, an adaptive
adversary forces competitive ratio $\Omega(\log n/\log\log n)$. When the
algorithm sees persistent endpoint identities on every arrival, their
deterministic lower bound drops to $\Omega(\log^* n)$. Two fundamental
questions remained open: what is the optimal competitive ratio on $n$ vertices
when endpoints are revealed, and how much extra power does an adaptive
adversary gain over an oblivious one?

We resolve both questions up to absolute constant factors. In the
edge-arrival model, the optimal competitive ratio is
$\Theta(\sqrt{\log n/\log\log n})$ under both oblivious and adaptive
adversaries, uniformly across all arboricities $\alpha \ge 2$. Adaptive
feedback (equivalently, determinism) costs at most an absolute constant factor
over oblivious randomized play.

\paragraph{Model and parameters.}
We study an undirected loopless multigraph on $n \ge 2$ vertices. Each arrival
reveals the persistent identities of its two endpoints. The algorithm must
immediately assign the edge a permanent color so that the edges of every color
class always form a forest. Parallel copies of an edge are distinct arrivals,
and two copies between the same pair of vertices form a cycle. Unless stated
otherwise, we allow arbitrary computation between arrivals.

The cost $C$ is the number of nonempty color classes. The offline optimum is
the graph's \emph{arboricity} $\alpha$, the minimum number of forests
partitioning all arrived edges. By Nash-Williams' theorem~\cite{NW64},
$\alpha$ is the least integer satisfying
\begin{equation}\label{eq:arboricity}
  |E(S)| \le \alpha(|S|-1)
  \qquad\text{for every nonempty vertex set } S,
\end{equation}
where $E(S)$ counts edge copies with both endpoints in $S$. Our counting
arguments use the forward implication of~\eqref{eq:arboricity}, while our
advice-free restart procedures use the converse to track the exact prefix
arboricity online.

An \emph{oblivious} adversary fixes the graph and its arrival order
independently of the algorithm's random tape. An \emph{adaptive} adversary
chooses each next edge (or halts) after observing all previous color
assignments, without seeing future random bits. Every legal play must respect
the promised input constraints, and every realization must be a valid forest
partition.

For fixed $n \ge 2$ and exact arboricity $\alpha \ge 1$, supply both
parameters to the algorithm, minimize the worst-case ratio $\Exp[C]/\alpha$
over all valid algorithms in each model, and take the supremum over
$\alpha \ge 1$. Write $\obl(n)$ and $\adapt(n)$ for these randomized
competitive ratios, and $\detcr(n)$ for the deterministic competitive ratio
(a deterministic algorithm's play against an adaptive adversary can be fixed
in advance). Every upper bound proved below works without advance knowledge
of $n$ or $\alpha$. All logarithms are natural unless a base is written
explicitly (both $\log$ and $\ln$ denote the natural logarithm, while $\log_2$ denotes base two), and we set
\[
  f(n) \coloneqq \sqrt{\frac{\log_2(2n)}{\log_2\log_2(4n)}}
  \sim \sqrt{\frac{\log n}{\log\log n}}.
\]

\subsection{Main results}
\label{subsec:main-results}

The gap between oblivious and adaptive adversaries appears in the quantifier
order. On a fixed stream we can count potential conflicts before revealing any
random colors, whereas under adaptive feedback the adversary selects which
conflicts materialize after observing earlier colors. Despite this quantifier
reversal, we prove that the oblivious randomized ratio matches the
deterministic---and, by finite-horizon backward induction, exact adaptive randomized---ratio
up to absolute constant factors:
\begin{equation*}
  \boxed{\obl(n) = \Theta\!\left(\sqrt{\frac{\log n}{\log\log n}}\right)
  \qquad\text{and}\qquad
  \adapt(n) = \detcr(n) = \Theta\!\left(\sqrt{\frac{\log n}{\log\log n}}\right).}
\end{equation*}
This yields three consequences. First, feedback from earlier assignments
costs at most an absolute constant factor in the edge-arrival model, and
randomization gives no advantage against adaptive play. Second, persistent endpoint identities alone strictly overcome the
$\Omega(\log n/\log\log n)$ adaptive independence-query barrier
of~\cite{FKT89}. At the same time, our matching lower bound improves their
$\Omega(\log^* n)$ edge-arrival bound to the exact asymptotic order.
Third, at arboricity two, the minimum vertex budget $N_{\mathrm{ad}}(q)$
needed for an adaptive adversary to force $q+1$ colors satisfies
$\log N_{\mathrm{ad}}(q) = \Theta(q^2 \log q)$.

We state our four headline theorems, summarized alongside prior work in
Table~\ref{tab:comparison}.

\begin{theorem}[Tight adaptive and deterministic bound]\label{thm:intro-tight}
There is a deterministic online algorithm requiring no advance parameters
(allowing arbitrary computation) that uses no colors on the empty stream,
one color on every nonempty forest, and at most
\[
  O\!\left(\alpha\sqrt{\frac{\log n}{\log\log n}}\right)
\]
colors on every nonempty adaptive loopless multigraph stream with $n \ge 2$
vertices and arboricity $\alpha \ge 2$, where the implied constant is
absolute (uniform in both $n$ and $\alpha$).
\end{theorem}

Theorem~\ref{thm:intro-tight} is proved in Part~IV
(Theorems~\ref{thm:tight-small-arb} and~\ref{thm:tight-uniform}), building on
the shared adaptive toolkit of Part~II and the subpower-arboricity theorem of Part~III.
Setting $N \coloneqq N_{\mathrm{ad}}(q)$ and inverting the bound at
$\alpha \le 2$ gives $q + 1 = O(\sqrt{\log N/\log\log N})$ and hence
$\log N_{\mathrm{ad}}(q) = \Omega(q^2 \log q)$, matching the upper bound
implied by Theorem~\ref{thm:adaptive} below. Two caveats remain: the
algorithm allows arbitrary computation between arrivals and carries a large
absolute constant factor.

\begin{theorem}[Tight oblivious bound via rank blocks]\label{thm:main}
There is a randomized online algorithm requiring no advance parameters
that uses $O(\alpha f(n))$ colors in expectation on every fixed stream and
$O(\alpha \log n)$ colors on every run. Every run produces a valid forest
partition. The algorithm uses no colors on the empty stream and one color on
every nonempty forest. With integer upper bounds $n$ and $\alpha$ supplied in
advance, the fixed-budget version uses at most $O(\alpha f(n))$ colors with
probability at least $1 - n^{-2}$.
\end{theorem}

Although Theorem~\ref{thm:intro-tight} already attains the same asymptotic
order deterministically on every fixed stream, Theorem~\ref{thm:main}
(Sections~\ref{sec:ranks}--\ref{sec:backup}) is far simpler. It avoids
finite-game backward induction altogether, yields a $1 - n^{-2}$
high-probability bound with known budgets, and exposes the rank-block
mechanism cleanly.

\begin{theorem}[Retained-star lower bound]\label{thm:lower}
Fix an integer $a \ge 2$, or let $a = \lceil\log\log n\rceil$. For all
sufficiently large $n$ and every randomized online algorithm, there is a
fixed stream of a simple bipartite graph on $n$ vertices of arboricity
exactly $a$ on which
\[
  \frac{\Exp[C]}{a} \;\ge\;
  \bigl(\sqrt{1 - 1/a} - o(1)\bigr)\sqrt{\frac{\log n}{\log\log n}},
\]
even when the vertex count, edge count, and arboricity are given in advance.
\end{theorem}

\begin{theorem}[Adaptive play, pathwise lower bound, and First-Fit]\label{thm:adaptive}
For each fixed $n$ and $\alpha$, the optimal randomized expected cost against
an adaptive adversary equals the optimal deterministic worst-case cost. For
the parameters of Theorem~\ref{thm:lower}, an adaptive adversary forces the
same lower bound with $C$ in place of $\Exp[C]$ on every run, with $n$, the
edge count, and $\alpha$ fixed in advance. First-Fit uses at most
$\alpha(\log n + 2)$ colors on every stream, and for each fixed integer
$\alpha \ge 2$ its worst-case cost is
\[
  \frac{\log n}{\log(\alpha/(\alpha-1))} + O_\alpha(1),
\]
even on simple graphs of arboricity exactly $\alpha$.
\end{theorem}

Theorem~\ref{thm:lower} gives leading coefficient $1/\sqrt{2}$ at arboricity
two and $1 - o(1)$ at $a = \lceil\log\log n\rceil$ (Section~\ref{sec:lower}).
To extend the $\Omega(\sqrt{\log n/\log\log n})$ lower bound to any
multigraph arboricity $\alpha \ge 2$, replicate each spoke of the
arboricity-two construction $\lfloor\alpha/2\rfloor$ times and add a disjoint
pair fixing the exact optimum. Section~\ref{sec:large-arb} carries out this
extension and establishes Theorem~\ref{thm:large-arb}, which achieves the
leading constant $1 - o(1)$ for all $\alpha \ge \sqrt{\log n/\log\log n}$. Section~\ref{sec:adaptive} proves
Theorem~\ref{thm:adaptive} via finite zero-sum games and establishes the
minimax and restart toolkit used throughout Parts~II--IV.

\begin{table}[htbp]
\centering
\caption{Competitive ratios on $n$-vertex loopless multigraphs of arboricity
$\alpha \ge 2$ (one color suffices for $\alpha = 1$). Upper bounds need no
advance parameters. The oblivious bound holds in expectation, and the adaptive
bound allows arbitrary computation. Lower bounds hold even when $n$, the edge
count, and $\alpha$ are known.}
\label{tab:comparison}
\small
\begin{tabularx}{\linewidth}{@{} X c c l @{}}
\toprule
Model / baseline & Upper bound & Lower bound & Reference \\
\midrule
\multicolumn{4}{@{}l}{\emph{Prior bounds and baseline}}\\
Independence queries (adaptive) & --- & $\Omega(\log n / \log\log n)$ & \cite{FKT89} \\
Edge-arrival (deterministic) & --- & $\Omega(\log^* n)$ & \cite{FKT89} \\
First-Fit (fixed $\alpha \ge 2$) & $\log n + 2$ & $\Omega(\log n)$ & \cite{FKT89}, Thm.~\ref{thm:adaptive} \\
\midrule
\multicolumn{4}{@{}l}{\emph{This paper (edge-arrival)}}\\
Oblivious (randomized) & $O(\sqrt{\log n / \log\log n})$ & $\Omega(\sqrt{\log n / \log\log n})$ & Thms.~\ref{thm:main}, \ref{thm:lower} \\
Adaptive / deterministic & $O(\sqrt{\log n / \log\log n})$ & $\Omega(\sqrt{\log n / \log\log n})$ & Thms.~\ref{thm:intro-tight}, \ref{thm:adaptive} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Related work and organization}
\label{subsec:related}

\paragraph{Related work.}
Offline, Edmonds~\cite{Edm65} generalized Nash-Williams' theorem~\cite{NW64} to
partition any matroid into the minimum number of independent sets, and Gabow
and Westermann~\cite{GW92} gave fast algorithms for graph forest partitions.
Faigle, Kern, and Tur\'an~\cite{FKT89} initiated online matroid partitioning.
They showed that First-Fit attains competitive ratio
$O(\log n)$~\cite[Theorem~1(a)]{FKT89} and can require $\Omega(\log n)$ colors
already at arboricity two~\cite[Theorem~1(b)]{FKT89}, while
Theorem~\ref{thm:adaptive} pins down its exact leading constant
$1/\log(\alpha/(\alpha-1))$ for every fixed $\alpha \ge 2$. They also proved
the $\Omega(\log n/\log\log n)$ independence-query lower
bound~\cite[Theorem~3 and Corollary~4]{FKT89} and the $\Omega(\log^* n)$
deterministic edge-arrival lower bound~\cite[Theorem~5 and Corollary~7]{FKT89}
resolved here.

A sharp contrast arises with online \emph{vertex} coloring of sparse graphs.
For $d$-degenerate graphs, First-Fit uses $O(d\log n)$ colors~\cite{Ira94}, and
even on trees every deterministic~\cite{GL88} or randomized~\cite{AS21} online
algorithm requires $\Omega(\log n)$ colors. Online \emph{edge} coloring instead
restricts each class to a matching: greedy's $2\Delta - 1$ colors are optimal
for $\Delta = O(\log n)$ deterministically and $\Delta = O(\sqrt{\log n})$
randomly~\cite{BMN92}, whereas $(1 + o(1))\Delta$-colorings are achievable
above those sharp thresholds~\cite{BSVW24,BSVW25}. By contrast, forest
partitioning stays at ratio $\Theta(\sqrt{\log n/\log\log n})$ even as $\alpha$
grows, and in the oblivious-versus-adaptive hierarchy~\cite{BBKTW94} adaptive
feedback costs at most a constant factor.

Adjacent models alter the information, objective, or irrevocability rule. When
the host graph is known in advance and two players alternate coloring edges
without monochromatic cycles, the \emph{game arboricity} is at most
$3\alpha$~\cite{BGK08}, in sharp contrast to our unbounded online ratio. In
host-restricted online Ramsey games~\cite{GHK04,KK09}, Chen, Lin, and
Song~\cite{CLS26} showed that Builder can force any $d$-degenerate
monochromatic graph inside a $d$-degenerate host; forbidding \emph{any}
monochromatic cycle instead gives $\log N_{\mathrm{ad}}(q) = \Theta(q^2\log q)$
at arboricity two. Dynamic and incremental algorithms maintain low-outdegree
orientations~\cite{BF99,BKKPS21} and explicit $(\alpha + 2)$- or
$(\alpha + 1)$-forest decompositions~\cite{CR22,CHRT22}, but revise earlier
assignments. Finally, online packing of disjoint spanning trees and polymatroid
bases studies the dual packing objective~\cite{CCZ25}, while online submodular
assignment, dependent rounding, and selection~\cite{HJPSZ24,NSW25,BHM25} allow
discarding arrivals---including an online arboricity variant
in~\cite{HJPSZ24}---whereas every arrival here must receive a color.

\paragraph{Organization.}
The manuscript is self-contained and has no appendices.
Section~\ref{sec:overview} spans pages~5--10 and surveys all three
pillars---the lower bound, the oblivious algorithm, and the adaptive
algorithm---with Figure~\ref{fig:adaptive-arch}. The full proof consists of
four parts forming an acyclic dependency chain, with section roadmap tables
opening Parts~II--IV. Excluding the part guides,
Part~I (Sections~\ref{sec:ranks}--\ref{sec:adaptive}, 15~pages) proves
Theorems~\ref{thm:main}, \ref{thm:lower}, and~\ref{thm:adaptive} and develops
the minimax and restart toolkit.
Part~II (Sections~\ref{sec:adv-closure}--\ref{sec:adv-overlapping-cuts},
56~pages) builds the shared rank-clock, filter, queue, and overlapping-cut
toolkit.
Part~III (Sections~\ref{sec:large-arb}--\ref{sec:adv-subpower}, 65~pages)
proves Theorem~\ref{thm:large-arb} and the subpower matching-epoch theorem
(Theorem~\ref{thm:adv-subpower}).
Part~IV (Sections~\ref{sec:tight-promotions}--\ref{sec:tight-main}, 324~pages)
closes the small-arboricity gap and proves Theorem~\ref{thm:intro-tight}
uniformly, importing Part~III only through Theorem~\ref{thm:adv-subpower}. It
splits logically into outer gaps (Part~IV-A,
Sections~\ref{sec:tight-promotions}--\ref{sec:tight-large-gap}) and small gaps
(Part~IV-B, Sections~\ref{sec:tight-appointments}--\ref{sec:tight-main}). For a
22-page reading route, pair Sections~\ref{sec:intro}--\ref{sec:overview} with
the four unnumbered technical guides (12~pages total) at the starts of
Parts~II, III, IV-A, and IV-B (Table~\ref{tab:ov-guides}). Open problems appear
at the end of Section~\ref{sec:overview} and in Remark~\ref{rem:tm-scope}.

\paragraph{Global notation.}

Throughout Parts~II--IV, we write $a$ for a supplied upper bound on
$\alpha$ (Section~\ref{sec:large-arb} temporarily uses local meanings for $Y$ and $q$, noted at Lemma~\ref{lem:buffer-fixed}). Write
$\Pow(x) \coloneqq 2^{\lceil\log_2 x\rceil}$ and
$\Pow_\le(x) \coloneqq 2^{\lfloor\log_2 x\rfloor}$ for power-of-two rounding,
and fix the logarithmic scales
\[
  X \coloneqq \lceil\log_2(4n)\rceil,\qquad
  J \coloneqq \lceil\log_2(2X)\rceil,\qquad
  Y \coloneqq \lceil\log_2(2J)\rceil,\qquad
  Z \coloneqq \lceil\log_2(2Y)\rceil,
\]
with $J_0 \coloneqq \Pow(J) \in [J, 2J)$ and
$q \coloneqq \sqrt{X/J}$ (rounded to
$\Pow(\sqrt{X/J}) \in [\sqrt{X/J}, 2\sqrt{X/J})$ in Part~IV).

\section{Technical Overview}
\label{sec:overview}

This section walks through the three pillars of our tight characterization: the retained-star lower bound (Section~\ref{subsec:ov-lower}), the oblivious rank-block upper bound (Section~\ref{subsec:ov-oblivious}), and the adaptive tight upper bound (Sections~\ref{subsec:ov-adaptive}--\ref{subsec:ov-inner}). In each part we start from the natural strawman, isolate the obstruction that breaks it, and trace the parameter arithmetic giving $\Theta(\sqrt{\log n / \log\log n})$.

Part~I occupies fifteen pages, whereas Parts~II--IV span more than four hundred pages. We therefore devote the bulk of this overview to the adaptive proof. Four unnumbered technical guides placed directly at the starts of Part~II (page~\pageref{sec:ov-part2}), Part~III (page~\pageref{sec:ov-part3}), Part~IV-A (page~\pageref{sec:ov-part4-outer}), and Part~IV-B (page~\pageref{sec:ov-part4-inner}) expand every intermediate construction and parameter calculation.

\subsection{Retained stars and the \texorpdfstring{$\Omega(\sqrt{\log n / \log\log n})$}{Omega(sqrt(log n / log log n))} lower bound}
\label{subsec:ov-lower}

The edge-arrival lower bound of~\cite{FKT89} stops at $\Omega(\log^* n)$ because feeding monochromatic stars recursively into higher levels exponentiates the vertex count at every new color. To reach $\Omega(\sqrt{\log n / \log\log n})$, we must force a new color while multiplying the vertex count by only $q^{O(q)}$ per color, so $N_{\mathrm{ad}}(q) = q^{O(q^2)}$.

Place $b^d$ terminals on $[b]^d$, where $d$ counts phases and $b$ exceeds the target color budget~$K$. In phase $j \in \{1, \dots, d\}$, group surviving terminals into coordinate-$j$ lines, join each line to a fresh center via~$b$ spokes, and retain two values of coordinate~$j$. Each terminal receives one edge per phase and every center is fresh, so the bipartite graph stays $2$-degenerate. Retaining~$a$ values and~$a$ centers per line fixes the arboricity to exactly~$a$. Whenever two surviving terminals on a line share a spoke color~$c$, record a \emph{virtual edge} of color~$c$. Each color's virtual edges must stay acyclic on the final surviving set~$S$, capping their total count below $K |S|$.

By convexity, a uniform pair $(u, v) \in \binom{[b]}{2}$ yields a monochromatic spoke pair with probability $\Omega(1/K) - O(1/b) = \Omega(1/K)$ for $b \gg K$. Across~$d$ disjoint phases, expected virtual-edge density reaches $\Omega(d / K)$, forcing $d / K = O(K)$ and $K = \Omega(\sqrt{d})$. Setting $b = \lceil a \sqrt{\log n} \rceil$ with $n = O(b^d)$ gives $d \sim 2 \log n / \log\log n$ and leading coefficient $\sqrt{1 - 1/a} - o(1)$, approaching $1 - o(1)$ at $a = \lceil \log\log n \rceil$ (Theorem~\ref{thm:lower}, Section~\ref{sec:lower}).

An oblivious adversary draws each $(u_j, v_j)$ in advance. An adaptive adversary instead picks $(u_j, v_j)$ after phase~$j$ to maximize surviving virtual-edge density. Because prior virtual edges agree in coordinate~$j$, averaging over $(u, v)$ preserves prior density while adding $\Omega(1/K)$, giving the same bound pathwise (Lemma~\ref{lem:adaptive-stars}). For fixed $n$ and~$\alpha$, backward induction on the finite perfect-information game yields $\adapt(n) = \detcr(n)$ (Lemma~\ref{lem:game}, Theorem~\ref{thm:adaptive}, Section~\ref{sec:adaptive}). Proposition~\ref{prop:toolkit-minimax} then turns any randomized trial succeeding with probability strictly above~$0$ against every adaptive adversary into a deterministic policy.

\subsection{Oblivious tight upper bound: rank blocks and reversible transfers}
\label{subsec:ov-oblivious}

On fixed streams, Theorem~\ref{thm:main} achieves $O(\alpha \sqrt{\log n / \log\log n})$ expected colors without knowing $n$ or~$\alpha$. Maintain monotone integer vertex ranks of height $R = O(\log n)$ from the physical graph alone, so at most $O(\alpha)$ incident copies cross each threshold upward. Direct each edge from lower tail to higher head and pick a random color from a palette of size~$p$ avoiding incident tail colors. This creates $O(\alpha^2 R)$ candidate witness pairs per vertex and $O(\alpha^2 R / p)$ expected collisions. Balancing against~$p$ gives $p = \Theta(\alpha \sqrt{\log n})$, losing $\sqrt{\log\log n}$.

To recover $\sqrt{\log\log n}$, group $D = \Theta(\log R)$ consecutive ranks into a \emph{rank block}, leaving $R / D = O(\log n / \log\log n)$ block boundaries (Section~\ref{sec:ranks}). When a lower-block tail rises past its head's block, the algorithm tries to \emph{reverse} the edge. A same-color collision certifies crossings of two consecutive block boundaries, cutting primary witness pairs to $O(\alpha^2 R / D)$. Same-block arrivals place a \emph{temporary reservation} on both endpoints until their blocks separate, avoiding colors seen on higher-or-equal-block neighbors over the preceding $M = 2^D$ blocks. Taking $D = c \log R$ for small~$c$ forbids only $O(\alpha M^2) = o(p)$ colors while charging any blocked reversal to~$M$ disjoint block boundaries (Lemma~\ref{lem:witness}).

Write $k = \Theta(f(n))$ and $p = \Theta(\alpha k)$, and call a vertex \emph{exceptional} once it collects too many irreversible edges. Witness pairs on any fixed $s$-set extract a forest of $\Omega(s p)$ forced color equalities, giving joint probability $2^{-\Omega(s p)}$ (Lemmas~\ref{lem:prob} and~\ref{lem:primary}). Shifting ranks by $L = k D$ leaves $O(\alpha R / L) = O(\alpha k)$ long edges per vertex, yet exposes $O(\alpha 2^L R)$ neighborhoods, needing exponent $\Omega(s p \log k)$ instead of $\Omega(s p)$. Section~\ref{sec:backup} bridges this gap in two steps. First, shift by~$k$ and prune vertices with many exceptional neighbors via~\eqref{eq:arboricity} (Lemma~\ref{lem:heavy}). Next, assign provisional marks from an independent secondary palette that transfer once endpoints meet, lifting the exponent to $\Omega(s p \log k)$ (Lemma~\ref{lem:secondary}) and completing the shift by~$L$ (Lemma~\ref{lem:good}).

\subsection{Adaptive upper bound: beating the \texorpdfstring{$X$}{X}-bit barrier and the arboricity cutoff}
\label{subsec:ov-adaptive}

In the oblivious proof, the $s$-set $W$ of exceptional vertices is fixed before random colors are revealed. Against an adaptive adversary, the adversary inspects every color first and picks~$W$ afterward. A per-vertex excess bound of $O(\alpha q)$ yields failure exponent only $O(\alpha q)$ per vertex of~$W$. At $\alpha = O(1)$, that falls far short of the $\log_2 n = \Theta(X)$ bits needed to union-bound over all $\binom{n}{s}$ subsets.

\begin{figure}[htbp!]
  \centering
  \begingroup
\definecolor{archSlateBorder}{HTML}{1B446B}
\definecolor{archSlateFill}{HTML}{EDF3F8}
\definecolor{archTealBorder}{HTML}{165446}
\definecolor{archTealFill}{HTML}{ECF5F2}
\definecolor{archRustBorder}{HTML}{7D271A}
\definecolor{archRustFill}{HTML}{F9EFEA}
\definecolor{archGrayBorder}{HTML}{4A5568}
\definecolor{archGrayFill}{HTML}{F4F6F8}
\setlength{\fboxrule}{0.8pt}
\setlength{\fboxsep}{5pt}
\setlength{\unitlength}{1mm}
\begin{picture}(156,118)
  \put(4,100){\makebox(148,16)[c]{%
    \fcolorbox{archGrayBorder}{archGrayFill}{\parbox{142mm}{\centering\small
      \textbf{Adaptive stream} $(n,a)$ via unpadded geometric restarts (Prop.~\ref{prop:toolkit-restarts})\\[2pt]
      {\footnotesize $\alpha = 1$: one color \quad $\mid$ \quad $\alpha \ge 2$: branch by arboricity ceiling $a$ vs.\ $A_{\mathrm{pow}}(J) < X^{\delta_1}$ ($\delta_1 = 10^{-m_1}$, $m_1 \ge 300$)}
    }}}}

  \put(38,100){\vector(0,-1){9}}
  \put(4,94){\makebox(32,4)[r]{\scriptsize $a > A_{\mathrm{pow}}(J)$}}
  \put(114,100){\vector(0,-1){9}}
  \put(116,94){\makebox(36,4)[l]{\scriptsize $2 \le a \le A_{\mathrm{pow}}(J)$}}

  \put(4,71){\makebox(68,20)[c]{%
    \fcolorbox{archTealBorder}{archTealFill}{\parbox{62mm}{\centering\small
      \textbf{Subpower \& Large Arboricity}\\[1pt]
      {\footnotesize $a > A_{\mathrm{pow}}(J)$ (so $J = O(\log a)$)}\\
      {\footnotesize Matching epochs (Thm.~\ref{thm:adv-subpower}) + Thm.~\ref{thm:large-arb}}\\
      {\footnotesize Cost: $O(aq\sqrt{1+J/\log_2 a}) = O(aq)$}
    }}}}

  \put(76,71){\makebox(76,20)[c]{%
    \fcolorbox{archSlateBorder}{archSlateFill}{\parbox{70mm}{\centering\small
      \textbf{Small Arboricity ($2 \le a \le X^{\delta_1}$)}\\[2pt]
      {\footnotesize Shared weighted physical rank clock (Alg.~\ref{alg:adv-clock})}\\
      {\footnotesize Odd cuts $1+2\Z$ ($\gamma_{\mathrm{out}} \le \frac{1}{16}$) $\cdot$ Even cuts $2\Z$ ($\gamma_{\mathrm{in}} \le \frac{1}{16}$)}
    }}}}

  \put(114,71){\line(0,-1){6}}
  \put(40,65){\line(1,0){76}}
  \put(40,65){\vector(0,-1){6}}
  \put(116,65){\vector(0,-1){6}}
  \put(42,60.5){\makebox(32,4)[l]{\scriptsize $\lambda \ge g_0$}}
  \put(118,60.5){\makebox(32,4)[l]{\scriptsize $\lambda < g_0$}}

  \put(4,24){\makebox(72,35)[c]{%
    \fcolorbox{archSlateBorder}{archSlateFill}{\parbox{67mm}{\raggedright\footnotesize
      \textbf{Large Rank Gaps ($\lambda \ge g_0 = \lceil J/100\rceil$)}\\[1pt]
      {\scriptsize Thm.~\ref{thm:tight-large-gap} (Alg.~\ref{alg:tight-outer-routing}); cost $O(aq)$}\\[2pt]
      $\bullet$ $[E,\infty)$: direct-band votes (Thm.~\ref{thm:tight-direct-bands})\\
      $\bullet$ $[F_*, E)$: weighted epochs ($Z_{\mathrm{eff}}=\log_2 b_j$) + bounded-delay votes (Thm.~\ref{thm:tight-bounded-delay})\\
      $\bullet$ $[g_0, F_*)$: two-release headers (Thm.~\ref{thm:tight-two-release}), proxy subdivisions (Thm.~\ref{thm:tight-deg-ranks}), terminal shares (Thm.~\ref{thm:tight-term-shares})
    }}}}

  \put(80,24){\makebox(72,35)[c]{%
    \fcolorbox{archRustBorder}{archRustFill}{\parbox{67mm}{\raggedright\footnotesize
      \textbf{Small Rank Gaps ($0 \le \lambda < g_0$)}\\[1pt]
      {\scriptsize Thm.~\ref{thm:tight-small-arb} (Alg.~\ref{alg:tight-short-policy}); cost $O(aq)$}\\[2pt]
      $\bullet$ 3-level nested appointments \& moving stars (Thms.~\ref{thm:tight-short-closure}, \ref{thm:tight-accel-periods})\\
      $\bullet$ Clamped bands + shared $R=O(Z)$ tiled thin-tier clocks (Thm.~\ref{thm:tight-tiled-sched})\\
      $\bullet$ 6 local deterministic MW filters (Alg.~\ref{alg:tight-mw-filter}), losing-tree pruning, cumulative declarations
    }}}}

  \put(40,24){\vector(0,-1){8}}
  \put(116,24){\vector(0,-1){8}}
  \put(1,71){\line(0,-1){63}}
  \put(1,71){\line(1,0){3}}
  \put(1,8){\vector(1,0){3}}

  \setlength{\fboxrule}{1.2pt}
  \put(4,0){\makebox(148,16)[c]{%
    \fcolorbox{archTealBorder}{archTealFill}{\parbox{142mm}{\centering\small
      \textbf{Unified Advice-Free Deterministic Policy (Thm.~\ref{thm:tight-uniform})}\\[2pt]
      $1$ color on forests and $O\bigl(\alpha\sqrt{\log n/\log\log n}\bigr)$ colors uniformly for all $\alpha \ge 2$
    }}}}
\end{picture}
\endgroup
  \caption{High-level architecture of the tight adaptive deterministic algorithm (Theorem~\ref{thm:intro-tight}). Unpadded geometric restarts (Proposition~\ref{prop:toolkit-restarts}) remove advance knowledge of $n$ and~$\alpha$. Above the cutoff $A_{\mathrm{pow}}(J) < X^{\delta_1}$, matching epochs (Theorem~\ref{thm:adv-subpower}) already give $O(\alpha q)$. For $2 \le a \le X^{\delta_1}$, a single shared weighted physical rank clock splits arriving edges at pre-insertion rank gap $g_0 = \lceil J / 100 \rceil$, reserving odd rank cuts for the outer-gap engine and even rank cuts for the small-gap engine.}
  \label{fig:adaptive-arch}
\end{figure}

\paragraph{Rank-volume closure and the Posterior Star Filter (Part~II).}
Part~II (Sections~\ref{sec:adv-closure}--\ref{sec:adv-overlapping-cuts}, detailed on page~\pageref{sec:ov-part2}) breaks the $X$-bit barrier with two tools. First, all arriving copies permanently enter one weighted physical rank clock (Algorithm~\ref{alg:adv-clock}) tracking ranks $r_v \ge 0$, weights $w_v := 2^{r_v}$, loads $\Lambda_v := \sum_{vz \in E_{\mathrm{phys}}} \min(w_v, w_z)$, and total volume $F := \sum_v w_v$. After each arrival, unit-round cleanup increments every vertex with $\Lambda_v > 16 a w_v$ or a pending non-physical demand. This keeps $\Lambda_v / w_v \le 32a$ at round boundaries, $\Lambda_v / w_v \le 64a = A_{\mathrm{bd}}$ mid-round, and physical-demand volume at most $F / 4$ (Lemma~\ref{lem:adv-clock}). Concurrent Mode~I (local departure-maximizer, Lemma~\ref{lem:adv-departure}) or Mode~II stage systems add permanent links, rank cuts (Lemma~\ref{lem:adv-rankcut}), and departure floors. Whenever all non-physical charges sum to at most $\gamma F + \eta n$ with $2\gamma + \eta \le 1/2$, draining recorded demands (frozen completion) gives
\[
  \Bigl(\frac{3}{4} - \gamma\Bigr) F^{\mathrm{frz}}
  \;\le\; (1 + \eta) n
  \;\le\; 2\Bigl(\frac{3}{4} - \gamma\Bigr) n,
  \qquad\text{so}\qquad
  F^{\mathrm{frz}} \le 2n.
\]
Since $2^X \ge 4n > 2n$, every rank stays strictly below~$X$ and no stage overflows. Lemma~\ref{lem:adv-standard-closure} then yields a deterministic policy whenever total failure probability stays strictly below~$1$.

Second, instead of union-bounding over $W \subseteq [n]$, the \emph{Posterior Star Filter} replaces $\ln n$ with the logarithm of the local candidate degree $\Delta_{\max}$.

\begin{quote}\small\noindent
\textbf{Core primitive (Informal, Theorem~\ref{thm:adv-psf}).}\enspace
\emph{Consider an adaptive certified-spoke game of arboricity at most~$a$ and maximum degree at most~$\Delta_{\max}$. Every proposal $x \to y$ offers at least~$p$ color-batch options, with distinct issuers per batch and at most $D_{\mathrm{cert}}$ certified spokes per issuer. For every $M \ge 2$, a deterministic filter deletes at most $1 / 8$ of each menu while guaranteeing, at every prefix and for every vertex subset~$W$,}
\[
  Z_{\mathrm{leaf}}(W) := \sum_b \bigl(|A_b \cap W| - 1\bigr)_+
  \;\le\; O\!\left(a + \frac{a D_{\mathrm{cert}} M}{p} + \frac{\ln(2 + \Delta_{\max})}{\ln M}\right) |W|.
\]
\end{quote}

To prove Theorem~\ref{thm:adv-psf}, assume the deterministic filter fails and apply backward induction to extract a \emph{losing decision tree}~$\mathcal{T}$. Every choice node~$u$ (for $x \to y$) keeps a set $\mathcal{C}(u)$ of at least $p / 8$ losing colors, and every leaf exhibits a violating set~$W$ of size~$s$ with excess $m = Z_{\mathrm{leaf}}(W)$. Lemma~\ref{lem:adv-reweight} sets bottom-up transition weights $\pi_u(c) \propto 1 / \Exp[\ind_{\{x \in W\}} \mid c]$. This makes the tilted answer law~$q_x$ of the active issuer uniform on $\mathcal{C}(u)$ ($q_x(c) \le 8 / p$) without ever fixing~$W$ in advance. Measuring divergence via $\phi(t) := \ln t + 1/t - 1$ relative to vertex marginals~$q_v$ cancels all initial global entropy ($\Phi_0 = 0$) and pays only $H_0 = \ln(2 + \Delta_{\max})$. A backward sparse-cut decomposition (Lemma~\ref{lem:adv-reverse-cut}) peels off unretained edges and pairs with rooted-component KL potentials (Lemma~\ref{lem:adv-rooted-comp}, supporting singleton decorations) and log-odds oscillation bounds (Lemmas~\ref{lem:adv-edge-info} and~\ref{lem:adv-oscillation}) to close all five cases. Section~\ref{sec:adv-filters} also adds two-scale guarded-clique local information bounds (Lemma~\ref{lem:adv-two-scale}), while Sections~\ref{sec:adv-masks-queues} and~\ref{sec:adv-overlapping-cuts} supply directed difference codes, visit masks, discounted transfer queues, and overlapping middle-third cuts (Theorem~\ref{thm:adv-ovl-cuts}, $C_5 = 29$).

\paragraph{Arboricity cutoff and matching epochs (Part~III).}
Figure~\ref{fig:adaptive-arch} shows the global split for supplied ceilings $n, a \ge 2$ (detailed on page~\pageref{sec:ov-part3}). When $a \ge q = \sqrt{X / J}$, Theorem~\ref{thm:large-arb} (Section~\ref{sec:large-arb}) achieves $O(a q + q^2) = O(a q)$ directly via local maximizers of tree mergers, Hall designations, and waiting lists. In that construction, union-bounding over stage sets costs entropy $w = q L j$ per vertex, while the exponential-moment penalty earns $\Theta(a L j)$ per vertex, succeeding precisely when $a \ge q$. Below~$q$, padding~$a$ to~$q$ makes the $q^2$ term dominate.

For $J^{10000} \le a \le q$, Sections~\ref{sec:adv-bridge-helpers}--\ref{sec:adv-spaced-subdiv} first shrink arbitrary input degree down to $\log_2(2 + \Delta_{\mathrm{out}}) \le J^{10}$ in $O(a q)$ colors via spaced-visit recursion and pooled shadow palettes. On the residual stream, Theorem~\ref{thm:adv-matching-epochs} (Section~\ref{sec:adv-subpower}) routes gaps $s \le \lambda < g_{\mathrm{last}}$ ($s = \lfloor (\log_2 a) / 2000000 \rfloor$, $g_{\mathrm{last}} = \Theta(J)$) through matching epochs of width~$W$. Inter-epoch palettes and stage thresholds across $X / W$ epochs force $P \gtrsim a X / W$, while the minimum gap $s = \Theta(\log_2 a)$ allows $O(a W / \log_2 a)$ issues per epoch, forcing $P \gtrsim a W / \log_2 a$. Since $X = q^2 J$, setting $d := 1 + J / \log_2 a$ and balancing these two costs yields $W = \Theta(q \sqrt{d}\,\log_2 a)$ and
\begin{equation}\label{eq:ov-subpower}
  P \;=\; O\!\left(a q \sqrt{1 + \frac{J}{\log_2 a}}\right)
\end{equation}
colors (Theorem~\ref{thm:adv-subpower}, paired with Theorems~\ref{thm:adv-layer-barriers} and~\ref{thm:adv-marked-stars} and Corollary~\ref{cor:adv-last-gap}). Fix $\delta_1 = 10^{-m_1}$ ($m_1 \ge 300$) and the power-of-two cutoff $A_{\mathrm{pow}}(J) := 2^{\max(1, \lfloor (J - 2) / D_1 \rfloor)} < X^{\delta_1}$ ($D_1 = 10^{m_1}$). For every $a > A_{\mathrm{pow}}(J)$, we have $J / \log_2 a = O(1)$, so~\eqref{eq:ov-subpower} already costs $O(a q)$ colors.

\subsection{Outer gaps (\texorpdfstring{$\lambda \ge g_0$}{lambda >= g0}): Brouwer promotions and fixed-depth subdivision}
\label{subsec:ov-outer}

The remaining challenge sits in $2 \le a \le X^{\delta_1}$. We run one shared rank clock (rounding $q := \Pow(\sqrt{X / J})$ and $J_0 := \Pow(J)$ upward where noted) and split arrivals by pre-insertion gap~$\lambda$ at $g_0 := \lceil J / 100 \rceil$. Odd rank cuts $1 + 2\Z$ ($\gamma_{\mathrm{out}} = 1/16$) serve $\lambda \ge g_0$, while even cuts $2\Z$ ($\gamma_{\mathrm{in}} = 1/16$) serve $0 \le \lambda < g_0$, keeping $2(\gamma_{\mathrm{out}} + \gamma_{\mathrm{in}}) = 1/4 < 1/2$. Part~IV-A (detailed on page~\pageref{sec:ov-part4-outer}) closes $\lambda \ge g_0$ via the following theorem.

\begin{quote}\small\noindent
\textbf{Outer-gap closure (Informal, Theorem~\ref{thm:tight-large-gap}).}\enspace
\emph{For every $\delta_1 \in (0, 10^{-300}]$, $\gamma_{\mathrm{out}} \in (0, 1/8)$, and power-of-two $M_0 \ge 2$, Algorithm~\ref{alg:tight-outer-routing} colors all copies with $\lambda \ge g_0$ in $O_{\gamma_{\mathrm{out}}, M_0}(a q)$ colors. All its permanent cuts lie in $R_{\mathrm{out}} = r_{\mathrm{out}} + M_0 \Z$, its non-physical rank volume is at most $\gamma_{\mathrm{out}} F_{\mathrm{vol}} + o(n)$, and it fails with probability $o(1)$ alongside any compatible procedure $\mathcal{A}_{\mathrm{in}}$ on $[0, g_0)$.}
\end{quote}

\paragraph{Why Brouwer's fixed-point theorem enters.}
On a losing tree (keeping zero-reach continuations), posterior-triggered promotions activate a signal~$e$ at node~$u$ by comparing $P_e(u; x)$ against $A_e$ times its \emph{ancestor} enrollment probability $P_e(\mathrm{enr}(e, u); x)$. Changing downstream activation coins~$x$ changes both probabilities, creating a circularity that backward induction cannot solve directly. Because backward-recursive subtree expectations never divide by reach probabilities, they are continuous polynomials on a compact convex product. Section~\ref{sec:tight-promotions} breaks the loop using Brouwer's fixed-point theorem and compactness (Lemma~\ref{rem:tp-brouwer}). At a fixed point~$x^*$, optional stopping caps activation probability at $1 / A_e$ (Lemma~\ref{lem:tight-post-prom}). Although $\phi(t) = \ln t + 1/t - 1$ is not convex on $(0, \infty)$, the tangent-capped function $f_b(s)$ (equal to $s \ln s$ on $(0, b]$ and linear above~$b := A_e(p_0 + \delta)$) is convex with Bregman remainder $p' \phi(p' / p)$. Telescoping yields
\[
  \Exp\!\Bigl[\ind_{E_e} \sum_{0 < p \le p' \le A_e(p_0 + \delta)} \phi(p' / p)\Bigr]
  \;\le\; (1 + \ln A_e)\, p_0 + \delta,
\]
controlling multiplicative jumps $p' / p > M$. Lemma~\ref{lem:tight-simul-reweight} embeds multiple reweighting rows and coupled signal coins into a single joint fixed point.

\paragraph{Cutoffs, fixed-depth width subdivision, and terminal shares.}
Sections~\ref{sec:adv-weighted-epochs}--\ref{sec:tight-large-gap} split $[g_0, \infty)$ at $F_* := 2^{\lfloor \xi \log_2 X \rfloor}$ ($\xi = 2 \times 10^{-14}$), $E := 2^{1 + \lfloor 0.25004 \log_2 X \rfloor}$, and $W_1 := q J_0$. Above~$W_1$, each vertex issues only $O(a q)$ times and uses one private root palette. On $[E, W_1)$, Theorem~\ref{thm:tight-direct-bands} uses $O(Y)$ direct bands with cell menus $p = a g / (J f^2 r)$, whose Posterior Star Filter ratio $a q_0 f^3 r M J^2 / g^2 \le 32 J^{3/2} X^{\delta_1 + 0.50001} g^{-1.99996}$ vanishes precisely once $g \gtrsim X^{0.25}$. On $[F_*, E)$, $K_{\mathrm{grp}} = O(1)$ wide groups $[b_j, b_{j+1})$ satisfy $b_{j+1} \le b_j^{1.00001}$ and $a \le b_j^{0.0001}$. Weighted epochs with effective header scale $Z_{\mathrm{eff}} = \log_2 g$ (Theorem~\ref{thm:adv-weighted-group}, Corollary~\ref{cor:tight-weighted-logg}) then color equal-first-label pairs in $O(\sqrt{a X / \log_2 F_*}) = O(\sqrt{a}\, q) = O(a q)$ colors. Unequal-first-label pairs go to $K_{\mathrm{grp}}$ deterministic multi-piece bounded-delay votes (Theorem~\ref{thm:tight-bounded-delay}, Lemma~\ref{lem:tight-multi-piece-vote}), analyzed via offline reweighting (Lemma~\ref{lem:adv-reweight}) and two-cut peeling (Lemma~\ref{lem:tight-voting-cuts}) rather than Brouwer promotions.

Below~$F_*$, weighted epochs fail because $\log_2 g_0 \approx Y$ inflates the cost by $\sqrt{J / Y}$. Theorem~\ref{thm:tight-two-release} deterministically clears unequal $W_0$-epoch headers ($W_0 = q g_0$) via short/long two-release appointments. Equal-header pairs use synchronized virtual proxy classes (Section~\ref{sec:tight-sync-proxy}), simultaneously reweighted wide positions with a rootless KL potential $\Phi = \sum_\ell p_\ell \ln(\beta_{A(\ell)} / p_\ell)$ (Section~\ref{sec:tight-wide-pos}), and anchor promotions with personal replay and ordered child codes (Section~\ref{sec:tight-epochs}). Theorem~\ref{thm:tight-deg-ranks} (Section~\ref{sec:tight-subdiv}) shrinks \emph{position width} from~$q$ to $m_* = B_p B_f$ across a constant $N = \lceil 0.6 / \beta_{\mathrm{sub}} \rceil$ levels ($\beta_{\mathrm{sub}} = 2 \times 10^{-12}$), preventing any $\log^*$ or $\sqrt{J}$ factor, and hands the two bottom levels to Section~\ref{sec:tight-terminal}. At the terminal level (dyads up to $r = X^\nu$, $\nu = 10^{-7}$), static doubly exponential bands create $K_0 = O(Y)$ groups and lose a $\sqrt{Y}$ factor (Remark~\ref{rem:tt-pooled-bands}). Instead, Lemma~\ref{lem:tight-shared-entropy} biases a shared short-epoch word and Proposition~\ref{prop:tight-growing-term} handles the parent level. Theorem~\ref{thm:tight-term-shares} then uses geometric shares $f_d = 2^{-\lfloor i/4 \rfloor}$ ($\sum_d 1 / (d f_d \rho_d) \le 48$) with \emph{monotone} interval retirement (total share at most $\frac{9}{16} P < P$) and telescoping exposure counters to finish in $O(a q)$ colors. Algorithm~\ref{alg:tight-outer-routing} splits $R_{\mathrm{out}}$ modulo $4 M_0$ (and $16 M_0$) across disjoint palettes and embeds $\mathcal{A}_{\mathrm{in}}$ into one joint fixed point.

\subsection{Small gaps (\texorpdfstring{$0 \le \lambda < g_0$}{0 <= lambda < g0}): appointments, two accounts, and tiled clocks}
\label{subsec:ov-inner}

Split each short stage $W_0 := q J_0 / \sigma$ into $m := J_0 / C_0$ coarse steps of width $h := C_0 q / \sigma$, budget $p := 128 a h$, and dyad cutoff $G := \Pow_\le(\delta J_0)$ with $\delta := 1 / (C_0 \sigma^2)$ (Section~\ref{sec:tight-short-grids}, detailed on page~\pageref{sec:ov-part4-inner}). Equal-header copies enter a decoupled long procedure (Lemma~\ref{lem:tight-long-grid}), the sole $2^{-\Omega(X)}$ randomized failure in the small-gap half. Both the upper pool ($G < g < g_0$, Lemma~\ref{lem:tight-upper-short}) and inter-stage crossings cost $O(a q \sigma)$, leaving $g \in E_0 = \{1, 2, 4, \dots, G\}$.

\paragraph{Three-level appointments and two-account potentials.}
On~$E_0$, short-cycle girth tests fail at $a = X^{\delta_1}$ because $Y \log_2 a$ is no longer $o(J)$. When a transmitter joins a receiving star whose center later yields the color, a near-singleton score and an earlier continuing request on date~$d$ involve at most \emph{two} extra earlier spokes. Section~\ref{sec:tight-appointments} replaces girth tests with smooth Brouwer declarations and ratio monitors (Lemmas~\ref{lem:tight-smooth-decl} and~\ref{lem:tight-smooth-monitor}) plus \emph{three} nested appointment-table levels (Lemma~\ref{lem:tight-nested-tables}) at separated exponents $(b_1, b_2, b_3) = (10^{-80}, 10^{-30}, 10^{-3})$ and $(e_1, e_2, e_3) = (10^{-180}, 10^{-70}, 10^{-20})$. By pigeonhole, some level $i \in \{1, 2, 3\}$ avoids both extra spokes' first differing levels. Inside~$d$'s level-$i$ parent, both extra spokes are therefore either already finished or share the same child date $(d_{i, 1}, d_{i, 2})$. Scanning first-digit keys in increasing priority and second-digit keys in decreasing priority collapses every collision to a three-entry test (Lemma~\ref{lem:tight-three-entries}) with at most $2 M_{\mathrm{list}} r_{\mathrm{int}} N / \sqrt{U_i}$ permitting keys.

To turn moving-star events into KL charges without an $m' Q s$ loss across $m' = K_* m$ fine slots, Sections~\ref{sec:tight-moving-tools} and~\ref{sec:tight-active-periods} track chronological tag potentials $\Psi_\ell := p_\ell \ln(M_\ell / \beta_A)$ using terminal period weights $R_{x, c, D}$ in place of per-slot rosters. Two coupled accounts split the scoring burden. \emph{Account~1} fixes denominator factor $D_A = B^{12}$ permanently to pay physical scores and favorable near scores (some tracked member obeys $p_v > P^{-0.2} \beta_A$, using level-coarsened copies). \emph{Account~2} drops $D_A : B^{12} \to 1$ for free before unfavorable near-singleton tests and restores $D_A : 1 \to B^{12}$ only in birth slots when the birth member has $p_v > \beta_A / B^{12}$. Lemma~\ref{lem:tight-disjoint-odds} charges those restorations to disjoint log-odds crossing intervals, yielding Theorems~\ref{thm:tight-short-closure} and~\ref{thm:tight-accel-periods}.

\paragraph{Tiled thin-tier clocks, local MW filters, and uniform closure.}
Stacking separate clocks across dyads or using unsubdivided slots ($K_* = 1$) forces $\Omega(\log^* G)$ palette overhead (Remark~\ref{rem:tcm-lower-bounds}). Section~\ref{sec:tight-clocks-mw} partitions~$E_0$ into clamped bands (Lemma~\ref{lem:tight-band-part}) and drives all dyads through one shared bank of $R = O(Z)$ vanishingly thin tiers.

\begin{quote}\small\noindent
\textbf{Clocked schedule and slice filters (Informal, Theorems~\ref{thm:tight-tiled-sched} and~\ref{thm:tight-accel-periods}).}\enspace
\emph{Subdividing each coarse step into $K_* := (2G)^{R - 1} = 2^{O(YZ)} = P^{o(1)}$ fine slots gives $m' = K_* m = P^{o(1)}$ and routes every arrival fractionally in palette $P = O(p)$. Each slice has at most $M + 2G$ active periods and reverse-address trees of size $2^{O(m + G)}$ (Lemma~\ref{lem:tight-path-weight}). Six local deterministic multiplicative-weights filters (Lemma~\ref{lem:tight-mw-filter}) keep strictly more than $58 / 64$ of the slice weight with additive slack $O(J)$, closing the lower pool via Theorem~\ref{thm:tight-accel-periods}.}
\end{quote}

Because parent-block inactivity jumps advance each slice clock by $2G + 1 > G$, reservations stay below $\frac{9}{2} \gamma_{\max} < 6 \gamma_{\max}$ per block. The six multiplicative-weights filters ($C_{\mathrm{filt}} = 64$) sit three at the transmitter (blocks, dates, microintervals) and three at the receiver (periods, dates, microintervals). Each endpoint universe satisfies $N_j \le P$, so unit slices of size $P^{1 - o(1)}$ absorb the $O(\ln N_j) = O(J)$ slack without ever paying $\ln n \approx X$.

Finally, Section~\ref{sec:tight-main} (Algorithm~\ref{alg:tight-short-policy}) completes the assembly. Averaging over surviving slice weights prunes any failing downstream losing tree to one slice per node. One cross-slot receipt cap $L_g = C_1^{\mathrm{rec}} g 2^{2g}$ per active period drops fine-slot offsets from tags (keeping only a $2$-bit change count plus unary dyad lengths), paired with cumulative initial declarations $Z_{v, S, \tau}^{\mathrm{cum}}$. Fixing $C_0 = \sigma = 2^{k_0}$ sets $p = 128 a q$ and $\delta = 2^{-3 k_0} \le 10^{-3000}$, proving Theorem~\ref{thm:tight-small-arb} for $2 \le a \le A(J) := 2^{\max_{1 \le u \le J} \lceil u / \lceil \log_2(2u) \rceil \rceil}$. Because $K_*$, $m'$, $G$, $m$, and the slice count do not depend on~$a$, Theorem~\ref{thm:tight-uniform} lifts this $O(a q)$ bound to $2 \le a \le X^{\delta_1}$. Pairing it with Theorem~\ref{thm:adv-subpower} above $A_{\mathrm{pow}}(J)$ and applying unpadded geometric restarts (Proposition~\ref{prop:toolkit-restarts}) yields Theorem~\ref{thm:intro-tight}. Table~\ref{tab:ov-guides} indexes the four expanded part-level technical guides. Two main questions remain open (Remark~\ref{rem:tm-scope}): achieving $O(\alpha \sqrt{\log n / \log\log n})$ in polynomial time per arrival, and pinning down the sharp leading constant for adaptive play (versus $\sqrt{1 - 1/\alpha}$ in Theorem~\ref{thm:lower}).

\begin{table}[htbp!]
\centering
\caption{Index of the four unnumbered technical guides placed inside the full proof. Each guide expands the constructions, parameter arithmetic, and lemma interfaces for its block without shifting the numbering of Sections~\ref{sec:ranks}--\ref{sec:tight-main}.}
\label{tab:ov-guides}
\small
\begin{tabularx}{\linewidth}{@{} >{\raggedright\arraybackslash}p{0.19\linewidth} c >{\raggedright\arraybackslash}p{0.16\linewidth} X @{}}
\toprule
Guide & Page & Sections & Main mechanisms covered \\
\midrule
Part~II (Toolkit) & p.~\pageref{sec:ov-part2} & \S\S\ref{sec:adv-closure}--\ref{sec:adv-overlapping-cuts} & Weighted rank clock, Mode~I/II volume closure, Posterior Star Filter, masks, queues, overlapping cuts \\
Part~III (Bridge) & p.~\pageref{sec:ov-part3} & \S\S\ref{sec:large-arb}--\ref{sec:adv-subpower} & Large-arboricity bound ($a \ge q$), Mode~II bridge helpers, spaced-visit degree reduction, matching epochs \\
Part~IV-A (Outer) & p.~\pageref{sec:ov-part4-outer} & \S\S\ref{sec:tight-promotions}--\ref{sec:tight-large-gap} & Brouwer promotions, cutoffs $g_0, F_*, E, W_1$ (Figure~\ref{fig:outer-gap-bands}), virtual proxies, width subdivision, terminal shares \\
Part~IV-B (Small) & p.~\pageref{sec:ov-part4-inner} & \S\S\ref{sec:tight-appointments}--\ref{sec:tight-main} & Smooth declarations, three-level appointments, two-account potentials, tiled thin-tier clocks (Figure~\ref{fig:tiled-clock}) \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\part{Tight Oblivious Bounds and Matching Lower Bounds}
\section{Coloring oblivious streams with rank blocks}\label{sec:ranks}

We prove Theorem~\ref{thm:main} in two stages. The first stage
limits the number of colors lost to failed reversals. The second stage
in Section~\ref{sec:backup} handles the edges incident to vertices
with too many losses. Both stages read the same ranks. Only the
physical edge stream affects the ranks.

The algorithm starts with an empty graph $G$ and no estimates.
Algorithm~\ref{alg:online} uses the full prefix $G$ to choose the
budgets for each phase. Algorithm~\ref{alg:blocks} colors edges using
only the current phase graph $H$. In particular, the edge that starts
a phase counts toward the estimates but enters $H$ only after coloring.

\begin{algbox}{alg:online}{Online forest partitioning without advance budgets}
\AlgInput{Stream of loopless multigraph edges $e = uv$ arriving online.}
\AlgState{Revealed multigraph $G$; phase budgets $(g,K)$ (initially $(0,0)$); phase subgraph $H$; disjoint palettes.}
\AlgRuleSep
\AlgLine{\kw{let} $k(m)$ be the rank-block parameter at $n=m$, and $Q(s) \gets 2^{\lceil\log_2 s\rceil}$}
\AlgLine{\kw{on arrival of} $e = uv$ \kw{do}}
\begin{algblock}
  \AlgLine{append $e$ to $G$}
  \AlgLine{\kw{if} $G$ is a forest \kw{then} assign $e$ color~$0$ \kw{and return}}
  \AlgLine{$(g', K') \gets \bigl(Q(\operatorname{arb}(G)),\, Q(k(|V(G)|))\bigr)$}
  \AlgLine{\kw{if} $(g', K') \ne (g, K)$ \kw{then} \AlgComment{open a fresh phase}}
  \begin{algblock}
    \AlgLine{$(g, K) \gets (g', K')$; set budgets $\alpha \gets g$ and $n \gets 2^{K^2\lfloor(\log_2 K)/4\rfloor - 2}$}
    \AlgLine{reset $H$, histories, flags, marks, and pending transfers to $\varnothing$, and all ranks/counters to $0$}
    \AlgLine{allocate fresh palettes disjoint from color~$0$ and all earlier palettes}
  \end{algblock}
  \AlgLine{\kw{run} Algorithm~\ref{alg:blocks} on $uv$ in the current phase}
\end{algblock}
\end{algbox}

Within a phase, $n$ and $\alpha$ denote its budgets.
The parameter $k$ in Sections~\ref{sec:ranks} and~\ref{sec:backup}
is local to the rank-block algorithm. Set
\[
 R=\lceil\log_2(2n)\rceil,\quad B=32\alpha,\qquad
 k=\min\{u\in\Z_{\ge16}:u^2\lfloor(\log_2 u)/4\rfloor\ge R+1\},
 \quad D=\lfloor(\log_2 k)/4\rfloor .
\]
Then $k=\Theta(f(n))$. Indeed for large $R$, substituting
$u=\lceil c\sqrt{R/\log_2 R}\rceil$ gives
$u^2\lfloor(\log_2 u)/4\rfloor=(c^2/8+o(1))R$ for fixed $c>0$.
Throughout we use
\[
 M=2^D\le k^{1/4},\quad D\le M,\quad
 R+1\le k^2D,\qquad p=2048Bk .
\]
The algorithm uses two primary palettes, a secondary palette and
a final palette, each of size $p$. A fifth palette handles overflow.
All palettes are disjoint. A color is free at a vertex if no edge
marks it there. A reservation marks both endpoints, and a directed
edge marks only its tail. The growing sets $\exc,\heavy,\bad$ record
many freezes, many exceptional neighbors and many failed transfers,
respectively. We give the arrival rule first and define its histories
and update operations below.

\begin{algbox}{alg:blocks}{Processing $uv$ in the current phase}
\AlgInput{Arriving copy $uv$ under pre-insertion flags, ranks $r_x$, blocks $b_x = \lfloor r_x/D\rfloor$, and histories $C_i(\cdot)$.}
\AlgState{$U \gets \{u,v\}$, $\specialset \gets \heavy \cup \bad$; in any palette, $S$ denotes colors free at both endpoints (rank/score ties broken by identifier).}
\AlgRuleSep
\AlgLine{\kw{if} $U \cap \exc = \varnothing$ \kw{then} \AlgComment{primary palettes}}
\begin{algblock}
  \AlgLine{\kw{if} $b_u \ne b_v$ \kw{then}}
  \begin{algblock}
    \AlgLine{draw $c \sim \mathrm{Unif}(S)$ from the unequal-block palette; direct $uv$ from lower to higher block as movable}
  \end{algblock}
  \AlgLine{\kw{else} \AlgComment{$b_u = b_v = j$}}
  \begin{algblock}
    \AlgLine{$S' \gets S \setminus \bigcup_{i=\max(0,j-M)}^{j} \mathrm{colors}\bigl(C_i(u)\cup C_i(v)\bigr)$ in the equal-block palette}
    \AlgLine{draw $c \sim \mathrm{Unif}(S')$ and reserve both endpoints}
  \end{algblock}
\end{algblock}
\AlgLine{\kw{else if} $U \cap \specialset = \varnothing$ \kw{then} \AlgComment{secondary palette}}
\begin{algblock}
  \AlgLine{\kw{if} $|S| < p/2$ \kw{then} divert $uv$ to \kw{overflow} (Line~\ref{line:blocks-overflow})}
  \AlgLine{\kw{else} draw $c \sim \mathrm{Unif}(S)$ with fresh independent coins}
  \begin{algblock}
    \AlgLine{\kw{if} $u, v \in \exc$ \kw{then} mark the lower-rank endpoint permanently}
    \AlgLine{\kw{else} let $x \in U \cap \exc$ and $z \in U \setminus \exc$; \kw{if} $r_z < r_x + k$ \kw{then} mark $z$ permanently}
    \AlgLine{\kw{else} mark $x$ provisionally and schedule one transfer test when $r_x$ first reaches $r_z$}
  \end{algblock}
\end{algblock}
\AlgLine{\kw{else} \AlgComment{final palette}}
\begin{algblock}
  \AlgLine{\kw{if} $S \ne \varnothing$ \kw{then} assign $\min S$ and permanently mark $\arg\min_{x \in U} \bigl(r_x + kD\,\ind_{\{x\in\specialset\}}\bigr)$}
  \AlgLine{\kw{else} divert $uv$ to \kw{overflow} (Line~\ref{line:blocks-overflow})}
\end{algblock}
\AlgLine{\label{line:blocks-overflow}\kw{on overflow:} assign the first free color at both endpoints in the fallback palette; permanently mark the lower-rank endpoint}
\AlgLine{insert $uv$ into $H$, update histories and $\heavy$, and \kw{run} Algorithm~\ref{alg:restore} \AlgComment{no recoloring}}
\end{algbox}

\subsection{Deterministic ranks}

Each vertex starts with integer rank $r_v=0$ and weight $w_v=2^{r_v}$.
Color an arrival using the state before its insertion. Include the edge
in the physical graph, regardless of its palette, and restore
\[
 L_v=\sum_{uv\text{ present}}\min(w_u,w_v)\le 8\alpha w_v
\]
by rounds. At the start of a round list all violators, then increment each
listed rank once in a fixed order. Process the coloring updates below
after each individual increment. Stop when the list is empty. Histories
include the step after insertion and every intermediate rank state.

\begin{lemma}\label{lem:physical}
The update terminates. At every step $r_v\le R$ and $L_v\le Bw_v$.
\end{lemma}
\begin{proof}
Orient a partition of the full graph into at most $\alpha$ forests toward
roots. Each vertex is tail of at most $\alpha$ copies. Charging the minimum
weight of each present copy to its tail gives
$\sum_v L_v\le 2\alpha W$ for $W=\sum_v w_v$.
At any round boundary a vertex with $w_v>1$ had load greater than
$4\alpha w_v$ at the start of the round of its last doubling, using its current
weight on the right. Loads are nondecreasing. Thus
$W\le n+\sum_v L_v/(4\alpha)\le n+W/2$. Each nonempty round adds at least one
to $W$, proving termination and $W\le2n$ also between boundaries.

Right after an insertion $L_v/w_v\le8\alpha+1$. Over a round a listed
vertex's normalized load cannot increase from start to finish, since
its weight doubles and every summand at most doubles. An unlisted vertex
starts at most at $8\alpha$ and ends at most at $16\alpha$. The boundary bound is
therefore $16\alpha$, and during a round it can at most double.
\end{proof}

For a vertex $x$, define the following sets of \emph{physical copies}.
A copy qualifies if present at some step satisfying the stated condition.
A prefix history uses only steps up to the current time. Full histories
are deterministic for a fixed input.
\[
 A_i(x)=\{xz:r_x\le i\le r_z\},\qquad
 N_d(x)=\{xz:r_z\ge r_x-d\}\quad (d\ge0).
\]
At the last step with $r_x\le i$, all copies qualifying for $A_i(x)$
are present and each contributes $w_x$ to $L_x$. For $N_d(x)$ use the
last step of each attained rank of $x$, where copies qualifying during
that rank contribute at least $2^{-d}w_x$ each. Consequently
\begin{equation}\label{eq:rank}
 |A_i(x)|\le B,\qquad |N_d(x)|\le B2^d(R+1).
\end{equation}
In particular at most $B(R+1)/d$ copies arrive with $r_z\ge r_x+d$ for
$d\ge1$, by counting at least $d$ indices in the $A_i(x)$ per copy.

Write $b_x=\lfloor r_x/D\rfloor$ for the block of $x$. Blocks run from
zero to at most $k^2-1$. Define two further histories
\[
 H_i(x)=\{xz:b_x\le i<b_z\},\qquad
 C_i(x)=\{xz:b_x=i\le b_z\}.
\]
Here too the condition is existential over steps when the copy is present.
Then
\begin{equation}\label{eq:block}
 |H_i(x)|\le B,\qquad |C_i(x)|\le BM.
\end{equation}
Indeed $H_i(x)\subseteq A_{(i+1)D-1}(x)$ for any nonempty $H_i(x)$.
At the last step of block $i$ at $x$, all copies in $C_i(x)$ contribute
at least $w_x/M$ each.

\subsection{Free endpoints and overlapping color tests}

\paragraph{Forest invariant.}
Each edge of a color occupies one endpoint (its tail) or reserves both.
Each vertex is occupied at most once in that color. A free vertex is
unoccupied. Insert only between two free vertices. In any connected
component with $v$ vertices, at least $v-1$ vertices are occupied,
one per edge at a minimum. Thus the two endpoints are in different
components. Induction proves acyclicity, including for parallel copies,
provided all changes of occupancy respect the rule. Directions and
reservations are bookkeeping only. No edge changes color.

\begin{lemma}[Matching colors]\label{lem:prob}
Suppose that at each arrival each specified color of a collection of
palettes has conditional probability at most $2/p$ given the complete
past. A fixed list of $U$ pairs of distinct physical copies gives tests
that both copies have the same color in the collection. If successful
tests together involve at least $2m$ distinct copies, the probability
of this event is at most
\[
 \binom{U}{m}(2/p)^m\le \left(\frac{2\mathrm e U}{mp}\right)^m .
\]
\end{lemma}
\begin{proof}
Use the copies as vertices and successful tests as edges. In each
nontrivial component on $v$ vertices a spanning tree has $v-1\ge v/2$
edges, so some $m$ tests form a forest. Fix any such candidate forest
before exposing colors. In each component the first copy to arrive must
use the collection. Its color then prescribes the colors of all later
copies in the component, whether adjacent to it or not. There are exactly
$m$ prescribed arrivals. Successive conditioning bounds their joint
success by $(2/p)^m$. Take a union bound over fixed subsets of tests and use
$m!\ge(m/\mathrm e)^m$, which follows by integrating $\ln x$ from
$1$ to $m$. If $U<m$ the event is impossible.
\end{proof}

\subsection{Primary colors and two-edge witnesses}\label{sec:primary}

Use separate palettes for insertions in equal and unequal blocks.
Each has $p$ colors. An edge with a tail is either movable or permanently
frozen. A movable edge $x\to z$ satisfies $b_x\le b_z$ between updates.
A reservation occupies both endpoints in the same block.

\paragraph{Updates.}
Algorithm~\ref{alg:restore} gives the order of all rank updates.
Only a block change can move a primary mark. A reservation releases
the endpoint that advances, and a movable edge reverses only if its
tail overtakes its head and the head is free.
\begin{algbox}{alg:restore}{Restoring ranks after an insertion into $H$}
\AlgState{Ranks $r_v$, weights $w_v = 2^{r_v}$, loads $L_v$, blocks $b_v = \lfloor r_v/D\rfloor$, persistent flags $\exc, \heavy, \bad$, and pending secondary tests.}
\AlgHeader{Invariant}{On insertion and after each increment, extend prefix histories; updating $\heavy$ adds every $v$ having $\ge \alpha\lceil\sqrt{k}\rceil$ copies in $N_k(v)$ whose other endpoint is in $\exc$.}
\AlgRuleSep
\AlgLine{\kw{while} $T \gets \{v : L_v > 8\alpha w_v\}$ is nonempty \kw{do}}
\begin{algblock}
  \AlgLine{\kw{for each} $x \in T$ in fixed order \kw{do}}
  \begin{algblock}
    \AlgLine{$r_x \gets r_x + 1$; extend histories}
    \AlgLine{\kw{if} $b_x$ increased \kw{then} \AlgComment{update primary marks at $x$}}
    \begin{algblock}
      \AlgLine{\kw{for each} primary reservation on $xz$ \kw{do} release $x$ and make $z \to x$ movable}
      \AlgLine{\kw{for each} movable $x \to z$ with $b_x > b_z$ \kw{do}}
      \begin{algblock}
        \AlgLine{\kw{if} $z$ is free in that color \kw{then} reverse to $z \to x$ and move the mark to $z$}
        \AlgLine{\kw{else} freeze $x \to z$ permanently with its mark at $x$}
      \end{algblock}
    \end{algblock}
    \AlgLine{\kw{if} $x$ has reached $p/8$ frozen tails \kw{then} add $x$ to $\exc$; update $\heavy$}
    \AlgLine{\kw{for each} pending secondary test $uv$ with provisional mark at $u$ and $r_u \ge r_v$ (fixed order) \kw{do}}
    \begin{algblock}
      \AlgLine{retire the test}
      \AlgLine{\kw{if} $v \in \exc \cup \heavy$ \kw{then} make the mark at $u$ permanent}
      \AlgLine{\kw{else if} $v$ is free in that color \kw{then} move the mark to $v$ permanently}
      \AlgLine{\kw{else} make the mark at $u$ permanent; increment $u$'s failure count (add $u$ to $\bad$ at $p/8$)}
    \end{algblock}
  \end{algblock}
\end{algblock}
\end{algbox}

These operations preserve the occupancy rule. In particular, at the
start of \emph{every} movable direction its head is free and in a
strictly higher block. A later tie leaves the direction unchanged.
Only one vertex moves at a time. An incoming movable edge at $x$ cannot
violate the block order when $x$ moves up.

\paragraph{Choosing the primary color.}
Flag $x$ as exceptional, permanently, once it is the tail of $p/8$
frozen primary edges across the two palettes. Write $\exc$ for the
current exceptional set. An arrival touching $\exc$ goes to
Section~\ref{sec:backup}. Otherwise use the appropriate primary palette and
require both endpoints free. For an equal-block insertion in block $j$,
at \emph{each} endpoint $v$ also exclude the colors on all copies in
the prefix history
\begin{equation}\label{eq:memory}
 \bigcup_{i=\max(0,j-M)}^j C_i(v).
\end{equation}
Use a fresh uniform choice from the remaining colors.

At either endpoint fewer than $p/8$ colors are frozen. Every reservation
or movable tail there is represented in the current block's $C_j$.
Even including \eqref{eq:memory}, at most $p/8+(M+1)BM$ colors are
excluded per endpoint, since the history includes the current block.
As $M^2\le\sqrt k$, at least $p/2$ choices remain. A request routed
elsewhere has zero probability of receiving any primary color.

\begin{lemma}[Two-edge witnesses]\label{lem:witness}
For each $x$ there is a list, determined by the physical stream, of at
most $2B^2 k^2$ pairs $(xz,zy)$ of distinct copies. Every freeze at
$x$ has a successful test on this list, with the frozen edge first.
\end{lemma}
\begin{proof}
Suppose $e=xz$ freezes as $x$ goes from block $j$ to $j+1$.
Then $b_z=j$. Start the analysis at the beginning of the last movable
direction $x\to z$. At that step $b_x<b_z$ and $z$ was free. Until
the failed reversal $b_x\le b_z$. Consider what occupies $z$ in this
color at the failure.

\paragraph{A tail at $z$.}
Let $f=zy$ be the edge directed out of $z$, including the possibility
that it is frozen. The current direction $z\to y$ began after the
start of $x\to z$, when $z$ was in some block $i$ strictly below $y$.
Hence $f\in H_i(z)$. Also $e\in H_{i-1}(x)$. Indeed if $z$ was already
in block $i$ at the start of $x\to z$, use that start. Otherwise use
the step when $z$ entered $i$. Immediately before this increment $x$
was at most in $i-1$ and did not move at the increment. In either case
$i\ge1$. List all pairs from $H_{i-1}(x)$ followed by $H_i(z)$ for all
$i$. This uses at most $B^2k^2$ entries by \eqref{eq:block}. The
argument uses the start of the blocking direction even if it froze
much earlier than the failure under consideration.

\paragraph{A reservation at $z$.}
Let $f=zy$ be the reserving edge. It was inserted in block $j$ after
the start of $x\to z$, since $z$ was free then and a reservation lasts
only until the first separation. In particular $e$ was present at
that insertion. Both edges use the equal-block palette. At the original
insertion of $e$ the two endpoints were in a common block $b$, so
$e\in C_b(z)$ already then. The filter \eqref{eq:memory} at insertion
of $f$ implies $b<j-M$, and $e$ had no record in $C_i(z)$ for
$j-M\le i<j$. These lower blocks of $z$ were complete by then.
Immediately before the failed reversal both endpoints are in $j$,
so $e\in C_j(z)$ in the full history. The first record in $C_j(z)$
must arise after $f$ was colored.
This distinction between the prefix and full histories gives
\begin{equation}\label{eq:gap}
 j>M,\qquad e\in C_j(z),\qquad
 e\notin\bigcup_{i=j-M}^{j-1} C_i(z),\qquad
 e\in\bigcap_{i=j-M}^{j-1} H_{i-1}(x).
\end{equation}
For the last assertion, $e$ was present throughout each of those
blocks $i$ at $z$. Absence from $C_i(z)$ means $x$ was strictly below
$i$ there.

List every $(e,j)$ satisfying \eqref{eq:gap}, using full physical
histories. For one fixed $e$, two such $j$'s differ by more than $M$,
by the presence and absence conditions on $C_i(z)$. Thus their
intervals of $M$ indices charged to the $H_{i-1}(x)$ are disjoint.
Counting incidences of copies with indices gives at most
$\sum_i |H_i(x)|/M\le Bk^2/M$ choices of $(e,j)$. For each choice
list all $f\ne e$ in $C_j(z)$, at most $BM$ choices. This costs at
most another $B^2k^2$ pairs.
\end{proof}

\paragraph{Example of a reservation conflict.}
Take $D=1$, so $M=2$. Consider the block history of an edge $e=xz$
inserted at $(b_x,b_z)=(0,0)$. Suppose $z$ advances to block three
while $x$ stays in zero. Then $e$ becomes movable toward $z$, and
the only record of $e$ in the histories $C_i(z)$ is in $C_0(z)$.
A new edge $zy$ with $b_y=3$ can reserve the same color, since the
filter at $z$ examines only blocks one through three. If $x$ catches
up and passes $z$ while this reservation persists, the new record in
$C_3(z)$ is too late to prevent the conflict. The two missing records
in blocks one and two certify the charges to $H_0(x)$ and $H_1(x)$.

\begin{lemma}[Joint primary exceptions]\label{lem:primary}
For any fixed set $S$ of $s\ge1$ vertices, writing a subscript $\infty$
for the final value of a monotone set,
\[
 \Prb(S\subseteq\exc_\infty)\le 2^{-2048\alpha ks}.
\]
\end{lemma}
\begin{proof}
There are $sp/8$ freezes on the event, counting only the first $p/8$
at each vertex. Even allowing two endpoints per first copy gives at
least $sp/16$ distinct copies. Apply Lemma~\ref{lem:prob} with
$m=sp/32$ and $U\le2sB^2k^2$ from Lemma~\ref{lem:witness}. The base is at
most $128\mathrm e B^2 k^2/p^2<1/2$ and $m=2048\alpha ks$.
\end{proof}

\section{Transfers and the final rank shift}\label{sec:backup}

We now describe how to handle all requests touching $\exc$. The primary
bound alone would pay for neighborhoods of radius $k$, while the
final assignment will need radius $kD$. We first identify vertices
with too many exceptional neighbors at the smaller radius.
\subsection{Counting exceptional neighbors}
Set
\[
 t=\lceil\sqrt k\rceil,\qquad h=k,\qquad L=kD .
\]
A vertex $v$ becomes \emph{heavy} when at least $\alpha t$ copies in its
prefix $N_h(v)$ have their other endpoint currently in $\exc$. The
neighborhood test is historical. It counts a neighbor that becomes
exceptional after the copy qualified. Write $\heavy$ for the heavy
vertices. Both $\exc$ and $\heavy$ depend only on primary randomness
and the input.

\begin{lemma}[Heavy vertices]\label{lem:heavy}
For a fixed $S$ of size $s\ge1$,
$\Prb(S\subseteq\heavy_\infty)\le 2^{-256\alpha kst}$.
\end{lemma}
\begin{proof}
If all vertices of $S$ become heavy, take $\alpha t$ qualifying copies per
vertex and let $T$ be their exceptional neighbors. At least $s\alpha t/2$
distinct copies lie in $S\cup T$, which spans at most $\alpha(s+|T|)$
copies by the forest partition. Hence $|T|\ge s(t/2-1)\ge st/4$.
All these neighbors belong to a fixed universe of size at most
$sB2^k(R+1)$ by \eqref{eq:rank}. Take $l=\lceil st/4\rceil$.
A union bound using Lemma~\ref{lem:primary} costs at most
\[
 \left(\frac{\mathrm e s B2^k(R+1)}{l}\,2^{-2048\alpha k}\right)^l
 \le 2^{-1024\alpha kl}.
\]
Indeed $\log_2 B\le5+\alpha$, $\log_2(R+1)\le3\log_2 k$, and $l\ge s$.
This counts copies for the density argument and distinct vertices
for the probability bound.
\end{proof}

\subsection{Assignments and transfers}\label{sec:transfers}

A further flag set $\bad$ will record vertices with many failed
transfers. Put $\specialset=\heavy\cup\bad$. Requests touching
$\exc$ and also touching $\specialset$ go directly to the final
palette in Section~\ref{sec:final}. The other requests touching $\exc$ use
the secondary palette. Choose uniformly with independent fresh coins
among colors free at both endpoints if there are at least $p/2$.
Otherwise use the fallback without creating a secondary mark.
Each secondary copy occupies just its tail. There are three cases.
\begin{enumerate}
\item With both endpoints exceptional, mark the endpoint of smaller
rank permanently, breaking ties by identifier.
\item With just $x$ exceptional and other endpoint $z$ satisfying
$r_z<r_x+h$, mark $z$ permanently.
\item With just $x$ exceptional and $r_z\ge r_x+h$, mark $x$
provisionally. Test this copy once, at the first later rank step
with $r_x\ge r_z$, if there is one.
\end{enumerate}
At the test, if $z\in\exc\cup\heavy$, keep the mark permanently at
$x$ without counting a failure. Otherwise, if $z$ is free in this
color, transfer the mark permanently from $x$ to $z$. If $z$ is
occupied, keep the mark permanently at $x$ and count one \emph{failure}
at $x$. Include $x$ in $\bad$ forever on its $p/8$-th counted failure.
In particular $\bad\subseteq\exc$.

At each rank step update primary colors and $\exc$, then $\heavy$,
then process all tests due in a fixed order, updating $\bad$. At
insertions update the physical histories and $\heavy$ after coloring.
Process tests even for old copies whose tails have since joined
$\specialset$. These rules maintain the occupancy invariant. In
particular a transferred mark never moves again.

\begin{lemma}[Transfer failures]\label{lem:secondary}
For each fixed $S$ of size $s\ge1$,
$\Prb(S\subseteq\bad_\infty)\le 2^{-512\alpha ks\log_2 k}$.
\end{lemma}
\begin{proof}
Condition on the entire primary trajectory. This is legitimate because
the physical ranks and primary choices ignore all secondary decisions
and the two random tapes are independent. The secondary law still has
the $2/p$ conditional bound, including when a request is skipped or
sent to fallback. We do not condition on any future secondary flags.

For each $x$ list all physical copies $xz$ arriving with $r_z\ge r_x+h$.
There are at most $B(R+1)/h\le BkD$. The possible test time for each
is fixed. Omit it if its endpoint ranks never meet or if
$z\in\exc\cup\heavy$ at that potential test time. Keep all other
candidates, even if a secondary decision could prevent an actual test.
If a failure is counted, the blocking mark at $z$ must have come
from case 2 or a successful transfer. Indeed $z$ has never been
exceptional. In both cases the other endpoint was exceptional and
the blocking copy qualified for $N_h(z)$ by the time it marked $z$.
This holds also for transfers earlier in the same step. Thus the list
of possible second copies at this test consists of fewer than $\alpha t$
copies, determined by the primary trajectory. Exclude the tested copy
itself. A counted failure implies equality of the two secondary colors.

Apply Lemma~\ref{lem:prob} with $U\le sBkD\,\alpha t$ and $m=sp/32$.
The $sp/8$ failures needed on $S$ use distinct tested copies since
each is tested once. The base of the bound is at most
\[
 \frac{64\mathrm e BkD\,\alpha t}{p^2}
 \le k^{-1/4},
\]
using $D\le k^{1/4}$ and $t\le2\sqrt k$. This proves the bound
conditionally since $m=2048\alpha ks$, hence also unconditionally.
\end{proof}

\subsection{The final shift and cost}\label{sec:final}

For a final request, compare endpoints using scores
$r_v+L\ind_{\{v\in\specialset\}}$ and break ties by identifier.
Take the lower endpoint as tail. Pick the first color free at both
endpoints in the final palette and mark its tail permanently. If there
is none, use fallback. For every fallback request, use a separate
palette with permanent marks, always choosing a free color at both
endpoints and taking the lower \emph{unshifted} rank as tail, with
the same tie rule. At any vertex there are at most $B(R+1)$ fallback
tails, since each copy belongs to $A_i$ there for its tail rank $i$
at arrival. Thus $2B(R+1)+1$ fallback colors always suffice.

\begin{lemma}[Neighborhoods for the final shift]\label{lem:good}
With probability at least $1-n^{-2}$, for every vertex $x$ fewer
than $k$ distinct vertices in $\specialset_\infty$ are neighbors of
$x$ via copies in $N_L(x)$.
\end{lemma}
\begin{proof}
For fixed $S$ of size $s$, if $S\subseteq\specialset_\infty$ then
at least $\lceil s/2\rceil$ members are in one of $\heavy_\infty$
and $\bad_\infty$. By Lemmas~\ref{lem:heavy} and~\ref{lem:secondary} and
$t\ge\log_2 k$ for $k\ge16$,
\[
 \Prb(S\subseteq\specialset_\infty)
 \le 2^{s+1} 2^{-128\alpha ks\log_2 k}
 \le 2^{-100\alpha ks\log_2 k}.
\]
No independence between the two events is needed.
The failure probability in the lemma is at most
\[
 n\big(B2^L(R+1)\big)^k 2^{-100\alpha k^2\log_2 k}\le n^{-2}.
\]
Here $\log_2(B2^L(R+1))\le5+\alpha+kD+3\log_2 k\le4\alpha k\log_2 k$
and $\log_2 n\le k^2D\le k^2\log_2 k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} with known budgets]
Work on the event in Lemma~\ref{lem:good}. Each pair of vertices supports
at most $\alpha$ copies, since each forest takes at most one. We first bound
the total number of final requests for which a fixed vertex $x$ is tail.
If the other endpoint $z$ is ever in $\specialset$, then at arrival
$r_z\ge r_x-L$, so there are at most $\alpha k$ such copies. Otherwise
$x\in\specialset$ at arrival and $r_z\ge r_x+L$. There are at most
$B(R+1)/L\le Bk$ such copies. The two endpoints exclude at most
$2(\alpha k+Bk)<p$ colors, so final requests never need fallback.

Next consider any vertex $x\notin\specialset$ just before a secondary
request. Its secondary marks fall into the following groups.
\begin{itemize}
\item Fewer than $\alpha t$ marks are on copies in the prefix $N_h(x)$ with
currently exceptional other endpoint, since $x$ is not heavy. This
covers both kinds of direct permanent marks, transfers received at $x$,
and tests abandoned because the other endpoint became exceptional.
For the last case the copy already qualified at its long arrival.
\item At most $B$ provisional marks await a test, since each still
points to a strictly higher rank by the first-test rule.
\item Fewer than $p/8$ marks arose from counted failures since
$x\notin\bad$.
\item At most $\alpha k$ marks were kept because a tested neighbor was
heavy. Such a neighbor belongs to $\specialset_\infty$ and the long
arrival already put the copy in $N_L(x)$.
\end{itemize}
These bounds may overlap, which only increases their sum. At the two
endpoints together fewer than $2(\alpha t+B+p/8+\alpha k)<p/2$ colors are excluded.
Thus the secondary palette never invokes fallback either.

The probability estimates were proved with the fallback rules in force,
before imposing the good event. The expected cost is at most
$4p+n^{-2}(2B(R+1)+1)=O(\alpha k)$, and the deterministic cost at most
$4p+2B(R+1)+1=O(\alpha\log_2(2n))$. The occupancy argument applies separately
in every palette on every run.
\end{proof}

\subsection{Removing the advance budgets}
\begin{proof}[Completion of Theorem~\ref{thm:main}]
Algorithm~\ref{alg:online} can compute prefix arboricity by enumerating
forest partitions, since we allow arbitrary computation. For a prefix
on $m$ vertices assigned to the phase $(g,K)$,
\[
 \lceil\log_2(2m)\rceil+1\le K^2\lfloor(\log_2 K)/4\rfloor.
\]
Thus $m$ fits the phase budget, and substituting that budget in the
definition of $k$ gives $k\le K$. The phase graph is a subgraph of
the prefix, so its arboricity is at most $g$. The phase boundaries
depend only on the input, hence each phase is fixed independently of
its coins. Its expected cost is $O(gK)$ and
its deterministic cost $O(gK^2\log_2 K)$. Both expressions grow at least
geometrically at restarts, and their final values are $O(\alpha f(n))$ and
$O(\alpha\log_2(2n))$, respectively. The initial
rule uses one color on every nonempty forest and none on the empty stream.
\end{proof}

\section{A lower bound from retained stars}
\label{sec:lower}

We first show how one random pair per coordinate forces many colors at
arboricity two. We then vary the number of centers and the number of
surviving spokes to obtain Theorem~\ref{thm:lower}. All distributions
below are sampled independently of the algorithm's private tape.

\subsection{One hidden pair per coordinate}
\label{subsec:retained-stars}

Take integers $b\ge4$ and $d\ge2$. The initial terminals are the words
in $[b]^d$, where $[b]=\{1,\ldots,b\}$. Independently choose uniform
two-element sets $P_1,\ldots,P_d\subseteq[b]$. Phase $j$ starts with
\[
 V_{j-1}=P_1\times\cdots\times P_{j-1}\times[b]^{d-j+1}.
\]
A line in direction $j$ consists of the $b$ words obtained by fixing all
other coordinates. Present one fresh star center per such line, joining
it to all $b$ words on the line. Retain the terminals with coordinate $j$
in $P_j$ for the next phase. The same pair is used on every line in this
phase. Set $V_d=P_1\times\cdots\times P_d$.

Use lexicographic order for lines, increasing order for spokes and fixed
center names indexed by phase and ordinal in that phase. Through the
last edge of phase $j$, the stream depends only on $P_1,\ldots,P_{j-1}$.
The number of centers in phase $j$ is $2^{j-1}b^{d-j}$, so the vertex and
edge counts are fixed, with
\[
  N=b^d+\sum_{j=1}^d 2^{j-1}b^{d-j}
     \le b^d\left(1+\frac{1}{b-2}\right)\le2b^d .
\]

Delete the terminals discarded in phase one, then that phase's centers,
and continue in phase order. A discarded terminal has just one remaining
neighbor, and a center has two. Delete the final terminals last. Assign
different colors to edges from each vertex to its later neighbors. A
monochromatic cycle is impossible because its earliest vertex would have
two edges of the same color to later neighbors. Thus two forests suffice.
Varying two retained coordinates and fixing the rest gives a subdivided
square, so the arboricity is exactly two. Every graph is simple and
bipartite with terminals on one side and centers on the other.

\begin{lemma}[One center per line]\label{lem:one-center}
With $d=b^2$, every randomized algorithm uses at least $b/2$ colors in
expectation over the distribution and its private tape.
\end{lemma}
\begin{proof}
Write $C_j$ for the cost through phase $j$, $C$ for the final cost and
$K=\Exp[C]$. Condition on the history through phase $j$ and all pairs
except $P_j$. The still uniform $P_j$ determines the two surviving
spokes on each of the $2^{d-1}$ lines whose other coordinates survive
to $V_d$. For a given such line, write $m_c$ for the number of spokes of
color $c$ among the $b$ spokes, including zeros for unused colors among
the $C_j$ names. The conditional probability that both retained spokes
agree is
\[
  \frac{\sum_c m_c^2-b}{b(b-1)}
  \ge \frac{b/C_j-1}{b-1}
\]
by Cauchy--Schwarz. Since $C_j\le C$, taking expectations and applying
Jensen's inequality gives at least $2^{d-1}(b/K-1)/(b-1)$ expected
agreements in this phase. We used linearity across lines, with no
independence assumption and no conditioning on the final cost.

For each agreement insert a virtual edge of its color between the two
final terminals. Distinct virtual edges use distinct physical centers.
A monochromatic cycle would expand to a cycle of the same color in the
original graph. Each color therefore contributes at most $2^d-1$ edges.
Summing over phases and taking expectations gives
\begin{equation}\label{eq:pairlower}
  K(2^d-1)\ge d\,2^{d-1}\frac{b/K-1}{b-1}.
\end{equation}
If $K\le b/2$, this implies $K\ge b^2/(2(b-1))>b/2$, a contradiction.
\end{proof}

With $b=2k$ this gives at least $k$ expected colors on at most
$2(2k)^{4k^2}$ vertices. Alternatively choose
$b=\lfloor\sqrt{\log n/\log\log n}\rfloor$ for sufficiently large $n$.
Then $b^2\log b\le(\log n)/2$, so isolated vertices pad the construction
to exactly $n$ vertices. Averaging over the input gives a fixed stream
of expected cost at least $b/2$ for the chosen algorithm.

\paragraph{Independent choices in a recursive construction.}
The same inequality~\eqref{eq:pairlower} also holds if we start with
single-terminal blocks and combine $b$ disjoint blocks of height $j-1$
into one of height $j$. Present the children in order. For each of their
$2^{j-1}$ terminal positions add a center joined to the corresponding
terminal of every child. Keep the concatenated lists of a uniform pair
of children, sampled independently at every block. The same elimination
argument applies from the bottom up. At height two, two children each
supply a path between the two parent centers, giving a cycle. A star at
height $j$ survives to the root with probability $(2/b)^{d-j}$ independently
of its collision, since survival depends only on the hidden ancestor
pairs. Multiplying by the $b^{d-j}2^{j-1}$ stars at that height again
gives $2^{d-1}$ expected surviving stars. Their collision bound and the
virtual forest count are unchanged.

\subsection{Several centers and surviving spokes}

For the sharper constant choose $a\ge2$, $b\ge2a$ and $b>(a-1)^2$.
In the coordinate construction now take each $P_j$ to be an independent
uniform $a$-subset and present $a$ fresh centers on each line, each
adjacent to all $b$ terminals. Thus each line gives a copy of $K_{a,b}$.
The counts remain fixed. There are $a^j b^{d-j}$ centers in phase $j$
and $b$ spokes per center, so the vertex count satisfies
\[
  N=b^d\left(1+\sum_{j=1}^d(a/b)^j\right)\le2b^d.
\]
In the same deletion order, a discarded terminal and a center each have
$a$ later neighbors. Hence $a$ forests suffice. A single $K_{a,b}$ has
$ab>(a-1)(a+b-1)$ edges, forcing arboricity at least $a$.

For each center on a line whose other coordinates survive, consider only
its $a$ spokes to final terminals. A \emph{repeat} is a spoke whose color
has appeared earlier in a uniform ordering of these spokes, chosen for
analysis. The number of repeats equals $a$ minus the number of distinct
colors used on the retained spokes, independent of their ordering.

\begin{lemma}[Repeats in a sample]\label{lem:repeats}
Suppose a star has $b$ spokes using at most $Q$ color names. For a
uniform ordered sample of $a$ distinct spokes, the probability that
position $i+1$ is a repeat, $1\le i<a$, is at least
\[
  g_i(Q)=\frac{i(b-Q)}{(b-1)Q+i(b-Q)}.
\]
Each $g_i$ is decreasing and convex on the positive reals.
\end{lemma}
\begin{proof}
Let $m_c$ be the color counts, padded by zeros to $Q$ names.
Conditional on color $c$ at position $i+1$ with $m_c>0$, the preceding
$i$ spokes are sampled without replacement from $b-1$ spokes including
$m_c-1$ of that color. The chance of missing all of them is at most
\[
  \left(1-\frac{m_c-1}{b-1}\right)^i
  \le\frac{1}{1+i(m_c-1)/(b-1)}.
\]
Each successive miss probability is at most the initial one.
The second bound uses $1-x\le e^{-x}$ and
$e^{ix}\ge1+ix$ for real $x\ge0$ and integer $i\ge1$.
Averaging over $c$ gives repeat probability at least
\[
  \frac{i}{b}\sum_c f(m_c),\qquad
  f(z)=\frac{z(z-1)}{b-1+i(z-1)} .
\]
With $u=b-1-i>0$ we have $f''(z)=2u(b-1)/(u+iz)^3\ge0$ for $z\ge0$.
Jensen's inequality gives $(iQ/b)f(b/Q)=g_i(Q)$ as a lower bound.
Finally $g_i(x)=ib(b-1)/(u(ib+ux))-i/u$, which proves both claims.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
We contract spokes to bound the number of repeats from above.
We then choose $b$ large enough that a policy with few colors must
produce many repeats at every phase in expectation.

Put $M=a^d=|V_d|$ and again let $K=\Exp[C]$. Condition on the history
through phase $j$ and all coordinate sets except $P_j$. The other sets
specify $a^{d-1}$ relevant lines and hence exactly $M$ relevant centers.
At each of these centers the sample is uniform. Lemma~\ref{lem:repeats}
with $Q=C_j$ applies even though the sets of retained positions agree
across all centers. Taking expectations, convexity and monotonicity give
$\Exp[g_i(C_j)]\ge g_i(\Exp[C_j])\ge g_i(K)$.

For each color separately, keep its retained spokes at all relevant centers.
Contract one such spoke at every center with at least one spoke of this
color. These contractions identify no two final terminals, since each
center contracts onto just one terminal. A forest remains a forest under
these contractions and each other spoke contributes one virtual edge.
Consequently each color accounts for at most $M-1$ repeats across all
phases. By linearity,
\[
 K(1-1/M)\ge d\sum_{i=1}^{a-1}g_i(K).
\]
When $K<b$, bounding all denominators by the largest one gives
\begin{equation}\label{eq:manylower}
 K\big((b-1)K+(a-1)(b-K)\big)
       \ge d\binom a2(b-K).
\end{equation}

Now take
\[
 b=\left\lceil a\sqrt{\log n}\right\rceil,\qquad
 d=\left\lfloor\frac{\log(n/2)}{\log b}\right\rfloor,\qquad
 L=\sqrt{d\binom a2}.
\]
For either choice of $a$ in the theorem, $b\ge2a$ and $b>(a-1)^2$
eventually. We have $N\le2b^d\le n$ and
$d\sim2\log n/\log\log n$ since $\log a=o(\log\log n)$.
Pad with isolated vertices before the stream starts.

If $K\ge L$ the desired bound follows. Otherwise $K/b\le L/b=o(1)$,
so~\eqref{eq:manylower} yields $K(K+a)\ge(1-o(1))L^2$.
Since $a/L=o(1)$, we have $K\ge(1-o(1))L$ in either case. All streams
in the support have the same vertex count, edge count and optimum.
For the given algorithm some fixed stream therefore has expected cost
at least $K$ over its private randomness. Dividing by $a$ and substituting
the value of $d$ proves the theorem.
\end{proof}

\section{Deterministic coloring against adaptive adversaries}\label{sec:adaptive}

In this section the adversary sees the color of each edge before it
chooses the next edge. All graphs produced along a branch must obey
the input promises. The occupancy proof and the worst-case cost bound
of Theorem~\ref{thm:main} still apply on each branch. The probabilistic
proof cannot fix the witness lists before exposing colors, since a
choice of color can determine which edge comes next.

\subsection{A finite game and an explicit adversary}

\begin{lemma}[Perfect information]\label{lem:game}
Fix $n,\alpha$ and a nonempty family of allowed ordered graphs on
$[n]$ of arboricity exactly $\alpha$. There is a number $V$ such that
a deterministic algorithm uses at most $V$ colors on every member and
a deterministic adaptive adversary forces at least $V$ on every play
against any valid algorithm.
\end{lemma}
\begin{proof}
At each input prefix allow as next moves precisely those edges extending
to a member of the family. Allow stopping if the prefix is itself a
member. An algorithm may use any legal old color or a fresh color.
Number colors in order of first use, which preserves legality and cost.
Even an algorithm that uses the original names as private memory
makes one of these normalized moves at each step.

The tree is finite since there are at most $\alpha(n-1)$ arrivals.
Assign a stop leaf its number of colors. At an adversary node take the
maximum of the child values and at an algorithm node the minimum.
From the root value $V$, an adversary taking a maximizing child can
only see the value stay the same or increase, whatever the algorithm
does. Conversely, an algorithm taking a minimizing child ensures that
the value never increases. Neither strategy requires private information.
\end{proof}

A deterministic algorithm faces the same worst-case cost on fixed
streams as under adaptive play, since an adversary can simulate its
decisions in advance. Lemma~\ref{lem:game} therefore gives
$\adapt(n)=\detcr(n)$. It also applies when the exact number of edges
is part of the promise. The next argument constructs the adversary
directly, without searching this tree.

\begin{lemma}[Choosing survivors after observing the colors]
\label{lem:adaptive-stars}
In the several-center construction of Section~\ref{sec:lower}, there
is an adaptive choice of the sets $P_j$ that forces, on every play,
\[
 C(1-a^{-d})\ \ge\ d\sum_{i=1}^{a-1}g_i(C),
\]
with $g_i$ from Lemma~\ref{lem:repeats}.
\end{lemma}
\begin{proof}
After phase $j$ maintain a colored virtual graph on $V_j$. Retain all
old virtual edges with both endpoints still in $V_j$. For each new
center, group its surviving spokes by color. In each nonempty group,
join the first terminal in line order to every other terminal in the
group by a virtual edge of that color.
These are exactly the virtual edges obtained by the contractions in
Section~\ref{sec:lower}. For each color they form a forest, since each
center contracts to just one terminal and all centers are distinct.
Deleting previously discarded virtual edges preserves this property.
Write $\rho_j$ for the total number of virtual edges divided by
$|V_j|$, and $\rho_0=0$.

After seeing the colors of phase $j$, the adversary evaluates $\rho_j$
for every $a$-subset of $[b]$ and chooses a maximizer, breaking ties
lexicographically. To analyze this deterministic choice, average over
the candidate subsets. Each older edge joins words differing only at
a coordinate less than $j$. Its endpoints therefore survive together
with probability $a/b$. Since $|V_j|=(a/b)|V_{j-1}|$, the average
contribution of the old edges is exactly $\rho_{j-1}$.

There are $a|V_{j-1}|/b=|V_j|$ new centers. At each, the average
number of new edges is at least $\sum_{i=1}^{a-1}g_i(C_j)$ by
Lemma~\ref{lem:repeats}, since the selected terminals form a uniform
sample in this average. Thus the maximizing choice satisfies
\[
 \rho_j\ge \rho_{j-1}+\sum_{i=1}^{a-1}g_i(C_j)
       \ge \rho_{j-1}+\sum_{i=1}^{a-1}g_i(C).
\]
Only the analysis uses the final cost $C$. At the end
$\rho_d\le C(1-a^{-d})$ by the forest property. Summing proves the claim.
\end{proof}

Every choice leads to the same counts and the same elimination proof
of exact arboricity $a$. Substituting $C$ for $K$ from
\eqref{eq:manylower} onward proves the pathwise lower bound of
Theorem~\ref{thm:adaptive}. In contrast, sampling one branch of this
adaptive strategy in advance need not reproduce its decisions against
a randomized algorithm. Section~\ref{sec:lower} used a separate
averaging argument for that model.

\subsection{First-Fit and its sharp leading constant}\label{sec:ff}

First-Fit assigns each arrival the smallest positive index in which
it creates no cycle. Its guarantee uses only the realized graph and
therefore holds on every adaptive branch.

\begin{lemma}[First-Fit bound, cf.~{\cite[Theorem~1(a)]{FKT89}}]\label{lem:firstfit}
On any subsequence of a stream with vertex and arboricity ceilings
$n\ge2$ and $\alpha\ge1$, First-Fit uses at most $\alpha(\log n+2)$
colors. The ceilings can be real.
\end{lemma}
\begin{proof}
Let $m_j$ count edges assigned color $j$ and $R_j=\sum_{r\ge j}m_r$.
Every edge in a later color was rejected by color $j$, so its endpoints
are in the same final component of forest $j$. Summing~\eqref{eq:arboricity}
over those components gives $R_j\le\alpha m_j$, since a tree on $t$
vertices has $t-1$ edges. Thus $R_{j+1}\le(1-1/\alpha)R_j$ and
$R_1\le\alpha(n-1)$. After $\lceil\alpha\log n\rceil$ colors at most
$\alpha$ edges remain. The sum of these two bounds is at most
$\alpha(\log n+2)$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:adaptive}]
Lemma~\ref{lem:firstfit} proves the uniform upper bound. Fix an integer
$a=\alpha\ge2$ and write $\lambda=a/(a-1)$. The same recurrence yields
$R_{j+1}\le a(n-1)\lambda^{-j}$. Taking
$j=\lfloor\log_\lambda(a(n-1))\rfloor+1$ leaves fewer than one edge.
This gives the upper leading constant.

For the reverse inequality start with a single edge on $N_1=2$ vertices.
Given a stream on $N_{j-1}$ vertices on which First-Fit uses $j-1$
colors, select an old root $r$ and split the other old vertices into
$s=\lceil(N_{j-1}-1)/(a-1)\rceil$ nonempty groups of size at most
$a-1$. Add a fresh vertex per group, adjacent to its group and to $r$.
These edges form a spanning tree, since the fresh vertices attach
to the root and every other old vertex is a leaf. Present the tree
first, then the old stream. First-Fit puts the tree in color one.
All old edges are now blocked in that color and the old execution
shifts by one. Thus the new cost is exactly $j$. The graph is simple,
and putting the new vertices first in the elimination order certifies
at most $a$ later neighbors per vertex.

Writing $x_j=N_j-1$, we have
\[
 x_j=x_{j-1}+\left\lceil\frac{x_{j-1}}{a-1}\right\rceil,\qquad
 x_j+a-2\le\lambda(x_{j-1}+a-2).
\]
Consequently $N_j\le a\lambda^{j-1}$. Append a disjoint
$K_{a,a^2}$ to ensure exact arboricity $a$. It admits the same
later-neighbor bound, and its edge count exceeds $(a-1)(a+a^2-1)$.
For sufficiently large $n$ take
$j=1+\lfloor\log_\lambda((n-a-a^2)/a)\rfloor$ and pad with isolated
vertices. This forces at least $\log_\lambda n-O_a(1)$ colors on a
fixed simple stream, proving the stated leading constant.
\end{proof}

\subsection{Reusable adaptive reduction and advice-free composition toolkit}
\label{sec:adaptive-toolkit}

Nearly every adaptive upper bound in Parts~II--IV follows the same
two-step meta-recipe: (i)~analyze a randomized trial procedure against
an adaptive adversary with fixed vertex and arboricity ceilings $(n,a)$,
then derandomize it via finite-game minimax; and (ii)~lift the
fixed-ceiling deterministic policy to unknown $(n,\alpha)$ via geometric
or cutoff-padded restarts on disjoint palettes. We record both steps
once here as reusable black boxes.

\begin{proposition}[Trial-to-deterministic minimax reduction]
\label{prop:toolkit-minimax}
Fix integer ceilings $n\ge 2$ and $a\ge 1$, and let $\mathcal{F}_{n,a}$
be any nonempty prefix-closed family of valid adaptive streams on $[n]$
with arboricity at most $a$. Suppose there exists a randomized online
algorithm $\mathcal{R}$ that always outputs a valid forest partition and,
against every deterministic adaptive adversary constrained to
$\mathcal{F}_{n,a}$, uses at most $C$ colors with probability strictly
greater than $0$ (in particular, with failure probability strictly less
than $1$). Then there exists a deterministic online algorithm using at
most $C$ colors on every stream in $\mathcal{F}_{n,a}$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:game} applied to the finite game on $\mathcal{F}_{n,a}$
(whose proof applies identically to families of arboricity at most $a$,
with stop leaves allowed at every member of $\mathcal{F}_{n,a}$), the
minimax value $V$ is attained simultaneously by a deterministic algorithm
and a deterministic adaptive adversary $\mathcal{B}$ forcing at least $V$
colors on every play against every valid deterministic algorithm.
Conditioned on any realization of the private randomness of $\mathcal{R}$,
$\mathcal{R}$ behaves as a deterministic algorithm, so playing $\mathcal{B}$
against $\mathcal{R}$ forces at least $V$ colors with probability~$1$.
Since $\mathcal{R}$ uses at most $C$ colors with positive probability
against $\mathcal{B}$, we must have $V\le C$.
\end{proof}

\begin{algbox}{alg:restarts}{Advice-free geometric and cutoff-padded restarts}
\AlgInput{Fixed-ceiling deterministic algorithms $\{\mathcal{A}(N_i, 2^j) : 2^j \ge A_{\min}(N_i)\}$ on $N_i = 2^{4^i}$ ($i \ge 1$); nondecreasing cutoff $A_{\min}(N) \ge 1$ (take $A_{\min} \equiv 1$ for unpadded restarts).}
\AlgState{Revealed prefix $G_t$ with $n_t = |V(G_t)|$ and exact arboricity $\alpha_t$; current phase key $(i, a_{\mathrm{pad}})$ (initially $\bot$); disjoint per-phase palettes.}
\AlgRuleSep
\AlgLine{\kw{on arrival of} $e_t = uv$ \kw{do}}
\begin{algblock}
  \AlgLine{append $e_t$ to $G_t$; compute $n_t \gets |V(G_t)|$ and $\alpha_t \gets \operatorname{arb}(G_t)$}
  \AlgLine{\kw{if} $G_t$ is acyclic \kw{then} assign $e_t$ dedicated color~$0$ \kw{and return}}
  \AlgLine{$i' \gets \min\{i \ge 1 : N_i \ge n_t\}$}
  \AlgLine{$a'_{\mathrm{pad}} \gets \max\bigl\{\Pow(\alpha_t),\, \Pow(A_{\min}(N_{i'}))\bigr\}$ \AlgComment{equals $\Pow(\alpha_t)$ when $A_{\min} \equiv 1$}}
  \AlgLine{\kw{if} $(i', a'_{\mathrm{pad}}) \ne (i, a_{\mathrm{pad}})$ \kw{then} \AlgComment{open a fresh phase}}
  \begin{algblock}
    \AlgLine{$(i, a_{\mathrm{pad}}) \gets (i', a'_{\mathrm{pad}})$; allocate a fresh disjoint palette and initialize $\mathcal{A}(N_i, a_{\mathrm{pad}})$}
  \end{algblock}
  \AlgLine{color $e_t$ using the active instance $\mathcal{A}(N_i, a_{\mathrm{pad}})$ on the substream since this phase opened}
\end{algblock}
\end{algbox}

\begin{proposition}[Advice-free geometric and padded restarts]
\label{prop:toolkit-restarts}
Let $N_i=2^{4^i}$ for $i\ge 1$, and let $A_{\min}(N)\ge 1$ be a
nondecreasing threshold function. Suppose that for every pair $(N_i,2^j)$
with $2^j\ge A_{\min}(N_i)$ there is a deterministic online algorithm
$\mathcal{A}(N_i,2^j)$ using at most $C(N_i,2^j)$ colors on every
adaptive stream with at most $N_i$ active vertices and arboricity at
most $2^j$. Assume there is a constant $\gamma>1$ such that
$C(N_{i+1},a)\ge \gamma\,C(N_i,a)$ and $C(N_i,2a)\ge \gamma\,C(N_i,a)$
whenever both sides are defined.
\begin{enumerate}
\item \emph{Unpadded restarts ($A_{\min}\equiv 1$).} Assign one dedicated
  color to the acyclic prefix; upon the first cycle and whenever the
  current prefix vertex count exceeds $N_i$ or its exact arboricity
  exceeds $2^j$, start a fresh phase on disjoint palettes using
  $\mathcal{A}(N_i,2^j)$ for the minimal qualifying $(i,j)$. This
  advice-free deterministic policy (Algorithm~\ref{alg:restarts}) uses at most
  $1+\bigl(\frac{\gamma}{\gamma-1}\bigr)^2 C(N^*,2\alpha)$ colors on
  every nonempty adaptive stream with $n$ vertices and arboricity
  $\alpha$, where $N^*=\min\{N_i:N_i\ge n\}$.
\item \emph{Cutoff-padded restarts (general $A_{\min}$).} Running the
  same schedule with padded arboricity ceiling
  $a_{\mathrm{pad}}=\max\{\Pow(\alpha_t),\Pow(A_{\min}(N_i))\}$ and
  starting a fresh phase only when the pair $(i, a_{\mathrm{pad}})$
  changes (i.e., when the prefix vertex count exceeds $N_i$ or the
  prefix arboricity exceeds $a_{\mathrm{pad}}$) avoids sub-cutoff
  pollution and yields an advice-free deterministic policy whose total
  cost on every nonempty stream with $n$ vertices and arboricity
  $\alpha$ is at most
  $1+\bigl(\frac{\gamma}{\gamma-1}\bigr)^2 C(N^*,\max\{2\alpha,2A_{\min}(N^*)\})$.
  In particular, the cost is $O_\gamma(C(N^*,2\alpha))$ whenever
  $\alpha\ge A_{\min}(N^*)$ (or more generally whenever
  $A_{\min}(N^*)=O(\alpha)$ and $C(N^*,\cdot)$ grows at most
  polynomially).
\end{enumerate}
\end{proposition}
\begin{proof}
Each pair $(i,j)$ is entered at most once because both the prefix vertex
count and the prefix arboricity are nondecreasing. In the unpadded
regime, all realized pairs satisfy $N_i\le N^*$ and $2^j\le 2\alpha$
(with $\alpha\ge 1$), so the geometric-growth assumption bounds the sum
of phase budgets by
\[
  \sum_{i\le i^*}\sum_{j\le j^*} C(N_i,2^j)
  \le \sum_{r\ge 0}\sum_{s\ge 0} \gamma^{-r-s}\,C(N^*,2\alpha)
  = \left(\frac{\gamma}{\gamma-1}\right)^2 C(N^*,2\alpha),
\]
plus $1$ for the acyclic prefix. In the padded regime, every phase at
index $i\le i^*$ uses a distinct power of two
$a\in[\Pow(A_{\min}(N_i)),\max\{2\alpha,\Pow(A_{\min}(N^*))\}]$ and
each such $a$ is bounded by $\max\{2\alpha,2A_{\min}(N^*)\}$, so the
same double geometric sum yields the claimed bound.
\end{proof}

\noindent
Parts~II--IV instantiate
Propositions~\ref{prop:toolkit-minimax} and~\ref{prop:toolkit-restarts}
with their respective fixed-ceiling trial analyses and cost envelopes to
obtain advice-free deterministic algorithms uniformly across all regimes.

\clearpage
\part{Shared Adaptive Toolkit}
\begin{center}
\footnotesize
\begin{tabularx}{\linewidth}{@{}l >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{3.0cm}@{}}
\toprule
Sec. & Main results & Core role & Imports \\
\midrule
\ref{sec:adv-closure} & Lems.~\ref{lem:adv-moment}--\ref{lem:adv-standard-closure} &
  Weighted rank clock, exponential cuts, departures, Mode~I/II closure &
  \S\ref{sec:adaptive} \\
\ref{sec:adv-filters} & Thm.~\ref{thm:adv-psf}, Lems.~\ref{lem:adv-two-scale}, \ref{lem:adv-comp-info} &
  Posterior Star Filter, reverse cuts, decorated-root \& local info &
  \S\ref{sec:adaptive}, \S\ref{sec:adv-closure} \\
\ref{sec:adv-masks-queues} & Lems.~\ref{lem:adv-dircode}--\ref{lem:adv-critical-client} &
  Directed difference codes, masks, discovery, discounted queues &
  \S\S\ref{sec:adv-closure}--\ref{sec:adv-filters} \\
\ref{sec:adv-overlapping-cuts} & Thm.~\ref{thm:adv-ovl-cuts}, Cor.~\ref{cor:adv-cc-final} &
  Overlapping-cut common-class bounds &
  \S\S\ref{sec:adaptive}, \ref{sec:adv-closure}--\ref{sec:adv-masks-queues} \\
\bottomrule
\end{tabularx}
\end{center}
\phantomsection
\label{sec:ov-part2}

\noindent Part~II builds the reusable probabilistic and combinatorial toolkit underlying all adaptive upper bounds in Parts~III and~IV. Two recurring tasks drive its four sections. First, multiple concurrent systems must assign monotone vertex ranks while sharing one physical graph and never overflowing their rank budgets. Second, each online coloring filter must prevent an adaptive adversary from packing many chosen vertices into shared color trees, without paying a global $\binom{n}{s} \approx 2^{sX}$ union bound. Throughout Sections~\ref{sec:adv-closure}, \ref{sec:adv-masks-queues}, and~\ref{sec:adv-overlapping-cuts}, $\log_2$ and $\ln$ appear explicitly, whereas Section~\ref{sec:adv-filters} writes $\log$ for~$\ln$.

\paragraph{Weighted physical rank clock and volume closure (Section~\ref{sec:adv-closure}).}
All arriving edge copies permanently enter a single multigraph $E_{\mathrm{phys}}$ of arboricity at most~$a$, tracked by Algorithm~\ref{alg:adv-clock}. Each vertex~$v$ maintains a monotone integer rank $r_v \ge 0$, weight $w_v := 2^{r_v}$, and weighted load $\Lambda_v := \sum_{vz \in E_{\mathrm{phys}}} \min(w_v, w_z)$. Write $F := \sum_{v \in V} w_v$ for the total rank volume, and let $r_{\mathrm{cap}} \in \Z_{\ge 1} \cup \{\infty\}$ be the clock's rank cap (later fixed to $4X$).

After each arrival, cleanup executes unit-round snapshots. It collects every vertex $v$ with $r_v < r_{\mathrm{cap}}$ that either violates $\Lambda_v \le 16a w_v$ (a physical demand) or carries a pending non-physical demand from a coloring subsystem. Every vertex in the snapshot increments its rank by~$1$ in a fixed order, and cleanup repeats until no vertex qualifies. During one round, every weight either stays fixed or doubles. A vertex outside the snapshot starts with $\Lambda_v / w_v \le 16a$ and ends at most~$32a$, while a vertex inside the snapshot doubles its own weight and stays at most~$32a$ after the initial arrival bump. Hence $\Lambda_v / w_v \le 32a$ holds at round boundaries and $\Lambda_v / w_v \le 64a = A_{\mathrm{bd}}$ holds mid-round (Lemma~\ref{lem:adv-clock}). At the last instant with $r_v < b$, every permanent neighbor $z$ at rank at least~$b$ satisfies $w_v < w_z$ and contributes~$1$ to $\Lambda_v / w_v$. Thus at most $64a$ copies ever cross any threshold~$b$ while $v$ lies below~$b$.

Counting volume ties physical and non-physical increments together. Orienting $E_{\mathrm{phys}}$ offline with outdegree at most~$a$ yields $\sum_v \Lambda_v \le 2aF$, so vertices promoted by physical demands ($\Lambda_v > 16a w_v$) account for total volume at most $F / 4$. Subsystems trigger three kinds of non-physical demands, each charged to $F$ and~$n$: permanent links $|r_u - r_v| \le D$ (Lemma~\ref{lem:adv-clock}), permanent rank cuts with per-level multiplicity $m_{\mathrm{cut}}$ and deterministic Markov peeling (Lemma~\ref{lem:adv-rankcut}), and stage-departure floors. For departures, the color-tree excess $\excop(S) := \sum_{c, T} (|T \cap S| - 1)_+$ is supermodular. Lemma~\ref{lem:adv-departure} chooses the departing set as the unique largest maximizer of $\excop(A) - \delta(A)$ above forced vertices, yielding singleton vetoes, Hall designations for lost rights, and a private crossing palette of size $\lceil 16a R_\delta \rceil$.

Lemma~\ref{lem:adv-volume} composes $S \ge 1$ concurrent overlapping stage systems on the same clock, supporting both Mode~I (local departure maximizers) and Mode~II (nested global-excess maximizers). Suppose all non-physical rank-volume charges sum to at most $\gamma F + \eta n$ with $2\gamma + \eta \le 1/2$. Draining all pending recorded demands without new arrivals or new demands (frozen completion) satisfies
\[
  \Bigl(\frac{3}{4} - \gamma\Bigr) F^{\mathrm{frz}}
  \;\le\; (1 + \eta) n
  \;\le\; 2\Bigl(\frac{3}{4} - \gamma\Bigr) n,
  \qquad\text{so}\qquad
  F^{\mathrm{frz}} \le 2n.
\]
Because $2^X \ge 4n > 2n$, no stage overflows its capacity $M_{\sigma, i} = \min(n, \lfloor 4n 2^{-h_{\sigma, i}} \rfloor)$, every rank stays strictly below~$X$, and every cleanup halts in at most $4nX$ unit increments. Lemma~\ref{lem:adv-moment} provides the stopped exponential-moment inequality behind high-probability tail bounds. Lemma~\ref{lem:adv-standard-closure} then turns Lemma~\ref{lem:adv-volume}, forest legality, and failure probability strictly below~$1$ into a deterministic algorithm via Lemma~\ref{lem:game} and Proposition~\ref{prop:toolkit-minimax}.

\paragraph{How the Posterior Star Filter beats the $X$-bit union bound (Section~\ref{sec:adv-filters}).}
In the oblivious setting, fixing a target set $W$ of size $s$ before drawing colors leaves at most $2^{sX}$ choices. Against an adaptive adversary, the adversary picks $W$ after observing the colors, and an excess bound of $O(aq)$ per vertex cannot absorb $X$ bits at $a = O(1)$. The Posterior Star Filter removes the $\ln n$ dependence altogether and replaces it with the logarithm of the local candidate degree.

\begin{quote}\small\noindent
\textbf{Core primitive (Informal, Theorem~\ref{thm:adv-psf}).}\enspace
\emph{Consider an adaptive certified-spoke game of arboricity at most~$a$ and maximum degree at most~$\Delta_{\max}$. Every proposal $x \to y$ offers at least~$p$ color-batch options, with distinct issuers per batch, all earlier offered spokes certified, and at most $D_{\mathrm{cert}}$ certified spokes per issuer. For every $M \ge 2$ and $\rho \in (0, 1)$ (default $\rho = 1/8$), a deterministic online filter deletes at most a $\rho$-fraction of each menu while guaranteeing, at every prefix and for every vertex subset~$W$,}
\[
  Z_{\mathrm{leaf}}(W) := \sum_b \bigl(|A_b \cap W| - 1\bigr)_+
  \;\le\; C_{\mathrm{psf}}(\rho)\!\left(
    a + \frac{a D_{\mathrm{cert}} M}{p}
    + \frac{\ln(2 + \Delta_{\max})}{\ln M}
  \right) |W|.
\]
\end{quote}

The proof avoids a union bound by flipping the quantifier order on a finite tree. Assume the deterministic filter fails. Backward induction extracts a \emph{losing decision tree} $\mathcal{T}$: every choice node~$u$ (for a proposal $x \to y$) retains at least $p / 8$ losing colors $\mathcal{C}(u)$, and every leaf~$\ell$ exposes a violating set $W(\ell)$ with $s = |W|$ and $m = Z_{\mathrm{leaf}}(W)$. Lemma~\ref{lem:adv-reweight} then assigns bottom-up transition weights $\pi_u(c) \propto 1 / \Exp[X_u \mid c]$ using $X_u := \ind_{\{x \in W\}}$. Under this distribution, the posterior-tilted answer law $q_x$ of the active issuer~$x$ becomes uniform on $\mathcal{C}(u)$, so $q_x(c) \le 8 / p$ holds at every node without ever fixing $W$ in advance.

To charge leaf mergers, we measure divergence using $\phi(t) := \ln t + 1/t - 1 \ge 0$, whose expectation under a tilted law $q_E$ is at most $\mathrm{KL}(q_E \| q_v)$. Crucially, tracking potentials \emph{relative} to the vertex marginals $q_v$ cancels all initial global entropy ($\Phi_0 = 0$), leaving only the local candidate-list scale $H_0 := \ln(2 + \Delta_{\max})$. Four tools split the violations into five disjoint cases (taking $K = C_0(1 + H_0 / \ln M)$ and $\alpha = 2 H_0$):
\begin{enumerate}
  \item \emph{Unretained edges:} Lemma~\ref{lem:adv-reverse-cut} runs a backward-in-time sparse-cut decomposition on~$W$ with vertex weights $d(v) := 1 + \degop_G(v)/K$, splitting whenever $e_{G_t}(A, B) < K \min\{d(A), d(B)\}^{2/3}$. Unretained edges total at most $\frac{1}{8} m + O(K s)$.
  \item \emph{Retained mergers:} Edges merging two distinct retained components total at most $s - 1$.
  \item \emph{Low-probability hits:} When $q_A \le 8M / p$, an offline outdegree-$a$ orientation bounds the expected count by $(a + 8a D_{\mathrm{cert}} M / p)\,\Exp[s]$.
  \item \emph{Low root probability:} When $q_A > 8M / p$ and the component root satisfies $q_{r(A)} < 8\sqrt{M} / p$, the gap yields $\phi(\sqrt{M}) = \Omega(\ln M)$, charged against the rooted-component KL potential $\Phi = \sum_A p_A \ln(\mu_{r(A)} / p_A)$ of Lemma~\ref{lem:adv-rooted-comp}. (Lemma~\ref{lem:adv-rooted-comp} also supports optional $B_{\mathrm{dec}}$-bit leaf-measurable singleton decorations and merger-determined labels for later replay bounds.)
  \item \emph{High root probability:} When $q_A > 8M / p$ and $q_{r(A)} \ge 8\sqrt{M} / p$, the log-odds $f_t(v) := \ln q_v(c_t)$ jump by at least $\frac{1}{2}\ln M$ between $x$ and $r(A)$ inside a cut-stable block. Lemma~\ref{lem:adv-edge-info} bounds the endpoint energy via $\min_\lambda (\phi(\lambda/u) + \phi(\lambda/v)) \ge \frac{1}{6}\min\{|\delta|, \delta^2\}$ (with $\delta = \ln(u/v)$), and Lemma~\ref{lem:adv-oscillation} converts that energy into a block-oscillation bound, keeping this case below $\frac{1}{8} m$.
\end{enumerate}

The remainder of Section~\ref{sec:adv-filters} supplies specialized variants of the same information-accounting philosophy. Lemmas~\ref{lem:adv-local-posterior} and~\ref{lem:adv-two-scale} bound local posterior information $I(C_t)$ on cliques guarded to radius~$R$ in a closed-degree-$D$ graph. Defining $\eta > 0$ by $3^{4 + 2\eta} = 163/2$ and $X_{\log} := \max\{2, \ln(n+1)\}$, Lemma~\ref{lem:adv-two-scale} yields $O_k(\ln D + (\ln^2 D)/R^{\eta/2} + X_{\log}/R^k)$ for every $k > 2$. Lemma~\ref{lem:adv-comp-info} gives an unrooted component-information bound with truncation $\lambda(m) = \min\{1, m/r\}$. Lemmas~\ref{lem:adv-higher-hit}, \ref{lem:adv-singleton}, \ref{lem:adv-forward}, and~\ref{lem:adv-ordered-clipping} add predictable hit tails, deterministic singleton protection, forward-position excess transfer, and an ordered clipping bound ($2^{-C' w}$ failure probability per admission ordinal).

\paragraph{Masks, directed codes, discovery, and queues (Section~\ref{sec:adv-masks-queues}).}
Section~\ref{sec:adv-masks-queues} packages thirteen combinatorial interfaces across four roles. To separate actors and domains without dynamic coordination, Lemma~\ref{lem:adv-dircode} constructs static directed difference codes $|(A_{z'} \setminus A_z) \cap D| \ge |D| / 8$ that turn unequal-label interactions into piece-wise directed stars. Lemma~\ref{lem:adv-field-pool} embeds indexed palettes into a shared pool excluding small per-vertex sets~$E(v)$, and Lemma~\ref{lem:adv-bin-balance} tracks two-copy spare-switch masks.

To regulate repeated visits and overlapping stages, Lemma~\ref{lem:adv-visit-masks} analyzes rate-$\rho$ random visit masks alongside retained-record containment, exponential-weight online vetoes, cumulative probability caps, and visit spacing. Lemma~\ref{lem:adv-ovl-inventory} injects overlapping stages (each hitting at most $h_{\mathrm{ovl}}$ earlier starts) into a shared inventory $[P']$ by freezing weights $w_F = 2^{k_F / D_*}$ within a factor of~$2$ of start-order weights. Lemma~\ref{lem:adv-menu-survival} packages the resulting surviving-menu guarantee. Lemma~\ref{lem:adv-cooldown} adds two-sided cooldowns with stationary-frozen midpoint elections.

To handle changing visibility and persistent rosters, Lemma~\ref{lem:adv-discovery} bounds excess once every $(l, u)$ description receives at most $A_0 l + A_1 u$ hits. Lemma~\ref{lem:adv-reference} picks random minimum-ball references matching adjacent vertices with probability at least $1/2$ using $O(\ln s)$ expected representatives. Lemmas~\ref{lem:adv-remote-triples} and~\ref{lem:adv-personal-contacts} count active remote triples and two-personal joining edges via residue classes, while Lemma~\ref{lem:adv-critical-client} caps critical clients per anchor group. Finally, Lemma~\ref{lem:adv-queues} implements discounted unit-letter transfer queues, bounding heavy-color counts, extracting disjoint cores once a threshold is crossed, and driving queue-overflow probability down to $2^{-\Omega(X)}$.

\paragraph{Overlapping cuts and common-class bounds (Section~\ref{sec:adv-overlapping-cuts}).}
To prevent an adaptive adversary from herding many actors through identical trajectories across an entire $n_f$-piece interval, we bound the size of every common color-class signature $U_{\mathrm{init}}$. Splitting an interval at a single point drops paths that straddle the cut, whereas adding a protective overlap $\Delta(h)$ between the two children risks multiplying the number of subproblems exponentially with recursion depth.

Section~\ref{sec:adv-overlapping-cuts} controls both effects. Lemma~\ref{lem:adv-two-anchor} pairs fresh $R$-bit words with radius-$D$ anchor lists and marked-slot sets so each vertex pair retains only $f = 1 + b_{\mathrm{ph}} k^2$ unmarked eligible first-meeting colors. Lemma~\ref{lem:adv-linear-split} turns any cut~$t$ with overlap~$\Delta$ into left and right subproblems whose signature sets satisfy $|U| \le 2^{C_{\mathrm{sp}}(\Gamma + sJ)} |U_L| |U_R|$. Theorem~\ref{thm:adv-ovl-cuts} combines fixed calendar masks on dyadic windows (leaving at most $C_1 J^2$ passable windows per $s$-set) with a randomized recursion on intervals $I = [\ell_0, \ell_0 + h)$ ($h > \theta \ge 16$, $\Delta(h) \le h/16$). Choosing $t$ uniformly in the middle third $[\ell_0 + \lceil h/3 \rceil, \ell_0 + \lfloor 2h/3 \rfloor]$ splits $I$ into $[\ell_0, t + \Delta(h))$ and $[t, \ell_0 + h)$. Any piece~$p \in I$ lands in both children only if $p - \Delta(h) < t \le p$, multiplying its expected count by at most $1 + 8\Delta(d') / d'$ (where $d' = \Pow(h)$). Tracking supermartingale path weights yields
\[
  \log_2(2 + |U_{\mathrm{init}}|)
  \;=\; O\!\left(
    J^2 (\Gamma + sJ + \Gamma_{\mathrm{term}})
    \exp\!\left(C_5 \sum_{d' = 2^m \le \Pow(n_f)} \frac{\Delta(d')}{d'}\right)
  \right),
  \qquad C_5 = 29,
\]
and Corollary~\ref{cor:adv-cc-final} instantiates this estimate for final-group normal streams with wide blocks and fine pieces of ratio $\beta = \Pow(J^{50})$.

\section{Weighted physical ranks, rank cuts, and stage closure}\label{sec:adv-closure}

The improved adaptive upper bounds below share five structural ingredients: a stopped exponential moment inequality for fractional increments, a weighted physical rank process with permanent link demands and ball bounds, permanent rank-cut demands with simultaneous multi-count Markov peeling, a local departure maximizer with site-dependent prices and per-color projection across overlapping disjoint-color intervals, and aligned or overlapping rank-volume closure via frozen completion.

\subsection{Global parameters, finite trials, and exponential moments}\label{subsec:adv-moment}

Throughout the adaptive constructions below, fix integer ceilings
$n \ge 2$ on the number of vertices (names) and $a \ge 2$ on the
arboricity, and set
\begin{equation}\label{eq:adv-params}
\begin{aligned}
 X &= \lceil \log_2(4n) \rceil, &
 J &= \lceil \log_2(2X) \rceil, &
 Y &= \lceil \log_2(2J) \rceil, \\
 Z_0 &= \Pow(1 + \log_2 Y), &
 q &= \sqrt{X/J}, &
 A_{\mathrm{bd}} &= 64a,
\end{aligned}
\end{equation}
where $\Pow(x) = 2^{\lceil \log_2 x \rceil}$ rounds any real $x \ge 1$
up to the next power of two (leaving powers of two unchanged). We write
$\log_2$ for the base-two logarithm and $\ln$ for the natural
logarithm, and write $f \gg h$ when $h/f \to 0$ as $X \to \infty$. We
work at sufficiently large $X$; bounded horizons $X = O(1)$ are handled
directly by assigning a fresh color to each copy at cost $O(a)$.

\paragraph{Offline orientations and finite games.}
By Nash-Williams~\cite{NW64} and~\eqref{eq:arboricity}
(Section~\ref{sec:intro}), any substream of arboricity at most $a$
partitions into at most $a$ forests, admitting an offline orientation of
maximum outdegree at most $a$ and spanning at most $a(|S|-1)_+ \le a|S|$
copies on every $S \subseteq V$. Offline orientations are used solely to
bound deterministic sums on a realized history, never to define online
choices or predictable events.

Under fixed ceilings $n,a$, every legal play has at most $a(n-1)$
arrivals; allowing early stopping and normalizing new vertex names by
first appearance yields a finite perfect-information game tree for any
fixed color budget (including degree-reduction subroutines with a pass
action and passed-degree ceiling). By Lemma~\ref{lem:game}
(Section~\ref{sec:adaptive}), whose backward induction extends verbatim
with the pass action, it suffices to give a randomized trial succeeding
with strictly positive probability against every deterministic adaptive
adversary, even when the adversary immediately observes all past random
draws and internal states.

\begin{lemma}[Stopped exponential moment inequality]\label{lem:adv-moment}
Let $(\mathcal{F}_t)_{t=0}^N$ be a filtration on a finite probability
space, let $(Y_t)_{t=1}^N$ be an adapted sequence with
$Y_t \in [0,1]$, and let $(p_t)_{t=1}^N$ be a predictable sequence
(each $p_t$ is $\mathcal{F}_{t-1}$-measurable) satisfying
$p_t \ge \Exp[Y_t \mid \mathcal{F}_{t-1}]$ almost surely for every
$1 \le t \le N$. Let $\tau \in \{0,1,\ldots,N\}$ be any
$(\mathcal{F}_t)$-stopping time, and define
\[
 S_t = \sum_{s=1}^t Y_s, \qquad P_t = \sum_{s=1}^t p_s
 \qquad (0 \le t \le N),
\]
with $S_0 = P_0 = 0$. Then for every real $\theta > 1$:
\begin{enumerate}
\item The stopped exponential product
\[
 M_\tau(\theta) = \theta^{S_\tau} \exp\bigl(-(\theta - 1) P_\tau\bigr)
\]
satisfies $\Exp[M_\tau(\theta)] \le 1$.
\item For all reals $u, v \ge 0$,
\begin{equation}\label{eq:adv-moment-tail}
 \Prb\Bigl[\exists\, t \in \{0,\ldots,\tau\} : S_t \ge u
  \text{ and } P_t \le v\Bigr]
 \le \exp\bigl((\theta - 1)v\bigr)\,\theta^{-u},
\end{equation}
and in particular
\[
 \Prb\Bigl[\sum_{t=1}^\tau Y_t \ge u,\;
  \sum_{t=1}^\tau \Exp[Y_t \mid \mathcal{F}_{t-1}] \le v\Bigr]
 \le \exp\bigl((\theta - 1)v\bigr)\,\theta^{-u}.
\]
\end{enumerate}
In particular, \eqref{eq:adv-moment-tail} gives
$\exp(v)\,2^{-u}$ at base $\theta = 2$ and $\exp((m-1)v)\,m^{-u}$ at
any general base $\theta = m > 1$, for both indicators
$Y_t \in \{0,1\}$ and fractional random variables $Y_t \in [0,1]$.
\end{lemma}

\begin{proof}
By convexity of $y \mapsto \theta^y$ on $[0,1]$, $\theta^y \le 1 + (\theta - 1)y$, so conditioning on $\mathcal{F}_{t-1}$ and using $p_t \ge \Exp[Y_t \mid \mathcal{F}_{t-1}]$ and $1+x \le e^x$ gives
\[
 \Exp[\theta^{Y_t} \mid \mathcal{F}_{t-1}]
 \le 1 + (\theta - 1)p_t
 \le \exp\bigl((\theta - 1)p_t\bigr).
\]
Set $\widetilde{M}_0 = 1$ and $\widetilde{M}_t = \prod_{s=1}^t \theta^{Y_s \ind_{\{\tau \ge s\}}} \exp(-(\theta - 1)p_s \ind_{\{\tau \ge s\}})$, so $\widetilde{M}_N = M_\tau(\theta)$. Since $\{\tau \ge t\} \in \mathcal{F}_{t-1}$, the $t$-th factor is $1$ on $\{\tau < t\}$ and has conditional expectation at most $1$ on $\{\tau \ge t\}$, yielding $\Exp[\widetilde{M}_t \mid \mathcal{F}_{t-1}] \le \widetilde{M}_{t-1}$ and by induction $\Exp[M_\tau(\theta)] = \Exp[\widetilde{M}_N] \le 1$, proving~(1).

For~(2), let $E = \{\exists\, t \le \tau : S_t \ge u \text{ and } P_t \le v\}$ and define the stopping time $\sigma = \min(\{\tau\} \cup \{t \le \tau : S_t \ge u\})$. On $E$, $S_\sigma \ge u$ and (by monotonicity of $P_t$) $P_\sigma \le v$, so $M_\sigma(\theta) \ge \theta^u \exp(-(\theta - 1)v)$. Markov's inequality and part~(1) applied to $\sigma$ give $\Prb[E] \le \exp((\theta - 1)v)\,\theta^{-u}$. Taking $p_t = \Exp[Y_t \mid \mathcal{F}_{t-1}]$ and $t = \tau$ gives the special case.
\end{proof}

In applications we pad any finite trial with zero increments to a fixed horizon $N$ and let $\tau$ stop at the first violation of a claimed bound; when $\tau$ stops at the first step with $S_\tau \ge u$, step $\tau$ is included in both $S_\tau$ and $P_\tau$, with $S_{\tau-1} < u \le S_\tau \le u+1$.

\subsection{The weighted physical rank process}\label{subsec:adv-clock}

Consider a vertex set $V$ with $|V| \le n$ receiving a growing
multiset $E_{\mathrm{phys}}$ of physical copies of arboricity at most
$a$. All copies entering the rank process are retained permanently in
$E_{\mathrm{phys}}$, including passed or forwarded copies and copies
colored outside main palettes; vertices and physical copies are never
deleted.

Each vertex $v \in V$ carries a monotone integer rank $r_v \ge 0$,
initialized at $r_v = 0$ and optionally subject to a cap
$r_{\mathrm{cap}} \in \Z_{\ge 1} \cup \{\infty\}$. Define the vertex
weight $w_v = 2^{r_v}$, total rank volume $F = \sum_{v \in V} w_v$,
and physical load
\[
 \Lambda_v = \sum_{e = vz \in E_{\mathrm{phys}}} \min(w_v, w_z)
\]
(counting multiplicities), with normalized load $\Lambda_v / w_v$.

\paragraph{Unit-round cleanup and permanent link demands.}
After each insertion and whenever new monotone or permanent demands arise, we run cleanup rounds until no vertex strictly below $r_{\mathrm{cap}}$ has an outstanding demand. Each round fixes at its start the set $U$ of vertices with $r_v < r_{\mathrm{cap}}$ that either have $\Lambda_v > 16a w_v$ (\emph{physical demand}) or another outstanding demand, and increments $r_v \leftarrow r_v + 1$ once for each $v \in U$ in a fixed deterministic order. New arrivals occur only after cleanup finishes, when every $v$ below $r_{\mathrm{cap}}$ has $\Lambda_v \le 16a w_v$ and no outstanding demand. Each unit increment of $v$ is charged to one demand active at the start of its round.

Alongside physical demands, we use permanent link demands with allowance $D \ge 0$: a \emph{permanent directed link} $u \to v$ enforces $r_v \ge r_u - D$ (demanding $v$ whenever $r_v < r_u - D$; no indegree bound is needed), and a \emph{permanent undirected link} $uv$ enforces $|r_u - r_v| \le D$ (the pair $u \to v$ and $v \to u$).

\paragraph{Weighted physical copies.}
Given a cell width $g \ge 1$ and an optional integer truncation ceiling
$r \ge 1$, every physical copy $e = uv \in E_{\mathrm{phys}}$ with
pre-insertion rank gap $z_e = |r_u^{\mathrm{pre}} - r_v^{\mathrm{pre}}| \ge g$
is assigned a positive integer weight $j_e \ge 1$ satisfying
$g j_e \le z_e$, namely either $j_e = \lfloor z_e / g \rfloor$
(untruncated) or $j_e = \min(r, \lfloor z_e / g \rfloor)$ (truncated,
under an ambient input degree bound $\Delta \le 2^{rg}$), and weighted
length $g j_e$.

\begin{algbox}{alg:adv-clock}{Weighted physical rank clock and unit-round cleanup}
\AlgInput{Arriving physical copy $e = uv$ (with $r_u, r_v < r_{\mathrm{cap}}$); optional newly activated monotone, cut, departure-floor, or permanent link demands.}
\AlgState{Growing multiset $E_{\mathrm{phys}}$; integer ranks $r_v \ge 0$ (initially $0$), weights $w_v = 2^{r_v}$, physical loads $\Lambda_v = \sum_{vz \in E_{\mathrm{phys}}} \min(w_v, w_z)$; active non-physical demand set.}
\AlgRuleSep
\AlgLine{insert $e$ permanently into $E_{\mathrm{phys}}$ and install any newly triggered demands}
\AlgLine{\kw{repeat} \AlgComment{unit-increment cleanup rounds}}
\begin{algblock}
  \AlgLine{$U \gets \{v \in V : r_v < r_{\mathrm{cap}} \text{ and } (\Lambda_v > 16a\,w_v \text{ or } v \text{ has an outstanding non-physical demand})\}$}
  \AlgLine{\kw{if} $U = \varnothing$ \kw{then return} \AlgComment{stable state before next arrival}}
  \AlgLine{\kw{for each} $v \in U$ in fixed deterministic order \kw{do}}
  \begin{algblock}
    \AlgLine{$r_v \gets r_v + 1$; update $w_v \gets 2^{r_v}$ and loads $\Lambda_z$ for $z \in \{v\} \cup N_{E_{\mathrm{phys}}}(v)$}
    \AlgLine{charge this increment to one demand active for $v$ at the start of the round}
    \AlgLine{trigger any threshold callbacks (direct bars, cuts, elections, admissions) crossed at $r_v$}
  \end{algblock}
\end{algblock}
\AlgLine{\kw{until} $U = \varnothing$}
\end{algbox}

\begin{lemma}[Weighted physical rank process]\label{lem:adv-clock}
Consider the unit-round physical rank process on a prefix
$E_{\mathrm{phys}}$ of arboricity at most $a$, allowing arbitrary
additional monotone demands in the same rounds. Assume every edge
arrives between endpoints strictly below $r_{\mathrm{cap}}$, and let
$r_{\max} = \max_{v \in V} r_v$ be the maximum rank reached on the
prefix. Then:
\begin{enumerate}
\item \emph{(Normalized load)} At every round boundary (including
immediately after a physical edge insertion before cleanup), every
vertex $v$ with $r_v < r_{\mathrm{cap}}$ satisfies
$\Lambda_v / w_v \le 32a$. At every intermediate state between unit
increments within a round, every vertex $v$ with $r_v < r_{\mathrm{cap}}$
satisfies $\Lambda_v / w_v \le 64a = A_{\mathrm{bd}}$.
\item \emph{(Per-level boundary crossings)} For every vertex $v \in V$
and every integer boundary $b$ with $1 \le b \le r_{\mathrm{cap}}$, at
most $A_{\mathrm{bd}} = 64a$ physical copies $e = vz$ ever have
$r_v < b \le r_z$ at any instant (including immediately after insertion
and between unit steps).
\item \emph{(Joint weighted boundary budgets)}
\begin{enumerate}
\item Let $\{E_i\}$ be pairwise disjoint classes of physical copies
where each copy $e = vz \in E_i$ has pre-insertion gap
$r_z^{\mathrm{pre}} - r_v^{\mathrm{pre}} \ge g_i \ge 1$, and let
$D_i(v)$ count the copies in $E_i$ having $v$ as their lower
pre-insertion endpoint. Then
\begin{equation}\label{eq:adv-joint-boundary}
 \sum_i g_i D_i(v) \le 64a\,(r_{\max} + 1).
\end{equation}
\item For any cell width $g \ge 1$ and any collection of pairwise
disjoint rank intervals of total length $L_{\mathrm{int}}$, summing
integer weights $j_e \ge 1$ satisfying
$g j_e \le r_z^{\mathrm{pre}} - r_v^{\mathrm{pre}}$ over all physical
copies $e = vz$ issued by $v$ whose two pre-insertion ranks lie in the
same interval of the collection gives
\begin{equation}\label{eq:adv-interval-weight}
 \sum_e j_e \le 64a\,\frac{L_{\mathrm{int}}}{g}.
\end{equation}
\end{enumerate}
\item \emph{(Rank-volume costs)} At any prefix (including mid-cleanup
or after any monotone rank extension), letting $F = \sum_{v \in V} w_v$
be the final rank volume:
\begin{enumerate}
\item The total rank weight spent on physical demands is at most $F/4$.
\item A growing permanent directed graph $H_{\mathrm{dir}}$ of maximum
outdegree at most $d^+$ over the prefix imposing one-way demands
$r_v \ge r_u - D$ ($D \ge 0$) incurs total rank-volume cost at most
$2^{1-D} d^+ F$.
\item A growing permanent undirected graph $H$ of maximum degree at
most $d$ over the prefix imposing symmetric demands $|r_u - r_v| \le D$
($D \ge 0$) incurs total rank-volume cost at most $2^{1-D} d F$.
\end{enumerate}
\item \emph{(Per-band and passed-degree bounds)} Fix any integer
$H \ge 1$. For every vertex $v$ and every rank $r < r_{\mathrm{cap}}$,
at most $64a \cdot 2^H$ incident physical copies arrive with
$r_v^{\mathrm{pre}} = r$ and $|r_z^{\mathrm{pre}} - r| < H$ (or
$\le H$). Consequently:
\begin{enumerate}
\item For every pre-insertion gap band $[g_1, g_2)$, each vertex is
incident to at most $64a(r_{\max} + 1)2^{g_2}$ copies in that band
(with no ambient degree ceiling).
\item Whenever $r_{\max} \le 4X$ (or across $k = O(X/w)$ sequential
stages of cap $w \le 4X$), the passed multigraph of copies with
pre-insertion gap strictly less than $H$ has maximum degree at most
$64a(4X + 1)2^H = O(aX 2^H)$.
\end{enumerate}
\item \emph{(Weighted physical path distances and ball sizes)} Assume
$r_{\max} \le 4X$, $a \le X^{C_a}$, and $g \ge c_g J$ for fixed
constants $C_a \ge 1$ and $c_g \in (0,1]$. Consider all weighted
physical copies with $j_e = \lfloor z_e / g \rfloor$ (untruncated) or
$j_e = \min(r, \lfloor z_e / g \rfloor)$ under input degree bound
$\Delta \le 2^{rg}$ (truncated), together with an optional growing
family of permanent virtual edges of maximum degree at most
$X^{C_{\mathrm{v}}}$ assigned weight $1$ (length $g$). Then there is a
constant $C_{\mathrm{phys}} = C_{\mathrm{phys}}(C_a, c_g, C_{\mathrm{v}})$
such that:
\begin{enumerate}
\item Imposing permanent undirected link demands
$|r_u - r_v| \le C_{\mathrm{phys}} j_e g$ on each weighted physical
copy $e$ (and $|r_u - r_v| \le C_{\mathrm{phys}} g$ on each virtual
edge) incurs total rank-volume cost at most $2^{-\Omega(J)} F = o(F)$.
\item At every stable state, every path of total weighted length
$\sum_e g j_e \le D$ satisfies $|r_u - r_v| \le C_{\mathrm{phys}} D$.
\item For every vertex $v \in V$ and every real $D \ge 0$, the ball
$B(v, D)$ of vertices reachable from $v$ by walks of total weighted
length at most $D$ satisfies
\[
 \log_2\bigl(2 + |B(v, D)|\bigr) = O(D + 1) = O(D + J),
\]
with implied constant depending only on $C_a, c_g, C_{\mathrm{v}}$.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).}
We induct on insertions and cleanup rounds. Initially all loads are $0$.
Before any insertion, cleanup has finished, so every $x$ with $r_x < r_{\mathrm{cap}}$ has $\Lambda_x / w_x \le 16a$. Inserting $uv$ adds $\min(w_u,w_v)/w_x \le 1$ to $\Lambda_x/w_x$ for $x \in \{u,v\}$, keeping every normalized load at most $16a + 1 \le 32a$.
In a cleanup round with start-of-round list $U$ and normalized loads $\Lambda_x^{\mathrm{old}} / w_x^{\mathrm{old}} \le 32a$, every weight either stays fixed or doubles, so every term $\min(w_x,w_z)$ at most doubles while $w_x \ge w_x^{\mathrm{old}}$. Hence $\Lambda_x / w_x \le 2\Lambda_x^{\mathrm{old}} / w_x^{\mathrm{old}} \le 64a$ at every intermediate step. At the end of the round, for any $x$ still below $r_{\mathrm{cap}}$: if $x \in U$, then $w_x^{\mathrm{new}} = 2w_x^{\mathrm{old}}$ cancels the doubling of $\Lambda_x$, keeping $\Lambda_x^{\mathrm{new}}/w_x^{\mathrm{new}} \le 32a$; if $x \notin U$, then $\Lambda_x^{\mathrm{old}}/w_x^{\mathrm{old}} \le 16a$ and $w_x^{\mathrm{new}} = w_x^{\mathrm{old}}$, again giving $\Lambda_x^{\mathrm{new}}/w_x^{\mathrm{new}} \le 32a$.

\paragraph{Part~(2).}
At the last instant on the prefix with $r_v < b$, monotonicity of ranks and permanence of $E_{\mathrm{phys}}$ ensure that every copy $e = vz$ that ever had $r_v < b \le r_z$ is present with $w_v < w_z$, contributing $1$ to $\Lambda_v/w_v$. Since $r_v < b \le r_{\mathrm{cap}}$, part~(1) gives $\Lambda_v/w_v \le 64a$, bounding the number of such copies by $64a = A_{\mathrm{bd}}$.

\paragraph{Part~(3).}
For~(3a), each copy $e = vz \in E_i$ with $r_z^{\mathrm{pre}} - r_v^{\mathrm{pre}} \ge g_i$ crosses the $g_i$ integer boundaries $b \in \{r_v^{\mathrm{pre}}+1, \ldots, r_v^{\mathrm{pre}}+g_i\} \subseteq \{1, \ldots, \min(r_{\max}, r_{\mathrm{cap}})\}$ (as $r_z^{\mathrm{pre}} < r_{\mathrm{cap}}$). Since $\{E_i\}$ are disjoint and each boundary receives at most $64a$ charges by part~(2), summing over $1 \le b \le r_{\max}$ yields $\sum_i g_i D_i(v) \le 64a\, r_{\max} \le 64a(r_{\max}+1)$.
For~(3b), a copy $e = vz$ with both pre-insertion ranks in an interval $[a_q, a_q + L_q]$ and $g j_e \le r_z^{\mathrm{pre}} - r_v^{\mathrm{pre}}$ crosses $g j_e$ integer boundaries in $\{a_q+1, \ldots, a_q + L_q\}$. Across disjoint intervals of total length $L_{\mathrm{int}}$, there are at most $L_{\mathrm{int}}$ such boundaries, so part~(2) gives $\sum_e g j_e \le 64a L_{\mathrm{int}}$, i.e.~\eqref{eq:adv-interval-weight}.

\paragraph{Part~(4).}
Each increment from $r$ to $r+1$ increases $F$ by $2^r$.
For~(4a), if $v$'s last physical-demand increment occurred from old rank $r_v^*$, then monotonicity gives $\Lambda_v \ge \Lambda_v^{\mathrm{then}} > 16a \cdot 2^{r_v^*}$, while all physical-demand increments at $v$ have distinct old ranks $\le r_v^*$ and thus total weight $\sum_{r=0}^{r_v^*} 2^r < 2 \cdot 2^{r_v^*} < \Lambda_v/(8a)$. Using an offline orientation of $E_{\mathrm{phys}}$ with outdegree at most $a$ from~\eqref{eq:arboricity},
\[
 \sum_{v \in V} \Lambda_v
 = 2 \sum_{u \to z} \min(w_u, w_z)
 \le 2 \sum_{u \in V} a w_u = 2a F,
\]
so summing $\Lambda_v/(8a)$ bounds the total physical-demand cost by $F/4$.
For~(4b), every increment at $v$ charged to a directed link $u \to v \in H_{\mathrm{dir}}$ occurs at a distinct old rank $r \le r^* := \lceil r_u^{\mathrm{final}} - D \rceil - 1 < r_u^{\mathrm{final}} - D$, costing in total at most $\sum_{r=0}^{r^*} 2^r < 2^{r^*+1} < 2^{1-D} w_u^{\mathrm{final}}$. Summing over $u \in V$ and its $\le d^+$ outgoing links gives $2^{1-D} d^+ F$.
Part~(4c) follows from~(4b) by replacing each undirected edge with two directed arcs (outdegree $\le d$).

\paragraph{Part~(5).}
At the last instant with $r_v = r < r_{\mathrm{cap}}$, every incident copy $e = vz$ arriving with $r_v^{\mathrm{pre}} = r$ and $|r_z^{\mathrm{pre}} - r| \le H$ (or $<H$) has $r_z \ge r - H$ and contributes at least $2^{-H}$ to $\Lambda_v/w_v \le 64a$ (by part~(1)), leaving at most $64a \cdot 2^H$ such copies. Summing over the at most $r_{\max}+1$ ranks proves~(5a). For~(5b), $r_{\max} \le 4X$ gives $64a(4X+1)2^H = O(aX 2^H)$, and across $k = O(X/w)$ sequential stages of cap $w \le 4X$ each stage has $w$ ranks below cap, totaling $k \cdot 64a w 2^H = O(aX 2^H)$.

\paragraph{Part~(6).}
Let $\Delta_j$ bound the maximum degree in weight-$j$ edges (physical copies of weight $j$, plus virtual edges at $j=1$). For every untruncated $j$ or truncated $j < r$, weight-$j$ physical copies have pre-insertion gap in $[jg,(j+1)g)$, giving degree at most $64a(4X+1)2^{(j+1)g}$ by~(5a); at $j = r$ in the truncated case, the ambient bound gives $\le 2^{rg}$. Using $64(4X+1) \le 2^{4J}$, $a \le 2^{C_a J}$, $X^{C_{\mathrm{v}}} \le 2^{C_{\mathrm{v}} J}$, $J \le g/c_g$, and $j+1 \le 2j$, we obtain for all $j \ge 1$
\[
 \Delta_j \le 2^{(C_a + C_{\mathrm{v}} + 5)J + (j+1)g} \le 2^{C_0 j g},
 \qquad C_0 := 2 + \frac{C_a + C_{\mathrm{v}} + 5}{c_g}.
\]
Setting $C_{\mathrm{phys}} := C_0 + \lceil 2/c_g \rceil$, part~(4c) bounds the rank-volume cost of all link demands by
\[
 \sum_{j=1}^\infty 2^{1 - C_{\mathrm{phys}} j g} \Delta_j F
 \le \sum_{j=1}^\infty 2^{1 - 2 j J} F
 \le 4 \cdot 2^{-2J} F = 2^{-\Omega(J)} F,
\]
proving~(6a); summing link inequalities along a path gives~(6b). For~(6c), put $k = \lfloor D/g \rfloor$. Each vertex in $B(v,D)$ is reached by a walk whose positive integer weights sum to some $s \le k$. There are $2^{s-1}$ ordered compositions of $s \ge 1$, each admitting at most $\prod \Delta_{j_i} \le 2^{C_0 s g}$ walks from $v$. Since $2^{C_0 g + 1} \ge 4$,
\[
 |B(v,D)| \le 1 + \sum_{s=1}^k 2^{s-1} 2^{C_0 s g}
 \le \sum_{s=0}^k 2^{(C_0 g + 1)s}
 \le 2 \cdot 2^{(C_0 g + 1)k}
 \le 2^{1 + (C_0 + 1)D},
\]
whence $\log_2(2 + |B(v,D)|) = O(D + 1) = O(D + J)$.
\end{proof}

\subsection{Permanent rank-cut demands and simultaneous peeling}\label{subsec:adv-rankcut}

Next we control the number of colors in which a vertex crossing an
integer rank cut $z$ shares a tree or cluster with earlier crossers,
across several monotone relations at once.

Let $\mathcal{C}$ be a collection of rank cuts, where each cut
$\gamma \in \mathcal{C}$ sits at an integer rank level
$z(\gamma) \in \{1, \ldots, r_{\mathrm{cap}}\}$ and maintains the
growing set $A_\gamma = \{v \in V : r_v \ge z(\gamma)\}$ of vertices at
or above that cut. At a given cut $\gamma$, we consider $t \ge 1$
monotone counting relations $\pi^{(1)}, \ldots, \pi^{(t)}$, where each
relation $j \in \{1, \ldots, t\}$ is of one of two types:
\begin{itemize}
\item \emph{Partition-excess relation:} Given a family
$\mathcal{P}^{(j)}$ of color-indexed partitions of $V$ whose classes
only merge over time, with at most one merger in $\mathcal{P}^{(j)}$
per edge insertion, write
\[
 \excop^{(j)}(S) = \sum_{c, T \in \mathcal{P}^{(j)}_c} \bigl(|T \cap S| - 1\bigr)_+
\]
for its excess on $S \subseteq V$, and define the peer count
\[
 \pi^{(j)}(v, S) = \#\bigl\{c : \text{the } \mathcal{P}^{(j)}_c\text{-class of } v
  \text{ contains a vertex in } S \setminus \{v\}\bigr\}.
\]
We assume a parameter $L_\gamma^{(j)} > 0$ (and optional additive slack
$\Delta_\gamma^{(j)} \ge 0$) such that
\begin{equation}\label{eq:adv-cut-excess}
 \excop^{(j)}(S) \le L_\gamma^{(j)} |S| + \Delta_\gamma^{(j)}
 \qquad \text{for every } S \subseteq V.
\end{equation}
\item \emph{Physical neighbor relation:} At most one of the $t$
relations may be the physical neighbor count
$\pi^{\mathrm{phys}}(v, S) = \#\{e = vu \in E_{\mathrm{phys}} : u \in S\}$
(with multiplicities), taking $L_\gamma^{(j)} = a$ and
$\Delta_\gamma^{(j)} = 0$.
\end{itemize}

\paragraph{Rank-cut demand rule and multi-round election cleanup.}
Fix $C_2 > 0$. For each cut $\gamma \in \mathcal{C}$ and each monitored partition-excess relation $j$ (never for $\pi^{\mathrm{phys}}$), whenever $v$ strictly below $z(\gamma)$ satisfies $\pi^{(j)}(v, A_\gamma) \ge C_2 L_\gamma^{(j)}$, impose a permanent rank-cut demand forcing $r_v \ge z(\gamma)$ in Lemma~\ref{lem:adv-clock}'s cleanup.

In a \emph{multi-round election cleanup} after an insertion, we alternate stabilizing all active demands---yielding new crosser batches $B_\gamma^{(r)} = A_\gamma^{(r)} \setminus A_\gamma^{(r-1)}$ for phase $r = 1, 2, \ldots$---with processing elections on nonempty batches in increasing order of cut level, adding only permanent virtual or rank-link demands (no color assignments or tree mergers), until stability holds with no new crossings.

\begin{lemma}[Permanent rank-cut demands and multi-count Markov peeling]\label{lem:adv-rankcut}
Let $\mathcal{D}$ be a family of cut-demand pairs $(\gamma, j)$ (each
monitoring a partition-excess relation satisfying
\eqref{eq:adv-cut-excess} at cut $\gamma$ with constant $C_2 > 0$), and
suppose that at most $m_{\mathrm{cut}}$ pairs $(\gamma, j) \in \mathcal{D}$
share any single integer rank level $z \ge 1$.
\begin{enumerate}
\item \emph{(Rank-volume cost)} At any prefix in which every vertex
with a recorded cut demand has reached its cut level (in particular at
every completed state or after frozen completion), letting
$F = \sum_{v \in V} 2^{r_v}$, the total rank-volume cost of all unit
increments charged to $\mathcal{D}$ is at most
\begin{equation}\label{eq:adv-cut-vol}
 \frac{4 m_{\mathrm{cut}}}{C_2}\, F
 + \sum_{(\gamma, j) \in \mathcal{D}}
   \frac{2 \Delta_\gamma^{(j)}}{C_2 L_\gamma^{(j)}}\, 2^{z(\gamma)}.
\end{equation}
In particular, when $\Delta_\gamma^{(j)} = 0$ for all
$(\gamma, j) \in \mathcal{D}$, the total rank-volume cost is at most
$(4 m_{\mathrm{cut}} / C_2)\, F$.
\item \emph{(Simultaneous multi-count Markov peeling across multi-round cleanups)}
Fix a cut $\gamma$ monitoring $t \ge 1$ monotone counting relations
$\pi^{(1)}, \ldots, \pi^{(t)}$ as above, with
$\Delta_\gamma^{(j)} = 0$ on all subsets of a designated vertex set
$G \subseteq V$ (taking $G = V$ when no vertices are excluded as bad,
and restricting rank-cut peer counts to peers in $A_\gamma \cap G$).
Then in every phase $r = 1, 2, \ldots$ of a multi-round election
cleanup following a single edge insertion, the batch
$B_\gamma^{(r)} = A_\gamma^{(r)} \setminus A_\gamma^{(r-1)}$ can be
deterministically ordered (placing $B_\gamma^{(r)} \cap G$ before
$B_\gamma^{(r)} \setminus G$) so that, writing
$A_\gamma^{<v} = (A_\gamma^{(r-1)} \cup B_{\gamma, <v}^{(r)}) \cap G$
for the vertices of $G$ preceding $v \in B_\gamma^{(r)} \cap G$:
\begin{enumerate}
\item For every partition-excess relation $j$ among the $t$ relations,
\begin{equation}\label{eq:adv-peel}
 \pi^{(j)}\bigl(v, A_\gamma^{<v}\bigr)
 \le C_2 L_\gamma^{(j)} + 1 + 2t L_\gamma^{(j)}
\end{equation}
(and $\pi^{(j)}(v, A_\gamma^{<v}) \le C_2 L_\gamma^{(j)} + 2t L_\gamma^{(j)}$
in every phase $r \ge 2$).
\item If $\pi^{\mathrm{phys}}$ is one of the $t$ relations, then
simultaneously
\[
 \pi^{\mathrm{phys}}\bigl(v, A_\gamma^{<v}\bigr) \le 64a + 2ta.
\]
\item For every vertex $v \in G$ still strictly below $z(\gamma)$ at
the resulting stable state,
$\pi^{(j)}(v, A_\gamma \cap G) < C_2 L_\gamma^{(j)}$ for every
partition-excess relation $j$, and
$\pi^{\mathrm{phys}}(v, A_\gamma) \le 64a$.
\end{enumerate}
Consequently, for every $v \in G$ (whether $v$ has already crossed
$z(\gamma)$ or remains below it), the number of colors in relation $j$
in which a distinct earlier crosser from $G$ belongs to the
$\mathcal{P}^{(j)}$-class of $v$ is at most
$C_2 L_\gamma^{(j)} + 1 + 2t L_\gamma^{(j)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For any nonempty $S \subseteq V$, each class $T \in \mathcal{P}^{(j)}_c$ with $s = |T \cap S| \ge 2$ contributes $s \le 2(s-1)$ to $\sum_{v \in S} \pi^{(j)}(v, S)$ (and $0$ if $s \le 1$), giving
\begin{equation}\label{eq:adv-peer-sum}
 \sum_{v \in S} \pi^{(j)}(v, S) \le 2\,\excop^{(j)}(S),
\end{equation}
while~\eqref{eq:arboricity} gives
\begin{equation}\label{eq:adv-phys-sum}
 \sum_{v \in S} \pi^{\mathrm{phys}}(v, S) = 2|E_{\mathrm{phys}}(S)| \le 2a|S|.
\end{equation}

\paragraph{Part~(1).}
For $(\gamma, j) \in \mathcal{D}$ at level $z = z(\gamma)$, let $R_{\gamma, j}$ be the vertices ever incremented due to $(\gamma, j)$. By hypothesis $R_{\gamma, j} \subseteq A_\gamma^{\mathrm{final}} := \{v : r_v^{\mathrm{final}} \ge z\}$, and monotonicity of $\mathcal{P}^{(j)}$ and $A_\gamma$ ensures $\pi^{(j)}(v, A_\gamma^{\mathrm{final}}) \ge C_2 L_\gamma^{(j)}$ for every $v \in R_{\gamma, j}$. By~\eqref{eq:adv-peer-sum} and~\eqref{eq:adv-cut-excess},
\[
 C_2 L_\gamma^{(j)} |R_{\gamma, j}|
 \le \sum_{v \in A_\gamma^{\mathrm{final}}} \pi^{(j)}\bigl(v, A_\gamma^{\mathrm{final}}\bigr)
 \le 2 L_\gamma^{(j)} \bigl|A_\gamma^{\mathrm{final}}\bigr| + 2\Delta_\gamma^{(j)},
\]
so $|R_{\gamma, j}| \le \frac{2}{C_2} |A_\gamma^{\mathrm{final}}| + \frac{2\Delta_\gamma^{(j)}}{C_2 L_\gamma^{(j)}}$. Each $v \in R_{\gamma, j}$ pays at distinct old ranks $< z$, costing $< 2^z$. Summing $2^{z(\gamma)} |R_{\gamma, j}|$ over $(\gamma, j) \in \mathcal{D}$, using the level multiplicity $m_{\mathrm{cut}}$, and swapping sums via $\sum_{z \ge 1} 2^z |\{v : r_v^{\mathrm{final}} \ge z\}| = \sum_{v \in V} (2^{r_v^{\mathrm{final}}+1} - 2) < 2F$ yields~\eqref{eq:adv-cut-vol}.

\paragraph{Part~(2).}
On any nonempty $S \subseteq B_0 \subseteq G$, \eqref{eq:adv-peer-sum}--\eqref{eq:adv-phys-sum} and~\eqref{eq:adv-cut-excess} (with $\Delta_\gamma^{(j)} = 0$ on $G$) give $\sum_{v \in S} \pi^{(j)}(v, S) \le 2L_\gamma^{(j)} |S|$ for all $j \in [t]$, so
\[
 \frac{1}{|S|} \sum_{v \in S} \sum_{j=1}^t \frac{\pi^{(j)}(v, S)}{2 L_\gamma^{(j)}} \le t.
\]
Thus some $v \in S$ (chosen with fixed tie-breaking) satisfies $\pi^{(j)}(v, S) \le 2t L_\gamma^{(j)}$ simultaneously for all $j \in [t]$. Repeatedly placing such $v$ last and deleting it orders $B_0$ so that
\begin{equation}\label{eq:adv-peel-inner}
 \pi^{(j)}\bigl(v, B_{0, <v}\bigr) \le 2t L_\gamma^{(j)}
 \qquad \text{for all } j \in \{1, \ldots, t\}.
\end{equation}

In phase $r \ge 1$ on $B_0 = B_\gamma^{(r)} \cap G$ (with $B_\gamma^{(r)} \setminus G$ appended afterwards), every $v \in B_0$ lay below $z(\gamma)$ at the preceding stable state and thus satisfied $\pi^{(j)}(v, A_\gamma^{(r-1)} \cap G) < C_2 L_\gamma^{(j)}$ for each partition-excess relation $j$. In phase $r = 1$, the single new edge causes at most one merger in $\mathcal{P}^{(j)}$, raising this count to at most $C_2 L_\gamma^{(j)} + 1$; in phases $r \ge 2$, elections perform no mergers so the count stays $< C_2 L_\gamma^{(j)}$. Subadditivity $\pi^{(j)}(v, A_\gamma^{<v}) \le \pi^{(j)}(v, A_\gamma^{(r-1)} \cap G) + \pi^{(j)}(v, B_{0,<v})$ and~\eqref{eq:adv-peel-inner} prove~(2a).
For~(2b), Lemma~\ref{lem:adv-clock}(2) gives $\pi^{\mathrm{phys}}(v, A_\gamma^{(r-1)} \cap G) \le 64a$, and adding~\eqref{eq:adv-peel-inner} yields $\pi^{\mathrm{phys}}(v, A_\gamma^{<v}) \le 64a + 2ta$.
Part~(2c) holds at stability by the rank-cut demand rule and Lemma~\ref{lem:adv-clock}(2), and the final assertion combines~(2a) and~(2c).
\end{proof}

\subsection{Local departure maximizers, designations, and stage projection}\label{subsec:adv-departure}

We now formulate the local departure rule with nondecreasing
site-dependent prices, Hall designation matching, per-color projection
across overlapping appointments, and private inter-stage crossing
palettes.

\paragraph{Local excess and site-dependent departure prices.}
Fix a stage or rank-interval appointment $I$ with entrant set
$V_{\mathrm{loc}}$ and a set $\mathcal{C}$ of $p$ main colors. Each
main color $c \in \mathcal{C}$ maintains a local forest record on
$V_{\mathrm{loc}}$ containing only edges assigned color $c$ inside $I$;
all entrants begin as isolated singletons, local trees only merge, and
local edges and vertices are never deleted after departure. For any
$S \subseteq V_{\mathrm{loc}}$, define the local excess
\begin{equation}\label{eq:adv-excess}
 \excop(S) = \sum_{c \in \mathcal{C}} \sum_T \bigl(|T \cap S| - 1\bigr)_+,
\end{equation}
where $T$ ranges over the local color-$c$ trees.

Each vertex $v \in V_{\mathrm{loc}}$ has a positive integer departure
price $\delta(v) \ge 1$ (written $\delta_i(v)$ in stage $i$) that is
\emph{nondecreasing} over time while $v$ remains undeparted, and is
\emph{frozen} at its value $\delta^{\mathrm{frz}}(v)$ once $v$ enters
the departure set $B$. Assume that throughout the appointment,
\begin{equation}\label{eq:adv-price-ratio}
 \delta_{\min} \le \delta(v) \le \delta_{\max},
 \qquad \frac{\delta_{\max}}{\delta_{\min}} \le R_\delta,
\end{equation}
for some ratio ceiling $R_\delta \ge 1$ (the constant-price rule
$\delta(v) \equiv \delta$ corresponds to $R_\delta = 1$). Write
$\delta(A) = \sum_{v \in A} \delta(v)$.

Maintain a growing departure set $B \subseteq V_{\mathrm{loc}}$,
initially $B = \varnothing$. Updates occur after every local merger
(with at most one merger between consecutive updates), after any upward
price change, and whenever a set $F \subseteq V_{\mathrm{loc}}$ of
\emph{mandatory departures} arises (including cap departures,
crossing-palette exhaustions, and \emph{mandatory bad-name departures}
for vertices flagged bad on the current update). New entrants are
registered as isolated singletons before processing their own
departures. At each update, given $B^{\mathrm{old}}$ and $F$, set
$B^{\mathrm{new}}$ to be the largest maximizer of
\begin{equation}\label{eq:adv-max-obj}
 \Phi(A) = \excop(A) - \delta(A),
 \qquad B^{\mathrm{old}} \cup F \subseteq A \subseteq V_{\mathrm{loc}},
\end{equation}
using the current prices $\delta(v)$.

\paragraph{Freezing, designations, and overlapping disjoint-color intervals.}
Within $I$, an edge receives main color $c \in \mathcal{C}$ only if both endpoints are active, eligible for $c$, and lie in distinct local color-$c$ trees disjoint from $B$. Once a local tree $T$ meets $B$, it is permanently \emph{frozen} in $I$, and at that first update we designate one departing member $v \in (B^{\mathrm{new}} \setminus B^{\mathrm{old}}) \cap T$: if $v$ was eligible for $c$ in $I$, only $v$ retains eligibility for $c$'s next appointment, while all other members of $T$ (and everyone if $v$ was ineligible) lose eligibility permanently.

More generally, across any collection of (possibly overlapping, heterogeneous) appointments sharing a real-color inventory such that \emph{any two overlapping appointments use disjoint sets of real colors}, each real color $c$ has linearly ordered pairwise disjoint intervals $I_{c,0}, I_{c,1}, \ldots$ (each using a departure maximizer or first-crosser election cut). Every vertex starts eligible at $I_{c,0}$ and settles transitions in interval order (resolving touching endpoints or skipped intervals in order, with unused eligible singletons retaining eligibility across skipped intervals).

\paragraph{Inter-stage private crossing palette.}
For a stage $i$ whose departure prices satisfy~\eqref{eq:adv-price-ratio}
with ratio ceiling $R_\delta$, allocate a private palette of
\[
 Q_{\mathrm{cross}} = \lceil 16a R_\delta \rceil
\]
crossing colors dedicated to copies whose lower-stage endpoint lies in
stage $i$ and whose higher-stage endpoint has already departed stage
$i$. In particular, $Q_{\mathrm{cross}} = 16a$ for constant prices
($R_\delta = 1$), and $Q_{\mathrm{cross}} = \lceil C_7 a Y Z_0 \rceil$
(taking $C_7 \ge 16 C_6$) whenever $R_\delta \le C_6 Y Z_0$. Direct each
such copy $u \to v$ from the stage-$i$ endpoint $u$ to the
higher-stage endpoint $v$, issue the first color in this palette never
previously issued by $u$, and make $u$ a mandatory departure from stage
$i$ upon its $Q_{\mathrm{cross}}$-th such issue.

\begin{lemma}[Departure maximizer, Hall designations, and per-color projection]\label{lem:adv-departure}
Under the rules and definitions above:
\begin{enumerate}
\item \emph{(Supermodularity, unique maximizer, and singleton veto)}
For all disjoint $A, B \subseteq V_{\mathrm{loc}}$,
\begin{equation}\label{eq:adv-marginal}
 \excop(A \cup B) - \excop(B)
 = \sum_{c \in \mathcal{C}}
   \Bigl(|A| - \#\bigl\{T \text{ in } c :
    T \cap A \neq \varnothing,\; T \cap B = \varnothing\bigr\}\Bigr).
\end{equation}
The function $\excop$ is supermodular, and a single merger of two
distinct local trees $T_1, T_2$ increases $\excop(S)$ by
$\ind_{\{T_1 \cap S \neq \varnothing,\, T_2 \cap S \neq \varnothing\}}$,
raising every marginal by at most $1$. Consequently, the maximizers of
\eqref{eq:adv-max-obj} are closed under union, giving a unique largest
maximizer $B^{\mathrm{new}}$. After every update,
\begin{equation}\label{eq:adv-strict-marg}
 \excop(B \cup U) - \excop(B) < \delta(U)
 \qquad \text{for every nonempty } U \subseteq V_{\mathrm{loc}} \setminus B,
\end{equation}
and this strict inequality is preserved by registering isolated
entrants and by increasing $\delta(v)$ on undeparted vertices. At every
stable state before the next merger, excluding colors whose local tree
meets $B$ vetoes strictly fewer than $\delta(v)$ colors at each
undeparted endpoint $v$.
\item \emph{(Hall designation matching)} At every update with new
departure batch $E = B^{\mathrm{new}} \setminus B^{\mathrm{old}}$
(following at most one local merger), designations can be chosen by
Hall's theorem~\cite{Hall35} so that each $v \in E$ suffers at most
$\delta^{\mathrm{pre}}(v) \le \delta^{\mathrm{frz}}(v)$ new missed
eligibilities among $\mathcal{C}$ (where $\delta^{\mathrm{pre}}$ is the
pre-merger price), and every eligible isolated singleton in $E$ retains
its eligibility.
\item \emph{(Per-color stage projection and irrevocable legality)}
Across any family of appointments in which overlapping appointments use
disjoint real colors, if every main-color assignment joins two distinct
unfrozen local trees with eligible endpoints in that appointment, then
every real color forms a forest in the global graph at all times.
\item \emph{(Inter-stage private crossing palette)} Every color in the
private crossing palette of size $Q_{\mathrm{cross}} = \lceil 16a R_\delta \rceil$
forms a forest globally. Moreover, on any departure set $B_i$ of stage
$i$, the subset $B_i^{\mathrm{cross}} \subseteq B_i$ of vertices forced
to depart by exhausting this palette satisfies
\begin{equation}\label{eq:adv-cross-bound}
 |B_i^{\mathrm{cross}}| \le \frac{|B_i|}{16 R_\delta},
 \qquad
 \sum_{v \in B_i^{\mathrm{cross}}} \delta_i^{\mathrm{frz}}(v)
 \le \frac{1}{16} \sum_{v \in B_i} \delta_i^{\mathrm{frz}}(v).
\end{equation}
\item \emph{(Telescoping departure bound)} Let $B_i$ be the departure
set of stage $i$ at any prefix (including a proposed new batch),
partitioned into nonmandatory departures $B_i^{\mathrm{nonmand}}$ and
mandatory departures
$B_i^{\mathrm{mand}} = B_i^{\mathrm{cap}} \cup B_i^{\mathrm{cross}} \cup B_i^{\mathrm{bad}}$
(with $\beta_i = |B_i^{\mathrm{bad}}|$). Then
\begin{equation}\label{eq:adv-telescope}
 \sum_{v \in B_i^{\mathrm{nonmand}}} \delta_i^{\mathrm{frz}}(v)
 \le \excop_i(B_i).
\end{equation}
In particular, whenever
$\excop_i(B_i) \le \frac{1}{4}\sum_{v \in B_i} \delta_i^{\mathrm{frz}}(v) + E_{\mathrm{bad}}$,
one has
\begin{equation}\label{eq:adv-depart-size}
 |B_i|
 \le 2 R_\delta\bigl(|B_i^{\mathrm{cap}}| + \beta_i\bigr)
   + \frac{2 E_{\mathrm{bad}}}{\delta_{i,\min}}.
\end{equation}
Without a crossing palette ($B_i^{\mathrm{cross}} = \varnothing$), the
weaker condition
$\excop_i(B_i) \le \frac{1}{2}\sum_{v \in B_i} \delta_i^{\mathrm{frz}}(v) + E_{\mathrm{bad}}$
already implies \eqref{eq:adv-depart-size}.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).}
For disjoint $A, B \subseteq V_{\mathrm{loc}}$ and each local color-$c$ tree $T$, writing $a_T = |T \cap A|$ and $b_T = |T \cap B|$, direct case inspection gives $(a_T + b_T - 1)_+ - (b_T - 1)_+ = a_T - \ind_{\{a_T > 0,\, b_T = 0\}}$; summing over $T$ and $c \in \mathcal{C}$ yields~\eqref{eq:adv-marginal}. As $B$ grows disjoint from $A$, the subtracted indicator count cannot increase, so $\excop(A \cup B) - \excop(B)$ is nondecreasing in $B$, i.e.\ $\excop$ is supermodular.
Merging two trees $T_1, T_2$ changes $\excop(S)$ by $(|T_1 \cap S| + |T_2 \cap S| - 1)_+ - (|T_1 \cap S| - 1)_+ - (|T_2 \cap S| - 1)_+ = \ind_{\{T_1 \cap S \neq \varnothing,\, T_2 \cap S \neq \varnothing\}}$, which is monotone in $S$ and $\{0,1\}$-valued, so every marginal $\excop(A \cup B) - \excop(B)$ increases by $0$ or $1$.

Since $\delta(\cdot)$ is additive, $\Phi = \excop - \delta$ is supermodular. For any two maximizers $A_1, A_2 \supseteq B^{\mathrm{old}} \cup F$, both $A_1 \cup A_2$ and $A_1 \cap A_2$ are feasible and $\Phi(A_1 \cup A_2) \ge \Phi(A_1) + \Phi(A_2) - \Phi(A_1 \cap A_2) \ge \max \Phi$, so maximizers are closed under union and admit a unique largest maximizer $B^{\mathrm{new}}$. Maximality of $B^{\mathrm{new}}$ forces~\eqref{eq:adv-strict-marg} for every nonempty $U \subseteq V_{\mathrm{loc}} \setminus B^{\mathrm{new}}$. Registering an isolated entrant $x$ adds $0$ to the left of~\eqref{eq:adv-strict-marg} and $\delta(x) \ge 1$ to the right if $x \in U$; increasing undeparted prices can only increase the right-hand side. Taking $U = \{v\}$ in~\eqref{eq:adv-marginal}--\eqref{eq:adv-strict-marg} yields the singleton veto bound.

\paragraph{Part~(2).}
By~\eqref{eq:adv-strict-marg} before the single merger (if any) and integrality, every nonempty $U \subseteq E$ satisfied $\excop^{\mathrm{pre}}(B^{\mathrm{old}} \cup U) - \excop^{\mathrm{pre}}(B^{\mathrm{old}}) \le \delta^{\mathrm{pre}}(U) - 1$, and the single merger raises this marginal by at most $1$ to at most $\delta^{\mathrm{pre}}(U) \le \delta^{\mathrm{frz}}(U)$. Letting $\mathcal{T}(U)$ be the pairs $(c,T)$ with $T \cap U \neq \varnothing$ and $T \cap B^{\mathrm{old}} = \varnothing$, \eqref{eq:adv-marginal} gives
\[
 |\mathcal{T}(U)|
 = p|U| - \bigl(\excop(B^{\mathrm{old}} \cup U) - \excop(B^{\mathrm{old}})\bigr)
 \ge \sum_{v \in U} \bigl(p - \delta^{\mathrm{pre}}(v)\bigr).
\]
In the bipartite graph with $(p - \delta^{\mathrm{pre}}(v))_+$ left copies of each $v \in E$ adjacent to all $(c,T) \in \mathcal{T}(E)$ containing $v$, any left subset $Q$ representing $U \subseteq E$ has $p - \delta^{\mathrm{pre}}(v) > 0$ for all $v \in U$, so $|N(Q)| = |\mathcal{T}(U)| \ge \sum_{v \in U}(p - \delta^{\mathrm{pre}}(v))_+ \ge |Q|$. Hall's theorem~\cite{Hall35} matches $(p - \delta^{\mathrm{pre}}(v))_+$ pairs of distinct colors to each $v \in E$ (at most $\delta^{\mathrm{pre}}(v) \le \delta^{\mathrm{frz}}(v)$ misses); extending arbitrarily to unmatched pairs $(c,T) \in \mathcal{T}(E)$ necessarily designates $v$ whenever $(c,\{v\})$ is an eligible singleton.

\paragraph{Part~(3).}
For a real color $c$ with disjoint appointments $I_{c,0}, I_{c,1}, \ldots$, let $\kappa(v,c)$ be the index of $v$'s current unsettled appointment, and call $v$ \emph{live} in $c$ if $v$ is eligible at $I_{c,\kappa(v,c)}$ and its local color-$c$ tree there is unfrozen. We maintain by induction that for every global color-$c$ component $K$, either $K$ has no live vertex, or there exist unique $k$ and unfrozen local tree $T$ in $I_{c,k}$ containing all live vertices of $K$ and whose eligible vertices all lie in $K$. This holds initially with $\{v\}$ at $k = 0$. A local assignment $uv$ in $I_{c,k}$ joins two live endpoints in distinct unfrozen trees $T_u, T_v$, which by the invariant lie in distinct global components $K_u, K_v$; hence no cycle forms and $K_u \cup K_v$ maps to $T_u \cup T_v$. On the first departure or crossing from an unfrozen tree $T$ in $I_{c,k}$, freezing $T$ renders all non-departing members non-live and at most one designated eligible member $v^* \in T$ advances to $\{v^*\}$ in $I_{c,k+1}$, preserving the invariant. Later departures from frozen trees or ineligible transitions affect no live vertex. Thus $c$ stays a forest.

\paragraph{Part~(4).}
Each color $c$ in the private crossing palette has outdegree at most $1$; on every arc $u \to v$, $v$ departed stage $i$ strictly before $u \to v$ arrived (and never returns), so any arc issued by $v$ arrived earlier. Strictly decreasing arrival times rule out directed cycles, and hence all undirected cycles under outdegree $\le 1$.
For~\eqref{eq:adv-cross-bound}, each $u \in B_i^{\mathrm{cross}}$ issued $Q_{\mathrm{cross}}$ distinct copies $u \to v$ with $u, v \in B_i$, so~\eqref{eq:arboricity} gives $Q_{\mathrm{cross}} |B_i^{\mathrm{cross}}| \le a|B_i|$ and hence $|B_i^{\mathrm{cross}}| \le |B_i|/(16 R_\delta)$. Multiplying by $\delta_{i,\max} \le R_\delta \delta_{i,\min}$ yields $\sum_{v \in B_i^{\mathrm{cross}}} \delta_i^{\mathrm{frz}}(v) \le \frac{1}{16}\sum_{v \in B_i} \delta_i^{\mathrm{frz}}(v)$.

\paragraph{Part~(5).}
At update $s \in [T]$ with old set $B^{(s-1)}$, newly mandatory set $F^{(s)}$, $A' = B^{(s-1)} \cup F^{(s)}$, new maximizer $B^{(s)}$, and $N^{(s)} = B^{(s)} \setminus A'$, comparing $B^{(s)}$ against $A'$ in~\eqref{eq:adv-max-obj} and using monotonicity of $\excop_i^{(s)}$ gives
\[
 \excop_i^{(s)}(B^{(s)}) - \excop_i^{(s)}(B^{(s-1)})
 \ge \excop_i^{(s)}(B^{(s)}) - \excop_i^{(s)}(A')
 \ge \sum_{v \in N^{(s)}} \delta_i^{\mathrm{frz}}(v).
\]
Since $\excop_i^{(s)}(B^{(s-1)}) \ge \excop_i^{(s-1)}(B^{(s-1)})$ by tree-merging monotonicity, summing over $s = 1, \ldots, T$ yields~\eqref{eq:adv-telescope}.
Writing $\Sigma = \sum_{v \in B_i} \delta_i^{\mathrm{frz}}(v)$, under $\excop_i(B_i) \le \frac{1}{4}\Sigma + E_{\mathrm{bad}}$, combining~\eqref{eq:adv-cross-bound} and~\eqref{eq:adv-telescope} gives
$\Sigma \le \frac{5}{16}\Sigma + E_{\mathrm{bad}} + \delta_{i,\max}(|B_i^{\mathrm{cap}}| + \beta_i)$,
so $\frac{11}{16}\Sigma \le \delta_{i,\max}(|B_i^{\mathrm{cap}}| + \beta_i) + E_{\mathrm{bad}}$; using $\Sigma \ge \delta_{i,\min}|B_i|$, $\delta_{i,\max}/\delta_{i,\min} \le R_\delta$, and $\frac{16}{11} < 2$ yields~\eqref{eq:adv-depart-size}. When $B_i^{\mathrm{cross}} = \varnothing$ and $\excop_i(B_i) \le \frac{1}{2}\Sigma + E_{\mathrm{bad}}$, the same rearrangement gives $\frac{1}{2}\Sigma \le \delta_{i,\max}(|B_i^{\mathrm{cap}}| + \beta_i) + E_{\mathrm{bad}}$ and hence~\eqref{eq:adv-depart-size}.
\end{proof}

\paragraph{Nested global-excess maximizers.}
We also record the multi-index variant used with shared main palettes.
If a global excess function $Z$ on main palettes maintains sets
$V = T_0 \supseteq T_1 \supseteq \cdots \supseteq T_k$ by taking each
$T_i$ ($i \ge 1$) to be the largest maximizer of $Z(A) - b_i|A|$ over
supersets of nested mandatory sets $F_1 \supseteq \cdots \supseteq F_k$
with strictly increasing integer thresholds $0 = b_0 < b_1 < \cdots < b_k$,
then the updated sets remain nested: for $A = T_i$ and $A' = T_{i+1}$,
both $A \cup A'$ (at $i$) and $A \cap A'$ (at $i+1$) are feasible, so
if $D = A' \setminus A$ were nonempty then supermodularity and
maximality of $A'$ would yield
\[
 Z(A \cup A') - Z(A) \ge Z(A') - Z(A \cap A') \ge b_{i+1}|D| > b_i|D|,
\]
contradicting maximality of $A$. Each index $i$ satisfies the same
strict marginal bound and Hall designation bound (at most $b_i$ missed
designations per entrant) by Lemma~\ref{lem:adv-departure}(1)--(2).

\subsection{Aligned and overlapping rank-volume closure}\label{subsec:adv-volume}

We now combine Lemmas~\ref{lem:adv-clock}, \ref{lem:adv-rankcut},
and~\ref{lem:adv-departure} to close the total rank volume across one
or more concurrent stage systems sharing a single physical rank clock.

\paragraph{Concurrent overlapping stage systems.}
Consider $S \ge 1$ concurrent stage systems $\sigma = 1, \ldots, S$
running on a single shared physical rank process on $V$ ($|V| \le n$).
System $\sigma$ has stage spacing $w_\sigma \ge 1$, trailing strip
length $\ell_\sigma \ge 1$, nominal bottoms
$h_{\sigma, i} = i w_\sigma$ for
$0 \le i \le k_\sigma := \lceil 4X / w_\sigma \rceil$, and capacities
\begin{equation}\label{eq:adv-capacities}
 M_{\sigma, i} = \min\bigl(n,\, \lfloor 4n\, 2^{-h_{\sigma, i}} \rfloor\bigr)
 \qquad (0 \le i \le k_\sigma).
\end{equation}
Notice that $M_{\sigma, 0} = n$ and $M_{\sigma, k_\sigma} = 0$, because
$h_{\sigma, k_\sigma} \ge 4X \ge 4\log_2(4n)$ implies
$4n\, 2^{-h_{\sigma, k_\sigma}} \le (4n)^{-3} < 1$. Stage $i$
($0 \le i < k_\sigma$) occupies the overlapping rank interval
$[h_{\sigma, i}, h_{\sigma, i+1} + \ell_\sigma)$ of width
$w_\sigma + \ell_\sigma$, with mandatory cap departure at rank
$h_{\sigma, i+1} + \ell_\sigma$. All vertices start in stage $0$
($T_{\sigma, 0} = V$). Every vertex $v \in T_{\sigma, i+1}$ entering
stage $i+1$ (whether by mandatory or nonmandatory departure from stage
$i$) receives a permanent \emph{departure-floor demand}
$r_v \ge h_{\sigma, i+1}$.

Each system $\sigma$ operates in one of two stage-closure modes:
\begin{itemize}
\item \emph{Mode~I (Local departure maximizers with bad-name allowance):}
Each stage $i$ ($0 \le i < k_\sigma$) uses the local departure
maximizer of Lemma~\ref{lem:adv-departure} on a main color pool of size
$P_{\mathrm{all}, \sigma}$, with nondecreasing site-dependent prices
$\delta_{\sigma, i}(v) \in [\delta_{\sigma, i, \min}, \delta_{\sigma, i, \max}]$
of ratio at most $R_{\delta, \sigma}$, private crossing palette of size
$\lceil 16a R_{\delta, \sigma} \rceil$, entrant set
$T_{\sigma, i+1} = B_{\sigma, i}$, and mandatory bad-name departures
$B_{\sigma, i}^{\mathrm{bad}}$ of size
$\beta_{\sigma, i} = |B_{\sigma, i}^{\mathrm{bad}}|$. Assume that on
every stage $i$ whose capacity $M_{\sigma, i}$ has not been exceeded,
\begin{equation}\label{eq:adv-mode1-hyp}
 \beta_{\sigma, i} \le M_{\sigma, i}\, 2^{-4(w_\sigma + \ell_\sigma)},
 \qquad
 \excop_{\sigma, i}(T_{\sigma, i+1})
 \le \frac{1}{4}\sum_{v \in T_{\sigma, i+1}} \delta_{\sigma, i}^{\mathrm{frz}}(v)
   + P_{\mathrm{all}, \sigma}\, \beta_{\sigma, i}.
\end{equation}
(In particular, the second inequality holds whenever
$\excop_{\sigma, i}(A) \le \frac{1}{4}\sum_{v \in A} \delta_{\sigma, i}^{\mathrm{frz}}(v)$
on all subsets $A$ of good vertices in stage $i$, since restoring
$\beta_{\sigma, i}$ bad vertices increases the excess in each of the
$P_{\mathrm{all}, \sigma}$ colors by at most $\beta_{\sigma, i}$.)
\item \emph{Mode~II (Nested global-excess maximizers with small-set cutoff):}
System $\sigma$ maintains nested entrant sets
$V = T_{\sigma, 0} \supseteq T_{\sigma, 1} \supseteq \cdots \supseteq T_{\sigma, k_\sigma}$
under the global excess $Z_\sigma$ of its main palettes with linear
thresholds $b_{\sigma, i} = i\delta_\sigma$ and mandatory sets
$T_{\sigma, i}^{\mathrm{old}} \cup \{v : r_v \ge h_{\sigma, i} + \ell_\sigma\}$,
using either shared crossing colors (with no crossing-triggered
mandatory departures) or private crossing palettes of size
$16 a k_\sigma$ per lower stage (making a vertex a mandatory departure
upon exhausting its $16 a k_\sigma$ issues). Assume
$\delta_\sigma > 4(C_0 + 1)\bar L_\sigma$ for some $\bar L_\sigma \ge a$
and $C_0 > 0$, and that on every stage $i-1$ whose capacity
$M_{\sigma, i-1}$ has not been exceeded, every set $A$ of registered
stage-$(i-1)$ positions obeys
\begin{equation}\label{eq:adv-mode2-hyp}
 \excop_{\sigma, i-1}(A) \le C_0 \bar L_\sigma |A|
 \qquad \text{whenever } |A| \ge M_{\sigma, i-1}\, 2^{-3 w_\sigma}.
\end{equation}
\end{itemize}

\paragraph{Frozen completion.}
Given any state (at a putative first capacity overflow, putative first rank $4X$, or any intermediate round boundary of an unfinished cleanup, finishing any in-progress round), \emph{frozen completion} stops all arrivals, color assignments, and new departures/links/cut demands, and (at a putative capacity overflow) includes proposed stage updates and entrance floors in each system $\sigma$ only through its smallest overflowing index $i^*_\sigma$ (so every predecessor stage $i-1 < i^*_\sigma$ still obeys $|T_{\sigma,i-1}| \le M_{\sigma,i-1}$). It then runs unit-increment rounds solely to satisfy all already-recorded non-physical demands (links, rank cuts, entrance floors), leaving physical demands unfired.

\begin{lemma}[Aligned and overlapping rank-volume closure]\label{lem:adv-volume}
Consider $S \ge 1$ concurrent stage systems sharing a physical rank
process as above, together with physical demands
(Lemma~\ref{lem:adv-clock}), permanent links (Lemma~\ref{lem:adv-clock}),
rank-cut demands (Lemma~\ref{lem:adv-rankcut}), and departure-floor
demands. Write $F = \sum_{v \in V} 2^{r_v}$ and
$m_{\sigma, i} = |\{v \in V : r_v \ge h_{\sigma, i} + \ell_\sigma\}|$.
\begin{enumerate}
\item \emph{(Telescoping departure-floor bounds)} At any state in which
all recorded departure-floor demands are satisfied (in particular after
frozen completion), provided \eqref{eq:adv-mode1-hyp} or
\eqref{eq:adv-mode2-hyp} holds on every stage up to the updated indices:
\begin{enumerate}
\item For each Mode~I system $\sigma$, writing
$\delta_{\sigma, \min} = \min_i \delta_{\sigma, i, \min}$, the total
rank-volume cost of all departure-floor demands across stages
$i = 0, \ldots, k_\sigma - 1$ is at most
\begin{equation}\label{eq:adv-vol-mode1}
 4 R_{\delta, \sigma}\, 2^{-\ell_\sigma}\, F
 + 8 k_\sigma \!\left(R_{\delta, \sigma}
   + \frac{P_{\mathrm{all}, \sigma}}{\delta_{\sigma, \min}}\right)
   2^{-3 w_\sigma - 4\ell_\sigma}\, n.
\end{equation}
Furthermore, if stage-$i$ rank-cut demands at integer levels
$z \le h_{\sigma, i+1} + \ell_\sigma$ have level multiplicity at most
$m_{\mathrm{cut}, \sigma}$, parameter $C_2 L_{\sigma, i}$
($L_{\sigma, i} \ge L_{\sigma, \min}$), and additive bad-name slack
$\Delta_z \le P_{\mathrm{all}, \sigma} \beta_{\sigma, i}$, then their
additive contribution in~\eqref{eq:adv-cut-vol} summed over all stages
of system $\sigma$ is at most
\begin{equation}\label{eq:adv-vol-cut-bad}
 \frac{16 m_{\mathrm{cut}, \sigma} k_\sigma P_{\mathrm{all}, \sigma}}
      {C_2 L_{\sigma, \min}}\, 2^{-3(w_\sigma + \ell_\sigma)}\, n.
\end{equation}
\item For each Mode~II system $\sigma$, every updated index
$1 \le i \le k_\sigma$ satisfies
$|T_{\sigma, i}| \le 2 k_\sigma m_{\sigma, i} + M_{\sigma, i-1} 2^{-3 w_\sigma}$,
and the total rank-volume cost of all departure-floor demands across
$i = 1, \ldots, k_\sigma$ is at most
\begin{equation}\label{eq:adv-vol-mode2}
 4 k_\sigma\, 2^{-\ell_\sigma}\, F + 4 k_\sigma\, 2^{-2 w_\sigma}\, n.
\end{equation}
\end{enumerate}
\item \emph{(Global volume closure and frozen completion)} Suppose that
at every state where all recorded non-physical demands are satisfied,
the sum of all non-physical rank-volume charges (all permanent links,
all rank-cut demands, and all departure-floor demands across all $S$
systems) is at most $\gamma F + \eta n$ for reals $\gamma, \eta \ge 0$
satisfying
\begin{equation}\label{eq:adv-vol-budget}
 2\gamma + \eta \le \frac{1}{2}.
\end{equation}
Then, on any realization in which the local excess, bad-name, and
degree bounds hold through the current update:
\begin{enumerate}
\item Frozen completion always terminates in finitely many unit
increments and yields ranks with total rank volume
$F^{\mathrm{frz}} \le 2n$.
\item No capacity overflow $|T_{\sigma, i}| > M_{\sigma, i}$ can occur
in any system $\sigma$ and index $i$ (in particular
$T_{\sigma, k_\sigma} = \varnothing$).
\item No vertex can ever reach rank $4X$ (indeed every rank stays
strictly below $X$).
\item Every cleanup (including multi-round election cleanups)
terminates after at most $4nX$ unit increments (and at most $4nX + 1$
phases), and $F \le 2n$ holds at every completed state.
\end{enumerate}
\item \emph{(Non-overlapping local-rank specialization)} If a single
stage system instead resets local physical ranks to $0$ at each stage
with cap $w$, capacities $M_i = \lfloor n 2^{-iw/2} \rfloor$, and
non-physical local volume charges bounded by $\gamma F_i + \eta M_i$
with $2\gamma + \eta \le 1/2$, then every stage $i$ satisfies
$F_i \le 2 M_i$ and has at most $2 M_i 2^{-w}$ cap departures; no
capacity overflow $|T_{i+1}| > M_{i+1}$ occurs whenever
$2 R_\delta(2 M_i 2^{-w} + \beta_i) + 2 E_{\mathrm{bad}} / \delta_{i,\min} \le M_{i+1}$
(in particular when $R_\delta = 1$, $\beta_i = E_{\mathrm{bad}} = 0$,
and $w \ge 6$).
\end{enumerate}
\end{lemma}

\begin{proof}
Since the floors $h_{\sigma, i} = i w_\sigma$ ($i \ge 1$) are distinct positive integers, each $v \in V$ satisfies
$\sum_{i \ge 1 :\, h_{\sigma, i} + \ell_\sigma \le r_v} 2^{h_{\sigma, i}} < 2^{1 - \ell_\sigma + r_v}$. Summing over $v \in V$ yields
\begin{equation}\label{eq:adv-cap-sum}
 \sum_{i=1}^{k_\sigma} 2^{h_{\sigma, i}}\, m_{\sigma, i}
 \le 2^{1 - \ell_\sigma}\, F.
\end{equation}

\paragraph{Part~(1a).}
In stage $i$ of Mode~I system $\sigma$, increments charged to $r_v \ge h_{\sigma, i+1}$ occur at distinct old ranks $< h_{\sigma, i+1}$ and cost $< 2^{h_{\sigma, i+1}}$. By~\eqref{eq:adv-mode1-hyp} and Lemma~\ref{lem:adv-departure}(5) (with $E_{\mathrm{bad}} = P_{\mathrm{all},\sigma} \beta_{\sigma,i}$ and $|B_{\sigma,i}^{\mathrm{cap}}| \le m_{\sigma,i+1}$),
\[
 |T_{\sigma, i+1}|
 \le 2 R_{\delta, \sigma}\, m_{\sigma, i+1}
   + 2\!\left(R_{\delta, \sigma} + \frac{P_{\mathrm{all}, \sigma}}{\delta_{\sigma, \min}}\right) \beta_{\sigma, i}.
\]
By~\eqref{eq:adv-mode1-hyp} and $M_{\sigma,i} \le 4n\, 2^{-h_{\sigma,i}}$,
\begin{equation}\label{eq:adv-bad-scaled}
 2^{h_{\sigma, i}} \beta_{\sigma, i}
 \le 2^{h_{\sigma, i}} M_{\sigma, i}\, 2^{-4(w_\sigma + \ell_\sigma)}
 \le 4n\, 2^{-4(w_\sigma + \ell_\sigma)}
\end{equation}
(directly if $\beta_{\sigma,i} = 0$, since the left-hand side vanishes). Multiplying $|T_{\sigma,i+1}|$ by $2^{h_{\sigma,i+1}} = 2^{h_{\sigma,i}+w_\sigma}$, summing over $0 \le i < k_\sigma$, and applying~\eqref{eq:adv-cap-sum}--\eqref{eq:adv-bad-scaled} yields~\eqref{eq:adv-vol-mode1}. For the additive bad-name rank-cut term in~\eqref{eq:adv-cut-vol}, summing $\sum_{z=1}^{h_{\sigma,i}+w_\sigma+\ell_\sigma} 2^z < 2 \cdot 2^{h_{\sigma,i}+w_\sigma+\ell_\sigma}$ against $2 m_{\mathrm{cut},\sigma} P_{\mathrm{all},\sigma} \beta_{\sigma,i} / (C_2 L_{\sigma,\min})$, applying~\eqref{eq:adv-bad-scaled}, and summing over $k_\sigma$ stages yields~\eqref{eq:adv-vol-cut-bad}.

\paragraph{Part~(1b).}
For an updated index $i \ge 1$ of Mode~II system $\sigma$, let $m_{\sigma,i}^{\mathrm{cross}}$ count crossing-palette mandatory departures (zero under shared crossing colors; at most $|T_{\sigma,i}|/(16 k_\sigma)$ under private palettes of size $16 a k_\sigma$ by~\eqref{eq:arboricity} as in Lemma~\ref{lem:adv-departure}(4)). Telescoping $T_{\sigma,i}$ as in Lemma~\ref{lem:adv-departure}(5) gives $b_{\sigma,i}(|T_{\sigma,i}| - m_{\sigma,i} - m_{\sigma,i}^{\mathrm{cross}}) \le Z_\sigma(T_{\sigma,i})$.
To upper-bound $Z_\sigma(T_{\sigma,i})$, restrict $T_{\sigma,i}$ in each main color $c$ to vertices designated for $c$ upon entering stage $i-1$; since each vertex missed at most $b_{\sigma,i-1}$ designations, this drops $Z_\sigma(T_{\sigma,i})$ by at most $b_{\sigma,i-1}|T_{\sigma,i}|$. In the restricted excess: designated entrants begin in distinct actual trees; lower stages $< i-1$ veto trees meeting $T_{\sigma,i-1}$; by Lemma~\ref{lem:adv-departure}(3), stage-$(i-1)$ edges contribute at most $\excop_{\sigma,i-1}(T_{\sigma,i})$; and edges from stages $\ge i$ or crossing palettes have both endpoints in $T_{\sigma,i}$ and number at most $a|T_{\sigma,i}|$ by~\eqref{eq:arboricity}. Hence
\[
 b_{\sigma,i}\bigl(|T_{\sigma,i}| - m_{\sigma,i} - m_{\sigma,i}^{\mathrm{cross}}\bigr)
 \le b_{\sigma,i-1}|T_{\sigma,i}| + \excop_{\sigma,i-1}(T_{\sigma,i}) + a|T_{\sigma,i}|.
\]
If $|T_{\sigma,i}| \ge M_{\sigma,i-1} 2^{-3w_\sigma}$ (with $M_{\sigma,i-1} \ge 1$; if $M_{\sigma,i-1} = 0$ then $\excop_{\sigma,i-1} = 0$), restricting to registered stage-$(i-1)$ vertices and padding to size $|T_{\sigma,i}| \le M_{\sigma,i-1}$ lets~\eqref{eq:adv-mode2-hyp} give $\excop_{\sigma,i-1}(T_{\sigma,i}) \le C_0 \bar L_\sigma |T_{\sigma,i}|$. Since $b_{\sigma,i} - b_{\sigma,i-1} = \delta_\sigma > 4(C_0+1)\bar L_\sigma$, $a \le \bar L_\sigma$, and $b_{\sigma,i} m_{\sigma,i}^{\mathrm{cross}} \le \frac{1}{16}\delta_\sigma |T_{\sigma,i}|$, we obtain $\frac{11}{16}\delta_\sigma |T_{\sigma,i}| \le i\delta_\sigma m_{\sigma,i}$, so $|T_{\sigma,i}| \le 2 k_\sigma m_{\sigma,i}$. Combining with the complementary case gives $|T_{\sigma,i}| \le 2 k_\sigma m_{\sigma,i} + M_{\sigma,i-1} 2^{-3w_\sigma}$. Multiplying by $2^{h_{\sigma,i}}$, summing over $1 \le i \le k_\sigma$, and applying~\eqref{eq:adv-cap-sum} with $2^{h_{\sigma,i}} M_{\sigma,i-1} 2^{-3w_\sigma} \le 4n\, 2^{-2w_\sigma}$ yields~\eqref{eq:adv-vol-mode2}.

\paragraph{Part~(2).}
For~(2a), let $R^*$ be the maximum of all initial ranks and all recorded cut/floor thresholds. Since link demands $r_v \ge r_u - D$ ($D \ge 0$) never exceed $\max_u r_u$, all ranks stay $\le R^*$ during frozen completion, which therefore terminates in at most $n R^*$ increments at a rank vector $r^{\mathrm{frz}}$ satisfying every recorded non-physical demand. Summing the initial volume $|V| \le n$ plus all increments before and during the freeze: physical demands (none fired during the freeze) cost $\le F^{\mathrm{frz}}/4$ by Lemma~\ref{lem:adv-clock}(4a), while all recorded links, rank cuts, and departure floors obey their bounds at $r^{\mathrm{frz}}$ by monotonicity and part~(1), costing at most $\gamma F^{\mathrm{frz}} + \eta n$. Hence
\[
 \Bigl(\frac{3}{4} - \gamma\Bigr) F^{\mathrm{frz}}
 \le (1 + \eta) n
 \le \Bigl(\frac{3}{2} - 2\gamma\Bigr) n
 = 2\Bigl(\frac{3}{4} - \gamma\Bigr) n
\]
by~\eqref{eq:adv-vol-budget}, and since $\frac{3}{4}-\gamma \ge \frac{1}{2} > 0$, we get $F^{\mathrm{frz}} \le 2n$.

Now~(2b)--(2d) follow immediately:
\begin{itemize}
\item \emph{(2b):} At a putative first overflow with smallest overflowing index $i = i^*_\sigma \ge 1$, every $v \in T_{\sigma,i}$ has $r_v^{\mathrm{frz}} \ge h_{\sigma,i}$, so $2^{h_{\sigma,i}} |T_{\sigma,i}| \le F^{\mathrm{frz}} \le 2n$ gives $|T_{\sigma,i}| \le x/2$ where $x = 4n\, 2^{-h_{\sigma,i}}$. If $x < 1$ then $|T_{\sigma,i}| = 0 = M_{\sigma,i}$; if $x \ge 1$ then $\lfloor x \rfloor \ge x/2$, so $|T_{\sigma,i}| \le \min(n, \lfloor x \rfloor) = M_{\sigma,i}$, contradicting overflow.
\item \emph{(2c):} Any vertex reaching $r_v \ge X$ would yield $F^{\mathrm{frz}} \ge 2^X \ge 4n > 2n$, contradicting~(2a); thus every rank stays $< X < 4X$.
\item \emph{(2d):} By~(2a) and~(2c), every rank stays $< X$ at every round boundary, so cleanup performs at most $nX < 4nX$ unit increments (and hence at most $nX + 1 \le 4nX + 1$ election phases, each phase $\ge 2$ requiring a prior increment); at stability, frozen completion is trivial so $F = F^{\mathrm{frz}} \le 2n$.
\end{itemize}

\paragraph{Part~(3).}
The same volume inequality on $\le M_i$ entrants gives $F_i \le 2M_i$, so at most $2 M_i 2^{-w}$ vertices reach cap $w$, and~\eqref{eq:adv-depart-size} bounds $|T_{i+1}|$ as claimed. When $R_\delta = 1$, $\beta_i = E_{\mathrm{bad}} = 0$, and $w \ge 6$, put $y = n 2^{-(i+1)w/2}$: if $y < 1$ then $M_i < 2^{w/2}$ and $|T_{i+1}| \le 4 M_i 2^{-w} < 4 \cdot 2^{-w/2} \le \frac{1}{2}$, so $|T_{i+1}| = 0 = M_{i+1}$; if $y \ge 1$ then $M_{i+1} = \lfloor y \rfloor \ge y/2 \ge \frac{1}{2} M_i 2^{-w/2} \ge 4 M_i 2^{-w} \ge |T_{i+1}|$.
\end{proof}

\begin{lemma}[Standard rank-volume closure and derandomization]\label{lem:adv-standard-closure}
Fix integer ceilings $n\ge 2$ and $a\ge 2$ and a prefix-closed family
$\mathcal{F}_{n,a}$ of adaptive streams on $[n]$ of arboricity at most
$a$ (optionally subject to an ambient degree ceiling $\Delta_{\mathrm{in}}$).
Suppose a randomized online trial on $\mathcal{F}_{n,a}$ using at most
$C$ colors (and optionally passing a residual substream of maximum
degree at most $\Delta_{\mathrm{out}}$) runs $S\ge 0$ concurrent
Mode~I/II stage systems (alongside any local departure-floor, permanent
rank-cut, or link demands) on a shared physical rank process
$E_{\mathrm{phys}}$ (Lemma~\ref{lem:adv-clock}) such that, until any
first probabilistic stopping failure:
\begin{enumerate}
  \item all non-physical rank-volume charges across all concurrent
        systems and local appointments (permanent links, permanent rank
        cuts, two-cut closures, and departure-floor demands) sum to at
        most $\gamma F + \eta n$ with $2\gamma + \eta \le \frac{1}{2}$
        at every frozen-completed state;
  \item on every non-failing realization, every color class remains a
        forest globally (e.g., via Lemma~\ref{lem:adv-departure}(3)--(4),
        disjoint decreasing-time private crossing palettes, or an
        explicit color-class invariant); and
  \item against every deterministic adaptive adversary on
        $\mathcal{F}_{n,a}$, the union probability of all stopped
        probabilistic failure events is strictly less than~$1$.
\end{enumerate}
Then on every non-failing realization no stage capacity overflow occurs,
every vertex rank remains strictly below $X$, every multi-round cleanup
terminates in at most $4nX$ unit increments with $F\le 2n$, and every
real color class remains a forest globally. Moreover, by
Proposition~\ref{prop:toolkit-minimax} (and Lemma~\ref{lem:game} with
the pass action when a residual substream is exported), there exists a
deterministic online forest-partitioning algorithm on $\mathcal{F}_{n,a}$
using at most $C$ colors (and exporting a residual substream of maximum
degree at most $\Delta_{\mathrm{out}}$ at every prefix).
\end{lemma}
\begin{proof}
Condition~(1) verifies~\eqref{eq:adv-vol-budget} of
Lemma~\ref{lem:adv-volume}(2), yielding capacity safety,
$\max_v r_v < X$, cleanup termination, and $F\le 2n$ on every
non-failing realization; condition~(2) gives global forest legality.
Condition~(3) guarantees strictly positive success probability against
every deterministic adaptive adversary on $\mathcal{F}_{n,a}$, so
Proposition~\ref{prop:toolkit-minimax} (with the finite-game pass
extension noted in Section~\ref{subsec:adv-moment}) yields the claimed
deterministic algorithm.
\end{proof}

\section{Deterministic star filters and local information bounds}
\label{sec:adv-filters}

This section collects the deterministic filtering
and information-theoretic tools used across Parts~II--IV, retaining the
standing ceilings $n,a$ and parameters~\eqref{eq:adv-params} of
Section~\ref{subsec:adv-moment} (with $\log$ denoting the natural
logarithm in this section unless a base is indicated). Offline
outdegree-$a$ orientations are used solely to bound realized sums,
never to condition future random choices.

\subsection{Posterior star filter and cut-stable information bounds}
\label{sec:adv-psf}

Consider a finite adaptive sequence of directed issues $x\to y$ (spokes) on a finite universe whose underlying physical multigraph has arboricity $\le a$ ($a\ge 1$) and maximum degree $\le\Delta_{\max}$ (with multiplicities). Each draw $x\to y$ has an initial menu of $\ge p\ge 1$ distinct colors, each placing the spoke into a permanent single-color \emph{batch} at center $y$ with \emph{distinct issuers} (an issuer may use a color in different batches), with every earlier spoke occurring in at most one offered option. Spokes are permanently \emph{certified} at or after creation (e.g., immediately, or upon interval-vote crossing of $y$ before $z$) so that: (1)~every earlier spoke in any offered batch is already certified before the draw; and (2)~each issuer has $\le D_{\mathrm{cert}}$ certified spokes overall. External procedures may interleave arbitrarily and the adversary may stop at any prefix. Writing $A_b$ for batch $b$'s issuers, define $Z_{\mathrm{leaf}}(W):=\sum_b(|A_b\cap W|-1)_+$.

\begin{theorem}[Posterior Star Filter]
\label{thm:adv-psf}
In the certified-spoke game above, for every fixed real parameter
$M\ge 2$, there is a deterministic online filter deleting at most one
eighth of each initial menu such that along every history of surviving
choices, simultaneously at every prefix and for every set $W$ of
names,
\begin{equation}\label{eq:adv-psf}
  Z_{\mathrm{leaf}}(W)
  \le C_{\mathrm{psf}}
    \left(a + \frac{a D_{\mathrm{cert}} M}{p}
          + \frac{\log(2+\Delta_{\max})}{\log M}\right)|W|,
\end{equation}
where $C_{\mathrm{psf}}>0$ is an absolute constant. More generally,
for any fixed deletion fraction $\rho\in(0,1)$ in place of $1/8$, the
same bound holds with $C_{\mathrm{psf}}$ depending only on $\rho$.
\end{theorem}

The proof of Theorem~\ref{thm:adv-psf} proceeds by ruling out a finite
losing decision tree using five standalone lemmas, stated below in
general form so that later guarded-matching arguments can invoke them
directly.

\begin{lemma}[Inverse-probability reweighting on a decision tree]
\label{lem:adv-reweight}
Let $\mathcal{T}$ be a finite rooted decision tree in which certain
internal nodes are designated as \emph{choice nodes}. Each choice node
$u$ has a nonempty set of children $\mathcal{C}(u)$ and an associated
nonnegative function $X_u\ge 0$ on the leaves of the subtree rooted at
$u$, while every non-choice internal node has a fixed probability
distribution over its children (in particular, a single deterministic
continuation). Then there exists a probability distribution $\Prb$ on
the leaves of $\mathcal{T}$, agreeing with the prescribed
distributions at all non-choice nodes, such that at every choice node
$u$ reached with positive probability, either $\Exp[X_u\mid u]=0$, or
$\Exp[X_u\mid u]>0$ and the $X_u$-tilted child law
\[
  q_u(c)
  := \frac{\Exp[X_u\,\ind_{\{\mathrm{child}=c\}}\mid u]}
          {\Exp[X_u\mid u]}
  \qquad (c\in\mathcal{C}(u))
\]
is uniform on $\mathcal{C}(u)$, that is, $q_u(c)=1/|\mathcal{C}(u)|$
for every $c\in\mathcal{C}(u)$.
\end{lemma}
\begin{proof}
Construct transition probabilities bottom up. At a choice node $u$ with child values $\mu_c:=\Exp[X_u\mid c]\ge0$, if $\mu_{c_0}=0$ for some $c_0\in\mathcal{C}(u)$, put probability $1$ on $c_0$ (giving $\Exp[X_u\mid u]=0$). Otherwise all $\mu_c>0$, and setting $\pi_u(c):=(1/\mu_c)/\sum_{c'\in\mathcal{C}(u)} (1/\mu_{c'})$ makes $\pi_u(c)\mu_c=(\sum_{c'} 1/\mu_{c'})^{-1}>0$ independent of $c$, so $q_u(c)=1/|\mathcal{C}(u)|$. Inducting to the root yields $\Prb$.
\end{proof}

Next we decompose a growing multigraph in reverse chronological order
so that every remaining block excludes sparse cuts.

\begin{lemma}[Reverse sparse-cut decomposition]
\label{lem:adv-reverse-cut}
Let $G_0\subseteq G_1\subseteq\dots\subseteq G_T=G$ be a growing
sequence of undirected multigraphs on a finite nonempty vertex set $W$
of size $s=|W|$, starting from the empty graph $G_0$ and adding at
most one edge $e_t$ at each step $t=1,\dots,T$, with final edge count
$m=|E(G)|$ (counting multiplicities). Fix a real threshold $K\ge 1$
and define vertex weights
\[
  d(v) := 1 + \frac{\degop_G(v)}{K} \qquad (v\in W),
  \qquad
  d(A) := \sum_{v\in A} d(v) \qquad (A\subseteq W).
\]
Starting from the trivial partition $\{W\}$ at time $T$ and working
backwards from $t=T$ down to $t=0$, repeatedly split any current block
$C$ into two nonempty parts $A,B$ ($C=A\sqcup B$) whenever the
internal cut in $G_t$ satisfies
\begin{equation}\label{eq:adv-sparse-cut}
  e_{G_t}(A,B) < K \min\{d(A), d(B)\}^{2/3},
\end{equation}
using a fixed deterministic tie-breaking rule until no block admits
such a split; denote the resulting stable partition by $\mathcal{P}_t$,
and then delete $e_t$ (if present) before repeating splits at $t-1$.
Call an added edge $e_t=uv$ \emph{retained} if $u$ and $v$ lie in the
same block of $\mathcal{P}_t$, and \emph{unretained} otherwise, and
let $F_t\subseteq G_t$ be the subgraph of retained edges added through
step $t$. Then:
\begin{enumerate}
  \item For every $t\in\{0,\dots,T\}$ and every block
    $C\in\mathcal{P}_t$, we have $\degop_{G_t[C]}(v)\le K d(v)$ for
    all $v\in C$ and
    $e_{G_t}(A,B)\ge K\min\{d(A),d(B)\}^{2/3}$ for every nontrivial
    bipartition $C=A\sqcup B$.
  \item The partitions $\mathcal{P}_0,\mathcal{P}_1,\dots,\mathcal{P}_T$
    coarsen in forward time, and every connected component of $F_t$ is
    contained in a single block of $\mathcal{P}_t$.
  \item The number of unretained edges satisfies
    \[
      \#\{\text{unretained edges}\}
      \le 5 K \sum_{v\in W} d(v)^{2/3}
      \le 5 K s^{1/3}\left(s + \frac{2m}{K}\right)^{2/3}.
    \]
    Consequently, for every $\varepsilon\in(0,1)$,
    \begin{equation}\label{eq:adv-unretained}
      \#\{\text{unretained edges}\}
      \le \varepsilon m
        + \left(5 + \frac{2000}{27\varepsilon^2}\right) K s.
    \end{equation}
  \item At most $s-1$ retained edges join distinct connected
    components of $F_{t-1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Items~(1), (2), and~(4) are immediate: $\degop_{G_t[C]}(v)\le\degop_G(v)\le K d(v)$, stability forbids~\eqref{eq:adv-sparse-cut}, $\mathcal{P}_{t-1}$ refines $\mathcal{P}_t$ (so every retained edge $e_r$ with $r\le t$ stays inside one block of $\mathcal{P}_t$), and at most $s-1$ retained edges merge components of $F_t$.

For~(3), every unretained edge $e_t$ is cut by some split $C=A \sqcup B$ (with $d(A)\le d(B)$) at a time $t'\ge t$ while present in $G_{t'}$. Charge its $<K d(A)^{2/3}$ cut edges across $A$ by assigning $K d(v) d(A)^{-1/3}$ to each $v\in A$. Since $d(C)\ge2 d(A)$, each time $v$ is charged in reverse order its block weight drops by at least half, ending at $\ge d(v)$; hence $v$'s total charge is at most $\sum_{j=0}^\infty K d(v)(2^j d(v))^{-1/3}=(1-2^{-1/3})^{-1} K d(v)^{2/3}\le5 K d(v)^{2/3}$. Summing over $v\in W$ and applying H\"older's inequality with $d(W)=s+2m/K$ gives
\[
  \#\{\text{unretained edges}\}
  \le 5K \sum_{v \in W} d(v)^{2/3}
  \le 5K s^{1/3}\left(s + \frac{2m}{K}\right)^{2/3}
  \le 5Ks + 5 \cdot 2^{2/3}(Ks)^{1/3} m^{2/3}.
\]
Applying Young's inequality $x^{1/3}y^{2/3}\le\frac{1}{3}x+\frac{2}{3}y$ with $y=\frac{3\varepsilon}{2} m$ and $x=\frac{2000}{9\varepsilon^2} Ks$ gives~\eqref{eq:adv-unretained}.
\end{proof}

Cut-stability controls the oscillation of any real function on a block
in terms of its truncated-quadratic edge energy.

\begin{lemma}[Oscillation inside a cut-stable block]
\label{lem:adv-oscillation}
Let $H$ be an undirected multigraph on a finite nonempty vertex set
$C$, let $K\ge 1$, and let vertex weights $d(v)\ge 1$ ($v\in C$)
satisfy $\degop_H(v)\le K d(v)$ for all $v\in C$ and
$e_H(A,B)\ge K\min\{d(A),d(B)\}^{2/3}$ for every nontrivial
bipartition $C=A\sqcup B$. For any function $f:C\to\R$, define
\[
  E_H(f)
  := \sum_{uv\in E(H)} \min\bigl\{|f(u)-f(v)|,\ (f(u)-f(v))^2\bigr\}
\]
(counting edges with multiplicity). Then
\begin{equation}\label{eq:adv-oscillation}
  \max_{v\in C} f(v) - \min_{v\in C} f(v)
  \le 26\left(\frac{E_H(f)}{K} + \sqrt{\frac{E_H(f)}{K}}\right).
\end{equation}
\end{lemma}
\begin{proof}
Assume $|C|\ge2$ and let $m_*$ be a weighted median of $f$ on $(C,d)$; by symmetry (replacing $f$ by $-f$) it suffices to show $m_*-\min_C f\le13(E_H(f)/K+\sqrt{E_H(f)/K})$. For $\tau\in(\min_C f,m_*)$, set $A_\tau:=\{v\in C : f(v)<\tau\}$ (so $1\le d(A_\tau)\le d(C)/2$) and $I_j:=\{\tau\in(\min_C f,m_*) : 2^j\le d(A_\tau)<2^{j+1}\}$ for $j\ge0$. Letting $U_j:=\bigcup_{\tau\in I_j} A_\tau$ and $F_j$ be the edges incident to $U_j$, finiteness and nesting give $d(U_j)<2^{j+1}$, so $|F_j|\le K d(U_j)<K 2^{j+1}$. Integrating cut-stability over $I_j$ and splitting $F_j$ at $\delta_e:=|f(u)-f(v)|\ge1$ vs.\ $<1$ (applying Cauchy--Schwarz to the latter) gives
\[
  K 2^{2j/3}|I_j|
  \le \int_{I_j} e_H(A_\tau, C \setminus A_\tau)\,d\tau
  \le \sum_{e \in F_j} \delta_e
  \le E_H(f) + \sqrt{|F_j| E_H(f)}
  \le E_H(f) + \sqrt{K 2^{j+1} E_H(f)}.
\]
Dividing by $K 2^{2j/3}$ and summing over $j\ge0$ (using $(1-2^{-2/3})^{-1}<2.71$ and $\sqrt{2}(1-2^{-1/6})^{-1}<12.97$) bounds $m_*-\min_C f$ by $13(E_H(f)/K+\sqrt{E_H(f)/K})$.
\end{proof}

We now set up two posterior information accounts on a finite observation tree $\mathcal{T}$ with law $\Prb$, history $\mathcal{F}_{t-1}$, and $t$th observation $c_t$ ($1\le t\le T$). Each leaf determines a name subset $W$ ($s=|W|$) and weights $w_v\ge 1$ ($v\in W$, $w(W):=\sum_{v\in W}w_v$). Given $\mathcal{F}_{t-1}$, define
\[
  \mu_v:=\Exp[\ind_{\{v\in W\}}w_v\mid\mathcal{F}_{t-1}],
  \qquad
  q_v(c):=\frac{\Exp[\ind_{\{v\in W\}}w_v\ind_{\{c_t=c\}}\mid\mathcal{F}_{t-1}]}{\mu_v}
  \quad (\mu_v>0).
\]
For leaf-measurable $E$, set $p_E:=\Prb(E\mid\mathcal{F}_{t-1})$, $q_E(c):=\Prb(c_t=c\mid E,\mathcal{F}_{t-1})$ ($p_E>0$), and $p_v:=\Prb(v\in W\mid\mathcal{F}_{t-1})$, so $E\subseteq\{v\in W\}\implies p_E\le p_v\le\mu_v$. Define $\phi(t):=\log t+1/t-1\ge 0$ ($t>0$, increasing on $[1,\infty)$ with $\phi(1)=0$). After each observation $t$, an $\mathcal{F}_t$-measurable list of \emph{candidate links} between distinct names is revealed, with each name incident to $\le L_{\max}$ candidate occurrences along any path.

\begin{lemma}[Edge KL potential and endpoint-difference charge]
\label{lem:adv-edge-info}
In the observation-tree model above, let
$G_0\subseteq G_1\subseteq\dots\subseteq G_T=G$ be a growing
multigraph on $W$ (with $m=|E(G)|$) such that every edge added to $G$
at step $t$ is a candidate link listed just after observation $t$ with
both endpoints in $W$. For each candidate link occurrence $e=\{u,v\}$
listed after step $t$, let $E_e$ be the event that $e$ is selected
into $G$ at step $t$. Then for every real $\alpha>0$,
\begin{equation}\label{eq:adv-edge-info}
  \Exp\left[\sum_{t=1}^T \sum_{e=uv\in E(G_{t-1})}
    \left(\phi\!\left(\frac{q_{E_e}(c_t)}{q_u(c_t)}\right)
        + \phi\!\left(\frac{q_{E_e}(c_t)}{q_v(c_t)}\right)\right)\right]
  \le 2\alpha\,\Exp[m] + \mathrm{e}^{-\alpha} L_{\max}\,\Exp[w(W)],
\end{equation}
where $q_{E_e},q_u,q_v$ are evaluated just before observation $t$.
Moreover, at every step $t$ on any positive-probability path, putting
$f_t(v):=\log q_v(c_t)$ for $v\in W$, the inner sum in
\eqref{eq:adv-edge-info} satisfies
\begin{equation}\label{eq:adv-edge-energy}
  \sum_{e=uv\in E(G_{t-1})}
    \left(\phi\!\left(\frac{q_{E_e}(c_t)}{q_u(c_t)}\right)
        + \phi\!\left(\frac{q_{E_e}(c_t)}{q_v(c_t)}\right)\right)
  \ge \frac{1}{6} \sum_{uv\in E(G_{t-1})}
    \min\bigl\{|f_t(u)-f_t(v)|,\ (f_t(u)-f_t(v))^2\bigr\}.
\end{equation}
\end{lemma}
\begin{proof}
For any leaf-measurable $E\subseteq\{v\in W\}$ with $p_E>0$ at history $\mathcal{F}_{t-1}$, we have $\mu_v\ge p_E>0$ and $\sum_{c:q_E(c)>0} q_v(c)\le1$, so $\Exp[\phi(q_E(c_t)/q_v(c_t))\mid E,\mathcal{F}_{t-1}]\le\mathrm{KL}(q_E\|q_v)$. By Bayes' rule, $p_E^+/\mu_v^+=(p_E/\mu_v)(q_E(c)/q_v(c))$, so $\mathrm{KL}(q_E\|q_v)=\Exp[\log(p_E^+/\mu_v^+)-\log(p_E/\mu_v)\mid E,\mathcal{F}_{t-1}]$. Telescoping over $t'>t$ from a step $t$ where $E$ is specified and using $\log(p_E^{\mathrm{leaf}}/\mu_v^{\mathrm{leaf}})=\log(1/w_v)\le0$ on $E$, multiplying by $p_E$ bounds the conditional expected future charge of $E$ at $v$ by $p_E \log(\mu_v / p_E)$.

Applying $\log u\le u$ at $u=z \mathrm{e}^{-\alpha}/t$ yields, for all $t,z,\alpha>0$,
\begin{equation}\label{eq:adv-tlog}
  t \log \frac{z}{t}
  = \alpha t + t \log \frac{z \mathrm{e}^{-\alpha}}{t}
  \le \alpha t + z \mathrm{e}^{-\alpha}.
\end{equation}
Applying~\eqref{eq:adv-tlog} to $p_{E_e}\log(\mu_u/p_{E_e})+p_{E_e}\log(\mu_v/p_{E_e})\le2\alpha p_{E_e}+\mathrm{e}^{-\alpha}(\mu_u+\mu_v)$ for each candidate link $e=\{u,v\}$ listed at step $t$, summing over all $(t,e)$, and taking expectations: the $2\alpha p_{E_e}$ terms sum to $2\alpha\,\Exp[m]$, while $\mathcal{F}_t$-measurability of the listed links lets us replace $\mu_x$ by $\ind_{\{x\in W\}} w_x$, bounding the second sum by $\mathrm{e}^{-\alpha} L_{\max} \Exp[w(W)]$ and proving~\eqref{eq:adv-edge-info}.

For~\eqref{eq:adv-edge-energy}, minimizing $g(\lambda):=\phi(\lambda/u)+\phi(\lambda/v)$ over $\lambda>0$ gives $\lambda=(u+v)/2$ and minimum $h(|\log u-\log v|)$, where $h(s):=2\log\cosh(s/2)$. Since $h(0)=0$, $h'(0)=0$, $h''(s)=\frac{1}{2}\operatorname{sech}^2(s/2)>1/3$ on $[0,1]$, and $h(1)>0.24>1/6$ with $h$ convex, we have $h(s)\ge\frac{1}{6}\min\{s,s^2\}$, whence
\begin{equation}\label{eq:adv-phi-pair}
  \phi(\lambda/u)+\phi(\lambda/v)
  \ge 2\log\cosh\!\left(\frac{\log u-\log v}{2}\right)
  \ge \frac{1}{6}\min\bigl\{|\log u-\log v|,\ (\log u-\log v)^2\bigr\}.
\end{equation}
Setting $\lambda=q_{E_e}(c_t)$, $u=q_u(c_t)$, $v=q_v(c_t)$ gives~\eqref{eq:adv-edge-energy}.
\end{proof}

\begin{lemma}[Rooted-component information potential]
\label{lem:adv-rooted-comp}
In the observation-tree model of Lemma~\ref{lem:adv-edge-info}, let
$F_0\subseteq F_1\subseteq\dots\subseteq F_T$ be a growing spanning
subgraph on $W$ (starting from the empty graph $F_0$) such that every
edge added to $F$ at step $t$ belongs to the candidate links listed
just after observation $t$. Process the candidate links listed at each
step $t$ in a fixed $\mathcal{F}_t$-measurable order. On each leaf,
take the spanning forest of edges of $F_T$ that merge two distinct
earlier components, orient each final tree toward one deterministically
chosen root, and assign every prefix component $A$ its unique root
$r(A)$ induced by this orientation.

Let $\mathcal{R}_{t-1}$ be the realized set of rooted components
$A=(V_A,r(A))$ of $F_{t-1}$. Optionally, attach to each $v\in W$ a
leaf-measurable singleton decoration $\delta_v$ from a finite set of size at
most $2^{B_{\mathrm{dec}}}$ ($B_{\mathrm{dec}}\ge 0$; default
$B_{\mathrm{dec}}=0$), and refine each prefix component $A$ into a
\emph{decorated rooted component}
$\widehat{A}=(V_A,r(A),(\delta_x)_{x\in V_A},\mathcal{H}(A))$ carrying its
decorations and a merger-determined label $\mathcal{H}(A)$ (e.g.\ its list of
merging edges with their step dates and within-batch indices) that is uniquely
determined at every merger by the two merged decorated components and the
oriented candidate link (with its known step and batch index); omit both when
$B_{\mathrm{dec}}=0$ and $\mathcal{H}\equiv\varnothing$. For each (possibly decorated) component $A$, write
$p_A:=\Prb(A\in\mathcal{R}_{t-1}\mid\mathcal{F}_{t-1})$ and $q_A$ for
the law of $c_t$ conditional on $\mathcal{F}_{t-1}$ and
$A\in\mathcal{R}_{t-1}$ (writing $r(A)$ for its root). Then
for every real $\alpha>0$,
\begin{equation}\label{eq:adv-rooted-comp}
  \begin{aligned}
    \Exp\left[\sum_{t=1}^T\sum_{A\in\mathcal{R}_{t-1}}
      \phi\!\left(\frac{q_A(c_t)}{q_{r(A)}(c_t)}\right)\right]
    &\le \Exp\left[\sum_{t=1}^T\sum_{A\in\mathcal{R}_{t-1}}
      \mathrm{KL}\bigl(q_A\|q_{r(A)}\bigr)\right]\\
    &\le \Phi_0 + (B_{\mathrm{dec}}\log 2 + \alpha + 2)\,\Exp[s]
      + \mathrm{e}^{-\alpha} L_{\max}\,\Exp[w(W)],
  \end{aligned}
\end{equation}
where $\Phi_0:=\sum_v p_v\log(\mu_v/p_v)$ is evaluated at the root of
$\mathcal{T}$. In particular, $\Phi_0=0$ when $w_v\equiv 1$, and
$\Phi_0\le\min\bigl\{(\log W_{\max})\,\Exp[s],\,\Exp[w(W)-s]\bigr\}$
whenever $1\le w_v\le W_{\max}$.
\end{lemma}
\begin{proof}
Whenever an edge $uv$ merges two (possibly decorated) components $A\ni u$ and $B\ni v$, the final-tree orientation forces one side (say $A$) to retain its root $r=r(A)$ while the other side's root is the merging endpoint $r(B)=v$, and the merged decorated component $C$ is uniquely determined by $(A,B)$ and the oriented candidate link $v\to u$ (with its $\mathcal{F}_t$-known step and batch index). Define the nonnegative potential $\Phi:=\sum_{A:\,p_A>0} p_A \log(\mu_{r(A)}/p_A)$ (nonnegative since $p_A\le p_{r(A)}\le\mu_{r(A)}$). Initially $F_0$ consists of decorated singletons $(\{v\},v,\delta_v,\mathcal{H}(\{v\}))$ for $v\in W$; writing $p_{(v,\delta)}$ for their probabilities (summing to $p_v$ over at most $2^{B_{\mathrm{dec}}}$ choices of $\delta$), concavity of $x\mapsto x\log(1/x)$ gives $\sum_\delta p_{(v,\delta)}\log(p_v/p_{(v,\delta)})\le (B_{\mathrm{dec}}\log 2)\,p_v$, so the initial potential is at most $\Phi_0 + (B_{\mathrm{dec}}\log 2)\,\Exp[s]$, where $\Phi_0=\sum_v p_v \log(\mu_v/p_v)$ vanishes for $w_v \equiv 1$ and is at most $\min\{(\log W_{\max})\Exp[s],\,\Exp[w(W)-s]\}$ by $\mu_v\le W_{\max} p_v$ and $\log x\le x-1$.

At observation $t$ (before updating components), Bayes' rule $p_A'=p_A q_A(c)/q(c)$ and $\mu_r'=\mu_r q_r(c)/q(c)$ gives $\Phi-\sum_c q(c)\Phi'=\sum_A p_A\,\mathrm{KL}(q_A\|q_{r(A)})$, whose expectation is the middle term of~\eqref{eq:adv-rooted-comp} (and upper-bounds the $\phi$-sum as in Lemma~\ref{lem:adv-edge-info}).

After observation $t$, process its candidate links $e=\{u,v\}$ in $\mathcal{F}_t$-measurable order (with all $\mu_x$ fixed), decomposing $\Phi^+-\Phi$ into:
\begin{itemize}
  \item \emph{Persistence:} An unmerged component $A$ with persistence mass $p_A^{\mathrm{pers}}\le p_A^+$ contributes $p_A^{\mathrm{pers}}\log(p_A/p_A^+)\le p_A^{\mathrm{pers}}\log(p_A/p_A^{\mathrm{pers}})\le p_A-p_A^{\mathrm{pers}}$ (by $\log x\le x-1$). Summing over $A$ equals twice the conditional merger probability at $e$, totaling at most $2\,\Exp[s-1]\le2\,\Exp[s]$ across the tree.
  \item \emph{Mergers:} A merger of $A\ni u$ (surviving root $r=r(A)$) and $B$ (losing root $r(B)=v$) into the uniquely determined merged component $C$ of conditional mass $t>0$ has $p_C^+\ge t$; $\mu_r$ cancels and~\eqref{eq:adv-tlog} gives net contribution
    \[
      t\log\frac{p_A p_B}{\mu_v p_C^+}
      \le t\log\frac{p_A p_B}{\mu_v t}
      \le \alpha t + \mathrm{e}^{-\alpha}\frac{p_A p_B}{\mu_v}.
    \]
    By component disjointness on each leaf (even across distinct decorations), $\sum_{A:\,u\in V_A} p_A\le p_u\le\mu_u$ and $\sum_{B:\,r(B)=v} p_B\le p_v\le\mu_v$, so summing $p_A p_B / \mu_v$ over all $(A,B)$ merging via $v\to u$ gives at most $\mu_u$; summing both orientations yields $\mathrm{e}^{-\alpha}(\mu_u+\mu_v)$.
\end{itemize}
Taking expectations over all candidate links, the $\alpha t$ terms sum to at most $\alpha\,\Exp[s]$, and the $\mathrm{e}^{-\alpha}(\mu_u+\mu_v)$ terms sum to at most $\mathrm{e}^{-\alpha} L_{\max} \Exp[w(W)]$ as in Lemma~\ref{lem:adv-edge-info}. Telescoping $\Phi$ with $\Phi_{\mathrm{final}}\ge0$ yields~\eqref{eq:adv-rooted-comp}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:adv-psf}]
We prove $\rho=1/8$ (replacing $8$ by $1/\rho$ handles general $\rho\in(0,1)$). If no deterministic filter deleting at most $1/8$ of each menu enforces~\eqref{eq:adv-psf} for a constant $C_{\mathrm{psf}}$ chosen below, finiteness and backward induction yield a finite losing decision tree $\mathcal{T}$ whose non-choice steps are deterministic, whose choice nodes $u$ (on draw $x\to y$) each have $|\mathcal{C}(u)|\ge p/8$ losing children, and whose leaves $\ell$ each exhibit a nonempty witness $W=W(\ell)$ ($s=|W|\ge1$) with $m=Z_{\mathrm{leaf}}(W)$ strictly violating~\eqref{eq:adv-psf}.

Applying Lemma~\ref{lem:adv-reweight} with $X_u:=\ind_{\{x\in W\}}$ gives a leaf distribution $\Prb$ such that at every reached choice node with $p_x>0$, $q_x$ is uniform on $\mathcal{C}(u)$, so
\begin{equation}\label{eq:adv-psf-unif}
  q_x(c) \le \frac{8}{p} \qquad \text{for every } c\in\mathcal{C}(u).
\end{equation}
On each leaf, build $G_0\subseteq\cdots\subseteq G_T=G$ on $W$ by adding an edge $xz$ whenever draw $x\to y$ ($x\in W$) hits a batch whose immediately preceding member from $W$ is $z$; then $|E(G)|=m$. Listing all pairs $\{x,z\}$ (over earlier issuers $z$ in the chosen batch) as candidate links after step $t$ gives at most $L_{\max}:=\Delta_{\max}^2$ candidate incidences per vertex.

Set $H_0:=\log(2+\Delta_{\max})\ge\log 2$ and $K:=C_0(1+H_0/\log M)$ (for $C_0\ge1$ chosen below). Lemma~\ref{lem:adv-reverse-cut} ($\varepsilon=1/8$) gives partitions $\mathcal{P}_t$, retained subgraphs $F_t$, at most $m/8+C' K s$ unretained edges ($C'=4746$), and at most $s-1$ retained merging edges. Lemmas~\ref{lem:adv-edge-info} and~\ref{lem:adv-rooted-comp} with $w_v \equiv 1$ ($\Phi_0=0$) and $\alpha=2H_0$ (so $\mathrm{e}^{-2H_0} L_{\max}\le1$) yield, writing $D_{\mathrm{edge}}(t)$ for the inner sum of~\eqref{eq:adv-edge-info},
\begin{equation}\label{eq:adv-psf-edge}
  \Exp\left[\sum_{t=1}^T D_{\mathrm{edge}}(t)\right]
  \le 4H_0\,\Exp[m] + \Exp[s]
  \le 6H_0\,\Exp[m+s]
\end{equation}
and
\begin{equation}\label{eq:adv-psf-comp}
  \Exp\left[\sum_{t=1}^T \sum_{A\in\mathcal{R}_{t-1}}
    \phi\!\left(\frac{q_A(c_t)}{q_{r(A)}(c_t)}\right)\right]
  \le (2H_0+3)\,\Exp[s]
  \le 7H_0\,\Exp[s].
\end{equation}

Partition the $m$ edges $e_t=xz$ of $G$ (on draw $x\to y$ with color $c_t$) into five cases:
\begin{enumerate}
  \item \emph{Unretained:} $\le m/8+C'Ks$ by Lemma~\ref{lem:adv-reverse-cut}(3).
  \item \emph{Retained merging:} $\le s-1$ by Lemma~\ref{lem:adv-reverse-cut}(4).
  \item \emph{Retained nonmerging with $q_A(c_t)\le8M/p$}, where $A\in\mathcal{R}_{t-1}$ contains $x,z$: conditional on $\mathcal{F}_{t-1}$ and $\{A\in\mathcal{R}_{t-1}\}$, at most $n_A(y)$ (certified spokes from $A$ to $y$) options hit $A$, so the conditional hit probability is $\le\min\{1,8M n_A(y)/p\}\le\min\{1,8M n_W(y)/p\}$. Taking expectations and orienting each realized leaf's physical multigraph offline with outdegree $\le a$, draws paid by $x_t\in W$ number $\le as$ (bound $1$), while draws paid by $y_t$ hit each of the $\le D_{\mathrm{cert}} s$ certified spokes from $W$ at most $a$ times (bound $8M n_W(y_t)/p$), yielding expectation at most $(a+8a D_{\mathrm{cert}} M / p)\,\Exp[s]$.
  \item \emph{Retained nonmerging with $q_A(c_t)>8M/p$ and $q_{r(A)}(c_t)<8\sqrt{M}/p$:} here $q_A(c_t)/q_{r(A)}(c_t)>\sqrt{M}\ge\sqrt{2}$. Since $\phi(\mathrm{e}^u)/u$ increases for $u>0$, $\phi(q_A(c_t)/q_{r(A)}(c_t))\ge\phi(\sqrt{M})\ge\frac{\phi(\sqrt{2})}{\log\sqrt{2}}\log\sqrt{M}\ge\frac{1}{14}\log M$, so~\eqref{eq:adv-psf-comp} bounds the expected count by $\frac{98 H_0}{\log M}\,\Exp[s]\le98 K\,\Exp[s]$.
  \item \emph{Retained nonmerging with $q_A(c_t)>8M/p$ and $q_{r(A)}(c_t)\ge8\sqrt{M}/p$:} by~\eqref{eq:adv-psf-unif}, $f_t(r(A))-f_t(x)\ge\frac{1}{2}\log M$, with $x,r(A)$ in the same block $C\in\mathcal{P}_{t-1}$ (Lemma~\ref{lem:adv-reverse-cut}(2)). Letting $\theta:=E_{G_{t-1}[C]}(f_t)/K$, Lemma~\ref{lem:adv-oscillation} gives $26(\theta+\sqrt{\theta})\ge\frac{1}{2}\log M$, forcing $\theta\ge\frac{\log 2}{10816}\log M$ in both cases $\theta\ge1$ and $\theta<1$. By~\eqref{eq:adv-edge-energy}, $D_{\mathrm{edge}}(t)\ge\frac{1}{6} K\theta\ge c_1 K \log M\ge c_1 C_0 H_0$ ($c_1:=\frac{\log 2}{64896}$), so~\eqref{eq:adv-psf-edge} bounds the expected count by $\frac{6}{c_1 C_0}\,\Exp[m+s]$.
\end{enumerate}

Summing Cases~1--5 and choosing $C_0:=\lceil 48/c_1 \rceil$ (so $\frac{1}{8}+\frac{6}{c_1 C_0}\le\frac{1}{4}$), subtracting $\frac{1}{4}\Exp[m]$, multiplying by $4/3$, and absorbing constants into $O(a)$ yields $\Exp[m]\le C_{\mathrm{psf}}(a+a D_{\mathrm{cert}} M / p+H_0/\log M)\,\Exp[s]$ for an absolute constant $C_{\mathrm{psf}}$, contradicting the violation at every leaf ($s\ge1$).
\end{proof}

\subsection{Higher-moment hit tails, singleton filters, and forwarded parents}
\label{sec:adv-star-tools}

We next record three sharp counting estimates used alongside the star
and matching procedures: a higher-moment tail bound for predictable
hit tests, a deterministic filter bounding pairwise co-occurrences of
issuers, and a parent-counting bound across multiple rank positions.

\begin{lemma}[Higher-moment hit tail]
\label{lem:adv-higher-hit}
Consider an adaptive trial on at most $n$ names
($X=\lceil\log_2(4n)\rceil$, $J=\lceil\log_2(2X)\rceil$) equipped with
a family of predictable discovery descriptions parameterized by
integers $l\ge 1$ and $h\ge 0$ (putting $s':=l+h$), with at most
$2^{B_0 l + B_1 s'}$ descriptions for each $(l,h)$ (where
$B_0,B_1\ge 1$). For each description and step $t$, let
$I_t\in\{0,1\}$ indicate a hit on the names identified strictly before
step $t$ and let $f_t:=\Prb(I_t=1\mid\mathcal{F}_{t-1})$. Suppose that
on every realized path up to a stopping time, for each description the
draws partition (possibly offline) into at most $a s'$ direct draws
and remaining draws satisfying $\sum f_t\le\beta s'$ (for fixed
$a\ge 1$ and $\beta\ge 0$). Then for any threshold $\tau\in(0,1]$ and
any base $M>1$, except with probability at most $2^{-3X}$,
simultaneously for all descriptions $(l,h)$ and all prefixes up to the
stopping time,
\begin{equation}\label{eq:adv-higher-hit}
  \sum_t I_t
  \le \left(a + \frac{\beta}{\tau}\right)s'
    + \left\lceil\frac{(B_0 + 4X)l\log 2
                       + (B_1 + 1)s'\log 2
                       + (M-1)(a\tau + \beta)s'}
                      {\log M}\right\rceil.
\end{equation}
In particular, if $B_0=O(X)$, $B_1=O(A_*)$, $a\le J^{10000}$,
$\beta\le X^{-0.2}$, $\tau=X^{-0.1}$, and $M=X^{0.05}$, then for
sufficiently large $X$ the bound~\eqref{eq:adv-higher-hit} simplifies
to $O\bigl(Xl/J + (a + A_*/J)s'\bigr)$ with failure probability at
most $2^{-3X}$.
\end{lemma}
\begin{proof}
Fix a description $(l,h)$ ($s'=l+h$) and split steps predictably at $f_t>\tau$ vs.\ $f_t\le\tau$. On any realized path, the high-probability steps include at most $as'$ direct draws and at most $(\beta/\tau)s'$ remaining draws (since the remaining draws have $\sum f_t\le\beta s'$), giving at most $(a+\beta/\tau)s'$ hits.

For the predictable low-probability steps ($f_t\le\tau$), let $Z_{\mathrm{low}}:=\sum_{t:\,f_t\le\tau} I_t$ and $H_{\mathrm{low}}:=\sum_{t:\,f_t\le\tau} f_t$. On every path, $H_{\mathrm{low}}\le(a\tau+\beta)s'$. Letting $u$ be the ceiling term in~\eqref{eq:adv-higher-hit}, Lemma~\ref{lem:adv-moment}(2) at base $\theta=M>1$ gives
\[
  \Prb\bigl(Z_{\mathrm{low}} \ge u\bigr)
  \le \exp\bigl((M-1)(a\tau + \beta)s'\bigr)\,M^{-u}
  \le 2^{-(B_0 + 4X)l - (B_1 + 1)s'}.
\]
Union-bounding over at most $2^{B_0 l+B_1 s'}$ descriptions per $(l,h)$ ($l\ge1,h\ge0$) bounds total failure probability by $\sum_{l\ge1}\sum_{h\ge0} 2^{-4Xl-(l+h)}\le2^{-3X}$, proving~\eqref{eq:adv-higher-hit}. The specialization follows from $\log M=\Theta(J)$, $\beta/\tau\le X^{-0.1}=o(1)$, and $(M-1)(a\tau+\beta)\le a X^{-0.05}+X^{-0.15}=o(1)$.
\end{proof}

Next we prove the deterministic group-subscription filter, which
bounds pairwise co-occurrences of issuers in batches by $O(a)$
independently of the physical degree.

\begin{lemma}[Singleton and group issuer filter]
\label{lem:adv-singleton}
Consider the common-center star model of Section~\ref{sec:adv-psf}
with physical arboricity at most $a\ge 1$ (no certification assumption
is needed). Before each draw $x\to y$, the draw may be subscribed to
any collection of named \emph{tests} depending on the observed history
and $x\to y$. Fix an integer $k\ge 4a$. Then there is a deterministic
online filter deleting at most $k$ options per subscription on each
draw such that, along every surviving history and at every prefix, the
following holds for each test: let $m$ be the number of distinct
centers among its subscribed draws through that prefix, and let
$\mathcal{P}$ be any retrospectively selected collection of pairs
$(x,z)$ consisting of a subscribed later issue $x\to y$ and an earlier
issue $z\to y$ (not necessarily subscribed) in the same chosen batch,
using each earlier spoke at most once as predecessor for this test.
Then every earlier issuer $z$ occurs as the earlier issuer in strictly
fewer than
\begin{equation}\label{eq:adv-singleton}
  2a\left(2 + \left\lfloor\log_{(k-a)/a}\max\{1,m\}\right\rfloor\right)
\end{equation}
pairs of $\mathcal{P}$.

In particular:
\begin{enumerate}
  \item \emph{(Singleton issuer pair bound.)} Running one test per
    later issuer $x$ (subscribing every draw issued by $x$), if each
    vertex makes at most $D_0$ issues, the filter deletes at most $k$
    options per draw and guarantees that any two distinct issuers
    co-occur in strictly fewer than
    $4a\bigl(2+\lfloor\log_{(k-a)/a}\max\{1,D_0\}\rfloor\bigr)$
    batches. When $k/a\ge D_0^\gamma$ for a fixed $\gamma>0$, this
    bound is $O_\gamma(a)$, independent of the physical degree.
  \item \emph{(Group leaf excess.)} Running one test subscribed to all
    draws issued by a known group $G$ of vertices (with $m$ centers),
    taking consecutive batch members within any subset $S\subseteq G$
    bounds $Z_{\mathrm{leaf}}(S)$ by
    $2a\bigl(2+\lfloor\log_{(k-a)/a}\max\{1,m\}\rfloor\bigr)|S|$.
\end{enumerate}
\end{lemma}
\begin{proof}
For each test, maintain integer scores $s(z)$ (initially $0$) and a spent flag on each earlier spoke. On a subscribed draw $x\to y$, protect the $k$ unspent earlier spokes at $y$ of largest pre-draw issuer scores (fixed ties), or all if fewer than $k$, and bar every option containing a protected spoke ($\le k$ deletions). After choosing a surviving color, increment $s(z)$ by $1$ and mark spent every previously unspent earlier spoke in the chosen batch (at most $+1$ per issuer per draw). By single use, every $z$ occurs as earlier issuer in at most $s(z)$ pairs of $\mathcal{P}$.

Fix a prefix with $m\ge1$ distinct centers $Y_0$ among subscribed draws (if $m=0$, $s \equiv 0$). Set $V_i:=\{z : s(z)\ge2ai\}$ ($i\ge1$) and let $Y_i\subseteq Y_0$ be the centers with at least $k$ spokes from $V_i$. By arboricity on $V_1\cup Y_0$, $2a|V_1|\le a(|V_1|+m)$, so $|V_1|\le m$. By arboricity on $V_i\cup Y_i$, $k|Y_i|\le a(|V_i|+|Y_i|)$, so $|Y_i|\le\frac{a}{k-a}|V_i|$. Each $z\in V_{i+1}$ earns $2a$ points after reaching $2ai$ on $2a$ distinct unprotected spokes, each at a center holding $k$ protected spokes from $V_i$ (hence in $Y_i$); arboricity on $V_{i+1}\cup Y_i$ gives $2a|V_{i+1}|\le a(|V_{i+1}|+|Y_i|)$, whence $|V_{i+1}|\le|Y_i|\le\frac{a}{k-a}|V_i|$. Inducting gives $|V_i|\le m(a/(k-a))^{i-1}$; at $i_*:=2+\lfloor \log_{(k-a)/a} m \rfloor$, $|V_{i_*}|<1$, proving~\eqref{eq:adv-singleton}.

Item~(1) sums both orders ($z$ before $x$ in $x$'s test, and $x$ before $z$ in $z$'s test, each with $m\le D_0$); item~(2) pairs consecutive members of $A_b\cap S$ in each batch.
\end{proof}

When a single color palette is reused across several rank positions or
blocks, physical stars inside each position can concatenate into
deeper local color trees. The next lemma bounds the resulting local
excess in terms of $Z_{\mathrm{leaf}}$ using permanent bars at
position tops.

\begin{lemma}[Forwarded-parent excess across positions]
\label{lem:adv-forward}
Consider a local color palette governed by the physical rank process
of Section~\ref{sec:adv-closure} across $N\ge 1$ consecutive rank
positions (blocks or intervals) of a stage, so that by
Lemma~\ref{lem:adv-rankcut} at every integer rank boundary each vertex
$v$ has at most $64a$ incident physical copies ever having $v$
strictly below the boundary and the other endpoint at or above it.
Assume the following three rules:
\begin{enumerate}
  \item local color forests begin as singletons, every merger joins
    two unissued roots, and the issuer permanently loses its root role
    (never receiving or issuing that color again);
  \item within any single position, the edges of each color form
    physical stars directed from leaves to centers;
  \item whenever a receiver $x$ crosses the top boundary of a position
    (in the order of individual unit rank steps), any color $c$
    received by $x$ via an earlier issue $v\to x$ in that position
    whose issuer $v$ already crossed that top boundary before $x$ is
    permanently barred at $x$ for both receipts and issues.
\end{enumerate}
Then at most $64a$ colors are barred at a vertex per position top by
Rule~(3), and at every prefix, for every subset $S$ of names, the
local color excess $Z(S):=\sum_{c,T}(|T\cap S|-1)_+$ satisfies
\begin{equation}\label{eq:adv-forward}
  Z(S) \le Z_{\mathrm{leaf}}(S) + (a + 64aN)|S|,
\end{equation}
where $Z_{\mathrm{leaf}}(S)$ is computed over all batches $(y,c)$
across all $N$ positions. When $N=1$ (local color trees are stars),
the stronger bound $Z(S)\le Z_{\mathrm{leaf}}(S)+a|S|$ holds.
\end{lemma}
\begin{proof}
At the last instant before $x$ crosses a position top, every earlier issue $v\to x$ whose issuer $v$ already crossed lies across that boundary, so Lemma~\ref{lem:adv-rankcut} bars at most $64a$ colors at $x$ per position top.

For~\eqref{eq:adv-forward}, fix a color $c$ and local tree $T$ with unique unissued root $r$ and $T\cap S \neq \varnothing$. Letting $A_T$ be the set of parents of nonroot vertices in $T\cap S$ and $j_T$ the batch contribution to $Z_{\mathrm{leaf}}(S)$ in $T$, we have $|T\cap S|=\ind_{\{r\in S\}}+j_T+|A_T|$. Set $U_T:=(A_T\setminus S)\cup(\{r\}\cap S)$; following parent pointers from $T\cap S$ shows $U_T \neq \varnothing$, and $|A_T|+\ind_{\{r\in S\}}=|A_T\cap S|+|U_T|$ yields
\[
  (|T \cap S| - 1)_+
  = j_T + |A_T \cap S| + (|U_T| - 1)_+
  \le j_T + |A_T \cap S| + |A_T \setminus (S \cup \{r\})|
\]
(checking $r\in S$, $r\in A_T\setminus S$, and $r \notin S\cup A_T$). Summing over $(c,T)$: $\sum j_T=Z_{\mathrm{leaf}}(S)$; each $y\in A_T\cap S$ witnesses a distinct physical edge inside $S$, giving $\sum |A_T\cap S|\le a|S|$; and each $x\in A_T\setminus(S\cup\{r\})$ received $c$ from some child $v\in S$ in position $p_1$ and later issued $c$ in position $p_2$. For $N=1$, Rule~(2) rules this out. In general, Rule~(2) forces $p_2>p_1$, so $x$ crosses the top of $p_1$ either before $v\to x$ arrives (while $v$ is strictly below) or after (when Rule~(3) ensures $v$ is still strictly below, else $c$ is barred at $x$). Each such copy $v\to x$ thus crosses the top of $p_1$ with $v$ below and $x$ at or above; summing over $N$ position tops via Lemma~\ref{lem:adv-rankcut} gives at most $64aN|S|$, proving~\eqref{eq:adv-forward}.
\end{proof}

\subsection{Local posterior information on guarded graphs}
\label{sec:adv-local-info}

Let $Z\in[n]$ ($n\ge 1$) be determined at the leaves of a finite observation tree under $\Prb$. At history $\mathcal{F}_{t-1}$, put $p_i:=\Prb(Z=i\mid\mathcal{F}_{t-1})$, $q$ the law of $c_t$, and $q_i$ the law of $c_t$ given $Z=i$ ($p_i>0$). For a predictable \emph{query} $C_t\subseteq[n]$, put $p_{C_t}:=\sum_{i\in C_t}p_i$, $q_{C_t}:=p_{C_t}^{-1}\sum_{i\in C_t}p_i q_i$, and $I(C_t):=\sum_{i\in C_t:\,p_i>0}p_i\,\mathrm{KL}(q_i\|q_{C_t})$ ($0$ if $p_{C_t}=0$).

On each leaf, let $G$ be a simple graph on $[n]$ with closed neighborhood sizes $\le D$ ($D\ge 2$) and radius-$d$ closed balls $B_d(i)$, such that every query $C_t$ is a clique in $G$ on every completion. Fix a \emph{guard radius} $R\ge 1$, set $L:=\lfloor\log_3(2R+1)\rfloor$, $d_j:=3^j$ ($0\le j<L$), and $S_0:=C_t$, $S_{j+1}:=\bigcup_{i\in S_j}B_{d_j}(i)$ (so $\mathrm{diam}_G(S_j)\le d_j$ and $S_j$ lies within distance $(3^j-1)/2$ of $C_t$). Assume the \emph{ball-disclosure guard}: each $B_{d_j}(i)$ ($0\le j<L$) is disclosed at most once at a predictable time (agreeing with the final $B_{d_j}(i)$), and before any nonempty $C_t$, every $B_{d_j}(i)$ ($i\in S_j$) is already disclosed (implied in particular by the vertex-activation guard within distance~$R$ of $C_t$, since $(3^j-1)/2+3^j\le(3^L-1)/2\le R$).

\begin{lemma}[Local posterior information and bounded-score reweighting]
\label{lem:adv-local-posterior}
Under the guarded query model above:
\begin{enumerate}
  \item \emph{(Quadratic-guard bound.)}
    \begin{equation}\label{eq:adv-local-post-1}
      \sum_t \Exp[I(C_t)]
      \le 300\log D + \frac{5\log n}{R^2}.
    \end{equation}
  \item \emph{(Arbitrary-power-guard bound.)} For every fixed real
    $k>2$,
    \begin{equation}\label{eq:adv-local-post-2}
      \sum_t \Exp[I(C_t)]
      \le C_k\log^2(2D) + \left(\frac{3}{2}\right)^k\frac{\log n}{R^k},
      \qquad C_k := \frac{24(1+3^k)}{1-3^{2-k}}.
    \end{equation}
    Both~\eqref{eq:adv-local-post-1} and~\eqref{eq:adv-local-post-2}
    also hold conditionally from any prescribed starting history.
  \item \emph{(Bounded-score test and losing-tree reweighting.)}
    Suppose that at each step $t$, before observing $c_t$, we are
    given predictable nonnegative scores $s_{t,i}(c)\in[0,M]$
    ($i\in C_t$, for fixed $M>0$) and predictable bounds $b_{t,i}$
    satisfying $\Exp_{c\sim q_{C_t}}[s_{t,i}(c)]\le b_{t,i}$ whenever
    $p_{C_t}>0$. Then
    \begin{equation}\label{eq:adv-local-post-score}
      \Exp\left[\sum_{t:\,Z\in C_t} s_{t,Z}(c_t)\right]
      \le (\mathrm{e}-1)\,\Exp\left[\sum_{t:\,Z\in C_t} b_{t,Z}\right]
        + M\sum_t \Exp[I(C_t)].
    \end{equation}
    In particular, on a finite losing decision tree where each choice
    node has at least half of its initial menu as losing children and
    specifies a predictable query $C_t$, applying
    Lemma~\ref{lem:adv-reweight} with $X_u=\ind_{\{Z\in C_t\}}$ makes
    $q_{C_t}$ uniform on the losing children (whenever $p_{C_t}>0$),
    so twice any upper bound on the initial-menu expectation of
    $s_{t,i}$ is a valid $b_{t,i}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $S\subseteq[n]$ and probability vector $p$, set $H_S(p):=\sum_{i\in S} p_i \log(p_S/p_i)$ and $H(p):=\sum_{i=1}^n p_i \log(1/p_i)$. By Bayes' rule, $H_C(p)-\Exp[H_C(p')\mid\mathcal{F}_{t-1}]=I(C)$ and $\Exp[p'\mid\mathcal{F}_{t-1}]=p$ on the active simplex face supported on $\mathrm{supp}(p)$; hence by Jensen's inequality, any continuous $\Psi$ on that face with $\Psi-H_C$ concave on the relative interior satisfies $\Psi(p)-\Exp[\Psi(p')\mid\mathcal{F}_{t-1}]\ge I(C)$.

Along an affine perturbation $\dot p_i=p_i h_i$, put $\bar h_S:=p_S^{-1}\sum_{i\in S} p_i h_i$ and $E_S(p,h):=\sum_{i\in S} p_i(h_i-\bar h_S)^2$; differentiating twice gives $-H_S''=E_S(p,h)$ and $-H''=\sum_i p_i h_i^2$. For a disclosed ball $B_d(i)$ with mass $m_i:=p_{B_d(i)}$, set $F_{d,i}(p):=p_i \log(m_i/p_i)\ge0$; differentiating twice yields
\begin{equation}\label{eq:adv-F-curv}
  -F_{d,i}'' = p_i\bigl(h_i - \bar h_{B_d(i)}\bigr)^2 \ge 0.
\end{equation}
Applying $\log x\le x$ at $x=m_i/(D^d p_i)$ gives
\begin{equation}\label{eq:adv-F-init}
  F_{d,i}(p) \le d(\log D)\,p_i + D^{-d} m_i.
\end{equation}
Since each vertex lies in at most $D^d$ balls $B_d(i)$ along any path, replacing $p_i,m_i$ by $\ind_{\{Z=i\}},\ind_{\{Z\in B_d(i)\}}$ at disclosure bounds the expected scale-$d$ disclosure cost by
\begin{equation}\label{eq:adv-F-total}
  \Exp\left[\sum_{i:\,B_d(i)\text{ disclosed}} F_{d,i}\right] \le d\log D + 1.
\end{equation}

\paragraph{Proof of~(1).}
For any $S$ with $\mathrm{diam}_G(S)\le d$, $B:=\bigcup_{i\in S} B_d(i)$, and $D_d(S):=\sum_{i\in S} p_i(h_i-\bar h_{B_d(i)})^2$, we prove
\begin{equation}\label{eq:adv-one-step}
  3\sqrt{E_S} \le \sqrt{E_B} + 8\sqrt{D_d(S)}.
\end{equation}
Assuming $p_S>0$, rescale so $p_S=1$ and shift so $\bar h_S=0$. Put $a:=\sqrt{E_S}$, $b:=\sqrt{E_B}$, $e:=\sqrt{D_d(S)}$, $c:=\bar h_B$, $w_+:=\sum_{j\in B\setminus S} p_j(h_j-c)_+^2$, and $w_-:=\sum_{j\in B\setminus S} p_j(c-h_j)_+^2$, so $b^2=a^2+c^2+w_++w_-$. Define $v_\pm:=(\pm c+\sqrt{c^2+w_\pm})/2\in[0,b]$; then $w_\pm=4v_\pm^2 \mp 4c v_\pm$ gives $b^2-a^2=8v_+v_-+(2(v_+-v_-)-c)^2\ge8v_+v_-$. For any $i\in S$, $S\subseteq B_d(i)\subseteq B$; writing $u_i:=\bar h_{B_d(i)}$, if $u_i>\max\{0,c\}$ with $x:=p_{B_d(i)\setminus S}>0$, Cauchy--Schwarz and AM--GM give $\sqrt{x w_+}\ge\sum_{j\in B_d(i)\setminus S} p_j(h_j-c)=u_i+x(u_i-c)\ge2\sqrt{x u_i(u_i-c)}$, whence $4u_i^2-4c u_i-w_+\le0$ and $u_i\le v_+$. By symmetry, $u_i\in[-v_-,v_+]$. Using $|\sum_{i\in S} p_i u_i|=|\sum_{i\in S} p_i(u_i-h_i)|\le e$, $|v_+-v_-|\le b$, and $(v_+-u_i)(u_i+v_-)\ge0$, we get
\[
  a^2 - 2ae
  \le \sum_{i \in S} p_i u_i^2
  \le v_+ v_- + |v_+ - v_-|\,e
  \le \frac{b^2 - a^2}{8} + be,
\]
whence $9a^2-b^2\le8(3a+b)e$, proving~\eqref{eq:adv-one-step}.

Iterating~\eqref{eq:adv-one-step} across $S_0,\dots,S_L$ ($d_j=3^j$) gives $\sqrt{E_C}\le3^{-L}\sqrt{E_{S_L}}+\frac{8}{3}\sum_{j=0}^{L-1} d_j^{-1}\sqrt{D_{d_j}(S_j)}$. Squaring and applying Cauchy--Schwarz with $d_j^{-1/4}$ vs.\ $d_j^{-3/4}\sqrt{D_{d_j}(S_j)}$ (using $(1-3^{-1/2})^{-1}<3$ and $3^L>(2R+1)/3$) yields $E_C\le\frac{5}{R^2}\sum_i p_i h_i^2+48\sum_{j=0}^{L-1} d_j^{-3/2} D_{d_j}(S_j)$. By~\eqref{eq:adv-F-curv}, $\Psi:=\frac{5}{R^2}H(p)+48\sum_{j=0}^{L-1} d_j^{-3/2} \sum_{i \text{ disc.}} F_{d_j,i}(p)$ pays $I(C_t)$ at every step; telescoping with $H(p_0)\le\log n$ and~\eqref{eq:adv-F-total} (noting $48\sum_{j=0}^\infty 3^{-3j/2}(3^j\log D+1)\le300\log D$ for $D\ge2$) proves~\eqref{eq:adv-local-post-1}.

\paragraph{Proof of~(2).}
For $d\ge1$, set $\theta:=1-(2d\log(2D))^{-1}\in(1/2,1)$ and
\[
  G_{d,i}(p):=p_i \log\biggl(\frac{\bigl(\sum_{j\in B_d(i)} p_j^\theta\bigr)^{1/\theta}}{p_i}\biggr).
\]
Since $m_i^\theta\le\sum_{j\in B_d(i)} p_j^\theta\le(D^d)^{1-\theta} m_i^\theta$ (as $|B_d(i)|\le D^d$), $G_{d,i}$ is continuous and satisfies
\begin{equation}\label{eq:adv-G-comp}
  F_{d,i}(p) \le G_{d,i}(p) \le F_{d,i}(p) + \frac{1-\theta}{\theta} d(\log D)p_i \le F_{d,i}(p) + p_i.
\end{equation}
Writing $\omega_j:=p_j^\theta / \sum_{l\in B_d(i)} p_l^\theta$ and $\bar h_\omega:=\sum_j \omega_j h_j$, differentiating $G_{d,i}$ twice along $\dot p_j=p_j h_j$ gives
$-G_{d,i}''=p_i[(h_i-\bar h_\omega)^2+(1-\theta)\sum_j \omega_j(h_j-\bar h_\omega)^2]\ge(1-\theta)p_i\sum_j \omega_j(h_i-h_j)^2$.
Since $\omega_j\ge(D^d)^{\theta-1} p_j/m_i\ge\mathrm{e}^{-1/2} p_j/m_i>\frac{1}{2} p_j/m_i$,
\begin{equation}\label{eq:adv-G-curv}
  -G_{d,i}'' \ge \frac{p_i}{4d\log(2D)} \sum_{j \in B_d(i)} \frac{p_j}{m_i}(h_i - h_j)^2.
\end{equation}
Put $A_d(S):=\sum_{i\in S} \frac{p_i}{m_i}\sum_{j\in B_d(i)} p_j(h_i-h_j)^2$. Since $S\subseteq B_d(i)$, $A_d(S)\ge E_S \sum_{i\in S} p_i/m_i$; meanwhile averaging $(h_i-\bar h_B)^2\le2(h_i-h_j)^2+2(h_j-\bar h_B)^2$ over $j\in B_d(i)\subseteq B$ gives $E_S\le2A_d(S)+2E_B\sum_{i\in S} p_i/m_i$. Comparing $E_B$ with $\alpha E_S$ ($\alpha\ge1$) yields
\begin{equation}\label{eq:adv-power-step}
  E_S \le \alpha^{-1} E_B + 2(1+\alpha) A_d(S).
\end{equation}
Iterating~\eqref{eq:adv-power-step} with $\alpha=3^k$ along $S_0,\dots,S_L$ and telescoping the potential $3^{-kL}H(p)+8(1+3^k)\log(2D)\sum_{j=0}^{L-1} d_j^{1-k}\sum_{i \text{ disc.}} G_{d_j,i}(p)$ via~\eqref{eq:adv-G-curv}, \eqref{eq:adv-F-total}, and~\eqref{eq:adv-G-comp} (each scale costs $\le3d_j\log(2D)$ and $3^{-kL}\le(3/(2R))^k$) proves~\eqref{eq:adv-local-post-2}.

\paragraph{Proof of~(3).}
For $p_C>0$ and $i\in C$ ($p_i>0$), nonnegativity of $\mathrm{KL}(q_i\|r)$ for $r(c) \propto q_C(c)\exp(s_i(c)/M)$ together with $\mathrm{e}^u\le1+(\mathrm{e}-1)u$ ($u\in[0,1]$) and $\log(1+x)\le x$ gives
$\Exp_{q_i}[s_i]\le M\,\mathrm{KL}(q_i\|q_C)+M\log\Exp_{q_C}[\exp(s_i/M)]\le M\,\mathrm{KL}(q_i\|q_C)+(\mathrm{e}-1)b_i$.
Weighting by $p_i$ and summing over $i\in C_t$ and $t$ gives~\eqref{eq:adv-local-post-score}; the losing-tree statement follows from Lemma~\ref{lem:adv-reweight}.
\end{proof}

Over two successive ball expansions, the near-equality configurations
of the one-step variance inequality~\eqref{eq:adv-one-step} are
mutually incompatible. Exploiting this deficit yields a strict power
gain in the guard radius $R$ and a two-scale hybrid bound that retains
a linear $\log D$ leading term alongside an arbitrary inverse power
$R^{-k}$.

\begin{lemma}[Two-scale information decomposition and strict guard gain]
\label{lem:adv-two-scale}
In the guarded query model of Lemma~\ref{lem:adv-local-posterior}, set
$X_{\log}:=\max\{2,\log(n+1)\}$ and define the absolute constant
$\eta>0$ by $3^{4+2\eta}=81.5$. Then:
\begin{enumerate}
  \item \emph{(Strict guard-exponent gain.)}
    \begin{equation}\label{eq:adv-two-scale-1}
      \sum_t \Exp[I(C_t)]
      \le O\!\left(\log D + \frac{X_{\log}}{R^{2+\eta}}\right).
    \end{equation}
  \item \emph{(Two-scale hybrid bound.)} For every fixed real $k>2$,
    \begin{equation}\label{eq:adv-two-scale-2}
      \sum_t \Exp[I(C_t)]
      \le O_k\!\left(\log D + \frac{\log^2 D}{R^{\eta/2}}
                     + \frac{X_{\log}}{R^k}\right).
    \end{equation}
    In particular, whenever $\log D\le(\log X_{\log})^A$ for a fixed
    constant $A>0$, one has
    $\sum_t\Exp[I(C_t)]\le O_{k,A}(\log D+X_{\log}/R^k)$ for every
    fixed $k>2$.
\end{enumerate}
\end{lemma}
\begin{proof}
We first prove the two-step variance inequality: given masses $p_i\ge0$, $h_i\in\R$, $m_U:=\sum_{i\in U} p_i$, $\mu_U:=m_U^{-1}\sum_{i\in U} p_i h_i$, $E_U:=\sum_{i\in U} p_i(h_i-\mu_U)^2$, and sets with $S\subseteq N_i\subseteq B$ ($i\in S,p_i>0$) and $B\subseteq M_j\subseteq C$ ($j\in B,p_j>0$), setting $f_i:=\mu_{N_i}$, $g_j:=\mu_{M_j}$, $D_1:=\sum_{i\in S} p_i(h_i-f_i)^2$, and $D_2:=\sum_{j\in B} p_j(h_j-g_j)^2$,
\begin{equation}\label{eq:adv-two-step}
  81.5\,E_S \le E_C + 10^{10}(D_1 + D_2).
\end{equation}

\paragraph{One step and its deficit.}
Write $m:=m_S>0$ and shift so $\mu_S=0$. Set $x:=\max\{0,\max_{i\in S:p_i>0} f_i\}$, $y:=\max\{0,\max_{i\in S:p_i>0}(-f_i)\}$, and $c:=\mu_B$. If $x>\max\{0,c\}$, taking $i\in S$ with $f_i=x$ and $m_{N_i\setminus S}=rm$ ($r>0$), Cauchy--Schwarz and AM--GM give $\sum_{k\in B\setminus S} p_k(h_k-c)_+^2\ge m(x+r(x-c))^2/r\ge4mx(x-c)$; symmetrically $\sum_{k\in B\setminus S} p_k(c-h_k)_+^2\ge4my(y+c)_+$. Adding $\sum_{i\in S} p_i(h_i-c)^2=E_S+mc^2$ yields
\begin{equation}\label{eq:adv-step-gap}
  E_B - E_S
  \ge m\bigl(c^2 + 4x(x-c)_+ + 4y(y+c)_+\bigr)
  \ge 8mxy + m\bigl(c - 2(x-y)\bigr)^2
  \ge 8mxy.
\end{equation}
By Cauchy--Schwarz on $N_i\subseteq B$ ($m_{N_i}\ge m$), $\sqrt{m}|c|\le\sqrt{E_B}$ and $|f_i-c|\le\sqrt{E_B/m}$, so $\sqrt{m}\max\{x,y\}\le2\sqrt{E_B}$. With $e_1:=\sqrt{D_1}$, we have $|\sum_{i\in S} p_i f_i|\le\sqrt{m}\,e_1$ and $\sum_{i\in S} p_i f_i^2\ge E_S-2e_1\sqrt{E_B}$; expanding $Q_S:=\sum_{i\in S} p_i(x-f_i)(f_i+y)\ge0$ and applying~\eqref{eq:adv-step-gap} yields
\begin{equation}\label{eq:adv-deficit}
  0 \le Q_S \le mxy - E_S + 4e_1\sqrt{E_B} \le \frac{E_B - 9E_S}{8} + 4e_1\sqrt{E_B}.
\end{equation}

\paragraph{Incompatibility of two small deficits.}
Assume $E_S>0$ and rescale so $m_S=E_S=1$, $\mu_S=0$; we may also assume $D_1+D_2\le10^{-8}$ (else $10^{10}(D_1+D_2)>81.5$). Suppose for contradiction that $E_C\le81.5$, and set $e:=10^{-4}\ge\max\{\sqrt{D_1},\sqrt{D_2}\}$. Applying~\eqref{eq:adv-deficit} to $B\to C$ and then $S\to B$ gives $E_B<9.1$, then $E_B>8.99$, $xy>0.998$, and $\max\{x,y\}<6.1$. Replacing $h$ by $-h$ if needed, assume $x-c\ge(x+y)/2\ge\sqrt{xy}$. For $i\in S$ with $f_i=x$ and $m_i:=m_{N_i}>1$, Cauchy--Schwarz gives $m_i(x-c)^2\le E_B\implies m_i<9.1/0.998<9.2$. Let $U:=\max\{\mu_B,\max_{j\in B:p_j>0} g_j\}$ and $L:=\min\{\mu_B,\min_{j\in B:p_j>0} g_j\}$. From $m_i x=\sum_{j\in N_i\setminus S} p_j h_j\le(m_i-1)U+\sqrt{m_i-1}\,e$ (with $\sqrt{m_i-1}/m_i\le1/2$ and $x>e$), we get $U\ge(x-e)/(1-1/9.2)$; similarly $-L\ge y-e$, giving $-UL\ge(x-e)(y-e)/(1-1/9.2)>1.11$. Moreover $\max\{|L|,|U|\}\le|c|+2\sqrt{E_C}<22$, so restricting $Q_B=\sum_{j\in B} p_j(U-g_j)(g_j-L)$ to $S$ (using $|\sum_{j\in S} p_j g_j|\le e$ and $(\sum_{j\in S} p_j g_j^2)^{1/2}\le1+e$) yields $Q_B\ge-UL-44e-(1+e)^2>0.10$. By~\eqref{eq:adv-deficit} on $B\to C$, $E_C\ge9E_B+8Q_B-32e\sqrt{E_C}>81.5$, contradiction.

\paragraph{Iteration for~(1) and~(2).}
Put $b:=81.5=3^{4+2\eta}$. Iterating~\eqref{eq:adv-two-step} over $l$ pairs of steps ($2l\le L$) gives
\begin{equation}\label{eq:adv-two-iter}
  E_{S_0} \le b^{-l} E_{S_{2l}} + 10^{10}\sum_{j=0}^{2l-1} b^{-\lfloor j/2 \rfloor} D_{d_j}(S_j),
\end{equation}
where $b^{-\lfloor j/2 \rfloor}\le3^{2+\eta} d_j^{-(2+\eta)}$. For~(1), take $2l$ to be the largest even integer $\le L$ (so $b^{-l}=O(R^{-(2+\eta)})$) and telescope the $F_{d_j,i}$ potential exactly as in Lemma~\ref{lem:adv-local-posterior}(1) via~\eqref{eq:adv-F-total}, getting $O(\log D)\sum_{j\ge0} 3^{-(1+\eta)j}+O(X_{\log}/R^{2+\eta})$, which is~\eqref{eq:adv-two-scale-1}.

For~(2), take $2l$ to be the largest even integer with $d:=3^{2l}\le\sqrt{2R+1}$ (so $d=\Theta(\sqrt{R})$), bound $E_{S_{2l}}$ by iterating~\eqref{eq:adv-power-step} with $\alpha=3^{2k}$ across the remaining $L-2l$ scales $d\cdot3^r$, and substitute into~\eqref{eq:adv-two-iter}. Telescoping the combined potential (using $F_{d_j,i}$ for $j<2l$, $G_{d\cdot3^r,i}$ for $0\le r<L-2l$ as in Lemma~\ref{lem:adv-local-posterior}(2), and $b^{-l} 3^{-2k(L-2l)} H(p)$) yields: $O(\log D)$ from scales $j<2l$; $O_k(\log^2 D)\,b^{-l} d^2 \sum_{r\ge0} 3^{(2-2k)r}=O_k((\log^2 D)/R^{\eta/2})$ from scales $r\ge0$ (since $b^{-l}d^2=d^{-\eta}=\Theta(R^{-\eta/2})$); and $O_k(X_{\log}/R^k)$ from entropy (since $b^{-l}3^{-2k(L-2l)}\le(d/3^L)^{2k}=O_k(R^{-k})$), proving~\eqref{eq:adv-two-scale-2}. When $\log D\le(\log X_{\log})^A$, the middle term is dominated by $X_{\log}/R^k$ for $R\le X_{\log}^{1/(2k)}$ and by $\log D$ otherwise.
\end{proof}

\subsection{Component information and paid-pair bounds}
\label{sec:adv-comp-info}

On a finite observation tree with law $\Prb$ (conditional law $q$ for $c_t$), each leaf selects $W\subseteq[N]$ ($s:=|W|$, $\bar s:=\Exp[s]>0$, $h_0:=\log(N/\bar s)\ge 0$). Starting from singletons on $W$, after each observation $t$ an $\mathcal{F}_t$-measurable list of candidate links is revealed (each name incident to $\le\mathrm{e}^H$ occurrences per path, $H\ge 1$), and each leaf may add any subset of listed links inside $W$. Let $\mathcal{C}_t$ be $W$'s component partition before observation $t$, $p_C:=\Prb(C\in\mathcal{C}_t\mid\mathcal{F}_{t-1})$, and $q_C$ the conditional law of $c_t$ given $\mathcal{F}_{t-1}$ and $C\in\mathcal{C}_t$ ($p_C>0$).

\begin{lemma}[Component information and paid-pair bound]
\label{lem:adv-comp-info}
In the growing-component model above, let $r\ge 1$ be any real
threshold and set $\lambda(k):=\min\{1,k/r\}$.
\begin{enumerate}
  \item \emph{(Component information bound.)}
    \begin{equation}\label{eq:adv-comp-info-1}
      \Exp\left[\sum_t\sum_{C\in\mathcal{C}_t}
        \lambda(|C|)\,\mathrm{KL}(q_C\|q)\right]
      \le \left(20H + \frac{h_0}{r}\right)\bar s.
    \end{equation}
    The bound also holds conditionally from any fixed starting history
    at which the singleton construction begins.
  \item \emph{(Paid-pair bound.)} At each observation $t$ and each
    nonempty subset $C$, let $A_t(C)$ be a set of answers determined
    by $\mathcal{F}_{t-1}$ and $C$ alone, and set
    \[
      Q := \Exp\left[\sum_t\sum_{\substack{C\in\mathcal{C}_t\\|C|\ge r}}
        q\bigl(A_t(C)\bigr)\right].
    \]
    Then for every real $\eta>0$, the expected number of pairs $(t,C)$
    with $C\in\mathcal{C}_t$, $|C|\ge r$, and $c_t\in A_t(C)$ is at
    most
    \begin{equation}\label{eq:adv-comp-info-2}
      \frac{(20H + h_0/r)\bar s + (\mathrm{e}^\eta - 1)Q}{\eta}.
    \end{equation}
    In particular, if every tested observation has conditional point
    probabilities at most $2^{-R}$ given $\mathcal{F}_{t-1}$, each
    name belongs to the active tested vertex set on at most $D$ draws
    per path, and each tested component $C$ specifies at most $K$
    candidate answers in $A_t(C)$ (so $Q\le D K 2^{-R}\bar s$ by
    component disjointness), then choosing $\eta=\frac{1}{2}R\log 2$
    bounds the expected paid-pair count by
    \begin{equation}\label{eq:adv-comp-info-word}
      \frac{2\bar s}{R\log 2}
      \left(20H + \frac{h_0}{r} + D K 2^{-R/2}\right).
    \end{equation}
    (If the conditional point probabilities are capped by $2^{1-R}$ with $R>1$, the same bound holds with $R$ replaced by $R-1$.)
\end{enumerate}
\end{lemma}
\begin{proof}
Define the nonnegative potential $\Psi:=\sum_{C:\,p_C>0} \lambda(|C|)\,p_C \log(1/p_C)$. Initially, singletons have $\lambda(1)=1/r$ and $\sum_v p_{\{v\}}=\bar s$, so concavity of $x\log(1/x)$ gives $\Psi_0\le(h_0/r)\bar s$. As in Lemma~\ref{lem:adv-rooted-comp}, Bayes' rule gives $\Psi-\sum_c q(c)\Psi'=\sum_C \lambda(|C|) p_C\,\mathrm{KL}(q_C\|q)$ on each observation, and processing candidate links $e=\{u,v\}$ in $\mathcal{F}_t$-measurable order gives persistence cost at most $2\,\Exp[s-1]\le2\bar s$ (since $\lambda(|A|)\le1$).

For a merger of disjoint components $A\ni u$ ($a=|A|$) and $B\ni v$ ($b=|B|$) into $C=A\cup B$ of conditional mass $t>0$ (so $p_C^+\ge t$), the contribution to $\Psi^+-\Psi$ is at most
\begin{equation}\label{eq:adv-comp-merge}
  t\Bigl(\lambda(a+b)\log(1/t) - \lambda(a)\log(1/p_A) - \lambda(b)\log(1/p_B)\Bigr).
\end{equation}
If $a,b\ge r$, all $\lambda$-values equal $1$, so~\eqref{eq:adv-tlog} ($\alpha=2H$) bounds~\eqref{eq:adv-comp-merge} by $2Ht+\mathrm{e}^{-2H}p_A p_B$, whose second term sums over $(A,B)$ to $\le\mathrm{e}^{-2H} p_u p_v\le\frac{1}{2}\mathrm{e}^{-2H}(p_u+p_v)$.
If $\min\{a,b\}<r$, set $d:=\max\{r,a+b\}$; then $\lambda(a+b)=(a+b)/d$ while $\lambda(a)\ge a/d,\lambda(b)\ge b/d$, so applying~\eqref{eq:adv-tlog} with $\alpha=4Hb,4Ha$ respectively bounds~\eqref{eq:adv-comp-merge} by
\[
  \frac{a}{d}\,t\log\frac{p_A}{t} + \frac{b}{d}\,t\log\frac{p_B}{t}
  \le 8H\frac{ab}{d}t + p_A\mathrm{e}^{-4Hb} + p_B\mathrm{e}^{-4Ha}.
\]
Any component $B\ni v$ of size $b$ is connected in the already-offered candidate graph (degree $\le\mathrm{e}^H$), so a spanning-tree Euler tour of length $2(b-1)$ shows at most $\mathrm{e}^{2H(b-1)}$ choices of $B$; summing over $A\ni u$ and $b\ge1$ bounds the $p_A$ terms by $p_u \sum_{b\ge1} \mathrm{e}^{2H(b-1)-4Hb}\le\mathrm{e}^{-2H} p_u$ (as $H\ge1$), and symmetrically $\le\mathrm{e}^{-2H} p_v$ for $p_B$. Across all links, the exponential terms total $\le2\mathrm{e}^{-2H}(p_u+p_v)$ per link, hence $\le2\mathrm{e}^{-H}\bar s\le\bar s$ in expectation (by the $\mathrm{e}^H$ incidence bound).

For the main merger terms, set $f(k):=(k^2-(k-r)_+^2)/r\in[0,2k]$. Case-checking ($a,b\ge r$; $a,b\le r$ using $(a+b-r)_+\le\min\{a,b\}$; and $a\ge r>b$) verifies that $f(a+b)-f(a)-f(b)$ is at least $1$ when $a,b\ge r$ and at least $ab/\max\{r,a+b\}$ otherwise. Hence every merger's main cost is at most $8H$ times the increment of $\sum_C f(|C|)\le2s$, totaling $\le16H\bar s$. Adding persistence ($\le2\bar s$) and exponential terms ($\le\bar s$) gives total expected increase $\le(16H+3)\bar s\le20H\bar s$, and telescoping $\Psi$ yields~\eqref{eq:adv-comp-info-1}.

For~(2), applying $\mathrm{KL}(q_C\|r)\ge 0$ to $r(c)\propto q(c)\exp(\eta\,\ind_{\{c\in A_t(C)\}})$ gives $\eta q_C(A_t(C))\le\mathrm{KL}(q_C\|q)+\log(1+(\mathrm{e}^\eta-1)q(A_t(C)))\le\mathrm{KL}(q_C\|q)+(\mathrm{e}^\eta-1)q(A_t(C))$ for all $\eta>0$; summing over $(t,C)$ with $|C|\ge r$ (where $\lambda(|C|)=1$) and invoking~\eqref{eq:adv-comp-info-1} yields~\eqref{eq:adv-comp-info-2}. Under the word-matching hypotheses, component disjointness gives $Q\le DK2^{-R}\bar s$, and $\eta=\frac{1}{2}R\log 2$ gives~\eqref{eq:adv-comp-info-word}.
\end{proof}

\begin{lemma}[Ordered epoch-clipping bad-vertex bound]\label{lem:adv-ordered-clipping}
Consider a stage with at most $M_{\mathrm{stage}} \le n$ admitted vertices
(indexed by admission ordinal), width $w$, strip $\ell$, a pool of at most
$P \le X^{C_{\mathrm{p}}}$ colors ($C_{\mathrm{p}} \ge 1$ fixed), and at most
$u$ epochs, where in each epoch the starting label is fixed across each physical
component, each epoch contains at most $B$ losses per color per position, the
sum of conditional physical-movement probabilities across all draws of a color in
an epoch is at most $O(a U / p_*)$ (with at least $p_*$ surviving menu options
and deterministic vetoes only shrinking menus), and distinct colors cannot
simultaneously trigger a physical movement on the same draw. Clip a member-color
incidence at its $h_c$-th physical movement and declare a vertex \emph{bad} upon
reaching $d_* := \lceil L / 100 \rceil$ clipped colors. If
\[
  u X^{1/4} = o(h_c),
  \qquad
  \frac{a U B}{X^{1/4} p_*} \le X^{-0.23},
  \qquad
  \frac{L h_c J}{w} = \Omega(C_L a),
\]
then for any fixed constant $C' > 0$ and $C_L$ sufficiently large (and $X$
sufficiently large), each fixed admission ordinal is declared bad with
probability at most $2^{-C' w}$ (in particular $\le 2^{-10(w + \ell)}$ when
$\ell \le w$).
\end{lemma}
\begin{proof}
Fix an admission ordinal in $[M_{\mathrm{stage}}]$. Specify the $d_*$ clipped
colors ($O(d_* J)$ bits) and, for each color, the per-epoch loss counts
$(\ell_e)$ summing to $h_c$ ($O(u J)$ bits per color). Discard every epoch with
$\ell_e < X^{1/4}$ and the first loss of every remaining epoch; this discards at
most $u(1 + X^{1/4}) = o(h_c)$ losses per color. In each kept epoch
($\ell_e \ge X^{1/4}$), the first loss fixes the epoch's position count $N_e$;
partitioning those $N_e$ positions evenly into $\lfloor \ell_e / B \rfloor$
contiguous groups encodes the nondecreasing group indices of the remaining
$\ell_e - 1$ losses in at most $2 \ell_e$ bits (since at most $B$ losses occur
per position, so at least one group exists whenever $\ell_e \ge B$; if
$\ell_e < B$, all $\ell_e$ losses use the single epoch interval with $0$ extra
bits). Each encoded step has conditional movement-probability sum at most
$O(a U B / (\ell_e p_*)) \le O(a U B / (X^{1/4} p_*)) \le X^{-0.23}$ (for
$\ell_e \ge B$, and $O(a U / p_*) \le X^{-0.23}$ otherwise). Because distinct
colors cannot succeed on the same draw and $(1 - o(1)) d_* h_c$ steps are scored,
Lemma~\ref{lem:adv-moment} at $\theta = X^{0.1}$ bounds the success probability of
each description by $2^{-\Omega(d_* h_c J)}$, beating the $O(d_*(u J + h_c))$
description bits (since $u J = o(h_c)$). Summing over descriptions and using
$d_* h_c J / w = \Omega(C_L a)$ yields failure probability at most $2^{-C' w}$
for $C_L$ sufficiently large.
\end{proof}

\section{Static masks, overlapping inventories, visibility discovery, and weighted queues}\label{sec:adv-masks-queues}

This section collects the reusable static-mask, overlapping-inventory,
visibility-discovery, cooldown-election, and weighted-queue tools used
across Parts~II--IV, retaining the standing parameters~\eqref{eq:adv-params}
and conventions of Section~\ref{subsec:adv-moment} (writing
$(x)_+=\max(x,0)$).

Several static-existence proofs below use standard Chernoff bounds for $Z\sim\mathrm{Bin}(m,p)$ with mean $\mu=mp$: for $\delta\in(0,1)$, $\Prb[Z\le(1-\delta)\mu]\le\exp(-\delta^2\mu/2)$; and for $t\ge\mu$, $\Prb[Z\ge t]\le e^{t-\mu}(\mu/t)^t\le(e\mu/t)^t$ (giving $\Prb[Z\ge 2\mu]\le\exp(-\mu/3)$, and $\Prb[Z\ge t]\le\exp(-t)$ for $t\ge e^2\mu$). The same upper tail holds when $Z=|M\cap F|$ is hypergeometric ($M$ a uniform $q$-subset of a $P_{\mathrm{free}}$-set, $|F|=s$, $\mu=qs/P_{\mathrm{free}}$), since $\Exp[\binom{Z}{k}]\le\binom{q}{k}(s/P_{\mathrm{free}})^k$ gives $\Exp[e^{\lambda Z}]\le(1+(e^\lambda-1)s/P_{\mathrm{free}})^q\le\exp(\mu(e^\lambda-1))$.

\subsection{Directed difference codes and single-position star excess}
\label{sec:adv-dircode-sub}

Whenever two endpoints inside a common rank piece carry distinct fixed labels,
a static binary code separates their roles into pure issuers and pure receivers
per color, turning every physical component inside a piece into a directed
star. Combining this separation with direct bars at piece tops and the
posterior star filter bounds both single-position physical excess and node-cut
losses.

\begin{lemma}[Directed codes, unissued-root stars, and single-position excess]
\label{lem:adv-dircode}
Let $U$ be a finite color universe and let $\mathcal{D}$ be a family of
$N_{\mathrm{dom}}$ subsets $D\subseteq U$, each of size $|D|\ge P_{\mathrm{dom}}$.
\begin{enumerate}
  \item \emph{Directed binary difference codes.} If a label length
        $L_{\mathrm{bit}}\ge 1$ satisfies
        $L_{\mathrm{bit}}+\log_2(2N_{\mathrm{dom}})\le P_{\mathrm{dom}}/64$,
        then there exist static subsets $A_z\subseteq U$, one for each binary
        string $z\in\{0,1\}^{L_{\mathrm{bit}}}$, such that simultaneously for
        every $D\in\mathcal{D}$ and every ordered pair of distinct strings
        $z\ne z'$,
        \[
          |(A_{z'}\setminus A_z)\cap D|\ge |D|/8\ge P_{\mathrm{dom}}/8.
        \]
  \item \emph{Unissued-root star rule with piece tops and disqualification.}
        Inside a rank node subdivided into $q_{\mathrm{pc}}$ consecutive pieces,
        suppose each vertex fixes a label $z\in\{0,1\}^{L_{\mathrm{bit}}}$
        throughout each piece. Route proposals $x\to y$ (lower to higher rank)
        with $z_x\ne z_y$ to colors in $A_{z_y}\setminus A_{z_x}$ (after
        removing prior exclusions, earlier issues, direct bars, and frozen-tree
        vetoes), requiring both endpoints to be unissued roots of unfrozen
        trees and retaining $y$ as the unique unissued root upon merging. At
        each piece top, compare individual unit rank steps
        (Lemma~\ref{lem:adv-clock}): if $x\to y$ was issued in color $c$ in
        that piece and $x$ crosses the top before $y$, bar $y$ from later uses
        of $c$ in the node; otherwise record $x\to y$ as a forwarded start.
        Then:
        \begin{enumerate}
          \item[(a)] Within each piece and color, no vertex can both issue and
                receive, so every physical component formed inside one piece is
                a directed star. At most $64a$ direct bars and at most $64a$
                forwarded starts occur per vertex per piece.
          \item[(b)] At a cut in an unused upper strip of the node, designating
                as candidates of each tree its unissued root and immediate
                children, disqualifying a child whenever its parent issues, and
                freezing the tree at the first candidate's crossing yields a
                valid stage projection: at most one candidate carries the right
                into later appointments, no crossed candidate is ever
                disqualified retroactively, and no frozen tree grows below the
                cut.
        \end{enumerate}
  \item \emph{Single-position physical excess.} Consider either a crossing
        palette on a position of $B_i$ child intervals (where every issue goes
        to a strictly higher child) or a star-per-piece palette as in~(2) with
        $q_{\mathrm{pc}}$ pieces ($q_{\mathrm{pc}}=B_i$ for a single position
        of $B_i$ children), physical degree at most $\Delta$, at most $D$
        issues per issuer, and initial menus of size at least $p_{\min}$ after
        all prior exclusions. Applying Theorem~\ref{thm:adv-psf} with immediate
        certification and parameter $M\ge 2$ deletes at most one eighth of each
        initial menu and deterministically guarantees, at every prefix and for
        every vertex set $S$,
        \[
          Z_{\mathrm{ph}}(S)
          =\sum_{c,T}(|T\cap S|-1)_+
          \le O\biggl(a q_{\mathrm{pc}}
            +\frac{a D M}{p_{\min}}
            +\frac{\log_2(2+\Delta)}{\log_2 M}\biggr)|S|.
        \]
        In particular, for a single position of $B_i$ children with
        $aDM/p_{\min}+\log_2(2+\Delta)/\log_2 M=O(aB_i)$, we obtain
        $Z_{\mathrm{ph}}(S)\le O(aB_i)|S|$ on every set $S$, so any two fixed
        actors lie in a common physical component of that position in at most
        $b_{\mathrm{ph}}=O(aB_i)$ colors. Moreover, under the disqualification
        cut of~(2b) with simultaneous batch peeling on leaf batches and direct
        physical neighbors (Lemma~\ref{lem:adv-rankcut}), every issuing vertex
        loses at most
        $O(a q_{\mathrm{pc}}+aDM/p_{\min}+\log_2(2+\Delta)/\log_2 M)$ colors at
        the cut (including disqualifications), while every vertex that never
        issued in the node loses at most $O(a)$ colors.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~1.} Include each $c\in U$ in $A_z$ independently with probability~$1/2$. For fixed $D\in\mathcal{D}$ ($m=|D|\ge P_{\mathrm{dom}}$) and distinct $z,z'$, $|(A_{z'}\setminus A_z)\cap D|\sim\mathrm{Bin}(m,1/4)$ falls below $m/8$ with probability at most $\exp(-m/32)\le\exp(-P_{\mathrm{dom}}/32)$ by the lower Chernoff tail ($\delta=1/2$). Union-bounding over $N_{\mathrm{dom}}$ domains and $\le 2^{2L_{\mathrm{bit}}}$ pairs gives $N_{\mathrm{dom}}2^{2L_{\mathrm{bit}}}\exp(-P_{\mathrm{dom}}/32)<1$ whenever $L_{\mathrm{bit}}+\log_2(2N_{\mathrm{dom}})\le P_{\mathrm{dom}}/64$.

\emph{Part~2.} For~(a), each $v$ holds one label $z_v$ per piece, so $v$ can issue $c$ only if $c\notin A_{z_v}$ and receive $c$ only if $c\in A_{z_v}$; together with the unissued-root rule, every piece-color forms disjoint directed stars. At each piece top, every direct bar at $y$ (resp.\ forwarded start at $x$) has the opposite endpoint already above the top at the last instant $y$ (resp.\ $x$) is below it, so Lemma~\ref{lem:adv-clock} bounds both by $64a$ per vertex per piece.
For~(b), if a parent $y$ issues $c$ after receiving $x\to y$, the receipt occurred in an earlier piece without barring $y$ (hence is a forwarded start). Since the cut lies in an unused upper strip, all proposals occur below it, and every merger/issue occurs on an unfrozen tree whose candidates have not yet crossed; thus disqualifying immediate children when $y$ issues never invalidates an earlier crossing, and freezing on first candidate crossing prevents further growth below the cut, ensuring at most one candidate carries the right forward.

\emph{Part~3.} In a crossing palette on $B_i$ children, every issue crosses the top of the issuer's child, so Lemma~\ref{lem:adv-clock} gives $\le 64aB_i$ issues per vertex and hence $Z_{\mathrm{ph}}(S)\le 64aB_i|S|$. In a star-per-piece palette with $q_{\mathrm{pc}}$ pieces, Lemma~\ref{lem:adv-forward} gives $Z_{\mathrm{ph}}(S)\le Z_{\mathrm{leaf}}(S)+(a+64aq_{\mathrm{pc}})|S|$, and Theorem~\ref{thm:adv-psf} (immediate certification, parameter~$M\ge 2$; batches have distinct issuers since each vertex issues each color at most once) deletes $\le 1/8$ of each menu and bounds $Z_{\mathrm{leaf}}(S)$ by $O(a+aDM/p_{\min}+\log_2(2+\Delta)/\log_2 M)|S|$. Combining gives the $Z_{\mathrm{ph}}(S)$ bound (and $b_{\mathrm{ph}}=O(aB_i)$ via $S=\{u,v\}$). At the disqualification cut~(2b), simultaneous peeling (Lemma~\ref{lem:adv-rankcut}) on monotone leaf-batch partitions and direct physical neighbors bounds earlier batch siblings by $O(a+aDM/p_{\min}+\log_2(2+\Delta)/\log_2 M)$ and earlier direct neighbors by $O(a)$; issuing vertices add at most $64aq_{\mathrm{pc}}$ forwarded-start disqualifications, whereas non-issuers remain unissued roots with no siblings and lose only $O(a)$ colors to earlier direct children.
\end{proof}

\subsection{Spare-switch mask concentration}
\label{sec:adv-bins-sub}

The following concentration lemma bounds the number of overloaded static masks
and supports switching between two spare copies of a palette.

\begin{lemma}[Single-level $2$-copy spare-switch concentration]
\label{lem:adv-bin-balance}
Let $N\le\exp(C_{\mathrm{v}} J)$ be a number of visits for a fixed constant
$C_{\mathrm{v}}\ge 1$. On $p$ indices (either unbinned with $K=p$, or
equitably partitioned into $K$ bins of sizes in $[p/(2K),2p/K]$), let
$A_1,\dots,A_N$ be independent raw masks of rate $\rho_0\in(0,1/8]$ (per index
or per bin) with $K\rho_0^2\ge C_0 J$. Given fixed
$\delta_0,\kappa_0\in(0,1/8)$ and coordinate ceiling $C_5\ge 1$, for
sufficiently small $\xi=\xi(\delta_0,\kappa_0,C_5)>0$ and large $C_0$, with
high probability (simultaneously with $|A_j|=\Theta(\rho_0 p)$ and
$|A_j\cap A_{j'}|=O(\rho_0^2 p)$ for $j\ne j'$), every vector
$U\in[0,C_5]^p$ with $\sum_c U(c)\le\xi p$ has fewer than
$m_0=\lceil\kappa_0/\rho_0\rceil$ masks $A_j$ satisfying
$U(A_j):=\sum_{c\in A_j}U(c)\ge\delta_0\rho_0 p$. Consequently, maintaining two
disjoint copies $b_0\in\{0,1\}$ sharing the masks $A_j$ with monotone occupancy
vectors $U^0,U^1\in[0,C_5]^p$ of totals at most $\xi p$ and single-step
increments $o(\rho_0 p)$, and choosing $b_0=1$ on block $j$ iff
$U^0(A_j)\ge\delta_0\rho_0 p$, produces fewer than $m_0$ switches and keeps
$U^{b_0}(A_j)<2\delta_0\rho_0 p$ throughout every block (for $\kappa_0$ small
relative to $\delta_0$).
\end{lemma}
\begin{proof}
Assume $K=p$ (the binned case aggregates by bin and replaces $(p,C_5)$ by $(K,2C_5)$). For fixed $m_0=\lceil\kappa_0/\rho_0\rceil$ masks $A_{j_r}$, $\sum_{r=1}^{m_0}U(A_{j_r})$ is maximized over $\{U\in[0,C_5]^p:\sum U\le\xi p\}$ at $C_5\ind_S$ with $|S|=s=\lceil\xi p/C_5\rceil$. Then $Y=\sum_{r=1}^{m_0}|S\cap A_{j_r}|\sim\mathrm{Bin}(m_0 s,\rho_0)$ has mean $\mu\le 2\kappa_0(\xi p/C_5+1)$; taking $2e^2\xi<\delta_0$, the upper tail at $t=\delta_0 m_0\rho_0 p/C_5\ge\delta_0\kappa_0 p/C_5$ is $\le\exp(-t)$, beating $\binom{p}{s}N^{m_0}\le\exp(O((\xi/C_5)\ln(C_5/\xi))p+C_{\mathrm{v}}J m_0)$ for small~$\xi$ (as $K\rho_0^2\ge C_0 J$). Under the $2$-copy rule, monotonicity of $U^0$ ensures $<m_0$ switches, and pair overlaps give $U^1(A_j)\le C_5 m_0\cdot O(\rho_0^2 p)<\delta_0\rho_0 p$ for small $\kappa_0$; adding $o(\rho_0 p)$ gives $U^{b_0}(A_j)<2\delta_0\rho_0 p$.
\end{proof}

\subsection{Static individual visit masks and future-mask vetoes}
\label{sec:adv-visit-masks-sub}

We now assemble the static properties and deterministic online vetoes for
individual-index visit masks, including single- and two-future-mask weighted
vetoes, cumulative weighted-probability protection, spacing exclusions, and the
narrow one-palette-per-exception rule.

\begin{lemma}[Static individual visit masks and future-mask vetoes]
\label{lem:adv-visit-masks}
Let $[P_*]$ be an indexed palette and $[N]$ an ordered sequence of visits with
$P_*,N\le\exp(C_{\mathrm{v}}J)$, let $\rho\in(0,1/8]$ satisfy
$1/\rho\le\exp(C_{\mathrm{v}}J)$, and let $\mathcal{D}$ be a family of at most
$\exp(C_{\mathrm{v}}J)$ domains $D\subseteq[P_*]$ with $p_D=|D|$ satisfying
$\rho^2 p_D\ge C_0 J$. Let $\mathcal{M}$ be a family of prescribed pairs
$(i,M)$ ($i\in[N]$, $M\subseteq D$) satisfying
$\sum_{(i,M)\in\mathcal{M}}\exp(-\rho|M|/8)\le 1/8$.
\begin{enumerate}
  \item \emph{Existence, overlaps, and heavy-set tails.} Let $B\ge 1$ satisfy
        $\rho B\ge C_0 J$, and set $h_0=\lceil 8\rho B\rceil$ and
        $K_{\mathrm{h}}=\lceil C_0'J/\rho\rceil$. Sampling $A_1,\dots,A_N\subseteq[P_*]$
        by including each $(i,c)$ independently with probability $\rho$, there
        exists a static choice of $\{A_i\}$ such that for large
        $C_0'=C_0'(C_{\mathrm{v}})$ and $C_0=C_0(C_{\mathrm{v}})$:
        \begin{enumerate}
          \item[(a)] $|M\cap A_i|\ge\rho|M|/2$ for every $(i,M)\in\mathcal{M}$;
          \item[(b)] $|A_i\cap D|\le 2\rho p_D$ for all $i,D$, and
                $|A_i\cap A_j\cap D|\le 2\rho^2 p_D$ for all $i\ne j$ and $D$;
          \item[(c)] for every $S\subseteq[P_*]$ with $|S|\le B$, at most
                $K_{\mathrm{h}}$ indices $j\in[N]$ satisfy $|S\cap A_j|\ge h_0$;
          \item[(d)] \emph{Triple overlaps and two-mask pair tail:} if in
                addition $\rho^3 p_D\ge C_0 J$ (or per bin
                $\rho^3 p_D/K_{\mathrm{bin}}\ge C_0 J$) and
                $\rho^2 Y_{\mathrm{f}} B\ge C_0 J$ for a parameter
                $Y_{\mathrm{f}}\ge 1$ and an additive term $a_0\le\rho B$, then
                $|A_i\cap A_j\cap A_l\cap D|\le 2\rho^3 p_D$ for all distinct
                $i,j,l$ and $D$ (and per bin analogously), and for any fixed
                $C_5\ge 1$, putting $m_0=\lceil C_7 J/\rho^2\rceil$ and
                $C_6\ge 2e^2 C_5$, every $S\subseteq[P_*]$ with $|S|\le B$ has
                at most $2m_0^2$ unordered pairs $\{j,l\}$ ($j\ne l$) satisfying
                $|S\cap A_j|\le C_5 Y_{\mathrm{f}}(\rho B+a_0)$,
                $|S\cap A_l|\le C_5 Y_{\mathrm{f}}(\rho B+a_0)$, and
                $|S\cap A_j\cap A_l|\ge C_6 Y_{\mathrm{f}}\rho^2 B$.
        \end{enumerate}
  \item \emph{Retained-record containment.} Under the unissued-root rule with
        stars per visit, direct bars $F_i(v)$ (size $\le 64a$) at visit tops,
        and permanent rank cuts (Lemma~\ref{lem:adv-rankcut}) at starts of
        groups of $\lambda$ visits yielding earlier-peer sets $P_i(v)$ of size
        at most $B'$ (setting $P_i(v)=[P_*]$ at non-cut visits), maintain
        $S_1(v)=\varnothing$ and
        $S_{i+1}(v)=(S_i(v)\cup F_i(v))\cap P_{i+1}(v)$ (so
        $|S_i(v)\cup F_i(v)|\le B'+\lambda\cdot 64a$). Then at any prefix and
        target visit $j$, every color in $A_j$ offered at visit $j$ on behalf
        of $v$ by a different input root belongs to one single set: $S_j(v)$ if
        $v$ has crossed the cut into $j$, or $S_i(v)\cup F_i(v)$ (with
        unfinished $F_i(v)$) at the latest reached visit $i<j$ otherwise.
  \item \emph{General weighted future-mask veto (single- and two-mask).}
        Suppose a site maintains records $S_1,S_2,\dots\subseteq[P_*]$ of size
        $|S_t|\le B$ evolving over rounds $t=1,2,\dots$ by adding a set $F_t$
        and then applying arbitrary deletions ($S_{t+1}\subseteq S_t\cup F_t$).
        Let $\mathcal{T}$ be a family of target subsets $T\subseteq[P_*]$, each
        active at rounds $t<\tau(T)$, such that: (i)~at every round $t$ with
        raw domain $R_t$ and every active $T$,
        $|R_t\cap T|\le C_{\mathrm{ov}}\sigma|R_t|$; (ii)~at every encountered
        record $S$ (including unfinished $S_t\cup F'_t$, $F'_t\subseteq F_t$),
        at most $K_{\mathrm{tgt}}$ active or just-expiring targets satisfy
        $|S\cap T|\ge h$; and (iii)~in every round $t$ and active target $T$,
        $|F_t\cap T|\le e_{\mathrm{tgt}}$. Set
        $D_0=\lceil C_1(\sigma B+e_{\mathrm{tgt}}+1)\rceil$,
        $\gamma=1+1/D_0$, and $f(d)=0$ for $d<h$, $f(d)=\gamma^{d-h}$ for
        $d\ge h$. At round $t$, set $d_T=|S_t\cap T|$ for $\tau(T)>t$ and
        $W_t=\sum_{\tau(T)>t}f(d_T)$, and forbid any candidate addition $c$
        violating
        \[
          \sum_{\tau(T)>t:\,c\in T} f(d_T)\le C_3\sigma W_t.
        \]
        Then this veto removes at most $(C_{\mathrm{ov}}/C_3)|R_t|$ options
        from $R_t$, and choosing $C_1\ge\max(4C_3,2)$ deterministically
        guarantees, for every encountered record $S$ and active or
        just-expiring target $T$,
        \[
          |S\cap T|
          \le h + O\bigl((\sigma B+e_{\mathrm{tgt}}+1)\ln(2K_{\mathrm{tgt}})\bigr).
        \]
        In particular:
        \begin{enumerate}
          \item[(a)] \emph{Single-mask veto:} taking $\mathcal{T}=\{A_j\}$,
                $\sigma=\rho$, $h=h_0$, $K_{\mathrm{tgt}}=K_{\mathrm{h}}$ via
                Part~(1c) yields
                $|S\cap A_j|=O(\rho B+(\rho B+e_{\mathrm{tgt}}+1)\ln(2J/\rho))$.
          \item[(b)] \emph{Two-mask veto:} running~(a) simultaneously with
                targets $T=A_j\cap A_l$ ($\tau(T)=\min(\tau(A_j),\tau(A_l))$,
                $\sigma=\rho^2$, $h=C_6 Y_{\mathrm{f}}\rho^2 B$,
                $K_{\mathrm{tgt}}=2m_0^2$, with $a_0=e_{\mathrm{tgt}}+1\le\rho B$
                and $Y_{\mathrm{f}}=\lceil\ln(2J/\rho)\rceil$) via Part~(1d)
                yields
                $|S\cap A_j\cap A_l|
                =O\bigl(Y_{\mathrm{f}}\rho^2 B
                +(\rho^2 B+e_{\mathrm{tgt}}+1)\ln(2J/\rho)\bigr)$.
        \end{enumerate}
  \item \emph{Cumulative weighted-probability veto, spacing, and narrow
        one-palette-per-exception rule.} Fix small $\delta,\kappa>0$ with
        $\rho\le\kappa$, $k_0=\lceil\kappa/\rho\rceil$, and coordinate cap
        $C_5\ge 3$; take $\xi_0>0$ small as in Lemma~\ref{lem:adv-bin-balance}
        so that simultaneously with~(1), on every domain $D\in\mathcal{D}$ of
        size $p=|D|$, every $U\in[0,C_5]^D$ with $\sum_{c\in D}U(c)\le\xi_0 p$
        has fewer than $k_0$ visits $j$ with $\sum_{c\in A_j\cap D}U(c)\ge\delta\rho p$.
        \begin{enumerate}
          \item[(a)] \emph{Cumulative probability veto:} On an active domain
                $D$ at site $x$, maintain
                $U_x(c)=\ind\{\text{issued by }x\}+(2/\eta)s_x(c)$, where
                $s_x(c)=\sum_e w_e p_{e,c}$ sums weighted (or unit-weight)
                pre-draw conditional issuing probabilities ($\eta\in(0,1/8]$).
                If $\sum_{c\in D}U_x(c)\le\xi_0 p$ at every visit entry and the
                total increase of $U_x$ in one visit is $o(\rho p)$ (with
                single-coordinate increase of $s_x(c)$ below $\eta/2$), then at
                each visit $i$ excluding colors with $U_x(c)\ge 1$ at either
                endpoint and barring $\bigcup_{j>i\text{ marked}}A_j$---where
                $j>i$ is marked iff $\sum_{c\in A_j\cap D}U_x(c)\ge\delta\rho p$---removes
                at most $4\kappa\rho p$ options from $A_i\cap D$, ensures prior
                unavailable colors at entry to every visit $j$ number at most
                $2\delta\rho p$ per endpoint, and maintains $s_x(c)\le\eta$
                through every draw including a stopping draw.
          \item[(b)] \emph{Spacing exclusion:} Barring
                $\bigcup_{l=\max(1,i-\lfloor\kappa/\rho\rfloor)}^{i-1}A_l$ at
                visit $i$ removes at most $2\kappa\rho p$ options from
                $A_i\cap D$ and enforces a spacing of more than
                $\lfloor\kappa/\rho\rfloor$ visits between active visits of any
                fixed color.
          \item[(c)] \emph{Narrow one-palette-per-exception rule:} Suppose a
                range is partitioned into $m$ fixed narrow groups
                $D_1,\dots,D_m$ of size $p$ each, with issuer cell strictly
                below receiver cell, at most $b_0$ issues per visit and group
                at a site, and total permanent bars per group at a site at most
                $\xi_0 p$. Call visit $i$ \emph{exceptional} for group $r$ at
                $x$ if existing permanent bars of $D_r$ meet $A_i\cap D_r$ in
                at least $\delta\rho p$ colors. Then fewer than $k_0$ visits
                are exceptional for each group $r$ at $x$. Numbering these
                exceptional visits $1,\dots,k_0-1$ per group in the position
                label ($O(m\log_2(2k_0))$ bits) and routing agreeing endpoints
                for exceptional $(r,q)$ to a dedicated unissued-root palette of
                $\Theta(\rho p)$ colors uses $O(mp)$ total colors; each vertex
                uses a given $(r,q)$-palette in at most one visit, its edges
                form stars over the entire stage with at most $b_0$ issues per
                vertex per palette (and at most $b_0 m k_0$ across all
                exceptional palettes), and Theorem~\ref{thm:adv-psf} applies
                directly on menus of size $\Omega(\rho p)$.
        \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~1.} Parts~(a) and~(b) (and triple overlaps in~(d)) follow directly from lower/upper Chernoff tails and the hypotheses. For~(c), for fixed $S$ ($|S|\le B$) and $K_{\mathrm{h}}$ visits, each $|S\cap A_j|\le_{\mathrm{st}}\mathrm{Bin}(B,\rho)$ exceeds $8\rho B$ with probability $\le\exp(-8\rho B)$, giving $\exp(-8C_0'JB)$ jointly; this beats $P_*^B N^{K_{\mathrm{h}}}\le\exp(C_{\mathrm{v}}JB+C_{\mathrm{v}}J K_{\mathrm{h}})$ since $\rho B\ge C_0 J$. For the pair tail in~(d), let $L_1=C_5 Y_{\mathrm{f}}(\rho B+a_0)\le 2C_5 Y_{\mathrm{f}}\rho B$, $L_2=C_6 Y_{\mathrm{f}}\rho^2 B$, and let $G_S$ be the simple graph on $[N]$ of pairs $\{j,l\}$ with $|S\cap A_j|,|S\cap A_l|\le L_1$ and $|S\cap A_j\cap A_l|\ge L_2$. Any graph with $>2m_0^2$ edges contains an $m_0$-star or an $m_0$-matching (a maximal matching $M$ covers all edges, so $|E|\le 2m_0|M|$ when $\Delta(G_S)<m_0$). For a prescribed $m_0$-matching, the $m_0$ intersections are independent and dominated by $\mathrm{Bin}(B,\rho^2)$, giving $\le\exp(-m_0 L_2)\le\exp(-C_6 C_7 Y_{\mathrm{f}}JB)$. For a prescribed $m_0$-star centered at $j_0$, conditioning on $A_{j_0}$ with $|S\cap A_{j_0}|\le L_1$ makes the $m_0$ intersections independent and dominated by $\mathrm{Bin}(\lfloor L_1\rfloor,\rho)$ (mean $\le 2C_5 Y_{\mathrm{f}}\rho^2 B\le L_2/e^2$), again giving $\le\exp(-C_6 C_7 Y_{\mathrm{f}}JB)$. Since $\rho^2 Y_{\mathrm{f}}B\ge C_0 J$, this beats the $\le\exp(C_{\mathrm{v}}JB+2C_{\mathrm{v}}Jm_0)$ choices of $S$ and $\le 2m_0$ indices.

\emph{Part~2.} Any color offered in visit $j$ on behalf of $v$ by another input root had $v$'s first personal issue in some visit $l<j$ whose receiver crossed the top of $l$ before $v$ (else barred there), placing the color in $F_l(v)$. At every intervening group cut $i'\le j$ reached by $v$, an earlier member of $v$'s tree must have crossed before $v$ (else all later crossers are barred and lower roots are barred on crossing), placing the color in $P_{i'}(v)$. Thus the color stays in $S_j(v)$ once $v$ reaches $j$, or in $S_i(v)\cup F_i(v)$ at $v$'s latest reached visit $i<j$.

\emph{Part~3.} Averaging over $c\in R_t$ using~(i) gives $\sum_{c\in R_t}\sum_{\tau(T)>t:\,c\in T}f(d_T)\le C_{\mathrm{ov}}\sigma|R_t|W_t$, so $\le(C_{\mathrm{ov}}/C_3)|R_t|$ options fail. Let $(S_*,\mathcal{T}_*)$ attain the maximum $W_*=\sum_{T\in\mathcal{T}_*}f(|S\cap T|)$ over all encountered records $S$ (summing $\tau(T)\ge t$ for $S_t$ and $\tau(T)>t$ for $S_t\cup F'_t$). Date each $c\in S_*$ to its last addition round $t(c)$ (always $<\tau(T)$ for $T\in\mathcal{T}_*$), and order $S_*$ by nondecreasing $t(c)$. For $T\in\mathcal{T}_*$ with $d_T^*=|S_*\cap T|$, the $(\ell+1)$st color $c\in S_*\cap T$ sees $|S_{t(c)}\cap T|\ge\ell-e_{\mathrm{tgt}}$ by~(iii) and hence contributes $\ge f(\ell-e_{\mathrm{tgt}})$ to $c$'s veto sum. Summing over all $c\in S_*$ ($|S_*|\le B$, $W_{t(c)}\le W_*$) gives $\sum_{T\in\mathcal{T}_*}\sum_{\ell=0}^{d_T^*-1}f(\ell-e_{\mathrm{tgt}})\le C_3\sigma B W_*$. For each $T$ with $d_T^*\ge h$, the inner sum equals $D_0(\gamma^{(d_T^*-e_{\mathrm{tgt}}-h)_+}-1)\ge D_0(\gamma^{-e_{\mathrm{tgt}}}f(d_T^*)-1)\ge D_0(f(d_T^*)/2-1)$ (since $D_0\ge 2e_{\mathrm{tgt}}$ gives $\gamma^{-e_{\mathrm{tgt}}}\ge e^{-1/2}>1/2$). By~(ii), $\le K_{\mathrm{tgt}}$ targets have $f(d_T^*)>0$, so $D_0(W_*/2-K_{\mathrm{tgt}})\le C_3\sigma B W_*\le(D_0/4)W_*$ ($C_1\ge 4C_3$), yielding $W_*\le 4K_{\mathrm{tgt}}$; taking logarithms with $\ln(1+1/D_0)\ge 1/(2D_0)$ proves the bound. Specializing gives~(a) and~(b) (with~(a) verifying the individual bounds for~(1d)).

\emph{Part~4.} The concentration property is unbinned Lemma~\ref{lem:adv-bin-balance}. For~(a), $<k_0$ future masks are marked, deleting $\le k_0\cdot 2\rho^2 p\le 4\kappa\rho p$ options from $A_i\cap D$; marked masks freeze while unmarked ones grow by $o(\rho p)$, inductively maintaining $\sum_{c\in A_j\cap D}U_x(c)\le 2\delta\rho p$, $s_x(c)\le\eta$, and $U_x(c)\le 3\le C_5$. Part~(b) follows from~(1b) ($(\kappa/\rho)\cdot 2\rho^2 p=2\kappa\rho p$). For~(c), applying concentration to permanent bars in $D_r$ gives $<k_0$ exceptional visits per group ($O(mk_0\rho p)=O(mp)$ total colors). Each vertex uses a given $(r,q)$-palette in at most one visit, and issuer cells lie strictly below receiver cells, so each $(r,q)$-color forms stars over the stage with $\le b_0$ issues per vertex and Theorem~\ref{thm:adv-psf} applies on menus of size $\Omega(\rho p)$.
\end{proof}

\subsection{Overlapping-stage inventory and frozen retrospective weights}
\label{sec:adv-ovl-sub}

When stages of different groups overlap in rank, a color inventory can still be
shared across all of them without knowing in advance which earlier overlapping
stages will incur misses. Freezing multiplicative weights on settled batches at
stage start compares within a factor of two to the retrospective start-order
weights.

\begin{lemma}[Overlapping-stage inventory and frozen retrospective weights]
\label{lem:adv-ovl-inventory}
Let $\mathcal{I}$ be a family of half-open rank intervals (stages) ordered by
nondecreasing left endpoint (with fixed ties), such that every interval
$I\in\mathcal{I}$ intersects at most $h_{\mathrm{ovl}}\ge 0$ strictly earlier
intervals in start order. Take an inventory $[P']$ of real colors; when
$h_{\mathrm{ovl}}=0$ (pairwise disjoint intervals) require each interval to use
at most $P'$ coordinates, and when $h_{\mathrm{ovl}}\ge 1$ require $P'$ to be
at least twice the maximum simultaneous width of overlapping intervals at any
rank. Subdivide each prescribed raw domain of each interval deterministically
(in ordinal order before placement) into pieces of sizes in $[p_0,2p_0]$,
letting $\mathcal{F}$ be the collection of all resulting pieces across all
intervals, with $|\mathcal{F}|\le\exp(C_{\mathrm{v}}J)$. Set $\sigma=p_0/P'$
and assume $p_0^2/P'\ge C_0 J$.
\begin{enumerate}
  \item \emph{Static injections and pairwise overlaps.} Process intervals
        $I\in\mathcal{I}$ in start order, choosing for each $I$ a uniformly
        random injection of $I$'s coordinates into the subset of $[P']$
        disjoint from all earlier intersecting intervals (a uniform permutation
        of $[P']$ when $h_{\mathrm{ovl}}=0$ and width equals $P'$). For large
        absolute $C_1$ (e.g., $C_1=8e^2$) and $C_0=C_0(C_{\mathrm{v}})$, there
        exists a static choice of injections such that simultaneously for every
        two pieces $M,F\in\mathcal{F}$ from different intervals,
        \begin{equation}\label{eq:ovl-pair}
          |M\cap F|\le C_1\sigma |M|.
        \end{equation}
  \item \emph{Frozen retrospective-weight rule.} Suppose at a site $v$, each
        interval $I\in\mathcal{I}$ eventually contributes a batch $B_I$ of at
        most $\Delta_*\ge 1$ new permanent misses to $[P']$ (all approved for
        personal use in $I$ at $v$), with total $\sum_{I\in\mathcal{I}}|B_I|\le M_*$
        through a prefix (up to a first proposed shortage). Put
        $D_*=(h_{\mathrm{ovl}}+1)\Delta_*$. At the start of $I$ (after settling
        all intervals ending at or before $\mathrm{start}(I)$), let
        $\mathcal{F}_{>I}$ denote all pieces of intervals strictly later than
        $I$ in start order. For each $F\in\mathcal{F}_{>I}$, let $k_F$ count
        misses in $F$ from batches already settled before $\mathrm{start}(I)$,
        set $w_F=2^{k_F/D_*}$, and freeze the approved set for $I$ at $v$ to
        all coordinates $c$ of $I$ satisfying
        \begin{equation}\label{eq:ovl-veto}
          \sum_{F\in\mathcal{F}_{>I}:\,c\in F} w_F
          \le C_2\sigma \sum_{F\in\mathcal{F}_{>I}} w_F
        \end{equation}
        (approving all coordinates if $\mathcal{F}_{>I}=\varnothing$). Then
        \eqref{eq:ovl-veto} deletes at most a $C_1/C_2$ fraction of every piece
        (and hence every subdivided raw domain) of $I$, and deterministically
        on every prefix the number of prior misses in every piece $F$ of every
        interval $I$ at its actual uses is at most
        \begin{equation}\label{eq:ovl-bound}
          D_*\log_2|\mathcal{F}|+\frac{2C_2}{\ln 2}\sigma M_*
          =O(D_* J + C_2\sigma M_*).
        \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~1.} For pieces $M,F\in\mathcal{F}$ from distinct intervals $I'<I$ (if $I'\cap I\ne\varnothing$, $M\cap F=\varnothing$), conditional on placements before $I$, $|M\cap F|$ is hypergeometric from a free pool $P_{\mathrm{free}}\ge P'/2$ with mean $\mu\le|M|\cdot 2p_0/(P'/2)\le 8\sigma\min(|M|,|F|)$. By the hypergeometric upper tail ($C_1=8e^2$), $\Prb[|M\cap F|\ge C_1\sigma\min(|M|,|F|)]\le\exp(-C_1 p_0^2/P')$; union-bounding over $|\mathcal{F}|^2\le\exp(2C_{\mathrm{v}}J)$ pairs using $p_0^2/P'\ge C_0 J$ proves~\eqref{eq:ovl-pair}.

\emph{Part~2.} Averaging~\eqref{eq:ovl-veto} over $c\in M$ via~\eqref{eq:ovl-pair} rejects $\le(C_1/C_2)|M|$ coordinates. For~\eqref{eq:ovl-bound}, fix a prefix and incorporate realized batches $B_I$ in start order, letting $\widehat{k}_F$ count misses in $F\in\mathcal{F}_{>I}$ from $\bigcup_{I'<I}B_{I'}$ and $\widehat{w}_F=2^{\widehat{k}_F/D_*}$. Every batch settled before $\mathrm{start}(I)$ strictly precedes $I$, and every earlier $I'<I$ not yet settled intersects $I$ (at most $h_{\mathrm{ovl}}$ intervals, $\le\Delta_*$ misses each), so $0\le\widehat{k}_F-k_F\le h_{\mathrm{ovl}}\Delta_*\le D_*$, giving $w_F\le\widehat{w}_F\le 2w_F$. With $m=|B_I|$ and $m_F=|B_I\cap F|\le D_*$, $2^x\le 1+x$ ($x\in[0,1]$) and~\eqref{eq:ovl-veto} give
\begin{align*}
  \sum_{F\in\mathcal{F}_{>I}}\widehat{w}_F 2^{m_F/D_*}
  &\le \sum_{F\in\mathcal{F}_{>I}}\widehat{w}_F
    +\frac{2}{D_*}\sum_{c\in B_I}\sum_{F\ni c}w_F \\
  &\le \Bigl(1+\frac{2C_2\sigma m}{D_*}\Bigr)\sum_{F\in\mathcal{F}_{>I}}\widehat{w}_F
  \le \exp\Bigl(\frac{2C_2\sigma m}{D_*}\Bigr)\sum_{F\in\mathcal{F}_{>I}}\widehat{w}_F.
\end{align*}
Dropping reached intervals only decreases the sum; telescoping from initial weight $|\mathcal{F}|$ yields $2^{\widehat{k}_F/D_*}\le|\mathcal{F}|\exp(2C_2\sigma M_*/D_*)$ and hence~\eqref{eq:ovl-bound} (overlapping earlier intervals use disjoint colors and add no misses to~$F$).
\end{proof}

\subsection{Visibility discovery, chronological references, and cooldown elections}
\label{sec:adv-disc-cool-sub}

We next present the two core structural tools for bounding excess on large and
small sets---visibility discovery and growing-ball chronological references---and
then the cooldown, stationary-election, retained-record, and two-cut ballot
machinery across epochs.

Consider a family of color partitions on at most $n$ names starting as
singletons and undergoing at most one merger per draw. At each completed state,
every class has a subset of \emph{visible} members, such that each vertex is
invisible in at most $b'$ colors at that state (the invisible colors may vary
over time; set $b'=0$ when all members are visible). At every source vertex,
append each currently visible classmate in any color to a permanent list in
order of first entry (with fixed ties), retaining earlier entries even after
the destination ceases to be visible; the source itself need not be visible.
Suppose every permanent list has length at most $N_0$. A \emph{description}
specifies $l\ge 1$ starting names and $u\ge 0$ marks, each mark naming a source
by its discovery index and a position on its permanent list. Initially discover
the $l$ starts; after each update follow all available marks to closure in
fixed order (including old list entries at newly discovered sources). A draw is
counted as a \emph{hit} if it merges two classes both containing names
discovered strictly \emph{before} that draw. Encoding the weak composition of
$u$ marks across $l+u$ discovery slots as a binary string of $u$ ones and
$l+u-1$ zeros ($\binom{l+2u-1}{u}\le 2^{2(l+u)}$) together with the starts and
list positions shows that for given $l\ge 1,u\ge 0$ there are at most
\begin{equation}\label{eq:adv-descriptions}
  n^l\,2^{2(l+u)}\,N_0^u
\end{equation}
descriptions.

\begin{lemma}[Changing-visibility discovery]\label{lem:adv-discovery}
Fix a completed prefix. Assume every description $(l,u)$ counts at most
$A_0 l+A_1 u$ hits. Let $t\ge 2$ be an integer, and suppose $Z(S)\le D_s|S|$
for all sets $S$ of size $|S|<t$ at this prefix. Then for every vertex set $W$,
\[
  Z(W)
  \le\Bigl(b'+D_s+1+\frac{A_0/t+A_1}{1-2/e}\Bigr)|W|.
\]
Moreover:
\begin{enumerate}
  \item \emph{Two-price tag-restricted variant.} If each vertex $v\in V_0$ is
        assigned an arbitrary color set $A(v)$ and
        $S_c:=X_0\cup\{v\in V_0:c\in A(v)\}$ satisfies the restricted small-set
        bound $\sum_{c,T}(|T\cap S_c|-1)_+\le P_*|X_0|+K_*|V_0|$ whenever
        $|X_0\cup V_0|<t$ (while permanent lists and descriptions remain defined
        on the full unrestricted partitions), then for all $X_0,V_0$,
        \[
          \sum_{c,T}(|T\cap S_c|-1)_+
          \le P_*|X_0|+K_*|V_0|
            +\Bigl(b'+1+\frac{A_0/t+A_1}{1-2/e}\Bigr)|X_0\cup V_0|.
        \]
  \item \emph{Stopped-moment replay consequence.} If on every realized history
        every description $(l,u)$ has cumulative conditional hit probability at
        most $E_0(l+u)$, then simultaneously over all $l\ge 1,u\ge 0$ and all
        descriptions, the hit count is $O(Xl+(\log_2(2N_0)+E_0)(l+u))$ except
        with probability at most $2^{-3X}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Restrict the directed graph of permanent lists to $W$, calling $v\in W$ \emph{reached} once $\ge t$ vertices of $W$ (including $v$) can reach $v$. Let $A_{r-1}\subseteq W$ be the vertices reached before draw $r$ and $E_r=A_r\setminus A_{r-1}$ those newly reached after draw $r$ (appending a final idle step marking all remaining vertices reached). Writing $Z_r$ for the excess after draw $r$, decompose
\[
  Z_r(A_r)-Z_{r-1}(A_{r-1})
  =\bigl[Z_{r-1}(A_{r-1}\cup E_r)-Z_{r-1}(A_{r-1})\bigr]
   +\bigl[Z_r(A_r)-Z_{r-1}(A_r)\bigr].
\]
In the first bracket, dropping currently invisible incidences of $E_r$ costs $\le b'|E_r|$. No remaining visible $v\in E_r$ can share an old class with $u\in A_{r-1}$ (else $u\to v$ would already make $v$ reached), and pairs in $E_r$ visible together in an old class have bidirectional arcs; each bidirectional component $C\subseteq E_r$ has $|C|<t$ (else already reached) and contributes $\le D_s|C|$ by monotonicity, bounding the first bracket by $(b'+D_s)|E_r|$. The second bracket is at most $1$ (single merger), equaling $\ind\{\text{hit on }A_{r-1}\}$ when $E_r=\varnothing$ and $\le|E_r|$ otherwise. Summing gives $Z(W)\le(b'+D_s+1)|W|+H$, where $H$ counts hits on $A_{r-1}$.

Sample each $v\in W$ independently as a start with probability $1/t$ ($L\sim\mathrm{Bin}(|W|,1/t)$ starts) and follow restricted-graph arcs to closure, keeping one mark per first non-start discovery ($U\le|W|$ marks). Whenever $L\ge 1$, this description reproduces exact discovery times and counts $\le A_0 L+A_1 U$ hits. Every draw in $H$ has two witnesses $x,y\in A_{r-1}$ on distinct merging sides, each reachable from $\ge t$ vertices of $W$ before draw $r$ and hence undiscovered with probability $\le(1-1/t)^t\le 1/e$; by a union bound, both are discovered before draw $r$ with probability $\ge 1-2/e$. Comparing expectations gives $(1-2/e)H\le(A_0/t+A_1)|W|$, proving the main bound.

Item~(1) repeats the exact same telescoping on $W=X_0\cup V_0$ (each component $C\subseteq E_r$ of size $<t$ contributes $\le P_*|C\cap X_0|+K_*|C\cap V_0|$, and restricted hits on $A_{r-1}$ are unrestricted hits). Item~(2) applies Lemma~\ref{lem:adv-moment}(2) at base~$2$ with threshold $C(Xl+(\log_2(2N_0)+E_0)(l+u))$ and union-bounds over~\eqref{eq:adv-descriptions} and all $l\ge 1,u\ge 0$.
\end{proof}

\begin{lemma}[Chronological growing-ball references]\label{lem:adv-reference}
On a fixed set $S$ of $s\ge 1$ names, let an undirected graph grow by edge
insertions (possibly several at once). Let $R_*\ge 4\ln s$ be an integer (in
particular $R_*=\lceil 16\ln(2X^4+2)\rceil$ for $s\le X^4$, or
$R_*=\lceil 16\log_2(2\lceil X^3\rceil+2)\rceil$ for $s\le\lceil X^3\rceil$).
Choose a uniformly random linear order $\pi$ of $S$ and, independently, a
uniformly random integer radius $r\in\{1,\dots,R_*\}$. At each time, assign
each vertex $v\in S$ as its \emph{reference} the $\pi$-minimum vertex in its
closed radius-$r$ ball $B_r(v)$ in the current graph. Then:
\begin{enumerate}
  \item For every pair $\{v,w\}\subseteq S$ adjacent at a specified time,
        $\Prb[\mathrm{ref}(v)=\mathrm{ref}(w)\text{ at that time}]\ge 1/2$.
  \item For every vertex $v\in S$, the expected number of distinct references
        ever assigned to $v$ over the entire history is at most $1+\ln s$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), put $s_j=|B_j(v)|$ ($s_0=1$). Adjacency gives $B_{j-1}(v)\subseteq B_j(v)\cap B_j(w)\subseteq B_j(v)\cup B_j(w)\subseteq B_{j+1}(v)$, so conditional on $r=j$, $\Prb[\mathrm{ref}(v)\ne\mathrm{ref}(w)\mid r=j]\le 1-s_{j-1}/s_{j+1}\le\ln(s_{j+1}/s_{j-1})$. Averaging over $j=1,\dots,R_*$ telescopes to $\frac{1}{R_*}\ln(s_{R_*}s_{R_*+1}/(s_0 s_1))\le(2\ln s)/R_*\le 1/2$.
For~(2), for fixed $r$, the $i$th vertex entering the growing ball $B_r(v)$ becomes a new $\pi$-minimum with probability $1/i$, summing to $\sum_{i=1}^s 1/i\le 1+\ln s$.
\end{proof}

We now combine two-sided epoch cooldowns, stationary-frozen elections, retained
and earlier-peer records into one lemma
governing multi-epoch streams.

\begin{lemma}[Two-sided cooldown, stationary elections, and retained records]
\label{lem:adv-cooldown}
Consider a stage stream of alternating active and inactive epochs of one
parity, using a pool of $P=\lceil C a V\rceil$ colors (for a large constant
$C$), with raw domains $F$ of size $\Theta(\rho P)$ (at most
$\exp(C_{\mathrm{v}}J)$ domains in total) satisfying the cross-epoch overlap
bound $|F\cap F'|\le C_0\rho|F|$ for domains $F,F'$ of different epochs, and
at most $64aU$ total weighted issues per vertex per epoch.
\begin{enumerate}
  \item \emph{Two-sided cooldown and menu preservation.} Partition the active
        epochs either (i)~into $T$ groups of $n_0$ active epochs each with
        $n_0 U=O(V)$, or (ii)~at each vertex $x$ by a nondecreasing quota
        number $i(x)\in[1,2A)$ incremented every $\lceil aV\rceil$ units of
        cumulative weighted issues at $x$ (included in epoch headers so all
        participants of one physical epoch component share one number, with
        total weighted issues per number $M_{\mathrm{grp}}=O(aV)$). After a
        vertex $x$ issues a color $c$, bar $x$ from \emph{both issuing and
        receiving} $c$ for the remainder of the current group (or current quota
        number).
        \begin{enumerate}
          \item[(a)] \emph{Online issue-count filter:} Initialize weight $1$ on
                each raw domain $F'$ of the current group (or number). At an
                issue from $x$, keep as active targets only domains $F'$ of
                strictly later epochs in the group (deleting expired targets),
                with weight $w_{F'}=2^{k_{F'}-C_2\rho m}$ after $m$ preceding
                issues of $x$ in the group of which $k_{F'}$ lay in $F'$, and
                allow candidate $c$ only if
                $\sum_{F'\ni c}w_{F'}\le C_1\rho\sum_{F'}w_{F'}$. For
                $C_2\ge C_1/\ln 2$, this removes at most a $C_0/C_1$ fraction
                of the current raw domain and ensures at every target $F'$'s
                epoch entry that
                \[
                  k_{F'}\le O(J)+C_2\rho M_{\mathrm{grp}}
                  =O(J)+O(C_2/C)|F'|
                \]
                (at both endpoints, each testing its own prior issues).
          \item[(b)] \emph{Weighted issuing probability cap:} Under uniform
                draws on surviving menus of size $\Omega(\rho P)$, in case~(i)
                with $O(aU\rho)$ weighted opportunity per color per epoch,
                every vertex, color, and epoch satisfies
                $\sum_{e\text{ in epoch}}j_e p_{e,c}\le O(aU/P)\le 1/(64n_0)$
                for large $C$ (hence $\le 1/64$ over the whole group). In
                case~(ii), excluding at visit registration every color with
                $s_x(c)=\sum_{\text{earlier in }i}j_e p_{e,c}\ge 1/128$ removes
                at most $O(\rho M_{\mathrm{grp}})=O(\rho P/C)$ colors per
                visit; if single-visit increments of $s_x(c)$ are $o(1)$, this
                maintains $\sum_{e\text{ in number }i}j_e p_{e,c}\le 1/64$.
        \end{enumerate}
  \item \emph{Stationary-frozen election convention and virtual-change count.}
        At the election cut $s_0$ midway through each inactive epoch, the first
        crosser of each true tree is its sole candidate and all other members
        incur permanent election bars on crossing. If the first crosser already
        holds a permanent bar for this stage, freeze the part permanently and
        retain its previous holder as a \emph{stationary endpoint} (adding no
        virtual edge and taking no further elections on that part); otherwise
        install the candidate, adding a virtual link from the previous holder
        if different (and if a delayed second cut permanently bars it, freeze
        the part at this installed endpoint). Under the two-sided cooldown
        of~(1), along the trace of any member in any real color, at most one
        genuine virtual change occurs per cooldown group in case~(i) (at most
        $T$ in the stage) and at most one per quota number in case~(ii) (at
        most $O(A)$ in the stage).
  \item \emph{Retained-record occupancy $S_e(v),F_e(v)$.} At each election cut
        between active epochs $e$ and $e'$ of this parity, apply permanent
        rank-cut pressures (Lemma~\ref{lem:adv-rankcut}) on both true trees
        (price $L$ on good sites, counting all earlier peers including bad or
        frozen ones as witnesses and ordering good sites before bad sites in
        batch peeling) and preceding-epoch physical trees (price $L_\mu$),
        yielding earlier-peer sets $P_{e'}(v)$ ($|P_{e'}(v)|=O(L)$) and
        physical peer additions $F_e(v)$ ($|F_e(v)|=O(L_\mu)$). Maintain
        $S_1(v)=\varnothing$ and
        $S_{e'}(v)=(S_e(v)\cup F_e(v))\cap P_{e'}(v)$ (using unfinished
        $F_e(v)$ while $v$ is still below the cut). Then for any target epoch
        $e^*$ and good vertex $v$, every color in which $v$ is represented at
        the start of $e^*$ by a different usable actor (including offers made
        before $v$ reaches $e^*$) lies in one single record: $S_{e^*}(v)$ if
        $v$ has crossed into $e^*$, or $S_e(v)\cup F_e(v)$ at the latest epoch
        $e<e^*$ reached by $v$ otherwise.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~1.} In~(a), averaging over $c\in F$ via $|F\cap F'|\le C_0\rho|F|$ rejects $\le(C_0/C_1)|F|$ options. Each allowed $c$ multiplies total weight by $\le 2^{-C_2\rho}(1+C_1\rho)\le 1$ (since $C_2\ge C_1/\ln 2$), and expiring targets only decrease it. From initial weight $\le\exp(C_{\mathrm{v}}J)$, target entry gives $2^{k_{F'}-C_2\rho m}\le\exp(C_{\mathrm{v}}J)$, i.e.\ $k_{F'}\le O(J)+C_2\rho M_{\mathrm{grp}}=O(J)+O(C_2/C)|F'|$.
In~(b), case~(i) divides $O(aU\rho)$ by $\Omega(\rho P)$ for large~$C$. In case~(ii), each earlier proposal $e$ in number $i$ meets a new visit mask $I$ in $O(\rho^2 P)$ colors of probability $O(1/(\rho P))$, contributing $O(\rho j_e)$ to $\sum_{c\in I}s_x(c)=O(\rho M_{\mathrm{grp}})$; thus $\le O(\rho M_{\mathrm{grp}})$ colors exceed $1/128$ at registration, and $o(1)$ single-visit growth keeps $s_x(c)\le 1/64$.

\emph{Part~2.} Follow one member in a fixed color. After an idle epoch, the previous holder is the sole unbarred candidate, so any distinct first crosser already holds a permanent bar and freezes the part with no virtual edge. After an active epoch, any distinct usable winner $x'$ is a participating input that issued the color (since the final holder is the unique unissued root); the two-sided cooldown~(1) then bars $x'$ from both issuing and receiving until a strictly later cooldown group or strictly larger quota number. Charging each genuine virtual move to its preceding physical participation's group or quota number gives $\le T$ (resp.\ $O(A)$) moves.

\emph{Part~3.} Lemma~\ref{lem:adv-rankcut} (peeling good before bad) bounds $|P_{e'}(v)|=O(L)$ and $|F_e(v)|=O(L_\mu)$ at good crossings. A first displacement of $v$ requires $v$'s personal participation in some earlier epoch $e_0<e^*$, putting the color in $F_{e_0}(v)$; at every intervening cut reached by $v$, an earlier peer of its continuing tree must precede $v$ (else all other candidates are barred), placing the color in $P_{e'}(v)$ and proving containment.

\end{proof}

\subsection{Discounted transfer queues}\label{sec:adv-queues-sub}

Transfer queues synchronize a member's rank with its current holder while
bounding both the number of invisible colors at any cut and the logarithm of
the permanent paid lists. We formulate all variants used in the paper---base,
occurrence tags with free returns, multi-palette single words, varying prices,
polynomially small issuer sums, and weighted unit-letter queues with fractional
moments---around a common deterministic counting bound and combinatorial core
extraction.

\paragraph{Queue model.}
Each vertex $v$ maintains a chronological word of letters over a color alphabet
$\mathcal{C}$ of size $P$ (which may be a disjoint union
$\mathcal{C}=\bigsqcup_{k=1}^t\mathcal{C}_k$ of $t$ palettes, provided every
physical draw acts in at most one color of $\mathcal{C}$). Every physical loss
of weight $j_e\in\{1,\dots,r\}$ appends a consecutive string of $j_e$ identical
unit letters $c$ to the word of every member in the issuing part (unweighted
losses have $r=1,j_e=1$; elections and virtual steps emit no letters; an
incidence may optionally clip after $h_c$ physical losses). Let $H_w$ bound the
total word length per color (weighted path length, polynomial in $X$), and let
$u_{\mathrm{virt}}$ bound the number of virtual steps along a trace.

Fix an integer threshold $B_q\ge 1$, omission count $b\ge 0$, discount function
$h_l$ satisfying $h_0\le h_l\le h_0+\lfloor l/100\rfloor$ with $B_q\ge 32h_0$,
and batch price $f(l)=\lceil A_q l/\phi(l)\rceil+D_q$ with integers
$A_q,D_q\ge 1$ and $\phi\ge 1$ such that both $\phi(l)$ and $l/\phi(l)$ are
nondecreasing. For each $c\in\mathcal{C}$, let $q_c$ count unpaid unit letters
of $c$ at $v$ (an initial singleton/first edge is paid immediately, or personal
issues may emit letters when the per-issuer probability bound applies to them
as well). Whenever color $c$ has no batch in service and at least $B_q$ waiting
unit letters, register a batch of \emph{all} currently waiting letters (say
$z\ge B_q$) at the current holder, creating a terminal tag (such as
$(\text{holder},\text{color},\text{epoch/occurrence})$, chosen so that each
member registers at most once per tag). While a batch of size $z$ is in
service, let $n_d$ count the subsequent unit letters of each donor color
$d\ne c$; pay the batch and place $v$ on the permanent paid list of its
registration tag as soon as
\begin{equation}\label{eq:queue-pay}
  \min_{|F|\le b}\sum_{d\ne c,\,d\notin F}(n_d-h_z)_+\ \ge\ f(z).
\end{equation}
All parameters $P,H_w,B_q,A_q,D_q,b$ are polynomial in $X$.

\begin{lemma}[Discounted transfer queues]\label{lem:adv-queues}
Under the queue model above, the following deterministic and probabilistic
bounds hold.
\begin{enumerate}
  \item \emph{Deterministic minimum-scale unpaid count and wide-cutoff bound.}
        At every cut of any word of per-color length at most $H_w$, for every
        cutoff $G\in[2B_q,H_w]$, putting $u_0=\max(B_q,G/4)$ and
        $u_j=2^j u_0$ ($j\ge 0$),
        \begin{equation}\label{eq:queue-minscale}
          \#\{c\in\mathcal{C}:q_c\ge G\}
          =O\biggl((b+1)\bigl(1+\log_2(H_w/G)\bigr)
            +A_q\sum_{u_j\le H_w}\frac{1}{\phi(u_j)}
            +\frac{D_q}{G}\biggr).
        \end{equation}
        In particular, at $G=2B_q$:
        \begin{itemize}
          \item for $\phi\equiv 1$: $O((b+1)J+A_q J+D_q/B_q)$;
          \item for $\phi(l)=1+(\ln(l/J^{12}))_+$: $O((b+1)J+A_q Y+D_q/B_q)$;
          \item for $\phi_Z(l)=1+(\ln(l/Z^{12}))_+$:
                $O((b+1)J+A_q Y_Z+D_q/B_q)$ where $Y_Z=\lceil\log_2(2Z)\rceil$.
        \end{itemize}
        Moreover, for $\phi\equiv 1$ and any wide cutoff $G_w\ge\max(4B_q,8h_0)$,
        the two-service suffix bound gives
        \begin{equation}\label{eq:queue-twoserv}
          \#\{c\in\mathcal{C}:q_c\ge G_w\}
          \le 1+2b+O\Bigl(\frac{A_q H_w+D_q}{G_w}\Bigr).
        \end{equation}
  \item \emph{Common-class core extraction.} Let $\mathcal{R}$ be a collection
        of paid registrations of distinct members (at a fixed tag and dyadic
        size range $[z_0,2z_0)$), each $\rho\in\mathcal{R}$ carrying a set
        $E(\rho)$ of at most $U_{\mathrm{serv}}$ colored service tokens (either
        pre-stop tree pairs $(d,T_d)$ with $U_{\mathrm{serv}}=P$, or physical
        service draw indices in color $d$ with $U_{\mathrm{serv}}=P H_w$).
        Suppose that on the relevant pre-draw states, strictly fewer than $M$
        distinct members can simultaneously share $b+1$ tokens in $b+1$
        distinct colors (for a multi-palette word
        $\mathcal{C}=\bigsqcup_{k=1}^t\mathcal{C}_k$ where palette $k$ obeys
        this bound with $(M,b_k)$, set $b=\sum_{k=1}^t b_k$). Then for any
        $s_*\ge 1$, whenever $|\mathcal{R}|\ge M(2s_* U_{\mathrm{serv}}+1)^{b+1}$,
        there exist $\mathcal{S}\subseteq\mathcal{R}$ of size $s_*$ and a color
        set $F_{\mathrm{del}}\subseteq\mathcal{C}$ of size at most $b$ such
        that the sets $\{e\in E(\rho):\mathrm{color}(e)\notin F_{\mathrm{del}}\}$
        are pairwise disjoint across $\rho\in\mathcal{S}$.
  \item \emph{Base positive-threshold queue with occurrence tags, free returns,
        and multi-palette words.} Take $r=1$, $\phi\equiv 1$, $s_*=\lceil X^2\rceil$,
        and paid-list cap
        $N_*=(1+\lfloor\log_2 H_w\rfloor)M(2s_* U_{\mathrm{serv}}+1)^{b+1}$ per
        tag. Assume physical degree at most $\Delta$, virtual steps of log
        degree $O(J)$, at most $E_{\mathrm{occ}}\ge 0$ offered
        epochs/occurrences per color along a trace (with $E_{\mathrm{occ}}=0$
        when no returns occur), and per-issuer per-color predictable issue sum
        $\sum_{\text{draws at }x\text{ in one occ.}}p_{e,d}\le\eta\le 1/8$. If
        \begin{align*}
          h_0&\ge C(J+E_{\mathrm{occ}}),\qquad
          B_q\ge 32h_0,\qquad
          A_q\ge C\log_2(2+\Delta), \\
          D_q&\ge C\bigl(\log_2(2+M)+(b+1)J+\log_2(2+\Delta)+u_{\mathrm{virt}}J\bigr)
        \end{align*}
        for a sufficiently large constant $C$, then a first paid-list overflow
        at $N_*$ (before or tied with any other stop) occurs with probability
        at most $2^{-\Omega((A_q B_q+D_q)s_*)}\le 2^{-\Omega(X)}$.
  \item \emph{Varying-price variant.} Keep $r=1$, $E_{\mathrm{occ}}=0$, and
        suppose losses in each donor color $d$ occur in strictly increasing
        visits among its palette's $n_d$ visits with rate $\rho_d\in(0,1]$
        satisfying $\rho_d n_d\gtrsim\sqrt{n_d}$ when $n_d>J^{12}$, such that
        for every fixed issuer $x$ and donor $d$: (i)~the conditional issuing
        sum in any single visit is $O(J/(\rho_d n_d))$; and (ii)~any $k$
        consecutive visits contain at most $O(1+\rho_d k)$ visits with positive
        sum. Taking $\phi(l)=1+(\ln(l/J^{12}))_+$, $h_l=h_0+\lfloor l/100\rfloor$,
        $B_q\ge 64h_0$, and $h_0,A_q,D_q$ as in~(3), the list-stop probability
        remains $2^{-\Omega((A_q B_q+D_q)s_*)}$.
  \item \emph{Polynomially-small issuer-sum variant.} In~(3) (with
        $E_{\mathrm{occ}}=0$, $u_{\mathrm{virt}}=0$, $\phi\equiv 1$), if the
        per-issuer per-color predictable sum is at most $X^{-\zeta}$ for a
        fixed constant $\zeta>0$, then choosing
        \begin{align*}
          h_0&\ge CJ,\qquad B_q\ge 32h_0,\qquad
          A_q=\bigl\lceil C_\zeta\bigl(1+\log_2(2+\Delta)/J\bigr)\bigr\rceil, \\
          D_q&=\bigl\lceil C_\zeta\bigl(1+b+(\log_2(2+M)+\log_2(2+\Delta))/J\bigr)\bigr\rceil
        \end{align*}
        reduces the list-stop probability to
        $2^{-\Omega_\zeta(J(A_q B_q+D_q)s_*)}$.
  \item \emph{Weighted unit-letter queues and fractional stopped moment.}
        Suppose each physical loss of weight $j_e\in\{1,\dots,r\}$ has weighted
        length $g j_e$ (so physical balls of weighted radius $D$ have log size
        $O(D+1)$), and each color has (a)~at most $E_{\mathrm{occ}}$
        offered epochs/quota numbers with per-epoch/number weighted sum
        $\sum j_e p_{e,d}\le 1/64$, or (b)~at most $T n_0$ epochs with
        per-epoch weighted sum $\sum j_e p_{e,d}\le 1/(64n_0)$ (set
        $E_{\mathrm{eff}}=E_{\mathrm{occ}}$ in~(a) and $E_{\mathrm{eff}}=T$
        in~(b)), or (c)~more generally, every extracted donor trajectory
        targeting $q_d\ge h_0-r$ units starting after the registration draw
        has normalized predictable sum $\sum j_e p_{e,d}/r\le q_d/(16r)$ on
        every history (setting $E_{\mathrm{eff}}=0$ in the bound on $h_0$
        below, with $h_0$ chosen large enough to ensure that trajectory sum). Simulate \eqref{eq:queue-pay} in unit-letter order with
        $\phi\equiv 1$, terminal tags $(\text{holder},\text{epoch},\text{color})$
        (so each member registers at most once per tag since leftover letters
        of the registration draw number $<r<B_q$ and no holder returns within
        one epoch), $U_{\mathrm{serv}}=P H_w$, and
        \begin{align*}
          h_0&\ge C_h(rJ+E_{\mathrm{eff}}),\qquad
          B_q=64h_0,\qquad
          A_q=\lceil C_A g r\rceil, \\
          D_q&=\bigl\lceil C_D r\bigl(\log_2(2+M)+(b+1)J+u_{\mathrm{virt}}g\bigr)\bigr\rceil
        \end{align*}
        (replacing $u_{\mathrm{virt}}g$ by $u_{\mathrm{virt}}J$ if virtual
        steps have log degree $O(J)$). Then a first paid-list overflow at $N_*$
        occurs with probability at most $2^{-\Omega(X)}$.
\end{enumerate}
In every variant, maintaining permanent bidirectional rank links
(Lemma~\ref{lem:adv-clock}) only from paid tags to their paid members has log
degree $O(\log_2(2+N_*)+J)$; hence every member with $q_c<G$ unpaid units
satisfies stable rank distance
$O(\log_2(2+N_*)+g(G+r)+u_{\mathrm{virt}}J)$ (with $g$ replaced by
$\log_2(2+\Delta)$ in the unweighted case, or $g$ per virtual step) to its
current holder, and permanent visible lists have log size of the same order.
\end{lemma}

\begin{proof}
\emph{Part~1.} For each $c\in\mathcal{C}$ with $q_c\ge G$, let $r_1,\dots,r_t$ be the batch sizes in $c$'s final uninterrupted run ($r_1=B_q$, all $r_k\ge B_q$). Assign a suffix and per-letter \emph{scale} to $c$: if $r_t<G/4$, take the current service interval at scale $R_c:=u_0=\max(B_q,G/4)$ (containing $\ge G-r_t>3G/4\ge R_c$ arrivals of $c$); otherwise ($r_t\ge u_0$), let $i\in[t]$ be largest with $i=1$ or $r_{i-1}\le 2r_i$, set $R_c:=r_i\ge u_0$, and take the suffix from interval $\max(1,i-1)$ onward with scale $R_c$ on intervals $\max(1,i-1),\dots,i$ and $r_k$ on $k>i$ (containing $\ge R_c$ arrivals of $c$, since $i=1\implies t=1$ and $G-B_q\ge B_q=R_c$). Each suffix begins at $R_c\in[u_0,H_w]$ and halves strictly after each scale drop past~$i$, so each dyadic bucket $[u_j,2u_j)$ covers $\le 2$ intervals of $c$ of sizes $l\le 4u_j$ and sum $\le 6u_j$.

Scanning the union of suffixes chronologically, the minimum active dyadic index $j$ is nonincreasing, partitioning the scan into $\le 3+\log_2(H_w/G)$ maximal runs. In each nonempty run $j$, pick a color $c_j$ in bucket~$j$ at run start; its $\le 2$ intervals cover the run. Set aside $c_j$ and the $\le b$ largest donors in each of those $\le 2$ intervals ($\le(2b+1)(3+\log_2(H_w/G))$ set-aside colors overall). For remaining colors $d$, let $n_{j,d}$ count $d$'s suffix letters in run~$j$ minus the discount $h_l$ on each covering interval (truncated at $0$); by~\eqref{eq:queue-pay}, $\sum_d n_{j,d}\le 2(A_q(4u_j)/\phi(4u_j)+D_q+1)\le 8A_q u_j/\phi(u_j)+4D_q$. Any remaining $d$ with $u_i\le R_d<2u_i$ is covered by runs $0,\dots,i$; its total subtracted discounts are at most $2(i+1)h_0+\frac{6}{100}\sum_{j=0}^i u_j\le(\frac{1}{16}+\frac{12}{100})u_i<R_d/2$, so $\sum_{j=0}^i n_{j,d}/u_j\ge u_i^{-1}(R_d/2)\ge 1/2$. Summing over $d$ gives
\[
  \frac{1}{2}(\#\text{remaining }d)
  \le \sum_{u_j\le H_w}\Bigl(\frac{8A_q}{\phi(u_j)}+\frac{4D_q}{u_j}\Bigr)
  =O\biggl(A_q\sum_{u_j\le H_w}\frac{1}{\phi(u_j)}+\frac{D_q}{u_0}\biggr),
\]
proving~\eqref{eq:queue-minscale} (and the $G=2B_q$ cases via harmonic sums). For~\eqref{eq:queue-twoserv}, every $c$ with $q_c\ge G_w\ge 4B_q$ has $\ge G_w/2$ arrivals in its last $\le 2$ service intervals; taking $c^*$ with earliest such suffix and setting aside $c^*$ plus $\le b$ donors per interval leaves every other $d$ contributing $\ge G_w/2-2h_0\ge G_w/4$ out of $\le A_q H_w+2D_q$ reduced letters.

\emph{Part~2.} For multi-palette words, pigeonhole preserves the cap $M$ at $b=\sum b_k$. Starting from $\mathcal{R}_0=\mathcal{R},F_0=\varnothing$, for $j=0,\dots,b$ let $\mathcal{M}_j\subseteq\mathcal{R}_j$ be a maximal subfamily with pairwise disjoint $E_j(\rho)=\{e\in E(\rho):\mathrm{color}(e)\notin F_j\}$. If $|\mathcal{M}_j|\ge s_*$, return any $s_*$-subset and $F_{\mathrm{del}}=F_j$. Else $|V_j|<s_* U_{\mathrm{serv}}$ ($V_j=\bigcup_{\mathcal{M}_j}E_j(\rho)$) hits every $\rho\in\mathcal{R}_j\setminus\mathcal{M}_j$, so some $e^*\in V_j$ belongs to at least $(|\mathcal{R}_j|-s_*)/(s_* U_{\mathrm{serv}})\ge|\mathcal{R}_j|/(2s_* U_{\mathrm{serv}}+1)$ registrations; set $\mathcal{R}_{j+1}=\{\rho\in\mathcal{R}_j:e^*\in E_j(\rho)\}$ and $F_{j+1}=F_j\cup\{\mathrm{color}(e^*)\}$. Reaching $j=b+1$ gives $|\mathcal{R}_{b+1}|\ge M$ members sharing $b+1$ tokens in distinct colors, contradiction.

\emph{Part~3.} At a first overflow at $N_*$, fix the tag and a dyadic range $[z_0,2z_0)$ ($z_0>B_q/2$) holding $\ge M(2s_* U_{\mathrm{serv}}+1)^{b+1}$ registrations (distinct members, each previous paid endpoint within $2z_0$ physical and $u_{\mathrm{virt}}$ virtual steps, giving $\exp(O(B_{\mathrm{ord}}(z_0)))$ ordinals with $B_{\mathrm{ord}}(z_0)=O(z_0\log_2(2+\Delta)+u_{\mathrm{virt}}J+\log_2(2+N_*+\Delta))$). Extract $s_*$ registrations and $|F_{\mathrm{del}}|\le b$ by Part~(2), pick positive $t_d\le n_d-h_0$ on remaining donors summing to $p_{\mathrm{req}}=A_q z_0+D_q$, and prescribe $\ell_d=h_0+t_d$ subsequent losses per donor; by Part~(2), all prescribed witness losses occur on distinct physical draws. Specifying tag, $z_0$, $s_*$ ordinals, total donor count $m'$, composition ($\le 2^{m'}$), donor colors, and lengths costs $O(X+J+s_* B_{\mathrm{ord}}(z_0)+(s_*+m')J)$ bits. On a witness, hits reach $Z=\sum\ell_d=s_* p_{\mathrm{req}}+h_0 m'$; on every history, each trajectory spans $\le\ell_d+E_{\mathrm{occ}}+1$ tenures, giving predictable sum $\le\eta\sum(\ell_d+E_{\mathrm{occ}}+1)\le Z/4$ (as $h_0\ge 4E_{\mathrm{occ}}+4$, $\eta\le 1/8$). Lemma~\ref{lem:adv-moment}(2) (base~$2$) gives probability $\le\exp(Z/4)2^{-Z}=2^{-\Omega(Z)}$, which beats the description bits for large~$C$.

\emph{Part~4.} For weighted steps with predictable indicators $I_{i,\tau}$, conditional probabilities $p_{i,\tau}$, and weights $w_i\ge 0$, set $W_\tau:=\max\{w_i : I_{i,\tau}=1\}$. Then $2^{W_\tau}-1\le\sum_i(2^{w_i}-1)I_{i,\tau}$, so the process
\[
  2^{\sum_{\tau\le t}W_\tau}
  \exp\!\left(-\sum_{\tau\le t}\sum_i(2^{w_i}-1)p_{i,\tau}\right)
\]
is a supermartingale starting at~$1$, giving
\begin{equation}\label{eq:weighted-martingale}
  \Prb\Bigl[\sum_\tau W_\tau\ge U,\ \sum_{\tau,i}(2^{w_i}-1)p_{i,\tau}\le V\Bigr]
  \le e^V\,2^{-U}.
\end{equation}
Extract $s_*$ registrations via Part~(2) with $t_d\le n_d-h_r$ summing to $f(r)$ and $\ell=h_r+t_d\ge r/100$. Short trajectories ($\ell\le J^{12}$) take $w_\ell=1$. For long trajectories ($\ell>J^{12}$), partition the $n_d$ visits into $\ell$ intervals of length $\le\lceil n_d/\ell\rceil$, encode the $\ell$ nondecreasing interval indices ($\le 2^{2\ell}$ choices, aborting on outside losses), and set $w_\ell=\frac14\log_2\ell$. By~(i)--(ii) and $\rho_d n_d\gtrsim\sqrt{\ell}$, each long step has conditional sum $O(J/\sqrt{\ell})$ and $(2^{w_\ell}-1)\cdot O(J/\sqrt{\ell})=O(J/\ell^{1/4})\le 1/8$ (short steps also $\le 1/8$). Applying~\eqref{eq:weighted-martingale} gives probability $\le\exp(\sum\ell/8)2^{-\sum\ell w_\ell}$; for long trajectories $w_\ell\ge 3\log_2 J$ absorbs $2\ell+\ell/8$, and $r\le 100\ell$ gives $\sum\ell w_\ell=\Omega(h_0 m'+s_*(A_q z_0+D_q))$, beating all description bits.

\emph{Part~5.} Apply~\eqref{eq:weighted-martingale} to Part~(3)'s descriptions with uniform weight $\omega=\lfloor\zeta J/3\rfloor$: $(2^\omega-1)X^{-\zeta}=o(1)$ gives $V=o(Z)$ and $U=\Theta_\zeta(JZ)$, reducing required $A_q,D_q$ by a factor of $J$.

\emph{Part~6.} Leftover letters of a registration draw number $<r<B_q$ and no holder returns in one epoch, so each member registers $\le 1$ time per tag; $B_{\mathrm{ord}}(z_0)=O(g z_0+u_{\mathrm{virt}}g+\log_2(2+N_*))$ (or $u_{\mathrm{virt}}J$). Extract $s_*$ registrations and $|F_{\mathrm{del}}|\le b$ by Part~(2) on physical service draw indices, pick $t_d\le n_d-h_0$ summing to $A_q z_0+D_q$, and start each donor test strictly after the registration draw, accumulating physical weights $j_e$ until reaching $q_d:=t_d+h_0-r$. On the witness all tested draws are distinct with weight $\ge\sum q_d$; on every history each trajectory has $\le q_d+r$ losses and adds $\le E_{\mathrm{occ}}+1$ (or $Tn_0+1$) tenures, giving predictable sum of $j_e p_{e,d}/r$ at most $q_d/(16r)$ for large $C_h$ (and directly by hypothesis in case~(c)). Setting $W_e=\max_{i:\,I_{e,i}=1}(j_e/r)\in[0,1]$ and using $2^x-1\le x$ on $[0,1]$, the supermartingale gives probability $\le\exp(\sum q_d/(16r))2^{-\sum q_d/r}=2^{-\Omega(\sum q_d/r)}$; since $\sum q_d/r=\frac{h_0-r}{r}m'+s_*(A_q z_0+D_q)/r$, large $C_h,C_A,C_D$ beat all description bits with error $2^{-\Omega(X)}$.

Finally, paid-tag bidirectional links have log degree $O(\log_2(2+N_*)+J)$, so Lemma~\ref{lem:adv-clock} plus the unpaid suffix ($G+r$ physical units and $u_{\mathrm{virt}}$ virtual steps) yields the stated rank distance and visible-list bound.
\end{proof}

\subsection{Remote-triple large-set replay and field pooling}
\label{sec:adv-remote-pool-sub}

To close large-set excess bounds via Lemma~\ref{lem:adv-discovery}, we charge
hits on two already-identified sides through a two-moment stopped bound on
active remote triples, and record the exact correspondence between indexed
palettes and real colors when pooling across eligibility fields.

\begin{lemma}[Remote-triple two-moment large-set activation replay]
\label{lem:adv-remote-triples}
In the visibility-discovery setting of Lemma~\ref{lem:adv-discovery} with
permanent list bound $N_0$, consider an epoch pool (e.g., one parity of $u$
epochs or one cohort in a stage) such that:
\begin{itemize}
  \item every offered option at a draw has conditional probability at most
        $1/p_*$;
  \item every $(\text{epoch},\text{actor},\text{color})$ triple $(e,x,c)$ (or
        $(\text{quota number},\text{actor},\text{color})$ triple) has cumulative
        conditional issuing probability at most
        $\eta\le 1/64$, and within each epoch the unissued-root rule forbids
        physical return to an already-used actor in color $c$;
  \item for a fixed description with $l_0\ge 1$ starts, $m'\ge 0$ marks,
        $n'=l_0+m'$ identified names (stopped if any identified name becomes
        bad), and log-cost parameter
        $F'\ge C_0(Xl_0+\log_2(2N_0)\,n')$, call a triple $(e,x,c)$ a
        \emph{remote offer} at a draw if color $c$ is offered (at either
        endpoint) and $x$ currently represents an already-identified member
        $v\ne x$ in color $c$. Count each distinct triple $(e,x,c)$ once from
        its first remote offer, and let $Z'$ count draws at which an active
        remote triple $(e,x,c)$ actually issues color $c$. Suppose that for
        every identified member $v$, the number of colors in which $v$ can
        either enter an epoch represented by a different actor or make a
        personal physical issue across the pool is at most $S_0$ (for example,
        $S_0=O(u(aU+L))$ via Lemma~\ref{lem:adv-cooldown}(3) and
        Lemma~\ref{lem:adv-clock}, or $S_0=O(uL_A+aVA)$ under a cohort quota,
        or $S_0=O(uP')$ on a pool of $P'$ colors per epoch).
\end{itemize}
Set $M_0:=S_0 n'$. Then:
\begin{enumerate}
  \item Deterministically on every prefix (through any earlier density/pressure
        stop), the total number of distinct remote triples that have ever had a
        remote offer is at most $M_0+Z'$.
  \item For any multiplier $M\ge 2$, simultaneously over all $l_0\ge 1,m'\ge 0$
        and all descriptions of log cost at most $F'$, except with total
        probability at most $2^{-\Omega(X)}$, we have $Z'\le 4(M_0+F')$ and the
        number of hits counted by the description is at most
        \[
          O\biggl(\frac{F'+M\bigl(a n'+a(M_0+F')/p_*\bigr)}{\log_2 M}\biggr),
        \]
        holding through and including the triggering draw of a first failure.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~1.} At the first remote offer of $(e,x,c)$, pick an already-identified $v\ne x$ represented by $x$ in $c$ and trace $v$'s holder in epoch~$e$ back to $\max(\text{entry to }e,\text{discovery of }v)$. If a physical transfer occurred after that time, its last transfer $y\to x$ charges either $v$'s personal physical issue (if $y=v$, in $M_0$) or a draw counted in $Z'$ (if $y\ne v$, introducing $\le 1$ receiver triple). Otherwise $x$ already held $v$ at $\max(\text{entry},\text{discovery})$ via either an inherited remote seed or an earlier personal issue of $v$, both counted in $M_0$. Thus distinct remote triples number $\le M_0+Z'$.

\emph{Part~2.} For a description $(l_0,m')$ with log cost $F'$, stop at $Z'=z_*=\lceil 4(M_0+F')\rceil$. By Part~(1) and $\eta\le 1/64$, the predictable sum of $Z'$ through stopping is $\le\eta(M_0+z_*)\le z_*/10$, so Lemma~\ref{lem:adv-moment}(2) (base~$2$) gives $\Prb[Z'\ge z_*]\le\exp(z_*/10)2^{-z_*}\le 2^{-2F'}$.
For hits $H$ (stopping if $Z'\ge z_*$), orient realized physical copies offline with outdegree $\le a$: copies paid by an identified tail contribute $\le a n'$, while copies paid by an unidentified tail $x$ hit two identified sides on $c$ only if $(e,x,c)$ is an active remote triple (probability $\le 1/p_*$, $\le a$ copies per triple), giving predictable hit sum $\le V_{\mathrm{hit}}:=a n'+a(M_0+z_*)/p_*$. Lemma~\ref{lem:adv-moment}(2) at base $\theta=M$ and $u_*=\lceil C_2(F'+M V_{\mathrm{hit}})/\log_2 M\rceil$ yields $\Prb[H\ge u_*,\,Z'<z_*]\le 2^{-2F'}$. Union-bounding over $\le 2^{F'}$ descriptions (by~\eqref{eq:adv-descriptions}) and all $(l_0,m')$ gives failure probability $2^{-\Omega(X)}$.
\end{proof}

\begin{lemma}[Pooling colors across eligibility fields]\label{lem:adv-field-pool}
Suppose a stage shares a pool of $P_{\mathrm{pool}}$ real colors, and each
entering vertex $v$ carries a fixed \emph{field} $E(v)\subseteq[P_{\mathrm{pool}}]$
recording its previously missed real colors, with
$|E(v)|\le\varepsilon_0 P_{\mathrm{pool}}$ ($\varepsilon_0\in(0,1/4]$). For
each possible field $E$, fix a deterministic injection
$\phi_E:[P_{\mathrm{idx}}]\to[P_{\mathrm{pool}}]\setminus E$ mapping disjoint
indexed palettes of total size
$P_{\mathrm{idx}}\le(1-\varepsilon_0)P_{\mathrm{pool}}$ to distinct eligible
real colors. Require every tested edge in the stage to join vertices with equal
fields ($E(x)=E(y)$), using the common palette index on both sides. Then:
\begin{enumerate}
  \item Every nontrivial local color tree of a real color
        $c\in[P_{\mathrm{pool}}]$ is contained in a single field $E$ and
        corresponds to a unique palette index $\phi_E^{-1}(c)$.
  \item For every vertex set $S$ and every prefix, the real-color local excess
        equals the sum of the indexed-palette excesses over all fields:
        \[
          \sum_{c\in[P_{\mathrm{pool}}],\,T}(|T\cap S|-1)_+
          =\sum_{E}\sum_{j\in[P_{\mathrm{idx}}],\,T}(|T\cap S|-1)_+.
        \]
        All unissued-root invariants, permanent bars, rank cuts, and queue
        lists computed on palette indices within each field coincide with those
        of the corresponding real-color trees, while stage departures and
        external vetoes operate on real colors.
  \item Each field $E(v)$ can be encoded in at most
        $\varepsilon_0\log_2(e/\varepsilon_0)\,P_{\mathrm{pool}}+1$ bits, an
        arbitrarily small constant fraction of $P_{\mathrm{pool}}$ for small
        $\varepsilon_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Every tested edge joins equal-field endpoints, so each real-color component lies inside a single field $E$; injectivity of $\phi_E$ and fixed vertex fields make components across fields vertex-disjoint, proving~(1)--(2) (singletons contribute $0$). For~(3), with $k=\lfloor\varepsilon_0 P_{\mathrm{pool}}\rfloor$ ($\varepsilon_0\le 1/4$), there are at most $2\binom{P_{\mathrm{pool}}}{k}\le 2(e/\varepsilon_0)^{\varepsilon_0 P_{\mathrm{pool}}}$ subsets, taking $\le\varepsilon_0\log_2(e/\varepsilon_0)P_{\mathrm{pool}}+1$ bits.
\end{proof}

\begin{lemma}[Personal-actor contacts via residue-class references]\label{lem:adv-personal-contacts}
Consider a stream on a weighted physical rank process obeying
Lemma~\ref{lem:adv-clock}(6b) (stable rank distance $O(\text{weighted length})$)
over an ordered sequence of disjoint positions $\tau$ (in one epoch or
across a full stage), each of rank width at least $m g$ ($m \ge B \ge 1$),
such that: (i)~within each position $\tau$, every physical component has
physical diameter at most $2 B$ steps and weighted diameter at most
$2\gamma \le 2 m g$, and the single-position physical excess is $O(a B)$
per actor on all sets; and (ii)~each actor chooses its position integer
at the bottom of $\tau$, excluding equal integers between any two actors
of $\tau$ within $10 B R_*$ physical steps, where
$R_*=\lceil 16\log_2(2\lceil X^3\rceil+2)\rceil=O(J)$.
Then for every vertex set $S$ with $|S|\le\lceil X^3\rceil$, letting
$S_\tau\subseteq S$ denote the vertices lying in a physical component
of position $\tau$ containing at least two members of $S$ (over the
union of all colors of the stream),
\[
  \sum_\tau |S_\tau| = O(J^2)|S|,
\]
and consequently the total number of joining edges with two personal
endpoints across all positions of the stream is $O(a B J^2)|S|$.
\end{lemma}
\begin{proof}
Partition the position indices $\tau$ into residue classes modulo
$m_{\mathrm{res}}=\lceil C_{14} J\rceil$ (for a sufficiently large
constant $C_{14}$). Fix one residue class and process its positions in
increasing rank order, adding to an analysis graph $H$ on $S$ a spanning
forest of each physical component of $S_\tau$ (at least $|S_\tau|/2$
edges). Sample a uniform order $\pi$ on $S$ and an independent uniform
radius $r\in\{1,\dots,R_*\}$ as in Lemma~\ref{lem:adv-reference}. By
Lemma~\ref{lem:adv-reference}(1), each added forest edge has probability
at least $1/2$ that its endpoints share a reference immediately after
batch $\tau$. If two distinct actors $u,v\in S_\tau$ lie in the same
physical component of position $\tau$ (hence carry the same position
integer) and already shared a reference $z$ strictly before batch
$\tau$, then they lie within distance $2R_*$ in the strictly earlier
graph $H$, yielding a physical path of at most $4 B R_*$ steps and
weighted length at most $4 R_* m g$. Every edge of that path was already
present at the later of $u$ and $v$'s position-integer choices at the
bottom of $\tau$: otherwise, by Lemma~\ref{lem:adv-clock}(6b), its
present endpoint would lie within stable rank distance $O(R_* m g)$ of
the bottom of $\tau$, strictly above every earlier position
$\tau'\le \tau - m_{\mathrm{res}}$ of the same residue class (separated
by at least $(C_{14} J-1)m g$ ranks for large $C_{14}$), a contradiction.
Thus $u,v$ were within $4 B R_*\le 10 B R_*$ physical steps,
contradicting their equal position integers. Hence at most one actor per
physical component of $S_\tau$ could already see any given reference $z$
before batch $\tau$, so agreeing forest edges charge at most $1$ per
newly seeing vertex-reference pair. Applying Lemma~\ref{lem:adv-reference}(2)
($\le 1+\ln|S|=O(J)$ references per vertex in expectation) bounds
$\sum_{\tau\text{ in class}}|S_\tau|=O(J)|S|$; summing over the
$m_{\mathrm{res}}=O(J)$ residue classes gives $\sum_\tau |S_\tau|=O(J^2)|S|$.
Since joining edges between two personal endpoints form a forest on
$S_\tau$ within each color and position, the single-position excess
bound $O(a B)$ per actor yields $O(a B J^2)|S|$ total joining edges.
\end{proof}

\begin{lemma}[Overlapping-inventory surviving menus]\label{lem:adv-menu-survival}
In a pooled overlapping real-color inventory of size $P_{\mathrm{real}}$
governed by Lemma~\ref{lem:adv-ovl-inventory}(2) with piece scale $p_0$,
overlap ceiling $h_{\mathrm{ovl}}$, density $\sigma = p_0/P_{\mathrm{real}}$,
and target loss fraction $\varepsilon_{\mathrm{inv}}\in(0,1/8]$, suppose
a raw domain $D$ of size $P_d \ge p_0$ is subdivided into pieces of size
in $[p_0,2p_0]$, where $D_*=(h_{\mathrm{ovl}}+1)\Delta_*$ satisfies
$D_* J = o(p_0)$ and cumulative permanent misses $M_*$ satisfy
$\sigma M_* \le p_0/C_{\mathrm{inv}}$. Applying the frozen
retrospective-weight veto of Lemma~\ref{lem:adv-ovl-inventory}(2) with
$C_{\mathrm{ovl}}\ge C_1/\varepsilon_{\mathrm{inv}}$ at both endpoints
(choosing $C_{\mathrm{inv}}$ sufficiently large after $C_{\mathrm{ovl}}$
and $1/\varepsilon_{\mathrm{inv}}$) deletes at most
$\varepsilon_{\mathrm{inv}} P_d$ colors per endpoint via the online veto
and bounds prior misses in $D$ per endpoint by
$\varepsilon_{\mathrm{inv}} P_d$ (summing over the $\le P_d/p_0$ pieces
partitioning $D$). In particular, if an initial subset of $D$ has size
at least $\eta_0 P_d$ and other local bars/vetoes remove at most
$\eta_1 P_d$ colors per endpoint with $2(\eta_1+2\varepsilon_{\mathrm{inv}})<\eta_0$,
at least $(\eta_0-2\eta_1-4\varepsilon_{\mathrm{inv}})P_d=\Omega(P_d)$
options survive before any subsequent star filter.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:adv-ovl-inventory}(2), on each piece $M\subseteq D$
(size in $[p_0,2p_0]$) the online veto deletes at most
$(C_1/C_{\mathrm{ovl}})|M|\le\varepsilon_{\mathrm{inv}}|M|$ colors per
endpoint and bounds prior misses in $M$ per endpoint by
$O(D_* J + C_{\mathrm{ovl}}\sigma M_*)=p_0(o(1)+O(C_{\mathrm{ovl}}/C_{\mathrm{inv}}))\le \varepsilon_{\mathrm{inv}} p_0\le \varepsilon_{\mathrm{inv}}|M|$
for $C_{\mathrm{inv}}$ large after $C_{\mathrm{ovl}}/\varepsilon_{\mathrm{inv}}$.
Summing over the disjoint pieces partitioning $D$ bounds each of the two
contributions by $\varepsilon_{\mathrm{inv}} P_d$ per endpoint;
subtracting both endpoints' losses and $2\eta_1 P_d$ from $\eta_0 P_d$
leaves $(\eta_0-2\eta_1-4\varepsilon_{\mathrm{inv}})P_d$ options.
\end{proof}

\begin{lemma}[Critical-client prohibition, greedy integers, and covering multiplicity]\label{lem:adv-critical-client}
Consider a stream (or union of $k = \mathrm{poly}(J)$ streams) sharing a
single slot-level label consisting of $o(R)$ flags, a greedy positive
integer, and an independent uniform fresh $R$-bit word ($J\ll R\le\mathrm{poly}(X)$,
at most one slot per vertex and position), on a weighted physical/virtual
graph whose weighted balls satisfy
$\log_2(2+|\{v:\operatorname{dist}(a,v)\le s\}|)\le C_{\mathrm{b}}(s+J)$,
with physical component diameter $D_\mu$, common-class cap
$(b_{\mathrm{F}}, M_{\mathrm{F}})$ ($\log_2(2+M_{\mathrm{F}})=o(R)$),
single-position pair bound $b_{\mathrm{ph}}$, polynomial palette size
$P$, positions, groups, and historical roots per vertex ($\mathrm{poly}(X)$),
and growing per-vertex actor rosters $\mathcal{A}(v)$ of log size $o(R)$
such that: (a)~every actor owning a slot of $v$ already lies in
$\mathcal{A}(v)$ at its draw, and (b)~any actor acquiring $v$ enters
$\mathcal{A}(v)$ before any strictly later position's draw.
Partition the positions of an epoch into $E_{\mathrm{grp}}$ consecutive
groups such that transfers from any anchor $x_0$ (within weighted
distance $2 D_\mu$ of a group's first witnessing draw, where $v$ lies on
$x_0$'s chronological radius-$D_\mu$ list by that draw) to a later
owning slot in the group have weighted length $o(R)$. For each vertex
$v$ and group, build the bipartite graph $H_{v,\mathrm{grp}}$ between
owned slots of $v$ and colors (adding edges from an owned slot to its
owned colors upon $(\text{integer},\text{word})$ equality with a
distinct slot at the same position whose actor lies in $\mathcal{A}(v)$
by the later draw), mark $v$ \emph{critical} upon reaching matching size
$k_c = \lceil C_*(1 + D_\mu/R + b_{\mathrm{F}} + J)\rceil$ (with $C_*$
sufficiently large and $k_c J = o(R)$), and thereafter add a prohibition
edge at every subsequent slot draw (in the same or any later position)
between any slot owned by $v$ and any slot whose actor lies in
$\mathcal{A}(v)$ by the later draw. Then:
\begin{enumerate}
  \item \emph{Anchor count:} except with probability $2^{-\Omega(X)}$,
    for every anchor $x_0$ and group, at most
    $N_{\mathrm{crit}} = M_{\mathrm{F}}(2 s_* k_c P + 1)^{b_{\mathrm{F}}+1}$
    vertices (where $s_* = \lceil X^2\rceil$, $\log_2 N_{\mathrm{crit}} = o(R)$)
    are counted as critical while on $x_0$'s chronological radius-$D_\mu$ list.
  \item \emph{Greedy-integer bit bound:} orienting each critical-client
    prohibition edge from the owning slot gives critical-client
    outdegree $2^{o(R)}$ on the good event of~(1). More generally, if
    the union prohibition graph (combining critical-client edges across
    all $k$ streams with any additional local/near-actor prohibition
    edges) admits an orientation of maximum outdegree $D'$ satisfying
    $\log_2(2+D') \le C_{\mathrm{out}}\zeta R + o(R)$, then assigning
    each arriving slot the least positive integer absent at its earlier
    neighbors uses at most $1 + 2 D'\lceil\log_2(2n)\rceil$ integers,
    fitting inside $R/2$ bits for sufficiently small $\zeta > 0$.
  \item \emph{Covering multiplicity:} on the draw making $v$ critical in
    a group, the maximum matching increases by at most $2$; taking
    maximal matchings over all $E_{\mathrm{grp}}$ groups yields covering
    sets $\mathcal{U}_v$ of slots and $\mathcal{C}_v$ of colors with
    $|\mathcal{U}_v|,|\mathcal{C}_v|\le (k_c+1)E_{\mathrm{grp}}$ such
    that, calling a color \emph{covered} for $v$ if it belongs to
    $\mathcal{C}_v$ or is acquired by some actor $x\ne v$ from an input
    slot in $\mathcal{U}_v$ (or by an actor $x$ of a slot in $\mathcal{U}_v$),
    every vertex $v$ has at most
    $|\mathcal{C}_v| + O\bigl(b_{\mathrm{ph}}(1+|\mathcal{U}_v|)^2\bigr)$
    covered inherited colors.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), suppose $N_{\mathrm{crit}}$ vertices are counted at
$(x_0,\mathrm{grp})$, each with a witnessing $k_c$-matching $M_0(v)$ of
distinct slots and distinct colors. Set $\mathcal{B}_0$ to these
$N_{\mathrm{crit}}$ vertices and iterate for $j=0,\dots,b_{\mathrm{F}}$:
pick a maximal subfamily $\mathcal{M}_j\subseteq\mathcal{B}_j$ whose
remaining matching slot sets $S_j(v)$ ($|S_j(v)|=k_c-j$) are pairwise
disjoint. If $|\mathcal{M}_j|\ge s_*$, stop with $s_*$ vertices having
$k_c-b_{\mathrm{F}}\ge k_c/2$ pairwise disjoint owned slots each.
Otherwise $|\mathcal{M}_j|<s_*$, so the union of their slots has size
$<s_* k_c$ and every $v\in\mathcal{B}_j$ shares some matched slot-color
pair $(\tau,c)$ with $\bigcup_{u\in\mathcal{M}_j} S_j(u)\times [P]$;
pigeonholing over the $<s_* k_c P$ pairs (and deleting that slot from
each matching) yields $|\mathcal{B}_{j+1}|\ge |\mathcal{B}_j|/(2 s_* k_c P + 1)$.
If the loop completes $b_{\mathrm{F}}+1$ rounds, then
$|\mathcal{B}_{b_{\mathrm{F}}+1}|\ge M_{\mathrm{F}}$ vertices all
share $b_{\mathrm{F}}+1$ common owned slot-color pairs of distinct
colors, violating the common-class cap $(b_{\mathrm{F}},M_{\mathrm{F}})$.
Thus $s_*$ vertices with $\ge k_c/2$ pairwise disjoint owned slots each
always exist. Encode $(x_0,\mathrm{grp})$, the $s_*$ anchor-ball
ordinals ($O(s_*(D_\mu+J))$ bits), the $s_*(k_c-b_{\mathrm{F}})$ draw
positions/colors/historical-root indices ($O(J)$ bits each), and each
slot's equality partner in $\mathcal{A}(v)$ (earlier partner: test
against the current roster word list; later partner: specify a growing
roster ordinal and equality-component pattern, costing $o(R)$ bits per
slot). In every nonsingleton component of the resulting equality graph,
all draws after the earliest test against that earliest word, while
every isolated own draw tests against the current roster list; this
yields at least $s_*(k_c-b_{\mathrm{F}})/2\ge s_* k_c/4$ distinct fresh
$R$-bit draws each succeeding with conditional probability at most
$(\max_v|\mathcal{A}(v)|)2^{-R}$. Since $C_*$ is large so
$k_c R \gg D_\mu + J$ and $s_* = \lceil X^2\rceil$, the union bound is
$2^{-\Omega(X)}$.

For~(2), an owning slot $(x,\tau)$ of a critical $v$ determines
candidate anchors $x_0$ within weighted distance $o(R)$ (by the transfer
bound), counted critical names $v$ per anchor ($\log_2 N_{\mathrm{crit}}=o(R)$),
and roster partners in $\mathcal{A}(v)$ ($o(R)$), giving critical-client
outdegree $2^{o(R)}$. For any orientation of maximum outdegree $D'$ on
the $\le n$ slots of a position, let $V_q$ be the slots assigned integer
at least $1 + 2 q D'$: every slot in $V_{q+1}$ has at least $2 D'$
earlier neighbors in $V_q$, whereas $V_q$ spans at most $D'|V_q|$ edges,
forcing $|V_{q+1}| \le |V_q|/2$ and at most $\lceil\log_2(2n)\rceil$
halvings.

For~(3), by~(a), any two earlier owned slots of $v$ matching a newly
arriving slot's label already lay in $\mathcal{A}(v)$ and hence already
matched each other earlier; thus at most one earlier owned slot gains
new edges plus the new slot itself, increasing the maximum matching by
at most $2$ and giving $|\mathcal{U}_v|,|\mathcal{C}_v|\le(k_c+1)E_{\mathrm{grp}}$.
Outside $\mathcal{C}_v$, any covered acquisition by an actor $x\ne v$
either uses an input slot $z\in\mathcal{U}_v$ (contributing at most
$b_{\mathrm{ph}}$ colors per pair $(z,x)$ with $x$ an actor of
$\mathcal{U}_v$ or a single first-acquisition actor per $z$) or occurs
at an actor $x$ of a slot in $\mathcal{U}_v$: at $x$'s first acquisition
of $v$, a single input actor $z$ contributes at most $b_{\mathrm{ph}}$
colors (and multiple agreeing input actors lie in $\mathcal{U}_v$), while
at every strictly later acquisition $x\in\mathcal{A}(v)$ by~(b), so
every input actor lies in $\mathcal{U}_v$. Summing over pairs via
$b_{\mathrm{ph}}$ gives $|\mathcal{C}_v| + O(b_{\mathrm{ph}}(1+|\mathcal{U}_v|)^2)$.
\end{proof}

\section{Common-class bounds via overlapping cuts}\label{sec:adv-overlapping-cuts}

This section develops the short-word common-class engine (under~\eqref{eq:adv-params}) via two-anchor covered-slot marking, a linear-cost binary split, and overlapping calendar windows (Theorem~\ref{thm:adv-ovl-cuts} and Corollary~\ref{cor:adv-cc-final}).

\subsection{Two-anchor covered-slot marking and directed synchronization}\label{subsec:adv-two-anchor}

Let $\mathcal{G}$ be a growing weighted undirected loopless graph on the at most $n$ vertex names (assigned physical edges plus any virtual election edges) obeying the uniform ball-growth bound (Lemma~\ref{lem:adv-clock})
\begin{equation}\label{eq:adv-ball-growth}
  \log_2\!\bigl(2 + |\{v : \operatorname{dist}_{\mathcal{G}}(a, v) \le s\}|\bigr) \le C_{\mathrm{b}}(s + J)
\end{equation}
for every anchor $a$, radius $s \ge 0$, and prefix. Consider a tested stream with $P$ indexed colors and $N_{\mathrm{pos}}$ ordered positions grouped into $n_f$ consecutive pieces $0,\dots,n_f-1$, where $P, N_{\mathrm{pos}}, n_f$, the growing-ball radius $D \ge 1$, and the maximum number of successive holders per vertex and color are all bounded by $X^{C_{\mathrm{p}}}$.

Each actor $y$ reaching the draw threshold for position $\tau$ draws a fresh uniform word $W(y,\tau) \in \{0,1\}^R$ conditioned on all prior history, where $R \ge C_{\min} J$ ($C_{\min}$ large relative to $C_{\mathrm{p}}, C_{\mathrm{b}}$). A \emph{slot} is one word draw $(y,\tau)$ (possibly shared across colors/tests). Every physical merger at $\tau$ joins two distinct input actors with equal words at $\tau$, and any two distinct physical actors form the input pair of a first meeting in at most $b_{\mathrm{ph}}$ colors.

\paragraph{Growing-ball lists and covered-slot marking.}
For each anchor $a_1$, maintain a chronological list $L(a_1)$ appending each name upon first entering $\{v : \operatorname{dist}_{\mathcal{G}}(a_1, v) \le D\}$ (after insertion/election cleanup, before the next group of word draws); by~\eqref{eq:adv-ball-growth}, ordinals in $L(a_1)$ take $O(D + J)$ bits. At each draw $(y,\tau)$, record $(y,\tau)$ for every triple $(v,e,\tau)$ with $v$ already on $L(a_1)$ before the draw and $y$ the current holder of $v$ in color $e$ (no retroactive recording), indexed by a chronological counter $\iota \le X^{O(C_{\mathrm{p}})}$ so each reference $(\operatorname{ord}_{L(a_1)}(v), e, \tau, \iota)$ uniquely identifies at most one draw predictably before $W(y,\tau)$ is exposed.

For each ordered anchor pair $(a_1, a_2)$ (allowing $a_1 = a_2$), maintain a monotone marked-slot list $\mathcal{R}(a_1, a_2)$, initially empty. For $v \in L(a_1)$ and $w \in L(a_2)$, two recorded slots $(y_1,\tau)$ for $(v,e,\tau)$ and $(y_2,\tau)$ for $(w,e,\tau)$ form an \emph{uncovered match} if $y_1 \ne y_2$, $W(y_1,\tau) = W(y_2,\tau)$, and $(y_1,\tau),(y_2,\tau) \notin \mathcal{R}(a_1,a_2)$. Set
\begin{equation}\label{eq:adv-two-anchor-params}
  k = \left\lceil C_2\!\left(1 + \frac{D + J}{R}\right)\right\rceil, \qquad
  \ell = \left\lceil \frac{C X}{R k} \right\rceil, \qquad
  f = 1 + b_{\mathrm{ph}} k^2.
\end{equation}
After each word update, repeatedly pick a pair $(v,w) \in L(a_1) \times L(a_2)$ whose uncovered matches involve at least $k$ distinct slots, mark all those slots in $\mathcal{R}(a_1,a_2)$ (with fixed tie-breaking), and stop the trial if any $(a_1,a_2)$ reaches its $\ell$-th marking application.

\paragraph{Directed synchronizing rank demands.}
For every consecutive piece interval $I = [\ell_0, \ell_0 + h) \subseteq [0, n_f)$ with prescribed local radius $D_I \ge 1$, set
\begin{equation}\label{eq:adv-dir-allowance}
  \Lambda_I = \lceil C_3(D_I + J) \rceil.
\end{equation}
After every insertion and election cleanup (before the next group of draws), for every $I$, source $x$, and anchor pair $(a_1,a_2)$ with $\operatorname{dist}_{\mathcal{G}}(x, a_1), \operatorname{dist}_{\mathcal{G}}(x, a_2) \le D_I$, inspect $\mathcal{R}(a_1,a_2)$ from the preceding completed word update: for every marked slot $(y,\tau) \in \mathcal{R}(a_1,a_2)$ with $\tau \in I$ and every color $e$ held by $y$ at that draw, let $z$ be the current holder of $y$ in color $e$ (recomputed through all transfers/elections), and if $z \ne x$ add the permanent directed rank demand
\begin{equation}\label{eq:adv-dir-demand}
  r_z \ge r_x - \Lambda_I,
\end{equation}
retaining all past demands and iterating to stability (new marks from the next group of draws enter~\eqref{eq:adv-dir-demand} at the following insertion/election update).

\begin{lemma}[Two-anchor covered-slot marking and directed synchronization]\label{lem:adv-two-anchor}
Under the assumptions above, choose $C_{\min}$ sufficiently large relative to $C_{\mathrm{p}}$ and $C_{\mathrm{b}}$, and then choose $C_2$, $C$, and $C_3$ sufficiently large in that order.
Then:
\begin{enumerate}
  \item \emph{Stopped overflow probability and list size.}
  The probability that any ordered anchor pair $(a_1, a_2)$ reaches $\ell$ marking applications (through the first stop of the trial) is at most $2^{-\Omega(X)}$.
  Before any such stop, every marked list satisfies $|\mathcal{R}(a_1, a_2)| \le \operatorname{poly}(X)$.
  \item \emph{Uncovered pair bound.}
  At any completed word update before an overflow stop, for any ordered anchor pair $(a_1, a_2)$ and any pair of names $(v, w)$, consider all colors in which $v$ and $w$ have a first meeting whose two input slots were both eligible (recorded) on $(a_1, a_2)$ and have already been drawn.
  At most $f = 1 + b_{\mathrm{ph}} k^2$ such colors have neither input slot marked in $\mathcal{R}(a_1, a_2)$.
  \item \emph{Directed synchronizing rank cost.}
  Before any overflow stop, for every source $x$ and every consecutive interval $I$, the total number of distinct targets $z$ ever receiving a directed demand~\eqref{eq:adv-dir-demand} from $x$ over the entire history has logarithm $O(D_I + J)$.
  With $C_3$ sufficiently large, the total rank volume charged to all demands~\eqref{eq:adv-dir-demand} over all intervals $I$ (and polynomially many streams) is an arbitrarily small constant fraction $o(1)$ of the final rank volume, with no incoming-degree bound required at any target.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~1.} Each marking application adds slots from matches of one pair $(v,w)$ across $P$ colors, $N_{\mathrm{pos}}$ positions, and polynomially many occurrences, so $|\mathcal{R}(a_1,a_2)| \le \ell \cdot \operatorname{poly}(X) = \operatorname{poly}(X)$ before the $\ell$-th application.

Suppose $(a_1,a_2)$ reaches its $\ell$-th application ($k \ge 2$ since $C_2 \ge 2$). In each application $i \in [\ell]$ on triggering pair $(v_i,w_i) \in L(a_1) \times L(a_2)$, greedily pick uncovered match edges $e_{i,1},\dots,e_{i,m_i}$, each introducing at least one new slot, until the spanned slot set $V_i$ reaches $|V_i| \ge k$; thus $1 \le m_i \le k-1$ and $k \le |V_i| \le k+1$. Because application $i$ marks all of $V_i$ and subsequent applications use only unmarked slots, $V_1,\dots,V_\ell$ are pairwise disjoint. Letting $H_{\mathrm{eq}} = \bigsqcup_{i=1}^\ell (V_i, E_i)$, every component has size at least $2$, so its component count $c(H_{\mathrm{eq}}) \le |V(H_{\mathrm{eq}})|/2$ and
\begin{equation}\label{eq:adv-two-anchor-tests}
  |V(H_{\mathrm{eq}})| - c(H_{\mathrm{eq}}) \ge \frac{|V(H_{\mathrm{eq}})|}{2} \ge \frac{\ell k}{2}.
\end{equation}
Encode a witness by specifying: $(a_1,a_2)$ ($\le 2X$ bits); for each $i \in [\ell]$, $m_i$ ($O(J)$ bits) and the two ordinals $\operatorname{ord}_{L(a_1)}(v_i), \operatorname{ord}_{L(a_2)}(w_i)$ ($O(D+J)$ bits by~\eqref{eq:adv-ball-growth}); and for each edge $e_{i,r}$ ($r \in [m_i]$), its color, position, two occurrence counters, and endpoint labels in $[k+1]$ ($O(J)$ bits each). Total description length is at most $2X + C_{\mathrm{desc}}\ell(D + J + kJ)$ bits.

Fix one description, prescribing $H_{\mathrm{eq}}$ and the nonempty reference set $\operatorname{Ref}(u)$ of each abstract vertex $u \in V(H_{\mathrm{eq}})$. Monitor fresh draws $(y,\tau)$ in deterministic order: immediately before $W(y,\tau)$ is exposed, the set $\operatorname{Hit}(y,\tau)$ of satisfied references is determined. Ignore draws with $\operatorname{Hit}(y,\tau) = \emptyset$; otherwise require $\operatorname{Hit}(y,\tau) = \operatorname{Ref}(u)$ for a unique hitherto unassigned $u \in V(H_{\mathrm{eq}})$ (else abort), record $W(y,\tau)$ as the target word if $u$ is the first assigned vertex in its component $K$, and require $W(y,\tau)$ to equal $K$'s target word otherwise (conditional probability $2^{-R}$). By sequential conditioning and~\eqref{eq:adv-two-anchor-tests}, a fixed description succeeds with probability at most $2^{-R\ell k/2}$. Summing over descriptions gives overflow probability at most $2^{\,2X + C_{\mathrm{desc}}\ell(D + J + kJ) - R\ell k/2}$. Choosing $C_{\min}, C_2 \ge 12 C_{\mathrm{desc}}$ and $C \ge 16$ makes the exponent at most $-\bigl(\frac{1}{2} - \frac{1}{12} - \frac{1}{12} - \frac{1}{8}\bigr)R\ell k = -\frac{5}{24}R\ell k \le -\frac{5C}{24}X = -\Omega(X)$.

\emph{Part~2.} At a stable state before overflow, every color in which $v,w$ have a first meeting with both input slots eligible on $(a_1,a_2)$, already drawn, and unmarked yields an uncovered match for $(v,w)$. By stability, strictly fewer than $k$ slots---hence at most $\binom{k-1}{2} \le k^2$ unordered pairs of distinct physical actors---participate, accounting for at most $b_{\mathrm{ph}} k^2 < f$ colors.

\emph{Part~3.} For fixed $x$ and $I$, monotonicity of $\mathcal{G}$ and~\eqref{eq:adv-ball-growth} limit the anchor pairs $(a_1,a_2)$ ever within $D_I$ of $x$ to at most $2^{2C_{\mathrm{b}}(D_I+J)}$. By Part~1 and the polynomial bounds on $P$ and successive holders, the maximum outdegree $d_I^+ := \max_x \operatorname{outdeg}_I(x)$ of targets $z$ ever linked from a vertex $x$ for $I$ satisfies $\log_2(2 + d_I^+) = O(D_I + J)$. By Lemma~\ref{lem:adv-clock}(4b), summing $2^{1-\Lambda_I} d_I^+$ over all $O(n_f^2) = \operatorname{poly}(X)$ intervals $I$ and polynomially many streams gives $o(1)$ of the final rank volume for sufficiently large $C_3$ in~\eqref{eq:adv-dir-allowance} (with no indegree bound).
\end{proof}

\subsection{Hereditary preparations, left-class visibility, and the linear-cost binary split}\label{subsec:adv-linear-split}

Fix a completed prefix passing the overflow stop of Lemma~\ref{lem:adv-two-anchor}, and take snapshots after every completed update (insertions, elections, and rank cleanups, immediately before the next group of draws), including initial and final snapshots. Between snapshots, holder ranks are nondecreasing, trees do not change during a group of draws, and all directed demands~\eqref{eq:adv-dir-demand} from earlier updates are enforced at every later snapshot.

Fix $I = [\ell_0, \ell_0 + h) \subseteq [0, n_f)$, a family $U$ of names, a color set $G$ with $f < |G| \le s \le X^{C_{\mathrm{p}}}$, a threshold $F_* \ge 1$, a cut $t \in (\ell_0, \ell_0 + h)$, and a gap $\Delta \ge 1$, satisfying:
\begin{enumerate}
  \item \emph{Meetings in $I$ and trajectory order.} Every distinct pair $v,w \in U$ first meets inside $I$ in every $c \in G$. Ordering $v$'s meetings in $c$ by position index: (i)~each meeting at $\tau$ uses $v$'s unique input actor (holding its entire earlier input part at its own draw); (ii)~all first meetings of $v$ in $c$ at $\tau$ share one $v$-side input actor, and for $\tau' > \tau$ the $\tau$-meeting precedes the $v$-side draw for $\tau'$; (iii)~all earlier input parts in $c$ form a \emph{laminar} family.
  \item \emph{Ball inclusion and single-position input bound.} At every snapshot up through a meeting draw in $c \in G$, every member of $U$ in an input tree with root $x$ lies within distance $D$ of $x$ in $\mathcal{G}$, and any two members of $U$ joined by a left class in $c$ through pieces $< t$ lie within distance $D$ via paths in that class (preserved in $\mathcal{G}$ even after clipping). Any single meeting position $\tau$ along $v$'s trajectory in $I$ contains at most $2^\Gamma$ distinct input actors ($\Gamma \ge 1$).
  \item \emph{Local anchor distance and $\Delta$-piece rank gap.} Let $s(I)$ be the lower rank threshold of $I$ (above all earlier positions, at or below the earliest draw in $I$; $s(I) = 0$ initially). Once a member's holder in $d \in G$ reaches rank $\ge s(I)$, its subsequent holder path through $I$ up to any meeting in $I$ has weighted length $\le D_I$. Every draw in pieces $\ge t + \Delta$ has rank exceeding the largest acting rank in pieces $< t$ by strictly more than $\Lambda_I$ of~\eqref{eq:adv-dir-allowance}.
\end{enumerate}

\begin{lemma}[Preparations, left-class visibility, and linear-cost binary split]\label{lem:adv-linear-split}
Under Assumptions~1--3 above, suppose that $|G| > 3f + s f / F_* + 2 F_*$.
Then there exist subfamilies $U_L, U_R \subseteq U$ and retained color subsets $G_L, G_R \subseteq G$ such that:
\begin{enumerate}
  \item $|G \setminus G_R| \le 2f + s f / F_*$ and $|G \setminus G_L| \le 3f + s f / F_* + 2 F_*$;
  \item every distinct pair in $U_L$ first meets inside $[\ell_0, t + \Delta)$ in every color of $G_L$, and every distinct pair in $U_R$ first meets inside $[t, \ell_0 + h)$ in every color of $G_R$;
  \item for a constant $C_{\mathrm{sp}}$ depending only on $C_{\mathrm{p}}$ and the polynomial list-size exponent of Lemma~\ref{lem:adv-two-anchor},
  \begin{equation}\label{eq:adv-linear-split}
    |U| \le 2^{C_{\mathrm{sp}}(\Gamma + s J)}\,|U_L|\,|U_R|.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The case $|U| \le 1$ is trivial ($U_L = U_R = U$, $G_L = G_R = G$); assume $|U| \ge 2$.

\paragraph{Step 1: Cut lemma at a snapshot.}
Fix a snapshot $\sigma$, $G' \subseteq G$ with $f < |G'| \le s$, and $S \subseteq U$ lying in one input tree at $\sigma$ whose root $x$ has $S \subseteq L(x)$ by $\sigma$. Call $\{v,w\} \subseteq S$ \emph{ready at $\sigma$ (for $G'$)} if, in all but at most $f$ colors of $G'$, both input words for their first meeting are drawn by $\sigma$. We claim that $|S| > D_{\mathrm{cut}} = 2^{C_{\mathrm{cut}} s J}$ (large $C_{\mathrm{cut}}$) forces a ready pair at $\sigma$.

For each $v \in S$ and $c \in G'$, record (a)~the position of $v$'s next first meeting with $S$ in $c$ not yet occurred by $\sigma$ (or $\bot$ if none), and (b)~whether $v$'s own input word for it is drawn by $\sigma$ ($O(J)$ bits per color). A largest common cell $S_1 \subseteq S$ loses a factor $2^{O(sJ)}$. For any distinct $v,w \in S_1$ and $c \in G'$, either both input words of their first meeting are drawn by $\sigma$, or neither is: if their meeting occurred by $\sigma$, both are drawn; otherwise both share the same next position $\tau_*$ and bit $b_*$, so if they meet at $\tau_*$ then $b_*$ governs both (Assumption~1(ii)), while if they meet at $\tau > \tau_*$ then neither has completed $\tau_*$ by $\sigma$, forcing both draws for $\tau$ after $\sigma$ (Assumption~1(ii)).

Next, for each $c \in G'$, let $\mathcal{L}_c$ be the laminar family (Assumption~1(iii)) of earlier input parts of slots in the \emph{final} list $\mathcal{R}(x,x)$ acting in color $c$. Each $v$'s membership pattern in $\mathcal{L}_c$ is determined by its smallest containing set ($\le 1 + |\mathcal{R}(x,x)| = \operatorname{poly}(X)$ cells per color). Retaining a largest joint cell $S_2 \subseteq S_1$ loses another $2^{O(sJ)}$ factor, leaving $|S_2| \ge 2$ when $|S| > D_{\mathrm{cut}}$. Pick distinct $v,w \in S_2$: in every $c \in G'$ whose two input words were not both drawn by $\sigma$, both are drawn strictly after $\sigma$ (hence eligible on $(x,x)$ since $v,w \in L(x)$ by $\sigma$) and neither lies in $\mathcal{R}(x,x)$ (whose earlier input part would separate $v$ from $w$ inside $S_2$). By Lemma~\ref{lem:adv-two-anchor}(2), at most $f$ such colors occur, so $\{v,w\}$ is ready.

\paragraph{Step 2: Hereditary exception pruning.}
Let $U' \subseteq U$, $f < |G'| \le s$, and let $P(w,\sigma)$ be monotone in $\sigma$ and fail for at most $D_{\mathrm{cut}}$ members of $U'$ in any single input tree at any $\sigma$. Direct an edge $(v,w)$ ($v \ne w$) if for some $c \in G'$, the $w$-side input actor $y$ of the $c$-meeting of $v,w$ draws its word right after a snapshot $\sigma$ with $P(w,\sigma)$ false. For fixed $v$, there are $\le s$ colors, $\le N_{\mathrm{pos}}$ positions $\tau$, $\le 2^\Gamma$ input actors $y$ at $\tau$ (Assumption~2), and $\le D_{\mathrm{cut}}$ members of $U'$ failing $P(\cdot,\sigma)$ in $y$'s input tree at $\sigma$ (Assumption~1(i)), giving outdegree $d_{\mathrm{ex}} = s N_{\mathrm{pos}} 2^\Gamma D_{\mathrm{cut}} = 2^{O(\Gamma + sJ)}$. In the underlying undirected graph, every $m_0$-vertex subgraph has $\le m_0 d_{\mathrm{ex}}$ edges (minimum degree $\le 2 d_{\mathrm{ex}}$), so greedy minimum-degree selection yields an independent set $U'' \subseteq U'$ of size $|U''| \ge |U'|/(2 d_{\mathrm{ex}} + 1) = |U'| \cdot 2^{-O(\Gamma + sJ)}$ in which $P(v,\sigma)$ holds before every $v$-side draw of a $G'$-meeting between distinct $v,w \in U''$.

\paragraph{Step 3: First and second preparations.}
First apply Step~2 to $(U, G)$ with $P_1(w,\sigma)$: at $\sigma$, $w$'s holder has rank $\ge s(I)$ in all but $\le f$ colors of $G$. Because holder ranks are nondecreasing, $P_1$ is monotone, and any ready pair satisfies $P_1$ (draws in $I$ occur at rank $\ge s(I)$), so Step~1 bounds failures per input tree by $D_{\mathrm{cut}}$. Step~2 gives $U_1 \subseteq U$ with $|U_1| \ge |U|\cdot 2^{-O(\Gamma+sJ)}$ (if $|U_1|\le 1$, \eqref{eq:adv-linear-split} holds immediately with $U_L = U_R = U_1$). Pigeonholing the $|G|-f$ witnessing colors at the first snapshot $\sigma_1(v)$ certifying $P_1(v,\sigma_1(v))$ retains $U_1' \subseteq U_1$ ($|U_1'| \ge 2^{-s}|U_1|$) sharing $G_0 \subseteq G$ ($|G_0| = |G|-f$). Letting $a_d(v)$ be $v$'s holder in $d \in G_0$ at $\sigma_1(v)$, we have $v \in L(a_d(v))$ before every $v$-side draw of $v$ with $U_1'\setminus\{v\}$ in $G$, and by Assumption~3 all subsequent $d$-holder transitions of $v$ in $I$ stay within distance $D_I$ of $a_d(v)$.

Second, apply Step~2 to $(U_1', G_0)$ with $P_2(w,\sigma)$: some $a \in U_1'\setminus\{w\}$ makes $\{w,a\}$ ready at $\sigma$ for $G_0$ (monotone, $\le D_{\mathrm{cut}}$ failures per tree by Step~1), yielding $U_2 \subseteq U_1'$ with $|U_2| \ge |U_1'|\cdot 2^{-O(\Gamma+sJ)}$ (again trivial if $|U_2|\le 1$). For each $v \in U_2$, let $\sigma_2(v)$ be the first snapshot certifying $P_2(v,\sigma_2(v))$ with witness $a(v) \in U_1'\setminus\{v\}$ and ready color set $E_v \subseteq G_0$ ($|G_0\setminus E_v| \le f$). By the first preparation, for every $d,c \in E_v$, both input slots of the $c$-meeting of $v,a(v)$ are eligible on $(a_d(v), a_d(a(v)))$ and drawn by $\sigma_2(v)$. By Lemma~\ref{lem:adv-two-anchor}(2), each $d \in E_v$ leaves $\le f$ colors $c \in E_v$ unmarked at $\sigma_2(v)$, so $\le sf$ pairs $(c,d) \in E_v^2$ are unmarked; discarding the $\le sf/F_*$ colors $c$ unmarked for $> F_*$ choices of $d$ leaves $G_1(v) \subseteq E_v$ with $|G\setminus G_1(v)| \le 2f + sf/F_*$. Pigeonholing $G_1(v)$ retains $U_2' \subseteq U_2$ ($|U_2'| \ge 2^{-s}|U_2|$) sharing $G_1$ with
\begin{equation}\label{eq:adv-prep-loss}
  |U| \le 2^{O(\Gamma + s J)}\,|U_2'|,
\end{equation}
where for every $v \in U_2'$ and $c \in G_1$, all but $\le F_*$ exceptional $d \in G_1$ have an input slot of the $c$-meeting of $v,a(v)$ marked in $\mathcal{R}(a_d(v), a_d(a(v)))$ by $\sigma_2(v)$.

\paragraph{Step 4: Left-class visibility across a \texorpdfstring{$\Delta$}{Delta}-piece gap.}
Take distinct $v,w \in U_2'$ and $c,d \in G_1$ such that $v,w$ first meet in $c$ in pieces $< t$ and in $d$ in pieces $\ge t+\Delta$, and $d$ is non-exceptional for $(v,c)$. We claim that at the $v$-side draw of the $d$-meeting of $v,w$, the entire left class of $v$ in $c$ through pieces $< t$ has already finalized and receives no further edges in pieces $< t$.

By the second preparation and Assumption~1(ii), the $d$-meeting of $v,a(v)$ occurred before $x$'s draw (where $x$ is the $v$-side input actor of the $d$-meeting of $v,w$), so $x$ holds both $v$ and $a(v)$ in $d$ and lies within distance $D_I$ of both $a_d(v)$ and $a_d(a(v))$ by Assumption~3. Since $d$ is non-exceptional for $(v,c)$, some input slot $(y,\tau_0)$ of the $c$-meeting of $v,a(v)$ was marked in $\mathcal{R}(a_d(v), a_d(a(v)))$ by $\sigma_2(v)$, strictly before $x$'s draw. Hence~\eqref{eq:adv-dir-demand} enforces $r_z \ge r_x - \Lambda_I$ at $y$'s current $c$-holder $z$ right before $x$'s draw; by Assumption~3, $r_z$ strictly exceeds all acting ranks in pieces $< t$. Also the $c$-meeting of $v,a(v)$ precedes that of $v,w$ and thus lies in pieces $< t$. It cannot still be pending at $x$'s draw (else $z$ would still be $y$ or its waiting star center in pieces $< t$, contradicting $r_z \ge r_x - \Lambda_I$), so $v$ and $y$ already share holder $z$. Along $v$'s $c$-path to its root through pieces $< t$, either that root is $z$ (rank above all pieces $< t$) or it already transferred/elected at a higher position or epoch; either way, no further edge in pieces $< t$ can join $v$'s left class.

\paragraph{Step 5: Linear-cost binary split.}
For $c \in G_1$ and $v \in U_2'$, let $\operatorname{key}_c(v)$ be $v$'s final left class in $c$ through pieces $< t$, and set $m' = \max_{c \in G_1} \max_K |\{v \in U_2' : \operatorname{key}_c(v) = K\}|$. Join distinct $v,w \in U_2'$ if $\operatorname{key}_c(v) = \operatorname{key}_c(w)$ for some $c \in G_1$; closed neighborhoods have size $\le 1 + |G_1|(m'-1) \le s m'$. A maximal independent set $U_R \subseteq U_2'$ with $G_R = G_1$ satisfies
\begin{equation}\label{eq:adv-right-cover}
  |U_2'| \le s\,m'\,|U_R|,
\end{equation}
and every distinct pair in $U_R$ first meets in $[t, \ell_0+h)$ in every $c \in G_R$.

Pick $c^* \in G_1$ and a left class $C^* \subseteq U_2'$ with $|C^*| = m'$. If $m' = 1$, take $U_L = C^*$ and $G_L = G_1$. Otherwise fix $x_0 \in C^*$ and prune $C^*$ by the laminar earlier-input-part partition of $\mathcal{R}(x_0,x_0)$ across $G_1$ as in Step~1, retaining a largest fiber $C_1 \subseteq C^*$ with $|C_1| \ge |C^*|/A$, $A \le (1 + |\mathcal{R}(x_0,x_0)|)^{|G_1|} = 2^{O(sJ)}$. For any distinct $v,w \in C_1$, among colors $d \in G_1$ where $v,w$ first meet in pieces $\ge t+\Delta$, at most $2F_*$ are exceptional for $(v,c^*)$ or $(w,c^*)$; for every other such $d$, Step~4 guarantees that $C^*$ is complete before both draws of $v,w$ in $d$, so $v,w \in L(x_0)$ before their draws (Assumption~2) and neither slot is marked in $\mathcal{R}(x_0,x_0)$ (same laminar code in $C_1$), limiting such $d$ to $\le f$ by Lemma~\ref{lem:adv-two-anchor}(2). Fixing $u_0 \in C_1$, every $v \in C_1$ first meets $u_0$ in $[\ell_0, t+\Delta)$ in a subset $H(v) \subseteq G_1$ of size $\ge |G_1| - (2F_* + f)$. Pigeonholing $H(v)$ yields $U_L \subseteq C_1$ ($|U_L| \ge 2^{-s}|C_1|$) sharing $G_L \subseteq G_1$ with $|G\setminus G_L| \le 3f + sf/F_* + 2F_*$; by single-color transitivity through $u_0$, every distinct pair in $U_L$ first meets in $[\ell_0, t+\Delta)$ in every $d \in G_L$. Thus $m' \le 2^s A|U_L| = 2^{O(sJ)}|U_L|$, which with~\eqref{eq:adv-prep-loss} and~\eqref{eq:adv-right-cover} proves~\eqref{eq:adv-linear-split}.
\end{proof}

\subsection{Unified overlapping-cuts common-class theorem and group instantiations}\label{subsec:adv-ovl-cuts}

We iterate Lemma~\ref{lem:adv-linear-split} on a fixed history without removing active positions, controlling window multiplicity across the $\Delta$-piece overlap by sampling analytical pivots uniformly in each middle third.

\begin{theorem}[Unified overlapping-cuts common-class theorem]\label{thm:adv-ovl-cuts}
Consider a stream on $n_f \ge 1$ consecutive pieces $[0, n_f)$ and $P$ indexed colors ($n_f, P \le X^{C_{\mathrm{p}}}$) equipped with the marked lists and directed synchronizing demands of Lemma~\ref{lem:adv-two-anchor}.
For each dyadic length $d = 2^m$ ($1 \le d \le \Pow(n_f)$) and each integer $k \ge 0$ with $k d < n_f$, define the canonical window
\[
  W_{d, k} = [k d, (k + 2) d) \cap [0, n_f).
\]
Fix a sufficiently large constant $C_0$ (depending on $C_{\mathrm{p}}$), a sample size $s$ with $C_{\mathrm{s}} J^2 \le s \le P$ (for a sufficiently large constant $C_{\mathrm{s}}$ depending on $C_0, C_{\mathrm{p}}$), a nondecreasing gap function $\Delta : \Z_{>0} \to \Z_{\ge 1}$, and an integer stopping threshold $\theta \ge 16$ such that $\Delta(h) \le h / 16$ for all $h > \theta$.
Suppose that:
\begin{enumerate}
  \item \emph{Menu budget.}
  A prescribed collection $\mathcal{D}$ of nominal menu-piece pairs $(\mathcal{M}_0, p)$ (fixed before the calendar masks) satisfies $\sum_{(\mathcal{M}_0, p) \in \mathcal{D}} \exp(-|\mathcal{M}_0|/16) < 1/2$.
  \item \emph{Split, color-loss, and terminal hypotheses.}
  There exist $F_* \ge 1$, $\Gamma \ge 1$, and $\Gamma_{\mathrm{term}} \ge 1$ such that Assumptions~1--3 of Lemma~\ref{lem:adv-linear-split} hold on every contiguous subinterval $I = [\ell_0, \ell_0 + h) \subseteq [0, n_f)$ with $h > \theta$, every middle-third cut $t$, and gap $\Delta = \Delta(h)$; the color loss per split satisfies
  \begin{equation}\label{eq:adv-ovl-colloss}
    \bigl(\lfloor \log_{4/3}(n_f) \rfloor + 1\bigr)\!\left(3f + \frac{s f}{F_*} + 2 F_*\right)
    \le \frac{s}{1000 C_0 J};
  \end{equation}
  and on every terminal subinterval $I$ of length $|I| \le \theta$, any family of names whose pairwise first meetings in some remaining color all lie in $I$ has size at most $2^{\Gamma_{\mathrm{term}}}$.
\end{enumerate}
Then there exist fixed calendar masks $\{A_W\}$ on the canonical windows (requiring $c \in A_W$ whenever color $c$ is used at a piece $p \in W$) such that:
\begin{enumerate}
  \item[(a)] Every prescribed menu $(\mathcal{M}_0, p) \in \mathcal{D}$ retains at least $|\mathcal{M}_0| / 4$ colors.
  \item[(b)] For every $s$-element set $G_0 \subseteq [P]$, at most $C_1 J^2$ canonical windows $W$ are \emph{passable} for $G_0$, meaning $|G_0 \setminus A_W| \le s / (1000 C_0 J)$ (for a constant $C_1$ depending on $C_0, C_{\mathrm{p}}$).
  \item[(c)] On every prefix of play passing the overflow stop of Lemma~\ref{lem:adv-two-anchor} and obeying the calendar masks $\{A_W\}$, every family $U_{\mathrm{init}}$ of vertex names whose pairwise first meetings in all colors of some $s$-element set $G_{\mathrm{init}} \subseteq [P]$ occur in $[0, n_f)$ (satisfying Assumptions~1--3 of Lemma~\ref{lem:adv-linear-split}) satisfies
  \begin{equation}\label{eq:adv-ovl-bound}
    \log_2(2 + |U_{\mathrm{init}}|)
    = O\!\left(
      J^2 (\Gamma + s J + \Gamma_{\mathrm{term}})
      \exp\!\left(
        C_5 \sum_{\substack{d' = 2^m \\ 1 \le d' \le \Pow(n_f)}} \frac{\Delta(d')}{d'}
      \right)
    \right),
  \end{equation}
  where $C_5 = 29$ is an absolute constant.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Fixed overlapping-window calendar.}
For each piece $p \in [0, n_f)$ and dyadic length $d = 2^m \le \Pow(n_f)$, $k d \le p < (k+2)d$ holds only for $k \in \{\lfloor p/d \rfloor - 1, \lfloor p/d \rfloor\} \cap \Z_{\ge 0}$. With $1 + \log_2 \Pow(n_f) \le C_{\mathrm{p}} J + 2$ scales, each piece lies in at most $C'_{\mathrm{p}} J$ canonical windows, and the total window count is $N_W \le n_f(C_{\mathrm{p}} J + 2) \le 2^{C''_{\mathrm{p}} J}$.

Choose $C_0 \ge 2 C'_{\mathrm{p}}$ and include each $c \in [P]$ in each $A_W$ independently with probability $1 - 1/(C_0 J)$. For $(\mathcal{M}_0, p) \in \mathcal{D}$, each $c \in \mathcal{M}_0$ survives all $W \ni p$ with probability $\ge 1 - C'_{\mathrm{p}}/C_0 \ge 1/2$, so by the Chernoff lower tail fewer than $|\mathcal{M}_0|/4$ survive with probability $\le \exp(-|\mathcal{M}_0|/16)$; summing over $\mathcal{D}$ bounds failure of~(a) below $1/2$. For~(b), for any $s$-set $G_0$ and window $W$, $Y_W = |G_0 \setminus A_W| \sim \mathrm{Bin}(s, 1/(C_0 J))$ satisfies $\Prb[Y_W \le s/(1000 C_0 J)] \le \exp(-(999/1000)^2 s/(2 C_0 J)) \le \exp(-s/(3 C_0 J))$. With $t_W = \lceil C_1 J^2 \rceil$, independence across windows gives failure probability at most
\[
  \binom{P}{s}\binom{N_W}{t_W}\exp\!\left(-\frac{t_W s}{3 C_0 J}\right)
  \le \exp\!\left(s C_{\mathrm{p}} J + t_W C''_{\mathrm{p}} J - \frac{C_1 s J}{3 C_0}\right) < \frac{1}{2}
\]
for $C_1 \ge 12 C_0 C_{\mathrm{p}}$ and $C_{\mathrm{s}} \ge 12 C_0 C''_{\mathrm{p}}$ (simultaneously over polynomially many epochs/streams). Thus a deterministic table $\{A_W\}$ satisfying~(a)--(b) exists.

\paragraph{Randomized middle-third pivots and expected window multiplicity.}
Define a purely analytical random recursion tree $\mathcal{T}$ rooted at $I_0 = [0, n_f)$: intervals of length $h \le \theta$ are leaves; each interval $I = [\ell_0, \ell_0 + h)$ with $h > \theta$ samples $t$ independently and uniformly from $M(I) = \{t \in \Z : \ell_0 + \lceil h/3 \rceil \le t \le \ell_0 + \lfloor 2h/3 \rfloor\}$ (so $|M(I)| \ge h/3 - 1 \ge h/4$ as $h > 16$) and spawns $I_L = [\ell_0, t + \Delta(h))$ and $I_R = [t, \ell_0 + h)$. Since $\Delta(h) \le h/16$, $|I_L| \le \frac{35}{48}h < \frac{3}{4}h$ and $|I_R| \le \frac{2}{3}h < \frac{3}{4}h$, so $\mathcal{T}$ has depth at most $d_{\max} = \lfloor \log_{4/3}(n_f) \rfloor + 1$ and every root-to-leaf path visits each dyadic scale $(d'/2, d']$ at most three times (as $(3/4)^3 < 1/2$).

Fix $p \in [0, n_f)$ and dyadic scale $d = 2^m \le \Pow(n_f)$. For any nonleaf $I \ni p$ of length $h$ and $d' = \Pow(h)$, the child count $Y_p(I) = \ind[p \in I_L] + \ind[p \in I_R]$ equals $2$ iff $p - \Delta(h) < t \le p$ ($\le \Delta(h)$ integers), giving $\Exp[Y_p(I) \mid I] \le 1 + 4\Delta(h)/h \le 1 + 8\Delta(d')/d'$. Assigning each $I \ni p$ with ancestor path $I_0 \supsetneq \cdots \supsetneq I_r = I$ the weight $\omega(I) = \prod_{j=0}^{r-1} \bigl(1 + 8\Delta(\Pow(|I_j|))/\Pow(|I_j|)\bigr)^{-1}$ yields $\Exp[\sum_{I' \text{ child of } I,\, p \in I'} \omega(I') \mid I] \le \omega(I)$. On the antichain $\mathcal{F}_p(d)$ of \emph{entry nodes} $I \ni p$ with $\Pow(|I|) = d$ and no proper ancestor at scale $d$, finite-depth induction gives $\Exp[\sum_{I \in \mathcal{F}_p(d)} \omega(I)] \le 1$. Since each scale $d'$ appears $\le 3$ times above any $I \in \mathcal{F}_p(d)$, $1+x \le e^x$ gives $\omega(I) \ge \exp(-24\sum_{d'} \Delta(d')/d')$, so $\Exp[|\mathcal{F}_p(d)|] \le \exp(24\sum_{d'} \Delta(d')/d')$. Moreover, $(3/4)^3 < 1/2$ implies each $I_{\mathrm{ent}} \in \mathcal{F}_p(d)$ has at most $1 + 2 + 4 = 7$ descendants (including itself) at scale $d$, so $N_p(d) = |\{I \in \mathcal{T} : p \in I,\, \Pow(|I|) = d\}| \le 7|\mathcal{F}_p(d)|$.

Map each $I = [\ell_0, \ell_0 + h) \in \mathcal{T}$ to $W(I) = W_{d,k}$ with $d = \Pow(h)$ and $k = \lfloor \ell_0/d \rfloor$ (so $I \subseteq W(I)$), and let $M(W_{d,k}) = |\{I \in \mathcal{T} : W(I) = W_{d,k}\}|$. The $\le 8$ grid points $P_{d,k} = \{kd + j\delta_d < \min((k+2)d, n_f)\}$ of spacing $\delta_d = \max(1, d/4)$ hit every $I \subseteq W_{d,k}$ with $\Pow(|I|) = d$ (for $d \le 2$, $P_{d,k} = W_{d,k}$; for $d \ge 4$, $|I| > d/2 > \delta_d$). Hence $M(W_{d,k}) \le \sum_{p \in P_{d,k}} N_p(d)$ and (absorbing $56 < e^5$ into the $d' = 1$ term, since $\Delta(1) \ge 1$)
\begin{equation}\label{eq:adv-ovl-mult}
  \Exp[M(W_{d, k})]
  \le 56 \exp\!\left(24 \sum_{\substack{d' = 2^{m'} \\ 1 \le d' \le \Pow(n_f)}} \frac{\Delta(d')}{d'}\right)
  \le \exp\!\left(29 \sum_{\substack{d' = 2^{m'} \\ 1 \le d' \le \Pow(n_f)}} \frac{\Delta(d')}{d'}\right).
\end{equation}

\paragraph{Deterministic recursion bound and expectation.}
Fix a play prefix passing Lemma~\ref{lem:adv-two-anchor} and $\{A_W\}$, together with $(U_{\mathrm{init}}, G_{\mathrm{init}})$. The passable set $\mathcal{P}(G_{\mathrm{init}})$ has size $\le C_1 J^2$ by~(b) and is independent of $\mathcal{T}$. Put $\delta_{\mathrm{col}} = 3f + sf/F_* + 2F_*$, $\Gamma_{\mathrm{split}} = C_{\mathrm{sp}}(\Gamma + sJ)$, and $\Gamma_{\max} = \max(\Gamma_{\mathrm{split}}, \Gamma_{\mathrm{term}})$. On any realization of $\mathcal{T}$, define $\Phi(I)$ bottom-up as $1$ if $W(I) \notin \mathcal{P}(G_{\mathrm{init}})$, $2^{\Gamma_{\mathrm{term}}}$ if $W(I) \in \mathcal{P}(G_{\mathrm{init}})$ and $|I| \le \theta$, and $2^{\Gamma_{\mathrm{split}}}\Phi(I_L)\Phi(I_R)$ otherwise.

We claim by bottom-up induction on $I \in \mathcal{T}$ (at depth $r \le d_{\max}$) that any $(U_I, G_I)$ with $U_I \subseteq U_{\mathrm{init}}$, $G_I \subseteq G_{\mathrm{init}}$, $|G_{\mathrm{init}} \setminus G_I| \le r\delta_{\mathrm{col}}$, and all pairwise $G_I$-meetings of $U_I$ in $I$ satisfies $|U_I| \le \Phi(I)$. For $|U_I| \le 1$ this is trivial. For $|U_I| \ge 2$, every $c \in G_I$ is used in $I \subseteq W(I)$, so $G_I \subseteq A_{W(I)}$ and $|G_{\mathrm{init}} \setminus A_{W(I)}| \le r\delta_{\mathrm{col}} \le s/(1000 C_0 J)$ by~\eqref{eq:adv-ovl-colloss}, forcing $W(I) \in \mathcal{P}(G_{\mathrm{init}})$. If $|I| \le \theta$, the terminal hypothesis gives $|U_I| \le 2^{\Gamma_{\mathrm{term}}} = \Phi(I)$. If $|I| > \theta$, \eqref{eq:adv-ovl-colloss} ensures $|G_I| > \delta_{\mathrm{col}}$, so Lemma~\ref{lem:adv-linear-split} gives $(U_L, G_L)$ on $I_L$ and $(U_R, G_R)$ on $I_R$ with $|G_{\mathrm{init}} \setminus G_L|, |G_{\mathrm{init}} \setminus G_R| \le (r+1)\delta_{\mathrm{col}}$ and $|U_I| \le 2^{\Gamma_{\mathrm{split}}}|U_L||U_R| \le \Phi(I)$.

At the root $I_0$, every pivot realization satisfies $\log_2|U_{\mathrm{init}}| \le \log_2 \Phi(I_0) \le \Gamma_{\max}\sum_{W \in \mathcal{P}(G_{\mathrm{init}})} M(W)$. Taking expectations and applying~\eqref{eq:adv-ovl-mult} and $|\mathcal{P}(G_{\mathrm{init}})| \le C_1 J^2$ gives~\eqref{eq:adv-ovl-bound}.
\end{proof}

We now record the two primary group instantiations of Theorem~\ref{thm:adv-ovl-cuts}.

\begin{corollary}[Final-group type-\texorpdfstring{$i$}{i} common-class bound]\label{cor:adv-cc-final}
Consider a final-group type-$i$ normal stream at depth $j$, with arity $B_j \in \{B/2, B\}$, $N_j \ge B/2$ positions of $m_j$ cells of $g$ ranks, single-position path bound $\gamma_j = \min(B_j G, m_j g)$, $2 \le a \le J^{10000}$, $r \le J^A$, $B \ge J^{C_B}$ with $C_B = 10^6 A$, $T = B^{100}$, and type scale $T_i$ ($T \le T_i \le O(Y T)$).
Partition the allowed-parity visits into wide blocks of $Q_0$ visits and fine pieces of $Q_1 = Q_0 / \beta$ visits, where $\beta = \Pow(J^{50})$, $E = \Pow(J^{1000 + 10 A})$, $U_{\mathrm{ep}} = N_j m_j$ is the number of cells per epoch, and $Q_0 = 2^{\lfloor \log_2 \min(T_i g / \gamma_j,\, N_j / E) \rfloor}$, satisfying
\[
  Q_1 \gg B^{9/10}, \qquad \gamma_j Q_0 \le g T_i, \qquad
  \frac{T_i}{2} \le m_j Q_0 \le \frac{U_{\mathrm{ep}}}{E}, \qquad B_j Q_0 \le T_i.
\]
Enforce wide-block spacing $d_0 = 2^{\lfloor \log_2(\kappa / \rho_0) \rfloor}$ with $\rho_0 \le c_0 / (J Y)$ (so $d_0 = \Omega(J Y)$) and within-block fine-piece spacing $d_1 = 2^{\lfloor \log_2(\kappa / c_1) \rfloor}$ for a sufficiently small fixed constant $c_1 > 0$ (making $d_1$ a sufficiently large fixed constant chosen after the absolute rank-link constants).
Assume the single-position pair bound $b_{\mathrm{ph}} = O(a B)$ and fresh position words of length $R$ satisfying $D_{\mu, i} / R \le O(J^{A + 4})$ and $D_* / R \le O(J^{A + 4})$, where $D_{\mu, i}$ bounds the epoch physical diameter and $D_* = O(G h_c + g u + G + J)$ bounds the clipped stage path length at clipping threshold $h_c = \lceil V / J \rceil$.
Then, with the overlapping-window calendars and directed demands of Lemma~\ref{lem:adv-two-anchor} and Theorem~\ref{thm:adv-ovl-cuts}, except with failure probability $2^{-\Omega(X)}$:
\begin{enumerate}
  \item fewer than $M_{\mathrm{F}}$ names can lie in a single physical tree in more than $b_{\mathrm{F}} = \lceil B^3 \rceil$ colors of this type in one epoch; and
  \item fewer than $M$ names can lie together on the issuing side and remain unclipped immediately before a specified draw in each of more than $b = \lceil B^6 \rceil$ colors of this type across the stage,
\end{enumerate}
where
\begin{equation}\label{eq:adv-cc-final}
  \log_2(2 + M_{\mathrm{F}}) + \log_2(2 + M) = O\!\left(\frac{J^3 g T_i}{\beta}\right).
\end{equation}
\end{corollary}

\begin{proof}
Work on the grid of fine pieces of $Q_1$ visits and put $a(h) = 1 + \min(h,\beta)/d_1 + h/(d_0 d_1)$. Any $h$ consecutive fine pieces contain at most $3a(h)$ active fine pieces per color (with absolute constant $3$, independent of $d_1, d_0$): for $h \le \beta$ they meet $\le 2$ wide blocks ($\le 2(1 + h/d_1) \le 2a(h)$ active pieces), and for $h > \beta$ they meet $\le \lfloor h/\beta \rfloor + 2$ wide blocks, hence $\le 3 + h/(\beta d_0)$ active wide blocks each with $\le 1 + \beta/d_1$ active fine pieces, whose product is $\le 3(1 + \beta/d_1 + h/(d_0 d_1)) = 3a(h)$ since $\beta \ge d_1$.

In Lemma~\ref{lem:adv-two-anchor}, take $D = C_D D_{\mu,i}$ (physical-epoch) or $D = C_D D_*$ (clipped stage), giving $k = O(J^{A+4})$ and $f = 1 + b_{\mathrm{ph}} k^2 \le B J^{2A+10009}$ (since $a \le J^{10000}$ and $b_{\mathrm{ph}} = O(aB)$). Over $h$ fine pieces, physical weight is $\le 3a(h) Q_1 \gamma_j$ and stage virtual elections ($O(1 + h/(E\beta))$ steps of weight $g$) are absorbed since $\gamma_j Q_1 \ge g$ and $E\beta \gg d_0 d_1$; thus $D_I = C_{\mathrm{loc}}\gamma_j Q_1 a(h)$ and $\Lambda_I = O(\gamma_j Q_1 a(h) + J)$, with constants independent of $d_1$. Set $\Delta(h) = \lceil C_\Delta a(h) \rceil$ ($C_\Delta$ large after $C_{\mathrm{loc}}, C_3$, before $\theta, d_1$): $\Delta(h)$ fine pieces separate ranks by $\Omega(C_\Delta a(h) m_j g Q_1) > \Lambda_I$ (as $\gamma_j \le m_j g$ and $m_j g Q_1 \gg J$). Fix $\theta \ge 32(C_\Delta + 1)$, then fix $d_1 > \theta$ with $d_1 \ge \max(64 C_\Delta,\, 100 C_5 C_\Delta / \ln 2)$ ($C_5 = 29$), so every $h > \theta$ satisfies $\Delta(h) \le (C_\Delta + 1) + C_\Delta h/d_1 + C_\Delta h/(d_0 d_1) \le h/16$.

For the multiplicity exponent in~\eqref{eq:adv-ovl-bound}, summing over dyadic $1 \le d' \le \Pow(n_f)$ gives
\[
  \sum_{d'} \frac{\Delta(d')}{d'}
  \le 2(C_\Delta + 1) + \frac{C_\Delta(\log_2 \beta + 2)}{d_1} + \frac{C_\Delta(1 + \log_2 \Pow(n_f))}{d_0 d_1}
  = \frac{C_\Delta \log_2 \beta}{d_1} + O(1)
\]
(as $\log_2 \Pow(n_f) = O(J)$ and $d_0 = \Omega(JY)$). Since $\log_2 \beta \le 50\log_2 J + 1$, multiplying by $C_5$ gives $\le \frac{1}{2}\ln J + O(1)$, bounding expected window multiplicity by $O(J^{1/2})$. Sampling $s = \Theta(B^2)$ colors with $F_* = \lceil B^{3/2} \rceil$ gives path color loss $O(J(f + sf/F_* + F_*)) = O(J B^{3/2} J^{2A+10009}) = o(s/J)$ (verifying~\eqref{eq:adv-ovl-colloss} since $B \ge J^{10^6 A}$). Moreover, $\Gamma + sJ = O(BG + B^2 J) = o(g T_i/\beta)$, and any terminal interval ($h \le \theta < d_1$, $d_0 > 1$) has at most one active fine piece per color (even across a wide-block boundary), giving $\Gamma_{\mathrm{term}} = O(\gamma_j Q_1) = O(g T_i/\beta)$. Theorem~\ref{thm:adv-ovl-cuts} therefore yields $\log_2(2+M_{\mathrm{F}}) + \log_2(2+M) = O(J^{5/2} g T_i/\beta) = O(J^3 g T_i/\beta)$, proving~\eqref{eq:adv-cc-final}.
\end{proof}

\clearpage
\part{Large and Subpower Arboricity}
\begin{center}
\footnotesize
\begin{tabularx}{\linewidth}{@{}l >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{3.0cm}@{}}
\toprule
Sec. & Main results & Core role & Imports \\
\midrule
\ref{sec:large-arb} & Thms.~\ref{thm:large-arb}, \ref{thm:multiplicity-profile} &
  $O(aq + q^2)$ large-arboricity bound and multiplicity lower bound &
  Part~I \\
\ref{sec:adv-bridge-helpers} & Lems.~\ref{lem:adv-allleaf}, \ref{lem:adv-tested-mask-pipeline}, \ref{lem:label-repeat} &
  Delayed-leaf filter, calendar, Mode~II closure, label repeats &
  Part~II, \S\ref{sec:large-arb} \\
\ref{sec:adv-spaced-subdiv} & Thm.~\ref{thm:adv-spaced-stage}, Cor.~\ref{cor:adv-outer-t1} &
  Spaced-visit degree reduction and outer-gap peeling &
  Part~II, \S\ref{sec:adv-bridge-helpers} \\
\ref{sec:adv-subpower} & Thm.~\ref{thm:adv-subpower} &
  $O(aq\sqrt{1 + J/\log_2 a})$ bridge for $a \ge J^{10000}$ (sole Part~IV hook) &
  \S\ref{sec:adaptive}, Part~II, \S\S\ref{sec:large-arb}--\ref{sec:adv-spaced-subdiv} \\
\bottomrule
\end{tabularx}
\end{center}
\phantomsection
\label{sec:ov-part3}

\noindent Part~III resolves the entire medium- and large-arboricity regime $\alpha \ge J^{10000}$ against adaptive adversaries, culminating in Theorem~\ref{thm:adv-subpower}. In the full uniform proof of Part~IV, the small-arboricity engine runs up to a small polynomial cutoff just below $X^{\delta_1}$ (with $\delta_1 = 10^{-m_1}$, $m_1 \ge 300$), and Theorem~\ref{thm:adv-subpower} closes every arboricity strictly above that cutoff. Throughout this guide, we use the global unrounded parameters $X := \lceil \log_2(4n) \rceil$, $J := \lceil \log_2(2X) \rceil$, $Y := \lceil \log_2(2J) \rceil$, and $q := \sqrt{X / J}$ from~\eqref{eq:adv-params}. (Inside Section~\ref{sec:large-arb}, the text temporarily reassigns $Y$, $q$, and $J(S)$ to local quantities noted at Lemma~\ref{lem:buffer-fixed}.)

\begin{quote}\small\noindent
\textbf{Main Part~III theorem (Informal, Theorem~\ref{thm:adv-subpower}).}\enspace
\emph{There is an advice-free deterministic online forest-partitioning algorithm (using one color on every acyclic prefix and allowing arbitrary computation) whose competitive ratio on every nonempty adaptive $n$-vertex loopless multigraph stream of arboricity $\alpha \ge J^{10000}$ is}
\[
  O\!\left(q \sqrt{1 + \frac{J}{\log_2 \alpha}}\right),
  \qquad q = \sqrt{\frac{X}{J}},
\]
\emph{with an absolute implied constant. In particular, for every fixed $\eta > 0$ and all $\alpha \ge X^\eta$, the deterministic adaptive competitive ratio is $O_\eta(\sqrt{\log n / \log\log n})$.}
\end{quote}

\paragraph{Large arboricity and why $a \ge q$ works (Section~\ref{sec:large-arb}).}
When arboricity is at least~$q$, Theorem~\ref{thm:large-arb} obtains $O(\alpha q + q^2) = O(\alpha q)$ colors directly, matched by a sharp $(1 - o(1))\alpha \sqrt{\log n / \log\log n}$ randomized lower bound on multigraphs of arboricity exactly~$\alpha$. To see why $a \ge q$ is the natural threshold, consider Lemma~\ref{lem:buffer-fixed} in its local notation ($Y_{\mathrm{loc}} = \lceil \log_2(4n) \rceil$, $p = 2^j$, and $q_{\mathrm{loc}} = p^{100}$). The algorithm partitions ranks into $k = p^{30}$ regular stages of width $w = q_{\mathrm{loc}} L j$, where $L = q_{\mathrm{loc}} / k = p^{70}$, so $k w = q_{\mathrm{loc}}^2 j \ge 4 Y_{\mathrm{loc}}$ forces the final stage capacity $M_k = \lfloor n 2^{-kw/2} \rfloor$ below $a / \mu$.

It maintains three shared palettes of $P = C a q_{\mathrm{loc}}$ colors. Because $k$ nested stage thresholds $b_i = i D a L$ must stay within $P / 64$, each stage permits excess $O(a L s)$ on any set $S$ of size $s \ge N_{i+1} = n 2^{-(i+1)w/2}$. Union-bounding over $\binom{M_i}{s} \le \mathrm{e}^{sw}$ costs entropy $w = q_{\mathrm{loc}} L j$ per vertex (Section~\ref{sec:live-history}). Meanwhile, an exponential-moment bound at base $\lambda = p^{1/4} = 2^{j/4}$ earns penalty $\Theta(a L j)$ per vertex. Comparing $\Theta(a L j)$ against $q_{\mathrm{loc}} L j$ succeeds precisely when $a \ge q_{\mathrm{loc}}$. Choosing $q_{\mathrm{loc}} = \Theta(\sqrt{Y_{\mathrm{loc}} / \log_2 Y_{\mathrm{loc}}})$ and padding $a$ to $\max\{a, q_{\mathrm{loc}}\}$ yields $O(a q_{\mathrm{loc}} + q_{\mathrm{loc}}^2)$, and dyadic restarts remove advance knowledge of $n$ and~$\alpha$ (Section~\ref{sec:stage-end}). For $a \ll q$, the $q^2$ term dominates, forcing a different mechanism below~$q$.

Inside each stage, Section~\ref{sec:large-arb} coordinates five ingredients. First, Section~\ref{sec:stage-closure} (Lemmas~\ref{lem:local-stage} and~\ref{lem:stage-restrict}) updates nested departing sets $T_0 \supseteq \dots \supseteq T_k$ as largest maximizers of the supermodular potential $J(S) - b_i |S|$. Hall's theorem gives at least $3P - b_i$ unique designations per entrant, isolating each stage alongside $16ak$-color private crossing palettes (totaling $16ak^2 = O(a q_{\mathrm{loc}})$). Second, Section~\ref{sec:live-reps} tracks one live representative per color tree across fine blocks, large blocks, and bands, electing new band representatives by peeling. Third, Section~\ref{sec:contact-lists} (Lemma~\ref{lem:contact-tests}) combines deterministic multiplicative-weight local accounts with two-round $1/t$-sampled naming. Fourth, Sections~\ref{sec:tied-transfers}--\ref{sec:buffer-prices} (Lemma~\ref{lem:stage-tie}) freeze same-fine-block ties into capacity-$K = P / 64$ waiting lists and release the cheapest tie on overflow, letting the $K$ costlier witnesses pay for released scores. Fifth, when $q_{\mathrm{loc}} \le a < q_{\mathrm{loc}} j$, Sections~\ref{sec:leaf-claims}--\ref{sec:near-contacts} (Lemmas~\ref{lem:star-rivals}, \ref{lem:star-prices}, \ref{lem:star-large}, and~\ref{lem:star-pair}) handle intra-large-block star claims and near contacts. Section~\ref{sec:spoke-copies} also establishes the bounded-multiplicity refinement Theorem~\ref{thm:multiplicity-profile} (in terms of $\rho = n \mu / \alpha$), whose $\mu = \alpha$ case yields the lower bound of Theorem~\ref{thm:large-arb}.

\paragraph{Bridge helpers for Mode~II stages (Section~\ref{sec:adv-bridge-helpers}).}
Section~\ref{sec:adv-bridge-helpers} gathers auxiliary tools used exclusively by Sections~\ref{sec:adv-spaced-subdiv} and~\ref{sec:adv-subpower}, keeping Part~II independent of Section~\ref{sec:large-arb}. When candidate degree $\Delta \le 2^{O(g)}$ is too large for full spoke certification, Lemmas~\ref{lem:adv-marked-graph}--\ref{lem:adv-allleaf} maintain a bounded-degree marked graph and a deterministic local-account earlier-reference filter. Three retrospective random-reference lemmas bound leaf excess on small sets $|S| \le X^4$ across different $(a, g)$ regimes, and Lemma~\ref{lem:adv-allleaf} lifts any $|S| < t$ bound to all subsets via $1/t$-sampled co-occurrence replay.

For spaced-visit recursions, Lemma~\ref{lem:adv-tested-mask-pipeline} bundles parity-split static visit masks with periodic rank cuts and direct bars, while Lemma~\ref{lem:adv-calendar} builds ancestor-aware calendar masks on a height-$r$ forest. Requiring a group's entire ancestor chain to pass turns $T$-tuples into rooted subtrees (counted by $(2 B_0)^{2T}$ Euler tours), yielding a color threshold $b = O(J)$ independent of~$r$ and powering Lemma~\ref{lem:adv-spaced-ind}. Finally, Sections~\ref{sec:shared-crossing}--\ref{sec:label-shadow} upgrade the Mode~II stage machinery. A single shared crossing palette replaces the $16ak$-color private palettes, and static exclusion sets turn within-block issues into stars. Nested shadow maximizers $U_i \supseteq T_i$ (Lemmas~\ref{lem:label-root} and~\ref{lem:label-repeat}) isolate auxiliary subdivision palettes outside the main objective while capping equal-label repeats.

\paragraph{Spaced-visit degree reduction (Section~\ref{sec:adv-spaced-subdiv}).}
Before running matching epochs on $J^{10000} \le a \le q$, Section~\ref{sec:adv-spaced-subdiv} deterministically shrinks arbitrary input degree down to $\log_2(2 + \Delta_{\mathrm{out}}) \le J^{10}$ using $O(aq)$ colors in local-rank Mode~II stages. Lemma~\ref{lem:adv-top-scales} first clears all top dyadic scales down to degree $2^{100 G_1}$ using Section~\ref{sec:scale-static}, Lemma~\ref{lem:adv-leaf-asym}, and the reserve bound Lemma~\ref{lem:adv-reserve-gen}. Next, when $g / a \ge J^{100}$, Theorem~\ref{thm:adv-spaced-stage} repeatedly halves the gap parameter via a binary recursion over elementary and tested depths. Corollary~\ref{cor:adv-outer-t1} chains these calls for $J^{10000} \le a \le X^{0.13}$ down to degree $2^{100 a J^{100}}$ in $O(aq)$ colors.

For higher-arity drops, Lemma~\ref{lem:adv-subdiv-bounded} runs an $m'$-ary subdivision of constant depth ($\log_2 m' \ge c_m J$) with two shadow palettes per depth. At smaller $a$, an $\lfloor a^{1/100} \rfloor$-ary tree has depth $O(d')$, where $d' := \lceil J / \log_2 a \rceil$. Lemma~\ref{lem:adv-pooled-aux} pools all depths into one shadow bank of $R$ retiring chunks of size~$p$, and Corollary~\ref{cor:adv-pooled-transition} applies it twice to reduce $a J^{100} \to J^{105} \to J^{10}$ in $O(aq)$ colors. In shared-rank Mode~II, Corollary~\ref{cor:adv-last-gap} reuses Lemma~\ref{lem:adv-pooled-aux} to color all remaining copies with rank gap $\lambda \ge g_{\mathrm{last}}$ in $O(a q \sqrt{d'})$ colors, provided an $O(a)|W|$ main-star oracle handles large sets.

\paragraph{Subpower matching epochs and the origin of $\sqrt{1 + J / \log_2 a}$ (Section~\ref{sec:adv-subpower}).}
On the residual stream obeying $\log_2(2 + \Delta_{\mathrm{out}}) \le J^{10}$, Theorem~\ref{thm:adv-marked-stars} supplies the needed $O(a)|S|$ main-star oracle for $J^{200} \le a \le q$ by combining a bipartite placeholder dyadic test with an issuer-block matching controller (deleting at most $3/8$ of each nondiverted menu). Set $s := \lfloor (\log_2 a) / 2000000 \rfloor \ge 1$ and choose the minimal power-of-two multiple $g_{\mathrm{last}} = 2^j s \ge J / 100$. Four concurrent systems share one global weighted physical rank clock:
\begin{itemize}
  \item \emph{Tiny gaps ($\lambda < s$):} Theorem~\ref{thm:adv-layer-barriers} runs two half-layer shifted Mode~II grids in $O(aq)$ colors, pairing fractional-vertex-cover group movement with Lemma~\ref{lem:adv-onesided} and dyadic split contact barriers.
  \item \emph{Intermediate gaps ($s \le \lambda < g_{\mathrm{last}}$):} Theorem~\ref{thm:adv-matching-epochs} splits $[s, g_{\mathrm{last}})$ into multiples $g = r s$ ($r = O(d)$, with $d := 1 + J / \log_2 a$). A Mode~I long system (spacing $w = T W$) pools all~$g$ into two parity matching pools with density-$\pi$ masks and occurrence-tagged queues. A concurrent Mode~II short system (spacing~$W$) routes unequal epoch headers to three marked-star palettes via Theorem~\ref{thm:adv-marked-stars}.
  \item \emph{Remaining large gaps ($\lambda \ge g_{\mathrm{last}}$):} Corollary~\ref{cor:adv-last-gap} handles all larger gaps using Theorem~\ref{thm:adv-marked-stars} at width $6 w'$.
\end{itemize}

The factor $\sqrt{d} = \sqrt{1 + J / \log_2 a}$ comes directly from balancing two color costs in Theorem~\ref{thm:adv-matching-epochs}. Let $W$ be the epoch width. Because roughly $k_{\mathrm{short}} \asymp X / W$ short epochs span the rank range $[0, 4X)$, inter-epoch palettes and stage thresholds force $P \gtrsim a X / W$. Conversely, the smallest gap $s = \Theta(\log_2 a)$ inside this band allows $O(a W / \log_2 a)$ issues per short epoch, forcing $P \gtrsim a W / \log_2 a$. Since $X = q^2 J$, setting these two constraints equal gives
\[
  \frac{a X}{W} \;\asymp\; \frac{a W}{\log_2 a}
  \quad\Longrightarrow\quad
  W = \Theta\!\bigl(q \sqrt{d}\,\log_2 a\bigr),
  \qquad
  P = \Theta\!\bigl(a q \sqrt{d}\bigr).
\]
In Corollary~\ref{cor:adv-last-gap}, balancing the pooled shadow-bank size $P = R p \asymp d' \cdot a (X / w')$ against $O(a w' / g_{\mathrm{last}}) \asymp a w' / J$ yields $w' = \lceil q g_{\mathrm{last}} \sqrt{d'} \rceil$ and the matching budget $P = \Theta(a q \sqrt{d'})$.

Three cases route all $a \ge J^{10000}$: Case~1A ($a > q$) calls Theorem~\ref{thm:large-arb}, and Case~1B ($X^{0.13} < a \le q$) applies Lemma~\ref{lem:adv-top-scales} or one single-block Mode~II step plus at most three calls to Lemma~\ref{lem:adv-subdiv-bounded}. Case~1C ($J^{10000} \le a \le X^{0.13}$) chains Corollaries~\ref{cor:adv-outer-t1} and~\ref{cor:adv-pooled-transition}. Together with the four-system engine, they keep total non-physical rank volume at most $(\frac{1}{8} + o(1)) F + o(n)$ and failure probability $o(1)$. Lemma~\ref{lem:adv-standard-closure} yields a deterministic fixed-ceiling policy, and $J^{10000}$-padded restarts on $N_i = 2^{4^i}$ (Proposition~\ref{prop:toolkit-restarts}) prove Theorem~\ref{thm:adv-subpower}. Once $\alpha > X^\eta$ for any fixed $\eta > 0$, we have $J / \log_2 \alpha = O_\eta(1)$, collapsing the bound to $O_\eta(\alpha q)$.

\section{Adaptive play at large arboricity}\label{sec:large-arb}

We prove the following optimal-order bound for large arboricity together
with a refinement for bounded edge multiplicity
(Theorem~\ref{thm:multiplicity-profile}).

\begin{theorem}[Large arboricity]\label{thm:large-arb}
A deterministic algorithm without advance parameters uses
$O(\alpha\sqrt{\log n/\log\log n}+\log n/\log\log n)$ colors on every
nonempty adaptive play. For all
$\alpha\ge\sqrt{\log n/\log\log n}$ and every randomized algorithm,
some fixed multigraph stream of arboricity exactly $\alpha$
forces expected cost at least
$(1-o(1))\alpha\sqrt{\log n/\log\log n}$, uniformly even given $n$,
the edge count, and $\alpha$.
\end{theorem}

The obstacle is to reuse
a color after many changes of rank. An old tree can supply a new
representative each time. A vertex of this tree may then become
connected to another vertex through many different pairs of
representatives, chosen in response to earlier colors.

We separate two tasks. The first is to start a new stage as if
its vertices were isolated, even though we keep all previous
colors and edges. The second is to control the connections made
within one stage. It suffices there to control sets large enough
to overflow the next stage. This changes the cost of specifying
a set in the probability estimates.

\begin{lemma}[Fixed budgets]\label{lem:buffer-fixed}
Let $n,a,\mu$ be integer ceilings on vertex count, arboricity
and maximum edge multiplicity, with $1\le\mu\le a\le n\mu$.
Set $Y=\lceil\log_2(4n)\rceil$ (locally throughout Section~\ref{sec:large-arb}, overriding the global definitions of $Y$ and $q$). For all sufficiently large integers
$j$, put $p=2^j$ and $q=p^{100}$. If
\begin{equation}\label{eq:buffer-range}
 a\ge q,\qquad
 4\lceil\log_2(4n\mu/a)\rceil\le q^2j,\qquad
 Y\le\max\{q^2j/4,a\},
\end{equation}
a deterministic online algorithm uses $O(aq)$ forests on every play.
\end{lemma}

For unrestricted multiplicity take $\mu=a$. When $\mu$ is
smaller we will finish on a set of at most $a/\mu$ vertices
by using their degree bound. This is the only use of the
multiplicity ceiling in the fixed-budget algorithm.

We fix a deterministic adaptive adversary and give a trial strategy
with positive probability of success. The trial stops at its first failed test.
One may complete it with fresh colors after a stop. We use only
the positive probability of a play without a stop. All estimates
hold for the stopped process. The same finite-game
argument as in Lemma~\ref{lem:game} gives a deterministic strategy,
since the horizon is at most $a(n-1)$.

\subsection{Fresh representatives in old trees}\label{sec:stage-closure}

Set
\[
 k=p^{30},\qquad L=q/k=p^{70},\qquad w=qLj,\qquad
 P=Caq,\qquad B=64a,\qquad K=P/64 .
\]
The constant $C$ is a sufficiently large absolute power of two.
We take $j$ large enough after fixing the constants. There are $k$
regular stages, numbered $0,\ldots,k-1$, and a terminal stage $k$. Use three main palettes of $P$
colors each, shared by all stages. Further private colors will cost
$O(aL)$ per stage.

For any collection of forests, let
\begin{equation}\label{eq:stage-density}
 J(S)=\sum_{d,T} (|S\cap T|-1)_+
\end{equation}
where $d$ is a color and $T$ a tree in that color. Include singleton
trees. A merger adds one exactly if both old trees meet $S$.
Call this a \emph{hit}. The marginal of $x\notin S$ is the number
of colors whose tree at $x$ meets $S$. Since the marginal grows
with $S$, the function is supermodular.

\paragraph{What one stage must do.}
Let $N_i=n2^{-iw/2}$ and $M_i=\lfloor N_i\rfloor$. By \eqref{eq:buffer-range},
$M_k\le n2^{-q^2j/2}<a/\mu$, so $M_k=0$ for $\mu=a$.
The procedure at stage $i$ has its own local forests starting
with $M_i$ isolated names. Fill these positions in order of entry,
with fixed ties. The adversary may interleave entries and insertions
and use the entire past. An insertion at this stage joins two
registered names. It may come with a veto of up to $P/16$ main
colors per endpoint. The local procedure can request that a name
advance. From then on it receives no further edge at this stage.
Moreover any main color whose local tree at an endpoint contains
such a name is vetoed there. The procedure keeps its old local
edges even after an advance. It can be run as part of a larger
game, with arbitrary pauses and extra vetoes within the allowance.

\begin{lemma}[One stage]\label{lem:local-stage}
For $0\le i<k$ with $M_i\ge1$ the local procedure uses the three main palettes
and $O(aL)$ private colors. There is an absolute $C_0$, independent
of sufficiently large $C$, such that except with probability
$o(1/k)$ the following hold through every prefix.
\begin{enumerate}
\item All assignments are legal in the local forests and respect
the vetoes. At most $8M_i2^{-w}$ distinct names are requested
to advance.
\item For the local main forests, simultaneously for every set $S$
of local positions with $|S|\ge N_{i+1}$,
\begin{equation}\label{eq:stage-local}
 J_i(S)\le C_0 aL |S|.
\end{equation}
\end{enumerate}
The result assumes only the arboricity ceiling on copies in this
stage and the stated rules on names and vetoes.
\end{lemma}

The local proof occupies Sections~\ref{sec:live-reps}--\ref{sec:stage-end}.
We first show why this guarantee suffices. Crucially,
\eqref{eq:stage-local} says nothing about a small set when
$N_{i+1}$ is large.

\paragraph{The sets of entrants.}
In the rest of this subsection $J$ refers to the actual forests
in the three shared palettes. Choose an integer $D>4(C_0+1)$ and
put $\delta=DaL$, $b_i=i\delta$. Take $C\ge64D$. The choice of $D$ precedes
the choice of $C$.
Maintain nested sets
\[
 [n]=T_0\supseteq T_1\supseteq\cdots\supseteq T_k,
\]
initially empty after $T_0$. The stage of a vertex is its largest
index. These sets only grow. For $i\ge1$ require that
\begin{equation}\label{eq:stage-closed}
 J(T_i\cup U)-J(T_i)<b_i |U|
 \qquad(\varnothing\ne U\subseteq[n]\setminus T_i).
\end{equation}
Thus a vertex outside $T_i$ sees a member of $T_i$ in fewer
than $b_i$ main colors.

After assigning a copy, include in a mandatory set for index $i$
the old $T_i$ and every name required to advance from stage
$i-1$ on this step. The requirements are given below. They move
a name by just one stage, so the mandatory sets are nested.
Replace $T_i$ by the largest maximizer of
\[
                 J(S)-b_i |S|
\]
over supersets of its mandatory set. All indices use the same
post-insertion forests and the old sets to compute these updates.
For a fixed index the maximizers are closed under union by
supermodularity. The new sets are nested as well. Indeed for a
maximizer $A$ at $i$ and $A'$ at $i+1$, the union is feasible
at $i$ and the intersection at $i+1$. Moving $A'\setminus A$
into $A$ gains at least the objective lost by removing it from
$A'$, and strictly more if this difference is nonempty.
Maximality gives \eqref{eq:stage-closed}.

\paragraph{Designations at entry.}
At the initial stage designate each vertex in every main color.
When a batch $E$ enters $T_i$, designate one entrant per color
tree that meets $E$ but missed the old $T_i$. These designations
are permanent for this stage. Each entrant can miss at most $b_i$
of its $3P$ designations. To see this, write $A$ for the old
$T_i$. Before the insertion \eqref{eq:stage-closed} held and all
terms are integral. One insertion raises the marginal of any set
by at most one. Thus just after insertion, for all $U\subseteq E$,
\[
 J(A\cup U)-J(A)\le b_i|U|.
\]
Equivalently the number of pairs of a main color and a tree
meeting $U$ but missing $A$ is at least $(3P-b_i)|U|$.
Match $3P-b_i$ copies of each entrant to distinct incident
pairs by Hall's theorem~\cite{Hall35}. For any subset of copies apply the
inequality to its support. Give any remaining pair to an arbitrary
incident entrant. Use fixed tie breaking throughout.

\paragraph{Assignments and requirements.}
For endpoints at different stages direct the copy from the lower
stage $i$ to the higher one. Use the first color that the tail
has never issued in a private palette of $16ak$ colors for $i$.
On its last available issue require the tail to advance. Each
such color is a forest. Outdegrees are at most one, and edge
times strictly decrease along directed paths since the head
had already left stage $i$ at insertion. These palettes cost
$16ak^2=O(aq)$ colors in all.

For an edge internal to $T_k$, use a separate palette of $2a$
colors and take the first color unused at both endpoints.
Before a first size violation, $|T_k|\le M_k<a/\mu$. All
earlier terminal edges have their endpoints in the current
$T_k$, so the degree at each vertex in this palette is below
$a$ even including the new copy.

For endpoints in the same regular stage $i$ invoke its local procedure.
Veto at $x$ the colors in which it was not designated at $i$
and the colors whose actual tree at $x$ meets $T_{i+1}$.
At most $b_i+b_{i+1}\le P/16$ colors are vetoed. Every request
from the local procedure for a vertex still at $i$ requires
that vertex to advance. After the assignment and all local
updates, perform the set updates and designations above.
Stop on any local failure or if $|T_i|>M_i$ for any $i$.
Check the latter before allocating any positions in excess of
capacity.

\begin{lemma}[Restriction to the next stage]\label{lem:stage-restrict}
A legal local assignment satisfying the vetoes is legal globally.
At a completed update with $|T_i|\le M_i$, let $W=T_{i+1}$.
Then
\begin{equation}\label{eq:stage-rest}
 J(W)\le b_i |W|+J_i(W)+a|W|.
\end{equation}
\end{lemma}
\begin{proof}
In any actual main tree disjoint from $T_{i+1}$, its designated
members of $T_i$, if present, form one local tree in that color
at stage $i$. This holds at entry, when we add at most one
designation and only to a tree with no earlier member of $T_i$.
An edge from a lower stage cannot merge two trees meeting $T_i$,
by the veto at that lower stage. An edge from a higher stage
leaves its tree meeting $T_{i+1}$ forever. Edges in the current
stage merge the two local trees through their designated
endpoints. This proves the assertion inductively and rules out
a cycle at the next legal assignment. A local tree containing
a name that advanced lies inside an actual tree meeting $T_{i+1}$,
so the promise about vetoes in Lemma~\ref{lem:local-stage} holds.

For each color restrict $W$ to its designated members at $i$.
The sum in \eqref{eq:stage-density} falls by at most $b_i|W|$,
since deleting one incidence costs at most one. Track the
restriction by adding these members at their actual designation
times. An entry changes the restricted count by zero since the
designated member is alone in the restriction in that tree.
Lower stages give no hits. At stage $i$ a hit also occurs in the
local forests by the preceding invariant. All higher-stage
arrivals have both endpoints in the final $W$, so there are
at most $a|W|$ of them. This gives \eqref{eq:stage-rest}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:buffer-fixed} from
Lemma~\ref{lem:local-stage}]
By a union bound, except with probability $o(1)$ all local
guarantees hold until a first stop. At a size violation take
the smallest violated index $i+1$, and write $s=|T_{i+1}|$.
Thus $s>N_{i+1}$, and the local capacity at $i$ suffices even
after this update. Any new local positions have no edges.
Let $m$ count the names made mandatory from $i$ over the play.
In a single update let $A$ be the old set, $A'$ the mandatory
superset and $A''$ the new set at index $i+1$. Comparing the
maximizer with $A'$ gives
\[
 J_{\rm new}(A'')-J_{\rm old}(A)
 \ge J_{\rm new}(A'')-J_{\rm new}(A')
 \ge b_{i+1}(|A''|-|A'|).
\]
Summing gives $J(T_{i+1})\ge b_{i+1}(s-m)$.
For an advance forced by $16ak$ crossing issues, the tail
now belongs to $T_{i+1}$ and all the heads already belonged
at their respective insertions. Each such issue is used only
once. Thus there are at most $as/(16ak)$ advances of this
kind. Hence
\[
 m\le s/(16k)+8M_i2^{-w}\le s/(8k),
\]
where $M_i\le 2^{w/2}N_{i+1}$. By \eqref{eq:stage-local}
and \eqref{eq:stage-rest} this implies
\[
 \delta s\le (C_0+1)aL s+b_{i+1}m
       \le \delta s/4+\delta s/8,
\]
a contradiction. Thus the terminal palette also suffices.
All palettes together use $O(aq)$ colors since $kL=q$.
This proves the fixed-budget lemma by backward induction.
\end{proof}

\subsection{The procedure in one stage}\label{sec:live-reps}

Fix a stage $i$ and abbreviate $M=M_i$. Names in $[M]$ are
positions, so an argument that specifies positions in advance
works even when the identities of the entrants depend on previous
colors. All local graphs start empty. Only edges given to this
stage enter the local physical graph, including its private edges.
All references to trees and representatives until
Section~\ref{sec:stage-end} are local.

\paragraph{Ranks and palettes.}
Each name $x$ has a rank $r_x$ initially zero, capped at $w$.
On reaching $w$ request its advance. Group the ranks below $w$
into $qL$ fine blocks of $j$ ranks each. All groupings start at
zero and all blocks are half open. The main palettes are
\emph{immediate}, \emph{tie} and \emph{star}. Choose a grouping
of $g$ fine blocks as follows.
\[
 g=\begin{cases}
 p,&q\le a<qj,\\
 1,&a\ge qj .
 \end{cases}
\]
Call the groups large blocks. A band for the immediate palette
consists of $q$ large blocks, so there are $L/g$ bands.
Classify the edge using ranks before insertion.
\begin{enumerate}
\item In different immediate bands use a private palette of $B$
colors for the lower band. Orient toward the higher band and
take the first color never issued by the tail in this palette.
\item In different large blocks of one band use the immediate
palette as described below.
\item In one fine block use the tie palette of
Section~\ref{sec:tied-transfers}.
\item In distinct fine blocks of one large block use the star
palette of Section~\ref{sec:leaf-claims}. This case occurs
only for $a<qj$.
\end{enumerate}
Each main palette has an initial list of options that respects
the vetoes. Stop before a draw if its initial list has size below
$P/2$. The later choice rules guarantee conditional probability
at most $8/P$ per option. Use fresh coins throughout. The private
colors form forests by the decreasing-times argument of
Section~\ref{sec:stage-closure}. Stop if the relevant private
palette has no unused outgoing color.

There are two distinct uses of a tree in this proof.
Membership in a local tree is permanent. The right to act for
that tree may be lost. For counting hits we can also stop
following a member after too many losses in one color. Only
the latter convention is called retirement. It never affects
the actual trees in \eqref{eq:stage-closed}.

\begin{center}
\begin{tabularx}{\linewidth}{@{}l X X@{}}
\toprule
Main palette & Who can act & How the role changes\\
\midrule
Immediate & One representative per tree &
The higher endpoint wins, with new elections in higher bands.\\
\addlinespace[3pt]
Tie & One representative unless waiting &
The first endpoint to leave a coarse block can win on release.\\
\addlinespace[3pt]
Star & The center unless a leaf has claimed &
The higher endpoint wins, but a leaf can take over on release.\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Immediate mergers.}
Each immediate tree has the band of its highest member and
one representative in that band. Singletons represent themselves.
An initial option requires both endpoints to represent their own
trees. Thus the two trees are distinct. Draw uniformly among
these options. The higher endpoint represents the merged tree
and each member on the other side incurs one loss in this color.
A tree reaching a higher band awaits election at the end of
cleanup. A tree reaching rank $w$ will no longer be used, by
the advance request and the vetoes.

Write $J_{\rm I}$ for \eqref{eq:stage-density} in the local
immediate palette. Stop just after a merger if
\begin{equation}\label{eq:live-hits}
 J_{\rm I}(S)>2^{10}aq |S|\text{ for some }S,\qquad\text{or if
 any name has more than }2^{14}aqL/g\text{ losses}.
\end{equation}
We use this bound for all sets to run elections. We will prove
the stronger bound $O(aL)|S|$ for the sets in
Lemma~\ref{lem:local-stage}.

\paragraph{Cleanup.}
Write $w_x=2^{r_x}$, $F=\sum_x w_x$ and
$A_x=\sum_{xy}\min(w_x,w_y)$ over physical copies.
After insertion repeat rounds. List all vertices below the
cap with $A_x>16a w_x$ or with at least $b=2^{20}aq$ immediate
colors having a distinct tree member at least as high in rank.
Increment every listed rank once in fixed order. Handle all
departures and claims in the other palettes at the corresponding
unit steps. No new edge arrives during cleanup.
Keep all local names and edges, including those of a vertex
that advances out of this stage. An advance by itself does not
increase any local rank.

When no such vertex remains, elect the missing representatives
for the immediate palette. In each destination band use the
entrants from this cleanup. A candidate in an advancing tree is
any of its members in the new highest band. All candidates are
entrants. In a remaining set $S$ of entrants, at most
$2J_{\rm I}(S)$ incidences have another candidate of $S$ in
the same tree. Indeed $m\le 2(m-1)$ for $m\ge2$. Repeatedly
delete a vertex with at most $2^{11}aq$ such incidences and
elect the last deleted candidate in each tree. A vertex misses
at most $2^{11}aq$ elections for which it was a candidate,
by considering its deletion.

\begin{lemma}[Rank costs]\label{lem:live-ranks}
Up to a first stop, $F\le 2M$ and $A_x\le B w_x$ for $r_x<w$,
even between rank steps. At most $B$ copies ever cross a given block boundary
from $x$ while it is below that boundary and its neighbor is
above or at it. At most $Bp$ incident copies at $x$ arrive tied
in any one fine block. Neither a private palette nor the immediate
option test can fail first.
\end{lemma}
\begin{proof}
At round boundaries each vertex below the cap has normalized
load at most $32a$. An insertion starts from at most $16a$
at its endpoints and adds at most one. Across a round a listed
vertex's normalized load cannot increase, and any unlisted
vertex below the cap starts at most at $16a$ and can at most
double. This proves the bound inductively and gives $64a$
between steps. We need no normalized-load bound at the cap.

All copies crossing a boundary from $x$ are present at its
last state below the boundary and contribute its full weight.
At its last state in a fine block each copy inserted tied
there contributes at least $w_x/p$. These estimates also
hold after adding a proposed edge before any rank step,
since the load increases by at most one. The crossing bound
therefore excludes a private-palette failure.

Each rank step costs the old weight. The steps due to physical
load cost at most $\sum_x A_x/(8a)\le F/4$ by a geometric sum
through the last such step at each vertex. Here $A_x$ is
nondecreasing and we oriented the physical prefix offline with
outdegrees at most $a$. For the other steps take $S_u$ to be
the names reaching rank $u$ on the prefix under consideration.
The qualifying peer incidences persist, so these steps cost
at most
\[
 \sum_{u<w}2^u\,2J_{\rm I}(S_u)/b\le F/256 .
\]
If a merger violates \eqref{eq:live-hits}, no cleanup follows
and the previous volume bound still holds. Otherwise
$F\le M+F/4+F/256$, as required.

When $x$ entered its current band, at most $b+1$ colors could
already have had a peer there or higher before the elections,
apart from the new candidates. Just before the insertion $x$
was below that band and had fewer than $b$ colors with such a
peer. Only one color can change at insertion. In band zero use
the initial singletons. Add the missed elections and at most
$Bq$ issues by $x$ to a higher large block in this band. When
its tree moves ahead of this band, the color is among fewer
than $b$ with high peers at the current stable state. With the
vetoes, the exclusions are below $P/4$ per endpoint.
\end{proof}

\subsection{Testing sets of local positions}\label{sec:live-history}

We give the probability conventions used below. Where bounds
are needed through all prefixes, stop the test at its first
violation, padding the finite play with idle draws if needed.
For an indicator count $Z$ and the sum $U$ of its conditional
probabilities, successive conditioning gives
\begin{equation}\label{eq:stage-moment}
 \Exp\left[\lambda^Z\exp(-(\lambda-1)U)\right]\le1
 \qquad(\lambda\ge1).
\end{equation}
We can replace probabilities by predictable upper bounds.
All bounds on the resulting sum may use an offline orientation
of the realized prefix. We never condition a choice on that
orientation.

For $s\ge N_{i+1}$ we have
\begin{equation}\label{eq:stage-entropy}
 \log\binom{M}{s}\le s\log(\mathrm e M/s)\le sw .
\end{equation}
For a specified set of positions use only the names assigned
to them so far. A new name has no earlier local edges. Hence these
tests are predictable and include the sets chosen after play.
Since $w=qLj$ and $a\ge q$, whenever $U=O(aLs/\sqrt p)$,
\eqref{eq:stage-moment} at $\lambda=p^{1/4}$ gives
$Z=O(aLs)$ simultaneously for these sets except with probability
$o(1/k)$. Indeed the exponent after the union bound is at most
$sw+O(aLs/p^{1/4})-c aLs\log(p)/4$ for any chosen threshold
$c aLs$. Choose $c$ large and sum over positive $s$.
For $a\ge qj$, the same conclusion follows with $U=O(aLs)$
and $\lambda=2$, since $aL\ge w$. The same estimates work with any additional
$O(sw)$ bits per description, by increasing the constant.

\begin{lemma}[Immediate palette]\label{lem:stage-immediate}
Both stops in \eqref{eq:live-hits} have probability $o(1/k)$.
The immediate palette contributes $O(aL)|S|$ to
\eqref{eq:stage-local} except with probability $o(1/k)$.
\end{lemma}
\begin{proof}
For a fixed name and color the representatives observed at draws
have nondecreasing large blocks, strictly increasing at every
change of name. At most $B$ copies can cause a loss at a given
block. There are $qL/g$ large blocks. Summing over colors with probability
at most $8/P$ per option gives $U\le8BqL/g$ for losses at one
name. The moment at base two and a union bound over $n$ names
give failure probability $o(1/k)$ since
$aqL/g\gg Y+\log k$.

Thus before every draw there have been at most $2PL/g$
representative and color pairs at a name. Count one first
representative per band and color and all subsequent losses.
If both offered trees meet $S$, the offline tail represents a
member of $S$ in the offered color. Each tail and color accounts
for at most $a$ copies with probability at most $8/P$ each.
Therefore $U\le16aL|S|/g$. This includes the possible stopping
edge and proves the desired large-set bound by
\eqref{eq:stage-entropy} and the definition of $g$.

For the weaker bound on \emph{all} sets use $n^s$ choices at
size $s$ and the moment at base $p$. The sum of failure
probabilities is at most
\[
 \sum_{s\ge1} n^s\exp(16paLs)\,p^{-2^{10}aqs}=o(1/k)
\]
by $pL=o(q)$ and \eqref{eq:buffer-range}.
\end{proof}

\subsection{Local accounts and lists of contacts}\label{sec:contact-lists}

We will compare actual contacts with numbers of options that
could have made them. This estimate is used twice for ties
and again for two leaves at a common center. We must be able
to choose the sets in the comparison after observing the history.

\paragraph{Local accounts.}
At a specified vertex and type of draw keep a list of names in
order of first appearance. The list contains every name that can
be offered, including rejected options. Append before drawing,
breaking ties in a fixed order. Suppose the list fits in $N$
positions and put $G=\lceil\log_2(2N)\rceil$. Give each subset $I$
of positions an account of weight $R_I=(2N)^{-|I|}$ at the start.
At the current draw let $z_I(d)$ be the indicator that an offered
set for $d$ contains a name at a marked position and let $u_I$
be its average over the initial options. Require
\begin{equation}\label{eq:local-filter}
 \sum_I z_I(d)\frac{R_I}{1+8u_I}
 \le 8\sum_I u_I\frac{R_I}{1+8u_I}.
\end{equation}
At most one eighth of the options fail by averaging. Multiply each
account by $(1+z_I(d_*))/(1+8u_I)$ for the chosen color $d_*$.
This keeps the sum of weights nonincreasing and initially below
two. Consequently for every subset of $s$ positions,
\begin{equation}\label{eq:local-count}
 Z\log 2\le\log2+s\log(2N)+16 U ,
\end{equation}
where $Z$ counts hits on that subset and $U$ sums numbers of hitting
initial options divided by $P$. The initial lists have size at
least $P/2$. The bound holds retrospectively because a name
already has its position on its first offer. We can also use
just singleton accounts, or indicators defined by a different
predictable test at each marked position, with the same proof.

\paragraph{Sites and labels.}
For each application use a bipartite relation between sites and
labels, each drawn from a copy of the names. A draw may make up
to two tests. Each test has one fixed end, a physical endpoint,
and a set of possible partners for each initial option. The fixed
end can be the site or the label. The test in the chosen option
records all its pairs as contacts, available after this draw.
Use \eqref{eq:local-filter} at the fixed end separately for each
direction. We assume each fixed end has at most one test of the
given type and direction per draw.

For sets $\mathcal B$ of sites and $W$ of labels, a test succeeds
if it makes a contact in $\mathcal B\times W$. Count once per
test. Write $Z$ for the number of successes and $U$ for the sum
of the numbers of successful initial options divided by $P$.
Take $N\ge q^{10}$ large enough for the local lists, each site's
list of distinct labels in actual contacts, and each label's list
of distinct possible sites. In the last two lists include both
directions. For example, if a label belongs to an offered set
at a site, this site is a possible partner of that label.

\begin{lemma}[Contact estimates]\label{lem:contact-tests}
For any specified integer $t\ge1$, except with probability
$o(1/k)$, at every prefix simultaneously for all $\mathcal B,W$,
\begin{equation}\label{eq:contact-test}
 Z\le c\left(U+(G+Y/t)|\mathcal B|+tG|W|\right)
\end{equation}
for an absolute constant $c$.
\end{lemma}
\begin{proof}
For any predictable choice of the two subsets at a draw let $z$
be the sum of success indicators and $u$ the sum of the fractions
with denominator $P$. The conditional mean of $z$ is at most
$8u$. Since $0\le z\le2$ and $2^{z/2}\le1+z/2$, successive
conditioning gives, for a fixed rule,
\begin{equation}\label{eq:contact-code}
 \Prb\left(\sum z>16\sum u+4b'\right)\le \exp(-b')
 \qquad(b'\ge0).
\end{equation}

\paragraph{Two rounds of naming.}
A description starts with $l\ge1$ specified sites. Give $s$
marks in total on their lists of actual contacts. Identify
a marked label after the draw first listing it. From then on
keep its list of possible sites, appending before each draw.
Give $u'$ marks in total on these second lists and use each
marked site from the very draw listing it. Test the sets
identified by these two steps, ignoring repetitions. This
procedure works even when a site appears as a possible partner
at a draw with a fixed label.

There are at most $n^l 2^{l+2s+u'}N^{s+u'}$ descriptions,
by distributing marks among the lists in fixed order. Use
\eqref{eq:contact-code} with $b'=4lY+8(l+s+u')G$ and sum.
Except with probability $o(1/k)$ every description has count
at most
\begin{equation}\label{eq:contact-coded}
              16 U_{\rm code}+O(lY+(l+s+u')G).
\end{equation}
Here $U_{\rm code}$ uses the predictable subsets. The estimate
also holds if the code applies an additional fixed predictable
restriction to its tests, using the restricted fractions.

\paragraph{Early contacts.}
Fix the completed history and sets. For each label of $W$
record in order its distinct actual site partners in $\mathcal B$.
A label is full when it already has $t$ such partners, measured
before a draw. For each success choose one witnessing pair.
If the label is not full and the pair is new, charge the test to
the label, at cost at most $2t|W|$ in total. A repeated pair with
a nonfull label is one of its first $t$ partners. Mark those
pairs on the local lists of their fixed ends, in each direction
used. There are at most $2t|W|$ marks. Applying
\eqref{eq:local-count} costs $O(U+|\mathcal B|+tG|W|)$,
since the marked fractions are bounded by the corresponding
fractions for the full sets.

\paragraph{Full labels.}
Sample each site of $\mathcal B$ independently with probability
$1/t$ as an initial site. For each label of $W$ with a sampled
site among its first $t$ partners, mark it on one such site's
list. Mark each site of $\mathcal B$ on its first available second
list. This uses at most $|W|$ and $|\mathcal B|$ marks respectively,
and $U_{\rm code}\le U$. An empty sample costs zero. A full
witness is identified before the draw with probability at least
$1-1/\mathrm e$, and then its site is identified in time as
well. Take expectations on the fixed history in
\eqref{eq:contact-coded}, using $\Exp l=|\mathcal B|/t$.
This proves \eqref{eq:contact-test}.
\end{proof}

\paragraph{Sampling at one scale.}
We give a common conversion to weights for later use.
On a completed history take arbitrary nonnegative weights
$w_v$ on labels, unrelated to the rank weights, and write
$w(S)=\sum_{v\in S}w_v$, $W_*=\sum_v w_v$.
For sets of size at most $F_0$, at each dyadic scale $r>0$ put
\[
 f_r(w)=\min(w,r)\ind_{\{w\ge r/(F_0 q^{10})\}},\qquad
 W_r=\sum_v f_r(w_v).
\]
Sample each label independently with probability
$1-\exp(-f_r(w_v)/r)$ for the set $W$. The expected size of $W$
is at most $W_r/r$. For $|S|\le F_0$ the transformed mass is
at least $\min(r,w(S))-r/q^{10}$, since a top truncation gives
$r$ and otherwise the subtracted terms cost at most $r/q^{10}$.
Thus
\begin{equation}\label{eq:buffer-sample}
 \frac12\min(1,w(S)/r)-\frac{1}{2q^{10}}
 \le \Prb(S\cap W\ne\varnothing)\le\min(1,w(S)/r).
\end{equation}
Summing over all dyadic scales gives
\begin{equation}\label{eq:buffer-scales}
 \sum_r W_r\le (4+\log_2(F_0 q^{10})) W_* .
\end{equation}
For each weight the scales below it give a geometric sum and
at most $1+\log_2(F_0 q^{10})$ larger scales contribute.

\subsection{Transfers on tied edges}\label{sec:tied-transfers}

An edge tied in a fine block presents a choice the adversary
can influence even after seeing its color. We let one endpoint
claim the tree on leaving a larger block, then delay the actual
transfer until enough other claims are available for comparison.

\paragraph{Coarse blocks and live members.}
Group $m=q/p^2$ fine blocks into a coarse block. There are
$Q=Lp^2$ coarse blocks. Put $h=p^{40}$. Initially each vertex
is live in every tie color and represents its singleton tree.
The depth of a live vertex in a color is its number of losses
there. Retire it permanently in this color at depth $h$.
The early retirement rule below can also remove live members.
Every physical edge stays in place, including those of retired
vertices. Except while waiting, a tree has one live representative.

A tie option requires that each endpoint represent its tree in
that color. Store both old live parts for every initial option.
For $e=xy$ in option $d$, write $A_{e,y}^1(d)$ for the old
live part opposite $y$ and $A_{e,y}^2(d)$ for its members of
depth at least one. Use the symmetric definitions at $x$.
Apply \eqref{eq:local-filter} at both endpoints for each of
these two types, with the endpoint as site and opposite members
as labels. At most half the options are lost. The sizes of the
lists are specified below.

\paragraph{Early retirement.}
Call a member at depth at least two deep. When $a\le q^{3/2}$,
let $c_v$ count the early retirements of $v$ over all tie colors,
initially zero. For each option sum $p^{c_v}$ over deep members
on each side and use the smaller sum as its price. Draw uniformly
from the cheaper half of the locally retained options, rounding
up. Retire all deep members of the cheaper side in the chosen
color and increment their $c_v$. When $a>q^{3/2}$ draw uniformly
after the local tests and make no early retirements, setting
$c_v=0$. Either rule gives probability at most $8/P$ per option.
Assign the color and make the tree pending with no representative.
A serving representative has depth zero since a loser never
regains the role. Thus early retirement never removes an endpoint.

\paragraph{Waiting lists.}
When $y$ is first to leave the common coarse block of a pending
tie $xy$, put that tie on $y$'s list. Use the order of unit rank
steps, including a departure to rank $w$. After the additions,
while the list exceeds $K$ release a cheapest tie. On a release
$y$ represents the merged tree. Every live member of the other
old side incurs a loss, increasing its depth by one. If it already
had depth at least one, it also gets one score. The score counts
even when this loss ends liveness. There is no further merger
or change to the live parts of a pending or listed tree before
release. Lists can remain nonempty at the end of the stage.

Let $s_v$ be cumulative scores, initially zero, and put
\begin{equation}\label{eq:buffer-price}
 H=\lceil A ah/q\rceil,\qquad R_v=p^{\lfloor s_v/H\rfloor},
 \qquad V=\sum_v R_v .
\end{equation}
Here $A$ is a sufficiently large absolute integer fixed before
$C$. The price of a release is the sum of current $R_v$ over
the members that would score. Use the updated prices for each
new decision. A released copy has $K$ other witnesses on its
list costing at least as much. After each draw and release
stop if $V>2M$ or $\sum_v p^{c_v}>2M$. Request that a vertex
advance when it has at least $P/16$ retired colors.

\paragraph{Availability.}
A live vertex that lost its role or is still waiting for the
opposite endpoint to release a listed tie has a physical copy
on which the other endpoint left the coarse block first. There
are at most $BQ$ such copies per vertex, over the entire stage.
Its own waiting list costs at most $K$. On a pending tie it must
be one of the original representatives to lose availability
from that tie itself. There are at most $Bpm$ tied insertions
at the vertex in its current coarse block. Since $BQ=64aLp^2$
and $Bpm=64a q/p$, adding retirements and vetoes gives fewer
than $P/4$ exclusions per endpoint. This count uses the thresholds
before any first stop.

\begin{lemma}\label{lem:live-history}
A live member has at most $h+1$ successive representatives in
one tie color. At most $P$ losses per vertex carry no score.
The old live part of any offered tree has size at most
\[
 F_0=\begin{cases}
 q^{10},&a\le q^{3/2},\\
 q^{10h},&a>q^{3/2}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
A representative changes only on a loss, and only the first
loss of a member in a color is unscored. Each release gives
the new representative in a strictly higher coarse block than
both old representatives had at the draw. Hence on any lineage
of a tree there are at most $Q$ released mergers.

With early retirement, at most one member has depth zero.
Follow the winning sides back to entry. At each merger the
losing side contributes at most one depth-zero member to become
a member of depth one. Thus at a draw at most $1+Q$ have depth
at most one. After early retirement at least one old side
contributes only such members. Trace the other side back
through at most $Q$ released mergers, choosing either when
both qualify. This bounds size by $1+(Q+1)^2\le q^{10}$,
even allowing a final unreleased merger.

Under the other rule a vertex can use a given color at most
once per coarse block. After a use it must leave that block
to win, or lose its role. The degree in that color is at most
$Q$. A live member is within $h$ physical edges of the current
representative at a draw, since each loss adds just one edge
to the route. The ball has size at most $(1+Q)^h\le q^{10h}$.
\end{proof}

\paragraph{The previous contact.}
At a draw where $x$ represents a tree in color $d$ we have,
for $i'=1,2$,
\begin{equation}\label{eq:contact-link}
\begin{aligned}
 &\text{if a live member }v\text{ has depth at least }i',
 \text{ then an earlier tie }f\\
 &\text{at }x\text{ in color }d\text{ had }v\in A_{f,x}^{i'}(d).
\end{aligned}
\end{equation}
Indeed the last loss of $v$ gave it the current representative
$x$, and at that earlier draw it had depth at least $i'-1$.
Any later win by $x$ preserves this witness.

For the two contact tests take
\[
 D_{\rm T}=Bp qL,\quad N=q^{10}+D_{\rm T}P F_0+2PhD_{\rm T},
 \quad G=\lceil\log_2(2N)\rceil,\qquad
 t_1=\lceil Y/a\rceil,\quad t_2=p^3.
\]
The physical tie degree is at most $D_{\rm T}$. A fixed label
can appear at sites of at most $2Ph$ representative and color
pairs while live. Thus all lists in Lemma~\ref{lem:contact-tests}
fit. Use its conclusion for both types, with $t=t_{i'}$,
always testing the old live parts before any early retirement.
The test does not ask whether a tie will ever be released.

\subsection{Using the previous contact}\label{sec:buffer-pay}

Fix a play satisfying Lemma~\ref{lem:contact-tests}, up to and
including any stopping edge or update. The next argument takes
place entirely on this play. Give the vertices arbitrary nonnegative
weights $w_v$, write $w(S)=\sum_{v\in S}w_v$ and let
$W_*=\sum_v w_v$. Here $w_v$ denotes a test weight as in
\eqref{eq:buffer-sample}. We can choose it using the entire prefix.

\paragraph{Parameter bounds.}
With $L_0=\log(2F_0)$, we use
\begin{equation}\label{eq:buffer-slack}
 \begin{aligned}
 a+Y/t_1+G&=O(a), & t_1 G L_0&=O(ah),\\
 a+Y/t_2+G&=o(a q/p), & t_2 G L_0&=O(ah/q).
 \end{aligned}
\end{equation}
For $q\ge C$, $G=O(L_0+\log(2a))$ with absolute constants.
When $q\le a\le q^{3/2}$ we have $G L_0=O((\log q)^2)$,
so $t_2 G L_0=O(p^3(\log q)^2)=o(h)$. For $a>q^{3/2}$
the larger bound $L_0=O(h\log q)$ suffices, since
\[
 \frac{q t_2 G L_0}{ah}
 =O\!\left(\frac{q p^3(h\log q+\log(2a))\log q}{a}\right)=o(1)
\]
by $h=p^{40}, q=p^{100}$ and monotonicity of $\log(2a)/a$.
This proves the last estimate in both ranges. The others follow
from $t_1\le1+qj$, $Y/t_1\le a$, $G=O(a)$ and
$Y\le\max\{q^2j/4,a\}$.

\paragraph{The two uses of the contact estimate.}
Mark the largest opposite masses in the chosen colors at each
site. At a later draw an option can be exceptional because its
color occurred on an earlier marked copy. The marking is used
only on the right side of \eqref{eq:contact-test}, where one can
charge even the whole probability of the exceptional options.

Write $c_1$ for the constant in \eqref{eq:contact-test}. Orient
the realized prefix offline with outdegrees at most $a$. Write
$d_e$ for the chosen color of tie $e$. Define
\[
 K_1=\lceil c_2a\rceil,\qquad
 K_2=\left\lceil c_2\left(a+Y/t_2+G+\frac{K_1D_{\rm T}}{P}\right)\right\rceil
\]
for a sufficiently large absolute $c_2$. In particular
\begin{equation}\label{eq:buffer-pay}
 K_2=o(a q/p),
\end{equation}
since $K_1D_{\rm T}/P=O(apL)$ and $L=p^{70}$.

\begin{lemma}[Discarding incidences in the analysis]\label{lem:contact-trim}
For type $\tau\in\{1,2\}$ mark at each site up to $K_\tau$ of the
largest masses $w(A_{e,y}^\tau(d_e))$, marking all incidences if
there are fewer than $K_\tau$. Write $\mathcal M_\tau$ for the total mass
unmarked at type $\tau$. Then
\[
 \mathcal M_1\le c_3 a h W_*,\qquad \mathcal M_2\le c_4(ah/q) W_*
\]
for absolute constants $c_3,c_4$.
\end{lemma}
\begin{proof}
For a given type, group the sites with positive remaining mass
by the least dyadic $r$ at least the largest remaining mass there.
Let $\mathcal B_r$ be this group and $\mathcal M_{\tau,r}$ its contribution
to $\mathcal M_\tau$. Every such site has $K_\tau$ marked masses at least $r/2$.
Apply \eqref{eq:contact-test} with $\mathcal B_r$ and the sample
at scale $r$. By \eqref{eq:buffer-sample},
\begin{equation}\label{eq:trim-lower}
 \Exp Z_\tau\ge \frac{\mathcal M_{\tau,r}}{2r}+
    \left(\frac{K_\tau}{4}-\frac{D_{\rm T}}{2q^{10}}\right)|\mathcal B_r|.
\end{equation}
In $U_\tau$ the copies whose physical tail is the tested endpoint
cost at most $a|\mathcal B_r|$.

For type two there is one more term. At an incidence $e=xy$
tested at $y$, call an option $d$ exceptional if $x$ had any
earlier tie of color $d$ marked at $x$ for type one. At most $K_1$
options per copy are exceptional. Their total cost is at most
$(K_1/P)D_{\rm T}|\mathcal B_r|$ by the degree bound.

Write $U^*_{\tau,r}$ for the remaining fractions. For either type
$D_{\rm T}/q^{10}=O(a)$, so $c_2$ can absorb all site terms, using
\eqref{eq:buffer-slack}. Multiply by $2r$ and sum to obtain
\begin{equation}\label{eq:trim-upper}
 \mathcal M_\tau\le 2c_1\sum_r r\Exp U^*_{\tau,r}+2c_1t_\tau G\sum_r W_r.
\end{equation}
Each site has only one scale. For $U^*_{1,r}$ use the upper
bound on the probability in \eqref{eq:buffer-sample}. The factor
$r$ cancels, and the remaining contribution of a member $v$ of
an offered opposite side is at most $w_v/P$. It is represented
by the physical tail in this color. There are at most $2Ph$ such
pairs for $v$ and each is used on at most $a$ copies. It follows
that $\sum_r r\Exp U^*_{1,r}\le 2ahW_*$. Equations
\eqref{eq:buffer-scales} and \eqref{eq:buffer-slack} now give
the first bound in the lemma.

For $U^*_{2,r}$ each contributing member $v$ has depth at least
one at the physical tail $x$. By \eqref{eq:contact-link}, some
earlier incidence $(f,x)$ of this color has $v$ in its opposite
live part. It was unmarked for type one since this option is
nonexceptional. For any one such incidence there are at most $a$
later copies with tail $x$, and the same color receives coefficient
$1/P$ on each. Thus
\[
 \sum_r r\Exp U^*_{2,r}\le \frac aP \mathcal M_1.
\]
Substitution in \eqref{eq:trim-upper} gives the second bound.
The proof used the marks only to estimate the fractions on the
realized play. It did not condition a draw on them.
\end{proof}

\subsection{Paying for the two prices}\label{sec:buffer-prices}

\begin{lemma}\label{lem:buffer-price}
On this play $\sum_v p^{c_v}<2M$ and $V<2M$, including a possible
last draw or release.
\end{lemma}
\begin{proof}
First take $a\le q^{3/2}$ and apply Lemma~\ref{lem:contact-trim}
with $w_v=p^{c_v^{\rm final}}$. At a tie draw with physical tail
$x$, remove from consideration the options whose color occurred
on a previous type-two mark at $x$. This
removes at most $K_2=o(P)$ options in the analysis. Among the at
least $P/4$ locally retained options, at least half have early
retirement price at least the chosen price. Hence at least $P/16$
of them have that property and also survive the removal. On any
one of these options, its deep members at $x$ have total final
weight at least the chosen price. This uses both the minimum
over sides in the definition of price and monotonicity of the
weights.

By \eqref{eq:contact-link} with $i^\prime=2$, every such deep member
has a previous type-two contact at $x$ in that color.
It was unmarked. The same orientation count as for
\eqref{eq:trim-upper} now gives
\[
 \frac{W_*-M}{p-1}=\sum_{\text{draws}}\text{chosen price}
 \le \frac{16a}{P} \mathcal M_2
 \le \frac{16 c_4 a^2 h}{P q} W_* .
\]
Indeed each earlier contact contributes to at most $a$ later
copies with this physical tail, and we averaged over at least
$P/16$ options. Since $pah/q^2\le p^{41}/\sqrt q=o(1)$,
$W_*<2M$. For $a>q^{3/2}$ there are no early retirements.

\paragraph{Transfer prices.}
Now take $w_v=R_v^{\rm final}/p$, so $W_*=V/p$. A group of $H$
successive scores at the same price is complete if it raised
the price. Let $Z_*$ be the total price of scores in complete
groups. For each vertex completing at least one group the last
complete group alone costs $H w_v$. A vertex with no complete
group has $w_v=1/p$. Thus
\begin{equation}\label{eq:buffer-drift}
 Z_*\ge H(V-M)/p .
\end{equation}

For each type-two site with a positive-price release, choose one
of its most expensive releases using the prices at release.
Assign the site to the least dyadic scale $r$ at least this
maximum. Let $\mathcal B_r$ be the sites assigned to $r$ and
$Z_r$ their contribution to $Z_*$. On any released copy the
scores belonging to complete groups have prices at most their
respective $w_v$ and their sum is at most $r$. They all belong
to the type-two opposite part. At the chosen most expensive
release, each of the $K$ other copies still on the list had
price at least $r/2$. Even if their vertices never complete
another group, their final weights sum to at least $r/(2p)$ on
each such copy. They too occur in the test, even if never released.

Apply \eqref{eq:contact-test} for type two with these sites and
the sample at scale $r$. A copy can be both a witness and a
released copy. Averaging the two lower bounds from
\eqref{eq:buffer-sample} avoids double counting and gives
\[
 \Exp Z_2\ge \frac{Z_r}{4r}+
   \left(\frac K{8p}-\frac{D_{\rm T}}{q^{10}}\right)|\mathcal B_r|.
\]
Repeat the estimate in \eqref{eq:trim-upper}, using type-one
marks for the new weights. All site costs fit, since
$K/(8p)\gg K_2$ by \eqref{eq:buffer-pay}. We get
\[
 Z_* \le 4c_1\frac aP \mathcal M_1+4c_1 t_2G\sum_r W_r
       \le c_5(ah/q) W_* .
\]
Choose an integer $A\ge 4c_5$ in \eqref{eq:buffer-price}.
The constants $c_i$ were independent of $A,C$ for $q\ge C$.
By \eqref{eq:buffer-drift}, $V-M\le V/4$.
\end{proof}

\begin{lemma}[Tied edges]\label{lem:stage-tie}
Except with probability $o(1/k)$ there is no price stop, the
tie rule requests at most $M2^{-w}$ advances, and ties contribute
$O(aL)|S|$ to \eqref{eq:stage-local}.
\end{lemma}
\begin{proof}
On the event of Lemma~\ref{lem:contact-tests} both price sums
are below $2M$ by Lemma~\ref{lem:buffer-price}. At most $P$ losses
at any vertex carry no score, so $v$ has at most
$c_v+(s_v+P)/h$ retired colors. An advance request therefore
requires $c_v\ge P/32$ or $s_v\ge hP/64$ for large $j$.
In the first case $p^{c_v}\ge p^{q^2}$, and in the second
$R_v\ge p^{q^2}$, since $H\le(A+1)ah/q$ and $C$ is sufficiently
large compared with $A$. There are at most
$4M p^{-q^2}\le M2^{-w}$ such vertices. This uses the number
of vertices at high prices even when $\log n$ greatly exceeds
$q^2j$.

For the sets $S$ of size $s\ge N_{i+1}$ we need a smaller
average. By concavity of the logarithm,
\[
 \sum_{v\in S}c_v\le s\log_p(2M/s),\qquad
 \sum_{v\in S}s_v\le Hs(1+\log_p(2M/s)).
\]
Here $\log_p(2M/s)\le1+qL/2$. Thus at most $O(aLs)$ incidences
on $S$ retire, since $P/h=CaL k/h=o(aL)$ for fixed $C$.

Count also every tie draw with live members of $S$ on both
old sides, before early retirement. The sum of conditional
probabilities is at most $16ah s$, by the offline tail count
of Lemma~\ref{lem:stage-immediate} using $2Ph$ pairs per name.
This gives $O(aLs)$ hits by \eqref{eq:stage-entropy}, since
$h=o(L/\sqrt p)$. In each color restrict $S$ to its members
still live at the end of the prefix. All hits on this restriction
were counted. Putting the removed incidences back adds at
most one per incidence to \eqref{eq:stage-density}. This proves
the lemma.
\end{proof}

\subsection{Stars and competing claims}\label{sec:leaf-claims}

It remains to handle different fine blocks in one large block.
Throughout Sections~\ref{sec:leaf-claims} and~\ref{sec:near-contacts}
we have $q\le a<qj$, so \eqref{eq:buffer-range} gives
$Y\le q^2j/4$. In this range simply electing one new
representative per band can leave a witness in a tree for which
it has never acted. We give the vertices that may still act a
particular structure inside the local forest.

\paragraph{Voters.}
Within a tree of a star color the voters form a star of actual
edges, initially a singleton. A voter can be its center or a
leaf. Erasing a vote is permanent in this local color. All other
members stay in the tree. Only the center of a star without
a pending claim can use the color. For this palette use
\emph{ordinary bands} of $q$ fine blocks, so there are $L$ such
bands. Write
\[
 R=p^{80},\qquad h_{\rm S}=Lp,\qquad H_{\rm S}=p^{10},\qquad
 E_*=P/p^5,\qquad D_0=BqL,\qquad D_{\rm S}=B qL p^p .
\]
Direct each edge from its lower endpoint $x$ to the higher one
$y$, and call it an issue by $x$. Each vertex issues at most
$B$ copies per fine block, hence at most $D_0$ in total.
At the last state of a vertex in a large block each incident
star edge inserted there contributes at least $p^{-p}$ times
its weight. Thus its incident star degree is at most $D_{\rm S}$.
Both bounds include a proposed insertion.

An initial option requires both endpoints to be centers that
can use this color. Impose also a history test at each endpoint.
At a vertex now in fine block $b'$ forbid any star color on an
incident copy that, in an earlier state with the vertex in a
block of $[b'-R,b']$, had its neighbor in the same or a higher
fine block. Include states just after insertions and individual
rank steps. There are at most $Bp$ such copies per block,
by inspecting the last state of the vertex there and using the
physical load. This excludes $Bp(R+1)=o(P)$ colors.
Use the local tests below and in Section~\ref{sec:near-contacts},
then draw uniformly among the retained options. There are at
most five tests of the form \eqref{eq:local-filter}, so every
initial option has probability at most $8/P$.

\paragraph{Issues and claims.}
On $x\to y$ erase the votes of the leaves at $x$. Make $x$
a leaf at $y$ and retain the voters at $y$. Each member of the
old $x$ tree records a loss by issue in this color.
A leaf therefore has its own earlier issue to the center.
When a leaf $x$ first enters an ordinary band strictly above
its center $y$, it claims the center's role. The first claim
at a star bars the whole star from mergers. Further leaves may
still claim, and a claim remains valid if the center catches up.

Give $x$ a waiting list of its claims. After the additions at a
unit rank step, while a list exceeds $K$ release a cheapest claim
there. The claimant wins, erasing the votes of the old center
and all the other leaves of this star. Cancel every claim on
this star and start a new star with just the winning voter.
The edge colors do not change. Use fixed orders throughout and
include the boundary at rank $w$.

Only a leaf erased by a \emph{different leaf's winning claim}
receives a score. With $c'_v$ such scores so far, use price
$R'_v=p^{\lfloor c'_v/H_{\rm S}\rfloor}$. The price of a claim
is the sum of the current prices of the other leaves in its star.
Update the prices after each release. Stop at $\sum_v R'_v>2M$.
Request an advance at $E_*$ scores, or at $E_*$ erasures of
a leaf vote by an issue. These are separate counts.
The price estimate below shows why we can afford to advance
these vertices.

\paragraph{Availability.}
First claims cost a center at most $BL$ colors, counting a
subsequent erasure of the center only here. Indeed a physical
neighbor crossed an ordinary band boundary before the center.
A leaf has at most $K$ claims waiting. Every remaining leaf
role either arose from an issue in its present ordinary band,
at most $Bq$ issues, or its center was already in or above
this band at the leaf's entry. In the latter case the issue
crossed the boundary at the leaf, giving at most $B$ more.
Otherwise the leaf would have claimed. A leaf can become center
again only in a strictly higher ordinary band than the band
of its issue. In particular a name issues the same color at
most once per ordinary band.
Add fewer than $2E_*$ erased leaf votes at a vertex still
receiving edges, the vetoes and the history test.
This is below $P/4$ per endpoint.

\paragraph{Meetings of leaves.}
Call the set of all leaves acquired during one tenure of
a center in a color a batch. A new tenure starts a new batch.
Each issue belongs to just one batch and a name occurs at most
once there. Its leaves stay together until the tenure ends.
Include unfinished batches. For sets $\mathcal B,W$ let
$Z(\mathcal B,W)$ count the batches containing distinct leaves
$x\in\mathcal B$ and $z\in W$. In this application the site
is $x$, the label is $z$ and both are lower endpoints of
their respective issues.

On an issue at a lower endpoint use two local accounts of
the form \eqref{eq:local-filter}, one for each order of the
two leaves. In the forward order the new issuer is the site
and the old leaves at the proposed center are the offered
labels. In the reverse order the new issuer is the label and
the old leaves are the offered sites. Here and below a local
account test includes the whole family of subsets.
Put
\[
 \begin{aligned}
 t&=p^3,\quad N=q^{10}+4P(1+D_{\rm S})^2,\quad
 G=\lceil\log_2(2N)\rceil,\\
 A_0&=a+Y/t+G+a D_0/P,\qquad A_1=t(G+a^2/P).
 \end{aligned}
\]
All lists in Section~\ref{sec:contact-lists} fit by two-edge
physical paths. Since $G=O(p\log q)$, $a<qj$ and $L=p^{70}$,
\begin{equation}\label{eq:star-slack}
 A_0+A_1=o(P/p),\qquad A_1\log(2D_{\rm S}q)=o(H_{\rm S}).
\end{equation}

\begin{lemma}[Rival claims]\label{lem:star-rivals}
Except with probability $o(1/k)$, simultaneously at all prefixes
for every $\mathcal B,W$,
\begin{align}
 Z(\mathcal B,W)&\le c(A_0|\mathcal B|+A_1|W|),\label{eq:star-rivals}\\
 \sum_T(|T\cap\mathcal B|-1)_+
  &\le c(A_0+A_1)|\mathcal B| ,\label{eq:star-multi}
\end{align}
where $T$ runs over batches and $c$ is absolute.
\end{lemma}
\begin{proof}
In the forward direction count all issues from $\mathcal B$
finding an earlier leaf in $W$. The fractions in
Lemma~\ref{lem:contact-tests} sum to at most
\begin{equation}\label{eq:star-forward}
 (a+aD_0/P)|\mathcal B|+(a^2/P)|W| .
\end{equation}
Orient the physical prefix offline. A later copy with tail
at its issuer costs at most one. Otherwise the tail is at
the center $y$. An earlier issue from $z\in W$ with tail $z$
supplies its color on at most $a$ later copies with tail $y$.
If the earlier issue also has tail $y$, at most $a$ options
on the later copy can use such an issue. Sum this last bound
over at most $D_0$ issues per site. This proves
\eqref{eq:star-forward}. Using the contact lemma gives the
required forward bound. With $W=\mathcal B$ this also proves
\eqref{eq:star-multi} since we counted every arrival after
the first from this set in each batch.

For the reverse direction we need just one count per batch.
Call a center crowded if it has received more than $2a$ issues
from $\mathcal B$ over the prefix. At most $2a|\mathcal B|$
such issues were received at crowded centers in total, since
at least half there have their offline tail at the issuer.
Thus these centers account for at most $2a|\mathcal B|$
batches.

For other centers use the proof of Lemma~\ref{lem:contact-tests}
with the following modifications. Select one reverse witness per
required batch. Fullness still uses all earlier meetings of leaves
in the two sets. In the test for a code count a reverse offer only
if the center has received at most $2a$ earlier issues from the
\emph{currently identified} sites. This condition is predictable
even if a site is first identified now. It retains every required
test at an uncrowded center. The sum of the code fractions in
this direction is at most
\[
 (aD_0/P)|\mathcal B|+(2a^2/P)|W|.
\]
Each earlier issue supplies its color on at most $a$ later
copies with tail at the center. Each later copy with tail at
the issuer in $W$ sees at most $2a$ such colors.

For a repeated pair with a nonfull label, mark at that issuer
its first $t$ site partners as in the local argument. There
is no cap in this account test. The contribution with tail at
the center is still at most $aD_0|\mathcal B|/P$. Each of the
at most $t$ marked sites has at most $a$ physical copies to
the center, giving at most $ta^2|W|/P$ for the remaining terms.
The new-pair count and the sampling of full labels are unchanged.
Combining the two directions proves \eqref{eq:star-rivals}.
\end{proof}

\begin{lemma}[Advances due to stars]\label{lem:star-prices}
Except with probability $o(1/k)$ there is no price stop and at
most $2M2^{-w}$ names are required to advance by the star rule.
\end{lemma}
\begin{proof}
At a completed prefix on the event of Lemma~\ref{lem:star-rivals}
take $V'=\sum_v R'_v$ and $w_v=R'_v/p$, so $W_*=V'/p$.
The total price $Z_*$ of scores in complete groups satisfies
$Z_*\ge H_{\rm S}(V'-M)/p$ as in \eqref{eq:buffer-drift}.

Assign each site with a positive-price release to the least
dyadic scale $r$ at least its largest release price. Write
$\mathcal B_r$ for these sites and $Z_r$ for their contribution
to $Z_*$. Each released batch contributes at most $r$ and at
most the final weight of the other leaves. Each is released
only once. At the most expensive release per site there were
$K$ other claims of price at least $r/2$. Each such claim
supplies a batch whose other leaves have final weight at least
$r/(2p)$. One batch can witness different sites. It can occur
at most $|T\cap\mathcal B_r|$ times, so by
\eqref{eq:star-multi} and \eqref{eq:star-slack} at least
$K|\mathcal B_r|/2$ distinct witnesses remain after removing
duplicates.

Apply \eqref{eq:buffer-sample} with $F_0=D_{\rm S}$ to the
other leaves of each claim, so the sampled label differs from
the claimant. At most $D_0$ claims are released per site.
Averaging the bounds from releases and distinct witnesses
to allow overlap gives
\[
 \Exp Z(\mathcal B_r,W)\ge
 \frac{Z_r}{4r}+
 \left(\frac{K}{16p}-\frac{D_0+K}{2q^{10}}\right)|\mathcal B_r|.
\]
The second term absorbs the site term of \eqref{eq:star-rivals}.
Multiply by $4r$, sum and apply \eqref{eq:buffer-scales}.
Thus
\[
 Z_*\le O(A_1\log(2D_{\rm S}q)) W_* = o(H_{\rm S})V'/p .
\]
This gives $V'<2M$. At most $2M p^{-\lfloor E_*/H_{\rm S}\rfloor}$
names can require advance for scores. This is at most $M2^{-w}$
since $E_*/H_{\rm S}\ge C p^{185}$ and $w=p^{170}j$.

For the other kind of erasure fix $v$. At an offer erasing its
leaf vote by an issue at $x$ in fine block $b'$, the history
test puts $v$ strictly below $b'$. Its earlier issue to $x$
therefore crosses the boundary into $b'$ from $v$. There are
at most $B$ such earlier copies per boundary, and each $x$
can make at most $B$ issues in this block. The sum of conditional
probabilities is at most $8B^2qL/P=O(aL)$. By
\eqref{eq:stage-moment} at base $p$ the chance of reaching
$E_*$ is at most $\exp(O(paL))p^{-E_*}\le 2^{-3w}$
for large $j$. The expected number of such names is at most
$M2^{-3w}$. Markov's inequality at $M2^{-w}$ finishes the
proof, also when this last threshold is less than one.
\end{proof}

\subsection{Hits through stars}\label{sec:near-contacts}

Here the fresh designations in Section~\ref{sec:stage-closure}
are essential. In this local forest every vertex started as
its own center. Until its vote is erased it is either the
physical endpoint of an offer or a leaf that issued directly
to the endpoint. We will deal separately with the few colors
in which the vote has been erased.

\paragraph{Shortening histories.}
For this analysis call a name live in a star color until its
$h_{\rm S}$th loss by issue in that color. This does not affect
the star rule. Every voter is live since a voting member
can lose by issue only when it issues itself or when the issue
erases its vote. It can issue the color at most $L$ times.
Count hits on live members just before each draw.

\begin{lemma}\label{lem:star-histories}
Except with probability $o(1/k)$, each name has at most
$2^{14}a qL$ losses by issue and at most $aL$ colors in which
it is no longer live. The number of distinct center and color
pairs offering its tree is at most $2PL$.
\end{lemma}
\begin{proof}
At draws in one color the center of a growing tree has
nondecreasing fine block, strictly increasing at each change
of name. A change by issue goes to a strictly higher fine
block. At a release the winning leaf is above the ordinary
band of the last serving center at its first claim, even
if the center subsequently moved while barred. There is
at most one such change into any one ordinary band.
In a given fine block at most $B$ copies could make the
serving center lose by issue.

For a fixed name and any prescribed set of $m'$ colors the
sum of conditional loss probabilities there is at most
$8BqL m'/P$. Take $m'=P$ and use the moment at base two.
This excludes the total loss stop over all $n$ names since
$aqL\gg Y$. For $m'=aL$ use base $\sqrt p$. If $m'$ colors
cease to be live there are $h_{\rm S}m'$ such losses in
some set of this size. The failure probability is at most
\[
 n\binom{P}{m'}\exp(8\sqrt p BqL m'/P)
       p^{-h_{\rm S}m'/2}=o(1/k).
\]
Indeed $h_{\rm S}=Lp$, $\log P=O(\log q)$ and
$aL^2p\gg Y$. We stop at a first excess for use in subsequent
estimates. Before any draw, count one initial center and
changes by claim in at most $L$ ordinary bands per color,
and all changes by issue. This gives at most $2PL$ pairs
for sufficiently large $C$.
\end{proof}

\paragraph{Two more kinds of accounts.}
A live name at an offer has distance at most $h_{\rm S}+L$
from the center in that color. A loss by issue and a release
of a claim each change the center by one physical edge, and
other operations do not lengthen the route. At a draw record
all pairs of live names on opposite sides of the chosen
merger as partners, usable after the draw. A prior partner
is specified by its position on the list of distinct actual
partners of a name, breaking ties in fixed order.

For these lists and the two tests below take
\[
 N_* = q^{10}+P(2+D_{\rm S})^{2(h_{\rm S}+L)+3},
 \qquad G_*=\lceil\log_2(2N_*)\rceil=O(Lp^2\log q).
\]
Indeed the partner lists fit by balls of radius
$2(h_{\rm S}+L)+1$ in the physical star graph. At each endpoint
use \eqref{eq:local-filter} on all live names in the opposite
initial options. Its list also fits, by the degree bound and
the size of a ball about the opposite center. This uses two
of the three remaining tests per draw.

The last test is at the lower issuer $v$ only. Use singleton
accounts indexed by positions on its list of prior partners.
For prior partner $u$, option $d$ scores in this test if $u$
is currently a physical leaf in color $d$ and its issue block
differs from $v$'s current fine block by at most $5R$. Use
zero for an unfilled position. This test is made before
drawing, with the update of \eqref{eq:local-filter}. These
rules complete the specification of the star palette.

\begin{lemma}[A pair of witnesses]\label{lem:star-pair}
Fix two distinct names $v,u$. After their first meeting
as live partners, sum over later offers where they are live
in opposite trees and neither is a physical endpoint. The
number of such options, summed over draws and multiplied by
$8/P$, is $O(aL/p^4)$ up to the stops.
\end{lemma}
\begin{proof}
For a fixed color the chronological lists of centers serving
two live names have at most the sum of their lengths many
successive overlapping pairs. Each change advances at least
one list. Each list has length at most $h_{\rm S}+L+1$.
For any two specified centers there are at most $a$ physical
copies of that pair, and we are testing one specified color.

\paragraph{Erased votes.}
At most $2E_*+BL$ colors at $v$ can be offered after its vote
was erased. The two counters are below $E_*$ until an advance
request and there are at most $BL$ bars at $v$ as center.
After a request the vetoes exclude all further offers through
this name, even in a different vertex's tree. Apply the same
argument to $u$. Thus the contribution with either vote erased
is
\[
 O\big((a/P)(E_*+BL)(h_{\rm S}+L)\big)=O(aL/p^4).
\]

\paragraph{An older leaf.}
In all other cases both witnesses are physical leaves. Call
a leaf old if its center has advanced by more than $R$ fine
blocks since the leaf's issue. For each $v$ there are at
most $B qL/R$ distinct issues followed by an old offer.
Indeed let $b'$ be the center's block at that offer.
Throughout the preceding $R$ full blocks of the center the
copy was present and $v$ was strictly below the center in
block index, by the history test. Charge the corresponding
$R$ different boundary crossings at $v$. All issues together
have at most $BqL$ such crossings. For each old issue the
leaf's center stays fixed until the role ends. The opposite
live name has at most $h_{\rm S}+L+1$ center positions in
the color, even if it is not a leaf throughout. For either
order the resulting bound is
\[
 O\big((a/P)(B qL/R)(h_{\rm S}+L)\big)
   =O(aL\cdot Lp/R)=o(aL/p^4).
\]

\paragraph{Two recent leaves.}
When neither leaf is old, their issue blocks differ by at most
$5R$. Each issue had gap less than $p$ fine blocks, each
center moved by at most $R$, and the two centers are now
within $p$. If both issues already existed at the first live
meeting of $v,u$, there is at most one such pair of current
leaves per color at that time. A leaf role cannot disappear
and return without a new issue.

Otherwise consider the later issue, say by $v$. The earlier
leaf $u$ in that color was still present, so the last account
test at $v$ counted this coincidence. Each of at most $BqL$
issues by $u$ can specify its color on at most $B(10R+1)$
later issues by $v$ in the specified range of blocks. By
\eqref{eq:local-count} the number of coincidences after the
first meeting, in both orders together, is at most
\[
 O\big(G_*+ B^2 qL (10R+1)/P\big)=O(G_*+aLR).
\]
This is a deterministic account bound for each pair, including
a pair selected after play. Each coincidence prescribes the
two centers and the color of the later contact, so it permits
at most $a$ copies. Including the $P$ initial possibilities
gives
\[
 O\big((a/P)(P+G_*+aLR)\big)=o(aL/p^4)
\]
by $R=p^{80}$ and $q=p^{100}$. Adding the three cases proves
the bound.
\end{proof}

\begin{lemma}[Star palette]\label{lem:star-large}
Except with probability $o(1/k)$ the star palette contributes
$O(aL)|S|$ to \eqref{eq:stage-local}.
\end{lemma}
\begin{proof}
We first count live hits. For any $s$ specified positions,
the sum of their hit fractions, even with factor eight, is
at most $16aLs$. Indeed a physical tail in an offered color
represents one of the names, and Lemma~\ref{lem:star-histories}
provides at most $2PL$ center and color pairs per name.
This estimate holds also when the positions are identified
one at a time on the realized play.

Fix a set $S$ of size $s\ge N_{i+1}$. Make a simple graph
on $S$ by adding all new pairs of live partners after each
draw. Call a vertex full when it has $t=p$ distinct earlier
neighbors in this graph. We use the following estimates
simultaneously for all choices of $S$.

\paragraph{Two full witnesses.}
A description with $l\ge1$ seed positions in $[M]$ and $s'$
marks on their actual partner lists identifies a marked name
after it is listed. Count hits on the identified set, including
the seeds after their entry. With at most
$\binom{M}{l}2^{l+s'}N_*^{s'}$ descriptions, the moment
at base two gives a simultaneous bound
\begin{equation}\label{eq:star-full}
 O\left(l\log(\mathrm e M/l)+(l+s')G_*+aL(l+s')\right)
\end{equation}
except with probability $o(1/k)$. For example use
$4l\log(\mathrm e M/l)+8(l+s')G_*$ as the additional
exponent in the union bound.

On the fixed history sample members of $S$ independently with
probability $1/t$ as seeds. Mark each name on one sampled
partner's list if it has any such partner among its first $t$.
Every full witness is identified in time with probability
at least $1-1/\mathrm e$. A hit with a full member on each
side is therefore counted with probability at least
$1-2/\mathrm e$. There are at most $s$ marks. Use zero
for an empty sample. By concavity the first term of
\eqref{eq:star-full} has expectation at most
\[
 (s/t)\log(\mathrm e Mt/s)=O(s(w+\log t)/t)=O(aLs).
\]
The other terms also fit, proving the bound for these hits.

\paragraph{A witness with few partners.}
For every other hit choose a witnessing pair with a nonfull
end. Charge the first occurrence of each such pair to a nonfull
end. A vertex receives at most $t$ such charges, since a
merger contributes just one chosen pair. All remaining pairs are among
the first $t$ neighbors of one of their ends. If one witness
is a physical endpoint, mark the opposite name on that
endpoint's list of possible live partners in the local
account test. Include both directions of the first-neighbor
pairs, giving at most $2ts$ marks over $s$ local lists.
The fractions sum to $O(aLs)$ by the same physical tail
bound, counting the two directions separately. Hence these
hits cost $O(s+tsG_*+aLs)=O(aLs)$.

For the remaining hits specify the $s$ positions of $S$
and mark the first $t$ neighbors of each on its list of
actual partners. Starting after a mark appears, test whether
its pair is live on opposite sides in an option with neither
witness a physical endpoint. Count at most one success per
draw. This is predictable even for a description later chosen
to fit $S$. For fixed positions there are at most
$(1+N_*)^{ts}$ ways to specify these marks, with unfilled
slots allowed. Lemma~\ref{lem:star-pair} bounds the sum of
conditional probabilities by $O(ts aL/p^4)$. Since
$tG_*=O(Lp^3\log q)=o(aL)$, \eqref{eq:stage-entropy} and
the moment at $p^{1/4}$ give $O(aLs)$ such hits simultaneously.

Finally restrict $S$ in each color to members still live at
the prefix. All hits on these restrictions have been counted.
Putting back at most $aL$ incidences per name by
Lemma~\ref{lem:star-histories} completes the proof.
\end{proof}

\subsection{Completing a stage and learning the budgets}\label{sec:stage-end}

\begin{proof}[Proof of Lemma~\ref{lem:local-stage}]
Choose the absolute constants in the contact estimates first,
then $A$ as in Lemma~\ref{lem:buffer-price}. The constants in
the $O(aL)|S|$ bounds of Lemmas~\ref{lem:stage-immediate},
\ref{lem:stage-tie} and~\ref{lem:star-large} are uniform for
sufficiently large fixed $C$ and then sufficiently large $j$.
For example $Ck/h$ tends to zero, and $C$ in a list length
can be bounded by $q$. Choose $C_0$ to cover their sum,
then $D$ as in Section~\ref{sec:stage-closure}, and finally
$C$ sufficiently large compared with $D$ and $A$.
For $a\ge qj$ the star palette is unused.

The rank bound requests at most $2M2^{-w}$ advances, since
a name at the cap has weight $2^w$. Lemmas~\ref{lem:stage-tie}
and~\ref{lem:star-prices} give at most $M2^{-w}$ and
$2M2^{-w}$ further requests respectively, except with probability
$o(1/k)$. All option counts use the stated veto allowance.
At a putative first failure the tests preceding that draw
therefore still apply, and every probabilistic estimate
included the possible last draw. A union bound over the
constant number of estimates proves the lemma.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{thm:large-arb}]
For fixed ceilings put $Y=\lceil\log_2(4n)\rceil$. Choose
$q=2^{100j}$ least of this form at least $100\sqrt{Y/\log_2Y}$.
For large $Y$ we have $j\ge(\log_2Y)/300$ and $q=\Theta(f(n))$,
so $4Y\le q^2j$. Apply Lemma~\ref{lem:buffer-fixed} with
both the arboricity and multiplicity ceilings set to
$\max\{a,q\}$. This costs
$O(a f(n)+f(n)^2)$ colors. For bounded vertex counts a fresh
color per copy costs $O(a)$.

Before each edge take the least horizon $2^{4^i}$ covering the
names and the least dyadic ceiling $2^l$ covering the full
prefix arboricity including this edge. At this horizon put
\[
 G_i(l)=2^{l+i}/\sqrt{i+1}+4^i/(i+1).
\]
Round $G_i(l)$ up to a power of two. When the horizon or the
rounded budget changes, restart with fresh colors on this edge
using the largest dyadic ceiling fitting the budget. Use the
optimal finite strategy at those ceilings, so no asymptotic
cutoff or constant needs to be given. Geometric summation
of the rounded budgets bounds the cost at a horizon by
$O(G_i(l_{\rm final}))$. Both terms grow geometrically over
horizons. The least covering horizon increases the logarithm
of the vertex count by at most a factor four and the final
dyadic arboricity ceiling is below $2\alpha$. This proves the
upper bound without advice.
\end{proof}

\subsection{The effect of edge multiplicity}\label{sec:multiplicity}

When parallel copies are limited, the terminal palette in
Section~\ref{sec:stage-closure} lets us stop reducing the population
earlier. Recall that $f(x)=\sqrt{\log_2(2x)/\log_2\log_2(4x)}$,
which we use also for real $x\ge1$.

\begin{theorem}[Multiplicity]\label{thm:multiplicity-profile}
On a nonempty stream of arboricity $\alpha$ and maximum edge
multiplicity $\mu$, put $\rho=n\mu/\alpha$. A deterministic
algorithm with none of these parameters given uses
\[
                     O(\alpha f(\rho)+f(\rho)^2)
\]
colors against adaptive arrivals. For every feasible triple $(n,\alpha,\mu)$ with $\alpha\ge2$
and every randomized algorithm, some fixed stream with these
parameters forces expected competitive ratio $\Omega(f(\rho))$,
even given the triple and the edge count. As
$\rho\to\infty$ the lower bound is $(1-o(1))f(\rho)$ uniformly
for $\alpha\ge\sqrt{\log\rho/\log\log\rho}$.
\end{theorem}

Thus at $\alpha\ge f(\rho)$ the optimal competitive ratio is
$\Theta(f(\rho))$. In particular, on simple graphs at
$\alpha\ge f(n)$ the optimal order is $\Theta(f(n/\alpha))$. This is $\Theta(f(n))$ at
$\alpha=\lceil\sqrt{\log n}\rceil$ and $\Theta(1)$ at
$\alpha=\Theta(n)$. Taking $\mu=\alpha$ in the lower bound
gives Theorem~\ref{thm:large-arb} for unrestricted multigraphs.

\begin{proof}[Upper bound in Theorem~\ref{thm:multiplicity-profile}]
First use ceilings $n,a,\mu$ with $1\le\mu\le a\le n\mu$.
Put $s=n\mu/a$. We claim a bound $O(a f(s)+f(s)^2)$ for
these ceilings. If $a\le\sqrt n$, use the unrestricted bound
since $\sqrt n\le s\le n$. For $a>\sqrt n$ and $s$ large
choose $q$ as in the previous proof with
$Y'=\lceil\log_2(4s)\rceil$ replacing $Y$. Then $4Y'\le q^2 j$,
$q=\Theta(f(s))$ and $a\ge\max\{Y,q\}$ for large $n$.
Lemma~\ref{lem:buffer-fixed} applies. For bounded $s$ a greedy
matching assignment uses at most $2n\mu=O(a)$ colors.

We remove the advice with a second simulation. At time $t$,
including the incoming edge, let $n_t,\alpha_t,\mu_t$ refer to
the observed prefix and $A$ be the least dyadic ceiling on
$\alpha_t$. Let $u=2^{4^i}$ be the least such number with
$i\ge0$ and $u\ge n_t\mu_t/A$. Restart whenever $A$ or $i$
changes. At the first time $t$ of a phase use the ceilings
\[
         2u n_t,\qquad A,\qquad \min\{A,2u\mu_t\}
\]
for vertices, arboricity and multiplicity. Indeed
$n_t\mu_t\ge\alpha_t>A/2$. The product of the observed
vertex count and multiplicity stays at most $Au$ throughout
the phase. Each factor is nondecreasing, so neither grows by
more than $2u$. Also $\mu_t\le\alpha_t$ at every prefix.
The product of the vertex and multiplicity ceilings divided by
$A$ lies between one and $4u^3$. This gives a phase cost
$O(Af(u)+f(u)^2)$, using $f(4u^3)=O(f(u))$.

At a fixed $A$ the terms grow geometrically with $i$, hence
the cost is $O(Af(x_A)+f(x_A)^2)$ with
$x_A=\max\{1,n\mu/A\}$, by minimality of each horizon.
The function $f$ is nondecreasing on $[1,\infty)$ and
$f(2^r x)\le\sqrt{1+r}\,f(x)$ for integers $r\ge0$.
The former follows by differentiating $(y-1)/\log y$ at
$y=\log_2(4x)$, and the latter by comparing the logarithms.
Let $A_*$ be the final dyadic ceiling. At $A=A_*2^{-r}$
we have $x_A\le 2^r\rho$, so the first terms sum to at most
\[
 O\!\left(\alpha f(\rho)\sum_{r\ge0}2^{-r}\sqrt{1+r}\right)
 =O(\alpha f(\rho)).
\]
The second terms sum to $O((1+\log\alpha) f(n)^2)$.
For $\alpha>\sqrt n$ this is $O(\alpha)$, since
$\log n\le2\log\alpha$. For $\alpha\le\sqrt n$ the unrestricted
algorithm already suffices. Run both simulations and take the
cheaper proposal on each arrival (running the two policies on disjoint
palettes and committing each arrival to the cheaper cumulative count).
\end{proof}

\subsection{Replicating terminals in the lower bound}\label{sec:spoke-copies}

\begin{proof}[Lower bounds in Theorems~\ref{thm:multiplicity-profile}
and~\ref{thm:large-arb}]
We give each position of a star the same number $r$ of incident
copies, distributed among several vertices to limit multiplicity.
A color can now repeat even within one position. We count the
distinct colors seen in a sample of positions.

For bounded $\rho$ the offline optimum gives the claim. Suppose
$\rho$ is large. Choose $t=2$ for the order bound and
$t=\lceil\log\log\rho\rceil$ for the sharper bound in its
stated range. Set
\[
 r=\lfloor\alpha/t\rfloor,\qquad c=\lceil r/\mu\rceil,\qquad
 b=\lceil t\sqrt{\log\rho}\rceil,\qquad
 d=\left\lfloor\frac{\log(\rho/8)}{\log b}\right\rfloor .
\]
We have $r\ge1$ and $b\ge2t$ eventually.

\paragraph{Fixing both parameters.}
Start on a disjoint set of $2h$ vertices with
$h=\lceil\alpha/\mu\rceil$. The complete graph on these vertices
has $h$ edge-disjoint spanning paths. On the residues modulo
$2h$, for $i=0,\ldots,h-1$ use the order
\[
 i,\ i-1,\ i+1,\ i-2,\ i+2,\ \ldots,\ i-(h-1),\
 i+(h-1),\ i-h .
\]
Equivalently, after $i$ take $i-j,i+j$ in sequence for
$1\le j<h$, then $i-h$. Consecutive sums are $2i-1$ or $2i$
modulo $2h$, disjoint possibilities for different $i$.
Present $\alpha$ paths with repetition, taking $\mu$ copies
of the first and at most $\mu$ of each other path. They are
$\alpha$ forests and have $\alpha(2h-1)$ edges, so they force
arboricity exactly $\alpha$ and maximum multiplicity $\mu$.

\paragraph{The stars.}
Use the coordinate construction of Section~\ref{sec:lower}
with $t$ retained coordinate values in each phase. Replace each
word by $c$ terminal vertices, called its copies. On each line
present $tc$ fresh centers. Each center has $r$ edges to the
copies at each of the $b$ positions. Number the copies modulo
$c$. Center $\ell$, for $0\le\ell<tc$, uses copies
$\ell,\ell+1,\ldots,\ell+r-1$ modulo $c$ at every position.
Thus no multiplicity exceeds $\lceil r/c\rceil\le\mu$.
For each of the $r$ offsets, exactly $t$ of the center indices
use any given terminal copy. Each copy therefore receives
exactly $tr$ edges on its line.
All copies at a retained position survive together.

As before, delete discarded terminals, then the centers, in
phase order. A discarded terminal has $tr$ remaining incident
edges. A center also has $tr$, since $t$ positions survive.
This gives $tr\le\alpha$ forests by distinct colors on edges
to later vertices. The star part uses
\[
 c b^d\left(1+\sum_{j=1}^d(t/b)^j\right)\le 2c b^d
\]
vertices. Since $c\le (1+1/t)\alpha/\mu$ and
$2h\le4\alpha/\mu$, the total number is at most
$2c(\rho/8)+4\alpha/\mu\le n$ for $\rho\ge8$.
Pad with isolates. The edge count is fixed in advance.
The order through phase $j$ does not reveal that phase's
retained values.

\paragraph{Repeats.}
Put $M=ct^d$ for the number of final terminals. There are
$tc\cdot t^{d-1}=M$ relevant centers per phase. Write $C_j$
for the cost through phase $j$ and $K$ for the final expected
cost. At a relevant center condition as in Section~\ref{sec:lower}.
The number of repeats among its retained edges is $tr$ minus
the number of colors in the union of the $t$ sampled positions.
At each of the $b$ positions, enlarge the set of colors to have
exactly $r$ distinct names among the $C_j$ names. This is
possible since the initial paths give $C_j\ge\alpha$. It can
only increase the union for every sample, so the resulting
repeat count is a lower bound on the actual count.

Let $m_z$ count the positions containing color $z$ after
enlargement. Then $\sum_z m_z=br$. In a uniform ordering of the
sample count at position $i+1$ the colors already present at an
earlier position. As in Lemma~\ref{lem:repeats}, for $1\le i<t$
their conditional expected number is at least
\[
 \frac{i}{b}\sum_{z=1}^{C_j}
 \frac{m_z(m_z-1)}{b-1+i(m_z-1)}
 \ \ge\ r g_i(C_j/r).
\]
The first inequality considers each color separately and the
second uses convexity at mean $br/C_j$. Jensen's inequality
and monotonicity give unconditional lower bound $r g_i(K/r)$.

For each color, contract one actual retained edge at each
relevant center that has any retained edge of that color.
No two final terminals are identified and every other retained
edge of that color becomes a virtual edge. These edges form a
forest. Thus each color contributes at most $M-1$ repeats.
With $Q=K/r$ this gives
\[
               Q(1-1/M)\ge d\sum_{i=1}^{t-1}g_i(Q).
\]
This is the inequality preceding \eqref{eq:manylower}.
Here $d\sim 2\log\rho/\log\log\rho$, so the same calculation
gives
\[
 K\ge (1-o(1))rt\sqrt{1-1/t}\,f(\rho).
\]
For $t=2$ we have $rt\ge2\alpha/3$. In the sharper range
$rt>\alpha-t$ and $t=o(\alpha)$ uniformly. Averaging gives
a fixed stream of the claimed expected cost. With $\mu=1$ this
construction is simple. With $\mu=\alpha$ each position uses
only one terminal and all $r$ edges are parallel.
Lemma~\ref{lem:game} gives the corresponding pathwise adaptive
lower bounds as well.
\end{proof}

\section{Auxiliary delayed-leaf, calendar, and stage-shadow tools}
\label{sec:adv-bridge-helpers}

This section gathers the auxiliary lemmas invoked exclusively by the
subpower-arboricity degree reductions of
Sections~\ref{sec:adv-spaced-subdiv}--\ref{sec:adv-subpower}, keeping the
shared toolkit of Part~II independent of Section~\ref{sec:large-arb} and the
spaced-visit recursion. Throughout, we retain the standing
parameters~\eqref{eq:adv-params} and the stage-closure notation of
Section~\ref{sec:stage-closure}.

\subsection{Delayed leaf references and large-component replay}
\label{sec:adv-delayed-leaves}

When certification is unavailable or $\Delta\le 2^{O(g)}$ is large, writing $A_b$ for batch $b$'s issuers and $Z_{\mathrm{leaf}}(S) := \sum_b (|A_b \cap S| - 1)_+$, we bound $Z_{\mathrm{leaf}}(S)$ on sets $|S|\le X^4$ via a growing bounded-degree marked graph and local accounts (Section~\ref{sec:contact-lists}) in the following common star model on $\le n$ names ($X=\lceil\log_2(4n)\rceil$, $J=\lceil\log_2(2X)\rceil$):
(i)~directed issues $x\to y$ have arboricity $\le a$, $\le D_0$ issues per vertex, and physical degree $\le\Delta$ with $\log_2(2+\Delta)=O(g)$, $g=\Omega(J)$, and $a,D_0\le X^{O(1)}$;
(ii)~initial menus have size $\ge p\ge 1$, batches have distinct issuers, and each earlier spoke occurs in $\le 1$ option; and
(iii)~a \emph{selected collection} $\mathcal{P}$ on $S$ ($s=|S|\le X^4$) consists of pairs $(x,z)$ of distinct $x,z\in S$ ($x$ current issuer, $z$ earlier issuer in the chosen batch), $\le 1$ pair per draw and each physical issue used $\le 1$ time as earlier spoke (e.g., consecutive batch members give size $Z_{\mathrm{leaf}}(S)$). Constants depend only on the exponents in $a,D_0\le X^{O(1)}$ and $\log_2(2+\Delta)=O(g)$.

\begin{lemma}[Marked graph, median cut, and earlier-reference filter]
\label{lem:adv-marked-graph}
In the common star model above, fix an integer radius bound
$R_{\max}\ge 1$ with $R_{\max}=O(J)$ and an integer account multiplier
$m'\ge 2$. There exist a growing undirected marked graph $K$ (defined
online after each color draw, independently of colors) and a
deterministic online filter deleting at most one eighth of each
initial menu such that along every surviving history and at every
prefix:
\begin{enumerate}
  \item \emph{(Marked graph and hereditary pending bound.)} $K$ has
    maximum degree $\Delta(K)=O(a X D_0)=X^{O(1)}$. For any selected
    collection $\mathcal{P}$ on $S$ ($s=|S|\le X^4$), let a pair
    $e=(x,z)\in\mathcal{P}$ be \emph{revealed} to the growing analysis
    graph $H\subseteq K$ on $S$ at the first completed state (at or
    after its draw) at which both of its physical copies are marked,
    and call an already drawn but unrevealed pair \emph{pending}. Then
    at every completed state and for every $U\subseteq S$, at most
    $8a|U|$ pending pairs have both endpoints in $U$; in particular,
    at most $8a s$ pairs in $\mathcal{P}$ remain unrevealed at the
    prefix.
  \item \emph{(Reference charging.)} Suppose that on the fixed prefix
    each pair $e=(x,z)$ in some subcollection
    $\mathcal{P}_{\mathrm{kept}}\subseteq\mathcal{P}$ of revealed
    pairs is assigned a reference $r=r(e)\in S$ and a radius
    $\rho_r\in\{1,\dots,R_{\max}\}$ (depending only on $r$) such that
    immediately after revelation of $e$, $r$ lies in the closed
    radius-$\rho_r$ balls of both $x$ and $z$ in $H$. For each $r\in S$,
    let $X_r$ and $Z_r$ be the sets of later and earlier issuers of
    pairs in $\mathcal{P}_{\mathrm{kept}}$ assigned reference $r$, and
    set $S_r:=X_r\cup Z_r$. Then
    \begin{equation}\label{eq:adv-ref-charge}
      |\mathcal{P}_{\mathrm{kept}}|
      \le O(a J^2)\sum_{r\in S}|S_r|
        + O\!\left(\frac{g + J^2 + m' a D_0/p}{\log m'}\right)
          \sum_{r\in S}|X_r|.
    \end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
\textbf{Online marking and $K$.}
Assign each issuer an integer level $\ell(x)\ge0$ (initially $0$). At each center $y$ and level $i\ge0$, permanently mark the first $8a$ incident physical issues whose issuers reach level $\ge i$ (reconsidering old issues upon level increases). After each draw, repeatedly increment the level of any issuer holding $>4a$ unmarked issues until every issuer has $\le4a$ unmarked issues. Letting $S_i$ be issuers reaching level $i$ and $Y_i$ be centers with $\ge8a$ issues from $S_i$, arboricity gives $8a|Y_i|\le a(|S_i|+|Y_i|)\implies|Y_i|\le|S_i|/7$, and $4a|S_{i+1}|\le a(|S_{i+1}|+|Y_i|)\implies|S_{i+1}|\le|Y_i|/3\le|S_i|/21$. Hence at most $1+\lfloor \log_{21} n \rfloor=O(X)$ levels occur, each center marks $O(aX)$ issues, and joining distinct issuers sharing a center via two marked issues yields a growing graph $K$ with $\Delta(K)=O(aXD_0)=X^{O(1)}$. At any completed state, every pending pair inside $U\subseteq S$ uses an unmarked issue at some vertex of $U$; with $\le4a$ unmarked issues per vertex and $\le2$ selected pairs per issue, at most $8a|U|$ pending pairs lie inside $U$, proving~(1).

\paragraph{The deterministic earlier-reference filter.}
For each possible reference $r$, maintain its closed radius-$R_{\max}$ ball $C_r$ in $K$, the set $\mathcal{Y}_r$ of centers receiving an issue from $C_r$ (including the current proposed copy $x\to y$ before testing), and $E_r:=C_r\cup\{z : z \text{ has }\ge2a \text{ issues to } \mathcal{Y}_r\}$. Since $|\mathcal{Y}_r|\le D_0|C_r|$, arboricity on $(E_r\setminus C_r)\cup\mathcal{Y}_r$ gives $|E_r\setminus C_r|\le D_0|C_r|$, so $|E_r|\le(1+D_0)(1+\Delta(K))^{R_{\max}}$ and $\log_2(2+|E_r|)=O(JR_{\max})=O(J^2)$.

For each $r$, maintain integer scores $\sigma_r(z)$ (initially $0$) on $E_r$, calling an earlier spoke $z\to y$ \emph{eligible} for $r$ once $z\in E_r$. Before a draw $x\to y$, list at $y$ the $8a$ eligible earlier spokes of largest pre-draw scores $\sigma_r(z)$ (fixed ties), calling the rest \emph{unlisted}. After choosing a color, increment $\sigma_r(z)$ by $1$ and mark charged for $r$ every unlisted, uncharged eligible earlier spoke in the chosen batch. By the exact same $1/21$-contraction as above (starting from $|U_0|\le|E_r|$ with $U_i:=\{z\in E_r : \sigma_r(z)\ge4ai\}$),
\begin{equation}\label{eq:adv-unlisted-score}
  \sigma_r(z) \le 4a\bigl(1 + \log_{21}(2+|E_r|)\bigr) = O(a J^2).
\end{equation}

At each issuer $x$, maintain a list of all references $r$ whose list at the proposed center $y$ is nonempty on some draw of $x$. Any such $r$ is reached from $x$ by $x\to y$, an eligible spoke $z\to y$, at most two physical copies from $z$ to $C_r$ via $\mathcal{Y}_r$, and a path of length $\le R_{\max}$ in $K$, so the total list size satisfies $N_x\le\Delta^2(1+\Delta^2)(1+\Delta(K))^{R_{\max}}=2^{O(g+J^2)}$. Give each $r$ on $x$'s list a local account weight $W_{x,r}$ (initialized to $1$, as in Section~\ref{sec:contact-lists}). On draw $x\to y$, let $I_r(c)\in\{0,1\}$ indicate that option $c$'s batch contains a listed spoke for $(r,y)$, with initial-menu average $u_r\le8a/p$. Restrict the menu to options $c$ satisfying
\[
  \sum_r W_{x,r}\frac{1+(m'-1)I_r(c)}{1+8(m'-1)u_r} \le \sum_r W_{x,r},
\]
which by averaging deletes strictly fewer than $1/8$ of the initial menu; upon choosing a surviving $c_*$, update $W_{x,r}$ by the corresponding factor. Then $W_{x,r}\le\sum_{r'} W_{x,r'}\le N_x$ at every prefix. Letting $Z_{x,r}$ count draws with $I_r(c_*)=1$, using $1+8(m'-1)u_r\le\exp(64a(m'-1)/p)$ across $\le D_0$ draws gives $N_x\ge(m')^{Z_{x,r}} \exp(-64a(m'-1)D_0/p)$, whence
\begin{equation}\label{eq:adv-listed-score}
  Z_{x,r}
  \le \frac{\log N_x + 64a(m'-1)D_0/p}{\log m'}
  = O\!\left(\frac{g + J^2 + m' a D_0/p}{\log m'}\right).
\end{equation}

\paragraph{Charging $\mathcal{P}_{\mathrm{kept}}$.}
Fix $r\in S$ with radius $\rho_r\le R_{\max}$, and for $v\in S_r$ let $t_v$ be the first completed state where $r$ enters the radius-$\rho_r$ ball of $v$ in $H$. Every $e=(x,z)\in\mathcal{P}_{\mathrm{kept}}$ assigned $r$ has $t_x,t_z\le t_{\mathrm{rev}}$ and falls into one of four cases:
\begin{enumerate}
  \item \emph{Late entry ($t_x,t_z\ge t_{\mathrm{draw}}$):} at most $|S_r|$ pairs have $\min\{t_x,t_z\}=t_{\mathrm{draw}}$ (at most one selected pair per draw). For pairs with $t_{\mathrm{draw}}<\min\{t_x,t_z\}$, order $S_r$ by nondecreasing $t_v$ and recursively bisect into halves $A,B$; every pair crossing the split has $t_{\mathrm{draw}}\le t_*-1<t_{\mathrm{rev}}$ at $t_*:=\max_{v\in A} t_v$ and is thus pending inside $S_r$ at completed state $t_*-1$. By~(1), each bisection level contributes $\le8a|S_r|$ across $\le\lceil\log_2|S_r|\rceil\le4J$ levels, totaling $O(aJ)|S_r|$.
  \item \emph{External earlier issuer ($z \notin E_r$ before draw):} since $t_x<t_{\mathrm{draw}}$ or $t_z<t_{\mathrm{draw}}$, we must have $x\in C_r$ before the draw, so $y\in\mathcal{Y}_r$. Since $z$ permanently enters $E_r$ after $2a$ issues to $\mathcal{Y}_r$, this costs $\le2a|Z_r|$.
  \item \emph{Unlisted eligible earlier issuer ($z\in E_r$, spoke unlisted):} by single use and~\eqref{eq:adv-unlisted-score}, this costs $O(aJ^2)|Z_r|$.
  \item \emph{Listed eligible earlier issuer ($z\in E_r$, spoke listed):} then $r$ is on $x$'s list with $I_r(c_*)=1$, costing $O((g+J^2+m' a D_0/p)/\log m')|X_r|$ by~\eqref{eq:adv-listed-score}.
\end{enumerate}
Summing Cases~1--4 over $r\in S$ proves~\eqref{eq:adv-ref-charge}.
\end{proof}

We now derive the three delayed leaf-reference bounds by choosing
different retrospective random reference schemes on a fixed completed
history. In every case the randomness is purely analytical; the online
filter itself is deterministic.

\begin{lemma}[Basic delayed leaf-reference bound]
\label{lem:adv-leaf-basic}
In the common star model of Lemma~\ref{lem:adv-marked-graph}, the
deterministic online filter with $R_{\max}=64J$ and multiplier $m'=2$
deletes at most one eighth of each initial menu and guarantees on
every surviving history, at every prefix, and for every selected
collection $\mathcal{P}$ on any $s\le X^4$ names that
\begin{equation}\label{eq:adv-leaf-basic}
  |\mathcal{P}|
  \le O\left(a J^3 + g J + \frac{a D_0 J}{p}\right)s.
\end{equation}
More generally, using any integer multiplier $m'\ge 2$ yields
$O\bigl(a J^3 + (g+J^2+m' a D_0/p)J/\log m'\bigr)s$; in particular,
when $D_0/p=O(1)$ and $g\ge a X^{1/100}$, taking
$m'=\lceil X^{1/1000}\rceil$ gives $|\mathcal{P}|\le O(g)s$.
\end{lemma}
\begin{proof}
Fix a surviving history, prefix, and selected collection $\mathcal{P}$ on $S$ ($s=|S|\le X^4$), with at most $8as$ unrevealed pairs by Lemma~\ref{lem:adv-marked-graph}(1). Let $L_j(v)$ be the closed radius-$j$ ball of $v$ in $H$. Sample a uniform permutation $\pi$ of $S$ and independently a uniform integer $i\in\{1,\dots,64J\}$, taking the $\pi$-first vertex of $L_i(v)$ as $v$'s reference.

Immediately after revelation of $e=(x,z)\in\mathcal{P}$, adjacency in $H$ gives $L_{i-1}(x)\subseteq L_i(x)\cap L_i(z)\subseteq L_i(x)\cup L_i(z)\subseteq L_{i+1}(x)$. Conditional on $i$, $x$ and $z$ disagree only if the $\pi$-minimum of $L_i(x)\cup L_i(z)$ falls outside $L_i(x)\cap L_i(z)$, which has probability at most $1-|L_{i-1}(x)|/|L_{i+1}(x)|\le\log(|L_{i+1}(x)|/|L_{i-1}(x)|)$. Averaging over $i\in\{1,\dots,64J\}$ telescopes to at most $\frac{2\log s}{64J}\le\frac{8\log X}{64\log_2(2X)}\le\frac{\log 2}{8}<\frac{1}{2}$, so $e$ is retained in $\mathcal{P}_{\mathrm{kept}}$ (both ends agree on a common reference $r$ with $\rho_r:=i$) with probability at least $1/2$.

For fixed $i$ and $v\in S$, the $j$th vertex entering the growing ball $L_i(v)$ becomes a new $\pi$-minimum with probability $1/j$, so $v$ uses at most $\sum_{j=1}^s 1/j\le1+\log s=O(J)$ distinct references in expectation, giving $\Exp[\sum_{r\in S}|S_r|]=O(J)s$. Applying Lemma~\ref{lem:adv-marked-graph}(2), taking expectations over $(\pi,i)$ using $\frac{1}{2}(\#\text{revealed})\le\Exp[|\mathcal{P}_{\mathrm{kept}}|]$, and adding $\le8as$ unrevealed pairs yields the general bound; specializing $m'=2$ and $m'=\lceil X^{1/1000}\rceil$ gives~\eqref{eq:adv-leaf-basic} and $O(g)s$.
\end{proof}

The next bound removes the factor $J$ on the later-issuer account by
choosing a single order on $S$ and keeping a constant number of
references per later issuer.

\begin{lemma}[Single-order asymmetric delayed leaf bound]
\label{lem:adv-leaf-asym}
In the common star model of Lemma~\ref{lem:adv-marked-graph}, put
$m:=\lceil X^{1/1000}\rceil$ and $R:=5000$. For any integer multiplier
$m'\ge 2$, the deterministic online filter of
Lemma~\ref{lem:adv-marked-graph} with $R_{\max}=2R=10000$ and
multiplier $m'$ deletes at most one eighth of each initial menu and
guarantees on every surviving history, at every prefix, and for every
selected collection $\mathcal{P}$ on any $s\le X^4$ names that
\begin{equation}\label{eq:adv-leaf-asym-gen}
  |\mathcal{P}|
  \le O\!\left(a m^2 J^3
        + \frac{g + J^2 + m' a D_0/p}{\log m'}\right)s.
\end{equation}
In particular, when $g\ge a X^{1/100}$ (so $a m^2 J^3=o(g/J)$),
\begin{equation}\label{eq:adv-leaf-asym}
  |\mathcal{P}| \le
  \begin{cases}
    O(g)s,   & \text{if } a D_0/p = O(g) \text{ (using } m'=2\text{)},\\[3pt]
    O(g/J)s, & \text{if } D_0/p = O(1)   \text{ (using } m'=m\text{)}.
  \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
Fix a surviving history, prefix, and $\mathcal{P}$ on $S$ ($s=|S|\le X^4<m^R$), and sample a uniform permutation $\pi$ of $S$. For each $v\in S$ and even radius $i\in\{0,2,\dots,2R-2\}$, partition the timeline into at most $R$ \emph{periods} by $\lfloor \log_m |L_i(v)| \rfloor$ ($R^2=O(1)$ periods per vertex).

At the revelation of $e=(x,z)\in\mathcal{P}$, since $\prod_{k=0}^{R-1} (|L_{2k+2}(x)|/|L_{2k}(x)|)=|L_{2R}(x)|\le s<m^R$, pick the least even $i\le2R-2$ with $|L_{i+2}(x)|\le m|L_i(x)|$. Let $B\subseteq L_i(x)$ be the snapshot of $L_i(x)$ starting the current period (so $|L_i(x)|\le m|B|$) and $r$ be the $\pi$-first vertex of $B$. Adjacency gives $B\subseteq L_i(x)\subseteq L_{i+1}(z)\subseteq L_{i+2}(x)$ and $|L_{i+2}(x)|\le m^2|B|$. Retain $e$ in $\mathcal{P}_{\mathrm{kept}}$ with reference $r$ and $\rho_r:=2R$ if $r$ lies among the first $l:=\lceil 4m^2 \rceil$ elements of $L_{i+1}(z)$ in $\pi$.

Since $B,L_{i+1}(z)$ are independent of $\pi$, the expected $1$-indexed rank of $r$ in $L_{i+1}(z)$ is $(|L_{i+1}(z)|+1)/(|B|+1)\le m^2$, so Markov's inequality gives retention probability $\ge3/4$. Each later issuer uses at most one reference per period, so $\sum_r |X_r|\le R^2 s=O(s)$ deterministically. For each earlier issuer $z$ and odd radius $2k+1\le2R-1$, the $j$th entry into $L_{2k+1}(z)$ is among its top $l$ elements in $\pi$ with probability $\le\min\{1,l/j\}$, summing over $j\le s$ and $R$ radii to $\Exp[\sum_r |Z_r|]\le R l(1+\log s)s=O(m^2 J)s$, whence $\Exp[\sum_r |S_r|]=O(m^2 J)s$. Since $r\in L_{2R}(x)\cap L_{2R}(z)$, applying Lemma~\ref{lem:adv-marked-graph}(2) in expectation (with $\frac{3}{4}(\#\text{revealed})\le\Exp[|\mathcal{P}_{\mathrm{kept}}|]$ and $\le8as$ unrevealed pairs) yields~\eqref{eq:adv-leaf-asym-gen}, and specializing $m'=2,m$ gives~\eqref{eq:adv-leaf-asym}.
\end{proof}

When $g/a$ is only polylogarithmic in $X$ (so $a m^2 J^3$ is too
large), storing a single monotonically growing ball at each later
issuer trades the constant radius $R$ for a tunable pair $(M,R)$.

\begin{lemma}[Moving-radius delayed leaf bound]
\label{lem:adv-leaf-moving}
In the common star model of Lemma~\ref{lem:adv-marked-graph}, let
$M\ge 2$ and $R\ge 1$ be integers satisfying $M^R>X^4$, $R=O(J)$, and
$M\le X^{O(1)}$. Then the deterministic online filter of
Lemma~\ref{lem:adv-marked-graph} with $R_{\max}=2R$ and multiplier
$m'=2$ deletes at most one eighth of each initial menu and guarantees
on every surviving history, at every prefix, and for every selected
collection $\mathcal{P}$ on any $s\le X^4$ names that
\begin{equation}\label{eq:adv-leaf-moving}
  |\mathcal{P}|
  \le O\!\left(R\left(g + J^2 + \frac{a D_0}{p}
                      + a M J^3\right)\right)s.
\end{equation}
In particular, when $g/a\ge J^2$, $g\le X^{O(1)}$, and
$a D_0/p=O(g J^2)$, taking
$M=\max\{2,\lfloor\sqrt{g/a}\rfloor\}$ and
$R=1+\lceil 4J/\log_2 M\rceil$ gives
$|\mathcal{P}|\le O\bigl(g J^2(1 + J/\log_2(g/a))\bigr)s$.
\end{lemma}
\begin{proof}
Follow the same random-permutation scheme as in Lemma~\ref{lem:adv-leaf-asym}, maintaining for each $x\in S$ an even radius $i_x$ (initially $0$) and a stored ball $B_x$ (initially $\{x\}$). Processing revealed pairs $e=(x,z)$ chronologically: while $|L_{i_x+2}(x)|>M|B_x|$, set $i_x \leftarrow i_x+2$ and $B_x \leftarrow L_{i_x}(x)$; then let $u$ be the $\pi$-first vertex of $B_x$, and retain $e$ in $\mathcal{P}_{\mathrm{kept}}$ with reference $u$ and $\rho_u:=2R$ if $u$ lies among the first $4M$ elements of $L_{i_x+1}(z)$ in $\pi$.

Each update multiplies $|B_x|$ by $>M$, so at most $R-1$ updates occur per $x$ (as $s\le X^4<M^R$). Thus $i_x\le2R-2$, $\sum_u |X_u|\le R s$ deterministically, and at every revelation $B_x\subseteq L_{i_x}(x)\subseteq L_{i_x+1}(z)\subseteq L_{i_x+2}(x)$ with $|L_{i_x+2}(x)|\le M|B_x|$. Exactly as in Lemma~\ref{lem:adv-leaf-asym} (with threshold $4M$ in place of $\lceil 4m^2 \rceil$ across $R$ odd radii), each revealed pair is retained with probability $\ge3/4$, $\Exp[\sum_u |Z_u|]=O(MJR)s$, and $u\in L_{2R}(x)\cap L_{2R}(z)$. Invoking Lemma~\ref{lem:adv-marked-graph}(2) with $m'=2$ yields~\eqref{eq:adv-leaf-moving}. For the specialization, $M^R\ge2^{4J+\log_2 M}>X^4$, $aMJ^3\le\sqrt{ag}\,J^3\le gJ^2$, and $R=O(1+J/\log_2(g/a))$.
\end{proof}

To extend any deterministic small-set leaf bound (such as
Lemmas~\ref{lem:adv-leaf-basic}--\ref{lem:adv-leaf-moving}) to all
sets $W$ simultaneously, we replay discoveries along actual batch
co-occurrences.

\begin{lemma}[Large-component leaf replay]
\label{lem:adv-allleaf}
Consider a star palette on at most $n$ names
($X=\lceil\log_2(4n)\rceil$, $J=\lceil\log_2(2X)\rceil$) with
physical arboricity at most $a\ge 1$, maximum physical degree at most
$\Delta$ satisfying $\log_2(2+\Delta)=O(g)$ ($g\ge 1$), at most $D_0$
issues per vertex, initial menus of size at least $p\ge 1$, distinct
issuers in each batch, and each earlier spoke occurring in at most one
offered option. Suppose that a deterministic filter removes at most
half of each initial menu and ensures on every surviving history and
prefix that $Z_{\mathrm{leaf}}(S)\le D_s|S|$ for every set $S$ of size
$|S|<t$ (for a fixed integer $t\ge 2$), after which each draw samples
uniformly from the surviving menu. Then, except with probability at
most $2^{-3X}$, simultaneously at every prefix and for every set $W$
of names,
\begin{equation}\label{eq:adv-allleaf}
  Z_{\mathrm{leaf}}(W)
  \le O\!\left(D_s + g + \frac{X}{t} + a + \frac{a D_0}{p}\right)|W|.
\end{equation}
\end{lemma}
\begin{proof}
Maintain at each vertex $v$ a permanent discovery list of distinct vertices $z$ ever sharing a chosen batch with $v$ (appended in fixed order after each draw). Every partner lies within physical distance $2$ of $v$, so the list length is at most $N_0:=(1+\Delta)^2$, with $\log_2(2N_0)=O(g)$.

A \emph{description} with parameters $l\ge1,u\ge0$ ($s':=l+u$) specifies $l$ starting names and $u$ marks, each naming a discovery slot in $[s']$ and a list index in $[N_0]$; stars-and-bars gives at most $n^l \binom{u+s'-1}{u} N_0^u\le n^l 2^{2s'} N_0^u$ descriptions. Closing the starting set $U_0$ under marks after each draw yields a predictable discovered set $U_t$ ($|U_t|\le s'$). Count draw $t$ ($x_t\to y_t$) as a hit if $x_t\in U_{t-1}$ and the chosen batch already contains an earlier issuer $z\in U_{t-1}$. Orienting the realized physical multigraph offline with outdegree $\le a$ on the final discovered set $U$ ($|U|\le s'$): draws paid by $x_t\in U$ number $\le a s'$ (contribution $\le1$), while draws paid by $y_t$ hit each of the $\le D_0 s'$ earlier spokes from $U$ at most $a$ times, each with conditional probability $\le2/p$ (surviving menu size $\ge p/2$), totaling $\le(2aD_0/p)s'$. Thus the predictable sum is at most $E_0 s'$ ($E_0:=a+2aD_0/p$). By Lemma~\ref{lem:adv-moment}(2) at $\theta=2$ with threshold $u_{\mathrm{thr}}(l,u):=\lceil 10(Xl+(\log_2(2N_0)+E_0)s') \rceil$, each description fails with probability at most $\exp(E_0 s') 2^{-u_{\mathrm{thr}}(l,u)}\le n^{-l} 2^{-2s'} N_0^{-u}\cdot2^{-4Xl-s'}$; union-bounding over all descriptions and $(l,u)$ gives failure probability $\le\sum_{l\ge1,u\ge0} 2^{-4Xl-l-u}\le2^{-3X}$.

On any non-failing outcome, fix a prefix and nonempty $W$. Pair each member of $A_b\cap W$ after the first with its batch predecessor to form a growing graph $H_W$ on $W$ with $Z_{\mathrm{leaf}}(W)$ edges:
\begin{enumerate}
  \item At most $|W|-1$ edges merge distinct components of $H_W$.
  \item The components of $H_W$ of size $<t$ are laminar, so their maximal elements $S_1,\dots,S_r\subseteq W$ are disjoint and absorb all edges inside earlier components of size $<t$, costing at most $\sum_j Z_{\mathrm{leaf}}(S_j)\le D_s|W|$.
  \item Every remaining edge $(x,z)$ joins vertices already in a common earlier component $C$ of $H_W$ of size $|C|\ge t$. Independently sample each $v\in W$ as a start with probability $1/t$, and follow $H_W$-edges via one mark per newly reached non-start vertex ($u\le|W|$ marks reproducing $H_W$'s exact discovery times). Each remaining pair is counted whenever its component $C$ contains a start (probability $\ge1-(1-1/t)^t\ge1-1/\mathrm{e}$), so taking expectations ($\Exp[l]=|W|/t,u\le|W|$) bounds the remaining pairs by $\frac{\Exp[\ind_{\{l\ge1\}}u_{\mathrm{thr}}(l,u)]}{1-1/\mathrm{e}}=O(X/t+g+a+aD_0/p)|W|$.
\end{enumerate}
Summing (1)--(3) proves~\eqref{eq:adv-allleaf}.
\end{proof}

\subsection{Tested-depth visit-mask pipeline}\label{subsec:adv-tested-pipeline}

\begin{lemma}[Tested-depth visit-mask, rank-cut, and future-mask pipeline]\label{lem:adv-tested-mask-pipeline}
In a tested parity-split unissued-root stream with monitored excess
bound $L_\Sigma\ge a$ ($\Delta_\gamma=0$), static visit masks
$A_1,\dots,A_N$ of density $\rho_N$ satisfying the hypotheses of
Lemma~\ref{lem:adv-visit-masks}(1) with $B=\Theta(C_2 L_\Sigma)$,
spacing $d_N = 2^{\lfloor\log_2(\kappa/\rho_N)\rfloor}$ barring
$\bigcup_{l=\max(1,i-d_N+1)}^{i-1} A_l$ at visit~$i$, permanent rank
cuts (Lemma~\ref{lem:adv-rankcut}) at threshold $C_2 L_\Sigma$
($C_2\ge 1$) before every group of
$\lambda_{\mathrm{cut}}=\lceil L_\Sigma/a\rceil$ visits (placed at
distinct integer residues inside inactive gaps so $m_{\mathrm{cut}}=1$),
and permanent direct bars at visit tops ($\le 64a$ per visit):
\begin{enumerate}
  \item the rank-cut demands incur total rank-volume cost at most
    $(4/C_2) F$ (and the same $(4/C_2)F$ bound holds jointly across any
    collection of palettes whose pooled cuts maintain $m_{\mathrm{cut}}=1$
    stage-wide) and leave every crosser with $O(C_2 L_\Sigma)$ earlier
    peers;
  \item the retained earlier-peer record $S_i(v)\cup F_i(v)$ has size
    $O(C_2 L_\Sigma)$, and applying the weighted future-mask veto of
    Lemma~\ref{lem:adv-visit-masks}(3a) ($e_{\mathrm{tgt}}=64a$) deletes
    a small constant fraction of each menu while deterministically
    bounding offers in any future mask $A_j$ on behalf of $v$ by
    $O\bigl((\rho_N C_2 L_\Sigma + a)\ln(2J/\rho_N)\bigr)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Immediate from Lemma~\ref{lem:adv-rankcut}(1)--(2) (giving volume
$(4/C_2)F$ at $m_{\mathrm{cut}}=1$ and $C_2 L_\Sigma + 1 + 2 L_\Sigma = O(C_2 L_\Sigma)$
earlier peers per crosser), Lemma~\ref{lem:adv-visit-masks}(2)
($|S_i(v)\cup F_i(v)|\le O(C_2 L_\Sigma) + 64a\lceil L_\Sigma/a\rceil = O(C_2 L_\Sigma)$
since $L_\Sigma\ge a$), and Lemma~\ref{lem:adv-visit-masks}(3a) with
$e_{\mathrm{tgt}}=64a$.
\end{proof}

\subsection{Ancestor-aware calendar masks}\label{subsec:adv-calendar}

In the spaced-use regime, fresh words are long enough to pay directly for growing-ball ordinals ($R_N \ge C(g u_N + J)$), and we instead want the color threshold $b = O(J)$ \emph{independently} of recursion depth $r$. Requiring an interval's entire ancestor chain to be permitted replaces arbitrary $T$-subsets by rooted subtrees, saving the factor of $r$ in $b$.

\begin{lemma}[Ancestor-aware calendar masks]\label{lem:adv-calendar}
Fix a palette and a field of external exclusions with at most $P$ eligible colors.
Let $\mathcal{F}_{\mathrm{int}}$ be a rooted forest of central intervals of height at most $r \ge 1$ and maximum branching factor at most $B_0 \ge 2$ (counting the number of roots as children of a dummy root $\rho_0$).
Let $\mathcal{D}$ be a finite collection of pairs $(A, F)$, where $A \subseteq [P]$ is a nonempty nominal menu of eligible colors and $F \subseteq \mathcal{F}_{\mathrm{int}}$ is a set of at most $3r$ interval indices, satisfying
\begin{equation}\label{eq:adv-cal-menu-budget}
  \sum_{(A, F) \in \mathcal{D}} \exp\!\left(-\frac{|A|}{16}\right) < \frac{1}{2}.
\end{equation}
Suppose $k$ and $T$ are positive integers satisfying
\begin{equation}\label{eq:adv-cal-params}
  48 r \ln(2 B_0) \le k \le P, \qquad T = \left\lceil 24 r \ln\!\left(\frac{e P}{k}\right) \right\rceil.
\end{equation}
Then there exists a fixed family of calendar masks $\{A_I\}_{I \in \mathcal{F}_{\mathrm{int}}}$ ($A_I \subseteq [P]$) such that:
\begin{enumerate}
  \item \emph{Simultaneous menu preservation.}
  For every $(A, F) \in \mathcal{D}$, at least $|A| / 4$ colors survive in $A \cap \bigcap_{I \in F} A_I$.
  \item \emph{Usable-interval count.}
  For any set $G \subseteq [P]$, call an interval $I \in \mathcal{F}_{\mathrm{int}}$ \emph{usable for $G$} if $G \subseteq A_{I'}$ holds for $I' = I$ and for every ancestor $I'$ of $I$ in $\mathcal{F}_{\mathrm{int}}$.
  Then for every $G \subseteq [P]$ with $|G| \ge k$, strictly fewer than $T$ intervals in $\mathcal{F}_{\mathrm{int}}$ are usable for $G$.
\end{enumerate}
In particular, when $P, H \le X^{C_{\mathrm{p}}}$, $1 \le r \le O(J)$, and $B_0 \le 2(H / d)^{1/r} + 1$ for some $1 \le d \le H$, one may choose $b = k - 1 = O(J)$ independently of $r$, yielding $T = O(r J)$ usable intervals.
\end{lemma}

\begin{proof}
Sample each mask $A_I$ ($I \in \mathcal{F}_{\mathrm{int}}$) independently, including each $c \in [P]$ with probability $1 - 1/(6r)$ (no mask at $\rho_0$). For any $(A, F) \in \mathcal{D}$, since $|F| \le 3r$, each $c \in A$ belongs to $\bigcap_{I \in F} A_I$ with probability $\ge 1/2$, so by the Chernoff lower tail fewer than $|A|/4$ survive with probability $\le \exp(-|A|/16)$; summing over $\mathcal{D}$ via~\eqref{eq:adv-cal-menu-budget} bounds failure of~(1) below $1/2$.

For~(2), if $T \le |\mathcal{F}_{\mathrm{int}}|$ and a $k$-set $G \subseteq [P]$ has $\ge T$ usable intervals, trimming leaves from the ancestor-closed usable set yields a rooted subtree $S$ of $\mathcal{F}_{\mathrm{int}} \cup \{\rho_0\}$ with $\rho_0$ and $T$ non-root vertices ($T$ edges) having $G \subseteq A_I$ for all $I \in S \setminus \{\rho_0\}$. A depth-first Euler tour of $S$ takes $2T$ steps, each going up ($1$ choice) or down ($\le B_0$ choices), giving at most $(2B_0)^{2T}$ possible subtrees $S$. By independence and $\binom{P}{k} \le (eP/k)^k$, failure of~(2) has probability at most
\[
  \binom{P}{k}(2B_0)^{2T}\!\left(1 - \frac{1}{6r}\right)^{kT}
  \le \exp\!\left(k\ln\!\left(\frac{eP}{k}\right) + 2T\ln(2B_0) - \frac{kT}{6r}\right)
  \le \exp\!\left(-\frac{kT}{12r}\right) < \frac{1}{2},
\]
using~\eqref{eq:adv-cal-params} (which gives both positive terms $\le kT/(24r)$, and $k > 66r$, $T \ge 24r$ so $kT/(12r) > 132 > \ln 2$). Thus a valid deterministic calendar $\{A_I\}$ exists (independently per external field, as trees stay within one field). Finally, $P, H \le X^{C_{\mathrm{p}}}$, $r = O(J)$, and $B_0 \le 2(H/d)^{1/r} + 1$ give $48r\ln(2B_0) = O(r + \ln H) = O(J)$, permitting $b = k-1 = O(J)$ and $T = O(rJ)$.
\end{proof}

\subsection{Spaced common-intersection induction}\label{subsec:adv-spaced-ind}

Consider one tested palette of $\le P$ indexed colors (for a fixed external field) in a stage on $\le n$ vertex names, at a binary depth with $N \le H$ positions of $m_N g$ ranks each ($g \ge J$, $P, H \le X^{C_{\mathrm{p}}}$, physical degree $\Delta \le 2^{O(g)}$, stable physical edge rank difference $D_{\mathrm{ph}} = O(g)$). Local trees start as singletons; each issue joins two unissued roots (lower to higher rank, retaining the receiver permanently) inside one active position, forming stars, with consecutive active positions separated by at least one inactive position.

Assume a power of two $d_N \mid H$ ($1 \le d_N \le H$) such that each color is statically permitted in at most one of any $d_N$ consecutive positions. Fix an integer $r \ge 1$ and set
\begin{equation}\label{eq:adv-spaced-heights}
  u_N = \left\lceil \frac{N}{d_N} \right\rceil, \qquad
  h_0 = H, \qquad
  h_i = d_N\,2^{\lfloor (1 - i/r)\log_2(H / d_N) \rfloor} \quad (1 \le i \le r),
\end{equation}
so $h_r = d_N$. (If $H = d_N$, each color has $\le 1$ active position so $|W| \le 1 + \Delta$ immediately; if $r > \log_2(H/d_N)$, omit duplicate levels to obtain strictly decreasing dyadic lengths $h_0 > h_1 > \dots > h_{r'} = d_N$ with $1 \le r' \le r$, $r' = O(J)$, preserving consecutive ratios.) Partition $[0, N)$ at each level $1 \le i \le r'$ into aligned \emph{central intervals} $I$ of length $h_i$ (forming a rooted forest $\mathcal{F}_{\mathrm{int}}$ of height $r'$ and branching factor $B_0 \le 2(H/d_N)^{1/r'} + 1$), and define each \emph{window} $I^+$ as $I$ together with its adjacent level-$i$ central intervals ($\le 3r'$ windows per position, nested under ancestors). Applying Lemma~\ref{lem:adv-calendar} to $\mathcal{F}_{\mathrm{int}}$ (requiring colors used in $I^+$ to lie in $A_I$) gives $b = O(J)$ (independent of $r$) and $T = O(r'J) = O(rJ)$ usable central intervals for any $|G| \ge b+1$.

Every issue requires equal fine labels at both endpoints. At each active position (initializing on singletons at the first active position), at a threshold in the latter half of the preceding inactive position after cleanup, each actor chooses a deterministic \emph{separate number} distinct from all numbers already chosen for this position within physical distance $8 u_N$ (allowing additional prior exclusions), and immediately draws an independent uniform $R_N$-bit fresh word. Assume
\begin{equation}\label{eq:adv-spaced-cond}
  R_N \ge C(g u_N + J), \qquad
  m_N g h_i \ge C\!\left(\frac{g h_{i-1}}{d_N} + J\right) \qquad (1 \le i \le r),
\end{equation}
for a sufficiently large constant $C$ independent of $r$.

\begin{lemma}[Spaced common-intersection induction]\label{lem:adv-spaced-ind}
Under the setup and conditions~\eqref{eq:adv-spaced-heights}--\eqref{eq:adv-spaced-cond} above, for any $r \ge 1$, there exist permanent synchronizing rank links (using only earlier choices and the current insertion) with total extra rank volume $o(1)$ of the final rank volume, such that except for a test of failure probability $2^{-\Omega(X)}$, on every prefix of play (through the first stop) every set $G$ of at least $b + 1$ colors ($b = O(J)$ independent of $r$) and every set $W$ of vertex names lying in a single tree in each color of $G$ satisfy $|W| < M$ with
\begin{equation}\label{eq:adv-spaced-bound}
  \log_2(2 + M) = O(g r J).
\end{equation}
The trees may differ across the colors of $G$.
\end{lemma}

\begin{proof}
By spacing $d_N$, every root path has length $\le u_N$ over $[0,N)$ and $\le 3h_i/d_N$ inside any level-$i$ window $I^+$ (in all prefixes and truncated trees).

\paragraph{Chronology from separate numbers.}
For names $v,w$ and color $c$, let $T_c(v,w)$ be their first-meeting time in $c$, $T_*(v,w) = \min_c T_c(v,w)$, and $z_c(v,w)$ their lowest common ancestor in the root-oriented $c$-tree. At each input actor's fine choice, the entire path ($\le u_N$ edges) from its represented name to that actor is already present. Two timing properties follow:
\begin{itemize}
  \item[(i)] \emph{Both fine choices for any $c$-meeting of $v,w$ strictly precede $T_*(v,w)$:} otherwise, by the later choice, the two input paths ($\le u_N$ each) plus an earlier $c'$-path ($\le 2u_N$) would link the two distinct input actors within physical distance $4u_N \le 8u_N$, contradicting equal separate numbers.
  \item[(ii)] \emph{If $z_c(v,a')$ lies $\ge 3$ edges below $z_c(v,b')$ on $v$'s root path in $c$, then $T_c(v,a')$ strictly precedes the $v$-side fine choice for the $c$-meeting of $v,b'$:} the $v$-side input actor of $v,b'$ is $z_c(v,b')$ or its child toward $v$, so $z_c(v,a')$ lies strictly below it on the already-present input path and completed its star before losing its root role.
\end{itemize}

\paragraph{The \texorpdfstring{$2u_N$}{2u\_N}-ball matching test.}
At each anchor $A$, maintain a chronological list $\mathcal{L}(A)$ of all draws $(y,\tau)$ whose actor $y$ lies within physical distance $2u_N$ of $A$ at draw time (no retroactive additions), so $|\mathcal{L}(A)| \le N(1+\Delta)^{2u_N} = 2^{O(gu_N+J)}$. Stop if any pair $(A,B)$ attains a matching of size $q_* = \lceil C_q X / R_N \rceil$ in the word-equality graph between $\mathcal{L}(A)$ and $\mathcal{L}(B)$ ($2q_*$ distinct draws). Specifying $(A,B)$ ($\le 2X$ bits) and $q_*$ ordinal pairs ($O(q_*(gu_N+J))$ bits) identifies each draw predictably; sequential conditioning gives probability $\le 2^{-R_N q_*}$ per specification, so the union bound is $2^{\,2X + O(q_*(gu_N+J)) - R_N q_*} = 2^{-\Omega(X)}$ by~\eqref{eq:adv-spaced-cond} for large $C, C_q$.

\paragraph{Link predicate \texorpdfstring{$\Psi_I$}{Psi\_I} and permanent degree.}
For $1 \le i < r'$, a level-$i$ central interval $I$ (window $I^+$, bottom rank $s(I)$), distinct colors $c,d$, and distinct names $v,w$, define $\Psi_I(v,w;c,d)$ to hold iff: (1)~first contacts of $v,w$ in $c$ and $d$ both occur in $I^+$; and (2)~for each $u \in \{v,w\}$, at the $u$-side draw for the $d$-contact of $v,w$, $u$'s then-current $c$-root already has rank $\ge s(I)$, and symmetrically with $c,d$ swapped. Whenever $\Psi_I(v,w;c,d)$ holds, permanently link the current roots of $v,w$ through $I^+$ (truncated to positions at or before the top of $I^+$) in $c$ and $d$, updating endpoints after each insertion (omitting loops) with stable rank allowance
\begin{equation}\label{eq:adv-spaced-link}
  D_i = C_1\!\left(\frac{g h_i}{d_N} + J\right) \qquad (1 \le i < r').
\end{equation}
Before any matching-test stop, fix $x$ on the $c$-side of a level-$i$ link and fix $I,c,d$. For any witnessing pair $(v,w)$ linking $x$, let $A,B$ be the $c$-roots of $v,w$ at their $d$-draws. By~(i) and $\Psi_I$, both $d$-draws precede $T_c(v,w)$ and $A,B$ already have rank $\ge s(I)$, so their truncated $c$-paths to $x$ lie entirely in $I^+$ (length $\le 3h_i/d_N$ each), giving $\le (1+\Delta)^{6h_i/d_N}$ pairs $(A,B)$ at $x$. At each $d$-draw, the input actor lies within distance $2u_N$ of $A$ (resp.\ $B$), so the two $d$-slots lie in $\mathcal{L}(A) \times \mathcal{L}(B)$ with equal words. A maximal matching yields a vertex cover of $< 2q_*$ slots hitting every such pair, and each cover slot reaches $\le 1 + 3h_i/d_N$ opposite endpoints through $I^+$. Summing over both sides, $O(N)$ intervals, and $P^2$ color pairs bounds the permanent level-$i$ degree of $x$ by $2NP^2(1+\Delta)^{6h_i/d_N}(1 + 3h_i/d_N)(2q_*) = 2^{O(gh_i/d_N + J)}$. By Lemma~\ref{lem:adv-clock}(4c) and~\eqref{eq:adv-spaced-link} (with large $C_1$), total extra rank volume across all levels and palettes is $o(1)$ of final volume.

\paragraph{Two selections and child alignment.}
Fix $1 \le i < r'$, a level-$i$ central interval $I$, and a family $S$ whose pairwise first $G$-contacts all lie in $I^+$. Put $Q = (2(u_N+1)(1+\Delta)^3)^2$ and $D_* = 1 + 2P^2 Q(Q+1) = 2^{O(g+J)}$. We claim there is $S' \subseteq S$ with $|S'| \ge |S|/D_*$ such that for all distinct $v,w \in S'$ and distinct $c,d \in G$, some $a', b' \in S$ satisfy in \emph{both} $c$ and $d$:
\begin{equation}\label{eq:adv-spaced-chain}
  z(v, a') \text{ is } \ge 3 \text{ edges below } z(v, b'), \qquad
  z(v, b') \text{ is } \ge 3 \text{ edges below } z(v, w).
\end{equation}
Indeed, for fixed $w \in S$ and $c \ne d$, partition $S\setminus\{w\}$ jointly by $(z_c(v,w), \text{first }\le 3\text{ edges toward }v)$ and the same for $d$ ($\le Q$ outer cells). Fixing an anchor $b'$ per outer cell and re-partitioning inside that cell relative to $b'$ ($\le Q$ inner subcells) excludes only $b'$ and at most one singleton per inner subcell ($\le Q+1$ per outer cell); every other $v$ shares an inner subcell with some $a' \in S$, satisfying~\eqref{eq:adv-spaced-chain}. Thus $w$ marks $\le P^2 Q(Q+1)$ bad partners $v$, and greedy minimum-degree independent selection in the underlying undirected graph yields $|S'| \ge |S|/D_*$.

Applying this twice gives $S \supseteq S_1 \supseteq S_2$ with $|S_2| \ge |S|/D_*^2$. For distinct $v,w \in S_1$ and $c \ne d$, taking $a', b' \in S$ satisfying~\eqref{eq:adv-spaced-chain} and chaining chronology~(ii), (i), (ii) gives $T_c(v,a') < \mathrm{choice}_c(v,b') < T_*(v,b') \le T_d(v,b') < \mathrm{choice}_d(v,w)$; since $T_c(v,a')$ lies in $I^+$, $v$'s $c$-root already has rank $\ge s(I)$ by $\mathrm{choice}_d(v,w)$, establishing $\Psi_I(v,w;c,d)$ on $S_1$. Applying the same chain for $v,w \in S_2$ with $a', b' \in S_1$ gives $\Psi_I(v,a';c,d)$ with both $T_c(v,a'), T_d(v,a')$ strictly preceding both $\mathrm{choice}_c(v,w), \mathrm{choice}_d(v,w)$, so the level-$i$ link between $v$'s truncated $c$- and $d$-roots is permanently active before either draw.

Consequently, for every distinct $v,w \in S_2$ and $c \ne d$, their first $c$- and $d$-contacts lie in equal or adjacent level-$(i+1)$ central intervals: if the $c$-contact lay in $I'_1$ and the $d$-contact in a strictly later nonadjacent $I'_2$ (separated by a full central interval of length $h_{i+1}$, with $I'_2$ not using rank-$0$ initialization), then right before $T_c(v,w)$ the $v$-side $c$-root lies below the top of $I'_1$, whereas by~(i) the $v$-side $d$-input actor already drew in the latter half of the position preceding that $d$-meeting---at least $(h_{i+1} - 1/2)m_N g \ge \frac{1}{2} m_N g h_{i+1}$ ranks higher---contradicting the active level-$i$ link since $\frac{1}{2}m_N g h_{i+1} > D_i$ by~\eqref{eq:adv-spaced-cond} ($C > 2C_1$). At the top level ($W$ itself, no selection), the same comparison rules out nonadjacent level-$1$ intervals via the $2u_N$-edge physical path through $v$, giving stable rank difference $\le 2u_N D_{\mathrm{ph}} = O(gH/d_N) < \frac{1}{2} m_N g h_1$.

\paragraph{Multiplicative induction and terminal stars.}
Fix $|G| \ge b+1$, $W$ lying in one tree per color of $G$, and a reference color $c_0 \in G$ (sweeping positions in rank order reproduces actual first-meeting positions). For each $I \in \mathcal{F}_{\mathrm{int}}$ at level $i \in [r']$, define recursively $B_I = 1$ if $I$ is unusable for $G$, $B_I = 1+\Delta$ if $I$ is usable and $i = r'$, and $B_I = D_*^2 \prod_{I' \text{ child of } I} B_{I'}$ otherwise. By bottom-up induction, any family $S$ whose pairwise first $c_0$-contacts lie in $I$ and first $c$-contacts lie in $I^+$ ($\forall c \in G$) satisfies $|S| \le B_I$: trivial for $|S| \le 1$; for $|S| \ge 2$, the calendar rule on $I^+ \subseteq (I_{\mathrm{anc}})^+$ forces $I$ usable; at $i = r'$ ($h_{r'} = d_N$), $c_0$ has $\le 1$ active position in $I$, forming one star of $\le 1 + \Delta$ input parts; at $1 \le i < r'$, pass to $S_2$ ($|S_2| \ge |S|/D_*^2$) and sweep level-$(i+1)$ children $I'$ of $I$ in $c_0$, picking one representative per merging old $c_0$-part in each $I'$ (whose $G$-contacts lie in $(I')^+$ by child alignment, so $\le B_{I'}$ parts merge), giving $|S_2| \le \prod_{I'} B_{I'}$ and $|S| \le B_I$.

Finally, sweeping level-$1$ central intervals $I$ on $W$ (using top-level alignment) yields $|W| \le \prod_{I\text{ level }1} B_I$ (also covering $r = r' = 1$). Expanding multiplies at most one factor $\max(D_*^2, 1+\Delta) = 2^{O(g+J)}$ per usable $I \in \mathcal{F}_{\mathrm{int}}$. Since fewer than $T = O(rJ)$ intervals are usable (Lemma~\ref{lem:adv-calendar}) and $g \ge J$, we conclude $\log_2(2+|W|) = O(T(g+J)) = O(grJ)$, proving~\eqref{eq:adv-spaced-bound}.
\end{proof}

\subsection{Shared crossing palette and Mode~II stage closure}\label{sec:shared-crossing}

In the local-rank Mode~II stages of Section~\ref{sec:adv-closure}
(Lemma~\ref{lem:adv-volume}(3)), combine the stage construction of
Section~\ref{sec:stage-closure} with three shared palettes of $P = C k L$ colors
each (for a sufficiently large absolute integer $C$): one shared crossing
palette for edges between distinct stages, and two local palettes (where $L \ge a$
is the per-stage local excess budget, $k = \lceil 4X/w \rceil$, and
$N_i = n 2^{-iw/2}$, $M_i = \lfloor N_i \rfloor$). Maintain mandatory sets,
nested maximizers $T_i$, and designations as in Section~\ref{sec:stage-closure}
at threshold $b_i = i D L$ with integer $D > 4(C_0 + 1)$ and $C \ge 64 D$,
including all three palettes in the global excess function $J$. On edges within
a stage, veto the same colors as in Section~\ref{sec:stage-closure}.

On an edge from stage~$i$ to a higher stage, write $x$ for the endpoint at
stage~$i$. In the shared crossing palette, pick any color designated at~$x$ for
stage~$i$ whose actual tree misses $T_{i+1}$. At most $b_i + b_{i+1} \le 2 k D L < P$
colors are excluded, and the higher endpoint lies in $T_{i+1}$, so the choice is
legal. Inductively, for each~$i$, every tree of the crossing palette missing
$T_{i+1}$ contains at most one member designated at~$i$: a new designation
requires a tree missing all earlier entrants of $T_i$, an edge from below~$i$
cannot join two trees meeting $T_i$, and any other edge leaves its tree meeting
$T_{i+1}$. Consequently, on $W = T_{i+1}$, a hit in the crossing palette on an
edge from stage~$i$ to a higher stage requires $x \in W$ (as $x$ is the sole
designated member on its side), so all crossing-palette and higher-stage edges
together contribute at most $a |W|$. Combining with the local-palette
restriction of Lemma~\ref{lem:stage-restrict} (local excess $J_i(W) \le C_0 L |W|$)
and at most $b_i |W|$ missed designations gives $J(T_{i+1}) \le (b_i + C_0 L + a) s$
where $s = |T_{i+1}|$. At any putative first overflow of stage $i + 1$ with at
most $m_* \le 5 M_i 2^{-w} < s / (4k)$ mandatory entrants from stage~$i$ (for
large~$X$),
\[
  b_{i+1}(s - m_*) \le J(T_{i+1}) \le (b_i + C_0 L + a) s,
\]
contradicting $b_{i+1} - b_i = D L$ (since $a \le L$ and $D > 4(C_0 + 1)$).
Note that for multiple palettes, the same argument applies verbatim when $C$ is
chosen large relative to the number of shared palettes and $P$ exceeds the sum
of all exclusions.

\subsection{Block stars and reserve support}\label{sec:scale-static}

Consider two shared \emph{block palettes} of size~$P$ used solely for issues
$x \to y$ within a rank block (partitioned into $m$ rank intervals) inside a
stage~$i$, where each vertex may issue each color at most once per stage and
both endpoints must be unissued in the chosen color (so each local tree has a
unique unissued root, ensuring legality). Upon entering a block (in individual
unit-increase order of rank cleanup), fix at~$x$ the exclusion set $E_x$ of
colors in the two block palettes that (1)~lack a designation at~$x$ for stage~$i$,
(2)~were already issued by~$x$ in the local forests, or (3)~arrived on earlier
local issues $v \to x$ whose tail~$v$ already reached the block being entered.
Persistently \emph{flag}~$x$ if in any designated block color it is still the
local root and its actual tree meets $T_{i+1}$ (checked after each update,
including new designations); divert any within-block issue with a flagged
endpoint to a separate reserve palette. For unflagged endpoints, every external
veto on a color in which both are roots already lies in $E_x \cup E_y$.

\begin{itemize}
  \item \emph{Different sets ($E_x \ne E_y$).} Using a static directed
    difference code $\{A_E\}$ on the first block palette
    (Lemma~\ref{lem:adv-dircode}(1)), take initial menu
    $(A_{E_y} \setminus A_{E_x}) \setminus (E_x \cup E_y)$ minus colors already
    issued by~$x$ in this palette. Within the block each vertex is solely an
    issuer or solely a receiver in any fixed color and issues at most once, so
    edges added in the block form stars.
  \item \emph{Equal sets ($E_x = E_y = E$).} For each~$E$ separately, partition
    the colors of the second block palette outside~$E$ as evenly as possible
    among the $m$ rank intervals of the block. Use the colors of the issuer's
    interval minus colors previously issued by either endpoint in this palette.
    No receiver can have issued the chosen color earlier, nor can it issue it
    later in the block (having left the issuer's interval); hence no issuer has
    already received its chosen color in the block, preserving the star property
    within each block.
\end{itemize}

\paragraph{Reserve support bound.}
At any fixed prefix, put $W = T_{i+1}$ and $s = |W|$. At most $2 P s$ vertices
are flagged at stage~$i$: in any fixed block color, when an actual tree first
meets $T_{i+1}$ its designated members form a single local tree
(Lemma~\ref{lem:stage-restrict}, before the set update), and a new designation
requires a tree missing earlier members of $T_i$, so at most one designated root
is present at first meeting; no further designation enters that tree and no
vertex regains root status, so each first meeting causes at most one flag and
maps to a distinct member of~$W$. Registering endpoints of reserve issues in
order of first use (fixed ties), every reserve issue has a flagged endpoint, so
under physical degree bound~$\Delta$ all reserve endpoints lie among the first
\begin{equation}\label{eq:scale-support}
  H s, \qquad H = 2 P (1 + \Delta)
\end{equation}
reserve positions (in particular $\log_2 H = O(g)$ when $\log_2(2 + \Delta) = O(g)$
and $P \le X^{O(1)}$).

\subsection{Shadow entry sets and interval-label repeat bounds}\label{sec:label-shadow}

Fix an auxiliary palette of size~$P$ (outside the main stage objective) and
write $J_{\mathrm{p}}$ for its contribution to~\eqref{eq:stage-density} on
actual trees. Put $b = \lfloor P / 1024 \rfloor$, and stop just after any merger
violating
\begin{equation}\label{eq:label-global}
  J_{\mathrm{p}}(S) \le (b / 2) |S| \qquad \text{for all } S \subseteq [n].
\end{equation}
For each stage index~$i$, let $U_i$ be the largest maximizer of
$J_{\mathrm{p}}(A) - b |A|$ over supersets $A \supseteq T_i$ (so $U_0 = [n]$).
Because increments of $J_{\mathrm{p}}$ are nondecreasing under inclusion, the
sets $U_i$ are nested over~$i$ and monotone nondecreasing in time (if $A, A'$
are old and new largest maximizers, the new gain of adjoining $A \setminus A'$
to $A'$ is at least the old gain of adjoining $A \setminus A'$ to $A \cap A'$,
which is nonnegative since $A \cap A'$ contains the old mandatory set; the same
argument at one time gives nesting). Before a stop, comparing with $T_i$ gives
\begin{equation}\label{eq:label-size}
  T_i \subseteq U_i, \qquad |U_i| \le 2 |T_i|.
\end{equation}
Update $U_i$ after updating all $T_i$. At entry into $U_i$, assign designations
in this palette alone as in Section~\ref{sec:stage-closure} with budget $b$
missed designations per vertex (outside old $U_i$ every nonempty $A$ has
marginal $< b |A|$, raised by at most~$1$ on a single merger, so Hall's theorem
supplies $\ge P - b$ distinct trees missing old $U_i$ per batch element, plus
one designation in each still-unassigned new tree). On a proposed stage-$i$
issue in this palette, divert to the main reserve if either endpoint lies in
$U_{i+1}$; otherwise exclude at each endpoint colors lacking a stage-$i$
designation, colors already issued by it at stage~$i$, and colors whose actual
tree meets $U_{i+1}$ (at most $b$ by maximality of $U_{i+1}$).

\begin{lemma}\label{lem:label-root}
In each tree of this palette, let $i$ be the highest index of a set $U_i$ that
it meets. It has exactly one member designated at~$i$ that has not issued this
color at~$i$, and only this member can act for the tree. When two trees merge
they have the same highest index and the receiver retains the role; an increase
of the highest index creates a unique new designation.
\end{lemma}
\begin{proof}
The assertion holds initially. At an issue both endpoint trees meet
$T_i \subseteq U_i$ and miss $U_{i+1}$, and both endpoints must hold the
indicated role; thus the trees are distinct and the issuer yields its role. A
tree moving to a new highest index has its first meeting with that set, yielding
a unique new designation there, and no vertex can already have issued the color
at that index without its tree having met the set. All other updates leave the
role unchanged.
\end{proof}

Call the member of Lemma~\ref{lem:label-root} the \emph{root}. Following a
vertex~$v$'s successive roots in a color, a merger transferring the role away
from its root is a \emph{loss} for~$v$, while an index increase is counted
separately (even if the root vertex stays unchanged).

\begin{lemma}[Interval-label repeat counting]\label{lem:label-repeat}
Suppose that upon entering each interval~$I$ of a stage~$i$ (for a collection of
at most $M_{\mathrm{int}}$ stage-interval pairs), each vertex draws an
independent uniform fresh word of $\lfloor c_0 p \rfloor$ bits (with
$c_0 \in (0, 1]$ fixed and $p \ge C_{\mathrm{rep}} J$ for a large constant
$C_{\mathrm{rep}}$), and that each palette color forms stars within~$I$ (no
vertex both receives and issues the same color in~$I$) with edges directed
strictly upward in rank. For a fixed palette of size $P$ with
$P M_{\mathrm{int}} \le X^{C_{\mathrm{p}}}$ (fixed $C_{\mathrm{p}} \ge 1$),
and any set $S \subseteq [n]$ of size $1 \le s \le X$, list a vertex~$x$ for
$(i, I)$ just before its label draw if $x$ is the stage-$i$ root of an actual
tree meeting~$S$ in some color of the palette (with highest index~$i$), and call
$x$ a \emph{repeat} if its fresh word matches an earlier listed vertex in
$(i, I)$. Then:
\begin{enumerate}
  \item Each triple $(v, c, (i, I))$ contributes at most one listed entry, so
    there are at most $P M_{\mathrm{int}} s \le X^{C_{\mathrm{p}} + 1}$ listed
    entries in total.
  \item Except with probability $O(X^{-10})$, simultaneously for all
    $S \subseteq [n]$ with $1 \le |S| \le X$, the number of repeats---and hence
    half the total size of all nonsingleton equal-label groups across all
    $(i, I)$---is at most $C_1 (1 + X / p) |S|$ (for a sufficiently large
    constant $C_1$ depending only on $c_0, C_{\mathrm{p}}$).
  \item Within each $(i, I)$ and equal-label group~$A$ of listed vertices, each
    vertex's actual tree at its first participation in~$I$ coincides with its
    tree at the corresponding label draw (up to earlier spokes at a star
    center), so each physical star~$T$ in~$I$ on label group~$A$ contributes at
    most $(|T \cap A| - 1)_+$ hits on~$S$ (in particular, singleton groups
    contribute none).
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), membership on the list is predictable (including when multiple labels
are drawn on one update). Once $x$ is listed on account of $(v, c)$ in $(i, I)$,
an index increase ends stage-$i$ use. Otherwise a root change requires an issue
from~$x$ in color~$c$; any receiver has already entered the interval containing
the issue, so if that interval is~$I$ the receiver cannot issue~$c$ in~$I$ (by
the star property), while if later the new root has already passed~$I$. Since
ranks are nondecreasing and issues go strictly upward, no further root of $v$'s
color-$c$ tree can be listed for $(i, I)$.

For~(2), put $N_{\mathrm{list}} := \lfloor X^{C_{\mathrm{p}} + 1} \rfloor$. On
each listed draw, the repeat probability is at most
$N_{\mathrm{list}} 2^{-\lfloor c_0 p \rfloor} \le 2^{-c_0 p / 2}$ (for
$C_{\mathrm{rep}}$ large relative to $C_{\mathrm{p}} / c_0$). Exposing any
specified $z$ listed draws in order bounds the probability of $\ge z$ repeats by
$\binom{N_{\mathrm{list}}}{z} 2^{-z c_0 p / 2}$. Taking
$z = \lceil C_1 (1 + X / p) s \rceil$ for large~$C_1$ and summing over at most
$n^s \le 2^{X s}$ sets~$S$ of each size $1 \le s \le X$ gives total failure
probability $O(X^{-10})$. Partitioning each $(i, I)$'s list by label, every
nonsingleton group of size $r \ge 2$ contains $r - 1 \ge r / 2$ repeats, so the
total size of nonsingleton groups is at most twice the repeat count.

For~(3), once a vertex enters~$I$ at stage~$i$ it already lies in $U_i$; by
Lemma~\ref{lem:label-root}, in any color in which it acts in~$I$, its tree can
change before its first action only through that vertex itself (an index
increase bars action at stage~$i$). Thus the old trees at first actions equal
the trees at the label draws (up to earlier spokes at a center). A leaf brings
a new component meeting~$S$ only if listed, and the initial center part meets~$S$
only if the center was listed, bounding hits on~$S$ by $(|T \cap A| - 1)_+$.
\end{proof}

\paragraph{Truncated histories and index-increase auxiliary graph.}
Whenever a vertex is retired (for analysis only) in a color after $h$ losses,
form an auxiliary undirected graph joining the old and new roots on each
highest-index increase (omitting loops) together with all physical issues of the
palette. Because each vertex becomes root by designation at most once per
stage index and color, and each tenure ends at most once, the auxiliary graph
has maximum degree at most $\Delta + 2 P (k + 1)$, and every unretired vertex
lies within graph distance $h + k$ of its current root. Listing opposite-tree
members on each unretired merger places every meeting in permanent lists of
size $N = P (2 + \Delta + 2 P (k + 1))^{2(h + k) + 2}$ (so
$\log_2 N = O(g(k + h))$ when $\log_2(2 + \Delta) = O(g)$), feeding directly
into Lemma~\ref{lem:adv-discovery}(2).

\section{Spaced-visit degree reduction and pooled auxiliary ranges}\label{sec:adv-spaced-subdiv}

Retaining the standing parameters~\eqref{eq:adv-params} and conventions
of Section~\ref{subsec:adv-moment} (writing $(x)_+ = \max(x,0)$), this
section supplies the four degree-reduction and subdivision modules for
the subpower and fixed-depth regimes: top-scale reduction
(Subsection~\ref{subsec:adv-top-scales}), high-scale spaced-visit stages
(Subsection~\ref{subsec:adv-spaced-stage}), bounded-depth $m'$-ary
subdivisions (Subsection~\ref{subsec:adv-subdiv-bounded}), and pooled
auxiliary ranges at depth $O(d)$ (Subsection~\ref{subsec:adv-pooled-aux}).

\subsection{Top-scale degree reduction}\label{subsec:adv-top-scales}

All four constructions in this section divert proposals touching flagged
vertices to an unissued-root reserve palette. We isolate the shared reserve
estimate once so each construction needs only to verify its support factor and
issue ratio.

\begin{lemma}[Parameterized unissued-root reserve bound]\label{lem:adv-reserve-gen}
Consider a stage $i$ with entrant set $T_i$, next-stage set $T_{i+1}$, and a
dedicated reserve palette of $P_{\mathrm{res}} \ge 2$ real colors entering the
global excess objective. Every reserve issue $x \to y$ goes from a strictly
lower rank cell to a strictly higher rank cell (with at most $64a$ issues per
vertex per cell and at most $D_0$ issues per vertex in the stage), requires both
endpoints to be designated and unissued local roots in that color whose actual
trees miss $T_{i+1}$, draws uniformly from all surviving options, and retains
$y$ as the merged local root. Assume that before any putative shortage at least
$P_{\mathrm{res}}/2$ options remain on every draw, that $D_0 \le P_{\mathrm{res}}/16$,
and that at every prefix with $W = T_{i+1}$ and $s = |W| \ge 1$, all endpoints
of reserve issues in stage $i$ lie among the first $H_{\mathrm{res}} s$ reserve
registrations (ordered by first use in stage $i$), where $H_{\mathrm{res}} \ge 2$
satisfies
\begin{equation}\label{eq:adv-res-hyp}
  P_{\mathrm{res}} \ge 4\ln(2 H_{\mathrm{res}} P_{\mathrm{res}}) + 48\ln X.
\end{equation}
Then, except with probability at most $X^{-10}$, at every prefix (including a
stopping draw) the reserve palette contributes at most
$O\bigl(a + \log_2(2 H_{\mathrm{res}}) + J\bigr)|T_{i+1}|$ local hits on
$W = T_{i+1}$.
\end{lemma}

\begin{proof}
Fix a reserve registration position at stage $i$. Each root loss in a reserve color $c$ advances the local root to a strictly higher rank cell; since each cell admits at most $64a$ issues ($\le D_0$ across the stage) each selecting $c$ with conditional probability $\le 2/P_{\mathrm{res}}$, summing over all $P_{\mathrm{res}}$ colors bounds the cumulative predictable root-change sum by $2D_0$. Calling the position \emph{bad} at $P_{\mathrm{res}}$ changes, Lemma~\ref{lem:adv-moment} ($\theta=2$) and $D_0\le P_{\mathrm{res}}/16$ give
\[
  \Prb[\text{position becomes bad}]
  \le \exp(2D_0)\,2^{-P_{\mathrm{res}}}
  \le \exp\bigl((\tfrac{1}{8}-\ln 2)P_{\mathrm{res}}\bigr)
  \le \exp(-P_{\mathrm{res}}/2).
\]
By Markov's inequality and~\eqref{eq:adv-res-hyp}, for each power of two $u\le 2^{\lceil\log_2(2n)\rceil}$ ($\le X+2$ values), more than $u/P_{\mathrm{res}}$ positions among the first $H_{\mathrm{res}}u$ are bad with probability at most $H_{\mathrm{res}}P_{\mathrm{res}}\exp(-P_{\mathrm{res}}/2)\le X^{-12}$, summing to at most $\frac{1}{2}X^{-10}$. Rounding $s=|W|\ge 1$ up to the next power of two bounds bad positions in the first $H_{\mathrm{res}}s$ by $2s/P_{\mathrm{res}}$; restoring them adds at most $2s$ hits across the $P_{\mathrm{res}}$ colors.

For each $s\ge 1$ and subset $A$ of at most $s$ positions among the first $H_{\mathrm{res}}s$ (at most $\sum_{j=0}^s\binom{\lfloor H_{\mathrm{res}}s\rfloor}{j}\le (s+1)(eH_{\mathrm{res}})^s$ choices), count draws merging two local trees containing already-registered, still-good members of $A$. Each good position traverses at most $2P_{\mathrm{res}}$ distinct (root, color) pairs; orienting the realized physical prefix offline with outdegree $\le a$ bounds the predictable hit sum by $(2/P_{\mathrm{res}})\cdot a(2P_{\mathrm{res}})s=4as$. By Lemma~\ref{lem:adv-moment} ($\theta=2$) at $u_s=\lceil 24(a+\log_2(2H_{\mathrm{res}})+J)s\rceil$, the failure probability at parameter $s$ is at most $(s+1)(eH_{\mathrm{res}})^s\exp(4as)\,2^{-u_s}\le 2^{-12Js}\le (2X)^{-12s}$, summing over $s\ge 1$ to at most $\frac{1}{2}X^{-10}$. Intersecting both events and restoring the $\le 2s/P_{\mathrm{res}}$ bad positions proves the bound.
\end{proof}

We now descend from unrestricted degree to $\Delta\le 2^{100G_1}$ via Section~\ref{sec:scale-static} block palettes and Lemma~\ref{lem:adv-leaf-asym}.

\begin{lemma}[Top-scale degree reduction]\label{lem:adv-top-scales}
Let $n \ge 2$ and $a \ge 2$ be ceilings on vertex count and arboricity, and let
$U > 0$ and $G_1 = \lceil X/U^{3/2} \rceil$ satisfy, for sufficiently large $X$,
\begin{equation}\label{eq:adv-top-hyp}
  G_1 \ge a X^{1/100}, \qquad
  \frac{a U^2}{X} \ge J^3, \qquad
  a U \le X.
\end{equation}
Then there exists a deterministic online procedure using $O(aU)$ colors that
permanently colors a substream of any adaptive input of arboricity at most $a$
and passes the remaining copies on arrival to a subsequent procedure, such that
the passed multigraph has maximum degree at most $2^{100 G_1}$.
\end{lemma}

\begin{proof}
Set $g_l=2^l G_1$, $p_l=\lceil\frac{X}{aU}(1+l)^{5/4}\rceil$ ($l\ge 0$), and let $l_*=\min\{l\ge 0:g_l\ge ap_l\}$. Since $aU\le X$, we have
\begin{equation}\label{eq:adv-top-pl}
  \frac{X}{U}(1+l)^{5/4}\le ap_l\le \frac{2X}{U}(1+l)^{5/4}\qquad(l\ge 0),
\end{equation}
and $U\le X$ implies $g_l/(ap_l)\ge 2^{l-J/2}/(2(1+l)^{5/4})>1$ at $l=J$, so $0\le l_*\le J$.

\paragraph{Terminal scale \texorpdfstring{$l_*$}{l*}.}
Run a global physical rank process (Lemma~\ref{lem:adv-clock}, physical demands only; $r_{\max}<X$ by Lemma~\ref{lem:adv-volume}(2)) partitioned into $g_{l_*}$-rank intervals. Direct each copy of pre-insertion gap $\ge g_{l_*}$ from lower to higher rank ($x\to y$) using the first unused color at $x$ from $64a$ private colors for $x$'s interval (always available by Lemma~\ref{lem:adv-clock}(2), forming forests by outdegree $\le 1$ and strictly decreasing arrival times), and pass all gaps $<g_{l_*}$. Since $g_{l_*}\ge ap_0\ge X/U$ and $U\ge J^3$ by~\eqref{eq:adv-top-hyp}, private colors cost $64a\lceil X/g_{l_*}\rceil=O(aU)$. By Lemma~\ref{lem:adv-clock}(5a), the passed degree is $\le 64a(X+1)2^{g_{l_*}}$, which is $\le 2^{100G_1}$ if $l_*=0$ (as $G_1\ge aX^{1/100}\gg J$) and $\le 2^{100g_{l_*-1}}$ if $l_*\ge 1$ ($g_{l_*}=2g_{l_*-1}$).

\paragraph{Nonterminal scales \texorpdfstring{$l=l_*-1,\dots,0$}{l = l*-1, ..., 0}.}
Process $l<l_*$ sequentially with disjoint palettes on input degree $\Delta_l=2^{100g_l}$, setting $L_l=g_l$, $w_l=p_l L_l$, $k_l=\lceil 4X/w_l\rceil$, and $P_l=Ck_l L_l$ ($C$ large after $D$). Using~\eqref{eq:adv-top-hyp}, \eqref{eq:adv-top-pl}, $g_l\ge 2^l X/U^{3/2}$, and $g_l<ap_l$ ($l<l_*\le J$),
\begin{equation}\label{eq:adv-top-c1}
  \frac{(ap_l)^3}{Xg_l^2}\le \frac{8(1+l)^{15/4}}{4^l}=O(1),
  \qquad
  \frac{(ap_l)^2}{aX}\le \frac{4(1+J)^{5/2}}{J^3}=o(1).
\end{equation}
Thus $20J\ll G_1\le w_l<ap_l^2=o(X)$, $k_l=\Theta(X/(p_l g_l))$, and $P_l=\Theta(CaU(1+l)^{-5/4})$.

Run non-overlapping local-rank Mode~II stages (Section~\ref{sec:shared-crossing}, Lemma~\ref{lem:adv-volume}(3)): $M_{l,i}=\lfloor n2^{-iw_l/2}\rfloor$, nested global-excess maximizers $T_{l,i}$ with thresholds $b_{l,i}=iDL_l$, and four shared palettes of size $P_l$ (shared crossing, two block palettes, reserve), taking $C$ large so $b_{l,k_l}\le \delta P_l/2$. In stage $i$, maintain local physical ranks with cap $w_l$ ($\le 2M_{l,i}2^{-w_l}$ cap departures by Lemma~\ref{lem:adv-volume}(3)), and pass copies of gap $<g_l$ (passed degree $\le 64a(4X+1)2^{g_l}$ by Lemma~\ref{lem:adv-clock}(5b), giving $\le 2^{100g_{l-1}}$ or $\le 2^{100G_1}$). Partition $[0,w_l)$ into $g_l$-cells ($\le 64a$ issues/cell, $D_{0,l}=64ap_l=o(P_l/C)$ by~\eqref{eq:adv-top-c1}) grouped into blocks of $m_l=\lceil ap_l/g_l\rceil$ cells ($O(g_l/a)$ blocks). Between-block issues use $64a$ private colors/block/stage ($O(k_l g_l)=O(P_l/C)$ total). For within-block issues, at block entry fix $E_x$ in the two block palettes containing missed designations ($\le\delta P_l/2$), prior stage issues ($\le D_{0,l}$), and prior receipts from issuers already reaching the block ($\le 64a$ by Lemma~\ref{lem:adv-clock}(2)), so $|E_x|\le\delta P_l$; permanently flag any designated local root whose actual block tree meets $T_{l,i+1}$ and divert flagged issues to the reserve. Unflagged issues use the first block palette via directed difference codes $S(E_y)\setminus S(E_x)$ (Lemma~\ref{lem:adv-dircode}(1), Lemma~\ref{lem:adv-field-pool}(3)) if $E_x\ne E_y$, and the second block palette split equitably over the $m_l$ cells outside $E$ if $E_x=E_y=E$. By~\eqref{eq:adv-top-c1} and $g_l<ap_l$, $P_l/m_l=\Omega(CXg_l/(ap_l^2))=\Omega(Ca)$, giving minimum initial menu $p_{\min,l}=\Omega(P_l g_l/(ap_l))$.

\paragraph{Local excess and closure.}
Within each block, colors form stars to unissued roots; Lemma~\ref{lem:adv-forward} over $O(g_l/a)$ blocks yields $Z_{\mathrm{block}}(W)\le Z_{\mathrm{leaf}}(W)+O(g_l)|W|$. Apply Lemma~\ref{lem:adv-leaf-asym} (first case, $m'=2$) before sampling in both block palettes: $g_l\ge aX^{1/100}$, $\log_2(2+\Delta_l)=O(g_l)$, $D_{0,l}\le 64X$, and by~\eqref{eq:adv-top-c1}, $aD_{0,l}/p_{\min,l}=O((ap_l)^3/(CXg_l))=O(g_l/C)$. Deleting $\le 1/8$ of each menu guarantees $Z_{\mathrm{leaf}}(S)=O(g_l)|S|$ for $|S|\le X^4$, and Lemma~\ref{lem:adv-allleaf} ($t=\lfloor X^4\rfloor$) extends this to all $W$ with error $\le 2^{-3X}$. For the reserve palette, flagging $\le 2P_l|T_{l,i+1}|$ roots gives $H_{\mathrm{res},l}=2P_l(1+\Delta_l)=2^{O(g_l)}$; since $D_{0,l}\le P_l/16$ and $P_l\ge Cg_l\gg \log_2 H_{\mathrm{res},l}+J$, Lemma~\ref{lem:adv-reserve-gen} bounds reserve hits on $T_{l,i+1}$ by $O(L_l)|T_{l,i+1}|$ (error $\le X^{-10}$).

Thus combined local excess on $W=T_{l,i+1}$ is $\le C_0 L_l|W|$ ($C_0$ absolute). Taking $D>4(C_0+1)$ and $C$ large, Section~\ref{sec:shared-crossing} and Lemma~\ref{lem:adv-volume}(3) ($w_l\ge 20J$) exclude every capacity overflow with total error $o(1)$ over $l_*\le J$ scales and $k_l=O(X)$ stages. Total colors are $O(aU)+\sum_{l<l_*}O(P_l)=O(aU\sum_{l\ge 0}(1+l)^{-5/4})=O(aU)$, and Lemma~\ref{lem:game} derandomizes the procedure.
\end{proof}

\subsection{Unified high-scale spaced-visit stages}\label{subsec:adv-spaced-stage}

We now present the high-scale spaced-visit degree-reduction stage for
$g/a \ge J^{100}$ (setting $E := Y$ with the varying-price joint queue).

\begin{theorem}[High-scale spaced-visit stage]\label{thm:adv-spaced-stage}
Fix ceilings $n \ge 2$, $a \ge 2$, a gap parameter $g$, and a ratio allowance
$V > 0$. Set $E := Y$, $Z_V = a V^2 / X$,
\[
  Q = 10 + \lceil 10J / \log_2(g/a) \rceil,
\]
and for sufficiently large absolute constants $C_4, C$ (chosen in the
non-circular order specified in the proof) define
\begin{equation}\label{eq:adv-sp-params}
\begin{aligned}
  L_\Sigma &= \lceil C_4 g Q J E \rceil, &
  m &= \left\lceil \frac{V^2 g}{X Q J Y} \right\rceil, &
  P &= \lceil C a V \rceil,\\
  H &= \Pow\!\left(\frac{X L_\Sigma}{a V m g}\right), &
  w &= H m g, &
  k &= \lceil 4X / w \rceil, &
  D_{\mathrm{iss}} &= 64a H m.
\end{aligned}
\end{equation}
Suppose that, for sufficiently large $X$:
\begin{enumerate}
  \item[\emph{(H1)}] $g / a \ge J^{100}$, $a \le X^{1/2}$, $g \le X^{1/2}$,
        and $a V \le X$.
  \item[\emph{(H2)}] $Z_V \ge Q J Y^2$.
  \item[\emph{(H3)}] $J^6 \le H \le X$, and the menu-slack inequalities hold:
        \begin{equation}\label{eq:adv-sp-slack}
          \frac{a V}{g Q J^4 Y^2} \ge X^{0.01}, \qquad
          \frac{X Q J Y}{V g} \ge X^{0.01}, \qquad
          \frac{a X}{V g^2} \ge J^4.
        \end{equation}
\end{enumerate}
Then on any adaptive input stream of arboricity at most $a$ and maximum degree
at most $\Delta = 2^{100 g}$, there exists a deterministic online procedure
using $O(a V)$ colors (with an absolute implied constant) that passes a substream of maximum degree at
most $64a(4X + 1)2^g$.
\end{theorem}

\begin{proof}
We build a randomized trial succeeding with probability $1-o(1)$ against every deterministic adaptive adversary and conclude via Lemma~\ref{lem:game}. Constants follow the acyclic order in Step~10, with $X$ sufficiently large thereafter.

\paragraph{Step 1: Widths and stage setup.}
By~(H1)--(H2), $Z_V\ge QJYE$, so $V^2 g/(XQJY)=Z_V g/(aQJY)\ge g/a\ge J^{100}$; thus $m=\Theta(V^2 g/(XQJY))\ge g/a\ge J^{100}$ and $\log_2 m\ge\log_2(g/a)$. Substituting into~\eqref{eq:adv-sp-params} gives
\begin{equation}\label{eq:adv-sp-widths}
\begin{aligned}
  H &\asymp \frac{C_4 X^2 Q^2 J^2 YE}{aV^3 g}, &
  \frac{D_{\mathrm{iss}}}{P} &= O\!\left(\frac{C_4 QJE}{CZ_V}\right) = O\!\left(\frac{C_4}{CY}\right), \\
  \frac{P}{gH} &\gtrsim \frac{C}{C_4}Y^2, &
  \frac{P}{mgQJY} &\asymp C\frac{aX}{Vg^2} \ge CJ^4.
\end{aligned}
\end{equation}
Also $w=Hmg=\Theta(XL_\Sigma/(aV))$ satisfies $20J\ll g\le w=O(C_4 X^{-0.01})X=o(X)$ by~\eqref{eq:adv-sp-slack}, so $k=\Theta(X/w)$ and $kL_\Sigma=\Theta(aV)=\Theta(P/C)$.

Run the non-overlapping local-rank Mode~II stages of Section~\ref{sec:shared-crossing} and Lemma~\ref{lem:adv-volume}(3) with capacities $M_i=\lfloor n2^{-iw/2}\rfloor$ ($M_k=0$) and nested global-excess maximizers $T_i$ at thresholds $b_i=iDL_\Sigma$ ($D$ chosen before $C$). Allocate $O(P)=O(aV)$ real colors in the global objective: a shared crossing palette ($P$), a main pool $[P_{\mathrm{pool}}]$ ($P_{\mathrm{pool}}=C_{\mathrm{pool}}P$), two stage-wide star palettes ($P$ each, for unequal fields and unequal root labels), and an unissued-root reserve palette ($P$). Taking $C$ large after $D$ gives $b_k=O((D/C)P)\le\varepsilon_0 P_{\mathrm{pool}}$ ($\varepsilon_0\in(0,1/8]$ small). Within stage $i$, run a weighted physical rank process (Lemma~\ref{lem:adv-clock}, cap $w$, reset to $0$) retaining all internal copies. Pass copies with pre-insertion gap $<g$ immediately (passed degree $\le 64a(4X+1)2^g$ across all $k=O(X/w)$ stages by Lemma~\ref{lem:adv-clock}(5b)). Direct remaining copies $x\to y$ (gap $\ge g$). Partition $[0,w)$ into $H$ bottom nodes of $m$ consecutive $g$-cells ($\le 64a$ issues/cell and $\le D_{\mathrm{iss}}=64aHm$ per stage by Lemma~\ref{lem:adv-clock}(2)); the binary dyadic tree on $[0,H)$ has $N\in\{1,2,4,\dots,H\}$ nodes at depth $\log_2 N$, each of $m_N=Hm/N$ cells.

\paragraph{Step 2: Range reservations and field pooling.}
For each $N\in\{1,2,4,\dots,H\}$, define
\begin{equation}\label{eq:adv-sp-ranges}
  \theta_N=\frac{1}{J}+\frac{N}{H}+\frac{1}{Y}\min\!\left(1,\frac{J^3 N}{H}\right),\qquad
  p_N=\lceil P(\theta_N+1/N)\rceil,\qquad
  \rho_N\asymp \frac{c\theta_N}{JY},
\end{equation}
taking $\rho_N$ rational within a factor of $2$ ($c>0$ small). Since $H\le X<2^J$, at most $J$ depths exist and at most $4Y$ lie in $[H/J^3,H]$, so $\sum_N\theta_N=O(1)$, $\sum_N p_N=O(P)$, $p_H=\Theta(P)$, $p_{2N}/p_N=\Theta(1)$, and $\rho_{2N}/\rho_N=\Theta(1)$.

Apply Lemma~\ref{lem:adv-field-pool} to $[P_{\mathrm{pool}}]$ with fixed external miss field $E(v)\subseteq[P_{\mathrm{pool}}]$ ($|E(v)|\le b_k\le\varepsilon_0 P_{\mathrm{pool}}$). Route $E(x)\ne E(y)$ to the unequal-field star palette via directed difference codes on encodings of $E(v)$ (Lemma~\ref{lem:adv-dircode}(1), Lemma~\ref{lem:adv-field-pool}(3); menus $\Omega(P)$ for small $\varepsilon_0$), and equal fields with unequal root ($N=1$) labels to the unequal-root-label star palette. Within each fixed field $E$, order $[P_{\mathrm{pool}}]\setminus E$ linearly; each vertex $x$ allocates disjoint contiguous ranges from $[P_{\mathrm{pool}}]\setminus E(x)$:
\begin{itemize}
  \item For each full-range palette at depth $N$ (separate palettes per parity when tested, cross-child, and unequal child labels in each child offset), assign an initial range of length $p_N$; at each subsequent visit, keep it if $x$ made $<\xi p_N$ actual issues in it, else permanently retire it and allocate the next unused $p_N$-range.
  \item For the narrow bottom palette ($N=H$, equal bottom labels, split by parity), assign one fixed range of length $p_H$ partitioned equitably into $m$ cell groups $D_1,\dots,D_m$ of size $p=\lfloor p_H/m\rfloor$, plus the static exception ranges of Lemma~\ref{lem:adv-visit-masks}(4c).
\end{itemize}
Because each retirement costs $\ge\xi p_N$ actual issues, total reserved colors at $x$ are $O(\sum_N p_N)+D_{\mathrm{iss}}/\xi+O(P)=O(P)$ (as $D_{\mathrm{iss}}/P=O(C_4/(CY))=o(\xi)$), fitting inside $(1-\varepsilon_0)P_{\mathrm{pool}}$ for large $C_{\mathrm{pool}}$. Identify indexed colors by $(\text{range start},\text{offset})$ ($\mathrm{poly}(X)$ pairs) and require equal fields and active range indices on both endpoints (otherwise the parent handles the edge). By Lemma~\ref{lem:adv-field-pool}(1)--(2), legality holds globally and real-color local excess equals the sum of indexed-palette excesses. Permanently flag any designated local root in $[P_{\mathrm{pool}}]$ or the stage-wide star palettes whose actual tree meets $T_{i+1}$, diverting flagged issues to the reserve.

\paragraph{Step 3: Elementary depths (\texorpdfstring{$N\le J^4$}{N <= J\^{}4}) and tested pipeline (\texorpdfstring{$N>J^4$}{N > J\^{}4}).}
At \emph{elementary depths} ($N\le J^4$), omit parity splitting, visit/calendar masks, queues, and induction; labels record only active range indices ($O(J)$ bits). Impose permanent direct bars at node tops (Lemma~\ref{lem:adv-dircode}(2), Lemma~\ref{lem:adv-forward}): $\le 64aN$ direct bars and forwarded starts per vertex (Lemma~\ref{lem:adv-clock}(2)). Prior issues in a retained range cost $\le\xi p_N$, current-visit issues cost $\le D_{\mathrm{iss}}/N=o(p_N)$ ($p_N\ge P/N$), and $64aN=O(aJ^4)=o(p_N)$ (as $p_N\ge P/J$ and~\eqref{eq:adv-sp-slack}), leaving menus $\Omega(p_N)$ and $Z_{\mathrm{elem}}(S)\le Z_{\mathrm{leaf}}(S)+(a+64aN)|S|$ with $aN=o(g)$ by~(H1).

At \emph{tested depths} ($N>J^4$, including $N=H\ge J^6$), monitor the joint density bound $\sum_{\mathrm{tested}}Z(S)\le L_\Sigma|S|$ (stopping before rank cleanup on any first violation) and split each palette by node-index parity so every active visit after the first follows an inactive node. Fix small $\delta,\kappa>0$. For each tested palette and field $E$, sample static visit masks $A_1,\dots,A_N$ of density $\rho_N$ (Lemma~\ref{lem:adv-visit-masks}), spacing $d_N=2^{\lfloor\log_2(\kappa/\rho_N)\rfloor}$ ($u_N=\lceil N/d_N\rceil=O(1+\rho_N N)$; note $\rho_N\ge c/(J^2Y)$ implies $d_N\le(\kappa/c)J^2Y\ll J^4<N\le H$, so $d_N\mid H$), and enforce the unissued-root star-per-visit rule and permanent direct bars at visit tops ($\le 64a$/visit). Pool the rank cuts of each tested palette across all fields $E$ and retired ranges (valid by Lemma~\ref{lem:adv-field-pool}(2)) at threshold $C_2 L_\Sigma$ every $\lambda_{\mathrm{cut}}=\lceil L_\Sigma/a\rceil$ visits, placed at distinct integer residues across all $O(J)$ tested palettes in the first half of the preceding inactive gap (so $m_{\mathrm{cut}}=1$ stage-wide, $\Delta_\gamma=0$). Applying Lemma~\ref{lem:adv-tested-mask-pipeline} (and Lemma~\ref{lem:adv-rankcut}(1) across the stage-wide pooled cuts):
(i) all rank-cut demands across stage $i$ incur rank-volume cost $\le(4/C_2)F_i$ and leave every crosser with $O(C_2 L_\Sigma) = O(L_\Sigma)$ permanent group bars (for fixed $C_2$);
(ii) the retained record $S_i(v)\cup F_i(v)$ has size $B=O(L_\Sigma)$, and the weighted future-mask veto (Lemma~\ref{lem:adv-visit-masks}(3a)) deletes a small constant menu fraction while deterministically bounding offers in any target mask $A_j$ on behalf of $v$ by
\begin{equation}\label{eq:adv-sp-TN}
  T_N = O\bigl((\rho_N L_\Sigma+a)\ln(2J/\rho_N)\bigr) = O\bigl((\rho_N L_\Sigma+a)Y\bigr).
\end{equation}

\paragraph{Step 4: Menu availability, narrow exceptions, and probability caps.}
For permanent bars ($O(aN+L_\Sigma)$ per vertex):
\begin{itemize}
  \item \emph{Full tested ranges ($N>J^4$, size $p_N$):} by $p_N\ge\max(PN/H,P/J)$, $\rho_N\ge c/(J^2Y)$, $m\ge J^{100}$, \eqref{eq:adv-sp-widths}, and~\eqref{eq:adv-sp-slack},
        \begin{equation}\label{eq:adv-sp-an}
          \frac{aN}{\rho_N p_N}=O\!\left(\frac{C_4 J^2}{cCm}\right)=o(1),\qquad
          \frac{L_\Sigma}{\rho_N p_N}=O\!\left(\frac{C_4 gQJE\cdot J^3 Y}{cCaV}\right)=O\!\left(\frac{C_4}{cC}X^{-0.01}\right)=o(1).
        \end{equation}
  \item \emph{Narrow bottom range ($N=H$, $p=\lfloor p_H/m\rfloor$):} by~\eqref{eq:adv-sp-widths}, $aH/p=O(D_{\mathrm{iss}}/P)=O(C_4/(CY))$ and $L_\Sigma/p=O(C_4/(CJ^4))=o(1)$, so total permanent bars are $\le\xi_0 p$ for large $C$ ($\xi_0$ from Lemma~\ref{lem:adv-visit-masks}(4)). Apply the narrow exception rule of Lemma~\ref{lem:adv-visit-masks}(4c): mark group $\iota\in[m]$ exceptional at visit $i$ if permanent bars in $D_\iota$ meet $A_i\cap D_\iota$ in $\ge\delta\rho_H p$ colors ($<k_0=\lceil\kappa/\rho_H\rceil$ exceptional visits per group). Include $0$ or the exception ordinal $\ell\in[k_0-1]$ per group in the bottom-node label ($O(mY)$ bits) and route agreeing $(\iota,\ell)$ pairs to a dedicated star palette of $\Theta(\rho_H p)$ colors ($O(mk_0\rho_H p)=O(P)$ total per field; each vertex uses a given $(\iota,\ell)$-palette in at most one visit, giving pure stars with $\le D_{\mathrm{iss}}$ total issues).
\end{itemize}
Enforce the cumulative weighted-probability veto of Lemma~\ref{lem:adv-visit-masks}(4a) with $\eta=1/8$: retirement keeps $\sum_{c\in D}U_x(c)\le 17\xi p_N\le\xi_0 p_N$ in full ranges, and $64aH=D_{\mathrm{iss}}/m$ keeps $\sum_{c\in D_\iota}U_x(c)$ bounded by $O(C_4 p / (CY)) \le \xi_0 p$ in narrow groups. Single-visit issues satisfy $(D_{\mathrm{iss}}/N)/(\rho_N p_N) = O(C_4 J^3/(cCN)) = o(1)$ and $64a/(\rho_H p) = O(C_4 J/(cCH)) = o(1)$ ($N>J^4$, $H\ge J^6$), so Lemma~\ref{lem:adv-visit-masks}(4a)--(4b) deletes at most $(6\kappa+4\delta)\rho_N p_{\mathrm{dom}}$ options ($p_{\mathrm{dom}}\in\{p_N,p\}$) and maintains cumulative conditional sum $\le 1/8$ per vertex and tested color. Apply the singleton issuer filter of Lemma~\ref{lem:adv-singleton}(1) ($k_{\mathrm{sing}}=\lceil aX^{0.002}\rceil$, giving $O(a)$ star coincidences per issuer pair) and the moving-radius leaf filter of Lemma~\ref{lem:adv-leaf-moving} (deleting $\le 1/8$). By~\eqref{eq:adv-sp-slack}, $p=\Omega(CaX^{0.01})$, so $\rho_N p_{\mathrm{dom}}\gg aX^{0.002}$, $\rho_N^2 p_{\mathrm{dom}}\gg J$, and $\rho_N B\gg J$, leaving $p_{\mathrm{use}}=\Omega(\rho_N p_{\mathrm{dom}})$ usable options (and $\Omega(p_N)$ at elementary depths).

\paragraph{Step 5: Depth split, labels, calendars, and spaced induction.}
Split tested depths into $\mathcal{G}_1=\{N:J^4<N\le H/J^3\}$ and $\mathcal{G}_2=\{N:H/J^3<N\le H\}$, putting $u(\mathcal{G}_j)=\max_{N\in\mathcal{G}_j}u_N$. For $N\in\mathcal{G}_1$, $\theta_N\le 2/Y$, $u(\mathcal{G}_1)=O(1+cH/(\kappa J^4Y^2))$, and $\rho_N p_N\gtrsim cP/(J^3Y)$, so $g\,u(\mathcal{G}_1)/(\rho_N p_N)=o(1)+O(C_4/(\kappa CJY^3))$ by~\eqref{eq:adv-sp-widths}--\eqref{eq:adv-sp-slack}; for $N\in\mathcal{G}_2$, $1/Y\le\theta_N\le 3$, $u(\mathcal{G}_2)=O(1+cH/(\kappa JY))$, and $\rho_N p_N\gtrsim cP/(JY^3)$, giving $g\,u(\mathcal{G}_2)/(\rho_N p_N)=o(1)+O(C_4/(\kappa C))$. Also $gQJ^2+J=o(\rho_N p_N)$ and $mY=o(\rho_H p_H)$.

At each tested depth-$N$ visit (in the latter half of the preceding inactive node, after cleanup and group cuts), each actor records its active range indices (and narrow exception tuple at $N=H$), greedily chooses a deterministic \emph{separate number} distinct from all numbers already chosen for that visit by actors reachable in the current history via walks of $\le 12u(\mathcal{G}_j)$ physical steps and $\le 2R_*+2$ steps in $\mathcal{G}_j$'s mutual-visibility graph $K$ (Step~6; $\log_2(2+\Delta(K))=O(gQJ)$, $R_*=\lceil 16\log_2(2\lceil X^3\rceil+2)\rceil=O(J)$), and draws an independent uniform fresh word of $R_N=\lfloor c_0\rho_N p_N\rfloor$ bits ($c_0>0$ small). The separate number uses $O(g\,u(\mathcal{G}_j)+gQJ^2)$ bits, so taking $C$ large after $C_4,\kappa,c_0$ fits all deterministic fields inside $c_0\rho_N p_N$ bits and ensures $R_N\ge C_{\mathrm{ind}}(gu_N+J)$. Per field $E$, fix static structures in order: (i) directed difference codes (Lemma~\ref{lem:adv-dircode}(1)) on label strings of length $O(c_0\rho_N p_N)$ (tested) and $O(J)$ (elementary); (ii) ancestor-aware calendar masks (Lemma~\ref{lem:adv-calendar}) on the central-interval forest $\mathcal{F}_{\mathrm{int}}$ of Lemma~\ref{lem:adv-spaced-ind} for all $\exp(O(c_0\rho_N p_N+J))$ code menus; and (iii) static visit masks (Lemma~\ref{lem:adv-visit-masks}(1)) on calendar-surviving menus (choosing $c_0$ small so the menu-failure sum is $<1/8$).

We verify~\eqref{eq:adv-spaced-cond} of Lemma~\ref{lem:adv-spaced-ind} at every $N>J^4$ (with $D_{\mathrm{ph}}=110g$ from Lemma~\ref{lem:adv-clock}(6) and $m_N g h_i\ge mg\gg J$): taking $r_{\mathrm{ind}}=\max(2,\lceil 2\log_2 H/\log_2 m\rceil)\le Q$ gives $h_{i-1}/h_i\le 2\sqrt{m}$, and hence $m_N d_N h_i/h_{i-1} \ge \frac{1}{2}\sqrt{m}\,d_N \ge \frac{1}{2}J^{50}d_N \gg C_{\mathrm{ind}}$.
Since $12u(\mathcal{G}_j)\ge 8u_N$, Lemma~\ref{lem:adv-spaced-ind} (permanent synchronizing links costing $o(F_i)$) guarantees, with probability $1-2^{-\Omega(X)}$, color threshold $b_N=O(J)$ and common-class cap $M-1$ per tested palette with
\begin{equation}\label{eq:adv-sp-M}
  \log_2(2+M)=O(gQJ).
\end{equation}

\paragraph{Step 6: Joint transfer queue and visibility.}
Merge all $O(J)$ tested palettes of stage $i$ into one chronological loss word over $\mathcal{C}=\bigsqcup_{\mathrm{tested}}\mathcal{C}_k$ (excluding elementary and narrow-exceptional palettes). By Lemma~\ref{lem:adv-queues}(2) and~\eqref{eq:adv-sp-M}, $b=\sum b_N=O(J^2)$ and $\log_2(2+M)+(b+1)J=O(gQJ)$ (as $g\ge aJ^{100}\gg J^2$). Set $h_0=\lceil C_h J\rceil$ and $B_q=\lceil C_B QJ\rceil\ge 64h_0$ ($H_w\le H\le X$, $u_{\mathrm{virt}}=E_{\mathrm{occ}}=0$), and apply Lemma~\ref{lem:adv-queues}(4) with $\phi(l)=1+(\ln(l/J^{12}))_+$, $h_l=h_0+\lfloor l/100\rfloor$, $A_q=\lceil C_A g\rceil$, and $D_q=\lceil C_D(\log_2(2+M)+(b+1)J+g)\rceil=O(gQJ)$: for $N>J^{12}$, $\rho_N N\gg\sqrt{N}$; single-visit conditional sums at $x$ are $O((D_{\mathrm{iss}}/N)/(\rho_N p_N))=O(J/(\rho_N N))$ (full) and $O(a/(\rho_H p))=O(J/(\rho_H H))$ (narrow); and $d_N$-spacing caps positive-sum visits in $k'$ consecutive positions by $O(1+\rho_N k')$. Lemma~\ref{lem:adv-queues}(1) gives $B_*=O((b+1)J+A_q Y+D_q/B_q)=O(gY)$.
Thus $B_*=O(gE)$, and a first paid-list overflow at $N_*$ ($\log_2(2+N_*)=O(gQJ)$) occurs with probability $\le 2^{-\Omega(X)}$. Call a member \emph{visible} in $c$ when $q_c<2B_q$, and maintain permanent bidirectional rank links from paid tags to paid members and from visible members to their current roots with allowance $D_{\mathrm{pay}}=O(gQJ)$ (volume $o(F_i)$ by Lemma~\ref{lem:adv-queues}, Lemma~\ref{lem:adv-clock}(4c)). Since $m\ge J^{100}\gg QJ$, the fine-choice threshold is separated from any earlier active visit top by $\ge\frac{1}{2}m_N g>2D_{\mathrm{pay}}$. Permanent visible lists have log size $O(gQJ)$, and the mutual-visibility graph $K$ for $\mathcal{G}_j$ (joining two vertices once each has been visible in a common color tree of $\mathcal{G}_j$ since joining) satisfies $\log_2(2+\Delta(K))=O(gQJ)$, justifying Step~5.

\paragraph{Step 7: Small-set charging (\texorpdfstring{$|S|\le\lceil X^3\rceil$}{|S| <= ceil(X\^{}3)}).}
Fix a prefix, group $\mathcal{G}_j$ ($u=u(\mathcal{G}_j)$), and $|S|\le\lceil X^3\rceil$. In each color $c$ of $\mathcal{G}_j$, concatenate paths on $S$ across mergers (one joining edge per hit, degree $\le 2$ per vertex per color), revealing edge $vw$ (hit time $t$) to $\mathcal{G}_j$'s analysis graph once both $v,w$ have been visible in $c$ since $t$. Unrevealed edges have an invisible endpoint at the prefix, costing $\le 2B_*|S|$. Apply Lemma~\ref{lem:adv-reference} ($R_*=\lceil 16\log_2(2\lceil X^3\rceil+2)\rceil\ge 4\ln|S|$): each revealed edge agrees on a reference $z$ with probability $\ge 1/2$, and each $v\in S$ uses $O(J)$ references in expectation. For an agreeing edge $vw$ (color $c$, depth $N$, hit time $t$, ball-entry times $\tau_v,\tau_w$):
\begin{enumerate}
  \item \emph{$\tau_v,\tau_w>t$:} before $\max(\tau_v,\tau_w)$, some endpoint was not yet visible in $c$ since $t$, hence was invisible at its own entry cut, costing $\le 2B_*$ edges per $(v,z)$ across $\mathcal{G}_j$.
  \item \emph{$\min(\tau_v,\tau_w)\le t$:} let $\sigma_v$ be the first time $v$ reaches $z$ by $\le 1$ actual contact in $\mathcal{G}_j$ ($\le 2u$ physical steps) plus $\le R_*$ steps of $K$ (similarly $\sigma_w$); then $\sigma_v,\sigma_w\le t$. At least one input actor of the $c$-meeting chose its separate number strictly before its endpoint's $\sigma$ (else at the later choice, the two input paths ($\le u$ each), contacts ($\le 2u$ each), and $K$-paths ($\le R_*$ each) would join the two input actors within $6u\le 12u$ physical and $2R_*$ $K$-steps, contradicting equal separate numbers). At the cut just before that early endpoint's $\sigma$ (one cut per $(v,z)$), its current $c$-root lies between the visit's fine-choice threshold and visit top:
        \begin{itemize}
          \item if $v$ is invisible in $c$ at that cut: $\le 2B_*$ edges across $\mathcal{G}_j$;
          \item if $v$ is visible, its $c$-root lies within rank distance $D_{\mathrm{pay}}$ of $v$, selecting $\le 1$ visit per tested palette (by separation $>2D_{\mathrm{pay}}$). If $v$ is inherited, \eqref{eq:adv-sp-TN} charges $\le 2T_N$ edges; if only $v$ is early (personal) and $w$ is non-early inherited, then $w$'s input actor is unique for $(v,z)$ in that visit (two such actors would lie within $6u$ physical and $2R_*$ $K$-steps), so Lemma~\ref{lem:adv-singleton}(1) and direct copies charge $O(a)$ edges;
          \item doubly personal edges are charged in Step~8.
        \end{itemize}
\end{enumerate}
Summing over both groups and taking expectations (using $J\sum_N\rho_N Y=c\sum_N\theta_N=O(c)$, $B_*=O(gE)$, and $aJ^2Y=o(g)$ by~(H1)) bounds all non-personal tested hits on $S$ by
\begin{equation}\label{eq:adv-sp-nonpers}
  O\!\left(JB_*+J\sum_{N>J^4}(T_N+a)\right)|S|
  =\bigl(O(gJE)+O(cL_\Sigma+aJ^2Y)\bigr)|S|
  \le \frac{1}{8}L_\Sigma|S|
\end{equation}
for $c$ small and then $C_4$ large.

\paragraph{Step 8: Moving-radius leaves.}
In every tested, elementary, narrow-exceptional (combined), and stage-wide star palette, apply Lemma~\ref{lem:adv-leaf-moving} with $M'=\max(2,\lfloor\sqrt{g/a}\rfloor)$ and $R'=1+\lceil 4J/\log_2 M'\rceil=O(Q)$ (note $aM'J^3+J^2=o(g)$ by $g/a\ge J^{100}$). For $|S|\le X^4$, leaf excess is $O(Q(g+aD_{\mathrm{iss}}/p_{\mathrm{use}}))|S|$:
in full tested, elementary, and stage-wide palettes, $aD_{\mathrm{iss}}/p_{\mathrm{use}}=O((C_4/(cC))aJ^3)=o(g)$, giving $O(gQJ)|S|$ summed over $O(J)$ palettes; in the narrow bottom palette and all narrow-exceptional palettes combined ($p_{\mathrm{use}}=\Omega(\rho_H p_H/m)$), substituting $m=\Theta(Z_Vg/(aQJY))$ into~\eqref{eq:adv-sp-widths} cancels $Z_V,a,Q,Y$ to give $aD_{\mathrm{iss}}m/(\rho_H p_H)=O((C_4/(cC))gJE)$ and hence leaf excess $O((1/(cC))L_\Sigma)|S|$. Direct personal copies add $O(aJ)|S|=o(g)|S|$ and elementary forwarding adds $O(aJ^4)|S|=o(g)|S|$ per palette. Lemma~\ref{lem:adv-allleaf} ($t=\lceil X^3\rceil$, error $\le 2^{-3X}$/palette) extends all bounds to arbitrary $W$, totaling $\le\frac{1}{8}L_\Sigma|W|$ for $C_4,C$ large.

\paragraph{Step 9: All sets, reserve, and stage closure.}
Apply Lemma~\ref{lem:adv-discovery} jointly to all tested palettes with $b'=B_*=O(gE)$, $\log_2(2N_0)=O(gQJ)$, $t=\lceil X^3\rceil$, and $D_s\le\frac{1}{4}L_\Sigma$ from Steps~7--8. For a description with $l$ starts and $u$ marks ($s'=l+u$), offline outdegree-$a$ orientation charges identified tails $\le as'$; an unidentified tail hits two identified sides at depth $N$ only if it represents an identified $v$ in that color ($\le D_{\mathrm{iss}}$ personal issues plus $\le NT_N$ subsequent changes across $N$ visits by~\eqref{eq:adv-sp-TN}), giving predictable hit sum $\le E_0 s'$ where
$E_0=O\bigl(a+\sum_{N>J^4}a(D_{\mathrm{iss}}+NT_N)/p_{\mathrm{use}}\bigr)$.
Step~8 bounds $\sum aD_{\mathrm{iss}}/p_{\mathrm{use}}=o(L_\Sigma)$; for $aNT_N/p_{\mathrm{use}}$, \eqref{eq:adv-sp-an} gives $o(1)\sum T_N=o(L_\Sigma)$ in full ranges, while at the narrow bottom $aH/(\rho_H p)=O(C_4J/(cC))$ and $T_H=O((c/J)L_\Sigma+aY)$ give $O((C_4/C)L_\Sigma+(C_4/(cC))aJY)=o(L_\Sigma)$ for large $C$. By Lemma~\ref{lem:adv-discovery}(2) (error $\le 2^{-3X}$), adding $\le 1$ for a putative stopping draw gives
$\sum_{\mathrm{tested}}Z(W)\le\bigl(B_*+\frac{1}{4}L_\Sigma+2+O(X/\lceil X^3\rceil+gQJ+E_0)\bigr)|W|<L_\Sigma|W|$
for $C_4,C$ large, ruling out a first density stop.

In the reserve palette (size $P$), flagging $\le O(P)|T_{i+1}|$ roots gives $H_{\mathrm{res}}=O(P(1+\Delta))=2^{O(g)}$; since $D_{\mathrm{iss}}\le P/16$ and $P\gg g+J$, Lemma~\ref{lem:adv-reserve-gen} bounds reserve hits on $T_{i+1}$ by $O(a+g+J)|T_{i+1}|=o(L_\Sigma)|T_{i+1}|$ (error $\le X^{-10}$). Stage-$i$ rank-volume charges total $\le F_i/4+(4/C_2)F_i+o(F_i)$, so large $C_2$ satisfies~\eqref{eq:adv-vol-budget} and Lemma~\ref{lem:adv-volume}(3) gives $F_i\le 2M_i$ and $\le 2M_i 2^{-w}$ cap departures. Since total local excess on $W=T_{i+1}$ is $O(L_\Sigma)|W|$ and $w\ge 20J$, Section~\ref{sec:shared-crossing} excludes capacity overflow for large $D$.

\paragraph{Step 10: Acyclic constant order and derandomization.}
Fix constants in order: (1) polynomial degree bounds and constants of Lemmas~\ref{lem:adv-clock}(6), \ref{lem:adv-calendar}, \ref{lem:adv-spaced-ind}, \ref{lem:adv-queues}; (2) $C_2$ large; (3) small $\delta,\kappa$ and Lemma~\ref{lem:adv-visit-masks} constants, then $c$, then $c_0,\xi$; (4) $C_4$ large for~\eqref{eq:adv-sp-nonpers} and Steps~8--9; (5) $D$ large; (6) $C,C_{\mathrm{pool}}$ large; finally $X$ large. All tests read strictly pre-draw history (density stops before cleanup, matching stops on word arrival, queue stops on pre-draw trees). Summing errors over $k=O(X)$ stages and $O(J)$ palettes gives $o(1)$, and Lemma~\ref{lem:game} yields the deterministic procedure.
\end{proof}

We now instantiate Lemma~\ref{lem:adv-top-scales} and Theorem~\ref{thm:adv-spaced-stage} for our two high-scale degree-reduction regimes.

\begin{corollary}[Outer spaced-visit reduction for \texorpdfstring{$J^{10000} \le a \le X^{0.13}$}{J\^{}10000 <= a <= X\^{}0.13}]\label{cor:adv-outer-t1}
For ceilings $n \ge 2$ and $J^{10000} \le a \le X^{0.13}$ (with $X$ sufficiently
large), there exists a deterministic online procedure using $O(aq)$ colors that
permanently colors a substream of any adaptive input of arboricity at most $a$
and passes the remaining copies on arrival to a subsequent procedure, such that
the passed multigraph has maximum degree at most $2^{100 a J^{100}}$.
\end{corollary}

\begin{proof}
Set $U_{\mathrm{out}}=q/Y$, $G_1=\lceil X/U_{\mathrm{out}}^{3/2}\rceil\asymp X^{1/4}J^{3/4}Y^{3/2}$, and $G_0=aJ^{100}$. By $J^{10000}\le a\le X^{0.13}$, we have $G_1/a\ge X^{0.12}\ge X^{1/100}$, $aU_{\mathrm{out}}^2/X=a/(JY^2)\ge J^{9000}\ge J^3$, $aU_{\mathrm{out}}\le X^{0.63}\le X$, and $G_0\ll G_1\ll X^{1/2}$. First apply Lemma~\ref{lem:adv-top-scales} with $U=U_{\mathrm{out}}$ ($O(aq/Y)$ colors, passed degree $\le 2^{100G_1}$). Then halve $g$ from $G_1$ down to $G_0$ (clipping the last step to $G_0$), invoking Theorem~\ref{thm:adv-spaced-stage} on disjoint palettes with $E=Y$ and $V=U_{\mathrm{out}}\sqrt{Q}\,Y/J=X^{1/2}J^{-3/2}\sqrt{Q}=O(U_{\mathrm{out}})$ (where $Q=10+\lceil 10J/\log_2(g/a)\rceil=O(J/Y)$). At every $g\in[G_0,G_1]$:
\emph{(H1)} $g/a\ge J^{100}$, $a\le X^{0.13}$, $g\le G_1\le X^{1/2}$, $aV\le X$;
\emph{(H2)} $Z_V=aV^2/X=aQ/J^3\ge QJ^{9997}\ge QJY^2$;
\emph{(H3)} $H\asymp C_4 X^{1/2}Q^{1/2}J^{13/2}Y^2/(ag)$ lies in $[J^6,X]$ (since $ag\le O(X^{0.38}J^{3/4}Y^{3/2})$ gives $H\gtrsim X^{0.12}$, while $g\ge aJ^{100}$ and $a\ge J^{10000}$ give $H\le X^{1/2}$), and~\eqref{eq:adv-sp-slack} holds via $aV/(gQJ^4Y^2)\gtrsim (a/(JY^2))X^{1/4}/J^7\ge X^{0.01}$, $XQJY/(Vg)\gtrsim QJY\sqrt{U_{\mathrm{out}}}\ge X^{0.01}$, and $aX/(Vg^2)\gtrsim a/(JY^2)\ge J^4$.
Each scale $g$ passes degree $\le 64a(4X+1)2^g\le 2^{100g'}$ into the next scale $g'\ge g/2$ (and $\le 2^{100G_0}$ at $G_0$). Since $t=\lfloor\log_2(g/a)\rfloor$ drops by $1$ per step, $\sum_g\sqrt{Q}=O(\sum_{t=1}^J(1+\sqrt{J/t}))=O(J)$, giving total cost $O(aU_{\mathrm{out}})+\sum_g O(aV)=O(aq/Y)+O(aU_{\mathrm{out}}(Y/J)J)=O(aq)$.
\end{proof}

\subsection{Larger subdivisions at bounded depth}\label{subsec:adv-subdiv-bounded}

At lower degree scales where a fixed-depth $m'$-ary subdivision separates all
cells in $O(1)$ levels, two palettes per depth suffice with a single extra
child-entry bar.

\begin{lemma}[Larger subdivisions at bounded depth]\label{lem:adv-subdiv-bounded}
Let $n \ge 2$ and $a \ge 2$ be ceilings on vertex count and arboricity, and
consider an adaptive input stream of arboricity at most $a$ and maximum degree
at most $\Delta = 2^{100 g}$, where $J \le g \le X^{0.4}$. Fix a ratio parameter
$U > 0$, stage increment $L \ge \max(a, g)$, cell width $s_{\mathrm{cell}} \ge 1$,
and branching integer $m' \ge 2$ with $\log_2 m' \ge c_m J$ (for a fixed
constant $c_m \in (0, 1]$), and set
\[
  P = \lceil C a U \rceil, \qquad
  w = \left\lceil \frac{X L}{a U} \right\rceil, \qquad
  k = \left\lceil \frac{4X}{w} \right\rceil, \qquad
  t = \left\lceil \frac{X}{a U} \right\rceil,
\]
with $C$ sufficiently large. Assume $a U = O(X)$, $20J \le w \le X$,
$1 \le s_{\mathrm{cell}} \le w$, $w / s_{\mathrm{cell}} = O(U)$, and that
$a J^3 + g J = O(L)$ with
\begin{align*}
  (a m' + a J^3 + g J)\!\left(1 + \frac{X}{a U}\right) &= O(a U), &
  (a + g)(k + h_A) &= O(a U),
\end{align*}
where $h_A = \lceil 1 + X/(aU) + X/(s_{\mathrm{cell}} U) \rceil$.
Then there exists a deterministic online procedure using $O(aU)$ colors (with
implied constant depending on $c_m$) that
permanently colors a substream and passes all copies of pre-insertion rank gap
strictly below $s_{\mathrm{cell}}$ (which form a multigraph of maximum degree at
most $64a(4X + 1)2^{s_{\mathrm{cell}}}$).
\end{lemma}

\begin{proof}
Set $W_{\mathrm{leaf}} = a J^3 + g J$; the hypothesis $(a m' + W_{\mathrm{leaf}})(1 + X/(aU)) = O(aU)$ implies $aU \gg \max(g, J)$.

\paragraph{Stage structure and \texorpdfstring{$m'$}{m'}-ary subdivision.}
Run local-rank Mode~II stages (Section~\ref{sec:shared-crossing}, Lemma~\ref{lem:adv-volume}(3)): $M_i=\lfloor n2^{-iw/2}\rfloor$ ($M_k=0$), nested maximizers $T_i$ at $b_i=iDL$ ($D$ fixed before $C$), and three main palettes of size $P$: shared crossing, main stage-entry star, and reserve; $kL=\Theta(aU)=\Theta(P/C)$ gives $kDL\le P/256$ for large $C$. In stage $i$, local physical ranks with cap $w$ yield $\le 2M_i2^{-w}$ cap departures (Lemma~\ref{lem:adv-volume}(3)). Partition $[0,w)$ into $s_{\mathrm{cell}}$-rank cells, passing gaps $<s_{\mathrm{cell}}$ (passed degree $\le 64a(4X+1)2^{s_{\mathrm{cell}}}$ by Lemma~\ref{lem:adv-clock}(5b)). Remaining copies are issues $x\to y$ across cells ($\le 64a$/cell, $D_0=64a\lceil w/s_{\mathrm{cell}}\rceil=O(aU)=O(P/C)$ per stage by Lemma~\ref{lem:adv-clock}(2)).

Build the balanced $m'$-ary tree of cell intervals on $[0,w)$ down to single cells: its depth is $D_{\mathrm{dep}}=\lceil\log_{m'}\lceil w/s_{\mathrm{cell}}\rceil\rceil=O(1/c_m)=O(1)$. At each $0\le j<D_{\mathrm{dep}}$, allocate two auxiliary palettes of size $P$ outside the main objective, each with earlier-entry sets $U_i$ maximizing $J_{\mathrm{p}}(A)-b|A|$ over $A\supseteq T_i$ at $b=\lfloor P/1024\rfloor$, stopping on any first violation of $J_{\mathrm{p}}(S)\le(b/2)|S|$ (Section~\ref{sec:label-shadow}: $|U_i|\le 2|T_i|$, $\le b$ missed designations, unique unissued root at highest index via Lemma~\ref{lem:label-root}). Total colors are $O((1+D_{\mathrm{dep}})P)=O(aU)$.

At entry to stage $i$ and to each child interval (processing skipped intervals in increasing rank order), draw a fresh uniform $\lfloor c_0 P\rfloor$-bit label ($c_0>0$ small), and fix static directed difference codes $A_z$ with $|A_{z'}\setminus A_z|\ge P/8$ (Lemma~\ref{lem:adv-dircode}(1)). Route $x\to y$ to the main star palette ($A_{z_y}\setminus A_{z_x}$) if stage labels differ; otherwise descend from level $0$: at depth $j$, use the first auxiliary palette (full menu $[P]$) if $x,y$ lie in different children, the second auxiliary palette ($A_{z_y}\setminus A_{z_x}$) if in the same child with unequal child labels, else descend. In auxiliary palettes at stage $i$, divert to the main reserve if either endpoint lies in $U_{i+1}$; otherwise exclude missed designations ($\le b$), prior stage-$i$ issues ($\le D_0$), trees meeting $U_{i+1}$ ($\le b$ by Lemma~\ref{lem:adv-departure}(1)), and---in the second palette---the \emph{extra child-entry bar}: upon entering a child, bar colors received earlier in that parent from issuers already at/past that child ($\le 64a$ by Lemma~\ref{lem:adv-clock}(2)). Menus retain $\Omega(P)$ options; apply Lemma~\ref{lem:adv-leaf-basic} in the main star and second auxiliary palettes (per parent) before uniform sampling (uniform directly in the first), giving conditional probability $O(1/P)$ per option.

\paragraph{Auxiliary density, main excess, and closure.}
Fix an auxiliary palette at depth $j$. For $|S|\le X$, list $x$ before its parent-interval draw at stage $i$ if $x$ is the stage-$i$ root of an actual tree meeting $S$ in some color. By Lemma~\ref{lem:label-repeat}, each $(v,c,i,I)$ yields $\le 1$ listing ($\le Pkw|S|=O(X^3)$ total), and each repeat occurs with probability $\le 2^{-c_0P/2}$, bounding total entries in nonsingleton equal-label groups by $O((1+X/P)|S|)$ simultaneously for all $|S|\le X$ (error $O(X^{-10})$, group sizes $\le O(X^2)\le X^4$). Within each parent $I$ and color $c$, endpoints share the parent-$I$ label and retain their entry trees until first participation (Lemma~\ref{lem:label-root}), so hits on $S$ in $I$ are bounded by physical excess on each nonsingleton group $A$: $\le 64am'|A|$ in the first palette (Lemma~\ref{lem:adv-clock}(2)), and $O(am'+W_{\mathrm{leaf}})|A|$ in the second via Lemma~\ref{lem:adv-dircode}(2), Lemma~\ref{lem:adv-forward} across $\le m'$ children (using the extra child-entry bar), and the leaf filter on $|A|\le X^4$. Summing over groups gives $J_{\mathrm{p}}(S)\le O((am'+W_{\mathrm{leaf}})(1+X/P))|S|=O(aU)|S|\le(b/8)|S|$ for large $C$.

For larger sets, each vertex's cumulative predictable root-loss sum across all $P$ colors and $k$ stages is $V_{\mathrm{loss}}=O((1/P)\cdot P\cdot k\cdot 64a\lceil w/s_{\mathrm{cell}}\rceil)=O(aX/s_{\mathrm{cell}})$. By Lemma~\ref{lem:adv-moment} at $\theta=2$, total losses at $v$ are $\le C_1(X+aX/s_{\mathrm{cell}})$ (error $2^{-4X}$), so retiring $v$ in a color at $h=\lceil 2C_1(1+X/(aU)+X/(s_{\mathrm{cell}}U))\rceil=\Theta(h_A)$ losses retires $\le aU\le b/100$ colors.
Running the large-set replay of Lemma~\ref{lem:adv-discovery}(2) (using the truncated-history index-increase auxiliary graph of Section~\ref{sec:label-shadow}) on unretired incidences with threshold $t=\lceil X/(aU)\rceil\le X$ (index-increase links give degree $\le\Delta+2P(k+1)$, list log size $O(g(k+h))$, offline exposure $O(a(1+k+h))$, start cost $O(X/t)=O(aU)$) and restoring $\le aU$ retired incidences per vertex yields $J_{\mathrm{p}}(W)\le O((a+g)(k+h)+aU)|W|<(b/2)|W|$ for all $W$ (error $O(X^{-10})$) for large $C$.

In the main star palette (pure stars, Lemma~\ref{lem:adv-dircode}(2)), Lemma~\ref{lem:adv-forward} ($N=1$), the leaf filter, and Lemma~\ref{lem:adv-allleaf} ($t=\lfloor X^4\rfloor$) give $Z_{\mathrm{star}}(W)=O(W_{\mathrm{leaf}}+g+a+aD_0/P)|W|=O(L)|W|$ (error $2^{-3X}$). For the reserve, $|\bigcup U_{i+1}|\le 2D_{\mathrm{dep}}|T_{i+1}|$ gives $H_{\mathrm{res}}=O(D_{\mathrm{dep}}(1+\Delta))=2^{O(g)}$, so Lemma~\ref{lem:adv-reserve-gen} bounds reserve hits on $T_{i+1}$ by $O(L)|T_{i+1}|$ (error $\le X^{-10}$). Thus total main local excess on $T_{i+1}$ is $O(L)|T_{i+1}|$, ruling out overflow for large $D$ and $C$ by Section~\ref{sec:shared-crossing} and Lemma~\ref{lem:adv-volume}(3). Summing errors over $O(X)$ stages and applying Lemma~\ref{lem:game} completes the proof.
\end{proof}

\subsection{Pooled auxiliary ranges at depth \texorpdfstring{$O(d)$}{O(d)}}\label{subsec:adv-pooled-aux}

When $a$ is polylogarithmic in $X$ (such as $a \ge J^{10000}$), an
$m = \lfloor a^{1/100} \rfloor$-ary subdivision has depth $O(d)$ where
$d = \lceil J / \log_2 a \rceil$ can grow slowly with $X$. Giving every depth its
own full palette would lose a factor of $d$; instead, we pool all depths into
one auxiliary bank of $P_{\mathrm{all}} = 3 R p$ real colors governed by a
single earlier-entry objective $U_i$ and chunk retirement. We parameterize the
lemma by an arbitrary main-star excess oracle and allow either local-rank stages
(Lemma~\ref{lem:adv-volume}(3)) or shared-rank Mode~II overlapping stages
(Lemma~\ref{lem:adv-volume}(1b)--(2)).

\begin{lemma}[Pooled auxiliary ranges at depth \texorpdfstring{$O(d)$}{O(d)}]\label{lem:adv-pooled-aux}
Let $n \ge 2$ and $a \ge 2$ be ceilings on vertex count and arboricity, and
consider an adaptive stream of arboricity at most $a$ and maximum degree
$\Delta$ satisfying $\log_2(2 + \Delta) \le g_{\mathrm{in}}$ with
$J \le g_{\mathrm{in}} \le X^{O(1)}$. Consider a stage system operating in
either:
\begin{itemize}
  \item \emph{Local-rank mode} (Lemma~\ref{lem:adv-volume}(3)): non-overlapping
        stages with local physical ranks reset to $0$, cap $w'$,
        $W' = w'$, $k = \lceil 4X / w' \rceil$, capacities
        $M_i = \lfloor n 2^{-iw'/2} \rfloor$, and cutoff
        $S_{\mathrm{cut}}(i) = n 2^{-(i+1)w'/2}$; or
  \item \emph{Shared-rank Mode~II} (Lemma~\ref{lem:adv-volume}(1b)--(2)):
        overlapping stages on a shared global physical rank process with spacing
        $w'$, trailing strip $\ell' = \lceil 100J \rceil$, interval
        $[iw', (i+1)w' + \ell')$ of width $W' = w' + \ell'$,
        $k = \lceil 4X / w' \rceil$, capacities
        $M_i = \min(n, \lfloor 4n 2^{-iw'} \rfloor)$, and cutoff
        $S_{\mathrm{cut}}(i) = M_i 2^{-3w'}$.
\end{itemize}
Fix a cell width $s_{\mathrm{cell}} \in [1, W']$ (processing only copies of
pre-insertion rank gap at least $s_{\mathrm{cell}}$ and passing smaller gaps or
leaving them to concurrent systems), main excess allowance $L_{\mathrm{main}} \ge a$
with $g_{\mathrm{in}} = O(L_{\mathrm{main}})$, branching factor $m \ge 2$, chunk
count $R \ge 1$, chunk size $p \ge 1$, bank size $P = R p$, auxiliary size
$P_{\mathrm{all}} = 3P$, issue bound
$D_0 = 64a \lceil W' / s_{\mathrm{cell}} \rceil$, and a component threshold
$t \in [1, X]$. Assume that, for a sufficiently large absolute constant $C$
(chosen after the oracle constant $C_{\mathrm{star}}$ and stage multiplier $D$)
and a sufficiently small absolute constant $\xi > 0$ (chosen before $C$):
\begin{enumerate}
  \item[\emph{(P1)}] $20J \le w' \le X$, $p \ge C J^2$, $P \ge C(g_{\mathrm{in}} + J)$,
        and the number of nonsingleton $m$-ary subdivision levels down to single
        cells satisfies
        $L_{\mathrm{dep}} = \lceil \log_m \lceil W' / s_{\mathrm{cell}} \rceil \rceil \le R / 10$.
  \item[\emph{(P2)}] $k D L_{\mathrm{main}} \le P / 64$, $D_0 \le P / C$,
        $D_0 / (\xi p) \le R / 4$,
        $64a \lceil \lceil W' / s_{\mathrm{cell}} \rceil / m \rceil \le \xi p$,
        and $64a \le p / 64$.
  \item[\emph{(P3)}] The auxiliary small-set and large-set conditions hold:
        \begin{equation}\label{eq:adv-pool-aux}
        \begin{aligned}
          (a m + a J^3 + g_{\mathrm{in}} J)\!\left(1 + \frac{X}{p}\right)
            &\le \frac{P_{\mathrm{all}}}{C}, &
          P_{\mathrm{all}} k &\ge C X,\\
          g_{\mathrm{in}} k &\le \frac{P_{\mathrm{all}}}{C}, &
          \frac{a k}{p} &\le \frac{1}{C}, &
          \frac{X}{t} &\le \frac{P_{\mathrm{all}}}{C}.
        \end{aligned}
        \end{equation}
  \item[\emph{(P4)}] \emph{Main-star oracle:} On the main star palette (of size
        $\Theta(P)$, handling unequal stage-entry labels, possibly with its own
        reserve palette of size $\Theta(P)$), an online procedure ensures that
        at each stage $i$, except with probability at most $X^{-10}$ (before a
        first capacity overflow), every subset $W$ of registered stage-$i$
        positions with $|W| \ge S_{\mathrm{cut}}(i)$ satisfies
        $Z_{\mathrm{star},i}(W) \le C_{\mathrm{star}} L_{\mathrm{main}} |W|$.
\end{enumerate}
Then, using $O(P)$ total colors, the stage system maintains legal forest
assignments on all copies of pre-insertion gap at least $s_{\mathrm{cell}}$
inside its stages (and across stages via its shared crossing palette) such that,
except with total failure probability $O(X^{-9})$ across all $k$ stages:
\begin{enumerate}
  \item the single auxiliary earlier-entry stop~\eqref{eq:adv-pool-stop} never
        triggers first, and every stage $i$ satisfies the main local excess
        bound $Z_{\mathrm{main},i}(W) \le C_0 L_{\mathrm{main}} |W|$ on all
        registered subsets $W$ with $|W| \ge S_{\mathrm{cut}}(i)$ (for an
        absolute $C_0$ depending only on $C_{\mathrm{star}}$, fixed before $D$
        and $C$);
  \item in local-rank mode, no capacity overflow occurs (so Lemma~\ref{lem:game}
        yields a deterministic online procedure using $O(P)$ colors and passing
        a multigraph of maximum degree at most $64a(4X + 1)2^{s_{\mathrm{cell}}}$);
  \item in shared-rank Mode~II, the system satisfies~\eqref{eq:adv-mode2-hyp} of
        Lemma~\ref{lem:adv-volume} with $\bar{L} = L_{\mathrm{main}}$ and adds
        no rank demands beyond the Mode~II departure-floor demands $r_v \ge i w'$,
        incurring departure-floor rank-volume cost at most
        $4 k 2^{-\ell'} F + 4 k 2^{-2w'} n = o(F) + o(n)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Step 1: Main palettes, single auxiliary objective, and flagging.}
Allocate main palettes totaling $O(P)$ colors in the stage objective $Z$ with thresholds $b_i=iDL_{\mathrm{main}}$ ($D>4(C_0+1)$ fixed before $C$): shared crossing ($P$), main star and any oracle reserve ($\Theta(P)$), and auxiliary-diversion reserve ($P$); by~(P2), missed main designations number $\le kDL_{\mathrm{main}}\le P/64$. Disjointly, allocate one auxiliary palette $[P_{\mathrm{all}}]$ ($P_{\mathrm{all}}=3P=3Rp$) with actual excess $J_{\mathrm{p}}(S)=\sum_{c\in[P_{\mathrm{all}}],T}(|T\cap S|-1)_+$, $b=\lfloor P_{\mathrm{all}}/10^4\rfloor$, stopping on any first violation of
\begin{equation}\label{eq:adv-pool-stop}
  J_{\mathrm{p}}(S)\le\frac{b}{2}|S|\qquad(S\subseteq[n]).
\end{equation}
Let $U_i$ be the largest maximizer of $J_{\mathrm{p}}(A)-b|A|$ over $A\supseteq T_i$ (updated after all $T_i$, before label draws). By Section~\ref{sec:label-shadow} and Lemma~\ref{lem:adv-departure}(1)--(2), the sets $U_i$ are monotone and nested, $|U_i|\le 2|T_i|$ prior to~\eqref{eq:adv-pool-stop}, Hall designations miss $\le b$ auxiliary colors per entrant, and Lemma~\ref{lem:label-root} gives each actual auxiliary tree at highest index $i$ a unique designated unissued root at $i$. Permanently flag $x$ at stage $i$ if in any $c\in[P_{\mathrm{all}}]$, $x$ is designated and unissued at $i$ and its actual color-$c$ tree meets $U_{i+1}$; divert any auxiliary proposal at stage $i$ to the auxiliary-diversion reserve whenever either endpoint is in $U_{i+1}$ or flagged.

\paragraph{Step 2: Pooled chunks, labels, and opportunity cap.}
Partition each stage interval of width $W'$ into $s_{\mathrm{cell}}$-rank cells (following local rank $\min(W',\max(0,r_v-iw'))$ in Mode~II, initializing skipped thresholds in increasing order). Every processed copy has gap $\ge s_{\mathrm{cell}}$, so by Lemma~\ref{lem:adv-clock}(2) each vertex makes $\le 64a$ issues/cell and $\le D_0=64a\lceil W'/s_{\mathrm{cell}}\rceil$ per stage. Build the balanced $m$-ary tree of cell intervals down to single cells ($L_{\mathrm{dep}}\le R/10$ levels by~(P1), each level-$j\ge 1$ parent spanning $\le\lceil\lceil W'/s_{\mathrm{cell}}\rceil/m\rceil$ cells).

Split $[P_{\mathrm{all}}]$ into two fixed top ranges of $P$ colors (for the two uses at level~$0$) and $R$ disjoint chunks of size $p$. At $x$ in stage $i$, mark a chunk \emph{skipped} if $x$ missed $>p/64$ designations in it ($\le 64b/p\le(192/10^4)R$ skipped chunks), and never assign a chunk twice at $x$ in stage $i$: level~$0$ uses the two fixed top ranges; for each level $1\le j<L_{\mathrm{dep}}$ and each of the two uses, assign $x$ a fresh unskipped chunk on its first parent, retaining it on subsequent parents unless $x$ made $\ge\xi p$ actual issues in it during stage $i$, in which case permanently retire it and assign a fresh unskipped chunk. By~(P1)--(P2), total skipped, initial, and replacement chunks number $\le 64b/p+2L_{\mathrm{dep}}+D_0/(\xi p)\le(\frac{192}{10^4}+\frac{2}{10}+\frac{1}{4})R<R$, so an unskipped chunk is always available; by~(P2), each chunk incurs $\le\xi p+64a\lceil\lceil W'/s_{\mathrm{cell}}\rceil/m\rceil\le 2\xi p$ issues at $x$ in stage $i$.

Upon entering each tree interval (after updating $T_i,U_i$, designations, and chunks), draw a fresh uniform $\lfloor c_0 p\rfloor$-bit word ($c_0>0$ small) and append the two chosen range indices ($O(J)$ bits) on nonsingleton intervals. By $p\ge CJ^2$, fix static directed difference codes (Lemma~\ref{lem:adv-dircode}(1)) inside each top range and chunk (keeping $\ge 1/8$ of the range), and route issues exactly as in Lemma~\ref{lem:adv-subdiv-bounded} (including the extra child-entry bar of $\le 64a$ colors in second ranges). At undiverted auxiliary proposals, exclusions per endpoint total $\le p/64+2\xi p+64a\le(1/32+2\xi)p$ in a chunk and $\le b+D_0+64a\le(1/1000+2/C)P$ in a top range. Run Lemma~\ref{lem:adv-leaf-basic} (deleting $\le 1/8$) per parent in second ranges before uniform sampling (uniform directly in first ranges), giving option probability $\le C_3/p$ in the bank and $\le C_3/P$ at level~$0$ ($C_3$ absolute). Since each real color $c\in[P_{\mathrm{all}}]$ lies in at most one range at $x$ in stage $i$, its cumulative conditional issuing sum at $(x,i,c)$ is at most
\begin{equation}\label{eq:adv-pool-eta}
  \eta=\max\!\left(2C_3\xi,\,\frac{C_3 D_0}{P}\right)\le\frac{1}{64}
\end{equation}
for $\xi$ small and $C$ large.

\paragraph{Step 3: Auxiliary density on small sets (\texorpdfstring{$|S|\le X$}{|S| <= X}).}
For $|S|=s_0\le X$, before actor $x$'s label draw at $(i,I)$, list $x$ for $(i,I)$ if $x$ is the stage-$i$ root of an actual tree meeting $S$ in any $c\in[P_{\mathrm{all}}]$ ($\le 1$ listing per $(v,c,i,I)$, $\le s_0 P_{\mathrm{all}}kW'=\mathrm{poly}(X)$ total). Since $p\ge CJ^2$, repeats occur with probability $\le 2^{-\Omega(c_0 p)}$, so as in Lemma~\ref{lem:label-repeat} ($z=\lceil C_4'(1+X/p)s_0\rceil$), total entries in nonsingleton equal-label groups are $O((1+X/p)s_0)$ simultaneously for all $|S|\le X$ (error $O(X^{-10})$, group size $\le O(X^2)\le X^4$).

Every actual hit on $S$ in $[P_{\mathrm{all}}]$ lies inside a unique $(i,I)$ between equal parent-$I$ labels (hence the same assigned range). Because $c$ belongs to at most one range at $x$ in stage $i$ and an index increase diverts $x$, Lemma~\ref{lem:label-root} ensures each participant's color-$c$ tree at first participation in $I$ equals its tree at entry to $I$. Inducting over mergers in $I$ bounds hits on $S$ in $I$ by physical excess on each nonsingleton group $A$: $\le 64am|A|$ in first ranges (Lemma~\ref{lem:adv-clock}(2)), and $O(am+aJ^3+g_{\mathrm{in}}J)|A|$ in second ranges via Lemma~\ref{lem:adv-forward} ($\le(a+64am)|A|$ from the extra child-entry bar) plus Lemma~\ref{lem:adv-leaf-basic} (using $aD_0 J/P=O(aJ/C)$, $a(2\xi p)J/p=O(aJ)$, $|A|\le X^4$). Summing over groups and using~\eqref{eq:adv-pool-aux} gives, for large $C$,
\begin{equation}\label{eq:adv-pool-small}
  J_{\mathrm{p}}(S)\le O\bigl((am+aJ^3+g_{\mathrm{in}}J)(1+X/p)\bigr)|S|\le O\!\left(\frac{P_{\mathrm{all}}}{C}\right)|S|\le\frac{b}{8}|S|.
\end{equation}

\paragraph{Step 4: Large-set retirement replay.}
For each vertex $v$, count root-moving mergers $Z_v$ across all $P_{\mathrm{all}}$ colors (counting index increases separately). Each tenure acts at one issuer in one stage with conditional sum $\le\eta\le 1/64$ by~\eqref{eq:adv-pool-eta}, so the predictable sum is $\le\eta(P_{\mathrm{all}}(k+1)+Z_v)$. Stopping at $Z_v\ge 16P_{\mathrm{all}}(k+1)$ gives predictable sum $\le Z_v/4$; Lemma~\ref{lem:adv-moment} ($\theta=2$) and $P_{\mathrm{all}}k\ge CX$ from~\eqref{eq:adv-pool-aux} bound the error at $v$ by $\exp(Z_v/4)2^{-Z_v}\le 2^{-8CX}$, giving $\le 2^{-6CX}\le X^{-10}$ over $[n]$. Setting $C_5=32\cdot 10^6$ and retiring $v$ in a color at $\lceil C_5 k\rceil$ losses retires $\le P_{\mathrm{all}}/10^6$ colors per vertex.

Form the auxiliary graph of physical issues plus index-increase root links (degree $\le\Delta+2P_{\mathrm{all}}(k+1)$). Prior to retirement, vertices lie within distance $k+\lceil C_5 k\rceil$ of their roots, so permanent unretired-meeting lists have log size $O_{C_5}(g_{\mathrm{in}}k)=O_{C_5}(P_{\mathrm{all}}/C)$ by~\eqref{eq:adv-pool-aux}. For any $(l,h)$-description ($l+h$ discovered names), offline outdegree-$a$ orientation charges each name's $\le P_{\mathrm{all}}(1+k+\lceil C_5 k\rceil)$ unretired (root, color) pairs on $\le a$ copies at probability $\le C_3/p$, giving predictable hit sum $O_{C_5}((aP_{\mathrm{all}}k/p)(l+h))=O_{C_5}(P_{\mathrm{all}}/C)(l+h)$ by~\eqref{eq:adv-pool-aux}. By Lemma~\ref{lem:adv-moment} ($\theta=2$, as in Lemma~\ref{lem:adv-discovery}(2) and Section~\ref{sec:label-shadow}), all descriptions count $O(Xl)+O_{C_5}(P_{\mathrm{all}}/C)(l+h)$ hits (error $O(X^{-10})$). Restricting to unretired incidences (restoring $\le(P_{\mathrm{all}}/10^6)|W|$), bounding components of size $\le t$ by~\eqref{eq:adv-pool-small}, and $1/t$-sampling larger components (start cost $O(X/t)=O(P_{\mathrm{all}}/C)$) yields $J_{\mathrm{p}}(W)<(b/2)|W|$ for all $W$ when $C$ is large after $C_5$, excluding~\eqref{eq:adv-pool-stop}.

\paragraph{Step 5: Reserve, main excess, and closure.}
At stage $i$, $W=T_{i+1}$ has $|U_{i+1}|\le 2|W|$. Each first meeting of an actual auxiliary tree with $U_{i+1}$ flags $\le 1$ designated unissued root (Lemma~\ref{lem:label-root}), bounding flagged vertices by $2P_{\mathrm{all}}|W|$ and reserve registrations by $H_{\mathrm{res}}|W|$ with $H_{\mathrm{res}}=2(1+P_{\mathrm{all}})(1+\Delta)$ ($\log_2(2H_{\mathrm{res}})=O(g_{\mathrm{in}}+J)=O(L_{\mathrm{main}})$). By~(P1)--(P2), Lemma~\ref{lem:adv-reserve-gen} bounds reserve hits on $W$ by $O(L_{\mathrm{main}})|W|$ (error $\le X^{-10}$). Combining with~(P4) proves~(1) with total error $O(kX^{-10})=O(X^{-9})$. Claim~(2) follows from Section~\ref{sec:shared-crossing}, Lemma~\ref{lem:adv-volume}(3), Lemma~\ref{lem:adv-clock}(5b), and Lemma~\ref{lem:game}; claim~(3) follows from Lemma~\ref{lem:adv-volume}(1b) since $4k2^{-\ell'}F+4k2^{-2w'}n=o(F)+o(n)$.
\end{proof}

We conclude with two immediate corollaries of Lemma~\ref{lem:adv-pooled-aux}.

\begin{corollary}[Two-step pooled transition from \texorpdfstring{$aJ^{100}$}{aJ\^{}100} to \texorpdfstring{$J^{10}$}{J\^{}10}]\label{cor:adv-pooled-transition}
For ceilings $n \ge 2$ and $J^{10000} \le a \le X^{0.13}$ (with $X$ sufficiently
large), there exists a deterministic online procedure using $O(aq)$ colors that
permanently colors a substream of any adaptive input of arboricity at most $a$
and maximum degree at most $2^{100 a J^{100}}$ and passes the remaining copies
on arrival, such that the passed multigraph has maximum degree $\Delta_{\mathrm{out}}$
satisfying $\log_2(2 + \Delta_{\mathrm{out}}) \le J^{10}$.
\end{corollary}

\begin{proof}
Set $d=\lceil J/\log_2 a\rceil\le J$, $m=\lfloor a^{1/100}\rfloor$ ($\log_2 m\ge(\log_2 a)/200\Rightarrow$ depth $\le 300d$ on $\le X$ cells), $R=\lceil 3000d\rceil$, $p=\lceil Caq/d\rceil$, $P=Rp=\Theta(Caq)$, $P_{\mathrm{all}}=3P$, and $t=\lceil X/(aq)\rceil\le X$. Apply Lemma~\ref{lem:adv-pooled-aux}(2) twice in local-rank mode on disjoint palettes, supplying~(P4) via Lemma~\ref{lem:adv-leaf-basic}, Lemma~\ref{lem:adv-allleaf} ($t_{\mathrm{leaf}}=\lfloor X^4\rfloor$), and Lemma~\ref{lem:adv-forward} ($N=1$), which yields main-star excess $O(aJ^3+g_{\mathrm{in}}J+aD_0 J/P+a)|W|$ (error $\le 2^{-3X}$).
\begin{itemize}
  \item \emph{Step~1 ($aJ^{100}\to J^{105}$):} take $g_{\mathrm{in}}=100aJ^{100}+1$, $L_{\mathrm{main}}=aJ^{101}$, $w'=\lceil XL_{\mathrm{main}}/(aq)\rceil\asymp qJ^{102}$, $k=\lceil 4X/w'\rceil\asymp q/J^{101}$, and $s_{\mathrm{cell}}=\lceil JL_{\mathrm{main}}/a\rceil=J^{102}$ (so $D_0=O(aq)$). Then~(P1)--(P2) hold ($20J\le w'\ll X$, $p\gg J^2$, $P\gg g_{\mathrm{in}}$, $L_{\mathrm{dep}}\le 300d\le R/10$, $kDL_{\mathrm{main}}=O(Daq)\le P/64$, $D_0/(\xi p)=O(d/(\xi C))\le R/4$, $64a\lceil\lceil w'/s_{\mathrm{cell}}\rceil/m\rceil=O(aq/m+a)\le\xi p$ since $m\ge J^{100}\gg d$). Using $a\ge J^{10000}$ and $X/p=O(qJd/(Ca))$, (P3) holds via $(am+aJ^3+g_{\mathrm{in}}J)(1+X/p)=O((m+J^{101})qJd/C)=o(aq)$, $P_{\mathrm{all}}k\asymp CaX/J^{102}\ge CX$, $g_{\mathrm{in}}k=O(aq/J)$, $ak/p=O(d/(CJ^{101}))\le 1/C$, and $X/t\le aq$; (P4) gives $O(aJ^{101})|W|=O(L_{\mathrm{main}})|W|$. Thus Step~1 costs $O(aq)$ colors and passes degree $\le 64a(4X+1)2^{J^{102}}\le 2^{J^{105}}$.
  \item \emph{Step~2 ($J^{105}\to J^{10}$):} take $g_{\mathrm{in}}=J^{105}$, $L_{\mathrm{main}}=aJ^3$, $w'=\lceil XL_{\mathrm{main}}/(aq)\rceil\asymp qJ^4$, $k\asymp q/J^3$, and $s_{\mathrm{cell}}=J^4$ ($D_0=O(aq)$). Again~(P1)--(P2) hold; since $a\ge J^{10000}\gg J^{103}$ gives $g_{\mathrm{in}}J=o(aJ^3)$, (P3) holds via $(am+aJ^3+g_{\mathrm{in}}J)(1+X/p)=o(aq)$, $P_{\mathrm{all}}k\asymp CaX/J^4\ge CX$, $g_{\mathrm{in}}k=O(qJ^{102})=o(aq)$, $ak/p=O(d/(CJ^3))\le 1/C$, and $X/t\le aq$; (P4) gives $O(aJ^3)|W|=O(L_{\mathrm{main}})|W|$. Step~2 costs $O(aq)$ colors and passes degree $\Delta_{\mathrm{out}}\le 64a(4X+1)2^{J^4}$, obeying $\log_2(2+\Delta_{\mathrm{out}})\le J^{10}$. \qedhere
\end{itemize}
\end{proof}

\begin{corollary}[Single last gap range down to single cells]\label{cor:adv-last-gap}
Let $n \ge 2$ and $J^{10000} \le a \le q$ (with $X$ sufficiently large), set
$d = \lceil J / \log_2 a \rceil$ and $s = \lfloor (\log_2 a) / 2000000 \rfloor$,
and let $g_{\mathrm{last}}$ be the smallest integer of the form $2^j s$ ($j \ge 0$)
satisfying $g_{\mathrm{last}} \ge J / 100$. Consider an adaptive stream of
arboricity at most $a$ and maximum degree $\Delta$ with
$\log_2(2 + \Delta) \le J^{10}$ running on a shared global physical rank process
in Mode~II (Lemma~\ref{lem:adv-volume}), with stage spacing
$w' = \lceil q g_{\mathrm{last}} \sqrt{d} \rceil$, trailing strip
$\ell' = \lceil 100J \rceil$, $k = \lceil 4X / w' \rceil$, and capacities
$M_i = \min(n, \lfloor 4n 2^{-iw'} \rfloor)$. Suppose a main-star oracle on
palettes of size $\Theta(a q \sqrt{d})$ guarantees main-star excess at most
$O(a)|W|$ on every registered stage-$i$ subset $W$ with $|W| \ge M_i 2^{-3w'}$
(except with probability at most $X^{-10}$ per stage). Then
Lemma~\ref{lem:adv-pooled-aux} in shared-rank Mode~II processes all copies of
pre-insertion rank gap at least $g_{\mathrm{last}}$ down to single cells using
$O(a q \sqrt{d})$ colors, satisfying~\eqref{eq:adv-mode2-hyp} with
$\bar{L} = a$ and contributing $o(F) + o(n)$ to the global rank-volume budget
(and yielding a standalone deterministic procedure for gaps at least
$g_{\mathrm{last}}$ when no other systems are active).
\end{corollary}

\begin{proof}
Since $J^{10000}\le a\le q$, we have $2\le d\le J$, $1\le s<J/100$, and $g_{\mathrm{last}}=\Theta(J)$. Set $g_{\mathrm{in}}=J^{10}$, $s_{\mathrm{cell}}=g_{\mathrm{last}}$, $L_{\mathrm{main}}=a$, $W'=w'+\ell'\asymp qJ\sqrt{d}$, $m=\lfloor a^{1/100}\rfloor$, $R=\lceil 3000d\rceil$, $p=\lceil Cak\rceil$, $P=Rp$, $P_{\mathrm{all}}=3P$, and $t=\lceil X/(ak)\rceil\le X$. Using $X/q=qJ$, we obtain $k\asymp q/\sqrt{d}$, $p\asymp Caq/\sqrt{d}$, $P\asymp Caq\sqrt{d}$, and $D_0=O(aq\sqrt{d})$. We check~(P1)--(P4) of Lemma~\ref{lem:adv-pooled-aux}:
\emph{(P1)--(P2)} $20J\le w'\ll X$, $p\gg J^2$, $P\gg J^{10}=g_{\mathrm{in}}$, $L_{\mathrm{dep}}\le 300d\le R/10$, $kDL_{\mathrm{main}}=Dak\le(D/C)p\le P/64$, $D_0/P=O(1/C)$, $D_0/(\xi p)=O(d/(\xi C))\le R/4$, $64a\lceil\lceil W'/g_{\mathrm{last}}\rceil/m\rceil=O(aq\sqrt{d}/m+a)\le\xi p$ ($m\ge J^{100}\gg d$), and $64a\le p/64$;
\emph{(P3)} by $a\ge J^{10000}$, $a\le q$, and $X/p=O(qJ\sqrt{d}/(Ca))$, $(am+aJ^3+g_{\mathrm{in}}J)(1+X/p)=o(aq\sqrt{d})\le P_{\mathrm{all}}/C$, $P_{\mathrm{all}}k\asymp CaX/J\ge CX$, $g_{\mathrm{in}}k=O(qJ^{10}/\sqrt{d})=o(aq\sqrt{d})$, $ak/p\le 1/C$, and $X/t\le ak\le p/C$;
\emph{(P4)} supplied by the assumed oracle ($g_{\mathrm{in}}=o(a)$).
Lemma~\ref{lem:adv-pooled-aux}(1),(3) yields all guarantees in $O(aq\sqrt{d})$ colors (and Lemma~\ref{lem:adv-standard-closure} closes the standalone case).
\end{proof}

\section{Matching epochs for subpower arboricity}
\label{sec:adv-subpower}

We complete the adaptive upper bounds by building the low-degree
subpower engine (Subsections~\ref{subsec:adv-marked-stars}--\ref{subsec:adv-matching-epochs})
and composing all adaptive regimes into a single advice-free policy
(Subsection~\ref{subsec:adv-subpower}).
Throughout we retain the standing parameters~\eqref{eq:adv-params} and
conventions of Section~\ref{subsec:adv-moment}.

\subsection{Marked star batches for low-degree streams}
\label{subsec:adv-marked-stars}

In a star palette on a low-degree stream, a single newly colored spoke can meet
many earlier leaves in the same center batch at once. To obtain a uniform
$O(a)$ leaf cost per vertex on stage-sized sets whenever $a \ge J^{200}$, we
combine two online tests: a bipartite placeholder dyadic test that limits
excess batch sizes on small sets of issuers, and an issuer-block matching
controller that marks earlier issuers supplying many contacts near a reference
vertex, paired with local accounts from Section~\ref{sec:contact-lists}.

\begin{theorem}[Marked star batches]\label{thm:adv-marked-stars}
Let $n \ge 2$, $M \le n$, and let $a, w, \Delta, P, D_0$ satisfy
\begin{equation}\label{eq:ms-hyp}
  J^{200} \le a \le q, \qquad
  J^{15} \le w \le C_0 q J^5, \qquad
  \log_2(2 + \Delta) \le J^{10},
\end{equation}
where $C_0 > 0$ is an absolute constant, with palette size
$\Omega(aq) \le P \le O(aqJ)$ and $D_0 = O(P)$. Consider an adaptive stream on
$M$ local positions of proposed directed issues $x \to y$ (possibly interleaved
with other procedures in a finite adaptive trial) whose underlying loopless
multigraph has arboricity at most $a$, maximum degree at most $\Delta$
(counting parallel copies), and at most $D_0$ proposals per issuer (counting
proposals diverted below). On each proposal there is a predictable initial menu
of at least $\delta P$ colors ($\delta > 0$ fixed), and selecting color $c$
places the issue in batch $(y, c)$, with no issuer allowed to use the same
color twice (so each batch has distinct issuers). Write $A_{y, c}$ for the set
of issuers in batch $(y, c)$ and define the two-leaf excess
\[
  Z(S) = \sum_{y, c} \bigl(|S \cap A_{y, c}| - 1\bigr)_+
  \qquad (S \subseteq [M]).
\]
Then there is an online filter (with a provision for diverting proposals to a
reserve) that deletes at most a $\frac{3}{8}$ fraction of each nondiverted
proposal's initial menu (leaving at least $\frac{5}{8}\delta P$ surviving
options) such that, if each nondiverted proposal samples uniformly from its
surviving options (or uses additional predictable filters maintaining a
conditional probability cap at most $C_1 / P$ per surviving option and
respecting the local account filter below), then except with probability at
most $X^{-10}$ (for sufficiently large $X$), simultaneously at every prefix:
\begin{enumerate}
  \item Every subset $S \subseteq [M]$ with $|S| \ge M 2^{-w/2}$ satisfies
        \begin{equation}\label{eq:ms-excess}
          Z(S) \le O(a)|S|.
        \end{equation}
  \item The total number of diverted proposals is $o(M 2^{-2w})$.
\end{enumerate}
Moreover, routing diverted proposals to an unissued-root reserve palette of
size $P_{\mathrm{res}} = \Theta(P)$ (requiring both endpoints to be unissued
roots passing outer vetoes, permanently removing the issuer's root role and
retaining the receiver's) is deterministically legal whenever $P_{\mathrm{res}}$
exceeds the sum of $2 D_0$ and the outer veto allowance, and contributes at most
one hit per diverted copy. In particular, in a star application with stage
width $w'$ satisfying $J^{15} \le 6 w' \le C_0 q J^5$, applying this theorem at
width $w = 6 w'$ yields main-star plus reserve excess at most $O(a)|S|$ for all
$|S| \ge M 2^{-3 w'}$, with $o(M 2^{-6 w'})$ reserve diversions.
\end{theorem}

\begin{proof}
All tests read strictly pre-draw history, and graphs and controllers update immediately after each primary choice (the filtration includes all interleaved procedures, padding stopped bounds with idle steps).

\paragraph{Internal parameters.}
Fix a sufficiently large absolute constant $C_2$ (after $C_1$, $\delta$, and the hidden constants in $P$ and $D_0$) and set (using integer ceilings where needed)
\begin{equation}\label{eq:ms-params}
  R = 64J, \quad
  u = \lceil q / J^{20} \rceil, \quad
  K_0 = J^{60}, \quad
  F = J^{85}, \quad
  B = \lceil P / J^{10} \rceil, \quad
  K = \lceil C_2 a / J^{10} \rceil.
\end{equation}
From~\eqref{eq:ms-hyp} ($a \ge J^{200}$, $w \le C_0 q J^5$) and~\eqref{eq:ms-params}, for large $X$ we have
\begin{equation}\label{eq:ms-margins}
  J^{11} = o(K_0), \quad
  J^{80} = o(K), \quad
  J^{11} = o(K / F), \quad
  \frac{a^2 u}{P} = o(K), \quad
  K_0 u \gg w, \quad
  \frac{K u}{F} \gtrsim q J^{85} \gg w.
\end{equation}

\paragraph{Test~1: Bipartite placeholder dyadic test.}
Maintain the growing bipartite incidence graph $H_{\mathrm{inc}}$ between physical names $x \in [M]$ and batch placeholders $b = (y, c)$, permanently adding the edge $\{x, (y, c)\}$ on each accepted issue $x \to y$ of color $c$; write $e(U)$ for the edges of $H_{\mathrm{inc}}[U]$. At each vertex $r$ of $H_{\mathrm{inc}}$, keep a chronological list of its closed radius-$R$ ball in $H_{\mathrm{inc}}$ (size $\le (2+\Delta)^{R+1} = 2^{O(J^{11})}$, since degrees in $H_{\mathrm{inc}}$ are $\le \Delta$); pad every list to a fixed power of two $N_{\mathrm{inc}} = 2^{O(J^{11})}$ and consider all dyadic intervals of length $\ge 2$ with their left/right splits.

For each $(r, \text{split})$ and subset $U$ of $\le 4u$ vertices of $H_{\mathrm{inc}}$, count edges in $H_{\mathrm{inc}}[U]$ added when both endpoints already lay in opposite halves of that split strictly before the draw; call $U$ \emph{tight} when this count reaches $K_0 |U|$ ($U \neq \varnothing$). On a proposal $x \to y$, prohibit any initial menu color $c$ that would increment some tight set $U$, charging the prohibition to the physical projection ($x$ or $y$) of the \emph{left-half} witness (allowing every valid charge). Divert the proposal to the reserve (adding no edge to $H_{\mathrm{inc}}$) if $> \delta P / 4$ initial colors are prohibited; otherwise delete them, retaining $\ge \frac{3}{4}\delta P$ options. Thus every $(r, \text{split}, U)$ count stays $\le K_0 |U|$.

To deduce a deterministic bound on $e(U)$ for $|U| \le 4u$, insert the edges of $H_{\mathrm{inc}}[U]$ chronologically and apply Lemma~\ref{lem:adv-reference} with $R_* = R = 64J \ge 4\ln(4u)$. Each agreeing edge at reference $r$ either causes $r$ to enter an endpoint's ball ($O(J)|U|$ expected total) or joins two vertices already on $r$'s list in opposite halves of a unique dyadic split before the draw. Summing the Test~1 bound $K_0 |U_r \cap I|$ over disjoint intervals $I$ at each of the $O(J^{11})$ dyadic depths and taking expectations over $O(J)$ references per vertex (agreement probability $\ge 1/2$) gives, for large $X$,
\begin{equation}\label{eq:ms-inc-bound}
  e(U) \le O(K_0 J^{12})|U| \le J^{80}|U| \qquad (|U| \le 4u).
\end{equation}
Hence for any nonempty issuer set $Z_0 \subseteq [M]$ with $|Z_0| \le 2u$, fewer than $|Z_0|$ batches $b$ have $|A_b \cap Z_0| > F$ (else adding $|Z_0|$ such batches to $Z_0$ gives $|U| = 2|Z_0| \le 4u$ and $e(U) > F|Z_0| = J^{85}|Z_0| > 2 J^{80}|Z_0|$, contradicting~\eqref{eq:ms-inc-bound}). Applying~\eqref{eq:ms-inc-bound} to $Z_0$ plus all batches with $|A_b \cap Z_0| > F$ gives
\begin{equation}\label{eq:ms-trim}
  \sum_b \bigl(|A_b \cap Z_0| - F\bigr)_+ \le 2 J^{80}|Z_0| \qquad (|Z_0| \le 2u),
\end{equation}
so deleting $\le 2 J^{80}|Z_0|$ old copies (for analysis only) leaves $\le F$ copies from $Z_0$ in every batch.

\paragraph{Probability of Test~1 exceptions.}
Call $v \in [M]$ \emph{Type-1 exceptional} if $> \delta P / 8$ distinct prohibited colors are charged to $v$ at some proposal (every diverted proposal has a Type-1 exceptional endpoint). At the first such proposal, pick one tight set $U_j$ (with reference $r_j$ and split) per charged color; since each color gives a distinct placeholder $(y, c)$ and $\delta P / 8 \gg 4u$, some initial union $U = \bigcup_{j=1}^m U_j$ first reaches size $s = |U| \in [4u, 8u]$. Putting $V_j = U_j \cap \bigcup_{l<j} U_l$, tightness on $U_j$ minus the upper bound $K_0|V_j|$ on $V_j$ gives $\ge K_0|U_j \setminus V_j|$ earlier edges of $H_{\mathrm{inc}}$ meeting $U_j \setminus V_j$; each edge is counted at most twice, so $H_{\mathrm{inc}}[U]$ contains $\ge K_0 s / 2$ distinct earlier edges. In each $U_j$, the left-half witness (projecting to $v$) entered $r_j$'s radius-$R$ ball no later than any right-half witness, so strictly before every counted edge of $U_j$, both endpoints lay within distance $2R$ of that left-half witness in $H_{\mathrm{inc}}$, hence their physical projections lay within physical distance $2R$ of $v$ (and every vertex of a tight set $U_j$ belongs to a counted edge, else deleting it violates the Test~1 bound). Keeping at $v$ a chronological list of all $H_{\mathrm{inc}}$-vertices projecting within physical distance $2R$ of $v$ (length $\le (P+1)(2+\Delta)^{2R+1} = 2^{O(J^{11})}$), every counted edge joins two vertices already on $v$'s list before its draw.

For fixed $s \in [4u, 8u]$ and $s$ ordinals on $v$'s list, orient the realized physical prefix offline with outdegree $\le a$: counted draws have offline tail among the $\le s$ identified projections ($\le as$ draws) and hit $\le s$ identified batch placeholders at probability $\le C_1/P$ each, giving predictable sum $\le C_1 a s^2/P = O(a u/P)s = o(K_0 s)$. By Lemma~\ref{lem:adv-moment} ($\theta = 2$), a union bound over $s$ and the $2^{O(s J^{11})}$ ordinal choices, and $J^{11} = o(K_0)$ from~\eqref{eq:ms-margins},
\begin{equation}\label{eq:ms-prob1}
  \Prb[v \text{ becomes Type-1 exceptional}]
  \le \sum_{s=4u}^{8u} 2^{O(s J^{11})} \exp\bigl(o(K_0 s)\bigr) 2^{-K_0 s / 2}
  \le 2^{-\Omega(K_0 u)}.
\end{equation}

\paragraph{Test~2: Issuer-block matching controller.}
On the physical graph $G_{\mathrm{phys}}$ of accepted issues, partition each issuer $x$'s proposals chronologically into blocks of $B$ consecutive proposals ($\le \lceil D_0/B \rceil = O(J^{10})$ blocks per issuer, counting diversions). At each reference $r \in [M]$, maintain a chronological list of all physical vertices within distance $2R$ of $r$ in $G_{\mathrm{phys}}$, storing two disjoint object classes: \emph{issuer-block pairs} $(x, b)$ (appending all $O(J^{10})$ blocks when $x$ enters) and \emph{earlier names} $z$ (list length $2^{O(J^{11})}$), together with a growing set of \emph{marked} earlier names (initially $\varnothing$). For sets $A$ of issuer-block pairs and $Z_0$ of earlier names with $|A| + |Z_0| \le u$, let $f_r(A, Z_0)$ be the maximum cardinality of a set of ordered pairs $(e_{\mathrm{lat}}, e_{\mathrm{ear}})$ of accepted issues in a common batch with distinct issuers such that: (i) $e_{\mathrm{lat}}$ lies in a block of $A$ and the issuer of $e_{\mathrm{ear}}$ lies in $Z_0$; (ii) strictly before the draw of $e_{\mathrm{lat}}$, both issuers were on $r$'s list and the issuer of $e_{\mathrm{ear}}$ was unmarked at $r$; and (iii) each issue is used at most once as $e_{\mathrm{lat}}$ and at most once as $e_{\mathrm{ear}}$. Each accepted draw raises $f_r(A, Z_0)$ by at most $1$. Whenever $f_r(A, Z_0)$ attains $K(|A| + |Z_0|)$ for a nonempty pair $(A, Z_0)$ (using pre-draw marks), mark all names of $Z_0$ at $r$ and record $(A, Z_0)$ as \emph{tight}; thereafter no new admissible pair can arise for $(A, Z_0)$, preserving
\begin{equation}\label{eq:ms-match-bound}
  f_r(A, Z_0) \le K\bigl(|A| + |Z_0|\bigr) \qquad (|A| + |Z_0| \le u)
\end{equation}
while $r$ is active, and ensuring every object of a tight set is already on $r$'s list. Declare $r$ \emph{Type-2 exceptional} and deactivate $r$ once the union of its tight sets reaches size $\ge u$ (so every active $r$ has $< u$ marked names).

Suppose $r$ first becomes Type-2 exceptional, and take the shortest prefix of tight sets $(A_j, Z_{0,j})$ whose union $(A, Z_0)$ has size $s = |A| + |Z_0| \in [u, 2u]$. Comparing each tight matching of $(A_j, Z_{0,j})$ with~\eqref{eq:ms-match-bound} on its intersection $(A'_j, Z'_{0,j})$ with preceding sets yields $\ge K(|A_j \setminus A'_j| + |Z_{0,j} \setminus Z'_{0,j}|)$ pairs having an object in the newly added part, totaling $\ge Ks$ pairs. Charge each pair to its new object in $A_j \setminus A'_j$ if present (\emph{first charge}: distinct later draws), else to its new object in $Z_{0,j} \setminus Z'_{0,j}$ (\emph{second charge}: distinct earlier copies). By~\eqref{eq:ms-trim} on $Z_0$ ($|Z_0| \le 2u$), discarding second charges on the $\le 2 J^{80}|Z_0| = o(Ks)$ trimmed old copies leaves $\le F$ undeleted earlier copies from $Z_0$ per batch. Letting $W_t$ count earlier copies from already-listed $Z_0$-issuers in the chosen batch of accepted draw $t$ (for draws in listed blocks of $A$; $0$ otherwise), draw $t$ gets $\le 1$ first charge (requiring $W_t \ge 1$) and $\le \min(F, W_t)$ surviving second charges, so $\sum_t \min(F, W_t) \ge Ks/3$.

Fix $s \in [u, 2u]$ and $s$ ordinals on $r$'s lists, and put $Y_t = \min(F, W_t)/F \in [0, 1]$. Orienting the realized physical prefix offline with outdegree $\le a$ bounds $\sum_t \Exp[W_t \mid \mathcal{F}_{t-1}]$ in three cases:
(i) later draw $x \to y$ has tail $x$: $\le a|A|$ draws, $\le a|Z_0|$ earlier copies at $y$ from $Z_0$ (by~\eqref{eq:arboricity}), contributing $\le (C_1/P) a^2|A||Z_0|$;
(ii) later draw and earlier copy $z \to y$ both have tail $y$: $\le B|A|$ draws and $\le a$ such earlier copies at $y$, contributing $\le (C_1/P) a B|A|$;
(iii) later draw has tail $y$, earlier copy $z \to y$ has tail $z \in Z_0$: $\le a|Z_0|$ earlier copies, each hit by $\le a$ tail-$y$ draws, contributing $\le (C_1/P) a^2|Z_0|$.
By~\eqref{eq:ms-params}--\eqref{eq:ms-margins} (for large $C_2$),
$\sum_t \Exp[Y_t \mid \mathcal{F}_{t-1}] \le \frac{C_1}{FP}(a B|A| + a^2|Z_0|(1 + |A|)) \le Ks / (20F)$.
By Lemma~\ref{lem:adv-moment} ($\theta = 2$), a union bound over $s$ and $2^{O(s J^{11})}$ ordinal choices, and $J^{11} = o(K/F)$,
\begin{equation}\label{eq:ms-prob2}
  \Prb[r \text{ becomes Type-2 exceptional}]
  \le \sum_{s=u}^{2u} 2^{O(s J^{11})} \exp\bigl(Ks / (20F)\bigr) 2^{-Ks / (3F)}
  \le 2^{-\Omega(Ku / F)}.
\end{equation}

\paragraph{Local accounts, exceptional populations, and small collections.}
At each issuer $x \in [M]$, maintain one singleton local account for each $(b, r)$ where $b$ is a block of $x$ and $r$ lies on $x$'s physical radius-$2R$ ball list ($N_{\mathrm{acc}} = O(J^{10})(2+\Delta)^{2R+1} = 2^{O(J^{11})}$ equal-weight accounts). On each nondiverted proposal in block $b$, run the local account filter~\eqref{eq:local-filter} on the post-Test-1 menu ($\ge \frac{3}{4}\delta P$), where $(b, r)$ scores~$1$ while $r$ is active if the chosen batch contains a copy from an earlier issuer marked at $r$. This deletes $\le \frac{1}{8}$ of the post-Test-1 menu (leaving $> \frac{5}{8}\delta P$ options). By~\eqref{eq:local-count} and the same three-case orientation bound with $A = \{(x, b)\}$ and $|Z_0| < u$, every account scores $O(\log_2(2 N_{\mathrm{acc}}) + (a B + a^2 u)/(\delta P)) = O(J^{11} + a/J^{10}) = O(K)$ times.

By~\eqref{eq:ms-margins}, \eqref{eq:ms-prob1}, and~\eqref{eq:ms-prob2}, each position is Type-1 or Type-2 exceptional with probability $\le 2^{-20w}$. By Markov's inequality, except with probability $\le 2 \cdot 2^{-10w} \le \frac{1}{2}X^{-10}$ ($w \ge J^{15}$), at most $M 2^{-10w}$ positions of each type occur. Ignoring diverted proposals (Type-1 endpoint) and accepted issues within final physical distance $2R$ of any Type-2 reference ignores at most $E_* = O(M 2^{-10w}(2+\Delta)^{2R+2}) = o(M 2^{-2w})$ issues (as $(2R+2)\log_2(2+\Delta) = O(J^{11}) = o(w)$), proving Part~(2).

On this good event, fix any prefix, $|S| = s \le t := \lceil w/a \rceil$, and any one-use collection $\mathcal{P}$ of ordered common-batch pairs $(e_{\mathrm{lat}}, e_{\mathrm{ear}})$ with distinct issuers in $S$. Insert each pair of $\mathcal{P}$ chronologically by $e_{\mathrm{lat}}$ into an analysis graph on $S$ and apply Lemma~\ref{lem:adv-reference} ($R_* = R \ge 4\ln s$): new-reference agreements cost $O(J)s$ in expectation, and we discard agreements whose $e_{\mathrm{lat}}$ is among the $E_*$ ignored issues. On every remaining agreement at $r$, each analysis edge is a physical path of length~$2$, so both issuers lay in $r$'s physical radius-$2R$ ball before $e_{\mathrm{lat}}$, and $r$ is active. Letting $A_r$ be the agreeing issuer-block pairs $(x, b)$ at $r$ and $Z_r$ the agreeing earlier issuers at $r$, we have $|A_r| + |Z_r| \le O(s J^{10}) \le O(q / J^{185}) \ll u$; since each $x$'s block index is nondecreasing while its reference changes $N_{\mathrm{ref}}(x)$ times, $\Exp[\sum_r |A_r|] = O(J^{10})s$ and $\Exp[\sum_r |Z_r|] = O(J)s$. Unmarked earlier issuers form an admissible matching bounded by $K(|A_r| + |Z_r|)$ via~\eqref{eq:ms-match-bound}, and marked earlier issuers charge the local account $(x, b, r)$ for $O(K)|A_r|$, bounding non-ignored pairs in $\mathcal{P}$ by $O(K J^{10} + J)s = O(a)s$.

\paragraph{Large collections and reserve palette.}
Take $\mathcal{P}(S)$ to be consecutive accepted pairs from $S$ in each batch ($|\mathcal{P}(S)| = Z(S)$). Component-joining edges cost $\le |S|$, and maximal earlier components of size $\le t$ cost $O(a)|S| + O(E_*)$. For larger earlier components, run a co-occurrence discovery replay with permanent co-occurring partner lists of length $\le (2+\Delta)^2$ (physical distance $\le 2$): there are $\le \binom{M}{l} 2^{2(l+h)} (2+\Delta)^{2h}$ descriptions of $(l, h)$ starts and marks, and the same offline orientation bounds the predictable hit sum by $C_3 a(l+h)$. Applying Lemma~\ref{lem:adv-moment} ($\theta = 2$) at $u_{l,h} = \lceil 4 C_3 a(l+h) + 4 l \log_2(2\mathrm{e}M/l) + 12(l+h)(J + \log_2(2+\Delta)) + 20J \rceil$ gives union error $\le 2 \cdot 2^{-20J} \le \frac{1}{2}X^{-10}$. Sampling starts in $S$ at rate $1/t$ captures every large-component pair with probability $\ge 1 - 1/\mathrm{e}$ using $\le |S|$ marks; by concavity of $x \log_2(2\mathrm{e}M/x)$ and $|S| \ge M 2^{-w/2}$ ($\log_2(2+\Delta) \le J^{10} = o(a)$), the expected bound is $O\bigl((|S|/t)(w + \log_2(2t)) + (a + J^{10})|S|\bigr) = O(a)|S|$, proving~\eqref{eq:ms-excess} since $E_* = o(|S|)$.

Finally, in the unissued-root reserve palette of size $P_{\mathrm{res}} = \Theta(P)$, each endpoint excludes $\le D_0$ prior issues plus outer vetoes, so $P_{\mathrm{res}} > 2 D_0 + \text{outer vetoes}$ ensures deterministic legality with $\le 1$ hit per diverted copy. Adding $\le a|S|$ direct leaf-to-center copies (by~\eqref{eq:arboricity}) and setting $w = 6 w'$ gives cutoff $M 2^{-3w'}$ and $E_* = o(M 2^{-12w'}) = o(M 2^{-6w'})$.
\end{proof}

\subsection{One-sided incidence controller, fractional-cover layers, and shifted grids}
\label{subsec:adv-layer-barriers}

To handle all rank gaps strictly below $s = \lfloor (\log_2 a) / 2000000 \rfloor$
on a shared physical rank clock, we pair a fractional-vertex-cover layer
matching with dyadic split contact barriers on two half-layer shifted grids.
We first isolate the deterministic one-sided incidence controller used to cap
direct pairs at every prefix.

\begin{lemma}[One-sided incidence controller]\label{lem:adv-onesided}
Let $\mathcal{X}$ and $\mathcal{U}$ be two disjoint finite sets of size at most
$M$ each (called \emph{sites} and \emph{labels}, e.g., two tagged copies of a
vertex set). At each draw at a site $y \in \mathcal{X}$, an adaptive adversary
presents a finite predictable initial menu $D$, and each option $d \in D$
offers a predictable label set $A_d \subseteq \mathcal{U}$; selecting $d$
creates a fixed record $(y, A_d)$. For $X_0 \subseteq \mathcal{X}$ and
$U_0 \subseteq \mathcal{U}$, let $Z(X_0, U_0)$ count the records at sites in
$X_0$ whose chosen set meets $U_0$ (once per record).

Before testing the menu at a draw at $y$, insert one link from $y$ to each
distinct label in $\bigcup_{d \in D} A_d$ in a growing bipartite multigraph
(retained regardless of the choice). Assume this multigraph has maximum degree
(with multiplicity) at most $D_0 \ge 2$ and at most $D_0$ draws occur at each
site. Fix $m_0 \ge 2$ and set
\[
  J_1 = \lceil \log_2(2 m_0) \rceil, \qquad
  G_1 = \lceil \log_2(2 + D_0) \rceil, \qquad
  H_1 = G_1 J_1.
\]
Assume that on every realized prefix one may set aside (offline) at most
$a \ge 1$ entire draws per site so that over all remaining draws, every label
$v \in \mathcal{U}$ satisfies
\begin{equation}\label{eq:os-tau}
  \sum_{\text{draws not set aside}}
    \frac{|\{d \in D : v \in A_d\}|}{|D|} \le \tau
\end{equation}
for a parameter $\tau \ge 0$. Then for every fixed rejection fraction
$\rho_{\mathrm{inc}} \in (0, 1/8]$:
\begin{enumerate}
  \item \emph{(Deterministic small-set bound)} There is a deterministic online
        filter deleting at most a $\rho_{\mathrm{inc}}$ fraction of every
        initial menu such that, along every surviving history and at every
        prefix, for all $X_0 \subseteq \mathcal{X}$ and
        $U_0 \subseteq \mathcal{U}$ with $|X_0| + |U_0| \le m_0$,
        \begin{equation}\label{eq:os-small}
          Z(X_0, U_0)
          \le C_{\rho_{\mathrm{inc}}}
              \Bigl[(a + H_1) H_1^2 J_1\, |X_0|
                    + (1 + \tau) H_1 J_1\, |U_0|\Bigr].
        \end{equation}
  \item \emph{(All-set extension)} Suppose in addition that each draw samples
        uniformly from the options surviving this filter and any further
        predictable filters leaving at least $\delta |D|$ options
        ($\delta > 0$ fixed). Then for any $w_{\mathrm{ext}} \ge \log_2(2 m_0)$
        and $\eta = M 2^{-4 w_{\mathrm{ext}}}$, except with probability at most
        $\exp(-\Omega(w_{\mathrm{ext}}))$ (with arbitrarily large decay
        constant upon enlarging $C_{\delta, \rho_{\mathrm{inc}}}$),
        simultaneously on all prefixes and all $X_0 \subseteq \mathcal{X}$,
        $U_0 \subseteq \mathcal{U}$,
        \begin{equation}\label{eq:os-all}
          Z(X_0, U_0)
          \le C_{\delta, \rho_{\mathrm{inc}}}
              \Bigl[(a + H_1) H_1^2 J_1\, |X_0|
                    + (1 + \tau) H_1 J_1\, |U_0|
                    + \frac{w_{\mathrm{ext}}}{m_0}\bigl(|X_0| + |U_0|\bigr)
                    + \eta\Bigr].
        \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1): Ball controller.}
For each $r \in \mathcal{X} \cup \mathcal{U}$, maintain its closed radius-$R_1$ ball ($R_1 := 16 J_1$) in the growing possible-link multigraph; each ball has size at most $N := (D_0 + 2)^{R_1 + 1}$ ($\log_2 N = O(H_1)$), and each vertex lies in $\le N$ balls. Inside ball $r$, give each label $v$ a monotone integer \emph{level} starting at~$0$, set $j_* := \lceil 2\log_2(2N) \rceil = O(H_1)$, stop if any label reaches $j_*$ (ruled out below), and let $V_j$ be the labels in ball $r$ at level $\ge j$.

At a draw at site $y$ in ball $r$, for each $0 \le j < j_*$ and power of two $u \le D_0$ ($\le G_1$ values), let $p_{y,j,u}$ be the fraction of initial options $d \in D$ with $|A_d \cap V_j| \ge u$, and call $(j, u)$ \emph{ready} at $(y, r)$ once the pre-draw running sum of $p_{y,j,u}$ reaches $K := \lceil 2a + H_1 \rceil$. Maintain at $y$ two equal-weight singleton local accounts per $(r, j, u)$ (ready and nonready, scoring~$1$ when $|A_d \cap V_j| \ge u$ in the respective state; $N_{\mathrm{acc}} := 2 N j_* G_1$, $\log_2(2 N_{\mathrm{acc}}) = O(H_1)$) and run the local account filter~\eqref{eq:local-filter} with threshold factor $1/\rho_{\mathrm{inc}}$: this deletes $\le \rho_{\mathrm{inc}}$ of each initial menu and guarantees by~\eqref{eq:local-count} that every account scores $\le c_0(H_1 + U')$ times ($c_0 = O(1/\rho_{\mathrm{inc}})$, $U'$ its pre-draw fraction sum). In particular, every nonready account scores $\le c_0(H_1 + K + 1) = O_{\rho_{\mathrm{inc}}}(a + H_1)$ times. After choosing a surviving option $d$ at $y$, in each ball $r \ni y$ and for each $v \in A_d$ in ball $r$ of pre-draw level $j$, let $u$ be the largest power of two $\le |A_d \cap V_j|$; award $v$ one level-$j$ \emph{charge} in ball $r$ if $(j, u)$ is ready at $(y, r)$, raising $v$ to level $j+1$ upon reaching $b := \lceil 33 c_0(1 + \tau) \rceil$ charges.

To exclude level overflow in ball $r$, let $V_j^*$ be the final labels reaching level $j$, $X_{j,u}$ the sites whose running sum for $(j, u)$ reaches $K$, and $P_{j,u}$ the sum of $p_{y,j,u}$ over draws at $X_{j,u}$. Then $K|X_{j,u}| \le P_{j,u}$. Summing $u \le |A_d \cap V_j|$ gives $\le 2|A_d \cap V_j|$ on each non-set-aside draw while the $\le a$ set-aside draws per site contribute $\le a|X_{j,u}|$, so~\eqref{eq:os-tau} gives $\sum_u u(P_{j,u} - a|X_{j,u}|) \le 2\tau|V_j^*|$. Since $K \ge \max(2a, H_1)$, we obtain $\sum_u u P_{j,u} \le 4\tau|V_j^*|$ and total ready scores $\le c_0(H_1|X_{j,u}| + P_{j,u}) \le 2 c_0 P_{j,u}$ for $(j, u)$, each charging $< 2u$ labels; hence $b|V_{j+1}^*| \le 4 c_0 \sum_u u P_{j,u} \le 16 c_0 \tau|V_j^*|$, forcing $|V_{j+1}^*| \le \frac{1}{2}|V_j^*|$. Because $|V_0^*| \le N$, level $j_*$ is never reached. Thus in each ball $r$, every site has $O_{\rho_{\mathrm{inc}}}((a + H_1)H_1^2)$ nonready scores and every label has $\le b j_* = O_{\rho_{\mathrm{inc}}}((1 + \tau)H_1)$ ready charges.

For any $|X_0| + |U_0| \le m_0$, pick one $v \in A_d \cap U_0$ per counted record, insert the analysis edges $yv$ chronologically on $X_0 \cup U_0$, and apply Lemma~\ref{lem:adv-reference} ($R_* = R_1 = 16 J_1 \ge 4\ln m_0$). Since possible links are inserted before menu testing, whenever $y$ and $v$ share a reference $r$ just after inserting $yv$, both already lay in ball $r$ before the draw, charging either $y$'s nonready score or $v$'s ready charge in ball $r$. Summing over $O(J_1)$ expected references per vertex (agreement probability $\ge 1/2$) yields~\eqref{eq:os-small}.

\paragraph{Part~(2): All-set extension.}
Selecting one witness pair $(y, v) \in X_0 \times U_0$ per counted record, edges joining distinct earlier components cost $\le |X_0| + |U_0|$, and maximal earlier components of size $\le m_0$ are bounded by~\eqref{eq:os-small}. For larger earlier components, maintain permanent actual-record lists of length $\le D_0$ at each vertex: there are $\le \binom{2M}{l} 2^{l+2u} D_0^u$ descriptions of $(l, u)$ starts and marks, and setting aside $\le a$ draws per identified site with~\eqref{eq:os-tau} bounds the predictable hit sum by $(a + \tau/\delta)(l+u)$. By Lemma~\ref{lem:adv-moment} ($\theta = 2$) at threshold $C'_\delta(l\log_2(2\mathrm{e}M/l) + (G_1 + a + \tau)(l+u) + w_{\mathrm{ext}})$, all descriptions hold simultaneously except with probability $\exp(-\Omega(w_{\mathrm{ext}}))$. Sampling starts in $X_0 \cup U_0$ at rate $1/m_0$ (using $\le |X_0| + |U_0|$ marks) captures every large-component pair with probability $\ge 1 - 1/\mathrm{e}$. Writing $M = \eta 2^{4w_{\mathrm{ext}}}$ and using $x\ln(\mathrm{e}/x) \le 1$ ($x = l/\eta$) gives $l\log_2(2\mathrm{e}M/l) \le (4 w_{\mathrm{ext}} + 1)l + \eta/\ln 2$ (and $0$ at $l = 0$); taking expectations with $\Exp[l] = (|X_0| + |U_0|)/m_0$ proves~\eqref{eq:os-all}.
\end{proof}

We now construct the layer contact barriers on two half-layer shifted grids for all short rank gaps below $s = \lfloor (\log_2 a) / 2000000 \rfloor$.

\begin{theorem}[Layer contact barriers and shifted grids]
\label{thm:adv-layer-barriers}
Let $n \ge 2$ and $J^{10000} \le a \le q$ (with $X$ sufficiently large), and set
\[
  Q = a^{1/1000}, \qquad
  s = \left\lfloor \frac{\log_2 a}{2000000} \right\rfloor
    = \left\lfloor \frac{\log_2 Q}{2000} \right\rfloor \ge 1.
\]
Consider an adaptive stream of arboricity at most $a$ on at most $n$ vertices
running on a shared global physical rank process in Mode~II
(Lemma~\ref{lem:adv-clock} and Lemma~\ref{lem:adv-volume}), with stage spacing
$w = \lceil q J \rceil$, trailing strip $\ell = \lceil 100 J \rceil$, nominal
bottoms $h_i = i w$, $k = \lceil 4X / w \rceil$, and capacities
$M_i = \min(n, \lfloor 4n 2^{-h_i} \rfloor)$ ($0 \le i \le k$, $M_k = 0$).
Then there is a randomized online trial using $O(aq)$ real colors in total
(one shared crossing palette plus two shifted grids of three palettes each, all
of size $P = \lceil C a q \rceil$ for a sufficiently large absolute constant
$C$) that processes all copies of pre-insertion rank gap strictly below $s$
(or any predictable subsequence thereof) such that, except with total failure
probability $O(X^{-9})$ across all stages (at most $O(X^{-10})$ per stage):
\begin{enumerate}
  \item Every assigned edge forms a globally legal forest in its color, and all
        outer Mode~II designations and vetoes are respected.
  \item Every stage $i$ obeys the Mode~II local excess bound
        \eqref{eq:adv-mode2-hyp} with $\bar L = a$:
        $\excop_i(A) \le C_0 a |A|$ simultaneously for every set $A$ of
        registered stage-$i$ positions with $|A| \ge M_i 2^{-3w}$ (and in fact
        $|A| \ge M_i 2^{-4(w+\ell)}$), where $C_0$ is an absolute constant
        independent of $C$ and $D$.
  \item The total non-physical global rank-volume charge contributed by this
        system (short-copy synchronization, higher-peer triggers, internal
        layer-boundary requests, and Mode~II departure floors) is
        $o(F) + o(n)$, where $F = \sum_{v \in V} 2^{r_v}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Here $J^{10} \le Q = a^{1/1000} \le q^{1/1000}$, $2^s \le Q^{1/2000}$, and $k = O(q)$. Maintain Mode~II nested global-excess maximizers $V = T_0 \supseteq \cdots \supseteq T_k$ on the $7P$ shared colors (one shared crossing palette of Section~\ref{sec:shared-crossing} plus six stage palettes below) with thresholds $b_i = i D a$ ($D > 4(C_0 + 1)$ chosen after $C_0$ and before $C$, so $b_k = O(Daq) \le P/64$), mandatory sets $T_i^{\mathrm{old}} \cup \{v : r_v \ge h_i + \ell\}$, and departure-floor demands $r_v \ge h_i$.

\paragraph{Shifted layer grids and parameters.}
In stage $i$ ($M = M_i$, local rank $\min(w+\ell, \max(0, r_v - h_i)) \in [0, w+\ell)$), set $L_{\mathrm{lay}} = 2\lfloor q/(2Q) \rfloor \in [q/(2Q), q/Q]$ ($\gg \ell, s$) and partition $[0, w+\ell)$ by two grids: Grid~1 with layers $[j L_{\mathrm{lay}}, (j+1)L_{\mathrm{lay}})$ and Grid~2 with initial half-layer $[0, L_{\mathrm{lay}}/2)$ followed by $[L_{\mathrm{lay}}/2 + j L_{\mathrm{lay}}, L_{\mathrm{lay}}/2 + (j+1)L_{\mathrm{lay}})$ (clipped at $w+\ell$). Every pair of ranks differing by $< s$ lies in a single layer of at least one grid; route each internal short copy to the first such grid. Each grid has $d \le 2 + (w+\ell)/L_{\mathrm{lay}} = O(QJ) \le Q^2$ layers, every interior inactive layer has full length $L_{\mathrm{lay}} \ge q/(2Q)$, and newly entering vertices start inside the first layer of both grids.

Impose permanent symmetric synchronization demands $|r_u - r_v| \le \delta_{\mathrm{syn}} := \lceil 100 J \rceil$ on all accepted short copies. Up to rank $4X$, Lemma~\ref{lem:adv-clock}(5) gives global short-copy degree $O(a X Q^{1/2000}) \le X^2$ (rank-volume cost $\le 2^{1-100J} X^2 F = o(F)$ by Lemma~\ref{lem:adv-clock}(4c)), stage degree $O(a q J Q^{1/2000}) = q^{O(1)}$, and single-layer degree $O(a L_{\mathrm{lay}} Q^{1/2000}) = o(P)$. Give each grid two \emph{primary palettes} (odd vs.\ even layers, separated by full inactive layers of length $L_{\mathrm{lay}}$) and one \emph{exception palette}, each of size $P$. Set
\begin{align*}
  \theta &= Q^{-200}, &
  T_0 &= a Q^{-100}, &
  t &= \left\lceil \frac{16(w+\ell)}{a\theta} \right\rceil, \\
  K &= \lceil a Q^{-300} \rceil, &
  u &= \lceil q Q^{-500} \rceil, &
  F &= Q^8, \qquad D_1 = a Q^{35}.
\end{align*}
By $Q \ge J^{10}$ and $a \le q$,
\begin{equation}\label{eq:lcb-margins}
  2t = O(q J Q^{-800}) = o(u), \quad
  \frac{D_1 u}{P} = O(Q^{-465}), \quad
  \frac{K}{F} \ge Q^{692}, \quad
  \frac{K u}{F} \gtrsim q Q^{192} \gg w + \ell.
\end{equation}

\paragraph{Matching layers and fractional vertex-cover group movement.}
Fix one primary palette. Every position starts \emph{live} as a singleton \emph{entry group} in the bottom layer of each primary color (dropping a member is permanent). Each live tree resides at a current layer and elects one live member already physically in that layer as its \emph{actor}; primary options join actors of distinct trees in the current layer (respecting Mode~II vetoes), retain the two old entry groups until movement, and \emph{freeze} the merged tree for the rest of that layer (so physical degree in each primary color is $\le d$).

At each internal boundary $j$ (global rank $z_j$ between layers $j$ and $j+1$), maintain a growing set $A_j$ of positions requesting rank $z_j$ (imposing $r_v \ge z_j$ and adding any physical crosser of $z_j$ to $A_j$). Call two registered live members of the same layer-$j$ color-$c$ tree \emph{incompatible} if they come from \emph{different} entry groups and have physical color-$c$ tree distance $\ge 3$. With fractional variables $m_{v,c} \in [0, 1]$ ($v \notin A_j$) obeying $m_{v,c} + m_{u,c} \ge 1$ on every incompatible pair $\{u, v\}$, frozen charges $f_v \ge 0$ (initially~$0$ at boundary $j$), and temporary shifts $e_v \ge 0$, maintain strict feasibility of $f_v + \sum_c m_{v,c} + e_v < T_0$ ($v \notin A_j$). By von Neumann's minimax theorem on the fractional-cover polytope $\mathcal{M}$ and simplex $\Delta(V_{\mathrm{loc}} \setminus A_j)$,
\[
  \Phi(e) := \min_{m \in \mathcal{M}} \max_{v \notin A_j} \Bigl(f_v + \sum_c m_{v,c} + e_v\Bigr)
           = \max_{\lambda \in \Delta} \min_{m \in \mathcal{M}} \sum_{v \notin A_j} \lambda_v \Bigl(f_v + \sum_c m_{v,c} + e_v\Bigr).
\]
For an obligatory physical crossing by $v$, continuously raise $e_v \to T_0$ until $v$ is requested; at a primary merger in layer $j$, continuously raise the new cross-group right-hand sides $t_{\mathrm{int}} \in [0, 1]$ from $0$ to $1$. Whenever $\Phi$ hits $T_0$, take optimal $(m^*, \lambda^*)$ and add the tight batch $E := \{v \notin A_j : \lambda^*_v > 0\}$ to $A_j$. Optimality gives:
\begin{itemize}
  \item Every $v \in E$ has $f_v + \sum_c m^*_{v,c} + e_v = T_0$, and whenever $m^*_{v,c} > 0$, color $c$ has an incompatible partner $u \in E$ (else setting $m'_{w,c}=1$ on $w \notin E$ and $m'_{v,c}=0$ remains feasible and lowers the dual objective).
  \item In every non-interpolating unprocessed tree meeting $E$, some $x \in E$ has $m^*_{x,c} \le 1/2$ (else replacing $m^*_{w,c}$ by $1/2$ on that tree lowers the dual). Move $x$ and all members compatible with $x$ as one new entry group to layer $j+1$ (forwarding across higher $j'$ if already meeting $A_{j'}$, registering new variables at~$0$), drop every member $u$ incompatible with $x$ (each having $m^*_{u,c} \ge 1/2$), add $1/2$ to $f_u$ if $u \notin E$, and delete the tree's boundary-$j$ variables.
  \item If $E$ arises during merger interpolation and meets the interpolating tree, simply drop all members of $E$ from that tree (keeping it frozen in layer $j$), adding $\le 1$ extra drop per vertex at boundary $j$.
\end{itemize}
Iterating until strict feasibility returns terminates in finitely many steps and yields three deterministic invariants:
(i) every vertex suffers $\le 2 T_0 + 1$ drops at boundary $j$ (each earlier drop adds $1/2$ to $f_v$, each ordinary drop on joining $E$ has $m^*_{v,c} \ge 1/2$, plus $\le 1$ interpolating drop), hence $\le d(2T_0 + 1) = O(a Q^{-98}) = o(a)$ drops overall;
(ii) every \emph{unforced} requester $v \in A_j$ ($e_v = 0$) satisfies $f_v + \sum_c m^*_{v,c} = T_0$, so $v$ met another member of $A_j$ while both were live at tree distance $\ge 3$ in $\ge T_0$ distinct primary colors;
(iii) moving a group keeps $x$'s old group plus opposite members at distance $\le 2$ from $x$ ($\le 1 + d^2$ members, diameter $+4$), so across $\le d$ layers every live group has size $\le 1 + d(1 + d^2)$ (merged live size $\le 2 + 2d(1+d^2) \le 4 Q^6 \le F$) and physical diameter $\le 4d + 2$ (all live members at a merger lie within short-copy distance $L_0 := 10(d+1)$).

\paragraph{Direct-pair stop, elections, remote positions, and availability.}
Call a pair across the two live parts of a primary merger \emph{direct} if at least one member is a physical endpoint of that merger, let $B(S)$ count direct pairs (with color multiplicity) inside $S$, and stop on any first violation of
\begin{equation}\label{eq:lcb-direct}
  B(S) \le a Q^{12}|S| \qquad (S \subseteq [M]).
\end{equation}
Impose a \emph{higher-peer rank trigger}: increment $r_v$ by~$1$ whenever $v$ has $\ge b_{\mathrm{hp}} := \lceil a Q^{30} \rceil$ direct pairs to partners of current rank $\ge r_v$. When an entrant batch enters a layer needing actors for newly arrived eligible trees, iteratively peel a vertex of direct degree $\le 2aQ^{12}$ in the remaining batch (guaranteed by~\eqref{eq:lcb-direct}) and elect the \emph{last} deleted candidate of each tree.

Before a vertex $v$'s \emph{first} missed election in a color, every merger involving $v$ had $v$ as an actor, so all other live members of $v$'s tree are direct partners of $v$: if another actor is elected before $v$ enters the layer, that gives a direct higher peer before $v$'s entry ($\le b_{\mathrm{hp}} + F$ colors/layer); if $v$ enters in the election batch, peeling bounds missed elections by $2aQ^{12}$. Across $d$ layers, $v$ suffers $O(d b_{\mathrm{hp}})$ first missed elections and thus at most $O(d^2 b_{\mathrm{hp}}) = O(a Q^{34}) \le D_1$ distinct remote (actor, color, layer) triples. Unavailable primary colors at a live vertex come from first missed elections ($O(d b_{\mathrm{hp}})$), drops ($o(a)$), frozen trees at physical endpoints ($o(P)$), and outer Mode~II vetoes ($\le P/64$), leaving $\ge P/2$ primary options before barriers.

To verify~\eqref{eq:lcb-direct}, run two instances of Lemma~\ref{lem:adv-onesided} (one per endpoint as site $y$, opposite live part as $A_d$, $\rho_{\mathrm{inc}} = 1/32$) on the post-barrier menu ($\ge 3P/8$). With $D_0 = q^{O(1)}$ ($G_1 = O(J)$), $m_0 = \lceil q^{15} \rceil$, and $w_{\mathrm{ext}} = 2X$ ($J_1 = O(J)$, $H_1 = O(J^2)$), offline outdegree-$a$ orientation sets aside $\le a$ draws per site and charges each label's $\le P + D_1 = O(P)$ actor-color positions on $\le a$ copies at fraction $O(1/P)$, giving $\tau = O(a)$. By Lemma~\ref{lem:adv-onesided}(2) (error $\exp(-\Omega(2X)) \ll X^{-10}$), $B(S) \le 2F \cdot Z(S, S) = O(F a J^7)|S| + o(1) = o(a Q^{12})|S|$ for all nonempty $S$, excluding~\eqref{eq:lcb-direct}.

\paragraph{First-appearance path property and dyadic split contact barriers.}
In any active layer of a primary palette, whenever $v$ first occurs as a live member of a chosen merger in that layer, the short-copy path of length $\le L_0$ from $v$ to the actor of \emph{any later option in this layer} offering $v$ is \emph{already present}: mergers freeze trees for the layer, so that later path lies strictly in earlier active layers; just before $v$'s first occurrence, $v$ connects in $\le L_0$ edges to its acting endpoint in the present layer, so any missing edge on the later path would put its near endpoint within $2 L_0 \delta_{\mathrm{syn}} = O(Q^2 J) \ll q/(2Q) \le L_{\mathrm{lay}}$ ranks of the present layer, strictly above every earlier active layer.

Reset at each active layer a growing \emph{layer contact graph} on $[M]$ inserting all pairs across the two live parts of every chosen primary merger (degree $\le PF = q^{O(1)}$). Put $R_{\mathrm{bar}} := \lceil 64 J \rceil$. At each $r \in [M]$, keep a chronological list of all vertices in $r$'s radius-$R_{\mathrm{bar}}$ ball that have appeared in a primary merger in this layer (padded to $N_{\mathrm{bar}} = 2^{O(J^2)}$) with all dyadic splits. For each $(r, \text{split})$ and $|U| \le 2t$, count primary draws joining two opposite-half listed members of $U$ (one per old live part) with at least one \emph{remote} witness (distinct from its side's actor); call $U$ \emph{tight} at count $K|U|$. On a proposal, prohibit options incrementing any tight $U$ and charge the actor on the \emph{left-half} witness's side. Route to the exception palette if $> P/8$ options are prohibited; else delete them (leaving $\ge 3P/8$), apply the two Lemma~\ref{lem:adv-onesided} filters (removing $\le P/16$), and sample uniformly (probability $O(1/P)$).

For $|S| \le 2t$, selecting $\le 1$ \emph{inherited} (remote-witness) contact per primary draw on $S$, discarding $\le |S|$ first-appearance selections per layer, and applying Lemma~\ref{lem:adv-reference} ($R_* = R_{\mathrm{bar}} \ge 4\ln(2t)$) bounds inherited contacts per layer by $O(K J^3)|S|$ (summing $K|S_r \cap I|$ over $O(J^2)$ depths and $O(J)$ references). Summing over both primary palettes and $d \le Q^2$ layers gives
\begin{equation}\label{eq:lcb-small}
  O(d K J^3)|S| = O(a Q^{-297.7})|S| = o(a \theta)|S| \qquad (|S| \le 2t).
\end{equation}

\paragraph{Exceptional positions and pending-tie exception palette.}
Call $x$ \emph{exceptional} in an active layer if $> P/16$ prohibited options are charged to $x$ at some proposal. Since each witness pair identifies one of $\le D_1$ remote actor-color positions of a remote witness, the union of chosen tight sets $U_j$ has size $\ge P/(16 D_1) = \Omega(q Q^{-35}) \gg 2u$; pick an initial union $U = \bigcup_{j=1}^m U_j$ of size $s = |U| \in [u, 2u]$ (using $2t = o(u)$ from~\eqref{eq:lcb-margins}). Putting $V_j = U_j \cap \bigcup_{l<j} U_l$ gives $\ge K|U_j \setminus V_j|$ draws per $j$; since each draw has $\le F$ live members, each draw is counted $\le 2F$ times, giving $\ge Ks/(2F)$ distinct earlier primary draws with an inherited contact on $U$. By the first-appearance path property, when the left-half witness $v$ of $U_j$ entered $r_j$'s list, the $\le L_0$-edge short-copy path from $v$ to $x$ already existed, so every counted draw of $U_j$ had both endpoints within short-copy distance $(2 R_{\mathrm{bar}} + 1)L_0$ of $x$ strictly before the draw (chronological list length $q^{O(R_{\mathrm{bar}} L_0)} = 2^{O(d J^2)}$).

For fixed $s \in [u, 2u]$ and $s$ ordinals on $x$'s ball list, offline outdegree-$a$ orientation bounds the predictable hit sum by $O((a D_1 s + a s D_1 s)/P) = O(Q^{35} s + a Q^{-465} s) = o(Ks/F)$ via~\eqref{eq:lcb-margins}. By Lemma~\ref{lem:adv-moment} ($\theta = 2$) and a union bound over $s$, $2^{O(s d J^2)}$ ordinals ($d J^2 = o(K/F)$), and $d \le Q^2$ layers, $x$ is exceptional in stage $i$ with probability $\le 2^{-\Omega(Ku/F)} \le 2^{-12(w+\ell)}$. By Markov's inequality (error $\le 2^{-6(w+\ell)} \ll X^{-10}$), $\le M 2^{-6(w+\ell)}$ exceptional positions occur, yielding $o(M 2^{-4(w+\ell)})$ exceptional copies. Color them in the exception palette via the pending-tie rule of Section~\ref{sec:tied-transfers} (releasing upon the first endpoint reaching the next layer): pending ties ($o(P)$), permanent losses ($\le 64 a d = o(P)$ by Lemma~\ref{lem:adv-clock}(2)), and Mode~II vetoes ($\le P/64$) always leave a legal color, adding $o(M 2^{-4(w+\ell)})$ hits.

\paragraph{Distance-at-least-three witnesses, stage excess, and global volume.}
Call a live witness \emph{far} if its tree distance from its endpoint is $\ge 2$, and a draw's side \emph{light} (for an identified set) if $\le \theta$ of the initial primary menu offers a far witness from that set on that side. For $|S| \ge M 2^{-4(w+\ell)}$ and $|Y| \le |S|$, count primary draws with: (C1) remote witnesses from $S$ on both sides; (C2) one endpoint in $S$ and a far witness from $S$ on the opposite light side; (C3) one endpoint in $Y$ and a remote witness from $S$ opposite. Every draw in~(C1)--(C3) is an inherited contact on $S$ (or $S \cup Y$): component-joining edges cost $\le |S| + |Y|$, earlier components of size $\le 2t$ cost $o(a\theta)(|S| + |Y|)$ by~\eqref{eq:lcb-small}, and larger components are bounded by earlier-contact replay (live-contact lists of log length $O(J)$, $S/Y$ tags, $1/t$-sampling): offline orientation gives predictable sums $O(a D_1/P)n' = o(a\theta)n'$ for~(C1), $O(a\theta + a D_1/P)n' = O(a\theta)n'$ for~(C2), and $O(a n'_Y + a\theta n')$ for~(C3) (as $D_1/P = O(Q^{35}/q) = o(\theta)$). By Lemma~\ref{lem:adv-moment} ($\theta = 2$) and start cost $O((w+\ell + \log_2(2t))/t) = O(a\theta)$, with error $O(X^{-10})$, simultaneously (C1), (C2) $\le O(a\theta)|S|$ and (C3) $\le O(a\theta|S| + a|Y|)$.

Let $Y$ be the endpoints where $> \theta$ of some primary menu offered a far witness in $S$; then $|Y| \le O(D_1/(P\theta))|S| = O(Q^{235}/q)|S| \le |S|$. Tracing each pair $(y, c)$ ($y \in Y$ offering a far $v \in S$ in color $c$) back to the first live meeting of $y$ and $v$ charges either a~(C3) draw (if $y$ was a physical endpoint) or a remote position of $y$ ($\le D_1|Y|$), totaling $O(a\theta|S| + a|Y| + D_1|Y|) = O(a\theta)|S|$ pairs (since $D_1|Y|/(a|S|) = O(Q^{270}/q) = o(\theta)$). Every live distance-$\ge 3$ meeting inside $S$ comes from~(C1), (C2), or $\le d$ mergers per pair $(y, c)$ ($y \in Y$); multiplying by $\le F$ live members per merger gives
\begin{equation}\label{eq:lcb-dist3}
  O(d F a \theta)|S| = O(a Q^{-190})|S| = o(a Q^{-110})|S|
  \qquad (|S| \ge M 2^{-4(w+\ell)})
\end{equation}
incidences $(v, c)$ with $v \in S$ meeting another member of $S$ at live tree distance $\ge 3$. The same small-component and replay bounds give $O(a)|S|$ ordinary inherited live hits; adding $\le a|S|$ physical hits, $o(a)|S|$ drops, and $o(|S|)$ exception hits proves Part~(2) across all six palettes (error $O(k X^{-10}) = O(X^{-9})$).

Finally, at any completed or frozen-completed state ($F = \sum_v 2^{r_v}$, $S_z = \{v : r_v \ge z\}$, $\sum_{z\ge 0} 2^z|S_z| \le 2F$):
(a) short-copy synchronization costs $o(F)$;
(b) higher-peer triggers at rank $r$ in one stage/primary palette number $\le (2aQ^{12}/b_{\mathrm{hp}})|S_r| = O(Q^{-18})|S_r|$ by~\eqref{eq:lcb-direct}, summing over $\le 2$ overlapping stages and $4$ primary palettes to $o(F)$;
(c) at boundary $j$ of stage $i$ (global rank $z \le h_i + w + \ell$), invariant~(ii) and~\eqref{eq:lcb-dist3} bound unforced requesters in $A_j$ ($|A_j| \le |S_z|$) by $(o(aQ^{-110})/T_0)|S_z| + M_i 2^{-4(w+\ell)} = o(Q^{-10})|S_z| + M_i 2^{-4(w+\ell)}$, summing to $o(F) + O(kd) \cdot 4n 2^{-3(w+\ell)} = o(F) + o(n)$;
(d) Mode~II departure floors cost $\le 4k 2^{-\ell} F + 4k 2^{-2w} n = o(F) + o(n)$ by Lemma~\ref{lem:adv-volume}(1b).
This establishes Part~(3).
\end{proof}

\subsection{Matching epochs for finite gap ranges}
\label{subsec:adv-matching-epochs}

We now handle all finite gap ranges $s \le g < J/100$ on the shared physical
rank clock at cost $O(a q \sqrt{d})$ colors, avoiding any $\sqrt{\log(2d)}$
loss by running a single dual long/short matching-epoch engine across all
finite ranges simultaneously.

\begin{theorem}[Matching epochs for finite gap ranges]
\label{thm:adv-matching-epochs}
Let $n \ge 2$ and $J^{10000} \le a \le q$ (with $X$ sufficiently large), and
put
\[
  d = 1 + \frac{J}{\log_2 a}, \qquad
  s = \left\lfloor \frac{\log_2 a}{2000000} \right\rfloor \ge 1,
\]
letting $g_{\mathrm{last}}$ be the smallest integer of the form $2^j s$
($j \ge 0$) satisfying $g_{\mathrm{last}} \ge J/100$. Consider an adaptive
stream on at most $n$ vertices of arboricity at most $a$ and maximum degree
$\Delta$ satisfying $\log_2(2 + \Delta) \le J^{10}$, running on a shared global
physical rank process (Lemma~\ref{lem:adv-clock}). Then there is a randomized
online trial consisting of two concurrent stage systems (a Mode~I \emph{long}
system and a Mode~II \emph{short} system in Lemma~\ref{lem:adv-volume}) using
$O(a q \sqrt{d})$ real colors in total that processes all copies whose
pre-insertion rank gap lies in $[s, g_{\mathrm{last}})$ such that, except with
total failure probability $O(X^{-9})$ across all stages:
\begin{enumerate}
  \item Every assigned edge forms a globally legal forest in its color, and
        all Mode~I and Mode~II designations and vetoes are respected.
  \item Every long stage $i$ obeys the Mode~I hypothesis
        \eqref{eq:adv-mode1-hyp} with constant price $\delta = D L$
        ($R_\delta = 1$), zero bad names ($\beta_i = 0$), and all-set excess
        at most $2 L |S|$ across its two parity matching pools; every short
        stage $h$ obeys the Mode~II hypothesis~\eqref{eq:adv-mode2-hyp} with
        $\bar L = a$.
  \item For any prescribed large rank-cut multiplier $C_2 \ge 1$, the combined
        non-physical global rank-volume charge of both systems (finite-gap
        synchronization links, whole-parity epoch rank cuts, and both systems'
        departure floors) is at most $(8 / C_2) F + o(F) + o(n)$, where
        $F = \sum_{v \in V} 2^{r_v}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Partition $[s, g_{\mathrm{last}})$ into \emph{finite gap ranges} $[g, 2g)$ for $g = r s$ ($r = 1, 2, 4, \ldots$, $g < J/100$); since $a \le q$ gives $s \le J/4000000 < J/100$, the collection is nonempty with $r = O(d)$ and $d = \Theta(J/\log_2 a) \in [2, J]$. Set
\[
  U = q\sqrt{d}, \quad
  W = \lceil U \log_2 a \rceil, \quad
  T = 2\lceil X^{0.1}/2 \rceil, \quad
  w = TW, \quad
  \ell = \lceil 100J \rceil, \quad
  \pi = J^{-8}, \quad
  L = C_L a T
\]
($C_L \ge 1$ large absolute). Using $X/q = qJ$, we have $X/W = \Theta(U)$, $J^{15} \ll W \le q J^{3/2} \ll q J^5$, and $w = O(X^{0.6} J) \ll X$.

\paragraph{Dual long/short rank systems and routing.}
Run two overlapping stage systems on the shared physical rank clock (Section~\ref{subsec:adv-volume}):
\begin{itemize}
  \item \emph{Long system (Mode~I):} spacing $w = TW$, strip $\ell$, bottoms $h_i = iw$, $k_{\mathrm{long}} = \lceil 4X/w \rceil = O(U/T)$, capacities $M_{\mathrm{long},i} = \min(n, \lfloor 4n 2^{-iw}\rfloor)$, local departure maximizer (Lemma~\ref{lem:adv-departure}) at constant price $\delta = DL$ ($R_\delta = 1$, $D > 16$, no bad names), and a $16a$-color private crossing palette per lower long stage. Subdivide long stage $i$ into $T$ consecutive \emph{epochs} $j = iT, \dots, (i+1)T - 1$ starting at ranks $jW$ (only the last includes strip $\ell$), using two disjoint matching pools of size $P_{\mathrm{pool}} = \Theta(aU)$ for even and odd epoch parities (so active epochs of one parity are separated by an inactive epoch of length $W$).
  \item \emph{Short system (Mode~II):} spacing $W$, strip $\ell$, bottoms $h'_h = hW$, $k_{\mathrm{short}} = \lceil 4X/W \rceil = O(U)$, capacities $M_{\mathrm{short},h} = \min(n, \lfloor 4n 2^{-hW}\rfloor)$, nested global-excess maximizers with thresholds $b_h = h D_s a$ ($D_s$ large), one shared crossing palette (Section~\ref{sec:shared-crossing}), three marked-star palettes indexed by $j \bmod 3$, and three unissued-root reserve palettes, all of size $P_{\mathrm{short}} = \Theta(aU)$.
\end{itemize}
Note $k_{\mathrm{long}}\delta = O(DC_L aU)$ and $k_{\mathrm{short}} D_s a = O(D_s aU)$. Route each finite-gap copy $x \to y$ ($r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}}$, gap in $[g, 2g)$) as follows:
(1) \emph{different long stages:} first unused color at $x$ from its long stage's $16a$-color private crossing palette (mandatory departure on the $16a$-th issue, Lemma~\ref{lem:adv-departure}(4); $O(aU/T) = o(aU)$ colors total);
(2) \emph{same long stage, different epochs:} first unused color at $x$ from a dedicated $64a$-color private palette for $x$'s epoch (always available by Lemma~\ref{lem:adv-clock}(2), globally acyclic by decreasing arrival times; $O(aU)$ colors across $O(U)$ epochs);
(3) \emph{same epoch $j$, unequal epoch headers:} each vertex fixes an immutable \emph{epoch header} (its long-stage eligibility field plus separation integer below) on entering epoch $j$; route unequal-header pairs to the short system (shared crossing palette if in different short stages, else the marked-star palette $j \bmod 3$ via a directed difference code of Lemma~\ref{lem:adv-dircode}(1)---crucially, short stage $h$ overlaps only epochs $h-1, h, h+1$, which are distinct modulo~$3$, so every vertex has at most one header per short star palette);
(4) \emph{same epoch, equal headers:} long-stage matching pool for $j$'s parity.

For the short system, Lemma~\ref{lem:adv-clock}(3a) (minimum gap $s = \Theta(\log_2 a)$) bounds finite-gap issues in short stage $h$ by $D_{0,\mathrm{short}} = O(aU)$. Below we verify header length $\le c_{\mathrm{hdr}} aU$ ($c_{\mathrm{hdr}}$ arbitrarily small), so taking $P_{\mathrm{short}} = \Theta(aU)$ large after header length and $D_s$, Lemma~\ref{lem:adv-dircode}(1) leaves initial menus $\Omega(P_{\mathrm{short}})$ after short-stage vetoes and prior issues. Invoking Theorem~\ref{thm:adv-marked-stars} at width $6W \in [J^{15}, C_0 q J^5]$ on each of the three star palettes (plus $\le a|S|$ leaf-to-center copies) yields~\eqref{eq:adv-mode2-hyp} with $\bar L = a$ (error $\le 3X^{-10}$ per short stage), and Lemma~\ref{lem:adv-volume}(1b) bounds short departure-floor volume by $4k_{\mathrm{short}} 2^{-\ell} F + 4k_{\mathrm{short}} 2^{-2W} n = o(F) + o(n)$.

\paragraph{Fields, clipped shifted intervals, pending ties, and subepochs.}
Fix a long stage $i$ and one parity matching pool of size $P_{\mathrm{pool}} = \Theta(aU)$ (only local matching trees enter the long departure maximizer). Each entrant has $\le k_{\mathrm{long}}\delta = O_{D,C_L}(aU)$ prior misses, recorded as its fixed eligibility field $E(v)$. Applying Lemma~\ref{lem:adv-field-pool} with $P_{\mathrm{pool}}$ a large multiple of $CaU$ makes $|E(v)| \le \varepsilon_0 P_{\mathrm{pool}}$ ($\varepsilon_0$ small, encoding $E(v)$ in $\varepsilon_0\log_2(\mathrm{e}/\varepsilon_0)P_{\mathrm{pool}} + 1$ bits) and maps $[P_{\mathrm{idx}}]$ into eligible real colors outside $E(v)$ so every nontrivial matching tree stays in one field. Partition $[P_{\mathrm{idx}}]$ into disjoint groups of size $p_g = \lceil CaU/r \rceil$ for each finite range $g = rs$ and each of two shifts ($P_{\mathrm{idx}} = O(CaU)$).

Within each active epoch of this parity, partition its ranks for each $(g, \text{shift})$ into intervals of length $l_g = \lfloor \pi (U/r) 2^{-2g} \rfloor$ (unshifted vs.\ shifted by $\lfloor l_g/2 \rfloor$, clipped to the epoch). Since $g < J/100$ gives $2^{2g} \le O(X^{0.02})$, we have $l_g = \Omega(X^{0.48}/J^9) \gg 2g$, so every $[g, 2g)$-pair fits inside one interval of at least one shift (route to the first). Each grid has $N_g = O(W/l_g) = O(g 2^{2g}/\pi)$ intervals/epoch, totaling $N := \sum_{g,\mathrm{shift}} N_g = O(J^9 2^{J/50}) \le X^{0.03} = o(T)$ intervals/epoch. Up to rank $4X$, Lemma~\ref{lem:adv-clock}(5a) gives global finite-gap degree $\Delta_{\mathrm{fin}} \le \sum_{g<J/100} 64a(4X+1)2^{2g} = O(q X^{1.02}) \le X^2$; imposing permanent symmetric synchronization links $|r_u - r_v| \le 100J$ on accepted finite-gap copies costs $2^{1-100J} X^2 F = o(F)$ globally (Lemma~\ref{lem:adv-clock}(4c)). Within one $l_g$-interval, Lemma~\ref{lem:adv-clock}(5) gives $\le 64a l_g 2^{2g} = O(\pi p_g/C)$ incident copies per vertex.

In each matching color, every local tree starts as a singleton \emph{owner}. An issue $x \to y$ joins the trees of owners $x, y$ and freezes the merged tree in a \emph{pending tie} until the first of $x, y$ crosses the interval top (in unit rank-step order): the first crosser becomes sole owner, while the loser records a permanent tie loss for the stage ($\le 64a$ per interval by Lemma~\ref{lem:adv-clock}(2), hence $\le 64aN$ per epoch). Partition each grid's $N_g$ intervals into $\min(N_g, B_0)$ equal \emph{subepochs} ($B_0 := \lceil 1/\pi \rceil = J^8$). If the lower endpoint $x$ wins a tie, bar $x$ from that color for the rest of the subepoch (which spans $O(W\pi + l_g)$ ranks, so Lemma~\ref{lem:adv-clock}(3b) bounds extra subepoch bars by $O(a(W\pi + l_g)/g + a) = O(\pi p_g/C)$). Tracing a member $v$ in color $c$, each issue $x \to y$ adds the physical step $x \to y$ (making $y$ provisional holder), and if $x$ wins the tie it records one \emph{free return} $y \to x$ ($\le 1$ per subepoch). Since each owner participates in $\le 1$ merger per interval, every member stays within physical distance $\le TN$ of its owner (tree diameter $\le 2TN$).

\paragraph{Whole-parity epoch rank cuts, retained archives, and static masks.}
Stop on any first prefix where local excess $Z(S)$ on either parity's matching pool in stage $i$ exceeds $L|S|$. In the middle of each inactive epoch of a parity (at integer levels disjoint from the opposite parity's cuts), install a permanent rank cut (Lemma~\ref{lem:adv-rankcut}) monitoring that parity's local matching trees ($L_\gamma = L$, $\Delta_\gamma = 0$, threshold $C_2 L$). Across two overlapping long stages and disjoint parity levels, $m_{\mathrm{cut}} \le 2$, so Lemma~\ref{lem:adv-rankcut}(1)--(2) bounds global rank-cut volume by $(8/C_2)F$ and permanently bars an earlier-peer set $P_{e'}(v)$ of size $|P_{e'}(v)| \le (C_2 + 2)L + 1 = O(L)$ at each cut (excluding colors meeting the next cut on earlier draws). Maintain the retained loss archive $S_{e_0}(v) = \varnothing$, $S_{e'}(v) = (S_e(v) \cup F_e(v)) \cap P_{e'}(v)$, where $F_e(v)$ is $v$'s epoch-$e$ permanent tie losses ($|F_e(v)| \le 64aN = o(L)$, so $|S_e(v) \cup F_e(v)| \le C_3 L$). Because all earlier-epoch ties and paths of length $\le 2TN$ (spanning $O(TNJ) \ll W$ ranks) resolve before epoch $e$, every active epoch-$e$ initial actor $x \ne v$ representing $v$ in color $c$ obeys $c \in S_e(v)$.

For each parity, sample static \emph{epoch masks} $A_e \subseteq [P_{\mathrm{idx}}]$ independently at density $\pi = J^{-8}$, requiring epoch-$e$ colors to lie in $A_e$. Since $\pi^2 p_g \gg J$ and $\pi T \gg J$, binomial tails give simultaneously:
(M1) $\frac{1}{2}\pi p_g \le |A_e \cap \text{group}| \le 2\pi p_g$ and $|A_e \cap A_{e'} \cap \text{group}| \le 2\pi^2 p_g$ ($e \ne e'$);
(M2) each color lies in $\le 2\pi T$ masks;
(M3) every $S \subseteq [P_{\mathrm{idx}}]$ with $|S| \le C_3 L$ meets at most $m_{\mathrm{mask}} := \lceil C_4 J^6 / \ln J \rceil$ masks in $\ge t_0 := \lceil L/J^5 \rceil$ colors ($C_4$ large after $C_3$).
Indeed, for fixed $S$ and $A_e$, $\Prb[|S \cap A_e| \ge t_0] \le (\mathrm{e} C_3 L \pi / t_0)^{t_0} \le (\mathrm{e} C_3 / J^3)^{t_0} = \exp(-\Omega(t_0 \ln J))$, so $m_{\mathrm{mask}}$ distinct masks fail with probability $\exp(-\Omega(C_4 LJ))$, beating the $\exp(O(LJ))$ choices of $S$ and $m_{\mathrm{mask}}$ masks ($L \ge aT \gg J^6$).

At epoch $e$'s start, forbid at both endpoints every color in any later mask $A_{e'}$ ($e' > e$) meeting $S_e(v)$ in $\ge t_0$ colors. By~(M1) and~(M3), this removes $\le m_{\mathrm{mask}} \cdot 2\pi^2 p_g = o(\pi p_g)$ options per group and deterministically caps $|S_{e'}(v) \cap A_{e'}|$ (hence the number of colors in which $v$ enters epoch $e$ with a remote initial actor) by
\begin{equation}\label{eq:me-B}
  B := t_0 + 64aN = O(L/J^5).
\end{equation}
All other exclusions (stage-wide bars $O(T(aN + L)) = O(a X^{0.2}) = o(\pi p_g)$, departure/next-cut vetoes $O(\delta + L) = o(\pi p_g)$, and interval/subepoch bars $O(\pi p_g/C)$) leave $\Omega(\pi p_g)$ options for large $C$. Uniform sampling gives, per matching color $c$, issuer $x$, and subepoch,
\begin{equation}\label{eq:me-prob}
  p_c \le \frac{1}{p_*}, \qquad
  p_* = \Omega\!\left(\frac{\pi a U}{d}\right) = \Omega\!\left(\frac{a X^{0.5}}{J^9}\right), \qquad
  \sum_{\text{one issuer, } c, \text{ subepoch}} p_c \le \eta := \frac{1}{64}.
\end{equation}
By~(M2), each color has $\le (2\pi T) B_0 = O(T)$ active subepochs and free returns over the stage.

\paragraph{Graph-separation headers and small-set excess.}
Set $R := \lceil 16\log_2(2\lceil X^3 \rceil + 2) \rceil = O(J)$ and $D_* := \lceil 20 RTN \rceil = O(TNJ)$. At epoch $e$'s start at $x$, assign $x$ the least nonnegative integer absent at earlier epoch-$e$ vertices within distance $D_*$ in the current stage-$i$ matching graph, and set $x$'s epoch header to $(E(x), \text{integer})$. Since $\Delta_{\mathrm{fin}} \le X^2$, the integer uses $O(D_* J) = O(X^{0.13} J^2) = o(aU)$ bits, fitting inside $c_{\mathrm{hdr}} aU$ bits.

Fix one parity and $|S| \le \lceil X^3 \rceil$. Concatenate paths on $S$ per color (degree $\le 2$ per vertex per color), sort recorded joining edges by epoch, and let $G_e$ (resp.\ $G_-$) be the graph through (resp.\ strictly before) epoch $e$. For any epoch-$e$ edge $vw$ with distinct equal-header initial actors $x, y$, we claim
\begin{equation}\label{eq:me-sep}
  d_{G_-}(v, w) > 2R.
\end{equation}
Otherwise, replacing each $G_-$-edge by an earlier-epoch tree path ($\le 2TN$) plus the paths $v$--$x$ and $w$--$y$ ($\le TN$ each) gives a walk of $\le 2R(2TN) + 2TN \le D_*$ strictly-earlier-epoch edges between $x$ and $y$, all already present at the later of $x, y$'s header choices (else a missing edge's near endpoint would lie within $100J D_* \ll W$ ranks of epoch $e$, above all earlier active epochs), contradicting their equal separation integers. By the same walk bound, if $v_1, v_2$ lie in a common radius-$R$ ball in $G_-$ and their epoch-$e$ initial actors $x_1, x_2$ share a header, then $x_1 = x_2$.

Call an endpoint $v$ of an epoch-$e$ edge \emph{light} if its initial actor differs from $v$ ($\le B$ colors by~\eqref{eq:me-B}) or $v$ loses its role during epoch $e$ ($\le 64aN$ colors); doubly non-light edges are direct physical copies ($\le a|S|$ total by~\eqref{eq:arboricity}). Apply Lemma~\ref{lem:adv-reference} ($R_* = R \ge 4\ln|S|$) to the epoch-batched graph on $S$. By~\eqref{eq:me-sep}, at least one endpoint of every retained epoch-$e$ edge acquires a \emph{new} reference $z$ in epoch $e$:
if a light endpoint acquires $z$, charge all its light epoch-$e$ incidences ($\le 2(B + 64aN)$ edges);
if only the non-light endpoint $w$ acquires $z$, all opposite light endpoints $v$ share $w$'s header and lie in $z$'s radius-$R$ ball in $G_-$, forcing a single common initial actor $x$, so each color either gives a role loss of $x$ ($\le 64aN$) or a direct copy $xw$ ($\le a$), charging $\le 2(64aN + a)$ edges to $(w, z)$.
Taking expectations over $O(J)$ references per vertex yields
\begin{equation}\label{eq:me-small}
  Z(S) \le a|S| + O\bigl(J(B + aN + a)\bigr)|S| = O\!\left(\frac{L}{J^4}\right)|S|
  \qquad \bigl(|S| \le \lceil X^3 \rceil\bigr).
\end{equation}

\paragraph{Occurrence-tagged queues, large-set replay, and closure.}
Fix one parity's pool ($p_{\mathrm{all}} = O(aU)$ colors). Emit one letter in color $c$ whenever a member's owner physically issues $c$ (free returns emit none; per-color length $\le H_* := 2TN$). Set $M := \lceil X^2 \rceil$ and $b := \lceil L/J^3 \rceil$; by~\eqref{eq:me-small}, $< M$ vertices can share $b+1$ matching trees. Run Lemma~\ref{lem:adv-queues}(3) ($r = 1$, $\phi \equiv 1$, $s_* = \lceil X^2 \rceil$, $U_{\mathrm{serv}} = p_{\mathrm{all}}$, tags $(\text{site}, \text{color}, \text{occurrence})$, $u_{\mathrm{virt}} = 0$, $E_{\mathrm{occ}} = O(T)$, $\eta = 1/64$, $\log_2(2 + \Delta_{\mathrm{fin}}) = O(J)$) with $h_0 = C_h T$, $B_q = 64 h_0$, $A_q = C_A J$, and $D_q = C_D(b+1)J$: paid-list overflow at $N_*$ ($\log_2(2+N_*) = O((b+1)J)$) has probability $\le 2^{-\Omega(X)}$. Defining \emph{visible} by $q_c < 2B_q$, Lemma~\ref{lem:adv-queues}(1) bounds invisible colors by $b' = O((b+1)J + A_q J + D_q/B_q) = o(L)$, and following $\le 2B_q + O(T) = O(T)$ physical/free-return steps gives permanent visible list size $N_0$ with $\log_2(2N_0) = O(TJ + (b+1)J) = o(L)$.

Apply Lemma~\ref{lem:adv-discovery}(2) at $t = \lceil X^3 \rceil$. Each vertex has $\le 64aTN$ colors with a permanent tie loss and $\le 2TN + 1$ acting endpoints per color; offline outdegree-$a$ orientation bounds the predictable hit sum per identified name by $E_0 = a + O(a^2(TN)^2/p_*) = O(a) = o(L)$ via~\eqref{eq:me-prob}. Thus with error $\le 2^{-3X}$, Lemma~\ref{lem:adv-discovery} (adding~$1$ for a putative stopping draw) gives $Z(W) \le o(L)|W| + 1 \le L|W|$ for every nonempty $W \subseteq V$ on each parity, ruling out a first excess stop. Summing both parities gives $2L|B_i| \le \frac{1}{4}\delta|B_i|$ ($D > 16$), so Lemma~\ref{lem:adv-volume}(1a) bounds long departure-floor volume by $4 \cdot 2^{-\ell} F = o(F)$.

Fix constants in acyclic order: $C_2$, then $C_3$, $C_4$, $C_L$, $D$, then $C$ and $P_{\mathrm{pool}}$, then $D_s$ and $P_{\mathrm{short}}$, then $C_h, C_A, C_D$, and finally $X$ large. Total failure probability over $k_{\mathrm{long}} = O(U/T)$ long stages ($2^{-\Omega(X)}$ each) and $k_{\mathrm{short}} = O(U)$ short stages ($3X^{-10}$ each) is $O(X^{-9})$, using $O(aU) = O(aq\sqrt{d})$ real colors.
\end{proof}

\subsection{Subpower and large arboricity}
\label{subsec:adv-subpower}

Combining the high-scale and pooled degree reductions of
Section~\ref{sec:adv-spaced-subdiv} with the four concurrent shared-rank
systems of Theorems~\ref{thm:adv-layer-barriers} and~\ref{thm:adv-matching-epochs}
and Corollary~\ref{cor:adv-last-gap} (using Theorem~\ref{thm:adv-marked-stars}
as main-star oracle) gives the subpower competitive ratio down to
$\alpha = J^{10000}$.

\begin{theorem}[Subpower and large arboricity]\label{thm:adv-subpower}
There is a deterministic online forest-partitioning algorithm without advance
parameters (using one color on every acyclic prefix and allowing arbitrary
computation) such that on every nonempty adaptive loopless multigraph stream on
$n$ vertices with arboricity $\alpha \ge J^{10000}$ (where
$X = \lceil \log_2(4n) \rceil$, $J = \lceil \log_2(2X) \rceil$, and
$q = \sqrt{X / J}$), the competitive ratio is
\begin{equation}\label{eq:subpower-ratio}
  O\!\left(q \sqrt{1 + \frac{J}{\log_2 \alpha}}\right),
\end{equation}
with an absolute constant. In particular, for every fixed $\eta > 0$ and all
$\alpha \ge X^\eta$, the deterministic adaptive competitive ratio is
$O_\eta(q) = \Theta_\eta(\sqrt{\log n / \log\log n})$.
\end{theorem}

\begin{proof}
We first build a deterministic policy at fixed ceilings $n \ge 2$ and $a \ge J^{10000}$ (for large $X$; bounded $X$ costs $O(a)$) using $O(a q \sqrt{d})$ colors, where $d = 1 + J / \log_2 a$.

\paragraph{Case~1A (\texorpdfstring{$a > q$}{a > q}).}
Theorem~\ref{thm:large-arb} (Section~\ref{sec:large-arb}) uses $O(a q + q^2) = O(a q) = O(a q \sqrt{d})$ colors deterministically.

\paragraph{Case~1B (\texorpdfstring{$X^{0.13} < a \le q$}{X\^{}0.13 < a <= q}).}
Here $d = O(1)$, so $q \sqrt{d} = \Theta(q)$. We reduce arbitrary input degree to $\log_2(2 + \Delta_{\mathrm{out}}) \le J^{10}$ in $O(aq)$ colors.

\emph{Initial drop to $2^{100 g_0}$ with $g_0 \le X^{0.4}$ and $g_0 J^2 = o(a^2)$.}
\begin{itemize}
  \item \emph{$X^{0.13} < a \le X^{0.35}$:} set $U_0 = \min(q, \lfloor (X^{0.985}/a)^{2/3} \rfloor)$ and $G_1 = \lceil X/U_0^{3/2} \rceil$. Then $U_0 \le q$, $a U_0 \le q^2 \le X$, and $G_1 \ge a X^{0.015} \ge a X^{0.01}$. If $U_0 = q$, then $a U_0^2/X = a/J \gg J^3$, $G_1 = O(X^{0.25} J^{3/4}) \le X^{0.4}$, and $G_1 J^2 = o(X^{0.26}) = o(a^2)$; if $U_0 < q$, then $a > X^{0.235} J^{3/4}$, $a U_0^2/X \ge \frac{1}{2} X^{0.19} \gg J^3$, $G_1 \le 2 a X^{0.015} \le 2 X^{0.365} \le X^{0.4}$, and $G_1 J^2 = o(X^{0.47}) = o(a^2)$. Thus Lemma~\ref{lem:adv-top-scales} reduces degree to $\le 2^{100 g_0}$ ($g_0 := G_1$) in $O(aq)$ colors.
  \item \emph{$X^{0.35} < a \le q$:} run a global physical rank process (Lemma~\ref{lem:adv-clock}, physical demands only, $r_{\max} < X$) in $g_0' := \lceil q J \rceil$-intervals with $64a$ private colors per lower interval ($O(aq)$ colors, passed degree $\Delta'_0 \le 64a(X+1)2^{g_0'} \le 2^{100 g_0'}$ by Lemma~\ref{lem:adv-clock}(5a)). Then run one local-rank Mode~II single-block stage system (as in Lemma~\ref{lem:adv-top-scales}) with $L = \lceil a J^3 + g_0' J \rceil = \Theta(q J^3)$, $w = \lceil X L/(aq) \rceil = \Theta(X J^3/a) \in [20J, X]$, $k = \Theta(a/J^3)$, $P = \lceil C a q \rceil = \Theta(C k L)$, and $s_1 := \lceil X^{0.38} \rceil$ (passing gaps $< s_1$ at degree $\le 2^{100 s_1}$ by Lemma~\ref{lem:adv-clock}(5b)). With $p_{\mathrm{cells}} = \lceil w/s_1 \rceil = O(X^{0.62} J^3/a) \le O(X^{0.27} J^3)$, $D_0 = 64a p_{\mathrm{cells}} = o(P)$, and equal-field cell menus $p_{\min} = \Omega(P/p_{\mathrm{cells}}) = \Omega(C X^{0.58}/J^{3.5}) \gg 128a$, Lemma~\ref{lem:adv-leaf-basic} ($m' = 2$, $R_{\max} = 64J$) and Lemma~\ref{lem:adv-allleaf} ($t = \lfloor X^4 \rfloor$) bound block excess by $O(a J^3 + g_0' J + a D_0 J/p_{\min})|W| = O(L + X^{0.39} J^{7.5}/C)|W| = O(L)|W|$, and Lemma~\ref{lem:adv-reserve-gen} ($H_{\mathrm{res}} = 2P(1+\Delta'_0) = 2^{O(g_0')}$) bounds reserve hits by $O(L)|T_{i+1}|$. By Section~\ref{sec:shared-crossing}, Lemma~\ref{lem:adv-volume}(3), and Lemma~\ref{lem:game}, this costs $O(aq)$ colors and outputs degree $\le 2^{100 g_0}$ with $g_0 := s_1 = \lceil X^{0.38} \rceil \le X^{0.4}$ and $g_0 J^2 = o(X^{0.70}) = o(a^2)$.
\end{itemize}

\emph{At most three steps of Lemma~\ref{lem:adv-subdiv-bounded}.}
Starting from $g = g_0$, while $g > 2 J^4$ apply Lemma~\ref{lem:adv-subdiv-bounded} with $U = q$, $m' = \lceil X^{0.02} \rceil$ ($c_m = 0.01$), $L = \lceil a J^3 + g J \rceil$, and $s_{\mathrm{cell}} = \lceil J L/a \rceil = \lceil J^4 + g J^2/a \rceil$: here $20J \le w = \lceil X L/(aq) \rceil \ll X$, $w/s_{\mathrm{cell}} = O(q)$, $(a m' + a J^3 + g J)(1 + X/(aq)) = O(J(a m' + a J^3 + g J)/a^2) aq = o(aq)$ (since $a > X^{0.13}$ and $g J^2 = o(a^2)$), and $k, h_A = O(aq/L + q J/a)$ give $(a + g)(k + h_A) = o(aq)$. Each $O(aq)$-color step shrinks $g$ by $a/J^2 > X^{0.129}$ down to $2 J^4$, so at most three steps reach $g \le 2 J^4$ and $\log_2(2 + \Delta_{\mathrm{out}}) \le J^{10}$.

\paragraph{Case~1C (\texorpdfstring{$J^{10000} \le a \le X^{0.13}$}{J\^{}10000 <= a <= X\^{}0.13}).}
Compose Corollary~\ref{cor:adv-outer-t1} and Corollary~\ref{cor:adv-pooled-transition} ($O(aq)$ colors) to reach $\log_2(2 + \Delta_{\mathrm{out}}) \le J^{10}$.

\paragraph{Shared-rank four-system engine (Cases~1B and~1C).}
On the residual stream ($\log_2(2 + \Delta_{\mathrm{out}}) \le J^{10}$), set $s = \lfloor (\log_2 a)/2000000 \rfloor \ge 1$ and $g_{\mathrm{last}} = 2^j s \ge J/100$ minimal. Run four concurrent systems on disjoint palettes over one shared global physical rank clock (Lemmas~\ref{lem:adv-clock} and~\ref{lem:adv-volume}), routing each copy by its pre-insertion gap $\lambda = |r_u^{\mathrm{pre}} - r_v^{\mathrm{pre}}|$:
(1) $\lambda < s$ (Mode~II): Theorem~\ref{thm:adv-layer-barriers} ($O(aq)$ colors, $\bar L = a$, volume $o(F) + o(n)$);
(2)--(3) $s \le \lambda < g_{\mathrm{last}}$ (Mode~I long + Mode~II short): Theorem~\ref{thm:adv-matching-epochs} with $C_2 = 64$ ($O(a q \sqrt{d})$ colors, volume $\le \frac{1}{8} F + o(F) + o(n)$);
(4) $\lambda \ge g_{\mathrm{last}}$ (Mode~II): Corollary~\ref{cor:adv-last-gap} ($d' = \lceil J/\log_2 a \rceil = \Theta(d)$, $w' = \lceil q g_{\mathrm{last}} \sqrt{d'} \rceil$, $P = \Theta(a q \sqrt{d})$) with main-star oracle supplied by Theorem~\ref{thm:adv-marked-stars} at width $6 w' \in [J^{15}, C_0 q J^5]$ ($O(a q \sqrt{d})$ colors, $\bar L = a$, volume $o(F) + o(n)$).
Combined non-physical volume is $\le (\frac{1}{8} + o(1))F + o(n)$ ($2\gamma + \eta \le \frac{1}{2}$), and failure probabilities sum to $O(X^{-9}) + O(X \cdot X^{-10}) = o(1) < 1$. By Lemma~\ref{lem:adv-standard-closure} composed with the deterministic front ends of Cases~1B--1C, fixed ceilings $n \ge 2$ and $a \ge J^{10000}$ cost $O(a q \sqrt{1 + J/\log_2 a})$ colors deterministically.

\paragraph{\texorpdfstring{$J^{10000}$}{J\^{}10000}-padded minimax restarts.}
Apply Proposition~\ref{prop:toolkit-restarts}(2) with $A_{\min}(N_i) = J_i^{10000}$ ($N_i = 2^{4^i}$, $X_i = 4^i + 2$, $J_i = \lceil \log_2(2X_i) \rceil = 2i + 2$, $q_i = \sqrt{X_i/J_i}$) and budget $C(N_i, a) := K_0\,a q_i \sqrt{1 + J_i/\log_2 a}$ ($K_0$ chosen large enough to absorb both the above bound and the bounded set of small $i$ via the trivial $O(a X_i)$ bound): for \emph{all} $i \ge 1$ and $a \ge A_{\min}(N_i) \ge 2$, doubling $a$ multiplies $C$ by $\ge 2\sqrt{1/2} = \sqrt{2}$, and incrementing $i$ multiplies $q_i$ by $\sqrt{\frac{4^{i+1}+2}{4^i+2}\cdot\frac{2i+2}{2i+4}} \ge \sqrt{2}$ while $J_{i+1} > J_i$, giving uniform growth factor $\gamma = \sqrt{2}$. At the final horizon $i_*$, $X_{i_*} \le 4X + 2$ gives $q_{i_*} = \Theta(q)$ and $A_{\min}(N_{i_*}) \le (J+3)^{10000} = O(J^{10000}) = O(\alpha)$ whenever $\alpha \ge J^{10000}$, so $\max\{2\alpha, 2 A_{\min}(N_{i_*})\} = \Theta(\alpha)$ and Proposition~\ref{prop:toolkit-restarts}(2) yields~\eqref{eq:subpower-ratio} (and $O_\eta(q)$ for $\alpha \ge X^\eta$).
\end{proof}

\clearpage
\part{Tight Small-Arboricity Engine and Uniform Bound}
\begin{center}
\footnotesize
\begin{tabularx}{\linewidth}{@{}l >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{3.0cm}@{}}
\toprule
Secs. & Main results & Core role & Imports \\
\midrule
\ref{sec:tight-promotions} & Lems.~\ref{lem:tight-issuer-offers}--\ref{lem:tight-capped-veto} &
  Joint Brouwer/ramp kernel, posterior promotions, capped vetoes &
  Part~II \\
\ref{sec:adv-weighted-epochs}--\ref{sec:tight-voting} & Thm.~\ref{thm:adv-weighted-group}, Cor.~\ref{cor:tight-weighted-logg}, Thms.~\ref{thm:tight-two-release}, \ref{thm:tight-direct-bands} &
  Weighted epochs ($Z_{\mathrm{eff}} = \log_2 g$), two-release headers, direct bands &
  Part~II, \S\ref{sec:tight-promotions} \\
\ref{sec:tight-sync-proxy}--\ref{sec:tight-wide-pos} & Lems.~\ref{lem:tight-simul-reweight}, \ref{lem:tight-rootless-pot}--\ref{lem:tight-root-forest}, Thms.~\ref{thm:tight-wide-issues}, \ref{thm:tight-wide-receivers} &
  Virtual proxies, simultaneous reweighting, rootless KL, wide positions &
  Part~II, \S\S\ref{sec:tight-promotions}--\ref{sec:tight-voting} \\
\ref{sec:tight-epochs}--\ref{sec:tight-large-gap} & Lem.~\ref{lem:tight-personal-replay}, Thms.~\ref{thm:tight-wide-rules}, \ref{thm:tight-deg-ranks}, \ref{thm:tight-term-shares}, \ref{thm:tight-large-gap} &
  Band-weighted replay, fixed-depth subdivisions, terminal shares, outer gaps $\lambda \ge g_0$ &
  Part~II, \S\S\ref{sec:tight-promotions}--\ref{sec:tight-wide-pos} \\
\ref{sec:tight-appointments}--\ref{sec:tight-short-grids} & Lems.~\ref{lem:tight-smooth-decl}, \ref{lem:tight-nested-tables}, \ref{lem:tight-rootless-kl}, Thm.~\ref{thm:tight-short-closure} &
  Smooth declarations/monitors, 3-level appointments, short star grids &
  Part~II, \S\S\ref{sec:tight-promotions}, \ref{sec:tight-wide-pos} \\
\ref{sec:tight-active-periods}--\ref{sec:tight-clocks-mw} & Thms.~\ref{thm:tight-accel-periods}, \ref{thm:tight-tiled-sched}, Lem.~\ref{lem:tight-mw-filter} &
  Moving stars \& accelerated active periods, tiled clocks, MW slice filters &
  \S\S\ref{sec:tight-appointments}--\ref{sec:tight-short-grids} \\
\ref{sec:tight-main} & Thms.~\ref{thm:tight-small-arb}, \ref{thm:tight-uniform} &
  Small-gap closure ($0 \le \lambda < g_0$) and uniform $\Theta(\alpha q)$ bound &
  Thms.~\ref{thm:adv-subpower}, \ref{thm:tight-large-gap}, \ref{thm:tight-accel-periods}, \ref{thm:tight-tiled-sched} \\
\bottomrule
\end{tabularx}
\end{center}
\noindent\emph{Standing conventions for Part~IV.}\enspace
Throughout Sections~\ref{sec:tight-promotions}--\ref{sec:tight-main}, we work
in the adaptive edge-arrival model on loopless multigraphs with supplied
ceilings $n, a \ge 2$ and sufficiently large~$X$. Algorithms may perform
arbitrary computation and make permanent immediate color choices. We retain the
global parameters~\eqref{eq:adv-params} ($X := \lceil\log_2(4n)\rceil$,
$J := \lceil\log_2(2X)\rceil$, $Y := \lceil\log_2(2J)\rceil$,
$Z_0 := \Pow(1 + \log_2 Y)$, $A_{\mathrm{bd}} := 64a$), together with
$Z := \lceil\log_2(2Y)\rceil$ from Section~\ref{sec:intro}, and write
$\Pow(x) := 2^{\lceil\log_2 x\rceil}$. Here
$q = \sqrt{X/J}$, rounded to $\Pow(\sqrt{X/J})$ where noted in
Sections~\ref{sec:tight-epochs}--\ref{sec:tight-main}, and $\log_2$, $\ln$
(or $\log$ where stated locally) denote base-two and natural logarithms. All offline
outdegree-$a$ orientations bound realized sums without conditioning future
random choices. By Lemma~\ref{lem:game} and
Proposition~\ref{prop:toolkit-minimax}, fixed-ceiling deterministic bounds
follow from randomized finite-trial strategies succeeding with probability
$1 - o(1)$ against every deterministic adaptive adversary.
\phantomsection
\label{sec:ov-part4-outer}

\paragraph{Part~IV-A: outer gaps ($\lambda \ge g_0$).}
Sections~\ref{sec:tight-promotions}--\ref{sec:tight-large-gap} build the outer-gap half of the small-arboricity engine ($2 \le a \le X^{\delta_1}$, $\delta_1 \in (0, 10^{-300}]$). They color every arriving copy with pre-insertion gap $\lambda \ge g_0 := \lceil J / 100 \rceil$ in $O(aq)$ real colors while sharing $E_{\mathrm{phys}}$ with any compatible procedure $\mathcal{A}_{\mathrm{in}}$ on $[0, g_0)$. Note the local rounding of~$q$: Section~\ref{sec:tight-voting} keeps $q = \sqrt{X / J}$ unrounded and writes $q_0 := \Pow(q)$, whereas Sections~\ref{sec:tight-epochs}--\ref{sec:tight-large-gap} set $q := \Pow(\sqrt{X / J})$ directly.

\paragraph{Why Brouwer's fixed-point theorem enters (Section~\ref{sec:tight-promotions}).}
When we filter a losing decision tree~$\mathcal{T}$ (retaining all zero-reach continuations), posterior-triggered signals create a circularity that ordinary backward induction cannot resolve. Activating a signal~$e$ at a decision node~$u$ compares its current conditional success probability $P_e(u; x)$ against $A_e$ times its \emph{ancestor} enrollment probability $P_e(\mathrm{enr}(e, u); x)$. Changing the downstream activation coins~$x$ changes both probabilities simultaneously.

Section~\ref{sec:tight-promotions} breaks this loop by compactness. Because backward-recursive subtree expectations $E_g(v; z)$ never divide by node reach probabilities, they are continuous polynomials on the compact convex product $\mathcal{K} = \prod_{w \in \mathcal{W}} K_w$. Lemma~\ref{rem:tp-brouwer} extracts Brouwer fixed points $z^{(\varepsilon)} \in \mathcal{K}$ of continuous maps $\Phi^{(\varepsilon)}$ and takes a limit $z^*$ as $\varepsilon_k \downarrow 0$, preserving fixed chance laws, $\varepsilon$-independent equations, and closed inequalities. Its ramp $\rho_{\tau, \varepsilon}$ in~\eqref{eq:tp-smooth-ramp} later drives Section~\ref{sec:tight-appointments}, while Lemma~\ref{lem:tight-simul-reweight} smooths by $+\zeta \downarrow 0$. For a fixed margin $\delta > 0$, Lemma~\ref{lem:tight-post-prom} sets $\Phi_{u, e}(x) := [(P_e(u; x) - A_e P_e(\mathrm{enr}(e, u); x)) / (A_e \delta)]_0^1$ in~\eqref{eq:tp-brouwer} directly without sending $\delta \downarrow 0$. At a fixed point~$x^*$, optional stopping on the nonnegative martingale $P_e(w_k; x^*)$ caps the activation probability at $1 / A_e$, while $p' \ge A_e(p_0 + \delta)$ forces activation ($x^*_{c, e} = 1$).

To bound multiplicative jumps before activation, set $\phi(t) := \ln t + 1/t - 1$ for $t > 0$~\eqref{eq:tp-phi} (written $\log$ in Section~\ref{sec:tight-promotions}), which satisfies $\phi \ge 0$ and $\min\{\phi(M), \phi(1/M)\} \ge \frac{1}{4}\ln M$ for $M \ge 2$. Although $\phi$ itself is not convex on $(0, \infty)$, the tangent-capped function $f_b(s)$ (with $b := A_e(p_0 + \delta)$)---equal to $s \ln s$ on $(0, b]$ and extended linearly by $s(1 + \ln b) - b$ for $s > b$---is convex. For $0 < p, p' \le b$, its Bregman remainder equals $p' \phi(p' / p)$. Telescoping yields~\eqref{eq:tp-post-phi}:
\[
  \Exp\!\Bigl[
    \ind_{E_e} \sum_{0 < p \le p' \le A_e(p_0 + \delta)} \phi(p' / p)
  \Bigr]
  \;\le\; (1 + \ln A_e)\, p_0 + \delta,
\]
controlling jumps $p' / p > M$~\eqref{eq:tp-post-count}, rank-interval promotions~\eqref{eq:tp-post-vol}, and KL comparisons to membership laws~\eqref{eq:tp-mem-kl}. Five companion tools complete Section~\ref{sec:tight-promotions}: issuer-offer counts (Lemma~\ref{lem:tight-issuer-offers}), directed holder links and population caps (Lemma~\ref{lem:tight-issuer-ranks}), and whole-epoch budgets with rooted-component KL transfer (Lemma~\ref{lem:tight-stat-budget}). Lemmas~\ref{lem:tight-local-lik} and~\ref{lem:tight-capped-veto} add a Poisson-divergence local likelihood bound and a two-stage deterministic capped-batch veto.

\paragraph{Why the outer cutoffs sit at $g_0$, $F_*$, and $E$ (Sections~\ref{sec:adv-weighted-epochs}, \ref{sec:tight-voting}, and~\ref{sec:tight-large-gap}).}
Setting $J_0 := \Pow(J)$, $W_0 := q g_0$, $W_1 := q J_0$, $F_* := 2^{\lfloor \xi \log_2 X \rfloor}$ with $\xi := 2 \times 10^{-14}$, and $E := 2^{1 + \lfloor 0.25004 \log_2 X \rfloor}$ in~\eqref{eq:tlg-scales} and~\eqref{eq:tlg-cutoffs} splits $[g_0, \infty)$ into three bands (Figure~\ref{fig:outer-gap-bands}). Each threshold marks an exact barrier between competing regimes.

\begin{figure}[htbp!]
  \centering
  \begingroup
\definecolor{archSlateBorder}{HTML}{1B446B}
\definecolor{archSlateFill}{HTML}{EDF3F8}
\definecolor{archTealBorder}{HTML}{165446}
\definecolor{archTealFill}{HTML}{ECF5F2}
\definecolor{archRustBorder}{HTML}{7D271A}
\definecolor{archRustFill}{HTML}{F9EFEA}
\definecolor{archGrayBorder}{HTML}{4A5568}
\definecolor{archGrayFill}{HTML}{F4F6F8}
\setlength{\fboxrule}{0.75pt}
\setlength{\fboxsep}{2.5pt}
\setlength{\unitlength}{1mm}
\begin{picture}(156,64)
  \put(4,54){\vector(1,0){148}}
  \put(4,52){\line(0,1){4}}
  \put(27,52){\line(0,1){4}}
  \put(77,52){\line(0,1){4}}
  \put(117,52){\line(0,1){4}}
  \put(137,52){\line(0,1){4}}
  \put(4,57){\makebox(0,4)[c]{\scriptsize $0$}}
  \put(27,57){\makebox(0,4)[c]{\scriptsize $g_0 = \lceil J/100\rceil$}}
  \put(77,57){\makebox(0,4)[c]{\scriptsize $F_* \approx X^{2\cdot 10^{-14}}$}}
  \put(117,57){\makebox(0,4)[c]{\scriptsize $E \approx 2 X^{0.25004}$}}
  \put(137,57){\makebox(0,4)[c]{\scriptsize $W_1 = q J_0$}}
  \put(153,53){\makebox(3,4)[l]{\scriptsize $\lambda$}}

  \put(4,24){\makebox(21,26)[c]{%
    \fcolorbox{archGrayBorder}{archGrayFill}{\parbox{18mm}{\centering\scriptsize
      \textbf{Small gap}\\[2pt]
      $\mathcal{A}_{\mathrm{in}}$\\
      (\S\S\ref{sec:tight-appointments}--\ref{sec:tight-main})\\[2pt]
      even cuts\\
      $\Z \setminus R_{\mathrm{out}}$
    }}}}

  \put(27,24){\makebox(48,26)[c]{%
    \fcolorbox{archSlateBorder}{archSlateFill}{\parbox{44mm}{\raggedright\scriptsize
      \centering\textbf{Lower outer $[g_0, F_*)$}\\[2pt]
      \raggedright
      1.~Uneq.\ hdr: Thm.~\ref{thm:tight-two-release}\\
      2.~Eq.\ hdr, nonterm.: Thm.~\ref{thm:tight-deg-ranks}\\
      \quad ($N = 3\cdot 10^{11}$ levels)\\
      3.~Eq.\ hdr, term.: Thm.~\ref{thm:tight-term-shares}\\
      \quad (adaptive shares, $V=1$)
    }}}}

  \put(77,24){\makebox(38,26)[c]{%
    \fcolorbox{archTealBorder}{archTealFill}{\parbox{34mm}{\raggedright\scriptsize
      \centering\textbf{Mid $[F_*, E)$}\\[2pt]
      \raggedright
      $K_{\mathrm{grp}} = O(1)$ groups\\
      4.~Eq.\ lbl: Cor.~\ref{cor:tight-weighted-logg}\\
      \quad ($Z_{\mathrm{eff}} = \log_2 g$)\\
      5.~Uneq.\ lbl: Lem.~\ref{lem:tight-multi-piece-vote}\\
      \quad (det., offline rewt.)
    }}}}

  \put(117,24){\makebox(35,26)[c]{%
    \fcolorbox{archRustBorder}{archRustFill}{\parbox{31mm}{\raggedright\scriptsize
      \centering\textbf{Top $[E, \infty)$}\\[2pt]
      \raggedright
      6a.~$[E, W_1)$: $O(Y)$\\
      \quad direct bands\\
      6b.~$[W_1, \infty)$: $1$ root\\
      \quad palette ($0$ cuts)\\
      (Thm.~\ref{thm:tight-direct-bands})
    }}}}

  \put(14.5,24){\vector(0,-1){7}}
  \put(51,24){\vector(0,-1){7}}
  \put(96,24){\vector(0,-1){7}}
  \put(134.5,24){\vector(0,-1){7}}

  \setlength{\fboxrule}{0.95pt}
  \put(4,2){\makebox(148,14)[c]{%
    \fcolorbox{archGrayBorder}{archGrayFill}{\parbox{144mm}{\centering\scriptsize
      \textbf{Disjoint permanent rank-cut residues} ($R_{\mathrm{out}} = r_{\mathrm{out}} + M_0\Z$, $16 M_0 \mid Q_{\mathrm{res}} = \Pow(J^6)$)\\[2pt]
      $\Z \setminus R_{\mathrm{out}} \mapsto \mathcal{A}_{\mathrm{in}}$ \quad $\mid$ \quad
      $R_0 \mapsto$ Thm.~\ref{thm:tight-deg-ranks} \quad $\mid$ \quad
      $R_1 \mapsto$ Thm.~\ref{thm:tight-term-shares}\\[1pt]
      $R_2$ (mod $16 M_0$) $\mapsto$ Thm.~\ref{thm:tight-two-release}, Cor.~\ref{cor:tight-weighted-logg}, Thm.~\ref{thm:tight-direct-bands} \quad $\mid$ \quad
      $R_3 \mapsto K_{\mathrm{grp}}$ $4$-tuples for Lem.~\ref{lem:tight-multi-piece-vote}
    }}}}
\end{picture}
\endgroup
  \caption{Partition of rank gaps $\lambda \ge g_0 = \lceil J / 100 \rceil$ in Algorithm~\ref{alg:tight-outer-routing} and Theorem~\ref{thm:tight-large-gap} (Section~\ref{sec:tight-large-gap}). Top: the three outer-gap bands and their six routing branches (including $[W_1, \infty)$ inside $[E, \infty)$), alongside the reserved small-gap slot $[0, g_0)$ handled by $\mathcal{A}_{\mathrm{in}}$. Bottom: four-way disjoint residue assignment of $R_{\mathrm{out}} = R_0 \sqcup R_1 \sqcup R_2 \sqcup R_3$ modulo $4 M_0$ (with $R_2$ further split modulo $16 M_0$ and $16 M_0 \mid Q_{\mathrm{res}} = \Pow(J^6)$) plus the complementary strip $\Z \setminus R_{\mathrm{out}}$ for $\mathcal{A}_{\mathrm{in}}$.}
  \label{fig:outer-gap-bands}
\end{figure}

First, on $[W_1, \infty)$, Lemma~\ref{lem:adv-clock} limits each vertex to $O(a X / (q_0 J_0)) = O(a q)$ issues, so a single unissued-root private palette of $2\lfloor A_{\mathrm{bd}}(4X + 1) / W_1 \rfloor + 1$ colors suffices with zero rank demands. On $[E, W_1)$, Theorem~\ref{thm:tight-direct-bands} splits into $O(Y)$ bands $[g, G)$ ($d = W_1 / g$, $r = G / g$, $f = \Pow(\min(d^{0.04}, g^{10^{-5}}))$ with $\sum 1/f = O(1)$) and records each vertex's full piece-entry exclusion vector $z_x \in \{0, 1\}^{P_0}$. Unequal vectors use a directed code, while equal vectors split the complement into $d f r$ cells with menu floor $p = a g / (J f^2 r)$. Keeping the Posterior Star Filter term $a A_{\mathrm{bd}} q_0 f r M / p$ within $O(G / J)$ requires
\[
  \frac{a q_0 f^3 r M J^2}{g^2}
  \;\le\; 32 J^{3/2} X^{\delta_1 + 0.50001} g^{-1.99996} \;=\; o(1),
\]
which holds once $g \gtrsim X^{0.25}$ (hence $E = 2^{1 + \lfloor 0.25004 \log_2 X \rfloor}$ for $\delta_1 \le 5 \times 10^{-5}$). From below, weighted epochs lose their exponent margin right near $g \approx X^{0.25}$, where $p_0 / L$ scales as $X^{0.5 - 1.980\beta}$ at $g = X^\beta$ (Table~\ref{tab:adv-we-margins}).

Second, on $[F_*, E)$, Section~\ref{sec:tight-large-gap} forms $K_{\mathrm{grp}}$ wide groups $[b_j, b_{j+1})$ obeying $b_{j+1} \le b_j^{1.00001}$ in~\eqref{eq:tlg-groups}. Because each full step multiplies $\log_2 b_j$ by at least $1.000005$ and $\xi = 2 \times 10^{-14}$ is fixed, $K_{\mathrm{grp}} \le \lceil \ln(0.5001 / \xi) / \ln(1.000005) \rceil + 2 = 6{,}170{,}037 = O(1)$~\eqref{eq:tlg-Kgrp}. Since $\delta_1 < 10^{-4}\xi$, every $b_j \ge F_*$ satisfies $a \le b_j^{0.0001}$. Theorem~\ref{thm:adv-weighted-group} (Section~\ref{sec:adv-weighted-epochs}) and Corollary~\ref{cor:tight-weighted-logg} (Section~\ref{sec:tight-voting}) therefore run weighted epochs with effective header scale $Z_{\mathrm{eff}} = \log_2 g$ and $U_g = \Pow(\sqrt{X / (a Z_{\mathrm{eff}})})$. Summing geometrically across groups yields total color cost $O(\sqrt{a X / \log_2 F_*}) = O_\xi(\sqrt{a}\, q) = O(aq)$ on equal-first-label copies. Pairs with unequal initial-position labels go to $K_{\mathrm{grp}}$ \emph{deterministic} multi-piece bounded-delay votes (Algorithm~\ref{alg:tlg-multi-piece}, Lemma~\ref{lem:tight-multi-piece-vote}). Rather than using Brouwer promotions, this vote pairs Theorem~\ref{thm:tight-bounded-delay} with the two-cut peeling of Lemma~\ref{lem:tight-voting-cuts}. Theorem~\ref{thm:tight-bounded-delay} applies offline reweighting (Lemma~\ref{lem:adv-reweight}) and current-rank certificates (Lemma~\ref{lem:tight-current-cert}), disabling winners longer than $L = \lceil b^{3/2} \rceil$.

Third, below $F_*$, weighted epochs fail because $\log_2 g_0 \approx Y$ blows $O(\sqrt{a X / \log_2 g})$ up by a $\sqrt{J / Y}$ factor above $\sqrt{a}\, q$. On $[g_0, F_*)$, Theorem~\ref{thm:tight-two-release} deterministically resolves all pairs with unequal $W_0$-epoch headers in $O(aq)$ colors. Across Mode~I stages of $N = \Pow(X^{0.02})$ epochs, each dyad $d = 2^i \le X^{0.001}$ runs a short appointment $s_i = 2^{\lfloor 3i/4 \rfloor}$ releasing fast winners early (via Theorem~\ref{thm:tight-bounded-delay}) and a long appointment $t_i = 2^{\lceil 5i/4 \rceil}$ locking slow winners via Lemma~\ref{lem:tight-batch-star}.

\paragraph{Equal-header lower outer gaps and fixed-depth subdivision (Sections~\ref{sec:tight-sync-proxy}--\ref{sec:tight-subdiv}).}
To handle equal-header pairs on $[g_0, F_*)$ without incurring $\sqrt{J}$ or $\log^*$ factors, four sections build a synchronized, constant-depth width reduction. Section~\ref{sec:tight-sync-proxy} controls trajectory synchronization. Because matching earlier epoch headers force identical arriving transfer prefixes, Lemma~\ref{lem:tight-coherent-slots} drops the common-class threshold to $\mathrm{poly}(J)$ ($b = \lceil J^{10A + 100} \rceil$) for compatible pre-header histories. Lemma~\ref{lem:tight-sync-split} supplies snapshot substitution, threshold-$1$ marking, and a zero-omission binary split, while Lemma~\ref{lem:tight-sync-actors} assigns $O(\sqrt{X})$-bit greedy epoch integers and words. When an invisible actor~$w$ hits a visible actor~$v$, Lemma~\ref{lem:tight-virtual-proxy} delivers delayed reverse addresses $v \to w$ once~$s$ distinct-color candidates share an anchor in a $d_* = \lceil C_{\mathrm{diam}} J^2 \rceil$-ball. This keeps reverse-list log-size $O(H)$ and bounds hidden-crossing exceptions~\eqref{eq:tsp-crossing}.

Section~\ref{sec:tight-wide-pos} analyzes wide-position disclosures and reweighting. Lemma~\ref{lem:tight-simul-reweight} (via a $\zeta$-smoothed Brouwer limit of Lemma~\ref{rem:tp-brouwer}) computes one joint proposal law~$p^*$ alongside coupled signal coins $x^* = \Phi_{\mathrm{sig}}(p^*, x^*)$ obeying $q_{v, h}(c) \le 1 / (N_v \delta_{v, h})$ for $\sum_h \delta_{v, h} \le 1$. Theorem~\ref{thm:tight-wide-disclosures} constructs guard graphs whose radius-$C J^3 (R + 2)$ balls finalize before disclosures, separating spatial order from insertion order. Theorems~\ref{thm:tight-wide-issues} and~\ref{thm:tight-wide-receivers} then apply Lemma~\ref{lem:adv-two-scale} and paired spatial/chronological reverse cuts to bound high-likelihood issues, stationary hits, and total contacts $\Exp[M_1] \le O_\xi(a T)\,\Exp[s]$. At the root level ($m = q$), no fixed tree root exists in advance. Lemma~\ref{lem:tight-rootless-pot} introduces the rootless decorated-forest potential $\Phi := \sum_\ell p_\ell \ln(\beta_{A(\ell)} / p_\ell)$ (with $\beta_A := \sum_{i \in A} p_i$, using $\beta_{A \sqcup B} / (\beta_A \beta_B) = \beta_A^{-1} + \beta_B^{-1}$). Lemma~\ref{lem:tight-cutoff-real} realizes spatial blocks chronologically, Lemma~\ref{lem:tight-root-forest} adds two-slot representatives, and Theorem~\ref{thm:tight-root-labels} promotes whole marked blocks.

Section~\ref{sec:tight-epochs} assembles four epoch-level building blocks. Theorem~\ref{thm:tight-anchor-prom} triggers one posterior signal on the anchor of each retained merger's \emph{last} contact, saving a factor of~$J$. Lemma~\ref{lem:tight-personal-replay} lifts excess bounds from $|S| < \lceil X^3 \rceil$ to all sets using two personal-path cutoffs and parameter $T_{\mathrm{rep}} = T' + T (U_{\mathrm{iss}} / U)(\Sigma_1 / V)$~\eqref{eq:te-pr-main}. Theorem~\ref{thm:tight-full-width} unifies full-width epochs ($W = g q$, $T = 2^{\lfloor 0.012 \log_2 X \rfloor}$, single price $L = \lceil C_L a T \rceil$) in Regime~\textup{(F)}, and Lemma~\ref{lem:tight-ordered-codes} compares $\lceil C_{\mathrm{lbl}} a q J \rceil$-bit child labels on an $O(aq)$ parent palette using an ordered alphabet of size $H_{\mathrm{ord}} = 2^{\lfloor 10^{-5} \log_2 X \rfloor}$.

Section~\ref{sec:tight-subdiv} composes these rules into one fixed-depth width subdivision. Theorem~\ref{thm:tight-wide-rules} implements a single nonroot wide-position stream (for crossing or unequal-child-label copies). Fixing $\beta_{\mathrm{sub}} = 2 \times 10^{-12}$, Theorem~\ref{thm:tight-deg-ranks} and Algorithm~\ref{alg:ts-subdiv} shrink \emph{position width} from $m_0 = q$ down to $m_N = m_* = B_p B_f$ (with $B_p = B_f = 2^{\lfloor 0.00005 \log_2 X \rfloor}$) across $N = \lceil 0.6 / \beta_{\mathrm{sub}} \rceil = 3 \times 10^{11}$ levels of arities $B_d \in [X^{\beta_{\mathrm{sub}} / 2}, 2^{\lfloor \beta_{\mathrm{sub}} \log_2 X \rfloor}]$. Because $N$ is an absolute constant, only $O(1)$ streams run, costing $O(aq)$ colors with no $\log^*$ or $\sqrt{J}$ factor. The two bottom levels---penultimate $m_*$-cell positions (carrying $\lceil C_{\mathrm{lbl}} a q \rceil$-bit exported labels) split into $B_p$ terminal $B_f$-cell positions---pass to the terminal handler, while the common $W_0$-epoch header fits in $O(aq / J^3)$ bits.

\paragraph{Terminal level: eliminating the $\sqrt{Y}$ gap (Section~\ref{sec:tight-terminal}).}
At the terminal handoff, dyad weights reach $r = X^\nu$ ($\nu = 10^{-7}$). Remark~\ref{rem:tt-pooled-bands} explains why a naive static partition stops at $O(a q \sqrt{Y})$: splitting $[1, r]$ into doubly exponential bands $[2, 4), [4, 16), [16, 256), \dots$ yields $K_0 = O(Y)$ bands. Giving each band static share $f_D \propto K_0^{-1} + D^{-1/2}$ and mask density $\rho_D = c_\rho / \sqrt{D}$ produces $\Sigma_1 = \sum_D 1 / (D f_D \rho_D) = O(K_0)$. Balancing $T' = T V$ against $T \Sigma_1 / V$ in Corollary~\ref{rem:tt-replay-specs} forces $V = \Pow(\sqrt{K_0}) = O(\sqrt{Y})$, multiplying the palette by~$\sqrt{Y}$.

Section~\ref{sec:tight-terminal} removes this $\sqrt{Y}$ factor by subdividing each $W$-epoch into $s_0 = \Pow(X^{0.000006})$ short epochs grouped into $T$ cooldown groups. Lemma~\ref{lem:tight-shared-entropy} biases a single $R' = \lceil C_{\mathrm{e}} W \rceil$-bit short-epoch word $\omega_{x, e}$ against $K = \lceil \mathrm{e}^{C_6 W} \rceil$ disjoint query sets via Lemma~\ref{lem:tight-simul-reweight}, holding discarded marked incidences to $O(T)\,\bar n_S$~\eqref{eq:tt-ent-total}. Proposition~\ref{prop:tight-growing-term} lifts the parent level to $G = O(X^\nu)$ with a shortened epoch word $R_{\mathrm{e}} = \lceil q X^{-0.000003} \rceil$ ($o(aq / J^3)$ bits) and modular terminal criteria at $V = 1$. Theorem~\ref{thm:tight-term-shares} then assigns all dyads $d = 2^i \le r$ geometric shares $f_d = 2^{-\lfloor i/4 \rfloor}$ and densities $\rho_d = 2^{-3 - \lceil i/2 \rceil}$ inside $P = C_P a q$ (embedded in $P_{\mathrm{pool}} = 4P$ via Lemma~\ref{lem:adv-field-pool}), giving $\sum_d 1 / (d f_d \rho_d) \le 48 = O(1)$. Rather than shrinking every band globally, each site \emph{monotonically} retires a dyad-$d$ interval of size $P_d = \lfloor P f_d / 128 \rfloor$ once its issue weight hits $R_d = \lceil a T q f_d \rceil$ and appends a fresh unused $P_d$-interval. Because total stage weight is at most $64 a T q$, allocated indices never exceed $\frac{8 + 64}{128} P = \frac{9}{16} P < P$. Recording the $O(T s_0 J^2)$-bit earlier-issue table in the short-epoch label pins every true tree to one interval and lets the exposure counter $H_{x, c}(e)$ telescope across handoffs to at most $q_{\mathrm{don}} / 16$~\eqref{eq:tt-traj}.

\paragraph{Outer-gap assembly and joint fixed point (Section~\ref{sec:tight-large-gap}).}
Algorithm~\ref{alg:tight-outer-routing} runs four ordered phases per arrival (routing, checks, clock cleanup, and canonical label generation: headers before positions, wide before fine, parents before children) across pairwise disjoint palettes totaling $O_{\gamma_{\mathrm{out}}, M_0}(aq)$ colors. For a power-of-two modulus $M_0 \ge 2$ and strip $R_{\mathrm{out}} = r_{\mathrm{out}} + M_0 \Z$, the split~\eqref{eq:tlg-res-split} sets $R_{\mathrm{out}} = R_0 \sqcup R_1 \sqcup R_2 \sqcup R_3$ modulo $4 M_0$ ($16 M_0 \mid Q_{\mathrm{res}} = \Pow(J^6)$). Classes $R_0$ and $R_1$ host Theorems~\ref{thm:tight-deg-ranks} and~\ref{thm:tight-term-shares}. Class $R_2$ splits modulo $16 M_0$ among Theorem~\ref{thm:tight-two-release}, Corollary~\ref{cor:tight-weighted-logg}, and Theorem~\ref{thm:tight-direct-bands} (leaving one progression unused), while $R_3$ assigns disjoint $4$-tuples modulo $Q_{\mathrm{res}}$ to Lemma~\ref{lem:tight-multi-piece-vote}~\eqref{eq:tlg-vote-cutvol}. Any compatible small-gap procedure $\mathcal{A}_{\mathrm{in}}$ on $\Z \setminus R_{\mathrm{out}}$ embeds on disjoint tree nodes of a single joint Brouwer fixed point (Lemma~\ref{lem:tight-simul-reweight}).

\begin{quote}\small\noindent
\textbf{Outer-gap assembly (Informal, Theorem~\ref{thm:tight-large-gap}).}\enspace
\emph{For every $\delta_1 \in (0, 10^{-300}]$, $\gamma_{\mathrm{out}} \in (0, 1/8)$, and power-of-two $M_0 \ge 2$, Algorithm~\ref{alg:tight-outer-routing} colors all copies with $\lambda \ge g_0$ in $O_{\gamma_{\mathrm{out}}, M_0}(aq)$ colors across $R_{\mathrm{out}}$, keeping non-physical rank volume at most $\gamma_{\mathrm{out}} F_{\mathrm{vol}} + o(n)$ and failure probability $o(1) \le 1/4$. Whenever paired with a compatible procedure $\mathcal{A}_{\mathrm{in}}$ on $[0, g_0)$ using $C_{\mathrm{in}}$ colors, cuts in $\Z \setminus R_{\mathrm{out}}$, $2(\gamma_{\mathrm{out}} + \gamma_{\mathrm{in}}) + \eta_{\mathrm{in}} < 1/2$, and failure probability strictly below $3/4$, Lemma~\ref{lem:adv-standard-closure} yields a deterministic algorithm using at most $C_{\mathrm{out}} a q + C_{\mathrm{in}}$ colors.}
\end{quote}

\section{Posterior promotions, rank-volume bounds, local likelihoods, and capped vetoes}\label{sec:tight-promotions}

This section collects five reusable tools for Part~IV:
issuer-offer counts and rank-interval promotions via permanent directed holder
links (Lemmas~\ref{lem:tight-issuer-offers}--\ref{lem:tight-issuer-ranks}),
Brouwer fixed-point posterior promotions with a tangent martingale and
membership-law comparison
(Lemmas~\ref{rem:tp-brouwer}--\ref{lem:tight-post-prom}), whole-epoch movement
budgets, paid epoch-word slots, and decorated rooted-component KL transfer
(Lemma~\ref{lem:tight-stat-budget}), a single-observation local likelihood tail
(Lemma~\ref{lem:tight-local-lik}), and a two-stage deterministic capped-epoch
veto (Lemma~\ref{lem:tight-capped-veto}).

We adopt the Part~IV standing conventions (in particular~\eqref{eq:adv-params},
with sufficiently large $X$ depending on fixed constants). As in Section~\ref{sec:adv-psf}, $\log$ denotes
the natural logarithm, $f \gg h$ means $h/f \to 0$ as $X \to \infty$, and
\begin{equation}\label{eq:tp-phi}
  \phi(t) := \log t + \frac{1}{t} - 1 \qquad (t > 0).
\end{equation}
Thus $\phi(t) \ge 0$, vanishes only at $t = 1$, strictly decreases on $(0, 1]$,
and strictly increases on $[1, \infty)$. For all $M \ge 2$,
$\min\{\phi(M), \phi(1/M)\} \ge \frac{1}{4}\log M$ (checked directly at
$M = 2$, and both $\phi(M) - \frac{1}{4}\log M$ and
$\phi(1/M) - \frac{1}{4}\log M$ have positive derivative on $[2, \infty)$).

\subsection{Issuer offers and local rank-volume promotions}\label{subsec:tp-issuer}

Consider one stream of a stage (fixed copy and parities) on the weighted
physical rank process of Lemma~\ref{lem:adv-clock} with cell width $g \ge 1$
and bottom rank $s_{\mathrm{st}} \ge 0$, carrying local color trees and a
subset of \emph{good} members (losing goodness or departing the stage is
permanent). Partition the stage into aligned epochs of integer width $W$
(allowing a final partial epoch), each split into aligned half-open intervals
$I = [s, s + b)$ with $s \ge s_{\mathrm{st}}$. Given an enrollment threshold
$0 \le l_I \le s$, a member $v$ is \emph{registered} for $I$ once admitted to
the stage with rank at least $l_I$ (for $l_I = 0$, upon admission). On each
actual issue $x \to y$ with physical issuer $x$ at pre-insertion rank in $I$,
increment $Z_I(v)$ whenever $x \ne v$, $v$ is registered for $I$, good, and in
the stage, and $v$ lies in the chosen color's pre-draw issuing part.

\begin{lemma}[Counting offered issuer-color pairs]\label{lem:tight-issuer-offers}
In the setting above, fix a member $v$, an interval $I = [s, s + b)$ inside one
epoch, and reals $L, F, Q_{\mathrm{grp}} \ge 0$. Assume that through a prefix
(including a current proposal before its answer):
\begin{enumerate}
  \item \emph{(Epoch inputs and monotone holders.)} An entering election cut
    precedes the epoch (in the initial epoch, entering true parts are
    singletons). In each color and entering true part, only the first crosser
    of the cut---its \emph{epoch input}---may act in the epoch; crossing
    freezes earlier action so no distinct input joins its entering true part
    from below. Within the epoch, issuing color $c$ permanently bars the issuer
    from receiving or issuing $c$ for the rest of the physical epoch, the
    receiver becomes the new holder (unissued root), and receipts preserve the
    holder. Holder ranks never decrease on actual transfers toward the unissued
    root, only such issues move the holder until the next election, no later
    move reopens a role below the entering election cut, and no opportunity
    follows an idle election into another epoch and later returns to $I$.
  \item \emph{(True earlier-peer bound.)} In the true trees at the entering
    election cut, at most $O(L)$ colors have a distinct member of $v$'s
    entering true part crossing before $v$---measured at $v$'s crossing if $v$
    has crossed, or at the current state (including in a later-frozen tree) if
    still below, stopped at $v$'s last good state if $v$ ceased to be good.
  \item \emph{(Physical block groups and earlier-peer cuts.)} The active epoch
    splits into consecutive physical groups (each a union of whole positions,
    so every issue has both pre-insertion endpoints in one group and no actor
    receives below a group-boundary cut after crossing it), with $O(1)$ meeting
    $I$. Per group, $v$ makes $O(Q_{\mathrm{grp}})$ personal issues (e.g.,
    $Q_{\mathrm{grp}} = aTJ$ by Lemma~\ref{lem:adv-clock}(3b) when each group
    has $O(TJ)$ active width-$g$ cells and every issue spans $\ge g$ ranks).
    Between successive groups lies a physical earlier-peer cut (none needed
    before the first): a physical unissued root may act above the cut only if
    it crossed its physical part first, and later transfers below the cut
    cannot create a new first crosser. In the ordinary physical partition
    (whose pressure uses no tag choices or later ballots), at each cut at most
    $O(F)$ colors have a distinct physical root preceding $v$ in $v$'s physical
    part, measured under the same rule as in~(2).
\end{enumerate}
On each actual proposal by a physical issuer $x$ at pre-insertion rank in $I$,
inspect every offered color $c$ passing the pre-draw test ($x \ne v$, $v$
registered for $I$, good, and in the stage, and $v$ in $x$'s pre-draw issuing
part for $c$), whether or not chosen. Count each distinct $(x, c)$ once when it
first passes, letting $M$ be the total so far. Then at every such prefix
(including before the current proposal's answer),
\begin{equation}\label{eq:tp-offer-count}
  M \le C_1\bigl(L + F + Q_{\mathrm{grp}}\bigr) + Z_I(v),
\end{equation}
where $C_1 \ge 1$ depends only on the fixed implicit constants in~(2)--(3). In
particular, when $Q_{\mathrm{grp}} = O(aTJ)$, we get
$M \le C_1(L + F + aTJ) + Z_I(v)$ for an adjusted $C_1$.
\end{lemma}

\begin{proof}
Partition the $M$ counted pairs $(x, c)$ into first counted pairs per color and
subsequent pairs for an already-counted color.

\paragraph{First pair in each color.}
Suppose $(x, c)$ is first for $c$. If $v$'s epoch input in $c$ was $z \ne v$,
then $z$ preceded $v$ in the same entering true part at the entering election
cut: by~(1), no distinct input joins $v$ from below after $v$ crosses, and any
witness already across while $v$ is below stays a peer through $v$'s crossing
(even if the tree later freezes). Since only states through $v$'s last good
state contribute, (2) gives $O(L)$ such colors.

Otherwise $v$ was its own epoch input in $c$. Even if $v$ first received copies
in $c$, being represented by $x \ne v$ forces $v$ to have issued personally in
$c$ earlier in this epoch (possibly before registration for $I$). Group these
pairs by the physical group $G$ containing $x$'s pre-insertion rank ($O(1)$
groups meet $I$). If $v$'s personal issue lay in $G$, (3) allows
$O(Q_{\mathrm{grp}})$ colors per $G$, totaling $O(Q_{\mathrm{grp}})$. If it was
$v \to y$ in an earlier group $G'$ before $G$, let $\gamma$ be the physical
earlier-peer cut immediately before $G$. By~(3), $y$ could not receive below
$\gamma$ after crossing, so $v$ lay in $y$'s physical part strictly below
$\gamma$; moreover, having issued in $c$, $v$ is permanently barred from being
the unissued root of $c$ in this epoch. Thus the acting root in $G$ traces back
to a distinct physical root $r \ne v$ that crossed $\gamma$ first in $v$'s
physical part, remaining the first crosser; by~(3), each $G$ meeting $I$ gives $O(F)$ such
colors, totaling $O(F)$.

\paragraph{Subsequent pairs in the same color.}
Suppose $(x_1, c)$ was counted in $I$ before a distinct $(x_2, c)$ ($x_2 \ne x_1$)
is counted in $I$ (possibly at the current proposal, before its answer). By~(1),
$v$'s holder in $c$ cannot leave via an idle election and return to $I$, and
moves inside the epoch only through actual issues by the preceding holder. Let
$x' \to x_2$ be the last actual issue transferring $v$'s holder in $c$ strictly
between the two proposals. By rank monotonicity and nondecreasing holder ranks,
\[
  s \le r_{x_1}^{\mathrm{pre}} \le r_{x'}^{\mathrm{pre}}
    \le r_{x_2}^{\mathrm{pre}} < s + b,
\]
evaluated at the two proposals and at $x' \to x_2$, so $x'$ had pre-insertion
rank in $I$. Also $x' \ne v$, since $x_1 \ne v$ means $v$ already inherited or
issued $c$ and cannot regain it in this epoch. Since $v$ was registered at the
first proposal and stays good and in the stage at the second, $v$ was
registered, good, in the stage, and in $x'$'s pre-draw issuing part at
$x' \to x_2$. Hence $x' \to x_2$ added $1$ to $Z_I(v)$ strictly before the
second proposal; each issue in $Z_I(v)$ fixes a unique next pair $(x_2, c)$,
yielding~\eqref{eq:tp-offer-count}.
\end{proof}

Next we convert offer bounds into permanent rank-promotion demands backed by
directed holder links, obtaining a general population-cap and volume bound.

\begin{lemma}[Directed holder links and local rank-volume promotions]\label{lem:tight-issuer-ranks}
On the shared weighted physical rank process of Lemma~\ref{lem:adv-clock}
with total volume $F_{\mathrm{vol}} := \sum_v 2^{r_v}$ and cell width $g \ge 1$,
consider $X^{O(1)}$ streams as above, each having $X^{O(1)}$ colors per stage,
epochs, and stages, epoch width $W \le U g$ ($U = X^{O(1)}$), every actual
issue raising the acting root's rank by at least $g$, and no recovery by
election inside an epoch.
\begin{enumerate}
  \item \emph{(Permanent holder links and general promotion-cost bound.)} For a
    fixed integer $d_0 := \lceil C_4 J \rceil$, maintain a permanent directed
    link $v \to x$ of allowance $d_0$ (enforcing $r_x \ge r_v - d_0$) whenever
    $x$ holds $v$ in a local true tree: install links from every member to the
    unissued actor at each merger, add links at each later election upon an
    actual holder change, and retain all earlier links. (Install only links
    certified by current membership and actor; idle or barred parts make no
    offer unless their specified actual actor can continue; skipped admissions
    start as singletons; these auxiliary links do not enter graphs indexing
    paths or rosters.) Then:
    \begin{enumerate}
      \item Each member $v$ gets outdegree $d^+ \le X^{C_{\mathrm{out}}}$
        across all stages and streams (fixed $C_{\mathrm{out}}$), with no
        indegree bound; for $C_4 \ge C_{\mathrm{out}} + 2$, total link
        rank-volume cost is at most
        $2^{1 - (C_4 - C_{\mathrm{out}})J} F_{\mathrm{vol}} = o(F_{\mathrm{vol}})$.
      \item Let $\mathcal{J}$ be a family of promotion tests across streams
        with $|\mathcal{J}| \le X^{C_{\mathrm{test}}}$, each $I \in \mathcal{J}$
        specifying integers $0 \le l_I \le t_I$ and $q_I \in (0, 1]$; set
        \begin{equation}\label{eq:tp-pop-cap}
          N_I := \min\bigl(n,\, \lfloor 4n\, 2^{-l_I} \rfloor\bigr).
        \end{equation}
        Include the provisional stop $F_{\mathrm{vol}} \ge 3n$ (alongside prior
        tests and proposed rank/capacity-overflow stops). For each
        $I \in \mathcal{J}$, register members upon first attaining stage
        admission and rank $\ge l_I$ (fixed deterministic tie-breaking),
        truncating after $N_I$ registrations. Suppose each registered $v$ may
        trigger one permanent demand $r_v \ge t_I$ post-registration (never
        charged to an earlier draw), with conditional probability $\le q_I$
        given its registration history (up to the first failure of prior tests
        or $F_{\mathrm{vol}} \ge 3n$, including a triggering draw). Let $Z_I^*$
        count distinct demands issued for $I$, and add the stop
        $Z_I^* > N_I q_I^{1/2}$, checked immediately after recording all new
        demands of each proposal (before cleanup or frozen completion). Then:
        \begin{itemize}
          \item $\Exp[Z_I^*] \le N_I q_I$; hence
            $\Prb(Z_I^* > N_I q_I^{1/2}) \le q_I^{1/2}$ when $N_I > 0$, while
            $Z_I^* = 0$ (no registrations) when $N_I = 0$.
          \item Before $F_{\mathrm{vol}} \ge 3n$, every member reaching
            admission and rank $l_I$ at a completed state is captured among the
            first $N_I$ registrations; if a barrier first fails inside cleanup,
            no new counting draw occurs during that cleanup.
          \item Before the added stop, all demands for $I$---including
            simultaneous demands on one proposal, targets $t_I$ past the last
            nominal rank interval, and eventual frozen-completion cost
            (Lemma~\ref{lem:adv-volume})---incur rank-volume cost at most
            $N_I q_I^{1/2}\, 2^{t_I} \le 4n\, 2^{t_I - l_I} q_I^{1/2}$.
          \item If $I = [s, s + b)$ with $s \ge s_{\mathrm{st}}$,
            $l_I = \max(s_{\mathrm{st}}, s - C_s b)$, $t_I = s + b + d_0$,
            $q_I = 2^{-C_3 b}$, fixed $C_3 > 2(C_s + 3)$, and $b \gg J$, each
            test fails with probability $\le 2^{-C_3 b / 2}$ and costs at most
            \begin{equation}\label{eq:tp-interval-cost}
              4n\, 2^{(C_s + 1)b + d_0 - C_3 b / 2},
            \end{equation}
            summing over $I \in \mathcal{J}$ to $o(1)$ failure probability and
            $o(n)$ cost. With any concurrent closure whose remaining
            non-physical charges plus these satisfy~\eqref{eq:adv-vol-budget},
            Lemma~\ref{lem:adv-volume}(2a) gives
            $F_{\mathrm{vol}}^{\mathrm{frz}} \le 2n$ and rules out
            $F_{\mathrm{vol}} \ge 3n$.
        \end{itemize}
    \end{enumerate}
  \item \emph{(Remote-issue promotion rule.)} Under
    Lemma~\ref{lem:tight-issuer-offers} for each $I = [s, s + b)$
    ($s \ge s_{\mathrm{st}}$, $l_I = \max(s_{\mathrm{st}}, s - C_s b)$),
    suppose also that through any proposed first failure (including the draw
    under test), every surviving color option qualifying for $Z_I(v)$ has
    conditional point probability $\le 1/p_*$ and each $(x, c)$ qualifies on
    $\le d_I$ proposals in $I$ (e.g., $d_I = 64aT$ when $b = gT$ and every
    issue has both endpoints in one position inside $I$ with gap $\ge g$, by
    Lemma~\ref{lem:adv-clock}(3b)). Fix an integer $K \ge 1$. On each proposal,
    evaluate pre-draw roles and registrations first, update $Z_I(v)$ for the
    realized answer, impose
    \begin{equation}\label{eq:tp-rank-demand}
      r_v \ge s + b + d_0, \qquad d_0 = \lceil C_4 J \rceil,
    \end{equation}
    when $Z_I(v)$ first hits $K$, and then settle ordinary insertion checks
    together with all new links, demands, elections, and earlier pressure tests
    in unit-rank rounds before any later proposal or label needing them. Then:
    \begin{enumerate}
      \item Pathwise on every non-failing prefix (including a triggering
        insertion whose cleanup first fails), $Z_I(v) \le K$ simultaneously for
        all $I$ and $v$.
      \item Given any reached registration history of $v$ for $I$ and any
        $\theta > 1$, the probability that $Z_I(v)$ reaches $K$ through the
        first failure of prior tests is at most
        \begin{equation}\label{eq:tp-issuer-tail}
          \exp\!\left((\theta - 1)\,\frac{d_I}{p_*}
            \bigl(C_1(L + F + Q_{\mathrm{grp}}) + K\bigr)\right) \theta^{-K}.
        \end{equation}
      \item If $b = gT$ with $g \le J$ and $b \gg J$, $p_* = \Omega(aV/J)$,
        $d_I \le 64aT$, $L, F, Q_{\mathrm{grp}} = O(aTJ)$, and
        $T J^2 X^{0.1} / V = o(1)$, then for any fixed $C_3 > 2(C_s + 3)$ and
        $K = \lceil C_z aT \rceil$ with sufficiently large fixed $C_z$
        (independent of the implicit constants in $L, F, Q_{\mathrm{grp}}, p_*$),
        taking $\theta = X^{0.1}$ makes~\eqref{eq:tp-issuer-tail} at most
        $2^{-C_3 b}$, so part~(1) gives $o(1)$ failure probability and $o(n)$
        additional rank-volume cost.
    \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1a).}
Fix $v$, a stream, stage, color, and physical epoch of width $W \le U g$. Along
$v$'s holder path in that epoch, no election recovery occurs and each issue by
the acting root raises its rank by $\ge g$, allowing $O(U) = X^{O(1)}$ issues.
Adding at most one holder change per entering election and multiplying over the
$X^{O(1)}$ colors, epochs, stages, and streams yields
$d^+ \le X^{C_{\mathrm{out}}}$. Since $X < 2^J$, Lemma~\ref{lem:adv-clock}(4b)
bounds total link cost by
$2^{1 - d_0} d^+ F_{\mathrm{vol}} \le 2^{1 - (C_4 - C_{\mathrm{out}})J} F_{\mathrm{vol}} = o(F_{\mathrm{vol}})$
for $C_4 \ge C_{\mathrm{out}} + 2$, with no indegree restriction.

\paragraph{Part~(1b).}
Fix $I \in \mathcal{J}$. For $j \in \{1, \ldots, N_I\}$, let $\sigma_j$ be the
stopping time of the $j$-th registration for $I$ ($\sigma_j = \infty$ if fewer
than $j$ occur), and let $A_j$ be the event that $\sigma_j < \infty$ and the
$j$-th registrant triggers its demand before the first prior-test or
provisional-volume stop. By linearity of expectation (no independence needed),
\[
  \Exp[Z_I^*]
  = \sum_{j=1}^{N_I} \Exp\bigl[\ind_{\{\sigma_j < \infty\}}\,
      \Prb(A_j \mid \mathcal{F}_{\sigma_j})\bigr]
  \le N_I q_I.
\]
For $N_I = 0$, $Z_I^* = 0$; for $N_I > 0$, Markov's inequality gives
$\Prb(Z_I^* > N_I q_I^{1/2}) \le q_I^{1/2}$ (forcing $Z_I^* = 0$ if
$N_I q_I^{1/2} < 1$).

By rank monotonicity, registrants at or before a completed state keep rank
$\ge l_I$ there. While $F_{\mathrm{vol}} < 3n$ at the prior completed state, at
most $\min(n, \lfloor 3n\, 2^{-l_I} \rfloor) \le N_I$ vertices have rank
$\ge l_I$, so truncation drops no registrant before $F_{\mathrm{vol}} \ge 3n$.
If a barrier first fails inside cleanup, no new proposal occurs there.

Each demand $r_v \ge t_I$ charges unit increments of $v$ at distinct old ranks
$r \in \{0, \ldots, t_I - 1\}$, costing $\sum_{r=0}^{t_I - 1} 2^r < 2^{t_I}$
in both ordinary cleanup and frozen completion (which uses only recorded
demands, even when $t_I$ exceeds the nominal rank range). Before the added stop,
$Z_I^* \le N_I q_I^{1/2}$ (counting simultaneous triggers), so~\eqref{eq:tp-pop-cap}
bounds the cost for $I$ by
$N_I q_I^{1/2}\, 2^{t_I} \le 4n\, 2^{t_I - l_I} q_I^{1/2}$.

In the interval case, $t_I - l_I \le (C_s + 1)b + d_0$,
giving~\eqref{eq:tp-interval-cost}. Since $C_3 > 2(C_s + 3)$ and $b \gg J$
($d_0 = o(b)$), $(C_s + 1)b + d_0 - C_3 b / 2 \le -b$ for large $X$; summing
$2^{-C_3 b / 2}$ and $4n\, 2^{-b}$ over $|\mathcal{J}| \le 2^{C_{\mathrm{test}} J}$
gives $o(1)$ and $o(n)$. At any putative first $F_{\mathrm{vol}} \ge 3n$ on a
non-failing run, frozen completion (Lemma~\ref{lem:adv-volume}(2a), finishing
any in-progress round) yields $F_{\mathrm{vol}} \le F_{\mathrm{vol}}^{\mathrm{frz}} \le 2n < 3n$,
a contradiction.

\paragraph{Part~(2).}
For~(2a), once~\eqref{eq:tp-rank-demand} settles after $Z_I(v)$ reaches $K$,
the permanent holder links give $r_x \ge r_v - d_0 \ge s + b$ for every present
holder $x$ of $v$, which persists across later transfers and elections by rank
monotonicity and newly added links. Thus no later proposal has a holder of $v$
in $I = [s, s + b)$, stopping $Z_I(v)$. Since distinct qualifying colors on one
proposal are disjoint answers, each proposal adds at most $1$ to $Z_I(v)$, so a
first failure inside the cleanup of a triggering proposal already has
$Z_I(v) \le K$.

For~(2b), given a reached registration of $v$ for $I$, stop at the first draw
$\tau$ where $Z_I(v)$ hits $K$ or prior tests fail. On each proposal the
qualifying-color union is pre-draw determined, distinct colors are disjoint
answers (so increments lie in $\{0, 1\}$), and each $(x, c)$ adds at most
$d_I / p_*$ to the predictable sum of conditional increment probabilities from
its first qualifying offer onward. Just before $\tau$, $Z_I(v) \le K - 1$, so
Lemma~\ref{lem:tight-issuer-offers} (applied before $\tau$'s answer) bounds the
distinct pairs $(x, c)$ offered through $\tau$ by
$C_1(L + F + Q_{\mathrm{grp}}) + K$. Thus the predictable sum through $\tau$ is
pathwise at most
$v_I := (d_I / p_*)\bigl(C_1(L + F + Q_{\mathrm{grp}}) + K\bigr)$, and
Lemma~\ref{lem:adv-moment}(2) at $\theta > 1$ yields~\eqref{eq:tp-issuer-tail}.

For~(2c), $v_I = O(a T^2 J^2 / V)$, so at $\theta = X^{0.1}$,
$(\theta - 1) v_I = O(a T^2 J^2 X^{0.1} / V) = o(aT)$ (the hidden constant may
depend on those for $L, F, Q_{\mathrm{grp}}, p_*, C_z$). Since
$J \le 2\log_2 X$ for large $X$,
$\theta^{-K} = X^{-0.1 K} \le 2^{-0.05 C_z aTJ}$, making~\eqref{eq:tp-issuer-tail}
at most $2^{-0.04 C_z aTJ}$ for large $X$. Taking $C_z \ge 13 C_3$ (using
$a \ge 2$ and $g \le J$, so $0.04 C_z aTJ \ge 0.08 C_z b \ge C_3 b$,
independent of the implicit constants in $L, F, Q_{\mathrm{grp}}, p_*$) gives
at most $2^{-C_3 b}$, and part~(1b) finishes.
\end{proof}

\subsection{Posterior-triggered promotions and membership comparisons}\label{subsec:tp-posterior}

Consider a finite rooted tree $\mathcal{T}$ whose internal nodes are either
\emph{ordinary chance nodes} (including deterministic steps), each with a fixed
distribution over its children (allowed to depend arbitrarily on the full
root-to-node history, including earlier signal choices), or \emph{decision
nodes}, each specified by the history and equipped with a subset
$\mathcal{S}(u) \subseteq \mathcal{S}$ of a finite \emph{signal} set
$\mathcal{S}$ plus a designated child $c(u, R)$ for every
$R \subseteq \mathcal{S}(u)$ switched on simultaneously at $u$. Stopping is
allowed, $\mathcal{T}$ retains \emph{all} continuations (including
zero-probability ones), ordinary nodes need not have enrollment or subsequent
decisions, and a final random observation may be appended.

On every root-to-leaf path, assume each $e \in \mathcal{S}$ has at most one
designated \emph{enrollment node}, strictly preceding every decision node $u$
on that path with $e \in \mathcal{S}(u)$ (denoted $\mathrm{enr}(e, u)$), and
$e \notin \mathcal{S}(u')$ at every descendant $u'$ below $c(u, R)$ whenever
$e \in R$ (so $e$ is used at most once per path). For each $e \in \mathcal{S}$,
fix a \emph{terminal event} $E_e$ over \emph{all} leaves of $\mathcal{T}$
(allowed to depend on later observations, earlier signal choices, and any
appended observation).

Given a signal policy (independent coin probabilities at each decision node),
define the \emph{subtree probability} $P_e(w)$ at every node $w$ by backward
recursion from $P_e(\ell) := \ind_{\{\ell \in E_e\}}$ (equaling
$\Prb(E_e \mid w)$ when $w$ has positive reach probability, and well-defined
when unreached). At an ordinary chance node $w$ with realized child $c$, write
$p := P_e(w)$ before the draw, $p' := P_e(c)$ after (before any signal choice
at $c$), and $p_0 := P_e(w_0)$ at the enrollment node $w_0$. An ordinary draw
$w$ after enrollment is \emph{eligible} for $e$ if every non-terminal child $c$
of $w$ is a decision node with $e \in \mathcal{S}(c)$ whenever $e$ is still
unused. (For a scored draw, place the decision node before any cutoff, append a
dummy decision node after a terminal triggering draw, or exempt a last draw and
pay for it directly.)

We begin with the common Brouwer fixed-point and smooth-ramp kernel used here
and in Sections~\ref{sec:tight-wide-pos} and~\ref{sec:tight-appointments}.

\begin{lemma}[Joint tree fixed point and smooth-ramp limit]\label{rem:tp-brouwer}
\mbox{}
\begin{enumerate}
  \item \emph{(Subtree expectations and Brouwer limit.)} Let $\mathcal{T}$ be a
    finite rooted tree with internal nodes split into \emph{fixed chance nodes}
    (including deterministic steps, each with a fixed child distribution) and
    \emph{controlled nodes} $w \in \mathcal{W}$, each equipped with a nonempty
    compact convex Euclidean set $K_w$ (e.g., a simplex $\Delta(\mathcal{C}_w)$
    over its nonempty finite child set $\mathcal{C}_w$, a cube
    $[0, 1]^{|\mathcal{S}(w)|}$, or a finite product thereof) and continuous
    transition probabilities $\pi_w(c; z_w) \ge 0$ ($c \in \mathcal{C}_w$,
    $\sum_{c \in \mathcal{C}_w} \pi_w(c; z_w) = 1$) on $K_w$. Set
    $\mathcal{K} := \prod_{w \in \mathcal{W}} K_w$. For any bounded
    leaf-measurable function $g$, define $E_g(\ell; z) := g(\ell)$ at leaves
    $\ell$ and $E_g(v; z) := \sum_{c \in \mathcal{C}_v} \pi_v(c; z)\, E_g(c; z)$
    at internal nodes $v$ (with $\pi_v$ fixed at chance nodes). Then every
    $E_g(v; \cdot)$ is continuous on $\mathcal{K}$ (polynomial in $z$ whenever
    each $\pi_w$ is, never dividing by reach probabilities) and equals
    $\Exp_z[g \mid v]$ whenever $v$ has positive reach probability. Moreover,
    for any continuous maps $\Phi^{(\varepsilon)} : \mathcal{K} \to \mathcal{K}$
    ($\varepsilon > 0$) and finitely many continuous functions
    $r_j^{(\varepsilon)} : \mathcal{K} \to [0, 1]$, each $\Phi^{(\varepsilon)}$
    has a fixed point $z^{(\varepsilon)} \in \mathcal{K}$, and there exist
    $\varepsilon_k \downarrow 0$ and $z^* \in \mathcal{K}$ with
    $z^{(\varepsilon_k)} \to z^*$ and
    $r_j^{(\varepsilon_k)}(z^{(\varepsilon_k)}) \to r_j^* \in [0, 1]$ for all
    $j$. This leaves fixed chance laws unchanged, preserves
    $z_w^* = \Phi_w(z^*)$ whenever $\Phi_w^{(\varepsilon)} \equiv \Phi_w$ is
    $\varepsilon$-independent, and preserves every closed inequality along the
    sequence (in particular, $\Phi^{(\varepsilon)} \equiv \Phi$ gives a fixed
    point of any continuous $\Phi : \mathcal{K} \to \mathcal{K}$, including any
    coordinate-wise continuous map of finitely many subtree expectations along
    root-to-node paths).
  \item \emph{(Smooth-ramp limit.)} For reals $\tau, \varepsilon > 0$, define
    the continuous ramp $\rho_{\tau, \varepsilon} : \R_{\ge 0}^2 \to [0, 1]$ by
    \begin{equation}\label{eq:tp-smooth-ramp}
      \rho_{\tau, \varepsilon}(a, b)
      := \left[\frac{a - \tau b}{\tau(b + \varepsilon)}\right]_0^1
      := \min\!\left\{1,\, \max\!\left\{0,\,
           \frac{a - \tau b}{\tau(b + \varepsilon)}\right\}\right\}.
    \end{equation}
    Whenever $(a_k, b_k) \to (a, b)$ in $\R_{\ge 0}^2$, $\varepsilon_k \downarrow 0$,
    and $\rho_{\tau, \varepsilon_k}(a_k, b_k) \to r^* \in [0, 1]$:
    \begin{enumerate}
      \item[\textup{(a)}] if $b > 0$ and $a > 2\tau b$, then $r^* = 1$; if
        $a < \tau b$, then $r^* = 0$;
      \item[\textup{(b)}] if $r^* > 0$, then $a \ge \tau b$; if $r^* < 1$ and
        either $b > 0$ or $a = 0$, then $a \le 2\tau b$.
    \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), finite bottom-up induction on $\mathcal{T}$ shows $E_g(v; \cdot)$ is
continuous (polynomial when each $\pi_w$ is) and equals $\Exp_z[g \mid v]$ when
$v$ has positive reach probability. Since $\mathcal{K}$ is nonempty, compact,
and convex in a finite-dimensional Euclidean space (a singleton if
$\mathcal{W} = \emptyset$), Brouwer's theorem gives a fixed point
$z^{(\varepsilon)} \in \mathcal{K}$ of $\Phi^{(\varepsilon)}$ for each
$\varepsilon > 0$. Along $\varepsilon = 1/k$, compactness of
$\mathcal{K} \times [0, 1]^m$ yields a convergent subsequence with limits $z^*$
and $(r_j^*)$, preserving $\varepsilon$-independent fixed-point equations and
closed inequalities by continuity.

For~(2), $\tau(b + \varepsilon) \ge \tau\varepsilon > 0$ gives continuity of
$\rho_{\tau, \varepsilon}$. If $b > 0$ and $a > 2\tau b$, then
$(a_k - \tau b_k)/(\tau(b_k + \varepsilon_k)) \to (a - \tau b)/(\tau b) > 1$,
so $r^* = 1$; if $a < \tau b$, then $a_k - \tau b_k < 0$ eventually, so
$r^* = 0$. If $r^* > 0$, then $a_k > \tau b_k$ eventually, giving
$a \ge \tau b$; if $r^* < 1$, then $b > 0$ gives $a \le 2\tau b$ by~(a), while
$a = 0$ gives $a = 0 \le 2\tau b$ directly.
\end{proof}

\begin{lemma}[Posterior-triggered promotion policy and membership comparison]\label{lem:tight-post-prom}
In the finite-tree model above, fix reals $A_e \ge 2$ ($e \in \mathcal{S}$) and
$\delta > 0$. There exists a randomized joint signal policy (independent
history-dependent coins at each decision node, leaving all ordinary chance laws
unchanged) such that, for every $e \in \mathcal{S}$:
\begin{enumerate}
  \item \emph{(Low activation probability.)} Conditional on any reached
    enrollment node of $e$, we have $\Prb(e \text{ is ever used}) \le 1 / A_e$.
  \item \emph{(Forced activation at the threshold.)} Whenever an ordinary draw
    eligible for $e$ moves to a decision node $c$ with $e \in \mathcal{S}(c)$
    and $p' \ge A_e(p_0 + \delta)$, $e$ is switched on at $c$ with
    probability~$1$.
  \item \emph{(Charge below the limit and high-ratio count.)} Conditional on
    any reached enrollment node of $e$,
    \begin{equation}\label{eq:tp-post-phi}
      \Exp\!\left[\ind_{E_e}
        \sum_{\substack{\text{ordinary draws after enrollment}\\
                        0 < p \le p' \le A_e(p_0 + \delta)}}
        \phi\!\left(\frac{p'}{p}\right)\right]
      \le (1 + \log A_e)\, p_0 + \delta,
    \end{equation}
    summed over \emph{all} ordinary draws after enrollment (eligible or not),
    zero-probability events contributing nothing. Hence, for every $M \ge 2$,
    assuming each eligible draw has an immediate decision node (or counting any
    terminal draw without one as the unique last draw), conditional on a
    reached enrollment node the expected number on $E_e$ of eligible outcomes
    (while $e$ is available) with $p'/p > M$ is at most
    \begin{equation}\label{eq:tp-post-count}
      p_0 + \frac{(1 + \log A_e)\, p_0 + \delta}{\phi(M)},
    \end{equation}
    and the same holds for any retrospectively chosen subset. Whenever $p > 0$
    and the draw probability $q(c) > 0$, Bayes' rule gives
    $p'/p = q_{E_e}(c)/q(c)$, where $q_{E_e}$ is the conditional answer law
    given $E_e$.
  \item \emph{(Rank-interval promotion application.)} In the setting of
    Lemma~\ref{lem:tight-issuer-ranks}(1) (sharing permanent directed holder
    links of allowance $d_0 = \lceil C_4 J \rceil$), take half-open intervals
    $I = [s, s + b)$ with $s \ge s_{\mathrm{st}}$ and $b \gg J$; fix
    $C_s \ge 1$ (e.g., $C_s > C_d + 2$ when visible members stay within $C_d b$
    ranks of their holders at completed states) and $C_5 > 2(C_s + 3)$; set
    $l_I := \max(s_{\mathrm{st}}, s - C_s b)$, $A_{v,I} := 2^{C_5 b}$, and
    $\delta > 0$ (e.g., $\delta \le 2^{-50X}$). For each stream, $I$, and $v$,
    enroll $e = (v, I)$ at threshold $l_I$ as in
    Lemma~\ref{lem:tight-issuer-ranks}(1b) (cap $N_I$ of~\eqref{eq:tp-pop-cap},
    truncated at the first proposed provisional stop $F_{\mathrm{vol}} \ge 3n$), make $e$ available at decision
    nodes immediately after subsequent eligible color draws in $I$ (eligibility
    pre-draw) until used or $v$ no longer needs the stage, let $E_{v,I}$ depend
    on any terminal witness at that stage, and impose $r_v \ge s + b + d_0$
    upon use (settling pending demands before any new proposal or label). Then
    the number $Z_I$ of new demands for $I$ obeys
    \begin{equation}\label{eq:tp-post-vol}
      \Exp[Z_I] \le N_I\, 2^{-C_5 b}, \qquad
      \Prb\bigl(Z_I > N_I\, 2^{-C_5 b / 2}\bigr) \le 2^{-C_5 b / 2}
      \quad (N_I > 0);
    \end{equation}
    before the stop $Z_I > N_I\, 2^{-C_5 b / 2}$, the rank-volume cost for $I$
    is at most $4n\, 2^{(C_s + 1)b + d_0 - C_5 b / 2}$ (summing to $o(n)$ over
    $X^{O(1)}$ intervals and streams outside $o(1)$ failure probability); and
    once settled, no later actual issue or receipt through any present or later
    holder of $v$ occurs in $I$. (Demands from Lemma~\ref{lem:tight-issuer-ranks}(2)
    on the same draw are bounded separately and share the same links.)
  \item \emph{(Comparison with the membership law.)} Under this fixed-point
    policy (including its signal coins), suppose each leaf selects
    $W \subseteq \mathcal{U}$ in a finite universe $\mathcal{U}$ and, for each
    $v \in W$, a subset $\mathcal{L}_v \subseteq \mathcal{I}_v$ with
    $|\mathcal{I}_v| \le N_{\mathrm{idx}}$ ($N_{\mathrm{idx}} \ge 1$).
    Associate to each $e = (v, I)$ ($v \in \mathcal{U}$, $I \in \mathcal{I}_v$)
    a signal in $\mathcal{S}$ with
    $E_{v,I} \subseteq \{v \in W,\, I \in \mathcal{L}_v\}$ and
    $A_{v,I} \le A_{\max}$. Set $p_v(0) := \Prb(v \in W)$ and
    $p_{v,I}(0) := \Prb(E_{v,I})$, and let $q_v, q_{v,I}$ denote the
    conditional answer laws given $\{v \in W\}$ and $E_{v,I}$ (when
    positive-mass). Then for all $v \in \mathcal{U}$ and $I \in \mathcal{I}_v$
    (with $0 \log(p_v(0)/0) := 0$),
    \begin{equation}\label{eq:tp-mem-kl}
      \Exp\!\left[\ind_{E_{v,I}} \sum_t
        \phi\!\left(\frac{q_{v,I}(c_t)}{q_v(c_t)}\right)\right]
      \le p_{v,I}(0) \log\frac{p_v(0)}{p_{v,I}(0)},
    \end{equation}
    summed over all steps $t$ of $\mathcal{T}$ (omitting zero-mass events).
    Consequently, if
    $\sum_{v \in \mathcal{U},\, I \in \mathcal{I}_v} p_{v,I}(0) \le B_{\mathrm{mark}}\,\Exp[|W|]$
    (e.g., $\Exp[|\mathcal{L}_v| \mid v \in W] \le B_{\mathrm{mark}}$ whenever
    $p_v(0) > 0$), then for every $M \ge 2$ the expected number of pairs
    $(v, I)$ and eligible ordinary draws $t$ (after enrollment, with $(v, I)$
    still available) at which $E_{v,I}$ occurs and $q_v(c_t) > M^2 q(c_t)$ is
    at most
    \begin{equation}\label{eq:tp-mem-total}
      \left(\left(1 + \frac{1 + \log A_{\max}}{\phi(M)}\right) B_{\mathrm{mark}}
        + \frac{1 + B_{\mathrm{mark}} \log N_{\mathrm{idx}}}{\phi(1/M)}\right)
        \Exp[|W|]
      + \frac{|\mathcal{U}|\, N_{\mathrm{idx}}}{\phi(M)}\,\delta.
    \end{equation}
    In particular, for $B_{\mathrm{mark}} = O(J)$ and
    $N_{\mathrm{idx}} = X^{O(1)}$, the bounds in~\eqref{eq:tp-mem-kl} sum to
    $O(J^2) p_v(0)$ per $v$ with $\Exp[|\mathcal{L}_v| \mid v \in W] = O(J)$,
    and replacing $q_{v,I}$ by $q_v$ (at threshold $M^2$) adds
    $O(J^2 / \log M)\,\Exp[|W|]$ in expectation.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Existence and parts~(1)--(2).}
Parametrize independent-coin policies at decision nodes $u$ by cubes
$K_u := [0, 1]^{|\mathcal{S}(u)|}$ with product law
$\pi_u(c(u, R); x_u) := \prod_{f \in R} x_{u,f} \prod_{f \in \mathcal{S}(u) \setminus R} (1 - x_{u,f})$,
so $\mathcal{K} = [0, 1]^D$ ($D := \sum_u |\mathcal{S}(u)|$; a singleton if
$D = 0$), and put $P_e(w; x) := E_{\ind_{E_e}}(w; x) \in [0, 1]$. Define
$\Phi : [0, 1]^D \to [0, 1]^D$ by
\begin{equation}\label{eq:tp-brouwer}
  \Phi_{u,e}(x)
  := \min\!\left\{1,\, \max\!\left\{0,\,
       \frac{P_e(u; x) - A_e\, P_e(\mathrm{enr}(e, u); x)}{A_e \delta}
     \right\}\right\}
\end{equation}
(note the ancestor dependence on $P_e(\mathrm{enr}(e, u); x)$, precluding a
plain bottom-up choice; signal-dependent $\delta_e > 0$ works identically). By
Lemma~\ref{rem:tp-brouwer}(1), each $P_e(w; \cdot)$ is continuous and $\Phi$
has a fixed point $x^* \in [0, 1]^D$, leaving all ordinary chance laws
untouched.

Part~(2) follows from~\eqref{eq:tp-brouwer}: if $c$ is a decision node with
$e \in \mathcal{S}(c)$ and $p' = P_e(c; x^*) \ge A_e(p_0 + \delta)$, then
$(p' - A_e p_0)/(A_e \delta) \ge 1$, so $x^*_{c,e} = 1$.

For~(1), fix a reached enrollment node $w_0$ of $e$ and set
$p_0 := P_e(w_0; x^*)$. Given $w_0$, $(P_e(w_k; x^*))_{k \ge 0}$ over all
subsequent steps (ordinary and decision nodes) is a bounded nonnegative
martingale starting at $p_0$, and $x^*_{u,e} > 0$ at any descendant decision
node $u$ requires $P_e(u; x^*) > A_e p_0$ by~\eqref{eq:tp-brouwer}. If $p_0 = 0$, the martingale
stays $0$ almost surely and $e$ is never used. If $p_0 > 0$, stopping at the
first $\tau$ with $P_e(w_\tau; x^*) > A_e p_0$ (or at the leaf), optional
stopping gives
$p_0 = \Exp[P_e(w_\tau; x^*) \mid w_0] \ge A_e p_0\,\Prb(\exists k : P_e(w_k; x^*) > A_e p_0 \mid w_0)$,
bounding the activation probability by $1 / A_e$.

\paragraph{Part~(3): tangent martingale.}
Condition on a reached enrollment node $w_0$ of $e$, and set
$p_0 := P_e(w_0; x^*)$ and $b := A_e(p_0 + \delta) > 0$. If $p_0 = 0$, then
$P_e(w_k; x^*) = 0$ almost surely and the left-hand side of~\eqref{eq:tp-post-phi}
vanishes (while the right-hand side is $\delta > 0$). Assume $0 < p_0 < b$.
Define $f_b : [0, \infty) \to \R$ by $f_b(0) := 0$, $f_b(s) := s \log s$ for
$0 < s \le b$, and $f_b(s) := s(1 + \log b) - b$ for $s > b$ (the tangent line
at $b$). Then $f_b$ is continuous on $[0, \infty)$ and $C^1$ on $(0, \infty)$
with nondecreasing derivative $f_b'(s) = 1 + \log\min\{s, b\}$, hence convex.
For every step $p \to p'$ of $(P_e(w_k; x^*))$ (ordinary or decision), if
$p > 0$ then $R_b(p, p') := f_b(p') - f_b(p) - f_b'(p)(p' - p) \ge 0$ satisfies
$\Exp[f_b(p') - f_b(p) \mid w_k] = \Exp[R_b(p, p') \mid w_k]$ by the martingale
property; if $p = 0$, then $p' = 0$ and $f_b(p') - f_b(p) = 0$ almost surely.

For any step with $0 < p, p' \le b$, direct expansion gives
\[
  R_b(p, p')
  = p' \log p' - p \log p - (1 + \log p)(p' - p)
  = p'\, \phi\!\left(\frac{p'}{p}\right).
\]
Retaining only ordinary draws with $0 < p \le p' \le b$ (dropping all other
nonnegative remainders), the tower property replaces $p'$ in expectation by
$\ind_{E_e}$ on each positive-probability outcome. Moreover,
$f_b(s) \le s(1 + \log b)$ for all $s \ge 0$ (as $s\log s \le s\log b$ on
$[0, b]$ with $0\log 0 := 0$, and $f_b(s) = s(1 + \log b) - b$ on $(b, \infty)$).
For the random leaf $\ell$, telescoping from $w_0$ to $\ell$ and using
$\Exp[P_e(\ell; x^*) \mid w_0] = p_0$ and $\log(1 + t) \le t$ yields
\begin{align*}
  \Exp\!\left[\ind_{E_e}
    \sum_{\substack{\text{ordinary draws after } w_0\\
                    0 < p \le p' \le b}}
    \phi\!\left(\frac{p'}{p}\right) \;\middle|\; w_0\right]
  &\le \Exp\bigl[f_b(P_e(\ell; x^*)) \mid w_0\bigr] - f_b(p_0) \\
  &\le p_0(1 + \log b) - p_0 \log p_0 \\
  &= p_0\bigl(1 + \log A_e + \log(1 + \delta / p_0)\bigr)
   \le (1 + \log A_e)\, p_0 + \delta,
\end{align*}
proving~\eqref{eq:tp-post-phi}.

For~\eqref{eq:tp-post-count}, fix $M \ge 2$ and consider eligible outcomes on
$E_e$ (while $e$ is available) with $p'/p > M$; almost surely on $E_e$,
$p, p' > 0$. Those with $p' \le b$ satisfy $0 < p < p' \le b$ and
$\phi(p'/p) \ge \phi(M) > 0$, so their expected count is at most
$((1 + \log A_e) p_0 + \delta)/\phi(M)$ by~\eqref{eq:tp-post-phi}. Those with
$p' > b$ either switch $e$ on with probability~$1$ at the immediate decision
node (by~(2)) or are terminal leaves, so at most one occurs per path, adding at
most $\Exp[\ind_{E_e} \mid w_0] = p_0$. Any retrospective subset only shrinks
the count. Finally, for $p > 0$ and $q(c) > 0$, Bayes' rule gives
$q_{E_e}(c) = p' q(c) / p$, i.e., $p'/p = q_{E_e}(c)/q(c)$.

\paragraph{Part~(4).}
Apply parts~(1)--(2) to the finite trial tree with signals $e = (v, I)$ and
$A_{v,I} = 2^{C_5 b}$ (attaching a dummy decision node with no rank action on
any trial-ending draw; a cleanup stop has no later draw). For each stream and
$I$, the $j$-th registration ($1 \le j \le N_I$) selects a member $v$ and
reaches the enrollment node of $(v, I)$, so by~(1) it triggers with conditional
probability at most $q_I := 2^{-C_5 b}$. Lemma~\ref{lem:tight-issuer-ranks}(1b)
with $C_3 = C_5 > 2(C_s + 3)$ and $t_I = s + b + d_0$ gives~\eqref{eq:tp-post-vol}
and the per-interval cost $4n\, 2^{(C_s + 1)b + d_0 - C_5 b / 2}$ (summing to
$o(n)$ outside $o(1)$ failure probability over $X^{O(1)}$ intervals and
streams, with no lower bound on admissions). Once $r_v \ge s + b + d_0$ settles,
the permanent holder links keep every present and later holder $x$ of $v$ at
$r_x \ge s + b$, precluding further actual issues or receipts in $I$. Demands
from Lemma~\ref{lem:tight-issuer-ranks}(2) are bounded separately and share the
same links.

\paragraph{Part~(5).}
Fix $v \in \mathcal{U}$ and $I \in \mathcal{I}_v$; write $e = (v, I)$,
$p_e(t) := \Prb(E_e \mid \mathcal{F}_t)$, and
$p_v(t) := \Prb(v \in W \mid \mathcal{F}_t)$. Then $p_e(t) \le p_v(t)$, and at
every leaf $\ell \in E_e$ we have $p_e = p_v = 1$, so $\log(p_e/p_v) = 0$. At
any step $t$ with $p_e(t-1) > 0$, Bayes' rule gives
$q_e(c)/q_v(c) = (p_e(t)/p_v(t)) / (p_e(t-1)/p_v(t-1))$ whenever $q_e(c) > 0$,
and $\sum_{c:\, q_e(c) > 0} q_v(c) \le 1$, so
\[
  \Exp\!\left[\phi\!\left(\frac{q_e(c_t)}{q_v(c_t)}\right)
    \;\middle|\; E_e, \mathcal{F}_{t-1}\right]
  \le \mathrm{KL}(q_e \| q_v)
  = \Exp\!\left[\log\frac{p_e(t)}{p_v(t)} - \log\frac{p_e(t-1)}{p_v(t-1)}
    \;\middle|\; E_e, \mathcal{F}_{t-1}\right].
\]
Multiplying by $p_e(t-1)$ and telescoping from root to leaves
gives~\eqref{eq:tp-mem-kl} (both sides vanish if $p_e(0) = 0$).

For each $v$ with $p_v(0) > 0$, applying~\eqref{eq:adv-tlog} with
$\alpha = \log N_{\mathrm{idx}}$ when $N_{\mathrm{idx}} \ge 2$, and
$\log u \le u$ directly when $N_{\mathrm{idx}} = 1$, yields
\[
  \sum_{I \in \mathcal{I}_v} p_{v,I}(0) \log\frac{p_v(0)}{p_{v,I}(0)}
  \le (\log N_{\mathrm{idx}}) \sum_{I \in \mathcal{I}_v} p_{v,I}(0) + p_v(0).
\]
Note that $\sum_{I \in \mathcal{I}_v} p_{v,I}(0) \le \Exp[|\mathcal{L}_v| \mid v \in W]\, p_v(0)$
since $E_{v,I} \subseteq \{v \in W,\, I \in \mathcal{L}_v\}$, and summing over
$v \in \mathcal{U}$ gives at most $(1 + B_{\mathrm{mark}} \log N_{\mathrm{idx}})\,\Exp[|W|]$.
Now whenever $E_{v,I}$ occurs at an eligible ordinary draw $t$ (after
enrollment, with $e = (v, I)$ still available) and $q_v(c_t) > M^2 q(c_t)$
(with $q_{v,I}(c_t) > 0$ almost surely on $E_{v,I}$), either
$q_{v,I}(c_t) > M q(c_t)$ or $0 < q_{v,I}(c_t)/q_v(c_t) < 1/M$. Since the
enrollment nodes of $e$ form an antichain in $\mathcal{T}$,
averaging~\eqref{eq:tp-post-count} over reached enrollment nodes replaces $p_0$
by $\Prb(E_{v,I} \cap \{e \text{ enrolled}\}) \le p_{v,I}(0)$ and leaves
$\delta$ unscaled; summing over all $(v, I)$ bounds the first case's expected
count by
$\bigl(1 + (1 + \log A_{\max})/\phi(M)\bigr) B_{\mathrm{mark}}\,\Exp[|W|] + (|\mathcal{U}| N_{\mathrm{idx}} / \phi(M))\,\delta$.
In the second case, $\phi(q_{v,I}(c_t)/q_v(c_t)) > \phi(1/M) > 0$, so
summing~\eqref{eq:tp-mem-kl} and dividing by $\phi(1/M)$ adds at most
$(1 + B_{\mathrm{mark}} \log N_{\mathrm{idx}})\,\Exp[|W|] / \phi(1/M)$,
yielding~\eqref{eq:tp-mem-total}. The specialization follows from
$\phi(1/M) \ge \frac{1}{4}\log M$ and $\log N_{\mathrm{idx}} = O(J)$ (no
independence between marks and answers is needed).
\end{proof}

\subsection{Whole-epoch movement budgets and decorated-component transfer}\label{subsec:tp-stationary}

We next record three scale-free tools for bounding epoch-level activity and
transferring posterior answer laws to earlier retained components.

\begin{lemma}[Whole-epoch movement budget, exceptional epochs, and decorated transfer]\label{lem:tight-stat-budget}
\mbox{}
\begin{enumerate}
  \item \emph{(Whole-epoch movement budget.)} In the setting of
    Lemma~\ref{lem:tight-issuer-ranks}(1) (permanent directed holder links of
    allowance $d_0 = \lceil C_4 J \rceil$, palette size $P$, epoch width
    $W \ge 1$, and at most $X^{C_{\mathrm{tot}}}$ total epochs across all
    stages and streams), fix an epoch $[s_e, s_e + W)$ of a stage with bottom
    $s_{\mathrm{st}} \le s_e$ (allowing a last partial epoch of width $\le W$
    and targets past a stage boundary). Assume through any proposed first
    failure (including the action under test) that:
    \begin{itemize}
      \item in each of the $P$ colors, the usable actor entering $[s_e, s_e + W)$
        is the first crosser of the entering election cut (freezing the
        entering part against earlier uses); within the epoch, receipts
        preserve the holder, issuing transfers the holder to the receiver (with
        nondecreasing holder ranks) and bars the issuer from further
        participation in that color during the epoch, and no intervening
        election supplies further opportunities in the epoch;
      \item for every actor-color pair $(x, c)$, the sum of conditional issue
        probabilities on surviving color draws in $[s_e, s_e + W)$ is at most
        $1/64$.
    \end{itemize}
    Given a lag $D_* \ge 0$, fix an integer $D'$ satisfying
    \begin{equation}\label{eq:tp-dprime}
      D' \ge \max\{D_* + W + d_0 + 10J,\; P\}.
    \end{equation}
    Enroll each vertex $v$ for this epoch at threshold
    $l_e := \max(s_{\mathrm{st}}, s_e - D')$ as in
    Lemma~\ref{lem:tight-issuer-ranks}(1b) (cap $N_e$ of~\eqref{eq:tp-pop-cap},
    truncated at the first proposed provisional stop $F_{\mathrm{vol}} \ge 3n$). Thereafter, let $Z_e(v)$ count
    every actual issue in $[s_e, s_e + W)$ of this stream whose pre-draw
    issuing part (in the chosen color) contains $v$, \emph{including} $v$'s
    personal issues and all actor changes, \emph{without} requiring $v$ to be
    visible or unclipped. When $Z_e(v)$ first hits
    $K_e := \lceil C_1 D' \rceil$, impose $r_v \ge s_e + W + d_0$
    (simultaneously with other rank rules).

    Then for fixed $C_1 \ge 16 + 4 C_{\mathrm{tot}}$: given any reached
    enrollment, the trigger probability is at most $2^{-C_1 D' / 2}$; stopping
    when the demand count $Z_e^*$ for the epoch exceeds
    $N_e\, 2^{-C_1 D' / 4}$ adds $o(1)$ failure probability and $o(n)$
    rank-volume cost summed over all epochs and streams; and on every
    non-failing prefix, every enrolled $v$ obeys $Z_e(v) \le K_e$ and meets at
    most $P + K_e = O(P + D')$ distinct offered pairs $(x, c)$ on its behalf in
    the epoch. In particular:
    \begin{enumerate}
      \item If a good member $v$ is unclipped (every holder $x$ of $v$ obeys
        $r_x - r_v \le D_*$ at completed states), then at every relevant draw
        in $[s_e, s_e + W)$ we have $r_x \ge s_e$, so $v$ is already enrolled
        (even if $v$ never enters the epoch) and all its epoch opportunities
        fall under this $O(P + D')$ budget.
      \item If an actor $z$ is an epoch input (entering $[s_e, s_e + W)$
        personally, hence enrolled), then for every color $z$ supplies in this
        epoch all later holders carry $z$ in the true tree, so all their epoch
        opportunities fall under this $O(P + D')$ budget at $z$, even if $z$ is
        later clipped.
    \end{enumerate}

  \item \emph{(Paid epoch-word slots and exceptional earlier epochs.)} Fix a
    finite observation tree (a stopped randomized trial, including all signal
    coins) over a universe $\mathcal{U}$ of $M_{\mathrm{st}} \ge 1$ potential
    admission ordinals (unused ordinals isolated; every referenced candidate or
    offer uses already-assigned ordinals). Let a leaf-measurable rule select
    pairwise disjoint nonempty sets (\emph{groups}) of good members of size at
    most $s_{\max} \ge 1$; put $S$ for their union, $m := |S|$,
    $\bar m := \Exp[m] > 0$, and $h_0 := \log(M_{\mathrm{st}} / \bar m) \ge 0$.
    Track each group $G_\gamma$ to its selection time with no cross-group
    links, forming a growing undirected multigraph $\mathcal{G}_\gamma$ of
    selected contacts at their original hits with \emph{at most one contact per
    group per draw} (a draw may hit several groups). Set
    $\mathcal{G} := \bigsqcup_\gamma \mathcal{G}_\gamma$ and
    $m_1 := |E(\mathcal{G})|$. Suppose that by the end of each hitting update
    (before any later tested observation), an $\mathcal{F}_t$-measurable list
    of undirected candidate links between distinct ordinals is observed (before
    any retrospective retention choice) containing every contact added to
    $\mathcal{G}$ at that update, with each ordinal incident to at most
    $\mathrm{e}^{H_{\mathrm{cand}}}$ candidate occurrences per path
    ($H_{\mathrm{cand}} \ge 1$).

    Apply Lemma~\ref{lem:adv-reverse-cut} ($\varepsilon = 1/8$) separately to
    each $\mathcal{G}_\gamma$ with any $K_{\mathrm{cut}} \ge 1$, and let
    $\mathcal{R}$ be the disjoint union of the retained-edge subgraphs in
    original time order (leaving $\le m_1 / 8 + O(K_{\mathrm{cut}} m)$
    unretained edges and $\le m$ retained merging edges; reference cuts
    defining marked intervals need not use $\mathcal{R}$). For $u \in S$ and
    observation $t$, let $C_u(t)$ be $u$'s component in $\mathcal{R}$ just
    before $t$, and $h_u(t) := \lfloor \log_2 |C_u(t)| \rfloor$. Then:
    \begin{enumerate}
      \item Fix $r \ge 1$. Consider a subset of observations called
        \emph{epoch-word draws} (at actor slots), each with conditional point
        probabilities $\le 2^{-R_{\mathrm{word}}}$ given the prior history
        ($R_{\mathrm{word}} > 0$; independent slots keep this since signal
        choices lie at separate decision nodes). Call an actor slot \emph{paid}
        for a component $C$ of $\mathcal{R}$ with $|C| \ge r$ if the actor is a
        registered epoch input for some member of $C$ and its word equals an
        earlier epoch word drawn at a different actor for a member of $C$ in
        the same epoch (with actual registration then), counted once per
        slot-component pair regardless of qualifying color count. If each
        ordinal belongs to the active tested set (having the drawing actor as a
        registered input) on $\le D_{\mathrm{act}}$ epoch-word draws per path,
        and each such $C$ has $\le K_{\mathrm{slot}}$ earlier registered
        epoch-input slot records, then the number $N_{\mathrm{paid}}$ of paid
        slot-component pairs obeys
        \begin{equation}\label{eq:tp-paid-slots}
          \Exp[N_{\mathrm{paid}}]
          \le \frac{2\bar m}{R_{\mathrm{word}} \log 2}
              \left(20 H_{\mathrm{cand}} + \frac{h_0}{r}
                + D_{\mathrm{act}} K_{\mathrm{slot}}\,
                  2^{-R_{\mathrm{word}} / 2}\right).
        \end{equation}
        In particular, when $D_{\mathrm{act}}, K_{\mathrm{slot}} = X^{O(1)}$,
        $R_{\mathrm{word}} = \Omega(V)$ with $V \gg J$,
        $H_{\mathrm{cand}} = O(D_* + J)$, and $h_0 = O(w + \ell)$, one has
        $\Exp[N_{\mathrm{paid}}] \le O\bigl((D_* + J + (w + \ell)/r)/V\bigr)\,\bar m$.
      \item Call a potential proposal (opportunity) at $t_{\mathrm{opp}}$,
        witnessed by an unclipped $u \in S$ in an aligned epoch
        $[s_e, s_e + W)$ (distinct epoch starts separated by multiples of $W$),
        \emph{exceptional} at $u$ if its actual epoch-input word was drawn at
        some $t_{\mathrm{in}} < t_{\mathrm{opp}}$ with
        $h_u(t_{\mathrm{in}}) < h_u(t_{\mathrm{opp}})$. If at every completed
        state after $t_{\mathrm{in}}$ through the pre-draw state of
        $t_{\mathrm{opp}}$, $u$'s holder $x$ in that color satisfies
        $|r_u - r_x| \le D_*$ and $r_x \in [s_e - D_*, s_e + W)$, then across
        all colors combined at most
        $\lfloor \log_2 s_{\max} \rfloor (2 + \lfloor 3 D_* / W \rfloor) = O\bigl((1 + \log_2 s_{\max})(1 + D_* / W)\bigr)$
        distinct epochs admit an exceptional opportunity at $u$ ($J^{O(1)}$
        when $s_{\max} = X^{O(1)}$ and $D_* / W = J^{O(1)}$).
    \end{enumerate}

  \item \emph{(Edge and decorated rooted-component KL transfer.)} In part~(2)'s
    setting, write $p_v := \Prb(v \in S \mid \mathcal{F}_{t-1})$, and let
    $q_v, q_E$ denote the conditional laws of observation $t$ given
    $\mathcal{F}_{t-1}$ and $\{v \in S\}$ or an event $E$, respectively.
    Process each step-$t$ batch of simultaneous candidate links in a fixed
    $\mathcal{F}_t$-measurable order. On each leaf, orient each final tree of
    $\mathcal{R}$'s retained merging forest toward one deterministically chosen
    root, giving each prefix component $A$ its induced root $r(A)$. Attach to
    each $v \in S$ a leaf-measurable \emph{decoration} $\delta_v$ from a set of
    size $\le 2^{B_{\mathrm{dec}}}$ ($B_{\mathrm{dec}} \ge 0$; e.g.,
    $B_{\mathrm{dec}} = O(J^2)$ for $O(J)$ marked intervals), and to each
    prefix component $A$ its list $\mathcal{H}(A)$ of merging edges in
    $\mathcal{R}$ with candidate-link dates and within-batch indices, forming
    the \emph{decorated rooted component}
    $\widehat{A} := \bigl(V_A,\, r(A),\, (\delta_x)_{x \in V_A},\, \mathcal{H}(A)\bigr)$,
    with $r(\widehat{A}) := r(A)$. Let $\widehat{\mathcal{R}}_{t-1}$ be the
    realized set of these just before observation $t$. Then:
    \begin{enumerate}
      \item For any retained nonmerging contact $\{u, v\}$ at observation $t$,
        the unique $\widehat{A} \in \widehat{\mathcal{R}}_{t-1}$ containing $v$
        also contains $u$, lies inside one reverse-cut block of $v$'s group
        (Lemma~\ref{lem:adv-reverse-cut}(2)), and with $\mathcal{F}_{t-1}$
        determines the $\mathcal{R}$-component of every $x \in V_A$ at any
        earlier $t' \le t$ (via edges of $\mathcal{H}(A)$ dated strictly before
        $t'$), without revealing the full contact graph or future associations.
      \item Summing over all observations $t$ (including interspersed extra
        observations, with no likelihood-ratio restriction), with $E_e$
        denoting selection of candidate-link occurrence $e$ into $\mathcal{G}$,
        \begin{equation}\label{eq:tp-stat-edge}
          \begin{aligned}
            \Exp\!\left[\sum_t \sum_{e = uv \in E(\mathcal{G}_{t-1})}
              \left(\phi\!\left(\frac{q_{E_e}(c_t)}{q_u(c_t)}\right)
                + \phi\!\left(\frac{q_{E_e}(c_t)}{q_v(c_t)}\right)\right)\right]
            &\le 2 H_{\mathrm{cand}}\,\Exp[m_1] + \bar m \\
            &= O(H_{\mathrm{cand}})\,\Exp[m_1 + m],
          \end{aligned}
        \end{equation}
        and
        \begin{equation}\label{eq:tp-stat-root}
          \begin{aligned}
            \Exp\!\left[\sum_t \sum_{\widehat{A} \in \widehat{\mathcal{R}}_{t-1}}
              \phi\!\left(\frac{q_{\widehat{A}}(c_t)}{q_{r(\widehat{A})}(c_t)}\right)\right]
            &\le \Exp\!\left[\sum_t \sum_{\widehat{A} \in \widehat{\mathcal{R}}_{t-1}}
              \mathrm{KL}\bigl(q_{\widehat{A}} \| q_{r(\widehat{A})}\bigr)\right] \\
            &\le \bigl(B_{\mathrm{dec}} \log 2 + H_{\mathrm{cand}} + 3\bigr)\,\bar m.
          \end{aligned}
        \end{equation}
        In particular, when $H_{\mathrm{cand}}, B_{\mathrm{dec}} = O(b)$ (e.g.,
        $B_{\mathrm{dec}} = O(J^2)$ and $b \ge J^2$), \eqref{eq:tp-stat-root}
        is $O(b)\,\bar m$, while in~\eqref{eq:tp-stat-edge} disjointness of the
        $\mathcal{G}_\gamma$ ensures each edge-energy
        charge~\eqref{eq:adv-edge-energy} is spent at most once per group per
        observation.
    \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).}
Fix an epoch $[s_e, s_e + W)$ and a reached enrollment of $v$. Once
$r_v \ge s_e + W + d_0$ settles after $Z_e(v)$ hits $K_e$, the permanent holder
links keep $v$ and every present or later holder $x$ of $v$ at rank
$\ge s_e + W$, ending opportunities in $[s_e, s_e + W)$ and keeping
$Z_e(v) \le K_e$ pathwise.

Count each distinct pair $(x, c)$ once when $x$ first offers in color $c$
inside $[s_e, s_e + W)$ on behalf of the enrolled $v$ (allowing $x = v$). At
every prefix (including before a current offer's answer), at most $P + Z_e(v)$
pairs are counted: each of the $P$ colors has at most one first holder after
enrollment, and once $x_1$ has offered in $c$, the first-crosser rule has
frozen the entering part, no intervening election adds an opportunity, and
receipts preserve the holder, so any later $x_2 \ne x_1$ offering in $c$ for
$v$ requires an intermediate actual issue $x' \to x_2$ for $v$ (possibly
$x' = v$), hence in $[s_e, s_e + W)$ (by nondecreasing holder ranks) and after
enrollment; each such issue increments $Z_e(v)$ and produces one pair $(x_2, c)$.

Stop at the first draw $\tau$ where $Z_e(v) = K_e$ or prior tests fail. Just
before $\tau$, $Z_e(v) \le K_e - 1$, so at most $P + K_e - 1$ distinct pairs
have offered through $\tau$ (pre-answer). Each pair contributes $\le 1/64$ to
the conditional issue-probability sum and distinct colors are disjoint answers,
so the predictable increment sum through $\tau$ is deterministically at most
$(P + K_e - 1)/64 \le (D' + K_e)/64 \le K_e / 32$ (as $P \le D' \le K_e$).
Lemma~\ref{lem:adv-moment}(2) at $\theta = 2$ yields conditional trigger
probability at most
\[
  \exp\!\left(\frac{K_e}{32}\right) 2^{-K_e}
  = 2^{-(1 - 1/(32\log 2)) K_e}
  \le 2^{-K_e / 2}
  \le 2^{-C_1 D' / 2}.
\]
With $t_e := s_e + W + d_0$, \eqref{eq:tp-dprime} gives
$t_e - l_e \le D' + W + d_0 \le 2D'$ and $D' \ge 10J$. Applying
Lemma~\ref{lem:tight-issuer-ranks}(1b) with $q_e = 2^{-C_1 D' / 2}$ bounds
$\Prb(Z_e^* > N_e\, 2^{-C_1 D' / 4})$ by $2^{-C_1 D' / 4}$ and pre-stop cost by
$4n\, 2^{2D' - C_1 D' / 4}$. Since $C_1 \ge 16 + 4 C_{\mathrm{tot}}$,
$D' \ge J$, and $X < 2^J$, summing over at most $X^{C_{\mathrm{tot}}}$ epochs
gives $o(1)$ failure probability and $o(n)$ cost (likewise for a partial epoch
or targets past a stage boundary). For~(1a), $r_x \ge s_e$ and
$r_x - r_v \le D_* \le D'$ give $r_v \ge l_e$ (since $v$ is admitted with
$r_v \ge s_{\mathrm{st}}$); for~(1b), $z$ enters with $r_z \ge s_e \ge l_e$,
and $Z_e(z)$ ignores clipping of $z$.

\paragraph{Part~(2).}
Summing Lemma~\ref{lem:adv-reverse-cut}(3)--(4) ($\varepsilon = 1/8$) over the
disjoint groups $G_\gamma$ (each adding $\le 1$ edge per observation) leaves
$\le m_1 / 8 + O(K_{\mathrm{cut}} m)$ unretained edges and $\le m$ retained
merging edges, with every component of $\mathcal{R}$ inside one group.

For~(2a), at each epoch-word draw $t$ and subset $C \subseteq \mathcal{U}$ with
$|C| \ge r$, let $A_t(C)$ be the set of earlier epoch words drawn at registered
input slots (at a different actor) for members of $C$ in the same epoch if the
drawing actor is a registered input for some member of $C$, and
$A_t(C) := \varnothing$ otherwise (and at all other observations). Then
$A_t(C)$ depends only on $\mathcal{F}_{t-1}$ and $C$, obeys
$|A_t(C)| \le K_{\mathrm{slot}}$, and is nonempty only when $C$ meets the
active tested set (which each ordinal enters $\le D_{\mathrm{act}}$ times per
path). Lemma~\ref{lem:adv-comp-info}(2) (\eqref{eq:adv-comp-info-word}) gives
\eqref{eq:tp-paid-slots}. When $D_{\mathrm{act}}, K_{\mathrm{slot}} = X^{O(1)}$
and $R_{\mathrm{word}} = \Omega(V)$ with $V \gg J$, the last term in
parentheses is $o(1)$ and is absorbed into $20 H_{\mathrm{cand}} = O(D_* + J)$.

For~(2b), since $|C_u(t)|$ is nondecreasing and bounded by $s_{\max}$,
$h_u(t) \in \{0, \ldots, \lfloor \log_2 s_{\max} \rfloor\}$ makes at most
$\lfloor \log_2 s_{\max} \rfloor$ jumps. Every exceptional opportunity at
$t_{\mathrm{opp}}$ with input draw $t_{\mathrm{in}} < t_{\mathrm{opp}}$ spans
some jump of $h_u$ caused by a merging edge after an observation
$t_* \in [t_{\mathrm{in}}, t_{\mathrm{opp}})$. At the completed state $\tau_*$ finishing $t_*$'s update (depending only on
$t_*$, after $t_{\mathrm{in}}$, and at or before the pre-draw state of
$t_{\mathrm{opp}}$), the holder $x$ of $u$ obeys
$s_e - D_* \le r_x(\tau_*) < s_e + W$ and $|r_u(\tau_*) - r_x(\tau_*)| \le D_*$,
so
\[
  r_u(\tau_*) - W - D_* < s_e \le r_u(\tau_*) + 2D_*.
\]
This interval of length $W + 3D_*$ holds at most $2 + \lfloor 3D_* / W \rfloor$
aligned epoch starts. Summing over the $\le \lfloor \log_2 s_{\max} \rfloor$
jumps proves~(2b).

\paragraph{Part~(3).}
Part~(3a) follows from Lemma~\ref{lem:adv-reverse-cut}(2) (each component of
$\mathcal{R}_{t-1}$ lies in one reverse-cut block) and the definition of
$\mathcal{H}(A)$ (the $\mathcal{R}$-component of $x \in V_A$ at $t' \le t$ is
its component in the forest of edges in $\mathcal{H}(A)$ dated strictly before
$t'$, since $\mathcal{H}(A)$ records all merging edges touching $V_A$ before
$t$).

Bound~\eqref{eq:tp-stat-edge} follows from Lemma~\ref{lem:adv-edge-info} applied
to $\mathcal{G}$ on $S$ with $w_v \equiv 1$,
$L_{\max} = \mathrm{e}^{H_{\mathrm{cand}}}$, and $\alpha = H_{\mathrm{cand}}$
(which permits multiple candidate links per step $t$, one per group, and all
observations without likelihood-ratio restrictions). Bound~\eqref{eq:tp-stat-root}
follows from the decorated form of Lemma~\ref{lem:adv-rooted-comp} applied to
$\mathcal{R}$ on $S$ with $w_v \equiv 1$ ($\Phi_0 = 0$, $\Exp[w(S)] = \bar m$),
decoration parameter $B_{\mathrm{dec}}$, merger-history label $\mathcal{H}(A)$
(updated at each candidate link $e = \{u, v\}$ to
$\mathcal{H}(A) \cup \mathcal{H}(B) \cup \{e\}$ with its $\mathcal{F}_t$-known
date and within-batch index), $L_{\max} = \mathrm{e}^{H_{\mathrm{cand}}}$, and
$\alpha = H_{\mathrm{cand}}$, giving
$(B_{\mathrm{dec}} \log 2 + H_{\mathrm{cand}} + 2 + \mathrm{e}^{-\alpha} L_{\max})\,\bar m
= (B_{\mathrm{dec}} \log 2 + H_{\mathrm{cand}} + 3)\,\bar m$.
\end{proof}

\subsection{Single-observation local likelihood tail}\label{subsec:tp-local-lik}

Let $\mathcal{L}$ be a finite label set with nonnegative masses
$(p_i)_{i \in \mathcal{L}}$ and reals $(u_i)_{i \in \mathcal{L}}$ (in
applications, posterior masses and $u_i = q_i(c)$ for a fixed answer $c$). For
$S \subseteq \mathcal{L}$, set $p(S) := \sum_{i \in S} p_i$, and
$u_S := p(S)^{-1} \sum_{i \in S} p_i u_i$ when $p(S) > 0$. For $x, y \ge 0$,
define the Poisson divergence
\begin{equation}\label{eq:tp-div}
  d(x, y) := x \log\frac{x}{y} - x + y,
\end{equation}
with $d(0, y) := y$, $d(x, 0) := +\infty$ ($x > 0$), and $0 \cdot (+\infty) := 0$.
Then $d \ge 0$, $d(x, y) = x\,\phi(x/y)$ for $x, y > 0$, and $d(\cdot, y)$ is
convex on $[0, \infty)$ for every $y \ge 0$. By Jensen's inequality, for every
$S \subseteq \mathcal{L}$ with $p(S) > 0$ and every $y \ge 0$ (including when
$u_i = 0$ on all positive-mass $i \in S$),
\begin{equation}\label{eq:tp-div-jensen}
  \sum_{i \in S} p_i\, d(u_i, y) \ge p(S)\, d(u_S, y).
\end{equation}

Fix $C \subseteq \mathcal{L}$ with $p(C) > 0$, neighborhoods
$N_i \subseteq \mathcal{L}$ with $C \subseteq N_i$ ($i \in C$), and
$U \subseteq \mathcal{L}$ with $\bigcup_{i \in C} N_i \subseteq U$ (no metric
or symmetry needed; $p(U) \ge p(N_i) \ge p(C) > 0$). Set
\[
  D_1 := \sum_{i \in C} p_i\, d(u_i, u_{N_i}), \qquad
  D_U := \sum_{i \in U} p_i\, d(u_i, u_U).
\]

\begin{lemma}[Single-observation local likelihood tail]\label{lem:tight-local-lik}
In the setting above, suppose $u_C \le b$ and $u_U \le b$ for some $b > 0$.
Then for every $M \ge 8$,
\begin{equation}\label{eq:tp-local-lik}
  \sum_{\substack{i \in C \\ u_i \ge M^3 b}} p_i u_i
  \le \frac{2 D_1}{\log M} + \frac{D_U}{M^2 \log M}.
\end{equation}
\end{lemma}

\begin{proof}
Set $C_{\mathrm{hi}} := \{i \in C : p_i > 0,\; u_i \ge M^3 b\}$. Since
$\log M \ge \log 8 > 2$ ($8 > \mathrm{e}^2$), we have
$\log M - 1 > \frac{1}{2}\log M$ and $2\log M - 1 > \log M$.

Suppose first that $u_{N_{i_0}} \ge M^2 b$ for some $i_0 \in C_{\mathrm{hi}}$.
Since $i_0 \in C \subseteq N_{i_0} \subseteq U$ and $p_{i_0} u_{i_0} > 0$, we
have $p(N_{i_0}) \ge p(C) > 0$ and $0 < u_U \le b$, so
$u_{N_{i_0}} / u_U \ge M^2$. By $d \ge 0$ and~\eqref{eq:tp-div-jensen} on
$S = N_{i_0}$ with $y = u_U$,
\[
  D_U
  \ge p(N_{i_0})\, d(u_{N_{i_0}}, u_U)
  \ge p(C)\, u_{N_{i_0}}(2\log M - 1)
  \ge M^2 b \log M \cdot p(C).
\]
Since $\sum_{i \in C_{\mathrm{hi}}} p_i u_i \le u_C\, p(C) \le b\, p(C)$ and
$D_1 \ge 0$, this gives $\sum_{i \in C_{\mathrm{hi}}} p_i u_i \le D_U / (M^2 \log M)$,
proving~\eqref{eq:tp-local-lik}.

Otherwise, every $i \in C_{\mathrm{hi}}$ obeys $0 < u_{N_i} < M^2 b$ (positive
as $i \in N_i$ and $p_i u_i > 0$), so $u_i / u_{N_i} > M$ and
$p_i\, d(u_i, u_{N_i}) \ge p_i u_i (\log M - 1) \ge \frac{1}{2}(\log M)\, p_i u_i$.
Summing over $C_{\mathrm{hi}}$ and using $d \ge 0$, $D_U \ge 0$ yields
$\sum_{i \in C_{\mathrm{hi}}} p_i u_i \le 2 D_1 / \log M$.
\end{proof}

\subsection{Two-stage deterministic capped-epoch veto}\label{subsec:tp-capped-veto}

Partition a stream's finite set of color indices into a family $\mathcal{B}$ of
$K \ge 1$ bins, common to all sites through a stage. Fix $0 < \theta < 1/16$
(possibly depending on $X$) with $K \theta^2 \gg J$, and assume $K$ and the
number $m_{\mathrm{mask}}$ of epoch masks $\{A_j\}$ satisfy
$K, m_{\mathrm{mask}} \le X^{C_{\mathrm{poly}}}$ for a fixed $C_{\mathrm{poly}}$.
Independently over all $A_j$ and $b \in \mathcal{B}$, place $b$ in $A_j$ with
probability $\theta$, identifying $A_j$ with the union of its bins.

At a site, consider the online batch protocol with fixed $C \ge 1$,
$0 < \eta \le 1/4$, and capacity ceiling $L > 0$ satisfying $\theta L \ge 1$
($L$ is an upper bound on record size). Start with $S = \varnothing$ and an
initial target-mask index set $\mathcal{I}$. Across each batch, the batch-start
$(S, \mathcal{I})$ stays fixed over arbitrarily many proposals, each with a
nonempty \emph{raw domain} $D$ of colors (possibly depending on earlier
answers) satisfying
\begin{equation}\label{eq:tp-veto-dom}
  |D \cap b| \le \frac{C}{\theta K}\, |D|
    \quad (\forall\, b \in \mathcal{B}),
  \qquad
  |D \cap A_j| \le C \theta\, |D|
    \quad (\forall\, j \in \mathcal{I}).
\end{equation}
The veto depends only on the masks and the fixed batch-start $(S, \mathcal{I})$,
without knowing which answers will enter the record. At batch end, form $S'$ by
deleting any subset of $S$ and adding any subset of colors permitted on at
least one personal use (receipt or issue) of the site in that batch, and
replace $\mathcal{I}$ by any $\mathcal{I}' \subseteq \mathcal{I}$, subject to
\begin{equation}\label{eq:tp-veto-upd}
  |S'| \le L, \qquad
  |S' \setminus S| \le \theta L, \qquad
  |(S' \setminus S) \cap b| \le \frac{L}{\theta K}
    \quad (\forall\, b \in \mathcal{B}).
\end{equation}
We also allow an extra hypothetical last update obeying~\eqref{eq:tp-veto-upd}
at any unfinished batch.

\begin{lemma}[Two-stage deterministic capped-epoch veto]\label{lem:tight-capped-veto}
In the model above (for sufficiently large $X$ depending on $C$, $\eta$, and
$C_{\mathrm{poly}}$), with probability $1 - X^{-\omega(1)} = 1 - o(1)$ over the
masks $\{A_j\}$, the following hold simultaneously:
\begin{enumerate}
  \item \emph{(Simultaneous overlap bound.)} A deterministic test (using only
    the masks and batch-start $(S, \mathcal{I})$) excludes at most $\eta |D|$
    colors per proposal such that, for every site, every history of permitted
    answers obeying~\eqref{eq:tp-veto-dom}--\eqref{eq:tp-veto-upd}, and every
    record state $S$ (including each post-update $(S', \mathcal{I})$ before
    dropping targets and any hypothetical last update), every $j \in \mathcal{I}$
    satisfies
    \begin{equation}\label{eq:tp-veto-bound}
      |S \cap A_j| \le C_*(C, \eta)\, \theta L \log(2 / \theta),
    \end{equation}
    with $C_*(C, \eta)$ depending only on $C$ and $\eta$ (independent of
    $\theta, L, K, X$, and all batch and domain counts). (In particular, a
    target may be kept through the final posting before its epoch and dropped
    before the first use in that epoch.)
  \item \emph{(Raw domains from balanced bins.)} Every $A_i$ contains between
    $\theta K / 2$ and $2 \theta K$ bins, and every distinct pair $A_i, A_j$
    shares at most $2 \theta^2 K$ bins. Hence, if $D \subseteq A_i$ obeys
    $c P' / K \le |D \cap b| \le C' P' / K$ for every $b \subseteq A_i$ (for
    some $P' > 0$ and fixed $0 < c \le C'$), then $|D| \ge c \theta P' / 2$ and
    $|D \cap A_j| \le 2 C' \theta^2 P'$ for all $j \ne i$, so $D$ is nonempty
    and obeys~\eqref{eq:tp-veto-dom} for all $j \in \mathcal{I} \setminus \{i\}$
    with $C := 4 C' / c$, independent of $\theta$ (in particular, for an
    equitable $K$-bin partition of a palette before subtracting other vetoes).
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Static mask event.}
Set $M := 1 + \lceil 4C / \eta \rceil \ge 17$,
\[
  u := \left\lceil \frac{\theta K}{M} \right\rceil, \qquad
  k := \left\lceil \frac{4 \log(\mathrm{e} M / \theta)}{\theta} \right\rceil.
\]
Since $K \theta^2 \gg J$ and $0 < \theta < 1/16$, for large $X$ we have
$1 \le \theta K / M \le u \le 2\theta K / M$ and $u \le K$. Let
$\mathcal{E}_{\mathrm{stat}}$ be the event that for every
$(w_b)_{b \in \mathcal{B}}$ with $0 \le w_b \le M / (\theta K)$ and
$\sum_b w_b \le 1$, strictly fewer than $k$ masks $A_j$ satisfy
$\sum_{b \in A_j} w_b \ge 8\theta$. If $m_{\mathrm{mask}} < k$,
$\mathcal{E}_{\mathrm{stat}}$ holds surely. Otherwise, if it fails for $(w_b)$
and a $k$-set $I_0$, write $m(b) := |\{j \in I_0 : b \in A_j\}|$ and pick a
$u$-set $B_0 \subseteq \mathcal{B}$ of largest multiplicities, with
$m_* := \min_{b \in B_0} m(b)$. Since $0 \le w_b \le M/(\theta K)$,
$\sum_b w_b \le 1$, and $u \ge \theta K / M$,
\begin{align*}
  8\theta k
  &\le \sum_{b \in \mathcal{B}} w_b\, m(b)
   = \sum_{b \in B_0} w_b\bigl(m(b) - m_*\bigr)
     + m_* \sum_{b \in \mathcal{B}} w_b
     + \sum_{b \notin B_0} w_b\bigl(m(b) - m_*\bigr) \\
  &\le \frac{M}{\theta K} \sum_{b \in B_0} \bigl(m(b) - m_*\bigr)
     + \frac{M}{\theta K}\, u m_*
   = \frac{M}{\theta K} \sum_{b \in B_0} m(b).
\end{align*}
As $u \le 2\theta K / M$, we get $\sum_{b \in B_0} m(b) \ge 4\theta k u$. For
fixed $I_0, B_0$, $\sum_{b \in B_0} m(b) \sim \mathrm{Bin}(ku, \theta)$, so
Lemma~\ref{lem:adv-moment}(2) at base $4$ bounds this event's probability by
$\exp(3\theta k u)\, 4^{-4\theta k u} \le \exp(-\theta k u)$. Since
$\binom{K}{u} \le (\mathrm{e} M / \theta)^u \le \exp(\theta k u / 4)$,
$\binom{m_{\mathrm{mask}}}{k} \le X^{C_{\mathrm{poly}} k} \le \exp(C_{\mathrm{poly}} k J)$,
and $\theta u \ge K \theta^2 / M \gg J$ (so $C_{\mathrm{poly}} k J \le \theta k u / 4$
for large $X$), a union bound gives
$\Prb(\neg \mathcal{E}_{\mathrm{stat}}) \le \exp(-\frac{1}{2}\theta k u) = X^{-\omega(1)}$
(counting only sets of $u$ bins, regardless of colors inside them).

Each mask has $\mathrm{Bin}(K, \theta)$ bins and each distinct pair shares
$\mathrm{Bin}(K, \theta^2)$ bins. Multiplicative Chernoff bounds give failure
probabilities at most $\exp(-\theta K / 8) + \exp(-\theta K / 3)$ per mask and
$\exp(-\theta^2 K / 3)$ per pair; union-bounding over at most
$X^{C_{\mathrm{poly}}}$ masks and $X^{2 C_{\mathrm{poly}}}$ pairs yields total
failure probability $X^{-\omega(1)}$ since $K \theta^2 \gg J$. Fix a mask
outcome satisfying both $\mathcal{E}_{\mathrm{stat}}$ and these bounds. For
$D \subseteq A_i$ with $c P' / K \le |D \cap b| \le C' P' / K$ on all
$b \subseteq A_i$, we get $|D| \ge (\theta K / 2)(c P' / K) = c \theta P' / 2 > 0$,
$|D \cap b| \le C' P' / K \le (2 C' / c)\, |D| / (\theta K)$ for all
$b \in \mathcal{B}$, and
$|D \cap A_j| \le (2\theta^2 K)(C' P' / K) = 2 C' \theta^2 P' \le (4 C' / c)\,\theta |D|$
for all $j \ne i$, proving~(2).

\paragraph{Two-stage veto rule for part~(1).}
Set
\[
  h := \lceil 8\theta L \rceil, \qquad
  D_0 := \left\lceil \frac{16 C \theta L}{\eta} + 2\theta L + 1 \right\rceil,
  \qquad
  \lambda := 1 + \frac{1}{D_0},
\]
and define $f(d) := 0$ for integers $d < h$ and $f(d) := \lambda^{d - h}$ for
$d \ge h$. Given batch-start $(S, \mathcal{I})$, put $d_j := |S \cap A_j|$ and
$W := \sum_{j \in \mathcal{I}} f(d_j)$. On each proposal with raw domain $D$:
\begin{enumerate}
  \item \emph{Bin cap:} exclude every color in any $b \in \mathcal{B}$ with
    $|S \cap b| \ge (M - 1) L / (\theta K)$.
  \item \emph{Exponential mask veto:} also exclude every $x \in D$ satisfying
    \begin{equation}\label{eq:tp-veto-exp}
      \sum_{j \in \mathcal{I}:\, x \in A_j} f(d_j) > \frac{2 C \theta W}{\eta}
    \end{equation}
    (none when $W = 0$).
\end{enumerate}

\paragraph{Deletion fraction and heavy-target count.}
Since $|S| \le L$ by~\eqref{eq:tp-veto-upd}, at most $\theta K / (M - 1)$ bins
fail the bin cap, excluding at most
$(\theta K / (M - 1))(C / (\theta K)) |D| \le \eta |D| / 4$ colors
by~\eqref{eq:tp-veto-dom} and $M - 1 \ge 4C / \eta$. When $W > 0$, \eqref{eq:tp-veto-dom} gives
\[
  \sum_{x \in D} \sum_{j \in \mathcal{I}:\, x \in A_j} f(d_j)
  = \sum_{j \in \mathcal{I}} f(d_j)\, |D \cap A_j|
  \le C \theta W |D|,
\]
so fewer than $\eta |D| / 2$ colors obey~\eqref{eq:tp-veto-exp}; together, at
most $\frac{3}{4}\eta |D| \le \eta |D|$ colors are excluded.

By induction on batches, every record state $S'$ (including a hypothetical last
update) satisfies
\begin{equation}\label{eq:tp-bin-load}
  |S' \cap b| \le \frac{M L}{\theta K}
  \qquad (\forall\, b \in \mathcal{B}),
\end{equation}
since a capped bin adds no color while an uncapped bin starts below
$(M - 1) L / (\theta K)$ and adds at most $L / (\theta K)$
by~\eqref{eq:tp-veto-upd}. Applying $\mathcal{E}_{\mathrm{stat}}$ to
$w_b := |S' \cap b| / L$ shows that fewer than $k$ masks have
$|S' \cap A_j| \ge 8\theta L$, i.e., fewer than $k$ satisfy
$f(|S' \cap A_j|) > 0$.

\paragraph{Delayed-update bound.}
Fix any batch prefix (possibly ending with a hypothetical last update), and let
$(S_*, \mathcal{I}_*)$ maximize $W_* := \sum_{j \in \mathcal{I}} f(|S \cap A_j|)$
over all states in the prefix, including every post-update $(S', \mathcal{I})$
before dropping targets and any hypothetical last update. Put
$d_i^* := |S_* \cap A_i|$ for $i \in \mathcal{I}_*$.

For each $x \in S_*$, let $\beta(x)$ be the batch of $x$'s last addition (so
$x$ stayed in the record uninterruptedly thereafter through $S_*$), with
batch-start state $(S_{\beta(x)}, \mathcal{I}_{\beta(x)})$ and weight sum
$W_{\beta(x)}$. Since $x$ was permitted on a personal use in batch $\beta(x)$,
it avoided~\eqref{eq:tp-veto-exp}, and since targets only shrink,
$\mathcal{I}_* \subseteq \mathcal{I}_{\beta(x)}$. Summing over $x \in S_*$ with
$|S_*| \le L$ and $W_{\beta(x)} \le W_*$ yields
\[
  \frac{2 C \theta L}{\eta}\, W_*
  \ge \sum_{x \in S_*} \sum_{i \in \mathcal{I}_*:\, x \in A_i}
        f\bigl(|S_{\beta(x)} \cap A_i|\bigr)
  = \sum_{i \in \mathcal{I}_*} \sum_{x \in S_* \cap A_i}
        f\bigl(|S_{\beta(x)} \cap A_i|\bigr).
\]
Set $e_0 := \lfloor \theta L \rfloor$ and list $S_*$ in nondecreasing order of
$\beta(x)$ (arbitrary tie-breaking). For $i \in \mathcal{I}_*$ and
$0 \le r \le d_i^* - 1$, let $x_r$ be the $(r+1)$-st element of $S_* \cap A_i$
in this order. Every $x_q$ ($q < r$) with $\beta(x_q) < \beta(x_r)$ lies in
$S_{\beta(x_r)} \cap A_i$ by uninterrupted retention, while at most $e_0$
elements of $S_*$ were newly added in batch $\beta(x_r)$
by~\eqref{eq:tp-veto-upd}; thus $|S_{\beta(x_r)} \cap A_i| \ge r - e_0$. Since
$f$ is nondecreasing,
\[
  \sum_{r=0}^{d_i^* - 1} f(r - e_0)
  = D_0\bigl(\lambda^{\max\{0,\, d_i^* - e_0 - h\}} - 1\bigr)
  \ge D_0\bigl(\lambda^{-e_0} f(d_i^*) - \ind_{\{d_i^* \ge h\}}\bigr)
\]
(equality for $d_i^* < h$ and $d_i^* > h + e_0$, and
$\lambda^{d_i^* - h - e_0} - 1 \le 0$ for $h \le d_i^* \le h + e_0$). Summing
over $i \in \mathcal{I}_*$ and using $|\{i \in \mathcal{I}_* : d_i^* \ge h\}| < k$
(by~\eqref{eq:tp-bin-load} and $\mathcal{E}_{\mathrm{stat}}$) gives
\begin{equation}\label{eq:tp-veto-wstar}
  \frac{2 C \theta L}{\eta}\, W_*
  \ge \sum_{i \in \mathcal{I}_*} \sum_{r=0}^{d_i^* - 1} f(r - e_0)
  \ge D_0\bigl(\lambda^{-e_0} W_* - k\bigr).
\end{equation}

Since $D_0 \ge 16 C \theta L / \eta$ and $D_0 \ge 2\theta L \ge 2 e_0$, we have
$2 C \theta L / \eta \le D_0 / 8$ and
$\lambda^{-e_0} = (1 + 1/D_0)^{-e_0} \ge \mathrm{e}^{-e_0 / D_0} \ge \mathrm{e}^{-1/2} > 1/2$,
so~\eqref{eq:tp-veto-wstar} gives $\frac{3}{8} W_* \le k$, hence $W_* \le 4k$.
As $\log \lambda \ge 1 / (2 D_0)$ ($D_0 \ge 1$), every state $(S, \mathcal{I})$
in the prefix and $j \in \mathcal{I}$ satisfy $\lambda^{|S \cap A_j| - h} \le 4k$
when $|S \cap A_j| \ge h$, whence $|S \cap A_j| \le h + 2 D_0 \log(4k)$. With
$\theta L \ge 1$ and $0 < \theta < 1/16$ ($\log(2/\theta) > 3$), we have
$h \le 9\theta L$, $D_0 \le (16 C / \eta + 4)\theta L$, and
$\log(4k) = O_{C,\eta}\bigl(\log(2/\theta)\bigr)$ (since
$k = O_{C,\eta}\bigl(\theta^{-1}\log(2/\theta)\bigr)$),
giving~\eqref{eq:tp-veto-bound}.
\end{proof}

\section{Weighted-epoch main streams}\label{sec:adv-weighted-epochs}

Across the middle and outer rank-gap scales, we merge adjacent dyadic scales
into wide groups $[g, g')$, running one weighted-epoch main stream per group on
a shared physical rank clock. Copies are weighted by pre-insertion rank gap in
units of $g$; short labels of at most $2 R_{\mathrm{word}}$ bits split
equal-label pairs (routed into the binary main stream) from unequal-label pairs
(handed off externally); and two disjoint parity pools are reused across
$u = 2T$ epochs per aligned stage via midpoint first-crosser elections. This
section gives the unified analysis at effective header scale
$Z_{\mathrm{eff}} = \log_2 g$ over the range~\eqref{eq:we-group-range}.

\subsection{Unified parameters, scale margins, and stage architecture}
\label{subsec:adv-we-params}

Adopting the Part~IV standing conventions and Section~\ref{subsec:adv-moment},
set $g_{\mathrm{bot}} = \Pow(a J^{10^8})$, $\beta = 0.25004$, and
$Z_{\mathrm{eff}} := \log_2 g$. A \emph{wide group} $(g, g')$ consists of
powers of two $g, g'$ and an integer $a \ge 2$ obeying
\begin{equation}\label{eq:we-group-range}
  g_{\mathrm{bot}} \le g < g'
  \le \min\bigl(2 X^{\beta},\; 2^{\lfloor 0.00001 \log_2 g \rfloor} g\bigr),
  \qquad
  2 \le a \le g^{0.0001}.
\end{equation}
Setting $\delta_* := 0.00003$, \eqref{eq:we-group-range} yields
$a \le 2 X^{0.0001\beta} \le X^{\delta_*}$ and
\begin{equation}\label{eq:we-basic-small}
  J \le (g/a)^{10^{-8}} \le g^{10^{-8}},\quad
  2 \le a \le g^{0.0001} \le X^{\delta_*},\quad
  10^8 \log_2 J \le Z_{\mathrm{eff}} = \log_2 g \le J = X^{o(1)},
\end{equation}
so every auxiliary size is at most $X^2$ and $\log_2 g = \Omega(Y) \to \infty$.

\paragraph{Group parameters.}
Using positive constants $C_L, C_\delta, C_P, C', c_R, c_0$ fixed in the
acyclic hierarchy of Theorem~\ref{thm:adv-weighted-group}, set
\begin{equation}\label{eq:we-params}
\begin{aligned}
  G &= 200 g', &
  r &= \frac{G}{g} \le 200 g^{0.00001}, &
  U_{\mathrm{ep}} &= \Pow\!\left(\sqrt{\frac{X}{a Z_{\mathrm{eff}}}}\right), \\
  T &= \Pow(g^{0.001}), &
  u &= 2T, &
  W &= U_{\mathrm{ep}} g, \\
  w &= u W, &
  l &= 100 J, &
  L &= \left\lceil \frac{C_L g T}{Z_{\mathrm{eff}}} \right\rceil, \\
  \delta &= \lceil C_\delta L \rceil, &
  P_{\mathrm{grp}} &= \lceil C_P a U_{\mathrm{ep}} \rceil, &
  P' &= \lceil C' P_{\mathrm{grp}} \rceil, \\
  m_{\mathrm{cell}} &= 2^{\lfloor 0.97 \log_2 g \rfloor}, &
  H_1 &= \frac{U_{\mathrm{ep}}}{m_{\mathrm{cell}}}, &
  N_0 &= \Pow(g^{0.12}), \\
  \pi &= 2^{\lfloor -0.009 \log_2 g \rfloor}, &
  R_{\mathrm{word}} &= \lfloor c_R a U_{\mathrm{ep}} g^{-0.01} \rfloor, &
  \bar H &= u(H_1 + 1),
\end{aligned}
\end{equation}
and $p_0 = \lfloor c_0 \pi P_{\mathrm{grp}} / m_{\mathrm{cell}} \rfloor$.
Here $U_{\mathrm{ep}}, m_{\mathrm{cell}}, H_1, N_0, T, u$ are powers of two
with $N_0 < H_1$. Each \emph{epoch} spans $U_{\mathrm{ep}}$ cells of width $g$
($H_1$ bottom positions of $m_{\mathrm{cell}}$ cells); tested binary depths are
powers of two $N \in \{N_0, 2N_0, \ldots, H_1\}$ with position width $m_N g$,
$m_N = U_{\mathrm{ep}} / N \ge m_{\mathrm{cell}}$. Copies routed to $[g, g')$
have ambient physical degree $\le 2^G$ (by Lemma~\ref{lem:adv-clock}(5a) when
$r_{\max} \le 4X$, or the outer ceiling $2^{100 g'}$ if a top group absorbs
larger gaps). Each copy $e$ of pre-insertion gap $z_e \ge g$ gets weight
$j_e = \min(r, \lfloor z_e / g \rfloor) \in \{1, \ldots, r\}$ and weighted
length $g j_e \le G$.

\begin{table}[ht]
\centering
\caption{Exponent and asymptotic margins for a wide group $(g, g')$ at
$Z_{\mathrm{eff}} = \log_2 g$ across $g_{\mathrm{bot}} \le g \le 2 X^{\beta}$
($\beta = 0.25004$) and $2 \le a \le g^{0.0001}$ ($\alpha := \log_X a \le \delta_* = 0.00003$).
Top half: base-$X$ exponents up to $\pm o(1)$ (from $J, Z_{\mathrm{eff}} = X^{o(1)}$)
evaluated at the worst case $g = 2 X^\beta$. Bottom half: uniform $g$-scale
margins across $[g_{\mathrm{bot}}, 2 X^{\beta}]$.}\label{tab:adv-we-margins}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l l c l@{}}
\toprule
Quantity & Exponent / bound & Worst case ($\beta = 0.25004$) & Role \\
\midrule
$H_1 = U_{\mathrm{ep}} / m_{\mathrm{cell}}$ & $\ge 0.5 - 0.97\beta - 0.5\alpha$ & $> 0.2574$ & Bottom positions ($> N_0$) \\
$p_0 \asymp \pi P_{\mathrm{grp}} / m_{\mathrm{cell}}$ & $\ge 0.5 - 0.979\beta + 0.5\alpha$ & $\ge 0.25521084$ & Narrow menu \& piece size \\
$\pi^2 P_{\mathrm{grp}} / m_{\mathrm{cell}}$ & $\ge 0.5 - 0.988\beta + 0.5\alpha$ & $\ge 0.25296048$ & Visit-mask overlap ($\gg J$) \\
$p_0^2 / P'$ & $\ge 0.5 - 1.958\beta + 0.5\alpha$ & $\ge 0.01042168$ & Cross-stage perm.\ ($\gg J$) \\
$P_{\mathrm{grp}} / (J L m_{\mathrm{cell}})$ & $\ge 0.5 - 1.971\beta + 0.5\alpha$ & $\ge 0.00717116$ & Perm.\ bars ($J Y L = o(a H_1)$) \\
$p_0 / L$ & $\ge 0.5 - 1.980\beta + 0.5\alpha$ & $\ge 0.00492080$ & Veto/misses ($\delta J = o(p_0)$) \\
$R_{\mathrm{word}} / (m_{\mathrm{cell}} J)$ & $\ge 0.5 - 0.980\beta + 0.5\alpha$ & $\ge 0.25496080$ & Label starts ($m_{\mathrm{cell}} J = o(R_{\mathrm{word}})$) \\
$w = u U_{\mathrm{ep}} g$ & $\le 0.5 + 1.001\beta - 0.5\alpha$ & $\le 0.75029004$ & Stage width ($J \ll w \ll X$) \\
\midrule
Ratio & Uniform bound & Asymptotic margin & Role \\
\midrule
$G \bar H / (U_{\mathrm{ep}} g)$ & $O(r u / m_{\mathrm{cell}})$ & $O(g^{-0.96899}) = o(1)$ & Inactive epoch gap \\
$G \bar H / R_{\mathrm{word}}$ & $O(r T g^{1.01} / (a m_{\mathrm{cell}}))$ & $O(g^{0.04101}/a)$ & Two-anchor $k_h$, $f \le g^{0.0835}$ \\
$r G \bar H / (m_{\mathrm{cell}} R_{\mathrm{word}})$ & $O(r^2 T g^{1.01} / (a m_{\mathrm{cell}}^2))$ & $O(g^{-0.92898}) = o(1)$ & Nearby-anchor log-degree \\
$r q_0 (g/a)^{1/4} / m_{\mathrm{cell}}$ & $O(r J g^{0.25} / m_{\mathrm{cell}})$ & $O(g^{-0.71998}) = o(1)$ & Shifted partition gap \\
$G J^3 / (g T)$ & $O(r J^3 / T)$ & $O(g^{-0.00098}) = o(1)$ & Cap $\log M_F$ \& queue lag \\
$a u m_{\mathrm{cell}} M / (\pi L)$ & $O(Z_{\mathrm{eff}} a m_{\mathrm{cell}} M / (\pi g))$ & $O((\log_2 g) g^{-0.0159}) = o(1)$ & Star filter \& hit ($M = g^{0.005}$) \\
$u^2 J^3 (t_g + a) / L$ & $O(J^3 g^{-0.003} + Z_{\mathrm{eff}} J^3 g^{-0.9989})$ & $O(g^{-0.00299}) = o(1)$ & Case~1 small-set cost \\
$J^2 (t_d + Y G) / L$ & $O(Z_{\mathrm{eff}} J^{-8} + Z_{\mathrm{eff}} Y r J^2 / T)$ & $O(J^{-7} + g^{-0.00098}) = o(1)$ & Case~2 small-set cost \\
$(g T / \log_2 g) / L$ & $O(1 / C_L)$ & $\le 1 / C_L$ & Large-set hit price/mark \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Verification of Table~\ref{tab:adv-we-margins}.}
With $\alpha := \log_X a \in [0, \delta_*]$ and $J, Z_{\mathrm{eff}} = X^{o(1)}$,
$U_{\mathrm{ep}} = X^{0.5 - 0.5\alpha - o(1)}$ and
$P_{\mathrm{grp}} = X^{0.5 + 0.5\alpha - o(1)}$ (all Part~II subroutines allow
$a \le X^{O(1)}$). Evaluating~\eqref{eq:we-params} at $g \le 2 X^\beta$ (with
$0.5\delta_* = 0.000015$ and $N_0 \le 2 X^{0.12\beta} = 2 X^{0.0300048}$) gives
the top half of Table~\ref{tab:adv-we-margins}; also
$\lceil a X^{0.002} \rceil = O(X^{0.00203})$ and $64 a r = O(g^{0.00011})$ are
$o(p_0)$, and $u a H_1 / (\pi P_{\mathrm{grp}} / J) = O(J g^{-0.96}) = o(1)$.
In the bottom half, $U_{\mathrm{ep}}$ cancels in $G\bar H/(U_{\mathrm{ep}} g)$
and $G\bar H/R_{\mathrm{word}}$, and $r \le 200 g^{0.00001}$
with~\eqref{eq:we-basic-small} gives every $g$-scale margin down to
$g_{\mathrm{bot}}$, as well as $f = O(a + g^{0.08202}/a) \le g^{0.0835}$,
$J B_{\mathrm{inv}}/L = O(Z_{\mathrm{eff}} r J^2/T) = o(1)$,
$(G/Z_{\mathrm{eff}})/L = O(r/T) = o(1)$, and $a u J^2 / L = o(1)$. Since
$U_{\mathrm{ep}}^2 \ge X/(a Z_{\mathrm{eff}})$ and
$a Z_{\mathrm{eff}} N_0/g = O(a (\log_2 g) g^{-0.88}) = o(1)$,
\begin{equation}\label{eq:we-stage-sums}
  \frac{X}{w}\, L
  = O\!\left(\frac{C_L X}{U_{\mathrm{ep}} Z_{\mathrm{eff}}}\right)
  = O(C_L a U_{\mathrm{ep}}),
  \qquad
  a\!\left(1 + \frac{X N_0}{U_{\mathrm{ep}} g} + \frac{X}{w}\right)
  = O(a U_{\mathrm{ep}}).
\end{equation}
Also $R_{\mathrm{word}}/(\pi P_{\mathrm{grp}}/J) = O(J g^{-0.001}) = o(1)$,
$J g T / R_{\mathrm{word}} = O(J g^{1.011}/(a U_{\mathrm{ep}})) \le X^{1.011\beta-0.5+o(1)} = o(1)$,
$G \bar H = o(U_{\mathrm{ep}} g) = o(X)$, and
$k_h R_{\mathrm{word}} = O(G\bar H + R_{\mathrm{word}}) = o(X)$.

\paragraph{Aligned stages, boundary palettes, and binary routing.}
Group $[g, g')$ runs on a shared physical rank clock (Lemma~\ref{lem:adv-clock})
with permanent weighted links $|r_u - r_v| \le C_{\mathrm{phys}} j_e g$
(Lemma~\ref{lem:adv-clock}(6)) and aligned Mode~I stages
$s = 0, \ldots, k_{\mathrm{stg}} - 1$ ($k_{\mathrm{stg}} = \lceil 4X / w \rceil$,
floors $s_e = ew$, trailing strip $l < g$, mandatory departure at $s_e + w + l$,
capacities $M_e = \min(n, \lfloor 4n 2^{-s_e} \rfloor)$, price $\delta$,
$R_\delta = 1$, $\beta_e = 0$; Lemma~\ref{lem:adv-volume}). Two disjoint real
pools of size $P'$ each serve the even- and odd-parity active epochs in
$[s_e, s_{e+1})$ across stages via Lemma~\ref{lem:adv-departure}.

Each arriving copy $e = u \to v$ ($r_u^{\mathrm{pre}} < r_v^{\mathrm{pre}}$,
$z_e \ge g$) undergoes three checks before the main tested pool:
\begin{enumerate}
  \item \emph{Inter-position boundary:} If $u, v$ lie in different initial
    positions ($N_0$ per epoch), assign the first color unused at $u$ from $64a$
    private colors for $u$'s initial position (available by
    Lemma~\ref{lem:adv-clock}(2); decreasing arrival times yield forests).
  \item \emph{Inter-stage crossing:} If $u, v$ share an initial position but
    differ in stage, use the lower stage's $16a$-color crossing palette
    (Lemma~\ref{lem:adv-departure}(4)).
  \item \emph{Initial-position short label:} Otherwise $u, v$ share an initial
    position and nominal stage $s$ (no earlier stage survives in the trailing
    strip $l < g$ since $z_e \ge g$ and departure enforces $r \ge s_{e+1}$). On
    entering an initial position (after cleanup), each vertex fixes a label of
    $\le 2 R_{\mathrm{word}}$ bits (reservation starts in
    $O(m_{\mathrm{cell}} J) = o(R_{\mathrm{word}})$ bits, greedy prohibition
    number in $o(R_{\mathrm{word}})$ bits, and a uniform $R_{\mathrm{word}}$-bit
    word). Unequal-label pairs are handed off externally (keeping $e$ in
    $E_{\mathrm{phys}}$).
\end{enumerate}
By~\eqref{eq:we-stage-sums}, all private palettes use $O(a U_{\mathrm{ep}})$ colors.

\paragraph{Binary routing and epoch elections.}
Equal-initial-label pairs $e = u \to v$ in stage $s$ enter their epoch parity's
tested pool via binary subdivision over $N \in \{N_0, 2N_0, \ldots, H_1\}$. For
$N \le H_1/2$, pairs in distinct child halves enter a full-range \emph{crossing}
stream at depth $N$; pairs in the same child half compare next-depth position
labels (fixed on entry), either routing via a directed difference code
(Lemma~\ref{lem:adv-dircode}(1)) into a full-range \emph{difference} stream
(separate uses per child offset) if unequal, or descending to $2N$ if equal. At
$N = H_1$, $z_e \ge g$ separates $u, v$ into distinct $g$-cells, routing $e$ to
the \emph{narrow group} of $u$'s $g$-cell. Streams split by
$(N, \text{use}, \text{position parity})$, so every non-initial tested position
follows an inactive same-depth position. Reservations at a vertex are disjoint
per epoch; tested edges require matching reservation tags and position labels.
Within an epoch, each issue joins two unissued roots leaving the receiver as
sole unissued root (lost roles never return within an epoch), so single-position
components are same-label directed stars and single-epoch components use one
stream with strictly increasing positions ($\le H_1$ steps).

At a distinct rank cut near each inactive epoch's midpoint (distance $\ge W/3$
from adjacent active epochs), first-crosser elections pick each tree's first
crosser as sole nominal holder for the next same-parity active epoch,
permanently bar all other members for the stage, and freeze the tree against
lower actions. On any holder change, add a permanent undirected \emph{virtual
election edge} between old and new holder (degree $\le 2uP'$), and maintain
permanent directed \emph{holder demands} $r_v \le r_x + C_{\mathrm{hold}} J$
from each member $v$ to its $\le P'(\bar H + 1) = \operatorname{poly}(X)$
historical holders $x$; Lemma~\ref{lem:adv-clock}(4b) gives volume $o(F)$ for
large $C_{\mathrm{hold}}$ and enforces
$|r_{x_{\mathrm{old}}} - r_{x_{\mathrm{new}}}| \le C_{\mathrm{hold}} J$. Every
stage role path has $\le \bar H$ steps and stable rank distance
$O(G\bar H) = o(U_{\mathrm{ep}} g)$, so before any later-epoch action all tree
members cross the election cut and settle earlier visit-top comparisons.

\subsection{Unrestricted common-class bound across epochs and elections}
\label{subsec:adv-we-classes}

Let $\mathcal{G}$ be the growing weighted graph of all physical copies of the
group (length $g j_e \le G$) and virtual election edges (weight $1$, length $g$,
degree $\le 2uP' = X^{O(1)}$). By Lemma~\ref{lem:adv-clock}(6c), $\mathcal{G}$
obeys~\eqref{eq:adv-ball-growth} with
$\log_2(2 + |B_{\mathcal{G}}(a, s)|) \le C_{\mathrm{b}}(s + J)$. Any two
members of a left class are joined by a path of $\le 2\bar H$ role-path steps, hence lie
within weighted distance $\le 2 G \bar H$.

\paragraph{Shifted dyadic partitions.}
Set $z = g/a \ge J^{10^8}$. For each $N \in \{N_0, 2N_0, \ldots, H_1\}$, define
\begin{equation}\label{eq:we-shifted-levels}
  d_N = \left\lceil \frac{4 \log_2 N}{\log_2 z} \right\rceil, \qquad
  h_i = 2^{\lfloor (1 - i / d_N) \log_2 N \rfloor}
  \qquad (0 \le i \le d_N),
\end{equation}
so $h_0 = N > \cdots > h_{d_N} = 1$, and put $q_0 = 1 + \max_N d_N = O(J)$ and
$L_{\mathrm{sh}} = 2\lceil 2q_0\rceil + 1 = \Theta(q_0)$ (odd, $\ge 4q_0 + 1$).
For each shift $s \in \{0, \ldots, L_{\mathrm{sh}} - 1\}$, set
$\sigma_s = \lfloor sN/L_{\mathrm{sh}} \rfloor$, partition $\Z$ at each
$1 \le i \le d_N - 1$ into $[\sigma_s + k h_i, \sigma_s + (k+1)h_i)$, intersect
with $[0, N)$, and forbid the first $\lfloor h_i/(2L_{\mathrm{sh}}) \rfloor$
positions of each unclipped interval to shift~$s$. Since $h_i \mid h_{i-1}$ and
$\sigma_s$ is shared, this forms a nested depth-$d_N$ tree ending in singletons;
replacing each node's ordered active children by a balanced binary tree yields a binary tree of depth
$J_{\mathrm{in}} := \sum_{i=1}^{d_N}\lceil\log_2(h_{i-1}/h_i)\rceil + 1 \le \log_2 H_1 + q_0 + 2 = O(J)$.
Form a top balanced binary tree over the $u$ active epochs of depth
$J_{\mathrm{top}} := \lceil \log_2 u\rceil + 1 = O(J)$.

\begin{lemma}[Unrestricted common-class bound across epochs and elections]
\label{lem:adv-we-classes}
Fix a wide group $(g, g')$ obeying~\eqref{eq:we-group-range}--\eqref{eq:we-params}
and one parity's tested pool $[P']$ in a stage. Suppose:
\begin{enumerate}
  \item each prescribed domain-visit pair $(D, j)$ ($D \subseteq [P']$ a
    contiguous full range of length $p_N$ or narrow bottom group of length
    $\lfloor P_{\mathrm{grp}} / m_{\mathrm{cell}} \rfloor$) has a fixed raw
    visit mask $A_j \cap D$ of size $\Theta(\pi |D|)$ with
    $\pi P_{\mathrm{grp}} / m_{\mathrm{cell}} \gg J$;
  \item any two distinct physical actors are the two input actors of a first
    meeting in at most $b_{\mathrm{ph}} = O(a)$ colors across the stage
    (ensured by Lemma~\ref{lem:adv-singleton}(1) at cost
    $\lceil a X^{0.002} \rceil = o(p_0)$ plus $\le a$ direct copies); and
  \item on reaching a position draw threshold (latter half of the preceding
    inactive position, near the start of a later active epoch after its midpoint
    cut, or position bottom for an initial isolated choice), each actor draws an
    independent uniform $R_{\mathrm{word}}$-bit word after rank cleanup.
\end{enumerate}
Then there exist static tables on $[P']$---fair epoch permissions $E_e$,
permanent stream shifts $s_{e,\mathrm{st}}$, and top/inner binary calendar masks
$A_v^{\mathrm{top}}, A_v^{\mathrm{in}}$---plus two-anchor marking and one-way
synchronizing demands (Lemma~\ref{lem:adv-two-anchor}) of total volume $o(F)$,
such that:
\begin{enumerate}
  \item[(a)] every $A_j \cap D$ retains a static subset
    $\widetilde{M}_{j, D} \subseteq A_j \cap D$ of size
    $\ge |A_j \cap D| / 10 = \Theta(\pi |D|)$; and
  \item[(b)] except with probability $2^{-\Omega(X)}$, simultaneously on every
    prefix (through any earlier stop), setting
    \begin{equation}\label{eq:we-class-params}
      k_h = \left\lceil C_2^{\mathrm{anc}}\!\left(1 + \frac{2 G \bar H + J}{R_{\mathrm{word}}}\right)\right\rceil
        = O(g^{0.04101}), \qquad
      f = 1 + b_{\mathrm{ph}} k_h^2 \le g^{0.0835},
    \end{equation}
    $b_0 = 2 \lceil C_b (f J^4 + J^6) \rceil$, and
    $b_{\mathrm{top}} = J^4 b_0 \le g^{0.084}$ (large
    $C_2^{\mathrm{anc}}, C_b$), every vertex-name set $U_{\mathrm{init}}$ lying
    together in one actual tree (or on the issuing side immediately before a
    specified draw) in each of $b_{\mathrm{top}}$ colors of $[P']$ satisfies
    $|U_{\mathrm{init}}| < M_F$, where
    \begin{equation}\label{eq:we-mf-bound}
      \log_2(2 + M_F) = O(G J^3) = o(g T).
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Step 1: Shifted partitions and rank gaps.}
Fix a tested depth $N$. In~\eqref{eq:we-shifted-levels}, if $d_N = 1$ then
$h_0/h_1 = N \in (J^{100}, 2z^{1/4}]$; if $d_N \ge 2$ then
$\frac{1}{8}\log_2 z \le (\log_2 N)/d_N \le \frac{1}{4}\log_2 z$, so
$J^{100} < 2^{\frac{1}{8}\log_2 z - 1} \le h_{i-1}/h_i \le 2z^{1/4}$ for all
$1 \le i \le d_N$ (as $z \ge J^{10^8}$). Hence every intermediate $h_i$ obeys
$h_i > J^{100} \gg 4 L_{\mathrm{sh}}$.

At each intermediate $h = h_i$, $\gcd(N/h, L_{\mathrm{sh}}) = 1$ (power of two
vs.\ odd). Writing $s(N/h) = q_s L_{\mathrm{sh}} + r_s$ with
$r_s \in \{0, \ldots, L_{\mathrm{sh}}-1\}$ gives
$\sigma_s \equiv \lfloor r_s h / L_{\mathrm{sh}} \rfloor \pmod h$. As $s$
varies, $r_s$ bijects onto $\{0, \ldots, L_{\mathrm{sh}}-1\}$, so consecutive
residues differ by $\ge \lfloor h / L_{\mathrm{sh}} \rfloor \ge \lfloor h / (2L_{\mathrm{sh}}) \rfloor$.
Thus the forbidden prefixes of length $\lfloor h/(2L_{\mathrm{sh}})\rfloor$ are
pairwise disjoint modulo $h$, excluding each $p \in [0, N)$ from at most one
shift per intermediate level ($< q_0$ total) and leaving $> \frac{3}{4}L_{\mathrm{sh}}$
permitted shifts.

For consecutive active children $C_{j-1}, C_j$ of a level-$(i-1)$ interval $I$
in shift~$s$: for $i < d_N$, $C_j$ is left-unclipped, so its forbidden prefix
(minus $\le 1$ position for the draw threshold) separates draws in $C_j$ from
$C_{j-1}$'s top by $\ge h_i m_N g / (8 L_{\mathrm{sh}})$ ranks; for $i = d_N$,
the intervening inactive position gives $\ge m_N g / 2$. Since
$m_N \ge m_{\mathrm{cell}}$, $h_{i-1}/h_i \le 2z^{1/4}$, and
$r q_0 z^{1/4} / m_{\mathrm{cell}} = O(g^{-0.71998}) = o(1)$
(Table~\ref{tab:adv-we-margins}), both strictly exceed
$\Lambda_I = \lceil C_3(G h_{i-1} + J)\rceil$. At the top level, the inactive
epoch gives gap $\ge U_{\mathrm{ep}} g / 3 > \Lambda_{\mathrm{top}} = \lceil C_3(G\bar H + J)\rceil$
since $G\bar H/(U_{\mathrm{ep}} g) = O(g^{-0.96899}) = o(1)$.

\paragraph{Step 2: Static epoch bits, shifts, and calendar masks.}
Independently over $c \in [P']$ and components, sample fair epoch bits $E_e$
(rate $1/2$), uniform shifts $s_{e,\mathrm{st}}(c) \in \{0, \ldots, L_{\mathrm{sh}}-1\}$,
top masks $A_v^{\mathrm{top}}$ (rate $1 - 1/(4J_{\mathrm{top}})$), and inner
masks $A_v^{\mathrm{in}}$ per $(e, \mathrm{st}, \mathrm{sh})$ (rate
$1 - 1/(4J_{\mathrm{in}})$). Color $c$ is permitted at visit $j$ (in
$(e, \mathrm{st})$) only if $c \in E_e$, $s_{e,\mathrm{st}}(c)$ permits $j$, and
$c$ lies in all ancestor masks of $e$ and $j$. Fix
$C_6 > 16\max(J_{\mathrm{top}}, J_{\mathrm{in}})/J$, calling a mask
\emph{passable} for $G_0$ if it omits $\le |G_0|/(C_6 J)$ colors of $G_0$. Four
Chernoff/union bounds hold jointly with probability $\ge 1/2$:
\begin{enumerate}
  \item \emph{Menu preservation:} Each $c \in A_j \cap D$ survives with
    probability $\ge \frac{1}{2}(\frac{3}{4})^3 = \frac{27}{128} > \frac{1}{5}$,
    falling below $|A_j\cap D|/10$ survivors with probability
    $\le \exp(-|A_j\cap D|/40) = \exp(-\Omega(\pi P_{\mathrm{grp}}/m_{\mathrm{cell}}))$;
    over $\operatorname{poly}(X)$ pairs $(D, j)$, total is $< 1/8$.
  \item \emph{Epoch bits ($t_{\mathrm{ep}} = \lceil C_{\mathrm{ep}} J\rceil$):}
    A $b_{\mathrm{top}}$-set has $|G_0\setminus E_e| \le b_{\mathrm{top}}/(C_6 J) \le b_{\mathrm{top}}/4$
    with probability $\le \exp(-b_{\mathrm{top}}/16)$; over
    $\binom{P'}{b_{\mathrm{top}}}\binom{u}{t_{\mathrm{ep}}}$, this is
    $\exp(O(b_{\mathrm{top}} J + t_{\mathrm{ep}} J) - C_{\mathrm{ep}} b_{\mathrm{top}} J/16) < 1/8$
    for large $C_{\mathrm{ep}}$ ($b_{\mathrm{top}} \ge J^6$).
  \item \emph{Calendars ($t_{\mathrm{top}} = \lceil C_{\mathrm{top}} J^2\rceil$,
    $t_{\mathrm{in}} = \lceil C_{\mathrm{in}} J^2\rceil$):} For any $s$-set
    $G_0$ ($s \in \{b_{\mathrm{top}}, b_0\}$) and node $v$, $|G_0\setminus A_v|$
    has mean $\mu \ge 4s/(C_6 J)$ and falls below $\mu/4$ with probability
    $\le \exp(-\Omega(s/J))$. Summing over $G_0$, $t_{\mathrm{top}}$ (resp.\
    $t_{\mathrm{in}}$) nodes, and $\operatorname{poly}(X)$ triples
    $(e, \mathrm{st}, \mathrm{sh})$ gives
    $\operatorname{poly}(X)\exp(O(sJ + t J) - \Omega(C s J)) < 1/8$ each for
    large $C_{\mathrm{top}}, C_{\mathrm{in}}$ ($b_0 \ge J^6 \gg J^2$).
\end{enumerate}
Fixing one valid realization proves~(a).

\paragraph{Step 3: Two-anchor marking and synchronizing demands.}
Apply Lemma~\ref{lem:adv-two-anchor} on $\mathcal{G}$ with $D = 2G\bar H$, word
length $R_{\mathrm{word}} \gg C_{\min} J$, and $b_{\mathrm{ph}} = O(a)$ (sizes
$P', O(uH_1), D, \bar H + 1 \le X^2$). By Table~\ref{tab:adv-we-margins},
$k_h = O(g^{0.04101})$, $f = 1 + b_{\mathrm{ph}} k_h^2 \le g^{0.0835}$, and
$R_{\mathrm{word}} k_h = o(X)$ so
$\ell = \lceil CX/(R_{\mathrm{word}} k_h)\rceil = \operatorname{poly}(X)$.
Install permanent demands~\eqref{eq:adv-dir-demand} for all $2u-1$ top-tree
nodes ($D_I = G\bar H$, $\Lambda_I = \lceil C_3(G\bar H+J)\rceil$, tracking
transfers and elections) and all $O(u J q_0 H_1) = \operatorname{poly}(X)$
inner-tree nodes per $(e, \mathrm{st}, \mathrm{sh})$ ($D_I = G h_{i-1}$,
$\Lambda_I = \lceil C_3(G h_{i-1}+J)\rceil$). Thus overflow fails with
probability $\le 2^{-\Omega(X)}$, $|\mathcal{R}(a_1,a_2)| = \operatorname{poly}(X)$,
uncovered pairs are $\le f$, and synchronizing volume is $o(F)$.

\paragraph{Step 4: Top-to-epoch and single-epoch recursion.}
Set $F_* = \lceil C_F f J^2\rceil$, $b_0 = 2\lceil C_b(f J^4 + J^6)\rceil$,
$b_{\mathrm{top}} = J^4 b_0 \le g^{0.084}$, and
$d_{\max} = \max(J_{\mathrm{top}}, J_{\mathrm{in}}) = O(J)$. Choosing $C_F$
large after $C_6$ and $C_b$ large after $C_F, C_6$ gives, for
$s \in \{b_0, b_{\mathrm{top}}\}$,
\begin{equation}\label{eq:we-path-loss}
  d_{\max}\!\left(3 f + \frac{s f}{F_*} + 2 F_*\right)
  \le \frac{s}{C_6 J}.
\end{equation}

Fix a completed prefix passing Lemma~\ref{lem:adv-two-anchor} and
$U_{\mathrm{init}}$ lying in one tree in each of $b_{\mathrm{top}}$ colors
$G_{\mathrm{init}} \subseteq [P']$ (pre-draw issuing-side subsets follow by
monotonicity). To apply Lemma~\ref{lem:adv-linear-split} on any balanced binary
tree over consecutive active children $C_0, \ldots, C_{c-1}$, place $C_j$ in
even piece $2j$ and an empty gap in odd piece $2j+1$; splitting
$\{a_0, \ldots, b_0-1\}$ at $c_0$ becomes $I' = [2a_0, 2b_0-1)$ with
$t = 2c_0-1$ and $\Delta = 1$. Its hypotheses hold with $\Gamma = G+1$:
(1)~ordering meetings by epoch then position gives laminar earlier inputs
(single stream, increasing positions; midpoint elections freeze lower epochs);
(2)~tree/left-class members have weighted distance $\le 2G\bar H = D$ and each
single-position star has $\le 1 + 2^G \le 2^\Gamma$ input actors; (3)~taking
$s(I')$ as the election cut before epoch $a_0$ (top, $D_I = G\bar H$) or between
earlier active positions and the earliest draw in $C_{a_0}$ (inner, one
single-stream component with $\le h_{i-1}$ steps, $D_I = G h_{i-1}$), Step~1
gives gap $> \Lambda_I$ across $t$. Since piece $t$ is empty,
Lemma~\ref{lem:adv-linear-split} returns child pairs $(U_L, G_L), (U_R, G_R)$
with $|U| \le 2^{C_{\mathrm{sp}}(\Gamma + sJ)} |U_L||U_R|$ and color loss
$\le 3f + sf/F_* + 2F_*$.

\emph{Inner bound.} For an epoch $e$, subfamily $U_e$, and $b_0$-set
$G_{\mathrm{ep}}$ of one $(\mathrm{st}, \mathrm{sh})$ type with all pairwise
first meetings of $U_e$ in $e$, define $\Phi_{\mathrm{in}}(w)$ bottom-up on the
inner tree of $(e, \mathrm{st}, \mathrm{sh})$: $1$ if $A_w^{\mathrm{in}}$ is
not passable for $G_{\mathrm{ep}}$, $1 + 2^G$ at a passable leaf, and
$2^{C_{\mathrm{sp}}(\Gamma + b_0 J)}\Phi_{\mathrm{in}}(w_L)\Phi_{\mathrm{in}}(w_R)$
at a passable internal node. Induction on depth $r \le J_{\mathrm{in}}$
($|U_w| \ge 2$ forces $G_w \subseteq A_w^{\mathrm{in}}$, hence passability
by~\eqref{eq:we-path-loss}; leaves have $\le 1 + 2^G$ actors; internal nodes use
Lemma~\ref{lem:adv-linear-split}), together with $\le t_{\mathrm{in}} = O(J^2)$
passable nodes and $b_0 J = o(G)$, yields
\begin{equation}\label{eq:we-inner-ep}
  \log_2 |U_e| \le \log_2 \Phi_{\mathrm{in}}(\mathrm{root})
  = O\bigl(J^2 (G + b_0 J)\bigr) = O(G J^2).
\end{equation}

\emph{Top recursion.} Analogously define $\Phi_{\mathrm{top}}(v)$ on the top
tree: $1$ if $A_v^{\mathrm{top}}$ (or $E_e$ at leaf $e$) is not passable for
$G_{\mathrm{init}}$, $2^{C_{\mathrm{in}}' G J^2}$ (from~\eqref{eq:we-inner-ep})
at a passable leaf $e$, and
$2^{C_{\mathrm{sp}}(\Gamma + b_{\mathrm{top}} J)}\Phi_{\mathrm{top}}(v_L)\Phi_{\mathrm{top}}(v_R)$
at a passable internal node. At a passable leaf $e$, $|G_e| \ge b_{\mathrm{top}}/2$ by~\eqref{eq:we-path-loss};
each $c \in G_e$ puts $U_e$ in one epoch-$e$ component of a single
$(\mathrm{st}, \mathrm{sh})$ type, and pigeonhole over the $O(J^2)$ types ($O(J)$ streams, $L_{\mathrm{sh}} = O(J)$ shifts) yields
$\Omega(b_{\mathrm{top}}/J^2) \ge b_0$ colors of one type, so~\eqref{eq:we-inner-ep}
gives $|U_e| \le \Phi_{\mathrm{top}}(e)$. Summing over $\le t_{\mathrm{top}} = O(J^2)$
passable internal nodes ($O(G)$ bits) and $\le t_{\mathrm{ep}} = O(J)$ passable
leaves ($O(GJ^2)$ bits) gives $\log_2(2 + |U_{\mathrm{init}}|) = O(GJ^3) = o(gT)$
(Table~\ref{tab:adv-we-margins}), proving~\eqref{eq:we-mf-bound}.
\end{proof}

\subsection{Weighted queues, displacement records, critical slots, and small sets}
\label{subsec:adv-we-critical}

\paragraph{Weighted queues and direct-neighbor visibility.}
In one parity's tested pool $[P']$ of a stage, keep a unit-letter transfer queue
(Lemma~\ref{lem:adv-queues}(6)) at each vertex $v$: on every physical loss of
$v$'s holder in color $c$ (including personal issues; no clipping, no letters on
elections), append $j_e \in \{1, \ldots, r\}$ letters $c$ to $v$'s word. Set
\begin{equation}\label{eq:we-queue-params}
\begin{aligned}
  b &= \left\lceil \frac{g}{J^6} \right\rceil, &
  h_0 &= \lceil C_h T \rceil, &
  B_q &= 64 h_0, \\
  A_q &= \lceil C_A G \rceil, &
  D_q &= \lceil C_D r(g T + (b + 1) J + G J^3) \rceil,
\end{aligned}
\end{equation}
with terminal tags $(\text{holder}, \text{epoch}, \text{color})$, paid-list cap
$N_* = (1 + \lfloor \log_2 H_w \rfloor) M_F (2 s_* P' H_w + 1)^{b + 1}$
($s_* = \lceil X^2 \rceil$, $H_w = \operatorname{poly}(X)$), and permanent
bidirectional rank links between paid tags and paid members (allowance a large
multiple of $\log_2(2 + N_*) + J$). Call $v$ \emph{visible} in $c$ at a
completed state if (i)~$v$ has $< 2 B_q$ unpaid letters in $c$, or
(ii)~(\emph{direct-neighbor personal visibility}) $v$ is its color-$c$ tree's
holder or a direct physical neighbor of that holder in $c$. Keep every vertex
ever visible in a common color tree with $u$ permanently on $u$'s visible list.
Rule~(ii) ensures every personal input actor (even with up to $rT > 2 B_q$
unpaid units when $r > 1$) is visible at its hit without altering queue payments.

\paragraph{Displacement records, directed roster, and critical matchings.}
At each visit top, compare unit rank steps (Lemma~\ref{lem:adv-clock}): if
$v \to y$ has $y$ crossing before $v$, call it a \emph{good personal issue} and
permanently bar $v$ in that color for the stage; otherwise call it a \emph{bad
personal issue} and permanently bar $y$ for the stage. Install permanent
earlier-peer cuts (Lemma~\ref{lem:adv-rankcut}, $C_2 = Y$, excess $L$) before
every $\lambda = \lceil L / a \rceil$ visits in each stream, and at each
midpoint cut run three-count peeling (Lemma~\ref{lem:adv-rankcut}(2), $t = 3$,
$C_2 = Y$) on (1)~actual trees (excess $L$), (2)~preceding-epoch physical leaf
batches (excess $O(G)$), and (3)~direct physical neighbors (arboricity $a$).
Maintain two displacement records at $v$:
\begin{itemize}
  \item \emph{Case~1 ($S_i(v)$, good-origin):} Per stream $\mathrm{st}$ and
    active epoch, start $S_1(v) = \varnothing$, add good personal issues
    $F_i(v)$ ($|F_i(v)| \le 64a$) at each visit top, intersect with the
    earlier-peer set $P_{i+1}(v)$ at each $\lambda$-visit cut, and freeze at
    epoch end. With $t_g = \lceil L / g^{0.005} \rceil$, at each registration in
    $\mathrm{st}$ bar on personal issues every future raw mask $A_{j'}$ (later
    in $\mathrm{st}$ or any later epoch) meeting the retained set in $\ge t_g$
    colors.
  \item \emph{Case~2 ($R_{\mathrm{disp}}(v)$, cumulative):} Start
    $R_{\mathrm{disp}}(v) = \varnothing$; at each midpoint cut permanently append
    every color in which $v$ had an earlier direct physical neighbor or earlier
    preceding-epoch leaf-batch sibling. With $t_d = \lceil g T / J^{10} \rceil$,
    at entry to each active epoch $e$ freeze $R_{\mathrm{disp}}(v)$ and exclude
    at \emph{both} endpoints (issues and receipts) every raw mask of epochs
    $e' > e$ meeting it in $\ge t_d$ colors.
\end{itemize}

Let $D_1$ be the growing digraph with permanent arc $v \to w$ whenever $w$ is
ever visible in a common color tree with $v$ at or after their first meeting in
that color, $K$ the undirected graph of mutual same-color arcs, and
$R_* = \lceil 16 \log_2(2\lceil X^3\rceil + 2)\rceil = O(J)$. The growing
\emph{directed roster} $\mathcal{A}(v)$ contains (a)~all $w$ reachable from $v$
by $\le 2 R_*$ edges in $K$ plus at most one $D_1$-arc (including $v$) and all
their historical holders in $[P']$, and (b)~every physical actor of every
tested-pool star involving a part containing $v$.

Partition each stream's $N$ positions into consecutive groups of length
\begin{equation}\label{eq:we-crit-params}
  \ell_{\mathrm{grp}} = \max\!\left(1,\,
    \left\lfloor \frac{R_{\mathrm{word}}}{G J^2} \right\rfloor\right), \qquad
  k_0 = \left\lceil C_5\!\left(1 + \frac{G \bar H}{R_{\mathrm{word}}}
    + b_{\mathrm{top}} + J\right)\right\rceil,
\end{equation}
yielding $E_{\mathrm{grp}} = O(1 + G H_1 J^2 / R_{\mathrm{word}}) \le g^{0.041}$
groups/stream and $k_0 \le g^{0.085}$. Slot $(x, j)$ is \emph{owned by $v$ in
$c$} if strictly before its word draw, $x$ holds $v$ in $c$ and $c$ is in $x$'s
active reservation for that stream (never backdated). Build $H_{v,\mathrm{grp}}$
on slots and $[P']$: at the later of two distinct same-position slots where one
is owned by $v$ and the other's actor currently lies in $\mathcal{A}(v)$, if
their $(\text{number}, \text{word})$ pairs match, add edges from the owned slot
to all colors in which it was owned at its draw. Mark $v$ \emph{critical} for
the group at matching size $k_0$. On arrival of $(x, j)$ (before its word draw),
add a prohibition edge to each earlier $(x', j)$ if, for some already-critical
$v$ (in any stream sharing $(x, j)$), one slot is owned by $v$ and the other
actor lies in $\mathcal{A}(v)$ now; give $(x, j)$ the least positive integer
absent from its earlier neighbors.

\begin{lemma}[Weighted queues, displacement bounds, critical slots, and small-set excess]
\label{lem:adv-we-critical}
In the setting of Lemma~\ref{lem:adv-we-classes} (with its static masks,
two-anchor marking, and $M_F$), assume every pre-stop draw has pre-filter menu
size $\Omega(p_0)$, the three deterministic filters below run before uniform
sampling, and every vertex, color, and epoch obeys
$\sum_{e \text{ in epoch}} j_e p_{e, c} \le 1/64$. Then, except with probability
$2^{-\Omega(X)}$, simultaneously on every prefix through any first excess stop
(checking all-set excess $\le L |S|$ on completed states before rank-cut
pressure uses it):
\begin{enumerate}
  \item \emph{(Weighted queues and visibility)} No paid-list overflow at $N_*$
    occurs; paid-tag links have volume $o(F)$; at every completed state each
    vertex is invisible in $\le B_{\mathrm{inv}} = O(G J)$ colors
    ($J B_{\mathrm{inv}} = o(L)$); every visible member stays within stable rank
    distance $O(g T)$ of its holder; every permanent visible list has log-size
    $O(g T)$; and every personal input actor is visible at its hit.
  \item \emph{(Filters and displacement records)} Two instances of
    Theorem~\ref{thm:adv-psf} at $M = g^{0.005}$ (stage-wide and per-epoch) and
    Lemma~\ref{lem:adv-singleton}(1) (cost $\lceil a X^{0.002} \rceil = o(p_0)$)
    give stage-wide leaf excess $o(L)|W|$, per-epoch leaf excess $O(G)|W|$, and
    actor-pair multiplicity $b_{\mathrm{ph}} = O(a)$. Every representation of
    $v$ by a distinct input actor $x \ne v$ in a tested color falls in Case~1
    (one retained record $S_i(v) \cup F_i(v)$ per origin stream, meeting any
    target raw mask in $\le t_g + 64a$ colors) or Case~2 ($R_{\mathrm{disp}}(v)$,
    meeting any target raw mask in $\le t_d + O(Y G)$ colors stage-wide), while
    both future-mask vetoes delete an $o(1)$ fraction of each raw domain.
  \item \emph{(Roster, critical matchings, and greedy numbering)} Every roster
    obeys $\log_2(2 + |\mathcal{A}(v)|) = O(J g T + G + J) = o(R_{\mathrm{word}})$;
    every greedy number uses $o(R_{\mathrm{word}})$ bits (fitting inside
    $2 R_{\mathrm{word}}$ bits); and the union $(\mathcal{U}_v, \mathcal{C}_v)$
    of maximal matching covers at $v$ over all $O(u J)$ streams and
    $E_{\mathrm{grp}}$ groups obeys $|\mathcal{U}_v| + |\mathcal{C}_v| \le g^{0.13}$.
  \item \emph{(Elected-actor multiplicity)} Letting $X_v$ be the actors $x \ne v$
    in slots of $\mathcal{U}_v$, the distinct tested colors in which any
    $x \in X_v$ ever acts as input actor for $v$ number at most
    $|\mathcal{C}_v| + O(a u J |X_v|) = o(g)$.
  \item \emph{(Chronological small-set excess)} Every $S \subseteq V$ with
    $|S| \le \lceil X^3 \rceil$ obeys $\excop(S) = o(L) |S|$ in $[P']$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).}
Check Lemma~\ref{lem:adv-queues}(6)(a) ($E_{\mathrm{eff}} = u = 2T$):
$r J = o(T)$ gives $h_0 \ge C_h'(rJ + u)$; $B_q = 64 h_0$; $A_q = \lceil C_A G\rceil$;
$b = \lceil g/J^6\rceil \ge b_{\mathrm{top}}$, so Lemma~\ref{lem:adv-we-classes}
supplies $\log_2(2+M_F) = O(GJ^3)$; and $D_q$ covers
$r(\log_2(2+M_F) + (b+1)J + u g)$. Hence paid-list overflow at $N_*$ fails with
probability $\le 2^{-\Omega(X)}$, and $\log_2(2+N_*) = O(GJ^3 + g/J^5) = O(gT)$.
Lemma~\ref{lem:adv-queues}(1) gives
$B_{\mathrm{inv}} = O((b+1)J + A_q J + D_q/B_q) = O(GJ)$ (since
$r G J^3/T = o(G)$), so $J B_{\mathrm{inv}} = O(GJ^2) = o(L)$. Paid-tag links
have log-degree $O(gT)$, volume $o(F)$ (Lemma~\ref{lem:adv-clock}(4c)), and
stable lag and visible-list log-size $O(gT)$. Rule~(ii) ($\le 2^G$ neighbors at
distance $O(G) = o(gT)$) adds $O(G+J)$ to list log-size while keeping every
personal input actor visible at its hit.

\paragraph{Part~(2).}
Theorem~\ref{thm:adv-psf} (immediate certification, deletion $1/8$,
$M = g^{0.005}$, degree $\le 2^G$, menu $\Omega(p_0)$) yields stage-wide
($D_{\mathrm{cert}} = O(ua U_{\mathrm{ep}})$) excess
$O(a + a u m_{\mathrm{cell}} M/\pi + G/\log_2 g)|W| = o(L)|W|$
(Table~\ref{tab:adv-we-margins}) and per-epoch ($D_{\mathrm{cert}} = O(a U_{\mathrm{ep}})$)
excess $O(a + a m_{\mathrm{cell}} M/\pi + G/\log_2 g)|W| = O(G)|W|$.
Lemma~\ref{lem:adv-singleton}(1) ($D_0 = O(ua U_{\mathrm{ep}}) \le X^2$,
$k_{\mathrm{sing}} = \lceil a X^{0.002}\rceil = o(p_0)$) plus arboricity $a$
gives $b_{\mathrm{ph}} = O(a)$.

By Lemma~\ref{lem:adv-rankcut}(2) ($C_2 = Y$), each midpoint cut gives $O(YL)$
earlier tree peers, $O(YG)$ earlier leaf-batch siblings, and $O(a)$ direct
neighbors, so $|R_{\mathrm{disp}}(v)| \le O(YuG) =: B_2$; stream cuts every
$\lambda = \lceil L/a\rceil$ visits give
$|S_i(v)\cup F_i(v)| \le O(YL) + 64a\lambda = O(YL) =: B_1$. Any representation
of $v$ by $x \ne v$ in color $c$ falls into:
\begin{itemize}
  \item \emph{Case~1:} $v$ previously made a good personal issue in $c$ in
    stream $\mathrm{st}$ (permanently barring $v$ in $c$). By
    Lemma~\ref{lem:adv-visit-masks}(2) (no action straddles a group gap, stream
    stays fixed in an epoch, elections never unbar), $c$ lies in one retained
    record of $v$ for $\mathrm{st}$ ($S_j(v)$, frozen end-of-epoch record, or
    latest $S_i(v)\cup F_i(v)$).
  \item \emph{Case~2:} Otherwise $v$ made no prior good issue before the first
    epoch $e^*$ with a distinct usable actor for $v$'s part. Since bad issues
    bar receivers for the epoch, displacement occurs at an election cut before
    $e^*$. Let $e' < e^*$ be the last active epoch in which $v$'s part had
    physical activity (idle epochs keep the old holder or freeze). In $e'$,
    every participating input root except the final receiver $y$ issued once:
    good issuers are barred and bad issuers bar $y$, so all bad issuers are
    direct children of $y$ in one leaf batch. Stable lag
    $O(G\bar H) = o(U_{\mathrm{ep}} g)$ settles $e'$ and its election cut before
    any draw in $e^*$, so the usable winner $x'$ after $e'$ is a bad child of
    $y$; hence $v = y$ (direct neighbor) or $v$ was a sibling in $y$'s leaf
    batch, putting $c$ into $R_{\mathrm{disp}}(v)$ and permanently barring $v$.
\end{itemize}

For static heavy-set tails on rate-$\pi$ masks $A_j$ (incorporated in
Lemma~\ref{lem:adv-visit-masks}(1)): with $K_g = \lceil C_g Y g^{0.005} J\rceil$,
any $|S| \le B_1$ has $\mu_1 = \pi B_1 = O(Y g^{-0.009} L)$ and
$e\mu_1/t_g \le g^{-0.003}$, so the Chernoff tail over $K_g$ visits is
$\exp(-\Omega(C_g Y L J \ln g))$, beating
$(P'+1)^{B_1} N_{\mathrm{vis}}^{K_g} = \exp(O(YLJ))$. With
$K_d = \lceil C_d Y r J^{11}\rceil$, any $|S| \le B_2$ has
$\mu_2 = \pi B_2 = O(Y g^{-0.009} r g T)$ and $e\mu_2/t_d \le g^{-0.008}$,
beating $(P'+1)^{B_2} N_{\mathrm{vis}}^{K_d} = \exp(O(YuGJ))$. Thus $< K_g$
(resp.\ $< K_d$) future masks are barred per registration (resp.\ epoch entry),
removing $\le (K_g + K_d)\cdot 2\pi^2|D| = o(\pi|D|)$ options. Once a mask hits
$t_g$ (resp.\ $t_d$), further Case~1 issues (resp.\ Case~2 issues/receipts in
$e$) are blocked, so the crossing visit (resp.\ epoch) adds $\le 64a$ (resp.\
$O(YG)$) colors.

\paragraph{Part~(3).}
By Part~(1), $\log_2(2 + \Delta^+(D_1)) = O(gT)$ and $R_* = O(J)$, so
$\le 2 R_*$ $K$-steps plus one $D_1$-arc (and $\operatorname{poly}(X)$
historical holders) yield $2^{O(JgT+J)}$ actors, while $O(P' u H_1)$ stars of
size $\le 1 + 2^G$ add $2^{O(G+J)}$; thus
$\log_2(2 + |\mathcal{A}(v)|) = O(JgT + G + J) = o(R_{\mathrm{word}})$.

Apply Lemma~\ref{lem:adv-critical-client} to each of the $O(uJ)$ streams with
$R = R_{\mathrm{word}}$, $O(m_{\mathrm{cell}} J) = o(R_{\mathrm{word}})$
start flags, graph $\mathcal{G}$, $D_\mu = G\bar H$, cap $(b_{\mathrm{top}}, M_F)$
($\log_2(2+M_F) = o(R_{\mathrm{word}})$), $b_{\mathrm{ph}} = O(a)$, palette
$P'$, rosters $\mathcal{A}(v)$, $E_{\mathrm{grp}} \le g^{0.041}$ groups of
length $\ell_{\mathrm{grp}}$, and $k_c = k_0 \le g^{0.085}$
($k_0 J = o(R_{\mathrm{word}})$). For the transfer-distance check: on a
prohibition edge at position $j$ from owning slot $(x, j)$ (witnessed by
critical $v$ in $c$, earliest witnessing own draw at $t$), take $x_0 = x$ if $x$
held $v$ in $c$ by $t$, else $v$'s holder in $c$ at $t$. Then $v$ is on $x_0$'s
radius-$G\bar H$ list by $t$ and $x_0$ is within $2\bar H$ steps of the actor at
$t$, so $r_{x_0}$ is at least the group bottom minus $O(m_N g + G\bar H)$. Since
$G\bar H = o(U_{\mathrm{ep}} g)$, earlier active epochs are unreachable across
the inactive epoch; thus at most one election enters the current epoch, and
transfers to $x$ stay in one stream for $O(1 + \ell_{\mathrm{grp}} + G\bar H/(m_N g))$
steps of weighted length
$O(G + R_{\mathrm{word}}/J^2 + r G\bar H/m_{\mathrm{cell}}) = o(R_{\mathrm{word}})$
(Table~\ref{tab:adv-we-margins}).

By Lemma~\ref{lem:adv-critical-client}(1) and a union bound over $O(uJ)$ streams,
except with probability $2^{-\Omega(X)}$, at most
$N_{\mathrm{crit}} = M_F(2 s_* k_0 P' + 1)^{b_{\mathrm{top}}+1} = 2^{o(R_{\mathrm{word}})}$
critical names are witnessed per $(x_0, \text{stream}, \text{group})$. Across
the $O(J)$ streams sharing $(x, j)$, the log-number of reachable anchors $x_0$
is $O(G + R_{\mathrm{word}}/J^2 + r G\bar H/m_{\mathrm{cell}} + J) = o(R_{\mathrm{word}})$,
each giving $\le N_{\mathrm{crit}}$ critical names and $|\mathcal{A}(v)|$
opposite actors; hence the oriented prohibition graph has max outdegree $D'$
with $\log_2(2 + D') = o(R_{\mathrm{word}})$. Lemma~\ref{lem:adv-critical-client}(2)
bounds every greedy number by $1 + 2D'\lceil \log_2(2n)\rceil = 2^{o(R_{\mathrm{word}})}$,
fitting the $2 R_{\mathrm{word}}$-bit label. Taking the union
$(\mathcal{U}_v, \mathcal{C}_v)$ of Lemma~\ref{lem:adv-critical-client}(3)'s
size-$\le (k_0 + 1)$ covers over all $O(uJ)$ streams and $E_{\mathrm{grp}}$
groups gives $|\mathcal{U}_v| + |\mathcal{C}_v| = O(uJ(k_0+1)E_{\mathrm{grp}}) \le g^{0.13}$.

\paragraph{Part~(4).}
For each $c \notin \mathcal{C}_v$ where some $x \in X_v$ ($|X_v| \le g^{0.13}$)
acts as input actor for $v$, pick $x \in X_v$ minimizing the first-meeting time
of $v$ and $x$ in $c$. Then $x$ must be a personal input actor there (losing an
earlier election or making a good issue permanently bars $x$; an earlier-position
bad issue bars its receiver for the epoch; only a same-star child stays
personal). Group by $(x, \text{epoch}, \text{stream})$ ($O(uJ)$ groups per $x$).
Two-personal contacts cost $O(a)$ colors/group by $b_{\mathrm{ph}} = O(a)$. When
$v$ is represented by $r \ne v$, $r$'s slot cannot trigger a recorded comparison
for $v$ in $c$ (since $c \notin \mathcal{C}_v$, that would force $r \in X_v$,
contradicting minimality of $x$): in the group's first such position, every
later $r$ shares $(\text{number}, \text{word})$ and lies in $\mathcal{A}(v)$,
triggering a comparison with the earliest $r$, so at most one $r$ occurs ($O(a)$
colors with $x$); in any strictly later position, the inactive gap $m_N g \gg G$
settles the earlier star before $x$'s draw, putting $x \in \mathcal{A}(v)$ and
triggering a comparison between $r$ and $x$, impossible. Summing gives
$|\mathcal{C}_v| + O(a u J |X_v|) = o(g)$.

\paragraph{Part~(5).}
Fix $S \subseteq V$ with $|S| \le \lceil X^3\rceil$. In each color $c$,
concatenate paths on $S$ at each physical merger (degree $\le 2$/color; total
edges $= \excop(S)$). Two-personal edges form a forest per star, totaling
$o(L)|S|$ by Part~(2)'s stage-wide Theorem~\ref{thm:adv-psf} and arboricity.
Reveal each remaining edge $e = \{v, w\}$ (hit time $t$, color $c$) at the first
completed state where both $v, w$ were visible in $c$ at or after $t$; unrevealed
edges cost $\le 2 B_{\mathrm{inv}}|S|$ (Part~(1)). Apply
Lemma~\ref{lem:adv-reference} ($R_* \ge 4\ln|S|$) to the revealed subgraph of
$K$: each revealed edge agrees on a reference $z \in S$ with probability
$\ge 1/2$, and each $v \in S$ gets $O(J)$ expected references.

For a revealed edge $e = \{v, w\}$ agreeing on $z$, let $\tau_v, \tau_w$ be $z$'s
first entry times into the radius-$r$ balls of $v, w$. If $\tau_v, \tau_w > t$,
or one endpoint is personal with entry $\le t$ (hence visible at $t$) and the
other inherited with entry $> t$, an endpoint was invisible just before its entry,
costing $\le 2 B_{\mathrm{inv}}$ per $(\text{member}, z)$. Otherwise pick an
inherited endpoint $v$ with $\tau_v \le t$, and let $\sigma_w$ be the first time
some $u \in S$ within $K$-distance $r$ of $z$ has arc $u \to w$ in $D_1$
(allowing $u = w$). Since $u = v$ makes $\sigma_w \le$ first visibility of $w$
at/after $t$, $\sigma_w > t$ again costs $\le 2 B_{\mathrm{inv}}$ per $(w, z)$.
For $\tau_v, \sigma_w \le t$, call an endpoint's input actor \emph{early} if its
$(\text{number}, \text{word})$ draw preceded its designated time ($\tau_v$ or
$\sigma_w$):
\begin{enumerate}
  \item[(a)] \emph{An inherited endpoint is early:} Invisible colors just before
    its designated time cost $\le 2 B_{\mathrm{inv}}$; for visible colors, lag
    $O(gT) = o(m_{\mathrm{cell}} g)$ restricts targets to $O(1)$ epochs and
    $O(J)$ visits, so Part~(2) bounds Case~1 ($O(uJ)$ origin streams) by
    $O(u^2 J^2(t_g+a))$ and Case~2 by $O(J(t_d + YG))$ per $(\text{member}, z)$.
  \item[(b)] \emph{Neither actor is early:} By the later draw, $v$ reaches $z$
    and $z$ reaches $u$ in $\le r$ $K$-steps with $u \to w$ in $D_1$, putting
    $w$'s actor in $\mathcal{A}(v)$ and recording a comparison for $v$ in $c$.
    Simultaneously over all references, degree $\le 2$ and Part~(4) bound all
    such incidences at $v$ by $2(|\mathcal{C}_v| + O(a u J |X_v|)) = o(g)$.
  \item[(c)] \emph{$w$ early and personal, $v$ not early:} Just before $\sigma_w$,
    $w$ lies within $O(G) = o(m_N g)$ of its waiting center, leaving $O(J)$
    target visits. At each visit, the earliest inherited opposite actor $r_0$
    (witness $v_0$) costs $O(a)$ colors with $w$ ($O(a u J)$ per $(w, z)$); any
    later distinct $r$ (witness $v$) sees $r_0 \in \mathcal{A}(v)$ at $r$'s draw
    (both $v, v_0$ have $\le r$-step $K$-paths to $z$), recording a comparison
    for $v$ covered once over all references by Part~(4) at cost $o(g)$.
\end{enumerate}
Doubling the expected agreeing count, adding unrevealed and two-personal edges,
and multiplying per-$(\text{member}, z)$ terms by $O(J)$ expected references gives
\[
  \excop(S)
  \le o(L)|S|
    + O\!\bigl(J B_{\mathrm{inv}} + u^2 J^3 (t_g + a)
      + J^2 (t_d + Y G) + a u J^2\bigr)|S|
    + o(g)|S|
  = o(L)|S|
\]
by Table~\ref{tab:adv-we-margins} and $T / Z_{\mathrm{eff}} \to \infty$.
\end{proof}

\subsection{Unified weighted-epoch main group theorem}
\label{subsec:adv-we-main}

\begin{theorem}[Unified weighted-epoch main group theorem]
\label{thm:adv-weighted-group}
Under the Part~IV standing conventions, let $(g, g')$ be any wide group (with
$Z_{\mathrm{eff}} = \log_2 g$) obeying~\eqref{eq:we-group-range}--\eqref{eq:we-params}
on a shared physical rank clock (Lemma~\ref{lem:adv-clock}) where copies routed
to $[g, g')$ have ambient physical degree $\le 2^G$. Then there is a randomized
online procedure for $[g, g')$ using $O(a U_{\mathrm{ep}})$ colors total (two
parity pools of size $P'$ plus $O(a U_{\mathrm{ep}})$ private inter-position and
inter-stage colors) and short initial-position labels of $\le 2 R_{\mathrm{word}}$
bits such that, except with probability $2^{-\Omega(X)}$ against any adaptive
adversary (with excess, queue, and criticality bounds holding through every
prefix):
\begin{enumerate}
  \item \emph{(Routing and forest legality)} Unequal-initial-label copies routed
    to $[g, g')$ are handed off externally; every remaining copy
    (inter-position, inter-stage, or equal-initial-label) is irrevocably colored
    so that each assigned color forms a global forest at all times.
  \item \emph{(Menus and weighted issuing bound)} Every equal-initial-label
    proposal draws uniformly from a surviving menu of size at least
    $p_* = \Omega(\pi P_{\mathrm{grp}} / m_{\mathrm{cell}})$, and every vertex,
    color, and active epoch obeys $\sum_{e \text{ in epoch}} j_e p_{e, c} \le 1/64$.
  \item \emph{(All-set excess)} In each parity's tested pool of every stage,
    every $S \subseteq V$ obeys $\excop(S) \le L |S|$ simultaneously on every prefix.
  \item \emph{(Rank volume and separated cut residues)} All internal rank-cut
    levels can be placed at separated integer residues outside any reserved
    external strips (keeping combined multiplicity $m_{\mathrm{cut}} = O(1)$
    across up to $\operatorname{poly}(J)$ concurrent wide groups), and the
    group's total non-physical rank-volume charge (physical links, holder,
    synchronizing, paid-tag, and rank-cut demands, plus departure floors) is
    $o(F)$, where $F := \sum_{v \in V} 2^{r_v}$. Whenever all concurrent systems
    sharing the clock obey~\eqref{eq:adv-vol-budget}, frozen completion
    (Lemma~\ref{lem:adv-volume}(2)) rules out capacity overflow and rank $4X$
    deterministically on every realization passing the probabilistic stops.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1: Static tables, weighted reservations, and surviving menus.}
On each stage-local $[P']$ and parity, let $\mathcal{D}$ be the
$\operatorname{poly}(X)$ contiguous intervals of length
$p_N = \lceil P_{\mathrm{grp}}(1/J + 1/N + N/H_1)\rceil$
($N \in \{N_0, \ldots, H_1\}$) or $\lfloor P_{\mathrm{grp}}/m_{\mathrm{cell}}\rfloor$.
Fix static tables in four steps:
(1)~by Lemma~\ref{lem:adv-visit-masks}(1),(4)
($\pi^2 P_{\mathrm{grp}}/m_{\mathrm{cell}} \ge X^{0.25296-o(1)} \gg C_0 J$,
Table~\ref{tab:adv-we-margins}) and Lemma~\ref{lem:adv-we-critical}(2)'s tails,
fix rate-$\pi$ masks $A_j$ with $|A_j\cap D| = \Theta(\pi|D|)$,
$|A_j\cap A_{j'}\cap D| \le 2\pi^2|D|$, and Lemma~\ref{lem:adv-visit-masks}(4a);
(2)~fix Lemma~\ref{lem:adv-we-classes}'s epoch bits, shifts, and calendars,
leaving static domains $\widetilde{M}_{j, D} \subseteq A_j\cap D$ of size
$\ge |A_j\cap D|/10 = \Theta(\pi|D|)$;
(3)~pick $c_0 > 0$ so every narrow $\widetilde{M}_{j, D}$ has size $\ge 2p_0$,
partition each $\widetilde{M}_{j, D}$ into pieces of size $[p_0, 2p_0]$ (family
$\mathcal{F}$ of size $\operatorname{poly}(X)$ across all stages), and apply
Lemma~\ref{lem:adv-ovl-inventory}(1) ($h_{\mathrm{ovl}} = 0$, $\sigma = p_0/P'$,
uniform stage permutations; $p_0^2/P' \ge X^{0.01042-o(1)} \gg C_0 J$);
(4)~apply Lemma~\ref{lem:adv-dircode}(1) to the full-range $\widetilde{M}_{j, D}$
($P_{\mathrm{dom}} = \Omega(\pi P_{\mathrm{grp}}/J)$,
$L_{\mathrm{bit}} \le 2 R_{\mathrm{word}} \ll P_{\mathrm{dom}}/64$) for directed
sets $A_z$ with $|(A_{z'}\setminus A_z)\cap \widetilde{M}_{j, D}| \ge |\widetilde{M}_{j, D}|/8$.

In each active epoch, allocate vertex $x$ disjoint ranges of lengths $p_N$ and
$m_{\mathrm{cell}}$ narrow groups of length
$\lfloor P_{\mathrm{grp}}/m_{\mathrm{cell}}\rfloor$ (initial total
$O(P_{\mathrm{grp}})$). Retire a reservation at the next registration once its
personal-issue weight sum $\sum j_e$ reaches $\xi'|D|$ (never reusing indices in
the epoch). By Lemma~\ref{lem:adv-clock}(3b), total issue weight/epoch is
$\le 64a U_{\mathrm{ep}}$, so retired length is $O(P_{\mathrm{grp}}/(\xi' C_P))$.
Across a stage, permanent bars from visit tops and cuts total
$O(u(a H_1 + JYL)) = o(\pi P_{\mathrm{grp}}/J)$ (Table~\ref{tab:adv-we-margins}).
Skipping any narrow group losing $\ge 1/64$ of $\widetilde{M}_{j, D}$ to prior
bars discards $O(u/\pi) = o(m_{\mathrm{cell}})$ groups ($o(P_{\mathrm{grp}})$
indices). Large $C_P$ after $\xi'$ fits all reservations in $[P']$.

Check online exclusions on $\widetilde{M}_{j, D}$ per endpoint:
\begin{itemize}
  \item \emph{Frozen veto and prior misses:} Each stage adds $\le \delta$ missed
    designations (Lemma~\ref{lem:adv-departure}(2)), totaling
    $M_* \le k_{\mathrm{stg}}\delta = O(C_\delta C_L a U_{\mathrm{ep}})$
    by~\eqref{eq:we-stage-sums}. Lemma~\ref{lem:adv-menu-survival} (via
    Lemma~\ref{lem:adv-ovl-inventory}(2) on pieces $M\in\mathcal{F}$ of
    $\widetilde{M}_{j, D}$) with $h_{\mathrm{ovl}}=0$, $D_*=\delta$
    ($\delta J = o(p_0)$), $\varepsilon_{\mathrm{inv}} = 1/128$, and
    $C_2^{\mathrm{ovl}} = 128 C_1$ removes $\le |\widetilde{M}_{j, D}|/128$ via
    the frozen veto and bounds prior misses per piece $M$ by
    $O(\delta J + C_2^{\mathrm{ovl}} C_\delta C_L/(C' C_P)\,p_0) \le |M|/128$
    for large $C'$ (summing to $\le |\widetilde{M}_{j, D}|/128$).
  \item \emph{Weighted-probability veto:} Single-visit issue weight is
    $\le 64a U_{\mathrm{ep}}/N = o(\pi p_N)$ ($N \ge N_0 \ge g^{0.12}$) on full
    ranges and $\le 64a r = o(p_0)$ on narrow groups (Lemma~\ref{lem:adv-clock}(2)).
    Lemma~\ref{lem:adv-visit-masks}(4a) ($\eta = 1/64$, small
    $\kappa, \delta_{\mathrm{prob}}, \xi'$) removes $\le |\widetilde{M}_{j, D}|/128$
    per endpoint and enforces $\sum_{e\text{ in epoch}} j_e p_{e, c} \le 1/64$.
  \item \emph{Bars and vetoes:} Permanent bars remove $o(|\widetilde{M}_{j, D}|)$
    on full ranges and $\le |\widetilde{M}_{j, D}|/64 + O(JYL) = (1/64 + o(1))|\widetilde{M}_{j, D}|$
    on narrow groups; Case~1/2 vetoes remove $o(|\widetilde{M}_{j, D}|)$
    (Lemma~\ref{lem:adv-we-critical}(2)); departure veto removes
    $< \delta = o(p_0)$ (Lemma~\ref{lem:adv-departure}(1)).
\end{itemize}
Both endpoints remove $< |\widetilde{M}_{j, D}|/16$ on a full range and
$< |\widetilde{M}_{j, D}|/8$ on a narrow group, leaving
$\ge |\widetilde{M}_{j, D}|/16$ after the directed code (and
$\ge \frac{7}{8}|\widetilde{M}_{j, D}|$ on crossing/narrow proposals). Two
instances of Theorem~\ref{thm:adv-psf} ($1/8$ each) and
Lemma~\ref{lem:adv-singleton}(1) ($o(p_0)$) leave a menu of size
$p_* = \Omega(p_0) = \Omega(\pi P_{\mathrm{grp}}/m_{\mathrm{cell}})$
($\Omega(\pi p_N)$ on full ranges), proving~(2).

\paragraph{Step 2: Forest legality.}
Private inter-position and inter-stage colors have outdegree $\le 1$ and
strictly decreasing arrival times, forming forests (Lemma~\ref{lem:adv-departure}(4)).
In each stage $s$ and parity pool, mergers join distinct unissued roots of
unfrozen trees, and midpoint elections pass at most one first crosser per tree
while barring others and freezing lower actions. Every main-color edge of stage
$s$ lies in $[s_e, s_{e+1})$ (crossings of $s_{e+1}$ use the $64a$ palette,
$z_e \ge g > l$ excludes the trailing strip, and departure enforces
$r_v \ge s_{e+1}$ and settles stage-$s$ designations before stage $s+1$). Thus
$h_{\mathrm{ovl}} = 0$, and Lemma~\ref{lem:adv-departure}(3) gives global forest
legality, proving~(1).

\paragraph{Step 3: Large-set excess.}
On each stage and parity pool, apply Lemma~\ref{lem:adv-discovery} at
$t = \lceil X^3\rceil$ with Lemma~\ref{lem:adv-we-critical}(1),(5)
($b' = B_{\mathrm{inv}} = o(L)$, $\log_2(2 N_0^{\mathrm{vis}}) = O(gT)$,
$D_s = o(L)$). For discovery descriptions $(l_0, m')$ ($n' = l_0 + m'$), apply
Lemma~\ref{lem:adv-remote-triples} with $p_* = \Omega(p_0)$, $\eta = 1/64$
($\sum p_{e, c} \le \sum j_e p_{e, c} \le 1/64$), $S_0 = u P'$,
$F' = C_0(X l_0 + gT n')$, and $M = g^{0.005}$. Since
$M a u P'/p_* = O(C' g^{0.9841} T) = o(gT)$ and $M a/p_* = o(1)$,
Lemma~\ref{lem:adv-remote-triples}(2) bounds the numerator by $O(F')$; dividing
by $\log_2 M = 0.005\log_2 g$ yields, except with probability $2^{-\Omega(X)}$,
at most $A_0 l_0 + A_1 m'$ hits with $A_0 = O(X)$ and
$A_1 \le C_{\mathrm{rem}} gT/\log_2 g$, where $C_{\mathrm{rem}}$ is fixed
before $C_L$ (neither $M_F$ nor visibility lists depend on $C_L$). Setting $C_L \ge 2 C_{\mathrm{rem}} / (1 - 2/\mathrm{e})$ gives
$A_1 / (1 - 2/\mathrm{e}) \le L/2$, while
$b' + D_s + 1 + A_0 / (\lceil X^3\rceil (1 - 2/\mathrm{e})) = o(L)$, so
Lemma~\ref{lem:adv-discovery} (plus $1$ for any putative violating merger) gives
$\excop(S) \le L|S|$, proving~(3).

\paragraph{Step 4: Separated cut residues and rank-volume closure.}
Since unused gaps have width $\Omega(m_{\mathrm{cell}} g) \gg \operatorname{poly}(J)$
and only $\operatorname{poly}(J)$ cut families exist across
$\operatorname{poly}(J)$ concurrent wide groups, all internal stream and
election cuts sit at distinct nearby residues outside reserved external strips,
keeping $m_{\mathrm{cut}} = O(1)$ (visit-top steps add no cuts). The group's
non-physical charges total $o(F)$: physical links ($2^{-\Omega(J)} F$,
Lemma~\ref{lem:adv-clock}(6a)), holder demands ($2^{-\Omega(J)} F$,
Lemma~\ref{lem:adv-clock}(4b)), synchronizing demands ($o(F)$,
Lemma~\ref{lem:adv-two-anchor}(3)), paid-tag links ($2^{-\Omega(J)} F$,
Lemma~\ref{lem:adv-queues}), rank-cut pressures ($O(1/Y) F = o(F)$,
Lemma~\ref{lem:adv-rankcut}(1), $C_2 = Y$, $m_{\mathrm{cut}} = O(1)$, combined
across concurrent groups), and departure floors ($4\cdot 2^{-100J} F = o(F)$,
Lemma~\ref{lem:adv-volume}(1a), as $\excop_s(S) \le 2L|S| \le \frac{1}{4}\delta|S|$
for $C_\delta \ge 8$). Under~\eqref{eq:adv-vol-budget},
Lemma~\ref{lem:adv-volume}(2) rules out overflow and rank $4X$, proving~(4).

\paragraph{Step 5: Acyclic constant hierarchy and update order.}
Fix constants strictly in order:
(1)~$C_{\mathrm{phys}}, C_{\mathrm{hold}}$ (Lemma~\ref{lem:adv-clock});
(2)~$C_{\min}, C_2^{\mathrm{anc}}, C, C_3$ (Lemma~\ref{lem:adv-two-anchor}),
$C_6, C_{\mathrm{ep}}, C_{\mathrm{top}}, C_{\mathrm{in}}, C_F, C_b$
(Lemma~\ref{lem:adv-we-classes}), $C_g, C_d$, and
$C_1, C_2^{\mathrm{ovl}} = 128 C_1$ (Lemma~\ref{lem:adv-ovl-inventory});
(3)~$C_h, C_A, C_D$ and paid-link allowance (Lemma~\ref{lem:adv-queues}(6)),
then $C_5$ (Lemma~\ref{lem:adv-we-critical}(3));
(4)~$\kappa, \delta_{\mathrm{prob}}, \xi'$ (Lemma~\ref{lem:adv-visit-masks}(4a)),
then filter constants (Theorem~\ref{thm:adv-psf}, Lemma~\ref{lem:adv-singleton});
(5)~discovery/remote-triple constants (including $C_{\mathrm{rem}}$), then
$C_L \ge \max(1, 2 C_{\mathrm{rem}} / (1 - 2/\mathrm{e}))$ and $C_\delta \ge 8$;
(6)~$C_P$ (fitting reservations), $C'$ (making cross-stage misses $\le p_0/128$;
enlarging $C'$ adds $O(1)$ start bits and is absorbed in $M a u P'/p_* = o(gT)$),
and small $c_R, c_0$;
(7)~large $X$.

Updates run in strict first-failure order per arrival: classify by pre-insertion
ranks; route inter-position, inter-stage, or unequal-label copies; sample
equal-initial-label copies from the pre-draw menu; check deterministic leaf
bounds (Theorem~\ref{thm:adv-psf}) and pre-draw common-class cap
(Lemma~\ref{lem:adv-we-classes}) before paid-list overflow
(Lemma~\ref{lem:adv-queues}(6)) and queue updates; check $\excop(S) \le L|S|$
before rank-cut pressures; update departures; run multi-round cleanup
(Lemma~\ref{lem:adv-rankcut}(2)) with all links and frozen completion; at the
settled state, update visible lists, $D_1, K, \mathcal{A}(v)$, displacement
records, and reservations; finally process newly reached position-label
thresholds in order (freezing ownership, greedy number, fresh
$R_{\mathrm{word}}$-bit word, two-anchor and criticality stops). Over
$k_{\mathrm{stg}}$ stages and both parities, total failure probability is
$\operatorname{poly}(X)\cdot 2^{-\Omega(X)} = 2^{-\Omega(X)}$.
\end{proof}

\section{Bounded-delay voting, two-release headers, direct bands, and weighted epochs}\label{sec:tight-voting}

This section develops the asymmetric voting filters, two-cut adjudication machinery, and three routing subsystems of Part~IV. We adopt the Part~IV standing conventions (\eqref{eq:adv-params}, Lemma~\ref{lem:game}, and sufficiently large~$X$; allowing $a \ge 1$ where stated locally), and set $q_0 := \Pow(q) = \Pow(\sqrt{X/J}) = \Theta(q)$ (reserving $V$ for the vertex set) and $F := \sum_{v \in V} 2^{r_v}$. Two elementary utilities are used repeatedly:
\begin{itemize}
  \item \emph{Last-state per-band degree:} on the shared physical rank process with cap $4X$ (Lemma~\ref{lem:adv-clock}), any gap band $[g_1, g_2)$ has maximum physical degree at most $A_{\mathrm{bd}}(4X+1)2^{g_2}$, and passing all copies of pre-insertion gap below $H$ yields maximum degree at most $A_{\mathrm{bd}}(4X+1)2^H$ (Lemma~\ref{lem:adv-clock}(5a)--(5b)). Thus any dyad $[b, 2b)$ with $b \ge c_g J$ and $a \le X^{C_a}$ has log-degree $O(b)$, so permanent symmetric physical links of allowance $C_{\mathrm{ph}} b$ (for large fixed $C_{\mathrm{ph}}$) incur total rank-volume cost $2^{-\Omega(b)} F = o(F)$ by Lemma~\ref{lem:adv-clock}(4c).
  \item \emph{Unissued-root private palettes:} on any substream of directed copies $x \to y$ ($x \neq y$) with at most $D_{\mathrm{priv}}$ issues per vertex, $2 D_{\mathrm{priv}} + 1$ colors maintain global forests: assign $x \to y$ any color previously issued by neither $x$ nor $y$, and mark it issued at $x$ (keeping $y$ unissued). Each color has outdegree at most $1$, hence at most one unissued vertex per component, so every edge joins distinct components.
\end{itemize}

Section~\ref{subsec:tv-asym} proves two immediate-certification asymmetric star filters (single-link and batched); Section~\ref{subsec:tv-delay} gives current-rank certificates and the bounded-delay voting filter (Algorithm~\ref{alg:tight-bounded-delay}, Theorem~\ref{thm:tight-bounded-delay}), removing the physical log-degree from the losing side. Section~\ref{subsec:tv-cuts} packages piece-top direct bars, two-cut adjudication, and physical-star projection (Lemma~\ref{lem:tight-voting-cuts}); Section~\ref{subsec:tv-weighted} upgrades Theorem~\ref{thm:adv-weighted-group} to $Z_{\mathrm{eff}} = \log_2 g$ and $2 \le a \le g^{0.0001}$ (Corollary~\ref{cor:tight-weighted-logg}). Finally, Sections~\ref{subsec:tv-two-release} and~\ref{subsec:tv-direct} assemble two deterministic $O(aq)$-color subsystems: two-release-time unequal-header routing on $g \le \lambda \le g X^{0.001}$ (Theorem~\ref{thm:tight-two-release}) and direct-band delayed-vote routing on $\lambda \ge E = 2^{1 + \lfloor 0.25004 \log_2 X \rfloor}$ (Theorem~\ref{thm:tight-direct-bands}).

\subsection{Asymmetric and batched star filters}\label{subsec:tv-asym}

We work in the immediate-certification physical star game of Theorem~\ref{thm:adv-psf}: a finite adaptive sequence of directed issues $x \to y$ arrives from a loopless multigraph of arboricity at most $a \ge 1$ and maximum degree at most $\Delta$ (with multiplicities), at most $D$ issues per issuer. Each issue presents a menu of at least $p \ge 1$ distinct colors, each assigning the copy to a specified permanent single-color \emph{batch} at center $y$ with distinct issuers; every earlier copy belongs to at most one offered option. Direction, menu, and batch identifiers precede the answer, external steps may interleave arbitrarily, and hypotheses apply to the tested subsequence.

Unlike Theorem~\ref{thm:adv-psf}, the next lemma charges $a D M / p$ solely to one designated set $U$, allowing a larger multiplier $M$ when $U$ has a higher allowance than~$S$.

\begin{lemma}[Asymmetric star filter]\label{lem:tight-asym-star}
In the star game above, given (possibly overlapping) issuer sets $S, U$, a \emph{selected link} pairs a draw's issuer with an earlier issuer in the chosen batch, one endpoint in $S$ and one in $U$ (either order), selecting at most one link per draw (an earlier spoke may be reused arbitrarily often). For every $M \ge 2$, a deterministic online filter deleting at most $1/8$ of each initial menu guarantees that along every history of surviving answers, simultaneously at every prefix and for all $S, U$ and selections (possibly depending on the full history), the number $m$ of selected links satisfies
\begin{equation}\label{eq:tv-asym-star}
  m \le C \left[
    \left(a + \frac{\ln(2 + \Delta)}{\ln M}\right)(|S| + |U|)
    + \frac{a D M}{p}\,|U|
  \right]
\end{equation}
for an absolute constant $C > 0$; replacing $1/8$ by any fixed $\rho \in (0, 1)$ changes only~$C$.
\end{lemma}

\begin{proof}
Treat $\rho = 1/8$ (general $\rho$ replaces $8$ by $1/\rho$). If no such filter satisfies~\eqref{eq:tv-asym-star} for $C$ chosen below, backward induction on the finite game tree (as in Theorem~\ref{thm:adv-psf}) yields a finite losing decision tree $\mathcal{T}$: external nodes have one deterministic losing continuation, each choice node $u$ ($x \to y$) has a set $\mathcal{C}(u)$ of strictly more than $p/8$ losing answers, and each leaf carries witness sets $S, U$ and $m$ links strictly violating~\eqref{eq:tv-asym-star}. At each leaf set $W := S \cup U$, $s := |W| \ge 1$, and tag each $v \in W$ by its membership in $S \setminus U$, $U \setminus S$, or $S \cap U$.

\paragraph{Reweighted path law and reverse cutting.}
Apply Lemma~\ref{lem:adv-reweight} to $\mathcal{T}$ with $X_u := \ind_{\{x \in W\}}$ at each choice node $u$ on $x \to y$ (ignoring tags). For leaf-measurable $E$ and pre-step-$t$ history $\mathcal{F}_{t-1}$, put $p_E := \Prb(E \mid \mathcal{F}_{t-1})$ and $q_E(c) := \Prb(c_t = c \mid E, \mathcal{F}_{t-1})$ when $p_E > 0$, abbreviating $p_v := p_{\{v \in W\}}$ and $q_v := q_{\{v \in W\}}$. At every reached $u$ on $x \to y$ with $p_x > 0$,
\begin{equation}\label{eq:tv-asym-unif}
  q_x(c) \le \frac{8}{p} \qquad \text{for every } c \in \mathcal{C}(u).
\end{equation}

On each leaf, let $G_0 \subseteq \dots \subseteq G_T$ be the growing multigraph on $W$ of selected links through step $t$ (at most one per step). For a large absolute constant $C_0 \ge 1$, set
\[
  H := \ln(2 + \Delta), \qquad
  K := C_0\!\left(1 + \frac{H}{\ln M}\right), \qquad
  d(v) := 1 + \frac{\degop_{G_T}(v)}{K} \quad (v \in W),
\]
and apply Lemma~\ref{lem:adv-reverse-cut} ($\varepsilon = 1/8$). At most $m/8 + O(Ks)$ links are unretained, and at most $s - 1$ retained links merge distinct components of the retained subgraph $F_{t-1}$; every remaining retained link at step $t$ lies inside one component of $F_{t-1}$, hence inside one block of $\mathcal{P}_{t-1}$. Orient the spanning forest of merging retained links toward one deterministic root per final tree, giving each prefix component of $F_{t-1}$ its induced root.

\paragraph{Edge and tagged rooted-component information.}
Set $\phi(z) := \ln z + 1/z - 1 \ge 0$ ($z > 0$). Right after draw $t$ on $x \to y$, list all candidate pairs $\{x, z\}$ joining this copy to earlier copies $z \to y$ at $y$ (selected or not, reusing earlier copies freely). Each vertex $v$ issues at most $\Delta$ copies, each paired with at most $\Delta$ earlier and at most $\Delta$ later copies at the same center, giving at most $L_{\max} \le 2\Delta^2 \le \mathrm{e}^{2H}$ incident candidate occurrences. Lemma~\ref{lem:adv-edge-info} ($w_v \equiv 1$, $\alpha = 2H$) bounds total expected edge $\phi$-charge over strictly later observations by $4H\,\Exp[m] + \Exp[s] = O(H)\,\Exp[m + s]$, and with $f_t(v) := \ln q_v(c_t)$ lower-bounds the step-$t$ charge by $\frac{1}{6}\sum_{uv \in E(G_{t-1})} \min\{|f_t(u) - f_t(v)|, (f_t(u) - f_t(v))^2\}$. Since $M \ge 2$, Lemma~\ref{lem:adv-oscillation} implies that if $\max_{v \in C} f_t(v) - \min_{v \in C} f_t(v) \ge \frac{1}{2}\ln M$ on some $C \in \mathcal{P}_{t-1}$, then step $t$ incurs charge $\Omega(K \ln M)$.

Next, adapt Lemma~\ref{lem:adv-rooted-comp} to carry retrospective tags without exposing them online. Encode each realized component of $F_{t-1}$ as $A = (V_A, r(A), \tau_A)$ with induced root $r(A) \in V_A$ and tags $\tau_A : V_A \to \{1, 2, 3\}$, and define
\[
  \Phi := \sum_{A :\, p_A > 0} p_A \ln\frac{p_{r(A)}}{p_A} \ge 0,
\]
using the \emph{untagged} probability $p_{r(A)} \ge p_A$. At the root, $F_0$ consists of tagged singletons, so $\Phi_0 = \sum_v \sum_{\tau=1}^3 p_{v,\tau} \ln(p_v / p_{v,\tau}) \le (\ln 3)\sum_v p_v = (\ln 3)\,\Exp[s]$. At observation $t$, Bayes' rule lowers $\Phi$ in expectation by $\sum_A p_A\,\mathrm{KL}(q_A \| q_{r(A)})$, dominating the expected sum of $\phi(q_A(c_t)/q_{r(A)}(c_t))$ over realized $A$. Afterward, process step $t$'s candidate links in a fixed $\mathcal{F}_t$-measurable order. Persistence adds at most $2\,\Exp[s]$ overall as in Lemma~\ref{lem:adv-rooted-comp}. Merging $A \ni u$ (surviving root $r(A)$) and $B \ni z$ (losing root $r(B) = z$) uniquely determines $C = (V_A \cup V_B, r(A), \tau_A \cup \tau_B)$; with conditional merger mass $t_{\mathrm{m}} > 0$, since $p_C^+ \ge t_{\mathrm{m}}$ and $\ln \xi \le \xi$,
\[
  t_{\mathrm{m}} \ln\frac{p_A p_B}{p_z p_C^+}
  \le t_{\mathrm{m}} \ln\frac{p_A p_B}{p_z t_{\mathrm{m}}}
  \le 2H\, t_{\mathrm{m}} + \mathrm{e}^{-2H} \frac{p_A p_B}{p_z}.
\]
By disjointness of realized components, $\sum_{A :\, u \in V_A} p_A \le p_u$ and $\sum_{B :\, r(B) = z} p_B \le p_z$, so baselines sum to at most $\mathrm{e}^{-2H}(p_u + p_z)$ over both orientations. Over all $L_{\max} \le \mathrm{e}^{2H}$ incident candidates and at most $s - 1$ mergers, the total expected rooted $\phi$-charge is at most $(\ln 3 + 2H + 3)\,\Exp[s] = O(H)\,\Exp[s]$.

\paragraph{Counting the remaining hits.}
Consider a remaining retained selected link at step $t$ ($x \to y$, answer $c = c_t$), and let $A$ be the realized tagged component of $F_{t-1}$ containing both $x$ and its earlier partner (on any positive-probability realization, $q_A(c), q_{r(A)}(c), q_x(c) > 0$).

If $q_A(c) > 8M/p$, then~\eqref{eq:tv-asym-unif} gives $\ln q_A(c) - \ln q_x(c) > \ln M$, so either $\ln q_A(c) - \ln q_{r(A)}(c) > \frac{1}{2}\ln M$ or $\ln q_{r(A)}(c) - \ln q_x(c) > \frac{1}{2}\ln M$. In the first subcase, $q_A(c)/q_{r(A)}(c) > \sqrt{M} \ge \sqrt{2}$ gives $\phi(q_A(c)/q_{r(A)}(c)) = \Omega(\ln M)$ (as $\inf_{z \ge \sqrt{2}} \phi(z)/\ln z > 0$). In the second, $f_t(r(A)) - f_t(x) > \frac{1}{2}\ln M$ inside $A$'s block of $\mathcal{P}_{t-1}$ incurs edge $\phi$-charge $\Omega(K \ln M)$ at step~$t$. At most one link is selected per draw, so these contribute at most
\[
  O\!\left(\frac{H}{\ln M}\right)\Exp[s]
  + O\!\left(\frac{H}{K \ln M}\right)\Exp[m + s]
  = O(K)\,\Exp[s] + O(C_0^{-1})\,\Exp[m + s]
\]
in expectation.

If instead $q_A(c) \le 8M/p$, condition on $\mathcal{F}_{t-1}$ and the realized $A$ (if $x \notin W$, no link occurs). Then $x$'s tag and $A \cap S, A \cap U$ are fixed, determining the counts $n_S(A, y), n_U(A, y)$ of earlier copies at $y$ from $A \cap S, A \cap U$ appearing in offered options. Because every earlier copy belongs to at most one option, the conditional probability of a counted low-probability link is at most
\begin{equation}\label{eq:tv-asym-low}
  \ind_{\{x \in S\}}\min\!\left(1,\, \frac{8M\, n_U(A, y)}{p}\right)
  + \ind_{\{x \in U\}}\min\!\left(1,\, \frac{8M\, n_S(A, y)}{p}\right).
\end{equation}
Averaging over disjoint realized $A$, we bound the sum of~\eqref{eq:tv-asym-low} over all draws deterministically on each realized leaf:
\begin{itemize}
  \item For the first term, orient the realized multigraph offline with outdegree at most $a$. Copies $x \to y$ ($x \in S$) oriented out of $x$ contribute at most $a|S|$; those oriented out of $y$ pay $8M\, n_U(A, y)/p$, charging each of the at most $D|U|$ issues from $U$ at most $a$ times, for at most $8a D M |U|/p$.
  \item For the second term, let $Y_*$ be the centers receiving at least $2a$ copies from $S$. All such copies lie inside $S \cup Y_*$ with unique centers in $Y_*$, so $2a|Y_*| \le a(|S| + |Y_*|)$ (even if $S \cap Y_* \neq \varnothing$), giving $|Y_*| \le |S|$. Copies from $U$ to $Y_*$ number at most $a(|U| + |Y_*|) \le a(|U| + |S|)$ and pay at most $1$; at $y \notin Y_*$, $n_S(A, y) < 2a$, giving at most $16 a D M |U|/p$ over the at most $D|U|$ issues from~$U$.
\end{itemize}
Adding the $\le m/8 + O(Ks)$ unretained and $\le s - 1$ merging links (with $s \le |S| + |U|$) yields
\[
  \Exp[m] \le \bigl(\tfrac{1}{8} + O(C_0^{-1})\bigr)\Exp[m]
    + O(K + a)\,\Exp[|S| + |U|]
    + O\!\left(\frac{a D M}{p}\right)\Exp[|U|].
\]
Choosing $C_0$ large so that $\frac{1}{8} + O(C_0^{-1}) \le \frac{1}{2}$ and then $C$ large contradicts the violation of~\eqref{eq:tv-asym-star} at every leaf of~$\mathcal{T}$.
\end{proof}

When a winner is issued \emph{after} its losing siblings in a batch, one draw can complete up to $h$ winner--loser incidences; the next lemma extends Lemma~\ref{lem:tight-asym-star} while keeping the $a|S|$ term free of~$h$.

\begin{lemma}[Batched asymmetric star filter]\label{lem:tight-batch-star}
In the star game of Lemma~\ref{lem:tight-asym-star}, fix an integer $h \ge 1$. In each batch, retrospectively select up to $h$ competing children, designating one as \emph{winner} and the rest as \emph{losers} (a winner plus up to $h$ losers follows upon replacing $h$ by $h + 1$). For (possibly overlapping) issuer sets $S, U$, let $I(S, U)$ count all incidences pairing a loser in $S$ with its batch's winner in $U$ (read at a prefix, possibly depending on the full history). For every $M \ge 2$, a deterministic online filter deleting at most $1/8$ of each initial menu guarantees, simultaneously at every prefix and for all $S, U$ and selections,
\begin{equation}\label{eq:tv-batch-star}
\begin{aligned}
  I(S, U) &\le L\,|S| + B\,|U|, \\
  L &= C\!\left(a + h\!\left(1 + \frac{\ln(2 + \Delta)}{\ln M}\right)\right), &
  B &= L + C a h\!\left(1 + \frac{D M}{p}\right)
\end{aligned}
\end{equation}
for an absolute constant $C > 0$ (adjusted only for another fixed $\rho \in (0, 1)$). In particular, if $h \le 64a$, $\ln(2 + \Delta) = O(d J)$, $D/p = J^{O(1)}$, $M = X^{0.05}$, and $2 \le a \le X^{0.01}$ (in particular $2 \le a \le J^{10000}$), then $L = O(ad)$ and $B \le \lceil X^{0.1} \rceil$.
\end{lemma}

\begin{proof}
Repeat the losing-tree, three-tag, and reweighting setup of Lemma~\ref{lem:tight-asym-star} for failure of~\eqref{eq:tv-batch-star}, with $W' := S \cup U$, $m := I(S, U)$, and $q_x(c) \le 8/p$ given $x \in W'$. Build $G_0 \subseteq \dots \subseteq G_T$ on $W'$ from all selected winner--loser links, adding each at the step $t$ of its later physical spoke ($\le h$ links per step; $\le 1$ when the later spoke is a loser). Make four changes to Lemma~\ref{lem:tight-asym-star}:
\begin{enumerate}
  \item With $H := \ln(2 + \Delta)$, set $K := C_1 h(1 + H/\ln M)$ and $d(v) := 1 + \degop_{G_T}(v)/K$. Run the reverse sparse-cut decomposition one whole update at a time: after stabilizing $\mathcal{P}_t$ on $G_t$, retain each step-$t$ edge iff both endpoints share a block of $\mathcal{P}_t$, then delete all $\le h$ step-$t$ edges before continuing to $t - 1$. The same halving-charge, H\"older, and Young calculation as Lemma~\ref{lem:adv-reverse-cut}(3) gives at most $m/8 + O(K)|W'|$ unretained links. Forward, discard every update having a retained edge joining distinct components of $F_{t-1}$, removing at most $h(|W'| - 1)$ links; every remaining retained link at step $t$ lies in one component of $F_{t-1}$, hence one block of $\mathcal{P}_{t-1}$.
  \item In the tagged rooted-component potential, process step $t$'s candidate links in a fixed $\mathcal{F}_t$-measurable order with no intervening observation (same induced roots and $L_{\max} \le 2\Delta^2$), giving expected rooted $\phi$-charge $O(H)\,\Exp[|W'|]$. The edge $\phi$-charge (Lemma~\ref{lem:adv-edge-info} handles batches verbatim) gives $O(H)\,\Exp[m + |W'|]$.
  \item When $q_A(c) > 8M/p$, one draw's rooted $\phi$-charge $\Omega(\ln M)$ or oscillation energy $\Omega(K \ln M)$ pays for up to $h$ links, contributing at most $O(h H / \ln M)\,\Exp[|W'|] + O(h H / (K \ln M))\,\Exp[m + |W'|] = O(K)\,\Exp[|W'|] + O(C_1^{-1})\,\Exp[m + |W'|]$ in expectation.
  \item When $q_A(c) \le 8M/p$, conditioned on $\mathcal{F}_{t-1}$ and the realized $A$ of $x$ in $F_{t-1}$ (with $n_S, n_U$ as before; zero if $x \notin W'$), each option adds at most $1$ link if $x \in S$ (loser) and at most $h$ if $x \in U$ (winner), so the conditional expected count at draw $t$ is at most
  \[
    \ind_{\{x \in S\}}\min\!\left(1,\, \frac{8M n_U}{p}\right)
    + \ind_{\{x \in U\}}\min\!\left(h,\, \frac{8M n_S}{p}\right).
  \]
  On each realized leaf, the first term is at most $a|S| + 8a D M |U|/p$ as before. For the second, let $Y_*$ be the centers receiving at least $2ah$ copies from $S$; then $2ah|Y_*| \le a(|S| + |Y_*|)$ yields $h|Y_*| \le (2h - 1)|Y_*| \le |S|$. Copies from $U$ to $Y_*$ contribute at most $h \cdot a(|U| + |Y_*|) \le ah|U| + a|S|$, and $y \notin Y_*$ ($n_S < 2ah$) contribute at most $16 a h D M |U|/p$.
\end{enumerate}
Summing, taking $C_1$ large to absorb $(\frac{1}{8} + O(C_1^{-1}))\Exp[m]$, and then taking $C$ large yields a contradiction, proving~\eqref{eq:tv-batch-star}. Substitution gives the specialization.
\end{proof}

\subsection{Current-rank certificates and the bounded-delay voting filter}\label{subsec:tv-delay}

Lemma~\ref{lem:tight-batch-star} pays $\ln(2 + \Delta)/\ln M$ per loser, which is too large when $\ln(2 + \Delta)$ scales with the gap width $G$. To remove $\ln(2 + \Delta)$ from the losing side, we first record two bounds on \emph{current-rank certificates}.

\begin{lemma}[Current-rank certificates]\label{lem:tight-current-cert}
On the shared physical rank process of Lemma~\ref{lem:adv-clock} with cap $r_{\mathrm{cap}} \le 4X$, permanently \emph{certify} each directed issue $x \to y$ ($r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}} < r_{\mathrm{cap}}$) at the first instant---in individual unit-step order, including intermediate cleanup states---when $x$ reaches the \emph{current} rank of $y$, provided $r_y < r_{\mathrm{cap}}$ then (optionally halting new certifications after a specified piece or epoch top). Along every history (with arbitrary interleaved rules):
\begin{enumerate}
  \item \emph{(Pending-spoke cap and early crossing)} At every round boundary (in particular, every pre-proposal state), each $x$ with $r_x < r_{\mathrm{cap}}$ has at most $32a \le A_{\mathrm{bd}}$ uncertified issues; at every intermediate state between unit increments (with $r_x < r_{\mathrm{cap}}$), it has at most $A_{\mathrm{bd}} = 64a$ (at most $A_{\mathrm{bd}} + 1$ allowing a newly arriving copy). Moreover, if $x$ crosses an integer $b \le r_{\mathrm{cap}}$ strictly before $y$ in individual unit-step order, then $x \to y$ certifies at or before $x$'s step from $b - 1$ to~$b$.
  \item \emph{(Certified-spoke cap per center)} For every $y$ and integer $r \in \{0, \ldots, r_{\mathrm{cap}} - 1\}$, at most $A_{\mathrm{bd}} = 64a$ issues $x \to y$ certify while $r_y = r$. Hence $y$ accumulates at most $A_{\mathrm{bd}}\, r_{\mathrm{cap}} \le 4 A_{\mathrm{bd}} X = O(aX)$ certified spokes overall.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), every uncertified $x \to y$ has $r_x < r_y$ and thus contributes $1$ to $\Lambda_x / w_x$, so Lemma~\ref{lem:adv-clock}(1) gives the count bounds. If $x$ steps from $b - 1$ to $b$ while $r_y \le b - 1$, then since $r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}}$ and ranks advance by unit steps, $x$ already reached $r_y$ at or before rank $b - 1 < r_{\mathrm{cap}}$, so $x \to y$ is certified.

For~(2), immediately after the last certification of an issue $x \to y$ while $r_y = r < r_{\mathrm{cap}}$, monotonicity gives $r_x \ge r = r_y$ for every such issuer $x$, so each contributes $1$ to $\Lambda_y / w_y \le A_{\mathrm{bd}}$ by Lemma~\ref{lem:adv-clock}(1). Summing over $r \in \{0, \ldots, r_{\mathrm{cap}} - 1\}$ completes the proof.
\end{proof}

We now define the \emph{bounded-delay physical trial}. Fix constants $C_a, C_D, C_g, C_0 \ge 1$ and assume $1 \le a \le X^{C_a}$. Through any tested prefix of a finite adaptive game on the shared physical rank process (Lemma~\ref{lem:adv-clock}, cap $r_{\mathrm{cap}} = 4X$):
\begin{enumerate}
  \item[(H1)] The physical multigraph has arboricity at most $a$; ranks are nondecreasing in $[0, 4X]$ with unit increments and normalized load at most $A_{\mathrm{bd}} = 64a$ even between unit increments, so each integer boundary at a site is crossed by at most $A_{\mathrm{bd}}$ incident copies before that site crosses it (Lemma~\ref{lem:adv-clock}(1)--(2)).
  \item[(H2)] A tested subfamily of issues $x \to y$ ($r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}}$) has pre-insertion gap at least $g \ge 1$, at most $D \le X^{C_D}$ tested issues per issuer, and physical log-degree $\ln(2 + \Delta) \le C_g(G + J)$ for a parameter $G \ge g$. Every tested copy obeys $|r_x - r_y| \le C_0 G$ after cleanup (at pre-proposal states; the pre-insertion gap may exceed $C_0 G$).
  \item[(H3)] Each initial menu has at least $p \ge 1$ distinct colors, assigning the issue to a specified permanent batch at $y$ with distinct issuers; every earlier tested spoke at $y$ belongs to at most one offered option. Direction, menu, and batch identifiers precede the answer; other proposals may interleave arbitrarily.
  \item[(H4)] Each tested issue is certified permanently via Lemma~\ref{lem:tight-current-cert} (halting at $4X$ or an optional piece top).
\end{enumerate}

In each batch, retrospectively choose a winner and at most $h \le 64a$ other children as losers, all certified. Given an integer $L \ge 1$, a certified winner is \emph{short-certified} if its issuer's rank rose by at most $L$ from issue to certification (losers are unrestricted). Treat losing and winning roles as disjoint copies of $V$; for sets $S$ (losing roles) and $U$ (winning roles), let $I(S, U)$ count selected incidences pairing a loser in $S$ with a short-certified winner in $U$ (all selections may depend on the terminal history).

To keep $\ln(2 + \Delta) = O(G + J)$ off the losing side, we represent each loser by its \emph{first disclosed winner} $\alpha(v)$ and track posterior information on a multigraph over $U$ alone. Algorithm~\ref{alg:tight-bounded-delay} specifies the two-order filter and its update schedule.

\begin{algbox}{alg:tight-bounded-delay}{Bounded-delay voting filter and two-order update schedule}
\AlgInput{Parameters $M \ge 2$, $L \ge 1$, $g \le G$, $D$, $p$; thresholds $B_S, B_U$ of~\eqref{eq:tv-bd-bound}; adaptive stream obeying~(H1)--(H4).}
\AlgState{Current history $\mathcal{H}$; permanent current-rank certificates (Lemma~\ref{lem:tight-current-cert}). For $\mathrm{ord} \in \{\mathrm{lose}, \mathrm{win}\}$, define $\mathrm{ord}$-\emph{winning} inductively from leaves: a leaf is $\mathrm{ord}$-winning iff every prefix obeys $I_{\mathrm{ord}}(S, U) \le \frac{1}{2} B_S |S| + \frac{1}{2} B_U |U|$ for all $S, U$ and eligible $\mathrm{ord}$-selections ($\mathrm{lose}$: loser's issue is later; $\mathrm{win}$: winner's issue is later); an external node is $\mathrm{ord}$-winning iff all continuations are; a tested proposal with initial menu $\mathcal{M}$ is $\mathrm{ord}$-winning iff at most $|\mathcal{M}|/16$ colors $c \in \mathcal{M}$ lead to a non-$\mathrm{ord}$-winning child.}
\AlgRuleSep
\AlgLine{\kw{on} tested proposal $x \to y$ with initial menu $\mathcal{M}$ ($|\mathcal{M}| \ge p$) \kw{do}}
\begin{algblock}
  \AlgLine{Let $\mathcal{F}_{\mathrm{lose}} \subseteq \mathcal{M}$ be the colors leading to non-$\mathrm{lose}$-winning children. \AlgComment{$|\mathcal{F}_{\mathrm{lose}}| \le |\mathcal{M}|/16$}}
  \AlgLine{Let $\mathcal{F}_{\mathrm{win}} \subseteq \mathcal{M}$ be the colors leading to non-$\mathrm{win}$-winning children. \AlgComment{$|\mathcal{F}_{\mathrm{win}}| \le |\mathcal{M}|/16$}}
  \AlgLine{\kw{return} surviving menu $\mathcal{M}' := \mathcal{M} \setminus (\mathcal{F}_{\mathrm{lose}} \cup \mathcal{F}_{\mathrm{win}})$. \AlgComment{$|\mathcal{M}'| \ge \frac{7}{8}|\mathcal{M}|$}}
\end{algblock}
\AlgLine{\kw{on} irrevocable answer $c \in \mathcal{M}'$ and subsequent rank cleanup \kw{do}}
\begin{algblock}
  \AlgLine{Record the batch membership of $x \to y$ at $y$ (completing any newly formed same-batch pairs).}
  \AlgLine{Execute unit-step rank increments; at each unit step where an uncertified issue $u \to z$ reaches $r_u = r_z < 4X$ (and within any piece top), permanently certify $u \to z$.}
  \AlgLine{In the analysis filtration, process first all candidate same-batch pairs completed by answer $c$, and then (before the next proposal, in fixed observed index order) all candidate \emph{disclosures} newly enabled by this update:}
  \begin{algblock}
    \AlgLine{\emph{Later-losing order ($\mathrm{lose}$):} disclose a same-batch pair $(v, i)$ (winner $i$ issued before loser $v$) when \emph{both} $i \to y$ and $v \to y$ are certified.}
    \AlgLine{\emph{Later-winning order ($\mathrm{win}$):} disclose a same-batch pair $(v, i)$ (loser $v$ issued before winner $i$) at the later of $i$'s issue and $v$'s certification.}
  \end{algblock}
\end{algblock}
\end{algbox}

\begin{theorem}[Bounded-delay asymmetric star filter]\label{thm:tight-bounded-delay}
In the bounded-delay physical trial~\emph{(H1)--(H4)} with $1 \le a \le X^{C_a}$, $D \le X^{C_D}$, $h \le 64a$, and integer $L \ge 1$:
\begin{enumerate}
  \item \emph{(General bounded-delay bound)} For every $M \ge 2$, Algorithm~\ref{alg:tight-bounded-delay} is a well-defined deterministic online filter deleting at most $1/8$ of each initial menu such that along every history of surviving answers, simultaneously at every prefix and for all $S, U$ and retrospective selections using only short-certified winners,
  \begin{equation}\label{eq:tv-bd-bound}
  \begin{aligned}
    I(S, U) &\le B_S\,|S| + B_U\,|U|, \\
    B_S &= C a\!\left(1 + \frac{L + G}{g} + \frac{J}{\ln M}\right), \\
    B_U &= C a\!\left(1 + \frac{G + J}{\ln M} + a\!\left(1 + \frac{D M}{p}\right)\right),
  \end{aligned}
  \end{equation}
  where $C > 0$ depends only on $C_a, C_D, C_g, C_0$ (a smaller fixed deletion fraction $\rho \in (0, 1)$ changes only~$C$).
  \item \emph{(Unrestricted winner delay when non-lagging)} Restricting to incidences where either the winner's issue is later than the loser's, or the winner certifies at or before the loser's certification, the term $(L + G)/g$ may be dropped from $B_S$ and the winner need not be short-certified.
  \item \emph{(Exclusion count for long winners)} If all counted tested issues and their certifications lie within an interval of $w$ consecutive integer ranks (below $4X$), each vertex issues at most $(A_{\mathrm{bd}} + 1) w / L$ certified copies whose issuer rank advanced by strictly more than $L$ between issue and certification.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(3), if a certified copy $x \to y$ has $x$ advancing by strictly more than $L$ ranks before certification, the first $L$ unit increments of $x$ from its issue rank occur strictly before certification (while $x \to y$ is uncertified) inside the $w$-rank interval. Immediately before each of the at most $w$ increments, Lemma~\ref{lem:tight-current-cert}(1) leaves at most $A_{\mathrm{bd}} + 1$ uncertified issues at $x$ (allowing a newly arriving copy); double-counting yields at most $(A_{\mathrm{bd}} + 1) w / L$.

For~(1) and~(2), call the proposal completing a selected pair a \emph{hit}, and split $I(S, U) = I_{\mathrm{lose}}(S, U) + I_{\mathrm{win}}(S, U)$ by order. Deleting at most $1/16$ per order leaves at least $7/8$ of each menu and preserves both winning properties, so it suffices to show that for each fixed $\mathrm{ord} \in \{\mathrm{lose}, \mathrm{win}\}$ the empty root is $\mathrm{ord}$-winning for large~$C$.

Fix $\mathrm{ord}$. On any realized history with a terminal selection of $m$ incidences of order $\mathrm{ord}$, use the disclosures of Algorithm~\ref{alg:tight-bounded-delay} (lines~9--10):
\begin{itemize}
  \item For $\mathrm{ord} = \mathrm{lose}$, $(v, i)$ is disclosed once both spokes certify. Each role issues at most $D \le X^{C_D}$ copies, and each center accumulates at most $4 A_{\mathrm{bd}} X$ certified copies (Lemma~\ref{lem:tight-current-cert}(2)), giving at most $O(D A_{\mathrm{bd}} X) = X^{O(1)}$ candidate disclosure pairs per role.
  \item For $\mathrm{ord} = \mathrm{win}$, $(v, i)$ is disclosed at the later of $i$'s issue and $v$'s certification. Because $v \to y$ is certified at disclosure, each winning role $i$ still meets at most $O(D A_{\mathrm{bd}} X) = X^{O(1)}$ candidate disclosure pairs. (At $v$, no sharper bound is needed, as we never compare $v$ with $\alpha(v)$ here.)
\end{itemize}
Order same-update disclosures by fixed observed indices. For each $v \in S$ in at least one selected incidence, \emph{activate} $v$ at its first selected disclosure and permanently set its \emph{representative} $\alpha(v) \in U$ to that disclosure's winner ($\alpha(v)$ is retrospective; candidate disclosure lists are observed). A selected hit is \emph{active} if its loser $v$ was activated strictly before the hit's proposal, and \emph{inactive} otherwise.

\paragraph{Step 1: Inactive hits.}
If $\mathrm{ord} = \mathrm{win}$, let $u^*$ be the first selected disclosure of $v \in S$. Every selected hit $(v, i)$ strictly before $u^*$ already has $i$ present, so $v$'s losing spoke was still uncertified just before $u^*$. Each spoke has at most one batch winner, so Lemma~\ref{lem:tight-current-cert}(1) allows at most $A_{\mathrm{bd}}$ strictly earlier hits; $u^*$ adds at most one more (distinct batch issuers; each earlier spoke in at most one option), giving at most $A_{\mathrm{bd}} + 1$.

If $\mathrm{ord} = \mathrm{lose}$, let $u_0$ be the update of the first certification of a selected losing spoke $v \to y_0$ of $v \in S$, with winner $i_0 \to y_0$. As above, at most $A_{\mathrm{bd}} + 1$ selected hits at $v$ occur through $u_0$. If $i_0 \to y_0$ is already certified at $u_0$ (always so in the second clause of~(2)), $(v, i_0)$ is disclosed at $u_0$, activating $v$ with no later inactive hits. Otherwise, let $r_0$ be $i_0$'s rank at its issue $i_0 \to y_0$. While $v$ stays inactive, $i_0 \to y_0$ stays uncertified, so short-certification gives $r_{i_0} \in [r_0, r_0 + L]$, while~(H2) at every subsequent pre-proposal state gives $|r_v - r_{y_0}| \le C_0 G$ and $|r_{i_0} - r_{y_0}| \le C_0 G$; hence
\[
  r_v \in [r_0 - 2 C_0 G,\; r_0 + L + 2 C_0 G].
\]
Each further inactive hit at $v$ is a distinct tested issue $v \to y$ of gap at least $g$, placing its first $g$ integer boundaries $\{r_v + 1, \ldots, r_v + g\}$ in $[r_0 - 2 C_0 G + 1,\, r_0 + L + 2 C_0 G + g]$. By~(H1), each of these $L + 4 C_0 G + g$ boundaries is charged at most $A_{\mathrm{bd}}$ times, leaving at most $A_{\mathrm{bd}}(L + 4 C_0 G + g)/g$ further inactive hits. Thus every $v \in S$ suffers at most
\begin{equation}\label{eq:tv-bd-inactive}
  O\!\left(a\!\left(1 + \frac{L + G}{g}\right)\right)
\end{equation}
inactive hits (at most $A_{\mathrm{bd}} + 1 = O(a)$ in both clauses of~(2)).

\paragraph{Step 2: Losing tree, reweighting, and the winning-role multigraph.}
If the root is not $\mathrm{ord}$-winning, backward induction gives a finite losing decision tree $\mathcal{T}$ as in Lemma~\ref{lem:tight-asym-star}, with $|\mathcal{C}(u)| > p/16$ losing answers at each tested proposal $u$ ($x \to y$) and a violating selection at each leaf. Write $s := |S|$, $u := |U|$, and $m := I_{\mathrm{ord}}(S, U)$. Apply Lemma~\ref{lem:adv-reweight} to $\mathcal{T}$ on the disjoint role universe $S \sqcup U$ with $X_u := \ind_{\{x \in S\}}$ for $\mathrm{ord} = \mathrm{lose}$ and $X_u := \ind_{\{x \in U\}}$ for $\mathrm{ord} = \mathrm{win}$ (writing $p_r, q_r$ for role~$r$). At every reached $u$ on $x \to y$ where $x$'s active role has positive posterior probability,
\begin{equation}\label{eq:tv-bd-unif}
  q_x(c) \le \frac{16}{p} \qquad \text{for every } c \in \mathcal{C}(u).
\end{equation}
(Below, on any positive-probability outcome $c_t = c$, all conditional probabilities of realized events and member roles are strictly positive.)

On each leaf, map every active hit (winner $i \in U$, loser $v \in S$) to an undirected edge $\{i, \alpha(v)\}$ in a growing multigraph $G_0 \subseteq \dots \subseteq G_T$ on $U$, allowing multiplicities and loops ($\alpha(v) = i$); each step adds at most $h$ edges ($\le 1$ for $\mathrm{lose}$). Every candidate edge of step $t$ is listable right \emph{after} $c_t$ by pairing each earlier candidate disclosure $(v, \alpha(v))$ (at some $y'$) with each newly completed same-batch pair $(i, v)$ at $y$. From either endpoint $i$ or $\alpha(v)$, this record follows a four-copy walk $i - y - v - y' - \alpha(v)$ (plus $O(1)$ role/occurrence data); by~(H2) and $1 \le a \le X^{C_a}$, each winning role meets at most $L_{\max}^{\mathrm{edge}} \le \mathrm{e}^H$ candidate edge occurrences, where $H := C_1(G + J)$ for a constant $C_1$ depending only on $C_a, C_D, C_g$.

Apply the batch reverse sparse-cut decomposition of Lemma~\ref{lem:tight-batch-star} to $(G_t)$ on $U$ with
\[
  K := C_2 h\!\left(1 + \frac{H}{\ln M}\right), \qquad
  d(i) := 1 + \frac{\degop_{G_T}(i)}{K} \quad (i \in U),
\]
for a large absolute constant $C_2 \ge 1$. Loops stay inside their endpoint's block and are always retained (adding $2$ to $\degop(i)$, so $\sum_{i \in U} d(i) \le u + 2m/K$). At most $m/8 + O(Ku)$ active edges are unretained, and discarding every update with a retained edge merging distinct components of $F_{t-1}$ removes at most $h(u - 1) \le hu$ active hits. On every surviving active hit at step $t$, both $i$ and $\alpha(v)$ lie in one component of $F_{t-1}$ (hence one block of $\mathcal{P}_{t-1}$). Orient the final merging forest toward one deterministic root per tree and give each prefix component its induced root (processing same-update mergers in fixed $\mathcal{F}_t$-measurable order).

\paragraph{Step 3: Earlier-pair, active-edge, and decorated-component information.}
Apply Lemma~\ref{lem:adv-edge-info} (unit weights on $S \sqcup U$) over strictly later observations twice:
\begin{enumerate}
  \item \emph{Activation pairs ($\mathrm{ord} = \mathrm{lose}$ only):} For each candidate disclosure $(v, i)$, let $E_{v,i}$ be the event that it is $v$'s first selected disclosure (setting $\alpha(v) = i$). Each $v \in S$ realizes at most one such event, and both endpoints have $X^{O(1)} = \mathrm{e}^{O(J)}$ incident candidate disclosures. With $\eta = C_3' J$ large, the total expected charge for $\phi(q_{E_{v,i}}(c)/q_v(c)) + \phi(q_{E_{v,i}}(c)/q_{\alpha(v)}(c))$ is $O(J)\,\Exp[s + u]$.
  \item \emph{Active edges (both orders):} For each non-loop candidate edge $e = \{i, j\}$ listed after draw $t$, let $E_e$ be the event that $e$ enters $G$ at step $t$ (loops contribute zero energy and are omitted). With $L_{\max}^{\mathrm{edge}} \le \mathrm{e}^H$ and $\eta = H$, the total expected charge for $\phi(q_{E_e}(c)/q_i(c)) + \phi(q_{E_e}(c)/q_j(c))$ is $O(H)\,\Exp[m + u]$ (including edges later discarded).
\end{enumerate}
By Lemma~\ref{lem:adv-edge-info}, on a realized answer $c_t = c$, the two endpoint charges of an earlier realized event $E$ on roles $i, j$ dominate $\frac{1}{6}\min\{|\delta_{ij}|, \delta_{ij}^2\}$ where $\delta_{ij} := \ln(q_i(c)/q_j(c))$. Since $M \ge 2$, activation pairs give $\ln(q_{\alpha(v)}(c)/q_v(c)) \ge \frac{1}{3}\ln M$ on at most $O(J/\ln M)\,\Exp[s + u]$ expected hits (in $\mathrm{lose}$, $\le 1$ hit per draw); active edges and Lemma~\ref{lem:adv-oscillation} give charge $\Omega(K \ln M)$ whenever two winning roles in one block of $\mathcal{P}_{t-1}$ differ in $\ln q_\cdot(c)$ by at least $\frac{1}{3}\ln M$, covering at most $O(h H / (K \ln M))\,\Exp[m + u]$ expected hits ($\le h$ hits per draw).

Next, decorate each realized rooted component of $F_{t-1}$ with its activated losers and map $v \mapsto \alpha(v)$, writing $\Gamma = (U_\Gamma, z(\Gamma), S_\Gamma, \alpha_\Gamma)$ ($U_\Gamma \subseteq U$, root $z(\Gamma) \in U_\Gamma$, $S_\Gamma \subseteq S$). On each leaf, realized $\Gamma$ are pairwise disjoint on $U$ and on $S$, partitioning all already-activated losers. Starting from unadorned singleton winners ($\Phi_0 = 0$), set
\[
  \Phi := \sum_{\Gamma :\, p_\Gamma > 0} p_\Gamma \ln\frac{p_{z(\Gamma)}}{p_\Gamma} \ge 0.
\]
Observation $t$ drops $\Phi$ in expectation by $\sum_\Gamma p_\Gamma\,\mathrm{KL}(q_\Gamma \| q_{z(\Gamma)})$. Afterward, process all non-loop candidate edges of step $t$ in fixed $\mathcal{F}_t$-measurable order with $\eta = H$: just as in Lemma~\ref{lem:tight-asym-star}, merging $\Gamma_1 \ni i$ (surviving root $z(\Gamma_1)$) and $\Gamma_2 \ni z$ (losing root $z$) uniquely fixes the merged decoration, and disjointness on $U$ bounds the baselines by $\mathrm{e}^{-H}(p_i + p_z)$; with persistence and at most $u - 1$ mergers, this costs $O(H)\,\Exp[u]$.

Still before the next observation, process each newly enabled candidate disclosure $(v, i)$ once in fixed $\mathcal{F}_t$-measurable order. For each $\Gamma$ with $i \in U_\Gamma$ and $v \notin S_\Gamma$, let $t_\Gamma$ be the conditional mass on which $(v, i)$ first activates $v$ and attaches it to $i$ in $\Gamma$ (forming $\Gamma' = (U_\Gamma, z(\Gamma), S_\Gamma \cup \{v\}, \alpha_\Gamma \cup \{(v, i)\})$ with $p_{\Gamma'}^+ \ge t_\Gamma$), and let $d_\Gamma = p_\Gamma - t_\Gamma \le p_\Gamma^+$ be the persisting mass. The root factor $p_{z(\Gamma)}$ cancels: persistence adds $d_\Gamma \ln(p_\Gamma / p_\Gamma^+) \le d_\Gamma \ln(p_\Gamma / d_\Gamma) \le t_\Gamma$, while choosing $C_3$ so that each winner's $O(D A_{\mathrm{bd}} X)$ candidate disclosures are at most $\mathrm{e}^{C_3 J}$ gives
\[
  \sum_{\Gamma :\, i \in U_\Gamma} t_\Gamma \ln\frac{p_\Gamma}{t_\Gamma}
  \le C_3 J \sum_\Gamma t_\Gamma + \mathrm{e}^{-C_3 J} \sum_{\Gamma :\, i \in U_\Gamma} p_\Gamma
  \le C_3 J \sum_\Gamma t_\Gamma + \mathrm{e}^{-C_3 J} p_i,
\]
using only the \emph{winner's} polynomial candidate count and disjointness on $U$. Since each $v \in S$ activates at most once ($\sum t_\Gamma$ sums in expectation to $\le \Exp[s]$), the total expected decorated-component $\phi$-charge obeys
\begin{equation}\label{eq:tv-bd-rooted}
  \Exp\!\left[\sum_{t=1}^T \sum_{\Gamma \text{ realized}} \phi\!\left(\frac{q_\Gamma(c_t)}{q_{z(\Gamma)}(c_t)}\right)\right]
  \le O(H)\,\Exp[u] + O(J)\,\Exp[s].
\end{equation}

\paragraph{Step 4: Counting surviving active hits.}
For a surviving active hit at draw $t$ ($x \to y$, $c = c_t$) with winner $i$ and loser $v$, let $\Gamma$ be the realized decorated component of $F_{t-1}$ containing $i$ and $\alpha(v)$ (hence $v \in S_\Gamma$ by strict-prior activation). Set $r_{\mathrm{cur}} := \alpha(v) \in U_\Gamma$ if $\mathrm{ord} = \mathrm{lose}$ ($x = v$) and $r_{\mathrm{cur}} := i \in U_\Gamma$ if $\mathrm{ord} = \mathrm{win}$ ($x = i$).

If $q_\Gamma(c) > 16M/p$, then~\eqref{eq:tv-bd-unif} gives
\[
  \ln\frac{q_\Gamma(c)}{q_x(c)}
  = \ln\frac{q_\Gamma(c)}{q_{z(\Gamma)}(c)}
  + \ln\frac{q_{z(\Gamma)}(c)}{q_{r_{\mathrm{cur}}}(c)}
  + \ln\frac{q_{r_{\mathrm{cur}}}(c)}{q_x(c)}
  > \ln M,
\]
so at least one term exceeds $\frac{1}{3}\ln M$ (the third vanishes for $\mathrm{win}$):
\begin{itemize}
  \item $\ln(q_\Gamma(c)/q_{z(\Gamma)}(c)) > \frac{1}{3}\ln M$: since $M^{1/3} \ge 2^{1/3}$, $\phi(q_\Gamma(c)/q_{z(\Gamma)}(c)) = \Omega(\ln M)$; with $\le h$ hits per draw, \eqref{eq:tv-bd-rooted} gives at most $O((h/\ln M)(H\,\Exp[u] + J\,\Exp[s]))$ expected hits.
  \item $\ln(q_{z(\Gamma)}(c)/q_{r_{\mathrm{cur}}}(c)) > \frac{1}{3}\ln M$: since $z(\Gamma), r_{\mathrm{cur}} \in U_\Gamma$ share a block of $\mathcal{P}_{t-1}$, the active-edge bound gives at most $O(h H / (K \ln M))\,\Exp[m + u]$ expected hits.
  \item $\mathrm{ord} = \mathrm{lose}$ and $\ln(q_{\alpha(v)}(c)/q_v(c)) > \frac{1}{3}\ln M$: the activation-pair bound gives at most $O(J/\ln M)\,\Exp[s + u]$ expected hits.
\end{itemize}

If instead $q_\Gamma(c) \le 16M/p$, condition on $\mathcal{F}_{t-1}$ and $\Gamma$, and let $n_U, n_S$ count earlier tested spokes at $y$ (certified or not) in offered options with issuers in $U_\Gamma, S_\Gamma$. Since each earlier spoke lies in at most one option, the conditional expected count of low-probability active hits at draw $t$ is at most
\[
  \ind_{\{x \in S_\Gamma\}}\min\!\left(1,\, \frac{16M n_U}{p}\right)
  \quad (\mathrm{lose}),
  \qquad\text{resp.}\qquad
  \ind_{\{x \in U_\Gamma\}}\min\!\left(h,\, \frac{16M n_S}{p}\right)
  \quad (\mathrm{win}).
\]
Averaging over disjoint $\Gamma$ and bounding on each realized leaf via the same offline outdegree-$a$ orientation ($\mathrm{lose}$) and threshold-$2ah$ heavy-center set $Y_*$ ($\mathrm{win}$) as Lemma~\ref{lem:tight-batch-star} yields at most $O(a)\,\Exp[s] + O(a h(1 + D M / p))\,\Exp[u]$ in expectation (with no factor of $h$ on $a\,\Exp[s]$).

\paragraph{Step 5: Combining bounds.}
If $h = 0$ then $I(S, U) = 0$; assume $1 \le h \le 64a$. Since $h H / (K \ln M) \le 1/C_2$ and $K = O(a(1 + (G+J)/\ln M))$, summing~\eqref{eq:tv-bd-inactive} (or $O(a)\,\Exp[s]$ in~(2)), the unretained and merging active edges, and all active-hit bounds yields
\begin{align*}
  \Exp[m] &\le \bigl(\tfrac{1}{8} + O(C_2^{-1})\bigr)\Exp[m]
    + O\!\left(a\!\left(1 + \frac{L + G}{g} + \frac{J}{\ln M}\right)\right)\Exp[s] \\
  &\quad + O\!\left(a\!\left(1 + \frac{G + J}{\ln M}
    + a\!\left(1 + \frac{D M}{p}\right)\right)\right)\Exp[u],
\end{align*}
without $(L+G)/g$ in~(2). Fixing $C_2$ large and then $C$ large contradicts the failure of $I_{\mathrm{ord}}(S, U) \le \frac{1}{2} B_S |S| + \frac{1}{2} B_U |U|$ at every leaf of~$\mathcal{T}$.
\end{proof}

\begin{remark}[Gross versus approved losses in a voting interval]\label{rem:tv-delay-voting}
Inside a voting interval of width $w$ paired with Lemma~\ref{lem:tight-voting-cuts}, each first-cut provisional winner is already certified; long ones (advance $> L$) are permanently disabled without replacement via Theorem~\ref{thm:tight-bounded-delay}(3), while short ones enter the second cut with prices $\lceil B_S \rceil, \lceil B_U \rceil$ from~\eqref{eq:tv-bd-bound}. A vertex's \emph{menu} still excludes all \emph{gross} first-cut losses (including to disabled or barred winners), whereas the stage-wide \emph{excess} charges only losses to \emph{approved} winners on processed rows (Lemma~\ref{lem:tight-voting-cuts}(3)).
\end{remark}

\subsection{Two-cut voting adjudication and physical-star projection}\label{subsec:tv-cuts}

We next formalize the reusable star-voting and excess-projection mechanism used below (and in later continuing-winner stages).

\begin{lemma}[Two-cut voting adjudication and physical-star projection]\label{lem:tight-voting-cuts}
Consider a stage-local color pool $\mathcal{C}$ on the shared physical rank process of Lemma~\ref{lem:adv-clock} (cap $4X$) partitioned into consecutive rank \emph{pieces}. In each piece and color $c \in \mathcal{C}$, every entering local component has at most one \emph{acting} vertex (its sole unissued root); each assignment $x \to y$ joins two distinct parts' actors, with issuer and receiver roles disjoint across the piece in color $c$, so $x$ immediately locks $c$ on both roles (never issuing $c$ again before adjudication/release) while $y$ may keep receiving in $c$ during the piece. Every physical copy carries a permanent symmetric link of allowance $D_{\mathrm{disp}} \ge 1$.
\begin{enumerate}
  \item \emph{(Piece-top direct bars and first-cut nomination)} After contracting entering parts, each color's piece edges form directed stars. At each piece top $b \le 4X$, call child $x \to y$ \emph{early} if $x$ crosses $b$ strictly before $y$ in individual unit-step order, and \emph{late} otherwise. Permanently bar every late child, and permanently bar $y$ upon crossing $b$ if $y$ has an early child (\emph{direct losses}). Across all $\mathcal{C}$, each vertex suffers at most $A_{\mathrm{bd}} = 64a$ direct losses per piece, and each center $y$ has at most $A_{\mathrm{bd}}$ early children per piece. If a star has no early child, $y$ keeps acting in later pieces; otherwise hold the merged part inactive until its vote completes (never acting again if frozen by departure or disabled).

  Suppose a collection of pieces forms a \emph{voting interval} in which no vertex issues the same color twice, so the physical issuer batches (indexed by piece, center, and color, including uncontested stars), completed with singletons, partition $V$ in each color with total leaf excess at most $L_1 |S|$ for all $S \subseteq V$. Place a first-cut level $s_0$ exceeding every piece top of the interval by strictly more than $2 D_{\mathrm{disp}}$ (omitting the vote---leaving contested stars permanently pending with zero lost-vote charge---if $s_0$ lies past the nominal stage end or $4X$). Running permanent earlier-peer pressure and multi-round peeling at $s_0$ (Lemma~\ref{lem:adv-rankcut}, multiplier $C_2^{\mathrm{cut}} > 0$, $t = 1$) and electing each contested star's first early child in that order as \emph{provisional winner} (never replaced, permanently barring all other early children upon crossing $s_0$) ensures:
  \begin{enumerate}
    \item[(a)] every star's issues, current-rank certificates, and piece-top direct bars are settled before any contender reaches $s_0$ at a stabilized phase;
    \item[(b)] every vertex (above or below $s_0$) incurs at most $(C_2^{\mathrm{cut}} + 2) L_1 + 1$ gross first-cut losses across the interval (including to provisional winners later disabled or barred); and
    \item[(c)] across a family of first cuts with at most $m_{\mathrm{cut}}$ sharing any integer level, the total rank-volume charge at any frozen-completed state is at most $(4 m_{\mathrm{cut}} / C_2^{\mathrm{cut}})\, F$.
  \end{enumerate}

  \item \emph{(Second-cut asymmetric approval closure)} Fix integers $L_*, B_* \ge 1$, $K_{\mathrm{row}} \ge 16$, and cut levels $z_1 < z_2 \le 4X$ (omitting adjudication past the nominal stage end or $4X$). Suppose each vertex $u$ eventually registers at most one \emph{row} (frozen at registration; items whose trees were already disabled separately remain included) of qualifying provisional-win items (after any optional deterministic exclusion of long winners without replacement), each listing its star's other early children as \emph{losers} (row and loser roles treated as distinct). Assume:
  \begin{enumerate}
    \item[(i)] at every prefix, for all loser sets $S$ and row sets $U$, the incidence count $I(S, U)$ between $S$ and registered rows in $U$ (including barred items) satisfies $I(S, U) \le L_* |S| + B_* |U|$; and
    \item[(ii)] \emph{(non-retroactivity)} no newly registered row contains a loser already forced to $z_1$ in an earlier settled cleanup (this holds both when rows register at $z_1 = s_0$, and when rows register at $z_0 \le z_1 - 2 D_{\mathrm{disp}} - 1$ provided all rows reaching $z_0$ are registered before settling the closure in each cleanup).
  \end{enumerate}
  Maintain monotone sets $U_{\mathrm{proc}}$ (processed rows) and $S_{\mathrm{proc}}$ (processed losers). In each cleanup, writing $U_{\mathrm{old}}, S_{\mathrm{old}}$ for their previous settled values, repeat until no addition or rank change occurs: register newly reaching rows (at $s_0$ or $z_0$); add to $U_{\mathrm{proc}}$ every row reaching $z_2$; add to $S_{\mathrm{proc}}$ any loser $v$ with at least $4 L_*$ incidences from $U_{\mathrm{proc}}$ and demand $r_v \ge z_1$; add to $U_{\mathrm{proc}}$ any registered row $u$ with at least $K_{\mathrm{row}} B_*$ distinct items touching $S_{\mathrm{proc}}$ and demand $r_u \ge z_2$ (all demands permanent); stabilize ranks. Then set $U_{\mathrm{new}} := U_{\mathrm{proc}} \setminus U_{\mathrm{old}}$ and $S_{\mathrm{new}} := S_{\mathrm{proc}} \setminus S_{\mathrm{old}}$:
  \begin{itemize}
    \item bar every item of each $u \in U_{\mathrm{new}}$ touching $S_{\mathrm{old}}$;
    \item repeatedly remove from $(S_{\mathrm{new}}, U_{\mathrm{new}})$ either a loser incident to at most $4 L_*$ remaining items in $U_{\mathrm{new}}$, or a row with at most $4 B_*$ remaining items touching remaining losers in $S_{\mathrm{new}}$, barring those items in the latter case.
  \end{itemize}
  Only unbarred (\emph{approved}) items of processed rows may act after release. Then peeling always terminates, and at every settled state:
  \begin{equation}\label{eq:tv-second-cut}
    |S_{\mathrm{proc}}| \le \frac{B_*}{3 L_*}\,|U_{\mathrm{proc}}|,
    \qquad
    |U_{\mathrm{forced}}| \le \frac{4}{3 K_{\mathrm{row}}}\,|U_{\mathrm{proc}}|,
  \end{equation}
  where $U_{\mathrm{forced}} \subseteq U_{\mathrm{proc}}$ are rows added via the $K_{\mathrm{row}} B_*$ rule; each processed row has strictly fewer than $(K_{\mathrm{row}} + 4) B_*$ barred items; each loser (processed or not) lies in strictly fewer than $8 L_*$ approved items of processed rows; and at any frozen-completed state this second cut's rank-volume charge is at most
  \begin{equation}\label{eq:tv-second-cut-vol}
    \left(\frac{4}{3 K_{\mathrm{row}}} + \frac{B_*}{3 L_*}\, 2^{-(z_2 - z_1)}\right)
    2^{z_2}\,\bigl|\{v \in V : r_v \ge z_2\}\bigr|.
  \end{equation}
  Across a family of second cuts with at most $m_{\mathrm{cut}}$ sharing any integer level $z_2$, each obeying $\frac{B_*}{3 L_*} 2^{-(z_2 - z_1)} \le \frac{1}{K_{\mathrm{row}}}$, the combined rank-volume charge is at most $(14 m_{\mathrm{cut}} / (3 K_{\mathrm{row}}))\, F$.

  \item \emph{(Physical-star projection of local excess)} At any fixed prefix (including right after an assignment, before updating departures), suppose the physical issuer batches across $\mathcal{C}$ obey $Z_{\mathrm{leaf}}(S) \le B_{\mathrm{leaf}} |S|$ for all $S \subseteq V$. Call $(v, c)$ \emph{removed} if by this prefix $v$ suffered either a direct loss in $c$ or a loss as a losing early child in $c$ of a contested star whose winner may continue (the provisional winner if no second cut is used, or an approved item on a processed row under~(2)). If every $v \in V$ has at most $B_{\mathrm{rem}}$ removed pairs $(v, c)$, then
  \begin{equation}\label{eq:tv-star-proj}
    \excop(S) \le (B_{\mathrm{leaf}} + B_{\mathrm{rem}} + a)\,|S|
    \qquad \text{for every } S \subseteq V.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We prove Parts~(1)--(3) in turn.

\paragraph{Part~(1).}
Disjoint issuer and receiver roles plus immediate issuer locking mean no vertex both issues and receives in $c$ during one piece, so contracting entering parts leaves directed stars. Each direct loss at $v$ (a late child $v \to y$ with $y$ crossing $b$ before $v$, or a center $v$ crossed after an early child $x \to v$) and each early child of $y$ corresponds to a distinct physical neighbor already at rank $\ge b$ while the vertex is below $b$; Lemma~\ref{lem:adv-clock}(2) bounds each count by $A_{\mathrm{bd}}$ across all colors.

For~(a), when an early child $x$ reaches $s_0$ at a stabilized phase, permanent links give $|r_y - r_x|, |r_{x'} - r_y| \le D_{\mathrm{disp}}$ for every sibling $x'$ in its star, so $r_{x'}, r_y \ge s_0 - 2 D_{\mathrm{disp}} > b$; hence no further receipt enters $y$'s piece, and all certifications (Lemma~\ref{lem:tight-current-cert}(1)) and piece-top crossings of the star are final. Parts~(b) and~(c) follow from Lemma~\ref{lem:adv-rankcut}(1)--(2), since every losing early child shares a color-partition class with an earlier crosser (the provisional winner) at~$s_0$.

\paragraph{Part~(2).}
For the parenthetical cases of~(ii): if $v \in S_{\mathrm{old}}$ when rows register at $z_1 = s_0$, then $r_v \ge s_0$ already held at the prior settled state, so by~(1a) every star of $v$ was settled and $v$ precedes any later crosser, preventing a new row from beating~$v$. If rows register at $z_0 \le z_1 - 2 D_{\mathrm{disp}} - 1$, then $r_v \ge z_1$ at the prior settled state; for any star pairing $v \to y$ with winner $i \to y$, both copies already arrived (as $z_1$ lies above all issuing pieces), so two links give $r_i \ge r_v - 2 D_{\mathrm{disp}} > z_0$, and $i$'s row was already registered.

By monotonicity and~(i), $4 L_* |S_{\mathrm{proc}}| \le I(S_{\mathrm{proc}}, U_{\mathrm{proc}}) \le L_* |S_{\mathrm{proc}}| + B_* |U_{\mathrm{proc}}|$, yielding $|S_{\mathrm{proc}}| \le \frac{B_*}{3 L_*} |U_{\mathrm{proc}}|$; likewise $K_{\mathrm{row}} B_* |U_{\mathrm{forced}}| \le I(S_{\mathrm{proc}}, U_{\mathrm{proc}}) \le \frac{4}{3} B_* |U_{\mathrm{proc}}|$, proving~\eqref{eq:tv-second-cut}.

In the peeling, for any nonempty $(S', U') \subseteq (S_{\mathrm{new}}, U_{\mathrm{new}})$: if $S' = \varnothing$ or $U' = \varnothing$, any element of the nonempty side has $0$ incident items/incidences and is removable. If both are nonempty and neither side has a removable element, then $I(S', U') > 4 L_* |S'|$ and $I(S', U') > 4 B_* |U'|$, giving $I(S', U') > 2 L_* |S'| + 2 B_* |U'|$, contradicting~(i). Thus peeling terminates.

For any $u \in U_{\mathrm{new}}$: if $u$ was already registered previously, prior stability gives strictly fewer than $K_{\mathrm{row}} B_*$ items touching $S_{\mathrm{old}}$ (and rows are frozen); if $u$ registered in the current cleanup, (ii) gives zero. Adding at most $4 B_*$ items barred on $u$'s removal yields strictly fewer than $(K_{\mathrm{row}} + 4) B_*$ barred items ($u$ is never altered again). For any loser $v$: while $v \notin S_{\mathrm{proc}}$, stability leaves strictly fewer than $4 L_*$ incidences from $U_{\mathrm{proc}}$; if $v \in S_{\mathrm{new}}$, it had strictly fewer than $4 L_*$ from $U_{\mathrm{old}}$ and at most $4 L_*$ remaining from $U_{\mathrm{new}}$ upon removal (earlier-removed rows already barred their items touching $v$), and all later cleanups bar new rows' items touching $v \in S_{\mathrm{old}}$. Hence $v$ joins strictly fewer than $8 L_*$ approved items of processed rows.

At a frozen-completed state, every $u \in U_{\mathrm{proc}}$ has $r_u \ge z_2$, while forced increments cost strictly less than $2^{z_2}$ per $u \in U_{\mathrm{forced}}$ and strictly less than $2^{z_1}$ per $v \in S_{\mathrm{proc}}$; applying~\eqref{eq:tv-second-cut} yields~\eqref{eq:tv-second-cut-vol}. Summing via $\sum_{z \ge 1} 2^z |\{v \in V : r_v \ge z\}| < 2F$ (with $\frac{4}{3} + 1 = \frac{7}{3}$) gives $(14 m_{\mathrm{cut}} / (3 K_{\mathrm{row}}))\, F$.

\paragraph{Part~(3).}
Fix a prefix and $S \subseteq V$, and set $R_c := \{v \in V : (v, c) \text{ is not removed}\}$. Restoring each removed $(v, c)$ with $v \in S$ raises $\excop(S)$ by at most $1$, so
\[
  \excop(S)
  \le \sum_{c \in \mathcal{C}} \sum_{T \text{ in } c} \bigl(|T \cap S \cap R_c| - 1\bigr)_+
    + B_{\mathrm{rem}}\,|S|.
\]
We claim by induction on participating piece-stars that every input part $Q$ entering a piece-star $\Sigma$ in color $c$ satisfies $Q \cap R_c \subseteq \{\mathrm{act}(Q)\}$, where $\mathrm{act}(Q)$ is $Q$'s actor. This is immediate for singletons. If $Q$ arose from an earlier piece-star $\Sigma'$ merging pairwise disjoint input parts $Q_0$ (center $y'$) and $Q_1, \ldots, Q_k$ (children $x'_1, \ldots, x'_k$), then by induction $Q_0 \cap R_c \subseteq \{y'\}$ and $Q_j \cap R_c \subseteq \{x'_j\}$. Since $Q$ enters $\Sigma$, $\Sigma'$ is neither pending, frozen, nor disabled: if $\Sigma'$ was uncontested, every $x'_j$ took a direct loss and $\mathrm{act}(Q) = y'$; if contested, $y'$ and all late children took direct losses, and its unique continuing winner $x'_{j^*}$ removed all other early children, leaving $Q \cap R_c \subseteq \{x'_{j^*}\} = \{\mathrm{act}(Q)\}$.

Thus every color-$c$ component $T$ with $|T \cap S \cap R_c| \ge 2$ is the union of the disjoint input parts $Q_0, \ldots, Q_k$ of its final piece-star $\Sigma_T$ (possibly unfinished, pending, or disabled), with center $y_T = \mathrm{act}(Q_0)$ and issuer batch $A_T = \{\mathrm{act}(Q_1), \ldots, \mathrm{act}(Q_k)\}$. Since $T \cap R_c \subseteq \{y_T\} \cup A_T$,
\[
  \bigl(|T \cap S \cap R_c| - 1\bigr)_+
  \le \bigl(|(\{y_T\} \cup A_T) \cap S| - 1\bigr)_+
  \le \bigl(|A_T \cap S| - 1\bigr)_+ + \ind_{\{y_T \in S,\; A_T \cap S \neq \varnothing\}}.
\]
Summing over $(c, T)$, the first term is at most $Z_{\mathrm{leaf}}(S) \le B_{\mathrm{leaf}} |S|$, and each active indicator picks a distinct physical copy $x \to y_T$ ($x \in A_T \cap S$) inside $S$ (each copy has at most one color and piece), contributing at most $a(|S| - 1)_+ \le a|S|$ by arboricity.
\end{proof}

\subsection{Wide weighted epochs at scale \texorpdfstring{$Z_{\mathrm{eff}} = \log_2 g$}{Z\_eff = log\_2 g}}\label{subsec:tv-weighted}

The next corollary instantiates Theorem~\ref{thm:adv-weighted-group} at $Z_{\mathrm{eff}} = \log_2 g$ on $[g_{\mathrm{bot}}, 2 X^\beta]$ for $2 \le a \le g^{0.0001}$, recording initial-position containment and geometric grouping across $[F_*, E)$.

\begin{corollary}[Wide weighted epochs at \texorpdfstring{$Z_{\mathrm{eff}} = \log_2 g$}{Z\_eff = log\_2 g}]\label{cor:tight-weighted-logg}
Set $\beta := 0.25004$, $g_{\mathrm{bot}} := \Pow(a J^{10^8})$, and $E := 2^{1 + \lfloor \beta \log_2 X \rfloor}$. Let $a \ge 2$ be an integer and $g, g'$ be powers of two satisfying
\begin{equation}\label{eq:tv-we-range}
  g_{\mathrm{bot}} \le g < g'
  \le \min\!\bigl(E,\; 2^{\lfloor 0.00001 \log_2 g \rfloor} g\bigr),
  \qquad
  2 \le a \le g^{0.0001}.
\end{equation}
Instantiate the group parameters of Section~\ref{subsec:adv-we-params} with $Z_{\mathrm{eff}} = s_g := \log_2 g$, namely $G = 200 g'$, $r = G/g \le 200 g^{0.00001}$,
\begin{equation}\label{eq:tv-we-params}
\begin{aligned}
  U_g &= \Pow\!\left(\sqrt{\frac{X}{a \log_2 g}}\right), &
  T &= \Pow(g^{0.001}), &
  u &= 2T, &
  W_g &= U_g g, \\
  w &= u W_g, &
  L &= \left\lceil \frac{C_L g T}{\log_2 g} \right\rceil, &
  \delta &= \lceil C_\delta L \rceil, &
  P_g &= \lceil C_P a U_g \rceil, \\
  P' &= \lceil C' P_g \rceil, &
  m_{\mathrm{cell}} &= 2^{\lfloor 0.97 \log_2 g \rfloor}, &
  H_1 &= \frac{U_g}{m_{\mathrm{cell}}}, &
  N_0 &= \Pow(g^{0.12}),
\end{aligned}
\end{equation}
$\pi = 2^{\lfloor -0.009 \log_2 g \rfloor}$, $R_{\mathrm{word}} = \lfloor c_R a U_g g^{-0.01} \rfloor$, $\bar H = u(H_1 + 1)$, $p_0 = \lfloor c_0 \pi P_g / m_{\mathrm{cell}} \rfloor$, $t_g = \lceil L / g^{0.005} \rceil$, and $t_d = \lceil g T / J^{10} \rceil$. Assuming copies routed to $[g, g')$ have ambient physical degree at most $2^G$ (automatic from Lemma~\ref{lem:adv-clock}(5a) for gaps in $[g, g')$):
\begin{enumerate}
  \item All four conclusions of Theorem~\ref{thm:adv-weighted-group} hold for $(g, g', \log_2 g)$ with a sufficiently large absolute constant $C_L$, using $O(a U_g) = O(\sqrt{a X / \log_2 g})$ colors in total, failure probability $2^{-\Omega(X)}$, and non-physical rank-volume charge $o(F)$.
  \item Each initial position has dyadic width $W_g / N_0 = U_g g / N_0 = \Omega(\sqrt{X}\, g^{0.8799}) \gg q_0 \Pow(J)$ (aligned at origin $0$), so every smaller dyadic base epoch or piece of width at most $q_0 \Pow(J)$ sits inside a single initial position, giving each vertex one immutable initial label of at most $2 R_{\mathrm{word}} = o(a q / J^3)$ bits throughout that base epoch or piece after the preliminary inter-position and inter-stage checks.
  \item For any power of two $F_* \in [g_{\mathrm{bot}}, E)$ with $2 \le a \le F_*^{0.0001}$ (in particular, all $2 \le a \le J^{10000}$ and all $F_* \ge g_{\mathrm{bot}}$), partitioning $[F_*, E)$ into successive maximal wide groups obeying~\eqref{eq:tv-we-range} (optionally splitting at $O(1)$ intermediate powers of two) yields $O(Y)$ groups of combined color cost $O(\sqrt{a X / \log_2 F_*})$, separated cut residues of combined multiplicity $m_{\mathrm{cut}} = O(1)$ (e.g., modulo $\Pow(J^6)$ outside reserved external strips), and combined non-physical rank-volume charge $o(F)$. In particular, if $F_* = 2^{\lfloor \xi \log_2 X \rfloor}$ for a fixed $\xi \in (0, \beta)$ and $2 \le a \le X^{\delta_1}$ for any fixed $\delta_1 \in (0, 10^{-4}\xi)$ (such as $\delta_1 = 10^{-300}$), then~\eqref{eq:tv-we-range} holds for every group in $[F_*, E)$ at sufficiently large $X$, and the total color cost over $[F_*, E)$ is $O(\sqrt{a X / \log_2 F_*}) = O_\xi(\sqrt{a}\, q)$ (hence $O(a q)$ once $\xi$ is a fixed absolute constant, since $a \ge 2$).
\end{enumerate}
\end{corollary}

\begin{proof}
Part~(1) instantiates~\eqref{eq:we-group-range}--\eqref{eq:we-params} of Theorem~\ref{thm:adv-weighted-group} via~\eqref{eq:tv-we-range}--\eqref{eq:tv-we-params} with $Z_{\mathrm{eff}} = \log_2 g$ (when $F_* = 2^{\lfloor \xi \log_2 X \rfloor}$ and $2 \le a \le X^{\delta_1}$ with fixed $\delta_1 < 10^{-4}\xi$, large $X$ gives $a \le (\frac{1}{2} X^\xi)^{0.0001} \le F_*^{0.0001}$ and $a J^{10^8} < F_*$).

\paragraph{Part~(2).}
The power of two $W_g / N_0 = U_g g / N_0$ satisfies, using $a \le g^{0.0001}$ and $\log_2 g \le J \le g^{10^{-8}}$,
\[
  \frac{U_g g}{N_0}
  \ge \frac{\sqrt{X/(a \log_2 g)}\, g}{2 g^{0.12}}
  = \frac{\sqrt{X}\, g^{0.88}}{2 \sqrt{a \log_2 g}}
  = \Omega\bigl(\sqrt{X}\, g^{0.8799}\bigr)
  \gg \sqrt{X J} \asymp q_0 \Pow(J).
\]
Thus every dyadic interval of width at most $q_0 \Pow(J)$ aligned at $0$ lies in one initial position, so after clearing the inter-position and inter-stage checks (which exclude trailing strips), each endpoint holds one fixed initial label throughout that interval. Using $a \ge 2$ and $g \ge J^{10^8}$,
\[
  \frac{2 R_{\mathrm{word}}}{a q / J^3}
  = O\!\left(\frac{\sqrt{a X / \log_2 g}\, g^{-0.01}}{a \sqrt{X/J}\, J^{-3}}\right)
  = O\!\left(a^{-1/2} J^{3.5} g^{-0.01}\right)
  = o(1).
\]

\paragraph{Part~(3).}
For every non-truncated step $g' = 2^{\lfloor 0.00001 \log_2 g \rfloor} g$, since $\log_2 g \ge 10^8 \log_2 J \ge 2 \cdot 10^5$, we have $\log_2 g' \ge 1.000005 \log_2 g$. Hence $s_g = \log_2 g$ grows geometrically across non-truncated steps, giving $O(\log_2 \log_2 E) = O(Y)$ groups in total. Including at most $O(1)$ truncated steps (one per subrange) keeps the geometric sum of $O(\sqrt{a X / \log_2 g})$ at $O(\sqrt{a X / \log_2 F_*})$. Since the smallest unused internal gaps have width $\Omega(m_{\mathrm{cell}} g) \gg \Pow(J^6)$ and there are $O(Y)$ groups ($O(J)$ cut streams each), placing cuts on distinct residues modulo $\Pow(J^6)$ outside reserved external strips preserves $m_{\mathrm{cut}} = O(1)$, so Theorem~\ref{thm:adv-weighted-group}(4) keeps total non-physical charge $o(F)$. When $F_* = 2^{\lfloor \xi \log_2 X \rfloor}$, $\log_2 F_* = \Theta(\xi J)$ gives $O(\sqrt{a X / (\xi J)}) = O_\xi(\sqrt{a}\, q)$.
\end{proof}

\subsection{Two release times for unequal epoch headers}\label{subsec:tv-two-release}

For endpoints in a common base epoch with unequal initial headers, paying the full dyad-wide delay budget on every short appointment exceeds $O(aq)$ colors, whereas delaying every winner to a long appointment exhausts locks. Using observed certification delay to select between two release times resolves both constraints.

\begin{theorem}[Two-release-time unequal-header assignment]\label{thm:tight-two-release}
Set $q_0 := \Pow(\sqrt{X/J})$, $g := \lceil J/100 \rceil$, and $W := q_0 g$, and fix an arbitrary constant $C_{\mathrm{lab}} > 0$. Under the Part~IV standing conventions with $2 \le a \le X^{0.001}$, run on a shared physical rank process (Lemma~\ref{lem:adv-clock}, cap $4X$, all copies retained in $E_{\mathrm{phys}}$) with arbitrary earlier observed-history routing (passing other copies, including equal-label ones, elsewhere). Restrict to routed copies $x \to y$ ($r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}}$) in a common $W$-epoch $[kW, (k+1)W)$ with pre-insertion gap $\lambda$ satisfying $g \le \lambda \le g X^{0.001}$ (more generally, dyad $d := 2^{\lfloor \log_2(\lambda/g) \rfloor} \le X^{0.001}$, so $\lambda \in [gd, 2gd)$). Assume that in each $W$-epoch and dyad $d = 2^i \le X^{0.001}$, every vertex holds a binary label of length at most $\lfloor C_{\mathrm{lab}}\, a q / (1 + i)^2 \rfloor$ (in particular, one shared label of length $O(a q / J^3)$ suffices for all dyads), fixed before any applicable use in that epoch and immutable while usable, and that every routed copy has unequal labels at $x$ and $y$ for its dyad~$d$. Then a deterministic online procedure using $O(a q)$ real colors irrevocably assigns every such copy so that:
\begin{enumerate}
  \item every assigned real color forms a global forest at all times (prior to any rank or capacity overflow);
  \item every routed dyad-$d$ copy carries a permanent symmetric physical link $|r_u - r_v| \le C_{\mathrm{link}} g d$ for a fixed constant $C_{\mathrm{link}}$ (or a smaller existing allowance); and
  \item all internal rank-cut and second-cut levels can be placed at separated integer residues outside any reserved external strips (leaving a constant fraction free), with combined multiplicity $m_{\mathrm{cut}} = O(1)$, and total non-physical rank-volume charge across all dyads and stages (physical links, first-cut and second-cut demands, and stage departure floors) is $o(F)$. In particular, alongside any concurrent systems obeying Lemma~\ref{lem:adv-volume}(2), no capacity overflow or rank $4X$ occurs.
\end{enumerate}
Moreover, all copies crossing a $W$-epoch boundary are handled in an extra $O(a(1 + X/W)) = O(a q)$ private colors.
\end{theorem}

\begin{proof}
Write $A := A_{\mathrm{bd}} = 64a$, and index the dyads $d = 2^i$ by $0 \le i \le i_{\max} := \lfloor 0.001 \log_2 X \rfloor = O(J)$; note $q_0 = \Theta(q)$ and $W = \Theta(\sqrt{X J})$.

\paragraph{Boundary crossings, physical links, and stages.}
For any copy crossing $(k+1)W$, assign the first color unused at its lower endpoint from $A$ private colors for $[kW, (k+1)W)$; this succeeds by Lemma~\ref{lem:adv-clock}(2), gives global forests (outdegree $\le 1$, strictly decreasing arrival times along directed paths), and costs $A \lceil 4X / W \rceil = O(a(1 + X/W)) = O(aq)$ colors.

On each routed dyad-$d$ copy ($\lambda \in [gd, 2gd)$), Lemma~\ref{lem:adv-clock}(5a) bounds the band degree by $A(4X+1) 2^{2gd} = \mathrm{e}^{O(gd)}$ (as $g = \lceil J/100 \rceil$ and $a \le X^{0.001}$). Impose a permanent symmetric physical link $|r_u - r_v| \le C_{\mathrm{link}} g d$ for a large absolute constant $C_{\mathrm{link}}$; by Lemma~\ref{lem:adv-clock}(4c), the combined charge over all dyads is $\sum_{i=0}^{i_{\max}} 2^{-\Omega(g 2^i)} F = 2^{-\Omega(J)} F = o(F)$.

Partition ranks into aligned Mode~I stages of $N := \Pow(X^{0.02})$ consecutive $W$-epochs (width $w_{\mathrm{stg}} = N W$, $k_{\mathrm{stg}} = \lceil 4X / w_{\mathrm{stg}} \rceil$), with admission floors $h_s = s w_{\mathrm{stg}}$, trailing overlap $\ell := \lfloor g/4 \rfloor$, mandatory departure cap $h_s + w_{\mathrm{stg}} + \ell$, capacities $M_s = \min(n, \lfloor 4n 2^{-h_s} \rfloor)$, and constant departure price $\delta := \lceil C_3 a N \rceil$ ($R_\delta = 1$, no bad-name departures; Lemmas~\ref{lem:adv-departure}--\ref{lem:adv-volume}). If $x$ and $y$ lie in different stages, use the lower stage's $16a$ private crossing colors with mandatory departure at exhaustion (Lemma~\ref{lem:adv-departure}(4)), costing $16a k_{\mathrm{stg}} = O(a(1 + X/(NW))) = O(aq)$ colors. Since $x, y$ share a $W$-epoch in some $[h_s, h_{s+1})$ and $\lambda \ge g > \ell$, they cannot both lie in $[h_s, h_s + \ell)$, so after this test both lie in nominal stage~$s$. Each stage $s$ runs one departure maximizer (Lemma~\ref{lem:adv-departure}) with fresh singletons, first-departure freeze (no action in any tree meeting the departure set), and Hall designations across all stage-local colors.

\paragraph{Appointments, locks, and protocol.}
For each $0 \le i \le i_{\max}$ ($d = 2^i$), set
\begin{equation}\label{eq:tv-tr-params}
  s_i := 2^{\lfloor 3i/4 \rfloor}, \qquad
  t_i := 2^{\lceil 5i/4 \rceil}, \qquad
  L_i := \lceil g d^{3/2} \rceil, \qquad
  M := X^{0.05}.
\end{equation}
Since $t_i \le 2 d^{5/4} \le 2 X^{0.00125} \le N$, we have $s_i \mid t_i \mid N$. Within each stage, partition the $N$ epochs into aligned \emph{short appointments} of $s_i$ epochs and \emph{long appointments} of $t_i$ epochs. Then
\begin{equation}\label{eq:tv-tr-ratios}
  \frac{s_i}{d} \le d^{-1/4}, \qquad
  \frac{t_i}{d^{3/2}} \le 2 d^{-1/4}, \qquad
  \frac{\sqrt{d}}{s_i} \le 2 d^{-1/4}, \qquad
  \frac{d}{t_i} \le d^{-1/4}.
\end{equation}

All stages share a real-color inventory $[P]$ ($P := \lceil C_P a q_0 \rceil$), partitioned into disjoint dyad parts $I_{s, i}$ of size $\lfloor \pi_i P \rfloor$ where $\pi_i := c_\pi (1 + i)^{-2}$ (with a small $c_\pi > 0$ fixed below, leaving any remainder unused). On $I_{s, i}$, fix a static directed binary difference code (Lemma~\ref{lem:adv-dircode}(1)) for length $\lfloor C_{\mathrm{lab}} a q / (1 + i)^2 \rfloor$, giving $|(A_{z'} \setminus A_z) \cap I_{s, i}| \ge |I_{s, i}| / 8$ for all $z \neq z'$ (valid once $C_P$ is chosen after $C_{\mathrm{lab}}, c_\pi$). A dyad-$d$ copy $x \to y$ picks only from $(A_{z_y} \setminus A_{z_x}) \cap I_{s, i}$ (keeping issuer and receiver roles disjoint per color across the $W$-epoch), excluding: (a) earlier missed stage designations, (b) the cross-stage frozen-weight veto below, (c) current-stage disqualifications (direct losses, first-cut losses, barred provisional winners), (d) the departure veto (Lemma~\ref{lem:adv-departure}(1)), and (e) colors currently \emph{locked} at either endpoint. Whenever $x$ issues $c$, lock $c$ at $x$ on \emph{both} roles through the end of the current short appointment plus the entire next $W$-epoch (so $x$ never issues $c$ twice in one short appointment).

Treat each $W$-epoch as a piece of Lemma~\ref{lem:tight-voting-cuts}(1) ($D_{\mathrm{disp}} = C_{\mathrm{link}} g d$): apply piece-top direct bars, keeping uncontested receivers active and freezing contested stars until adjudication. Let $e$ be a short appointment's nominal end (if $e = h_{s+1}$, omit its cuts and leave contested stars pending). In $[e, e + W)$, place a first cut near $e + W/8$ and a fast approval cut near $e + W/4$; note $W/8 = \Theta(\sqrt{XJ}) \gg 2 C_{\mathrm{link}} g d = O(J X^{0.001})$. Run Lemma~\ref{lem:tight-voting-cuts}(1) at the first cut on all dyad-$d$ physical issuer batches of the short appointment (indexed by epoch, center, color; disjoint per color by the lock), electing each contested star's first early child as provisional winner and permanently barring the others. Every early child certifies (Lemma~\ref{lem:tight-current-cert}) by its epoch top; call the provisional winner \emph{fast} if its issuer's rank rose by at most $L_i$ from issue to certification, and \emph{slow} otherwise:
\begin{itemize}
  \item \emph{Fast nominations:} apply Lemma~\ref{lem:tight-voting-cuts}(2) with rows formed at the first cut (collecting all fast nominations of a vertex in this short appointment, including any separately disabled) and approval level near $e + W/4$. Barred winners are disqualified for the stage; approved ones may resume at $e + W$ when the initial lock expires.
  \item \emph{Slow nominations:} extend the winner's lock on the issued color through $e' + W$, where $e'$ is the enclosing long appointment's end (losers are already barred). If $e' < h_{s+1}$ (else leave pending), place three levels in $[e', e' + W)$ near
  \begin{equation}\label{eq:tv-tr-long-cuts}
    z_0 \approx e' + \frac{3W}{8}, \qquad
    z_1 \approx e' + \frac{W}{2}, \qquad
    z_2 \approx e' + \frac{3W}{4},
  \end{equation}
  separated from each other, $e' + W/8$, and $e' + W$ by at least $W/16 \gg 2 C_{\mathrm{link}} g d$. At $z_0$, register one frozen row per vertex containing all its slow nominations from this long appointment (including wins with zero losers and separately disabled trees); since the last short appointment's first cut is near $e' + W/8 < z_0$, all such nominations are already final before $z_0$. Run Lemma~\ref{lem:tight-voting-cuts}(2) at $(z_1, z_2)$ (non-retroactivity holds by Lemma~\ref{lem:tight-voting-cuts}(2)(ii), registering all rows reaching $z_0$ before settling closure in each cleanup). Barred slow winners are disqualified for the stage; approved ones may resume at $e' + W$.
\end{itemize}
Release initial (resp.\ extended) locks only at $e + W$ (resp.\ $e' + W$): if $e < e'$, the crossing near $e + W/8$ already decided whether a slow nomination extends the lock; if $e = e'$, the initial lock already reaches $e' + W$ and slow approval finishes by $z_2 < e' + W$. By induction on uses, each stage-local tree has at most one actor, so assignments join distinct trees; Lemma~\ref{lem:adv-departure}(3)--(4) gives~(1) (nominal stages are disjoint, $h_{\mathrm{ovl}} = 0$).

\paragraph{Deterministic filters, voting prices, and two-cut bounds.}
Set $p_i := \lceil a q_0 / (1 + i)^2 \rceil$. On each dyad-$d$ proposal (pre-filter menu $\ge p_i$, checked below), run four independent deterministic filters, each deleting at most $1/8$ of the pre-filter menu (leaving $\ge 1/2$, hence $\ge 1$ color):
\begin{enumerate}
  \item \emph{Short-appointment and stage-wide physical filters:} Charging the first $gd$ boundaries (inside the issuing $W$-epoch), Lemma~\ref{lem:adv-clock}(3b) limits each vertex to at most
  \begin{equation}\label{eq:tv-tr-issues}
    \frac{A q_0 s_i}{d}, \qquad
    \frac{A q_0 t_i}{d}, \qquad
    \frac{A q_0 N}{d}
  \end{equation}
  dyad-$d$ issues per short appointment, long appointment, and stage, respectively. Theorem~\ref{thm:adv-psf} (immediate certification, $M = 2$, log-degree $O(gd)$, batches by epoch, center, color) gives issuer-batch excess prices
  \begin{equation}\label{eq:tv-tr-psf}
  \begin{aligned}
    L_1^{(i)} &= O\!\left(a + gd + \frac{a s_i (1 + i)^2}{d}\right)
      \quad \text{(short appt.)}, \\
    L_{\mathrm{stg}}^{(i)} &= O\!\left(a + gd + \frac{a N (1 + i)^2}{d}\right)
      \quad \text{(stage)}.
  \end{aligned}
  \end{equation}
  (Across a stage, a vertex may issue a color in multiple appointments, always in distinct batches.)
  \item \emph{Fast and slow asymmetric filters:} Apply Theorem~\ref{thm:tight-bounded-delay}(1) to each short appointment (gap $gd$, $G = 2gd$, $D = A q_0 s_i / d$, $p = p_i$, $L = L_i$, $M = X^{0.05}$, $h = A$, with $L_i/(gd) = O(\sqrt{d})$ and $J/\ln M = O(1)$), and Lemma~\ref{lem:tight-batch-star} to each long appointment ($D = A q_0 t_i / d$, $p = p_i$, $M = X^{0.05}$, $h = A$; restricting retrospectively to slow winners exposes nothing online). Both yield
  \begin{equation}\label{eq:tv-tr-asym}
    I(S, U) \le L_*^{(i)}\,|S| + B_*\,|U|, \qquad
    L_*^{(i)} = \begin{cases}
      \lceil C_1 a \sqrt{d} \rceil & \text{fast}, \\
      \lceil C_1 a d \rceil & \text{slow},
    \end{cases}
    \qquad
    B_* = \lceil X^{0.1} \rceil,
  \end{equation}
  for a large absolute constant $C_1$: before rounding, the winning-side coefficient is $O(a + ad + a^2(1 + M t_i (1 + i)^2 / d)) = O(X^{0.002} + X^{0.05225} J^2) \le \lceil X^{0.1} \rceil$ (using $a, d \le X^{0.001}$, $s_i \le t_i$, $t_i / d \le 2 d^{1/4} \le 2 X^{0.00025}$, $i = O(J)$).
\end{enumerate}
Put $C_2^{\mathrm{cut}} = K_{\mathrm{row}} = Y$ in Lemma~\ref{lem:tight-voting-cuts}(1)--(2). Then each processed row has strictly fewer than $(Y + 4) B_*$ barred items, each loser incurs strictly fewer than $8 L_*^{(i)}$ approved losses per appointment, and $(B_*/(3 L_*^{(i)})) 2^{-\Omega(W)} \le 1/Y$ (as $B_* = \lceil X^{0.1} \rceil$ and $W = \Omega(\sqrt{XJ})$).

\paragraph{Locks, stage excess, and menus.}
At any instant, initial locks at $x$ in dyad $d$ come from at most two consecutive short appointments, totaling at most $2 A q_0 s_i / d$ by~\eqref{eq:tv-tr-issues}. Each extended lock comes from a slow provisional win $x \to y$ that certified inside its issuing $W$-epoch (hence within the enclosing long appointment of width $t_i W$) after advancing strictly more than $L_i$ ranks; Theorem~\ref{thm:tight-bounded-delay}(3) allows at most $(A + 1) t_i W / L_i \le (A + 1) q_0 t_i / d^{3/2}$ such issues per long appointment. Since at most two consecutive long appointments hold active extended locks, \eqref{eq:tv-tr-ratios} bounds all locked dyad-$d$ colors at $x$ (both roles) by
\begin{equation}\label{eq:tv-tr-locks}
  O\!\left(a q_0\!\left(\frac{s_i}{d} + \frac{t_i}{d^{3/2}}\right)\right)
  = O(a q_0 d^{-1/4})
  = O\!\left(a q_0 (1 + i)^{-2}\right),
\end{equation}
as $\sup_{i \ge 0} (1 + i)^2 2^{-i/4} < \infty$.

For stage-wide excess, apply Lemma~\ref{lem:tight-voting-cuts}(3) across $[P]$. Per vertex, direct losses total at most $A N$ across the $N$ epochs; by~\eqref{eq:tv-tr-asym} and~\eqref{eq:tv-tr-ratios}, approved losses across all $N/s_i$ short and $N/t_i$ long appointments of dyad $d$ total $O(a N (\sqrt{d}/s_i + d/t_i)) = O(a N d^{-1/4})$, summing to $O(a N)$ over $i \ge 0$; and $L_{\mathrm{stg}}^{(i)}$ in~\eqref{eq:tv-tr-psf} sums over $i \le i_{\max}$ to $O(a N)$ (as $\sum_i gd = O(g X^{0.001}) = o(N)$ and $\sum_i (1+i)^2 2^{-i} = O(1)$). Hence $\excop_s(S) = O(a N)|S| \le \frac{1}{4}\delta|S|$ for a large absolute constant $C_3$ (fixing $\delta = \lceil C_3 a N \rceil$).

Within stage $s$, summing direct losses ($A N$), the departure veto ($< \delta$), and---over all dyads---gross first-cut losses ($O(Y L_1^{(i')})$ per short appointment) and barred provisional wins ($O(Y B_*)$ per short and long appointment) bounds within-stage exclusions in $I_{s, i}$ by
\begin{equation}\label{eq:tv-tr-gross}
  O\!\left(a N + N Y \sum_{i'=0}^{i_{\max}}
    \left(a + g 2^{i'} + \frac{a s_{i'}(1 + i')^2}{2^{i'}} + B_*\right)\right)
  \le X^{0.12 + o(1)} = o\bigl(\min_{i'} \pi_{i'} a q_0\bigr),
\end{equation}
as $N \le 2 X^{0.02}$, $B_* = \lceil X^{0.1} \rceil$, and $\min_{i'} \pi_{i'} a q_0 = \Omega(a q_0 / J^2) = X^{0.5 - o(1)}$.

Across stages, each stage adds at most $\delta$ missed designations per vertex (Lemma~\ref{lem:adv-departure}(2)), totaling $M_* \le k_{\mathrm{stg}} \delta = O(C_3 a(N + X/W)) = O(C_3 a q_0)$. Before play, embed each stage's coordinates into $[P]$ via an independent uniform permutation. For every stage-$s$ part $D = I_{s, i}$ and later target $T = I_{s', i'}$ ($s' > s$), $|D \cap T|$ is hypergeometric with mean $|D||T|/P \le \pi_T |D|$ ($\pi_T := \pi_{i'}$). Since $\pi_{\min}^2 a q_0 = \Omega(a q_0 / J^4) \gg J$ and $N_{\mathrm{tgt}} := k_{\mathrm{stg}}(i_{\max} + 1) = \operatorname{poly}(X)$, a hypergeometric tail and union bound fix static permutations with $|D \cap T| \le 2 \pi_T |D|$ for all $s' \neq s$. Run a varying-rate frozen exponential-weight veto (cf.\ Lemma~\ref{lem:adv-ovl-inventory}): at each vertex, keep weights $w_T$, initially $1$, frozen throughout stage $s$, and veto every $c \in [P]$ with $\sum_{T \ni c} w_T > C_4 \sum_T \pi_T w_T$ (over targets $T$ with $s' > s$), where $C_4 := 128$, before any personal use in either role. Averaging over $c \in D = I_{s, i}$ via $|D \cap T| \le 2 \pi_T |D|$ vetoes at most $(2/C_4)|I_{s, i}| = |I_{s, i}|/64$ colors of $I_{s, i}$. Upon departing stage $s$ with $m_{\mathrm{st}} \le \delta$ new misses ($m_T$ in $T$), set $C_5 := 2(\mathrm{e} - 1) C_4$, fix $c_\pi > 0$ so that $\sum_{i \ge 0} c_\pi (1 + i)^{-2} \le 1$ and $C_5 c_\pi < 1$, drop expired stage-$s$ targets, and set $w_T^{\mathrm{new}} := w_T \exp((m_T - C_5 \pi_T m_{\mathrm{st}})/\delta)$. Every new miss required an earlier personal use in stage $s$ (Lemma~\ref{lem:adv-departure}(2)), so summing the non-veto inequality gives $\sum_T w_T m_T \le C_4 m_{\mathrm{st}} \sum_T \pi_T w_T$. Since $m_T / \delta, C_5 \pi_T m_{\mathrm{st}} / \delta \in [0, 1]$, $\mathrm{e}^z \le 1 + (\mathrm{e} - 1)z$, and $\mathrm{e}^{-z} \le 1 - z/2$ on $[0, 1]$,
\begin{align*}
  \sum_T w_T^{\mathrm{new}}
  &\le \sum_T w_T \left(1 + (\mathrm{e} - 1)\frac{m_T}{\delta}\right)
                  \left(1 - \frac{C_5 \pi_T m_{\mathrm{st}}}{2\delta}\right) \\
  &\le \sum_T w_T + \frac{m_{\mathrm{st}}}{\delta}\bigl((\mathrm{e} - 1) C_4 - \tfrac{1}{2} C_5\bigr)\sum_T \pi_T w_T
  = \sum_T w_T.
\end{align*}
Thus at entry to stage $s'$, every target $T = I_{s', i'}$ obeys $w_T \le N_{\mathrm{tgt}}$, bounding its prior misses by $\delta \ln N_{\mathrm{tgt}} + C_5 \pi_{i'} M_* = O(\delta J + C_5 C_3 \pi_{i'} a q_0)$.

Close the acyclic constant hierarchy: fix $C_{\mathrm{link}}$ and $p_i = \lceil a q_0 / (1+i)^2 \rceil$, then filter constants and $C_1$, then $C_3$, then $C_4, C_5, c_\pi$, then $C_P$ large enough (after $C_{\mathrm{lab}}, C_3, C_5, c_\pi$) that $|I_{s, i}| \ge 64 p_i$, the directed code fits, $C_5 \pi_i M_* \le |I_{s, i}|/128$, and~\eqref{eq:tv-tr-locks} is at most $|I_{s, i}|/128$; finally take $X$ large enough that $\delta \ln N_{\mathrm{tgt}} \le |I_{s, i}|/128$ and~\eqref{eq:tv-tr-gross} is at most $|I_{s, i}|/128$. On any dyad-$d$ proposal $x \to y$, the directed difference has at least $|I_{s, i}|/8$ colors, and each endpoint deletes at most $(1/64 + 1/64 + 1/128 + 1/128)|I_{s, i}| = (3/64)|I_{s, i}|$, leaving at least $|I_{s, i}|/32 \ge 2 p_i$ pre-filter colors (evaluated solely from earlier states at any proposed first shortage). Thus all four filters succeed.

\paragraph{Cut residues and rank-volume closure.}
Across all $O(J)$ dyads, the $O(J)$ cut streams (five per dyad) each target a subinterval of width $\Theta(W) \gg \Pow(J^6)$. Choosing distinct residue classes modulo $\Pow(J^6)$ (dividing $W$, outside reserved external strips leaving a constant fraction free) gives $m_{\mathrm{cut}} = O(1)$ and pairwise gaps $\Omega(W) \gg 2 C_{\mathrm{link}} g d$. With $C_2^{\mathrm{cut}} = K_{\mathrm{row}} = Y$, Lemma~\ref{lem:tight-voting-cuts}(1c),(2) bounds all cut charges by $O(1/Y) F = o(F)$. Physical links cost $2^{-\Omega(J)} F$, and stage departure floors cost $O(2^{-\ell} F + k_{\mathrm{stg}}(1 + P/\delta) 2^{-3 w_{\mathrm{stg}}} n) = 2^{-\Omega(J)} F$ by Lemma~\ref{lem:adv-volume}(1a) (since $F \ge n$). Permanent witnesses and frozen completion (Lemma~\ref{lem:adv-volume}(2)) yield~(3).
\end{proof}

\subsection{Direct bands and delayed votes above \texorpdfstring{$X^{0.25004}$}{X\^{}0.25004}}\label{subsec:tv-direct}

Above $E = 2^{1 + \lfloor 0.25004 \log_2 X \rfloor}$, the weighted-epoch proof loses margin in $p_0 / L$; instead we pair a direct cell-indexed palette with a full-vector binary difference code inside short pieces and share one bounded-delay vote over a much longer segment.

\begin{theorem}[Direct-band assignment above \texorpdfstring{$X^{0.25004}$}{X\^{}0.25004}]\label{thm:tight-direct-bands}
Fix constants $\delta_1 \in (0, 5 \times 10^{-5}]$ (in particular any $\delta_1 < 2.48 \times 10^{-5}$, including $\delta_1 = 10^{-300}$) and $\varepsilon \in (0, 1/16)$. Set $q_0 := \Pow(\sqrt{X/J})$, $J_0 := \Pow(J)$, $W := q_0 J_0$, and $E := 2^{1 + \lfloor 0.25004 \log_2 X \rfloor}$. Under the Part~IV standing conventions with $2 \le a \le X^{\delta_1}$ (in particular $2 \le a \le J^{10000}$), run on a shared physical rank process (Lemma~\ref{lem:adv-clock}, cap $4X$, all copies retained in $E_{\mathrm{phys}}$), passing all copies of pre-insertion gap strictly below $E$ to external rules. Then a deterministic online procedure using $O_\varepsilon(a q)$ real colors ($O(a q)$ for fixed $\varepsilon$) irrevocably assigns every copy of pre-insertion gap $\lambda \ge E$ so that:
\begin{enumerate}
  \item every assigned real color forms a global forest at all times (prior to any rank or capacity overflow);
  \item each dyadic band $[g, G) \subseteq [E, W)$ in an $O(Y)$-band cover of $[E, W)$ imposes permanent symmetric physical links $|r_u - r_v| \le C_{\mathrm{ph}} G$ for a fixed constant $C_{\mathrm{ph}}$; and
  \item all internal cut levels across the $O(Y)$ bands lie at separated integer residues (modulo $\Pow(J^6)$, outside any reserved external strips leaving a constant fraction free) with combined multiplicity $m_{\mathrm{cut}} = O(1)$, and total non-physical rank-volume charge across all bands is at most $\varepsilon F$. In particular, alongside any concurrent systems within Lemma~\ref{lem:adv-volume}(2), no capacity overflow or rank $4X$ occurs (and in isolation, for fixed $\varepsilon = 1/16$, it colors $[E, \infty)$ in $O(a q)$ colors and passes a residual multigraph of maximum degree at most $64a(4X+1) 2^E$).
\end{enumerate}
\end{theorem}

\begin{proof}
Write $A := A_{\mathrm{bd}} = 64a$, and orient each incoming copy $x \to y$ with $r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}}$, routing by $\lambda = r_y^{\mathrm{pre}} - r_x^{\mathrm{pre}}$.

\paragraph{Gaps at least $W$.}
For $\lambda \ge W$, Lemma~\ref{lem:adv-clock}(3a) gives at most $A(4X + 1)/W = O(a X / (q_0 J_0)) = O(a q)$ issues per vertex; an unissued-root private palette of $2 \lfloor A(4X + 1)/W \rfloor + 1 = O(a q)$ colors handles them globally as forests with no extra rank demands.

\paragraph{Parameters for one dyadic band.}
Take a dyadic band $[g, G)$ with powers of two $E \le g < G \le W$ obeying
\begin{equation}\label{eq:tv-db-band}
  d := \frac{W}{g}, \qquad
  2 \le r := \frac{G}{g} \le 2 \min\bigl(g^{0.00001},\, d^{1/4}\bigr),
\end{equation}
and set the powers of two $f := \Pow(\min(d^{0.04}, g^{0.00001}))$ and $k := f^2 r$. Note $d \ge 2$, $f \le 2 \min(d^{0.04}, g^{0.00001})$, and $k \ge 2$ is even. Since $g \ge E > X^{0.25004}$ and $a \le X^{\delta_1}$, Lemma~\ref{lem:adv-clock}(5a) bounds the band's degree by $A(4X+1) 2^G = \mathrm{e}^{O(G)}$. Impose permanent symmetric physical links $|r_u - r_v| \le C_{\mathrm{ph}} G$ on all copies of the band (including diverted ones), with $C_{\mathrm{ph}}$ large so Lemma~\ref{lem:adv-clock}(4c) gives charge $2^{-\Omega(G)} F$ per band.

Partition ranks into aligned Mode~I stages of width $w_{\mathrm{stg}} = q_0 f G$ ($k_{\mathrm{stg}} = \lceil 4X / w_{\mathrm{stg}} \rceil$), subdivided into $k$ \emph{segments} of width $q_0 g / f$, each into $g / (J_0 f^2 r)$ \emph{pieces} of width $W f r = q_0 J_0 f r$, and each piece into $d f r$ \emph{cells} of width~$g$. Every ratio is an exact power of two since $g / (J_0 f^2 r) \ge g^{0.99997} / (8 J_0) \ge X^{0.249} \gg 1$, and each stage has
\[
  m_{\mathrm{pc}} := \frac{g}{J_0} = \frac{q_0}{d}
\]
pieces. Disjoint colors serve even- and odd-indexed segments (each active segment is followed by an inactive one of the same parity, except at stage end). By Lemma~\ref{lem:adv-clock}(3b), each vertex makes at most $A q_0 / f$ issues per segment, $A d f r$ per piece, and $A$ per cell (including truncated final intervals). As in Theorem~\ref{thm:tight-two-release}, run one departure maximizer (Lemma~\ref{lem:adv-departure}) on a single combined pool covering both parities, with $h_s = s w_{\mathrm{stg}}$, $M_s = \min(n, \lfloor 4n 2^{-h_s} \rfloor)$, $R_\delta = 1$, no bad-name departures, fresh singletons, first-departure freeze, and Hall designations, now with trailing overlap $\ell := 100 J$, cap $h_s + w_{\mathrm{stg}} + \ell$, and departure price $\delta := \lceil C_\delta a G / J \rceil$.

\paragraph{Preliminary diversions and the tail strip.}
Divert copies in three steps:
\begin{enumerate}
  \item If $x, y$ lie in different stages, use the lower stage's $16a$ private crossing palette with mandatory departure at exhaustion (Lemma~\ref{lem:adv-departure}(4)).
  \item If $x, y$ lie in different pieces (including different segments), assign the first unused color at $x$ from $A$ private colors for $x$'s piece (Lemma~\ref{lem:adv-clock}(2); decreasing arrival times give forests). Since $g > X^{0.25004} \gg \ell$, survivors share one nominal stage and one piece. Steps~(1)--(2) use $O(a(1 + X/(q_0 f G) + X/(W f r))) = O(a q_0 / f)$ colors (as $X / (q_0 f G) \le q J / (f E) = O(q/f)$ and $X / (W f r) \le q / (f r) = O(q/f)$).
  \item In each stage with nominal top $e = h_{s+1}$, reserve the tail strip $[e - H, e)$ where $H := \lceil C_H (m_{\mathrm{pc}} + 1) G \rceil$ for a fixed $C_H > 4 C_{\mathrm{ph}}$ (diverting the whole stage if $H \ge w_{\mathrm{stg}}$). Route any surviving copy with an endpoint in $[e - H, e)$ to one shared unissued-root private palette across all stages of the band. Each such copy has $r_x^{\mathrm{pre}} \in [e - H - G, e)$, placing its first $g$ boundaries in $[e - H - G + 1, e + g)$ (and if $H \ge w_{\mathrm{stg}}$, all issues lie in width $w_{\mathrm{stg}} \le H$). By Lemma~\ref{lem:adv-clock}(2), total diverted issues per vertex across all stages are at most
  \[
    O\!\left(a\!\left(1 + \frac{X}{q_0 f G}\right)\!\left(1 + \frac{H + G}{g}\right)\right)
    = O\!\left(a\!\left(1 + \frac{X}{q_0 f G}\right)\!\left(1 + \frac{G}{J_0}\right)\right)
    = O\!\left(\frac{a q_0}{f}\right),
  \]
  using $G / J_0 = r q_0 / d = O(q_0 / f)$ (as $f r \le 4 d^{0.29} \le 4 d$) and $X / (q_0 f J_0) = O(q / f)$, so $O(a q_0 / f)$ private colors suffice.
\end{enumerate}

The tail strip keeps departure freezes off the main menus: in each parity and color, a part enters at most one piece-star per piece. Moving from an input actor to the continuing actor (center or approved child) traverses at most $2$ physical copies per piece (freezing an uncontinuing star at its center takes at most $1$; disabled parts never merge again). Over $m_{\mathrm{pc}}$ pieces, every local tree has physical diameter at most $4 m_{\mathrm{pc}} < 4(m_{\mathrm{pc}} + 1)$. Since every departed vertex obeys $r_v \ge e$ at every settled state, any tree meeting the departure set has all members at rank at least $e - 4(m_{\mathrm{pc}} + 1) C_{\mathrm{ph}} G > e - H$. Thus outside $[e - H, e)$, no local tree at $x$ or $y$ meets the departure set (even if frozen after a piece's vector is recorded).

\paragraph{Direct and code inventories.}
For each parity, allocate a \emph{direct} pool $[P_0]$ ($P_0 := \lceil C_0 a q_0 / f \rceil$) and a \emph{code} pool $[P_1]$ ($P_1 := \lceil C_1 a q_0 / f \rceil$; total $2(P_0 + P_1)$). At each vertex $x$ and inventory, track three exclusions: (i) earlier missed stage designations, (ii) current-stage disqualifications (direct losses, first-cut losses, disabled long winners, second-cut bars), and (iii) colors issued by $x$ in the current active segment (\emph{pending} on both roles until its vote settles; $x$ issues each color at most once per segment). Sets~(ii)--(iii) reset each stage.

At piece entry (after cleanup and earlier crossings, before any use in that piece; skipped pieces ignored), $x$ records $z_x \in \{0, 1\}^{P_0}$ indicating the union of its three exclusion sets in $[P_0]$. Before $x$ crosses the piece top, its only new relevant exclusions in $[P_0]$ are its own issues in that piece (prior votes of this parity ended in the preceding inactive segment, receiver direct bars occur at the piece top, disqualifications at pending children replace pending exclusions, and no departure freeze occurs outside $[e - H, e)$). On a non-diverted copy $x \to y$ in this piece:
\begin{itemize}
  \item \emph{Unequal vectors ($z_x \neq z_y$):} using a static directed binary difference code on $[P_1]$ for length $P_0$ (Lemma~\ref{lem:adv-dircode}(1), $N_{\mathrm{dom}} = 1$, valid for $C_1 \ge 256 C_0$), take $A_{z_y} \setminus A_{z_x}$ (size $\ge P_1 / 8$) and delete all three $[P_1]$-exclusion sets at $x$ and~$y$. Immutability of $z_x, z_y$ keeps issuer and receiver roles disjoint across the piece.
  \item \emph{Equal vectors ($z_x = z_y$):} the complement of $z_x$ in $[P_0]$ has size at least $P_0 / 2$ (checked below). Deterministically split it into $d f r$ parts of sizes differing by at most $1$ (each $\ge P_0 / (2 d f r) - 1$), indexed by the piece's $d f r$ cells of width $g$. Take the part of $x$'s issuing cell and delete colors in it already issued in this piece by $x$ or $y$. Since both use the same partition of the same complement, any deleted color was issued while its issuer lay in $x$'s issuing cell, removing at most $2A$ colors. Moreover, $r_y^{\mathrm{pre}} \ge r_x^{\mathrm{pre}} + g$ places $y$ strictly above $x$'s cell, so $y$ cannot issue from this part later (later equal-vector issues use strictly higher disjoint parts) or receive in it from another cell; symmetrically $x$ cannot have received in it from a lower cell. Hence issuer and receiver roles in $[P_0]$ are also disjoint across the piece.
\end{itemize}
Thus every piece component in $[P_0]$ and $[P_1]$ is a directed star.

\paragraph{Segment adjudication, prices, and filters.}
Apply Lemma~\ref{lem:tight-voting-cuts}(1) at each piece top. Adjudicate all pieces of an active segment via one first cut $s_0$ and one second cut $z_2$ in separate middle subintervals of the next inactive segment of the same parity (omitting votes if that segment lies past $h_{s+1}$ or $4X$, leaving contested stars pending). The gaps from the active segment to $s_0$, $s_0$ to $z_2$, and $z_2$ to the next active segment are each $\Omega(q_0 g / f) \gg 2 C_{\mathrm{ph}} G$ (as $q_0 / f \gg r$). Certify issues via Lemma~\ref{lem:tight-current-cert}, and set
\begin{equation}\label{eq:tv-db-LM}
  L := \lceil g^{1.4} \rceil, \qquad
  M := X^{0.00001}, \qquad
  p := \frac{a g}{J f^2 r}.
\end{equation}
Permanently disable without replacement every provisional winner whose issuer rank rose by strictly more than $L$ before certification. Since every early child certifies by its piece top (within width $q_0 g / f$), Theorem~\ref{thm:tight-bounded-delay}(3) bounds disabled long winners at each vertex by $(A + 1) q_0 g / (f L) = O(a q_0 g / (f L))$ per segment.

Separately on each parity's $[P_0]$ and $[P_1]$ (with pre-filter menu $\ge p$, checked below), run three deterministic filters---per-segment physical, per-stage physical, and per-segment bounded-delay---each deleting at most $1/8$ of the pre-filter menu (leaving $\ge 5/8$):
\begin{enumerate}
  \item \emph{Physical filters (Theorem~\ref{thm:adv-psf}):} With immediate certification, $M = X^{0.00001}$, batches by piece, center, color, and at most $k (A q_0 / f) = A q_0 f r$ issues per stage ($\le A q_0 / f$ per segment), both yield issuer-batch excess price at most
  \begin{equation}\label{eq:tv-db-psf}
    L_{\mathrm{phys}}
    = O\!\left(a + \frac{G}{\ln M} + \frac{a A q_0 f r M}{p}\right)
    = O\!\left(\frac{G}{J}\right).
  \end{equation}
  Indeed, $a = o(G/J)$, $\ln M = \Theta(J)$, and dividing the third term by $G/J = r g / J$ gives $O(a q_0 f^3 r M J^2 / g^2)$. Using $a \le X^{\delta_1}$, $q_0 \le 2 X^{1/2} J^{-1/2}$, $f, r \le 2 g^{0.00001}$, $M = X^{0.00001}$, and $g \ge E > X^{0.25004}$,
  \begin{align*}
    \frac{a q_0 f^3 r M J^2}{g^2}
    &\le 32 J^{3/2} X^{\delta_1 + 0.50001} g^{-1.99996} \\
    &\le 32 J^{3/2} X^{\delta_1 + 0.50001 - 1.99996 \cdot 0.25004}
     = 32 J^{3/2} X^{\delta_1 - 0.0000599984}
     = o(1),
  \end{align*}
  since $\delta_1 \le 5 \times 10^{-5} < 0.0000599984$. (Across a stage, repeats of a color lie in distinct batches; within a segment each vertex issues a color at most once, partitioning issuers per color for the first cut.)
  \item \emph{Bounded-delay filter (Theorem~\ref{thm:tight-bounded-delay}(1)):} On each segment (gap $g$, log-degree $O(G)$, $D = A q_0 / f$, menu floor $p$, $L, M$ from~\eqref{eq:tv-db-LM}, $h = A$; every earlier spoke lies in at most one offered option even across differing vector partitions), for any loser set $S$ and short-winner row set $U$,
  \begin{equation}\label{eq:tv-db-asym}
  \begin{aligned}
    I(S, U) &\le L_0\,|S| + B_0\,|U|, \\
    L_0 &= \left\lceil C_2 a\!\left(1 + \frac{L + G}{g} + \frac{J}{\ln M}\right)\right\rceil
         = O(a g^{0.4}), \\
    B_0 &= \left\lceil C_2 a\!\left(1 + \frac{G + J}{\ln M} + a\!\left(1 + \frac{A q_0 M}{f p}\right)\right)\right\rceil
         = O\!\left(\frac{a G}{J} + \frac{a^2 q_0 f r J M}{g}\right),
  \end{aligned}
  \end{equation}
  using $G/g = r \le 2 g^{0.00001} \ll g^{0.4}$ and $J/\ln M = O(1)$.
\end{enumerate}
Apply Lemma~\ref{lem:tight-voting-cuts}(2) at $(z_1 = s_0, z_2)$ to rows of short provisional wins per vertex, setting $C_2^{\mathrm{cut}} := \lceil 20 / \varepsilon \rceil$ and $K_{\mathrm{row}} := \lceil 24 / \varepsilon \rceil$. Only approved items of processed rows may resume later. Global forest legality~(1) follows by induction on acting vertices and Lemma~\ref{lem:adv-departure}(3)--(4).

\paragraph{Stage excess, menus, and closure.}
Apply Lemma~\ref{lem:tight-voting-cuts}(3) to all four parity/inventory pools. Per vertex, direct losses are at most $A m_{\mathrm{pc}} = O(a G / J)$ and approved early losses are at most $8 k L_0$; since $k L_0 / (a G / J) = O(f^2 r g^{0.4} J / (r g)) = O(f^2 J g^{-0.6}) = o(1)$, total removed pairs are $O(a G / J)$. Adding~\eqref{eq:tv-db-psf} and $a$ gives $\excop_s(S) = O(a G / J)|S| \le \frac{1}{4}\delta|S|$ for large $C_\delta$ (fixing $\delta = \lceil C_\delta a G / J \rceil$).

Across all stages, a vertex incurs at most $k_{\mathrm{stg}} \delta = O(C_\delta (1 + X/(q_0 f G)) a G / J) = O(C_\delta a q_0 / f)$ missed designations (no cross-stage permutation needed). Within one stage, summing pending segment issues ($A q_0 / f$), direct losses ($A m_{\mathrm{pc}}$), \emph{gross} first-cut losses ($O(k C_2^{\mathrm{cut}} G / J)$), barred winners ($O(k K_{\mathrm{row}} B_0)$), and disabled long winners ($O(k a q_0 g / (f L))$) gives at most
\[
  O_\varepsilon\!\left(\frac{a q_0}{f} + a m_{\mathrm{pc}} + \frac{k G}{J} + k B_0 + \frac{k a q_0 g}{f L}\right)
  = O_\varepsilon\!\left(\frac{a q_0}{f}\right)
\]
exclusions per vertex: $m_{\mathrm{pc}} = q_0 / d = O(q_0 / f)$; $k G / J = f^2 r^2 g / J = O(f^2 r^2 q_0 / d) = O(q_0 / f)$ since $f^3 r^2 \le 32 d^{0.62} = O(d)$ by~\eqref{eq:tv-db-band}; this covers $O(k a G / J)$ in $k B_0$, while its second term divided by $a q_0 / f$ is $O(a f^4 r^2 J M / g) = O(J X^{\delta_1 + 0.00001 - 0.99994 \cdot 0.25004}) = o(1)$; and $k g / L \le f^2 r g^{-0.4} \le 8 g^{-0.39997} = o(1)$.

Fix $C_0 = O_\varepsilon(1) \ge 16$ large after the filter constants, $C_2^{\mathrm{cut}}, K_{\mathrm{row}}$, and $C_\delta$ ($p$ in~\eqref{eq:tv-db-LM} is independent of $C_0, C_1$) so prior misses and within-stage exclusions in $[P_0]$ sum to at most $P_0 / 2$ at every piece entry; then the equal-vector pre-filter menu has size at least
\[
  \frac{P_0}{2 d f r} - 1 - 2A
  \ge \frac{C_0 a g}{4 J f^2 r} - 1 - 128a
  \ge 4p - 1 - 128a \ge p
\]
(as $d = q_0 J_0 / g \le 2 q_0 J / g$ and $g / (J f^2 r) \ge X^{0.249} \gg 128$). Next fix $C_1 = O_\varepsilon(1) \ge 256 C_0$ large after $C_0$ so exclusions in $[P_1]$ at each endpoint total at most $P_1 / 32$, leaving an unequal-vector pre-filter menu of size at least $P_1 / 16 \ge p$. Thus all three filters succeed, costing $O_\varepsilon(a q_0 / f)$ colors per band.

\paragraph{Covering $[E, W)$ and rank-volume closure.}
Starting at $g = E$, iterate $G = g r$ with
\[
  r := 2^{\max\bigl(1,\, \lfloor \min(0.00001 \log_2 g,\, \frac{1}{4}\log_2(W/g)) \rfloor\bigr)}
\]
until $G = W$. Since $g < W$ are powers of two, $d \ge 2$ and $g^{0.00001} > 1$, so~\eqref{eq:tv-db-band} and $G \le W$ hold throughout. While $0.00001 \log_2 g \le \frac{1}{4}\log_2(W/g)$, $\log_2 g$ grows by at least $1.000005$ per step (as $0.00001 \log_2 E \ge 2$), taking $O(1)$ bands since $\log_2 W / \log_2 E = O(1)$. Thereafter, while $\log_2(W/g) \ge 4$, $\log_2(W/g)$ drops by a factor at most $7/8$ per step, taking $O(\log_2 \log_2 W) = O(Y)$ bands, plus at most $3$ steps with $r = 2$. Thus $O(Y)$ bands partition $[E, W)$. Since $1/f \le d^{-0.04} + g^{-0.00001}$ and $g$ visits distinct powers of two in $[E, W)$,
\[
  \sum_{\text{bands}} \frac{1}{f}
  \le \sum_{j=1}^\infty 2^{-0.04 j} + \sum_{j=0}^\infty (2^j E)^{-0.00001}
  = O(1),
\]
giving $O_\varepsilon(a q_0) = O_\varepsilon(a q)$ colors across all bands (plus $O(a q)$ for $\lambda \ge W$).

Each of the $O(Y)$ bands has four cut streams (two parities, two cuts), each in an inactive segment of width $q_0 g / f \ge X^{0.74} \gg \Pow(J^6)$ (an exact multiple of $\Pow(J^6)$). Assigning distinct residues modulo $\Pow(J^6)$ outside reserved external strips (leaving a constant fraction free) gives $m_{\mathrm{cut}} \le 1$ across all bands ($O(1)$ with external systems). Every band obeys $(B_0 / (3 L_0)) 2^{-\Omega(q_0 g / f)} = 2^{-\Omega(X^{0.74})} \le 1/K_{\mathrm{row}}$. By Lemma~\ref{lem:adv-clock}(4c), Lemma~\ref{lem:adv-volume}(1a) ($R_\delta = 1$, $\ell = 100 J$, $w_{\mathrm{stg}} \ge X^{0.75}$), and Lemma~\ref{lem:tight-voting-cuts}(1c),(2), total non-physical charge is at most
\[
  O\bigl(Y(2^{-\Omega(E)} + 2^{-100 J})\bigr) F
  + \frac{4}{C_2^{\mathrm{cut}}}\, F
  + \frac{14}{3 K_{\mathrm{row}}}\, F
  \le \varepsilon F
\]
for large $X$ (since $4/20 + 14/72 < 1/2$). Frozen completion (Lemma~\ref{lem:adv-volume}(2)) and Lemma~\ref{lem:adv-clock}(5b) complete~(3).
\end{proof}

\section{Synchronized actors, compatible histories, and virtual proxy classes}\label{sec:tight-sync-proxy}

This section develops the header-synchronization and delayed-address primitives
for Part~IV's full-width epoch arguments, retaining the Part~IV standing
conventions (in particular~\eqref{eq:adv-params}). For acyclicity,
Subsection~\ref{subsec:tsp-coherent} first derives a common-class bound for
pre-header records with mutually compatible histories
(Lemma~\ref{lem:tight-coherent-slots}) directly from
Section~\ref{sec:adv-overlapping-cuts}. Subsection~\ref{subsec:tsp-sync-split}
verifies pre-header snapshot substitution and establishes a zero-omission,
threshold-$1$ single-epoch split with a constant-color auxiliary graph
(Lemma~\ref{lem:tight-sync-split}). Subsection~\ref{subsec:tsp-sync-actors}
combines these into an $O(\sqrt{X})$-bit epoch-header and repeated-slot deletion
lemma for both polynomial stages and stages with $T \le X^{0.02}$
(Lemma~\ref{lem:tight-sync-actors}), plus a single-color strengthening when the
raw physical graph gives short addresses (Lemma~\ref{lem:tight-short-addr}).
Subsection~\ref{subsec:tsp-virtual-proxy} establishes an abstract
virtual-proxy-class lemma giving bounded-log-degree delayed reverse addresses,
short-diameter reverse-split blocks, and a hidden-member crossing bound
(Lemma~\ref{lem:tight-virtual-proxy}).

\subsection{Compatible-history common-class bound}\label{subsec:tsp-coherent}

Fix a single real stream of one physical palette and constants
$A, C_{\mathrm{p}} \ge 1$ (held fixed for sufficiently large $X$). Assume the
counts of colors $P$, positions, slots, streams, epochs, and successive holders
or inputs per name are all at most $X^{C_{\mathrm{p}}}$, and that the stream
satisfies:
\begin{enumerate}
  \item \emph{Physical epoch components and ball growth.} Each real color stays
    in this stream. In each epoch of its parity, after contracting entering true
    trees from earlier epochs, only one input actor can act per contracted part.
    Every physical component within the epoch shares an epoch integer and fresh
    epoch word (drawn before each actor's first action in the epoch), and any
    two of its input actors lie at weighted distance at most $D_\mu$ in the
    growing physical graph. In the final union of the growing physical graph
    (and likewise the physical-and-virtual graph), every anchor $x$ and radius
    $\rho \ge 0$ obey
    \begin{equation}\label{eq:tsp-ball}
      \log_2\!\bigl(2 + |\{y : \operatorname{dist}(x, y) \le \rho\}|\bigr)
      \le C_{\mathrm{b}}(\rho + J)
    \end{equation}
    for a fixed constant $C_{\mathrm{b}}$ (cf.\ Lemma~\ref{lem:adv-clock}(6c)).
  \item \emph{First-crossing and stationary elections.} The first-crossing and
    stationary-frozen rules of Lemma~\ref{lem:adv-cooldown}(2) apply: between
    consecutive physical participations of a part, its epoch input actor changes
    only to another input actor in the preceding physical component via the
    ensuing election, and intervening idle epochs cannot install a new
    continuing actor. Thus the length-$\le D_\mu$ physical paths of all
    consecutive input changes exist before every subsequent use, including an
    unconsumed (possibly temporarily barred) role at an epoch header.
  \item \emph{Epoch-permission rectangle bound.} For positive integers
    $t, s_0 = O(J)$, every $t$ distinct epochs of this parity share strictly
    fewer than $s_0$ common permitted colors in the static epoch permission
    masks (shared across all actors in the stream and stage, gating all physical
    use including an unissued receiver).
  \item \emph{Overlapping-cuts infrastructure.} Positions are grouped into
    $n_f \le X^{C_{\mathrm{p}}}$ consecutive pieces $[0, n_f)$ carrying the
    growing weighted-ball lists of full radius $D_*$ (containing every
    unclipped member's path to its current holder through the snapshots of
    interest, preserved monotonically thereafter), pre-draw two-anchor
    marked-slot lists, and directed synchronizing rank demands of
    Lemma~\ref{lem:adv-two-anchor}, with fresh $R$-bit position words
    ($R \ge C_{\min} J$, large $C_{\min}$). Suppose the uncovered-slot threshold
    at chosen anchor pairs obeys $k_* \le J^{A+5}$ (e.g.\
    $k_* = \lceil C_2(1 + (D_* + J)/R)\rceil$ when $D_*/R = O(J^{A+4})$), every
    meeting position along a trajectory has at most $2^{O(BG)}$ contracted input
    actors, every terminal subinterval of length at most $\theta \ge 16$ obeys
    $\Gamma_{\mathrm{term}} = O(D_{\mathrm{piece}})$ ($D_{\mathrm{piece}} \ge 1$),
    and Assumption~3 of Lemma~\ref{lem:adv-linear-split} holds on every
    contiguous subinterval of length $h > \theta$ for a nondecreasing integer
    gap $\Delta(h) \le h/16$. Suppose also that the static overlapping-window
    calendar masks $\{A_W\}$ of Theorem~\ref{thm:adv-ovl-cuts} include the
    sample size $s_{\mathrm{cal}} \in [b/2, b]$ below (a multiple of $2 J^4$, so
    $s_{\mathrm{cal}} \ge C_{\mathrm{s}} J^2$). Write
    \begin{equation}\label{eq:tsp-mu-ovl}
      \mu_{\mathrm{ovl}}
      := \exp\!\left(
           29 \sum_{\substack{d' = 2^m \\ 1 \le d' \le \Pow(n_f)}}
           \frac{\Delta(d')}{d'}
         \right)
    \end{equation}
    for the expected window-multiplicity bound of Theorem~\ref{thm:adv-ovl-cuts}.
\end{enumerate}

\paragraph{Pre-header records and compatibility.}
For a name $v$, color $c$, actor $x$, and epoch $e$ of the stream's parity, a
\emph{pre-header record} at $(x, e)$ certifies that, immediately before $x$
draws its fresh epoch-$e$ word, $x$ holds $v$'s true part in color $c$, $v$ is unclipped in $c$,
and all elections or votes for this role are settled. No physical issue at
$(x, e)$ is required ($x$ may be idle, barred, or waiting), whereas a holder
acquired only after the draw may never be cited.

Attach permanently to each pre-header record the chronological sequence of epoch
input actors of $v$'s true part across all physically participating epochs
\emph{strictly before} $e$, followed by dummy entry $(x, e)$, along with those
past header values (integer and word) and input changes. A change from an actor
at epoch $j$ to a different actor at the next entry is a \emph{transfer} dated
to $j$ (length at most $D_\mu$ by Condition~2); the sequence begins at $v$ with
no prior motion of an isolated part. For each actual participating epoch $j < e$,
the \emph{arriving prefix at $j$} is the ordered list of all prior transfers
(actors and dates) strictly before $j$, uniquely determining the epoch-$j$ input
actor.

A family of pre-header records for a fixed $v$ in \emph{distinct} colors is
\emph{compatible} if, whenever two records share an actual earlier physical
participation in the same epoch $j$ whose epoch-$j$ input actors have equal
epoch integers and words, their arriving prefixes at $j$ coincide. Compatibility
depends solely on stored entries strictly prior to both recorded headers and is
hereditary under deletion.

\begin{lemma}[Common-class threshold for compatible header histories]\label{lem:tight-coherent-slots}
Assume Conditions~1--4 and set $b := \lceil J^{10A + 100}\rceil$. Fix a
completed prefix of play passing the overflow stop of
Lemma~\ref{lem:adv-two-anchor} and obeying $\{A_W\}$ for a sample size
$s_{\mathrm{cal}} \in [b/2, b]$ that is a multiple of $2 J^4$.
\begin{enumerate}
  \item \emph{Common-class size.} Let $G_{\mathrm{all}} \subseteq [P]$ satisfy
    $|G_{\mathrm{all}}| \ge b$, with one fixed epoch slot $(x_c, e_c)$ per
    $c \in G_{\mathrm{all}}$ (possibly distinct epochs or actors). If every
    $v \in S$ holds a compatible family of pre-header records at $(x_c, e_c)$
    across $c \in G_{\mathrm{all}}$, then
    \begin{equation}\label{eq:tsp-coherent-size}
      \log_2(2 + |S|)
      = O\!\Bigl(
          (t + 1) D_\mu + J
          + J^2 \mu_{\mathrm{ovl}}\bigl(BG + s_{\mathrm{cal}} J + D_{\mathrm{piece}}\bigr)
        \Bigr).
    \end{equation}
    In particular, since $s_{\mathrm{cal}} \le b$, if $\mu_{\mathrm{ovl}} = O(J)$
    (e.g.\ $O(J^{1/2})$ in Corollary~\ref{cor:adv-cc-final}), then
    $\log_2(2 + |S|) = O\bigl((t + 1) D_\mu + J + J^3(BG + bJ + D_{\mathrm{piece}})\bigr)$.
  \item \emph{Retrospective extraction of compatible records.} Fix $v$ and any
    set of its unclipped incidences on the prefix. Track each color $c$ at a
    single location (initially $v$) until its last physically participating
    epoch (retiring $c$ afterward), keeping $c$ between consecutive
    participating epochs at the next participation's input actor (unchanged
    across idle epochs). Processing epochs $e$ of the stream's parity
    chronologically, before epoch-$e$ moves, call a location holding at least
    one surviving color \emph{old}, group all old locations taking an epoch-$e$
    header by $(\text{epoch integer}, \text{epoch word})$, retain one location
    per group (by any deterministic preference, e.g.\ a transfer sequence of
    length at most $t$), discard all colors at other locations in the group, and
    advance surviving colors along their epoch-$e$ transfers (retiring finished
    colors). Then:
    \begin{enumerate}
      \item[(a)] entering every epoch $e$, all surviving colors at any single
        old location share the same arriving prefix; and
      \item[(b)] for each $c$, recording a pre-header record at $c$'s old
        location in any epoch $e$ where it takes a header without having been
        discarded at any \emph{strictly earlier} grouping (including $c$'s own
        deletion epoch, or an earlier idle epoch before deletion) produces valid
        pre-header records that are compatible across all distinct colors.
    \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~1.} The case $|S| \le 1$ is immediate; assume $|S| \ge 2$. Pick a
maximal subfamily $S' \subseteq S$ at pairwise physical distance strictly
greater than $(2t + 3) D_\mu$ on the fixed prefix (offline, introducing no
online ordinal or registration). By~\eqref{eq:tsp-ball},
$|S| \le 2^{O((t+1)D_\mu + J)} |S'|$.

Fix distinct $v, w \in S'$. For every $c \in G_{\mathrm{all}}$, both lie in the
single unacted true input part of $x_c$ just before $x_c$'s epoch-$e_c$ word
draw, so their first $c$-meeting occurred before clipping in an epoch $< e_c$.
Suppose for contradiction that some unordered pair of distinct position slots
$\{(y_1, \tau), (y_2, \tau)\}$ at position $\tau$ of epoch $j$ (slots encode
epoch and position) witnesses their first meeting in $s_0$ distinct colors
$c_1, \dots, c_{s_0} \in G_{\mathrm{all}}$. For each $r \in [s_0]$, epoch
$j < e_{c_r}$ is an actual participating epoch of $v$ in $c_r$. Contracting
entering parts, all motion up to $\tau$ stays in one epoch-$j$ physical
component (including any waiting input attached to another actor), so $v$'s
position-$\tau$ input actor ($y_1$ or $y_2$) shares that component---and thus,
by Condition~1, its epoch-$j$ integer and word---with $v$'s epoch-$j$ input
actor $a_r(v)$. Because $y_1$ and $y_2$ share one fixed epoch-$j$ header, all
$a_1(v), \dots, a_{s_0}(v)$ share that header regardless of which side holds $v$.
Compatibility forces their arriving prefixes at $j$ to coincide, giving a common
epoch-$j$ input actor $a_*(v)$ and prior transfer sequence. By Condition~3 this
sequence has fewer than $t$ transfers (else all $s_0$ colors pass the masks on
the first $t$ distinct transfer epochs), so
$\operatorname{dist}_{\mathrm{phys}}(v, a_*(v)) \le t D_\mu$ by Condition~2.
Symmetrically, $w$ has a common epoch-$j$ input actor $a_*(w)$ with
$\operatorname{dist}_{\mathrm{phys}}(w, a_*(w)) \le t D_\mu$. In color $c_1$,
$a_*(v)$ and $a_*(w)$ share one epoch-$j$ physical component, giving
$\operatorname{dist}_{\mathrm{phys}}(a_*(v), a_*(w)) \le D_\mu$ by Condition~1
(and $\le 3 D_\mu$ even via $y_1, y_2$). Hence
$\operatorname{dist}_{\mathrm{phys}}(v, w) \le (2t + 3) D_\mu$, contradicting
$v, w \in S'$.

Hence, for any distinct $v, w \in S'$ and ordered anchor pair $(a_1, a_2)$ at
any pre-overflow word update, stability of $\mathcal{R}(a_1, a_2)$ leaves fewer
than $k_*$ distinct slots in uncovered matches for $(v, w)$ (as in
Lemma~\ref{lem:adv-two-anchor}(2)), giving at most $\binom{k_* - 1}{2} \le k_*^2$
unordered slot pairs and at most
\begin{equation}\label{eq:tsp-f-coh}
  f := 1 + s_0 k_*^2
\end{equation}
colors of $G_{\mathrm{all}}$ in which $v$ and $w$ have a first meeting with both
input slots eligible on $(a_1, a_2)$, already drawn, and unmarked. This replaces
only $b_{\mathrm{ph}}$ in Lemma~\ref{lem:adv-two-anchor}(2), leaving the
single-position input-actor bound $2^{O(BG)}$ intact.

Pick $G_{\mathrm{init}} \subseteq G_{\mathrm{all}}$ of size
$s_{\mathrm{cal}} \in [b/2, b]$ (a multiple of $2 J^4$) and set
$F_* := \lceil J^{4A + 40}\rceil$. Since $k_* \le J^{A+5}$, $s_0 = O(J)$, and
$s_{\mathrm{cal}} = \Theta(J^{10A + 100})$, we have $f = O(J^{2A + 11})$ and
\[
  J^2\!\left(3 f + \frac{s_{\mathrm{cal}} f}{F_*} + 2 F_*\right)
  = O\!\left(J^{2A + 13} + s_{\mathrm{cal}} J^{-2A - 27} + J^{4A + 42}\right)
  = o(s_{\mathrm{cal}}),
\]
satisfying the color-loss condition of Theorem~\ref{thm:adv-ovl-cuts}(2) for
large $X$ (since $\lfloor \log_{4/3}(n_f)\rfloor + 1 = O(J)$). Stop each
$c \in G_{\mathrm{init}}$ at the pre-header snapshot $\sigma_c^*$ immediately
before $x_c$'s epoch-$e_c$ word draw: follow current true holders for
$\sigma \le \sigma_c^*$, and retain terminal holder $x_c$ and its tree for
$\sigma > \sigma_c^*$. Every pairwise first meeting of $S'$ in $c$ precedes
$\sigma_c^*$ and clipping (none is pending at $\sigma_c^*$, since $S'$ already
sits in $x_c$'s unacted input part), and every member's unclipped
length-$\le D_*$ path to its holder through $\sigma_c^*$ persists monotonically
thereafter (placing $S'$ on $x_c$'s ball list by $\sigma_c^*$ without requiring
post-$\sigma_c^*$ unclipped ownership). For $\sigma > \sigma_c^*$, color $c$'s
meeting words are already drawn and $x_c$ already meets the rank thresholds of
all containing intervals. Thus Assumptions~1--3 of
Lemma~\ref{lem:adv-linear-split} hold on $S'$ with $\Gamma = O(BG)$, and since
all pruning, recursion, and witness partners stay inside $S'$ (never using
$S \setminus S'$), \eqref{eq:tsp-f-coh} governs every pair encountered. Applying
Lemma~\ref{lem:adv-linear-split} and Theorem~\ref{thm:adv-ovl-cuts}(c) to
$(S', G_{\mathrm{init}})$ (at most $O(J^2)$ passable canonical windows of
expected multiplicity $\le \mu_{\mathrm{ovl}}$, paying $O(BG + s_{\mathrm{cal}} J)$
per contributing split and $O(D_{\mathrm{piece}})$ per terminal) gives
$\log_2(2 + |S'|) = O\bigl(J^2 \mu_{\mathrm{ovl}}(BG + s_{\mathrm{cal}} J + D_{\mathrm{piece}})\bigr)$.
Multiplying by $2^{O((t+1)D_\mu + J)}$ proves~\eqref{eq:tsp-coherent-size}.

\emph{Part~2.} For~(a), induct on $e$. Initially all colors sit at $v$ with the
empty arriving prefix. Assuming~(a) holds entering $e$, fix a location $y'$ holding at
least one surviving color after epoch-$e$ moves. Every incoming transfer
$x \to y'$ ($x \ne y'$) lies in one epoch-$e$ physical component, so $x$ and
$y'$ both take epoch-$e$ headers with identical integer and word. Hence every
such transfer leaves the unique retained old location $x$ of that group; if $y'$
itself was old at entry to $e$, then $y' \ne x$ lay in the same group and its
old colors were discarded. Thus every surviving color at $y'$ receives $x$'s
common prefix followed by $x \to y'$ dated to $e$. If instead $y'$ receives no
incoming transfer, all its surviving colors stayed at $y'$, preserving their
common prefix. Returns to previously visited actors work without change.

For~(b), if an old location $y$ holding an unretired color $c$ takes an
epoch-$e$ header, then $y$ is the settled, unclipped holder of $v$'s part in $c$
(installed by the prior transfer; any intervening election changing the holder
would prevent $y$ from being the next participating input, and a temporary bar
at an idle epoch leaves $y$ in place), so the record matches the true pre-header
history without retroactively changing earlier decisions. Given two such records
in distinct colors $c_1, c_2$ at epochs $e_1, e_2$ sharing an actual earlier
participation at $j < \min(e_1, e_2)$ with equal epoch-$j$ integer and word,
neither color was discarded before its record epoch, so both survived epoch $j$'s
grouping. Thus their epoch-$j$ input actors were the same retained old location
at $j$, and~(a) gives equal arriving prefixes at $j$.
\end{proof}

\begin{remark}[Scope, parameter scale, and restricted covers]\label{rem:tsp-coherent-scope}
Lemma~\ref{lem:tight-coherent-slots}(1) lowers $b$ to $\operatorname{poly}(J)$
only for compatible pre-header histories, not unrestricted payment tests; with
$A = 10^8 + 10010$, $V = \sqrt{X}$, $g = \lceil J/100\rceil$, $G \le g J^A$,
$T = B^{100} \le X^{0.02}$, $D_{\mathrm{piece}} = O(gT)$,
$\mu_{\mathrm{ovl}} = O(J^{1/2})$, and $D_\mu = O(gT + V/J)$, one gets
$J^3(BG + bJ + D_{\mathrm{piece}}) = o(V/J)$ and hence
$\log_2(2 + |S|) = O(V)$ (absorbing $(t+1)D_\mu$ into
Lemma~\ref{lem:tight-sync-actors}'s epoch-integer constant). Part~1 holds for
any initial symmetric relation of max degree $2^{\Delta_{\mathrm{sep}}}$
leaving fewer than $s_0$ first-meeting colors per slot pair on $S'$, replacing
$(t+1)D_\mu + J$ by $\Delta_{\mathrm{sep}}$. In Part~2, a small vertex cover
follows from a maximal matching only after restricting the incidence graph to
surviving records (where every matching is compatible by~(b)), not for arbitrary
incompatible records.
\end{remark}

\subsection{Pre-header snapshots, zero-omission splits, and constant-color addresses}\label{subsec:tsp-sync-split}

When $R$ exceeds $D_\mu$ by a large constant factor, marking \emph{every}
uncovered equal slot pair (threshold~$1$) eliminates color omissions. We next
record pre-header snapshot substitution, this threshold-$1$ marking and
zero-omission split, and the resulting single-epoch intersection bound and
auxiliary graph.

\begin{lemma}[Pre-header snapshots, zero-omission split, and auxiliary graph]\label{lem:tight-sync-split}
Fix a stream with $P \le X^{C_{\mathrm{p}}}$ colors and
$N_{\mathrm{pos}} \le X^{C_{\mathrm{p}}}$ ordered positions on a growing
weighted physical-and-virtual graph obeying~\eqref{eq:tsp-ball} (fixed
$C_{\mathrm{p}} \ge 1$).
\begin{enumerate}
  \item \emph{Pre-header snapshot substitution.} In any application of
    Theorem~\ref{thm:adv-ovl-cuts} or Corollary~\ref{cor:adv-cc-final}(2) to
    true-tree common classes with clipping radius $D_*$, replacing each
    specified color's pre-service snapshot by a pre-header snapshot (stopping
    that color's history separately there and keeping its current holder's tree)
    preserves the anchor lists, omission counts, terminal pieces, and resulting
    common-class bound (in particular $\log_2(2 + M) = O(J^3 g T_i/\beta)$ in
    Corollary~\ref{cor:adv-cc-final}(2)), with no subsequent service required.
  \item \emph{Threshold-$1$ marking and directed demands.} Suppose fresh
    position words of length $R \ge C_1(D_{\mathrm{rad}} + J)$
    ($D_{\mathrm{rad}} \ge 1$, $C_1$ large relative to
    $C_{\mathrm{p}}, C_{\mathrm{b}}$) are drawn independently and uniformly per
    actor above earlier active positions before any action there (first
    positions may initialize on isolated names). At each anchor $a$, maintain a
    chronological list $L_{\mathrm{ph}}(a)$ appending names on first entry into
    $\{y : \operatorname{dist}(a, y) \le C_{\mathrm{rad}} D_{\mathrm{rad}}\}$
    (fixed $C_{\mathrm{rad}}$). At each word draw $(y, \tau)$, register each
    eligible membership in $y$'s current input part for names already on
    $L_{\mathrm{ph}}(a)$ before the draw. For each ordered anchor pair
    $(a_1, a_2)$ (allowing $a_1 = a_2$), compare distinct recorded slots of the
    same color and position; whenever an uncovered equal pair exists (neither
    slot yet in $\mathcal{R}_{\mathrm{ph}}(a_1, a_2)$), mark both slots in
    $\mathcal{R}_{\mathrm{ph}}(a_1, a_2)$, repeating to stability with fixed
    ties. Stop if any $(a_1, a_2)$ reaches $\ell_1 := \lceil C_4 X / R\rceil$
    markings. For sufficiently large $C_4$, the stop occurs with probability at most
    $2^{-\Omega(X)}$ (simultaneously over polynomially many epochs and streams);
    before the stop, $|\mathcal{R}_{\mathrm{ph}}(a_1, a_2)| \le 2\ell_1 \le \operatorname{poly}(X)$,
    and every eligible equal pair is covered by the next snapshot.

    Grouping positions into $q_{\mathrm{b}} \le X^{C_{\mathrm{p}}}$ consecutive
    blocks $[0, q_{\mathrm{b}})$, for each contiguous $h$-block interval $I$
    with radius $D_I \ge 1$ and allowance $\Lambda_I := \lceil C_3(D_I + J)\rceil$,
    link every source $x$, via every ordered $(a_1, a_2)$ within distance $D_I$
    of $x$ and every previously marked $(y, \tau) \in \mathcal{R}_{\mathrm{ph}}(a_1, a_2)$
    with $\tau \in I$, to the current root in $I$ (recomputed after each
    insertion, retaining earlier links) in every color where $y$ was unissued at
    the draw (using only lists completed before the current cleanup; excluded
    from distance balls). This incurs log outdegree $O(D_I + J)$ per $(x, I)$
    and an arbitrarily small $o(1)$ fraction of final rank volume for large
    $C_3$, with no indegree bound.
  \item \emph{Zero-omission binary split.} Fix a completed prefix passing the
    stop of~(2), a set $C \subseteq [P]$ of $s \ge 1$ colors, a family $U$ of
    names, and $I = [\ell_0, \ell_0 + h) \subseteq [0, q_{\mathrm{b}})$ such
    that every distinct pair in $U$ first meets in $I$ for every $c \in C$ (each
    color optionally stopped at its own pre-draw or pre-header snapshot, keeping
    its terminal holder and paths). Assume that within any single position all
    actors on the root path share equal words, the original input on a member's
    side is unique, earlier-position meetings precede later-position input
    words, earlier input parts are laminar, single-position components have at
    most $2^{O(\Gamma_{\mathrm{sp}})}$ actors ($\Gamma_{\mathrm{sp}} \ge 1$),
    and members stay within distance $C_{\mathrm{rad}} D_{\mathrm{rad}}$ of
    their input-tree roots through each meeting draw (and of each left-class
    root). Assume further that for a cut $j \in (\ell_0, \ell_0 + h)$ and gap
    $\Delta_h \ge 1$, once a member's root in $d \in C$ passes $I$'s first
    inactive threshold (after earlier active ranks and before $I$'s first word,
    with the initial exception for isolated actors), its subsequent path through
    $I$ stays within distance $D_I$, and every draw in blocks
    $\ge j + \Delta_h$ exceeds all acting ranks in blocks $< j$ by strictly more
    than $\Lambda_I$. Then there exist $U_L, U_R \subseteq U$ such that:
    \begin{enumerate}
      \item[(a)] every distinct pair in $U_L$ first meets in
        $[\ell_0, j + \Delta_h)$ in \emph{all} $s$ colors of $C$;
      \item[(b)] every distinct pair in $U_R$ first meets in
        $[j, \ell_0 + h)$ in \emph{all} $s$ colors of $C$; and
      \item[(c)] $|U| \le 2^{O(\Gamma_{\mathrm{sp}} + s J)} |U_L| |U_R|$, with
        implied constant depending only on $C_{\mathrm{p}}$.
    \end{enumerate}
  \item \emph{Single-epoch constant-color intersection and auxiliary graph.}
    Consider a single physical epoch started from singleton actors (joining
    unissued roots and keeping the receiver, with root paths visiting positions
    in increasing order, length at most $\gamma$ per position, and at most
    $2^{O(\Gamma_{\mathrm{sp}})}$ actors per position component). Group its
    visits of this parity into $q_{\mathrm{b}}$ consecutive wide blocks of $Q$
    visits each, each block spanning at least
    $c_{\mathrm{blk}} m_{\mathrm{c}} g Q$ ranks (constant
    $c_{\mathrm{blk}} > 0$, $\gamma \le m_{\mathrm{c}} g$,
    $\gamma Q \ge c_g J$), with $Q$ above a sufficiently large constant. Give each block an
    independent individual-index raw mask of rate $\rho_0 \in (0, 1)$, and
    impose wide-block spacing $d_0 \ge c_d \log_2(2 q_{\mathrm{b}})$ per color
    (fixed $c_d > 0$, $d_0$ above a sufficiently large constant; extra tests only delete
    choices). Set $D_\mu := C_0 \gamma Q(1 + q_{\mathrm{b}}/d_0)$ (the
    physical-component diameter bound), and run~(2) on the physical forests with
    $D_{\mathrm{rad}} = D_\mu$ (requiring $R \ge C_1(D_\mu + J)$) and
    \begin{equation}\label{eq:tsp-dir-allow}
      D_I = C_5 \gamma Q(1 + h/d_0), \qquad
      \Lambda_I = \bigl\lceil C_3(D_I + J)\bigr\rceil,
    \end{equation}
    for $h$-block intervals $I$ ($C_5$ large for the physical ball-path bound).
    Then for any fixed integer $s \ge 1$, the static raw masks may be required
    (failure probability $X^{-\Omega(1)}$, compatible with other static tests)
    to leave every $s$-set of colors with at most
    $O_s(J + q_{\mathrm{b}} \rho_0^s)$ starting blocks $i$ whose range
    $[i, \min(i + \theta, q_{\mathrm{b}}))$ has a raw-permitted block for each
    color in the set (for a large constant $\theta$ independent of $s, X$,
    chosen before $d_0$). Whenever this holds, on every prefix passing~(2)
    and for any $s$ specified colors, the intersection $U$ of one physical
    component per color obeys
    \begin{equation}\label{eq:tsp-Ds}
      \log_2(2 + |U|)
      \le D_s
      := O_s\!\Bigl(
           q_{\mathrm{b}}(\Gamma_{\mathrm{sp}} + s J)
           + \gamma Q\bigl(J + q_{\mathrm{b}} \rho_0^s\bigr)
         \Bigr),
    \end{equation}
    even if no single block permits all $s$ colors. Moreover, the growing
    undirected auxiliary graph $\mathcal{H}_{\mathrm{aux}}$ adding a permanent
    edge between two distinct names whenever their physical actors share a
    physical component in at least $s$ colors of the same stream in one epoch
    (updated after each physical insertion before subsequent header choices,
    imposing no rank demands and excluded from distance balls) has maximum log
    degree $O(D_s + s J)$ at every prefix across at most $X^{C_{\mathrm{p}}}$
    epochs.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~1.} The overlapping-cuts proof uses only three properties of each
color's terminal snapshot: (i)~every pairwise first meeting of the family in
that color strictly precedes the snapshot and clipping, so its input parts,
words, and trajectory order were fixed earlier; (ii)~required paths to the
current holder have length at most $D_*$ through the snapshot, and persist
monotonically to the terminal holder thereafter; and (iii)~in the two selections
and binary split of Lemma~\ref{lem:adv-linear-split}, each role followed to a
first meeting retains its original history through that meeting (no first
meeting is pending, as the family already lies in one common input part at the
snapshot). All three hold at a pre-header snapshot: for any stopped color we
simply retain its terminal holder and tree. Thus
Lemma~\ref{lem:adv-linear-split} and Theorem~\ref{thm:adv-ovl-cuts} yield the
exact same bound, using only input-word tests, physical pair bounds,
synchronization, and clipping lengths (prior to any true-tree density test).

\emph{Part~2.} Witnessing $\ell_1$ markings at $(a_1, a_2)$ specifies
$(a_1, a_2)$ ($2X$ bits) and, per pair, two ordinals on
$L_{\mathrm{ph}}(a_1), L_{\mathrm{ph}}(a_2)$ ($O(D_{\mathrm{rad}} + J)$ bits
by~\eqref{eq:tsp-ball}), the color, position, and two occurrence counters
($O(J)$ bits each): $2X + O(\ell_1(D_{\mathrm{rad}} + J))$ bits total. Each
reference is predictable before its draw (even before its partner is known).
The $\ell_1$ pairs are pairwise slot-disjoint ($2\ell_1$ distinct slots), so
each later draw matches its earlier draw's word with conditional probability
$2^{-R}$. A union bound gives
$2^{2X + O(\ell_1(D_{\mathrm{rad}} + J)) - \ell_1 R} = 2^{-\Omega(X)}$ for
large $C_1$ then $C_4$ (over polynomially many epochs and streams, with no bound
on colors per slot pair), and stability covers every eligible equal pair. For
directed demands, \eqref{eq:tsp-ball} gives $2^{O(D_I + J)}$ anchor pairs within
distance $D_I$ of $x$, each contributing $\le 2\ell_1 \cdot \operatorname{poly}(X)$
targets across colors and successive roots, so log outdegree is $O(D_I + J)$.
Summing $2^{1 - \Lambda_I} \cdot 2^{O(D_I + J)}$ via Lemma~\ref{lem:adv-clock}(4b)
over $O(q_{\mathrm{b}}^2)$ intervals and polynomially many streams gives $o(1)$
of final rank volume for large $C_3$, with no indegree bound.

\emph{Part~3.} Take snapshots after stable rank cleanups and just before the
next group of word draws ($|U| \le 1$ is immediate). Call $\{v, w\}$
\emph{ready at $\sigma$} if both input words of their first meeting are already
present by $\sigma$ in \emph{every} $c \in C$. Any $S \subseteq U$ of size
greater than $2^{C_{\mathrm{cut}} s J}$ (large $C_{\mathrm{cut}}$) in a single
tree at $\sigma$ with root $x$ contains a ready pair. Indeed, take a largest
cell $S_1 \subseteq S$ sharing the same vector over $c \in C$ of next
first-meeting positions with $S$ after $\sigma$ (or absence) and the bit telling
whether the member's own input word is present (loss $2^{O(sJ)}$); as in Step~1
of Lemma~\ref{lem:adv-linear-split}, for every distinct pair in $S_1$ and
$c \in C$, either both meeting words are present or both lie after $\sigma$ (any
meeting after the common next position follows both next meetings). Refine $S_1$
by membership in the earlier input parts of all slots on the \emph{final} list
$\mathcal{R}_{\mathrm{ph}}(x, x)$ per $c \in C$; by laminarity, each color gives
at most $1 + |\mathcal{R}_{\mathrm{ph}}(x, x)| = \operatorname{poly}(X)$
patterns (another $2^{O(sJ)}$ loss), leaving a cell $S_2$ with $|S_2| \ge 2$. If
two members of $S_2$ still lacked both meeting words in some $c \in C$, both
references would be eligible at $(x, x)$ and one slot would be marked by~(2),
separating them via its earlier input part, a contradiction.

Now run two all-color selections. First let $P_1(w, \sigma)$ state that $w$'s
roots in all $c \in C$ have reached $I$'s first inactive threshold (automatic
for stopped colors, whose meetings already occurred in $I$). Every ready pair
satisfies $P_1$, so at most $2^{C_{\mathrm{cut}} s J}$ members of $U$ per tree
fail $P_1$ at $\sigma$. Direct $(v, w)$ if for some $c \in C$, $w$ fails $P_1$
right before $w$'s input draw for its $c$-meeting with $v$. Counting over $s$
colors, $N_{\mathrm{pos}}$ positions, $2^{O(\Gamma_{\mathrm{sp}})}$ actors in
the position component, and $2^{C_{\mathrm{cut}} s J}$ failing members per input
tree gives hereditary outdegree $d_{\mathrm{ex}} = 2^{O(\Gamma_{\mathrm{sp}} + s J)}$.
Every induced subgraph has minimum degree at most $2 d_{\mathrm{ex}}$, so greedy
selection yields an independent set $U_1 \subseteq U$ with
$|U_1| \ge |U| \cdot 2^{-O(\Gamma_{\mathrm{sp}} + s J)}$. Repeating on $U_1$
with $P_2(w, \sigma)$ stating that $w$ has a ready partner
$z \in U_1 \setminus \{w\}$ at $\sigma$ (again at most $2^{C_{\mathrm{cut}} s J}$
failures per tree) gives $U_2 \subseteq U_1$ with
$|U_2| \ge |U_1| \cdot 2^{-O(\Gamma_{\mathrm{sp}} + s J)}$ and zero color loss.

For $v \in U_1$, let $a_d(v)$ be its $d$-root ($d \in C$) at its first snapshot
certifying $P_1$. For $v \in U_2$, fix a witness $z(v) \in U_1 \setminus \{v\}$
at its first snapshot $\sigma_2(v)$ certifying $P_2$. For every $c \in C$, both
input words of the $c$-meeting of $v$ and $z(v)$ precede $\sigma_2(v)$ (hence
every remaining $v$-side meeting draw with $U_2$). For every $d \in C$, the
first selection gives $v \in L_{\mathrm{ph}}(a_d(v))$ and
$z(v) \in L_{\mathrm{ph}}(a_d(z(v)))$ before those $c$-draws, so~(2) marks an
input slot of their $c$-meeting in $\mathcal{R}_{\mathrm{ph}}(a_d(v), a_d(z(v)))$
by $\sigma_2(v)$, for \emph{every} $(c, d) \in C^2$.

Suppose distinct $v, w \in U_2$ first meet in blocks $< j$ in $c \in C$ and in
blocks $\ge j + \Delta_h$ in $d \in C$. At the $v$-side input draw $x$ of their
$d$-meeting, $v$'s $d$-draw with $z(v)$ preceded $\sigma_2(v)$ and hence lay in
a strictly earlier $d$-position (by input uniqueness), so $x$ already holds $v$
and $z(v)$ in $d$, with $a_d(v), a_d(z(v))$ within distance $D_I$ of $x$. The
directed demand of~(2) for the marked $c$-slot of $(v, z(v))$ forces its current
$c$-root $z_0$ to satisfy $r_{z_0} \ge r_x - \Lambda_I$, strictly above all
acting ranks in blocks $< j$. Thus their $c$-meeting (in blocks $< j$) cannot
still be pending at $x$'s draw, so $v$'s entire $(< j)$-class in $c$ is final by
$x$'s draw (any later addition needs an unissued actor acting below $j$; if $c$
is stopped, the class is already final).

Let $K^* \subseteq U_2$ be a largest $(< j)$-class across $c \in C$, attained at
$c^*$ with size $m'$ and root $x_0$. For the relation of sharing a
$(< j)$-class in some $c \in C$, closed neighborhoods have size at most $s m'$,
so a maximal independent set $U_R \subseteq U_2$ obeys $|U_2| \le s m' |U_R|$
and~(b). Refining $K^*$ by laminar membership in the earlier input parts of the
final list $\mathcal{R}_{\mathrm{ph}}(x_0, x_0)$ across $C$, a largest cell
$U_L \subseteq K^*$ satisfies $m' \le 2^{O(sJ)} |U_L|$. No distinct pair in
$U_L$ can first meet in blocks $\ge j + \Delta_h$ in any $d \in C$: by the
timing bound above, $K^*$ is final before both $d$-draws, making both eligible at
$(x_0, x_0)$ so a marked slot would separate them. This yields~(a), and
multiplying gives~(c).

\emph{Part~4.} Put $\Delta_h := \lceil C_6(1 + h/d_0)\rceil$ with $C_6$ large
for~\eqref{eq:tsp-dir-allow}: $\Delta_h$ wide blocks span at least
$c_{\mathrm{blk}} \Delta_h m_{\mathrm{c}} g Q > \Lambda_I$ ranks (as
$m_{\mathrm{c}} g \ge \gamma$, $m_{\mathrm{c}} g Q \ge c_g J$, and $Q$ is above
a large constant). Fix an integer constant $\theta \ge 16$ large after $C_6$ and
$d_0 > \max(\theta, 64 C_6)$, giving
$\Delta_h \le (C_6 + 1) + C_6 h/d_0 \le h/16$ for all $h > \theta$. Each color
uses at most $1 + h/d_0$ blocks per $h$-block interval, so paths stay within
distance $D_I = C_5 \gamma Q(1 + h/d_0)$, verifying~(3).

For the static mask condition, fix an $s$-set $C$ and start
$i \in \{0, \dots, q_{\mathrm{b}} - 1\}$. By union bound and independence across
colors, all $s$ colors are raw-permitted in
$[i, \min(i + \theta, q_{\mathrm{b}}))$ with probability at most
$(\theta \rho_0)^s$. Within each residue class of $i \bmod \theta$, these ranges
are disjoint, so the indicators are independent with mean
$\mu \le \theta^{s-1} q_{\mathrm{b}} \rho_0^s$. By Chernoff,
$\Prb[\mathrm{Bin} \ge K] \le (e\mu/K)^K \le 2^{-K}$ for
$K \ge \max(2e\mu, C'_s s J)$; choosing $C'_s$ large relative to
$C_{\mathrm{p}}$ and summing over $\theta$ classes, at most
$P^s \le 2^{s C_{\mathrm{p}} J}$ sets $C$, and polynomially many epochs gives
failure probability $X^{-\Omega(1)}$, leaving $O_s(J + q_{\mathrm{b}} \rho_0^s)$
qualifying starts per $s$-set.

Fix a prefix passing~(2) and $U$ common to $s$ specified colors. Run the random
recursion tree of Theorem~\ref{thm:adv-ovl-cuts} on $[0, q_{\mathrm{b}})$,
splitting every interval of length $h > \theta$ at a uniform independent
middle-third cut $j$ into $[\ell_0, j + \Delta_h)$ and $[j, \ell_0 + h)$,
stopping at $h \le \theta$. By the martingale-weight bound in the proof of Theorem~\ref{thm:adv-ovl-cuts}, for every
$p \in [0, q_{\mathrm{b}})$ and dyadic $d = 2^m \le \Pow(q_{\mathrm{b}})$, the
count $N_p(d)$ of calls $I \ni p$ with $d/2 < |I| \le d$ has $\Exp[N_p(d)]$ at
most
\[
  7 \exp\!\left(
    24 \sum_{\substack{d' = 2^{m'} \\ 1 \le d' \le \Pow(q_{\mathrm{b}})}}
    \frac{\Delta_{d'}}{d'}
  \right)
  = O(1)\exp\!\left(O\!\left(1 + \frac{\log_2(2 q_{\mathrm{b}})}{d_0}\right)\right)
  = O(1),
\]
since $d_0 \ge c_d \log_2(2 q_{\mathrm{b}})$. Summing $\Exp[N_p(d)] / (d/2)$
over $p \in [0, q_{\mathrm{b}})$ and dyadic $d \ge 1$ gives $O(q_{\mathrm{b}})$
expected internal calls. On a terminal call $I = [i, i + h)$ ($1 \le h \le \theta$)
with at least two members, every $c \in C$ has a permitted block in $I$ (so $i$
is qualifying) and, since $d_0 > \theta$, exactly one such block; in any one
color, the members enter that block in distinct earlier parts within one
physical component of diameter $O(\gamma Q)$, costing
$O(\gamma Q + J) = O(\gamma Q)$ in log size by~\eqref{eq:tsp-ball} (as
$\gamma Q \ge c_g J$). Each qualifying $i$ starts at most
$\sum_{d \le \Pow(\theta)} \Exp[N_i(d)] = O(1)$ terminal calls in expectation,
giving $O_s(J + q_{\mathrm{b}} \rho_0^s)$ nontrivial terminal calls in
expectation. Every cut realization gives a valid product bound by~(3)
($O(\Gamma_{\mathrm{sp}} + sJ)$ per internal call in log size, $0$ for calls of
size $\le 1$); taking expectations gives~\eqref{eq:tsp-Ds}.

Finally, for fixed $v$, epoch, and $s$-set $C$, $v$'s common physical class only
grows with insertions, so all $\mathcal{H}_{\mathrm{aux}}$-neighbors of $v$ from
that epoch and $C$ lie in its current common class of size $\le 2^{D_s}$
by~\eqref{eq:tsp-Ds}. Summing over $P^s = 2^{O(sJ)}$ sets and
$X^{C_{\mathrm{p}}}$ epochs yields
$\log_2(2 + \degop_{\mathcal{H}_{\mathrm{aux}}}(v)) = O(D_s + sJ)$.
\end{proof}

\subsection{Short epoch headers for synchronized actors}\label{subsec:tsp-sync-actors}

We now establish the epoch-header synchronization rule. Set $V := \sqrt{X}$ and
\begin{equation}\label{eq:tsp-sync-params}
\begin{aligned}
  A &= 10^8 + 10010, & C_B &= 10^6 A, & g &= \lceil J/100\rceil, \\
  1 &\le r \le J^A, & G &= r g, & U_{\mathrm{ep}} &= \Pow(V/J), \\
  W &= U_{\mathrm{ep}} g, & u &= O(TJ), & w &= u W,
\end{aligned}
\end{equation}
with two regimes for arity $B$, stage parameter $T = B^{100}$, and threshold $b$:
\begin{itemize}
  \item \emph{Regime~(I) (unrestricted, polynomial $T$):}
    $J^{C_B} \le B \le J^{3 C_B}$, $T = B^{100}$, and $b = \lceil B^6\rceil$.
  \item \emph{Regime~(II) (compatible histories, longer stages):}
    $J^{C_B} \le B$, $T = B^{100} \le X^{0.02}$, $b_0 = 10A + 100$, and
    $b = \lceil J^{b_0}\rceil$ (allowing $B$ to be a small fixed power of $X$).
\end{itemize}

Consider one normal stream (or constantly many streams sharing an epoch header)
over one stage of $u$ epochs of width $W$, at most $n$ names, one epoch parity,
and $P \le 2^J$ fixed color indices (depth, use, position parity, and copy fixed
per color). Each physical epoch starts from singleton actors, joins unissued
roots, and keeps the receiver; root paths follow increasing positions (allowing
successive steps in one position), with length at most
$\gamma = \min(B_i G, m_{\mathrm{c}} g)$ per position ($B_i \le B$ children,
$m_{\mathrm{c}}$ cells per position, $N = U_{\mathrm{ep}}/m_{\mathrm{c}}$
positions). Each position draws a fresh $R$-bit word per actor (equal on its
physical components, chosen above earlier active positions before acting there;
first positions may initialize on isolated names). Assume:
\begin{enumerate}
  \item[(S1)] \emph{Wide blocks, spacing, and position words.} Each wide block
    has $Q$ visits of this parity, giving $q_{\mathrm{b}} = N/(2Q)$ blocks, with
    $Q$ above a large constant, $\gamma Q \le gT$,
    $q_{\mathrm{b}} = O(E + U_{\mathrm{ep}}/T)$ for
    $E = \Pow(J^{1000 + 10A})$, and $N \gamma \le U_{\mathrm{ep}} g$. Each block
    carries an independent individual-index raw mask of rate $\rho_0 \le C/J$
    (satisfying the static $\theta$-range condition of
    Lemma~\ref{lem:tight-sync-split}(4)), and each color obeys wide-block
    spacing $d_0 = \Omega(J)$ (extra tests only delete choices). Thus every
    epoch physical component has weighted diameter at most
    \[
      D_\mu = C_0 \gamma Q(1 + q_{\mathrm{b}}/d_0) = O(gT + V/J).
    \]
    Moreover, $R \ge C_1(D_\mu + J)$ ($C_1$ large for the fixed ball constants
    of Lemma~\ref{lem:tight-sync-split}(2)) and $R = O(V/J)$ (in Regime~(II),
    take $R = \Theta(V/J)$ with a large constant; note $gT = o(V/J)$ since
    $T \le X^{0.02}$).
  \item[(S2)] \emph{Fair epoch permissions.} Independent fair epoch permissions
    on individual indices gate every physical action and obey the static
    rectangle test: every $t := \lceil 32 J\rceil$ distinct epochs share
    strictly fewer than $t$ common permitted indices (holding simultaneously with
    probability $1 - X^{-\Omega(1)}$, since $P, u \le 2^J$ gives
    $\binom{P}{t}\binom{u}{t} 2^{-t^2} \le 2^{-t(t - 2J)}$).
  \item[(S3)] \emph{True membership, clipping, and path radius.} Across epochs,
    true membership follows the actual input actor under the first-crossing
    stationary-frozen rule of Lemma~\ref{lem:adv-cooldown}(2) (idle epochs
    cannot install a new continuing input). Clip each member in a color at its
    $\lceil V/J\rceil$-th physical movement. Before clipping, all paths to
    current and past holders have total physical-and-virtual length at most
    \[
      D_* = O\bigl(G\lceil V/J\rceil + g u + G + J\bigr) = O(V J^A),
    \]
    present at the corresponding times, with stable rank differences $O(D_*)$
    and ball growth~\eqref{eq:tsp-ball} (Lemma~\ref{lem:adv-clock}(6)).
  \item[(S4)] \emph{Common-class cap and growing roster.} In Regime~(I), assume
    that in any $b + 1$ distinct colors at one specified pre-header snapshot per
    color (Lemma~\ref{lem:tight-sync-split}(1)), strictly fewer than $M$ names
    lie in a common part and remain unclipped in each color, with
    $\log_2(2 + M) = o(V)$. In Regime~(II), assume instead the overlapping-cuts
    infrastructure and calendar tests of Lemma~\ref{lem:tight-coherent-slots}
    (with rounded $s_{\mathrm{cal}} \in [b/2, b]$), $D_{\mathrm{piece}} = O(gT)$,
    and $\mu_{\mathrm{ovl}} = O(J)$ (e.g.\ $O(J^{1/2})$). In both regimes, each
    $v$ has a growing roster $\mathcal{A}(v)$ containing all historical holders
    of $v$, with $\log_2(2 + |\mathcal{A}(v)|) = o(V)$ through a first stop
    (enlargements preserving this bound are allowed).
\end{enumerate}

\paragraph{Epoch slots, ownership, and counted slots.}
An \emph{epoch slot} is a header choice $(x, e)$ pairing an epoch integer with
an independent uniform fresh epoch word of $R_{\mathrm{e}} := \lceil C_2 V\rceil$
bits. In Regime~(I), $v$ \emph{owns} $(x, e)$ in color $c$ if $v$ is unclipped
in $c$ and $x$ holds $v$ in $c$ just before this choice; in Regime~(II), require
additionally that $x$ is the settled current input of $v$'s true part in epoch
$e$ (possibly temporarily barred), and attach the pre-header record of
Subsection~\ref{subsec:tsp-coherent}. Record memberships once before the draw.
A slot $(x, e)$ \emph{counts} at $v$ (for all colors owned by $v$ at $(x, e)$)
if its epoch integer and word equal those of a distinct actor's slot $(x', e)$
in the same epoch with $x' \in \mathcal{A}(v)$ by the \emph{later} choice
(before its word is drawn). Comparisons count in both orders at that later
choice, independently of other header fields, with no retroactive ownership or
comparison.

\begin{lemma}[Short epoch headers and repeated-slot deletion]\label{lem:tight-sync-actors}
Under~\eqref{eq:tsp-sync-params} and Assumptions~(S1)--(S4), in either
Regime~(I) or Regime~(II), for any fixed $C_3 \ge 1$ and sufficiently large
fixed $C_2, C_9$ (after the constants of~(S1)--(S4)), there is an online
epoch-integer assignment using $O(V)$ bits plus an independent fresh epoch word
of $R_{\mathrm{e}} = \lceil C_2 V\rceil$ bits (deterministic bit budgets fixed
before the palette multiplier paying for directed codes, accommodating
constantly many streams sharing the header) such that:
\begin{enumerate}
  \item \emph{Global tests.} Beyond the static mask tests of~(S1), (S2), and (in
    Regime~(II)) (S4), all simultaneous online stopping tests succeed with
    probability $1 - 2^{-\Omega(X)}$ (through a first earlier stop), and on this
    event no epoch integer overflows its $O(V)$-bit cap.
  \item \emph{Per-admission exception probability.} Call a member
    \emph{exceptional} when its number of distinct counted epoch slots reaches
    $k_1 := \lceil C_9 w / R_{\mathrm{e}}\rceil = O(TJ)$. At any fixed admission
    ordinal, this occurs (through a first earlier stop) with probability at most
    $2^{-\Omega(C_3 w)}$.
  \item \emph{Repeated-slot deletion.} On every completed prefix passing~(1),
    for every nonexceptional $v$, after setting aside $v$'s clipped incidences
    separately, one can retrospectively delete at most $O(TJ)$ additional
    unclipped incidences (colors) at $v$ so that no remaining actual epoch input
    of $v$ has a counted slot there.
\end{enumerate}
\end{lemma}

\begin{proof}
We first prove Regime~(I), then record the modifications for Regime~(II).

\paragraph{Auxiliary graph and interval partition.}
In Regime~(I), put $s := \lceil 1000 C_B\rceil$. Since each position component
has at most $2^{O(\gamma)}$ actors and $\gamma \le B_i G \le BG$,
Lemma~\ref{lem:tight-sync-split}(4) (with $\Gamma_{\mathrm{sp}} = BG$,
$\gamma Q \le gT$, $q_{\mathrm{b}} = O(E + U_{\mathrm{ep}}/T)$,
$U_{\mathrm{ep}} g = \Theta(V)$,
$q_{\mathrm{b}} \gamma Q \le N\gamma/2 \le U_{\mathrm{ep}} g/2$, and
$\rho_0 \le C/J$) yields
\begin{equation}\label{eq:tsp-Ds-eval}
  D_s
  = O_s\!\bigl(q_{\mathrm{b}}(BG + sJ) + \gamma Q(J + q_{\mathrm{b}} \rho_0^s)\bigr)
  = O_s\!\left(EBG + \frac{VBr}{T} + gTJ + \frac{V}{J^s}\right),
\end{equation}
and $\mathcal{H}_{\mathrm{aux}}$ has maximum log degree $O(D_s + sJ)$ at every
prefix (error $2^{-\Omega(X)}$ from Lemma~\ref{lem:tight-sync-split}(2)).
Partition the $u$ epochs into $E_0 = O(1 + u/l_0) = O(J B^3)$ consecutive
intervals of at most $l_0 := \lfloor T / B^3\rfloor$ epochs (shortening the
last). For a large constant $C_7$, set
\begin{equation}\label{eq:tsp-l1}
  l_1 := \bigl\lceil C_7(1 + l_0 + D_*/W)\bigr\rceil.
\end{equation}
Since $D_*/W = O(J^A) \ll l_0$, $B \le J^{3 C_B}$ gives
$T/B^3 \le J^{291 C_B} \ll J^s$,
$l_0(EBG + gTJ + sJ) = \operatorname{poly}(J) = o(V)$, and
$r/B^2 \le J^{A - 2 C_B} = o(1)$, we obtain
\begin{equation}\label{eq:tsp-aux-ball}
  \frac{l_1(D_s + sJ)}{V}
  = O_s\!\left(\frac{r}{B^2} + \frac{T}{B^3 J^s}\right) + o(1)
  = o(1),
\end{equation}
so every $l_1$-ball in $\mathcal{H}_{\mathrm{aux}}$ has log size $o(V)$.

\paragraph{Critical names and anchor counts.}
For each interval $I_{\mathrm{ep}}$ and name $v$, maintain the bipartite graph
$G_{v, I_{\mathrm{ep}}}$ (cf.\ Lemma~\ref{lem:adv-critical-client}) between
owned epoch slots of $v$ in $I_{\mathrm{ep}}$ and $[P]$: when an owned slot
first counts at $v$, add edges from it to every color $v$ recorded as owned
there. Set
\begin{equation}\label{eq:tsp-k-crit}
  k := \left\lceil C_8\!\left(1 + b + \frac{D_* + J}{R_{\mathrm{e}}}\right)\right\rceil
  = O(B^6)
\end{equation}
for large $C_8$. Call $v$ \emph{critical} in $I_{\mathrm{ep}}$ and freeze
$G_{v, I_{\mathrm{ep}}}$ when its matching size first reaches $k$ (ordinary slot
counting continues). On the freezing update (one header draw in some epoch $e$),
besides the new slot, at most one earlier owned slot of $v$ can first count: two
distinct earlier owned slots of $v$ in $e$ sharing the same header both had
actors in $\mathcal{A}(v)$ and would already have counted against each other at the later
choice. Thus the frozen matching size is at most $k + 1$.

For each anchor $z$, let $L_*(z)$ list chronologically all names entering $z$'s
physical-and-virtual ball of radius $C_* D_*$ (large $C_*$, ordinals on first
entry). Count a critical $v$ at $(z, I_{\mathrm{ep}})$ once its frozen graph has
a size-$k$ matching such that $v \in L_*(z)$ by the \emph{first own draw in that
matching}. Set
\begin{equation}\label{eq:tsp-Nstar}
  N_* := M(2 m_0 k P + 1)^{b + 1}, \qquad
  m_0 := \lceil X^2\rceil, \qquad P \le 2^J,
\end{equation}
so $\log_2 N_* = \log_2 M + O(b J) = o(V)$ in Regime~(I). We show that, except
with probability $2^{-\Omega(X)}$, every $(z, I_{\mathrm{ep}})$ counts fewer
than $N_*$ names on every prefix. If $N_*$ names are counted at
$(z, I_{\mathrm{ep}})$, fix one witnessing size-$k$ matching per name and iterate
for $j = 0, \dots, b$ from $|\mathcal{B}_0| = N_*$: choose a maximal
$\mathcal{M}_j \subseteq \mathcal{B}_j$ with pairwise slot-disjoint remaining
matchings. If $|\mathcal{M}_j| \ge m_0$, stop and keep $m_0$ names from
$\mathcal{M}_j$ with $k - b$ remaining matched slots each. Else fewer than
$m_0 k$ slots hit every remaining matching in $\mathcal{B}_j$; restrict to
$\mathcal{B}_{j+1}$ sharing a most frequent hitting slot and matched color
($|\mathcal{B}_{j+1}| \ge |\mathcal{B}_j|/(m_0 k P)$) and delete that edge. All
$b + 1$ steps cannot finish, else at least $M$ names would own $b + 1$ distinct
matched colors at their pre-header snapshots, unclipped, contradicting~(S4).
Thus we extract $m_0$ names and $q_{\mathrm{own}} := m_0(k - b)$ pairwise
distinct own slots, each owned after its name entered $L_*(z)$.

Encode this witness by $z$ ($X$ bits), $I_{\mathrm{ep}}$ ($O(J)$ bits), the
$m_0$ ordinals on $L_*(z)$ ($O(m_0(D_* + J))$ bits by~\eqref{eq:tsp-ball}), and
per own slot: its color, epoch, holder occurrence ($O(J)$ bits), a bit for
whether a matching partner was drawn earlier or later, and---if later---the
partner's ordinal on $\mathcal{A}(v)$ ($\log_2(2 + |\mathcal{A}(v)|) = o(V)$
bits); also label each of the at most $2 q_{\mathrm{own}}$ slot references in
$[2 q_{\mathrm{own}}]$ to record coincidences ($O(J)$ bits each). Because each
extracted $v$ lies on $L_*(z)$ by its first own matched draw, every own slot and
every specified later partner (lying in $\mathcal{A}(v)$ by its strictly later
draw) is identified predictably before its word is exposed (even if earlier
partners preceded $v \in L_*(z)$). Form $H_{\mathrm{eq}}$ on the distinct own
and specified later-partner slots, connecting each own slot to its specified
later partner. Each isolated vertex is an own slot with an earlier partner,
whose fresh word must hit an already-exposed epoch-$e$ word of $\mathcal{A}(v)$
(probability $\le |\mathcal{A}(v)| 2^{-R_{\mathrm{e}}} = 2^{-(R_{\mathrm{e}} - o(V))}$).
Each component of size $c \ge 2$ forces its $c - 1 \ge c/2$ later draws to match
its first draw (probability $2^{-R_{\mathrm{e}}}$ each). Summing gives at least
$q_{\mathrm{own}}/2$ fresh tests of probability $\le 2^{-(R_{\mathrm{e}} - o(V))}$.
For large $C_2, C_8$ in~\eqref{eq:tsp-k-crit},
$\frac{1}{2} m_0(k - b)(R_{\mathrm{e}} - o(V))$ beats the description length
$X + O\bigl(J + m_0(D_* + J) + m_0(k - b)(J + o(V))\bigr)$ plus $O(J)$ bits for
polynomially many intervals and streams by $\Omega(m_0 R_{\mathrm{e}}) = \Omega(X^2 V)$, giving
error $2^{-\Omega(X)}$ (stop if any $(z, I_{\mathrm{ep}})$ reaches $N_*$).

\paragraph{Online greedy epoch-integer rule.}
For two distinct-actor slots in epoch $e$, consider either direction at the
later choice: let $x$ be an owning actor at its own choice for some $v$, with
the other actor in $\mathcal{A}(v)$ now (before the later word draw). Forbid
equal epoch integers whenever either:
\begin{enumerate}
  \item[(i)] at $x$'s own draw, $x$ lay within physical distance $t D_\mu$ of
    $v$ (via paths present then); or
  \item[(ii)] before the new word, $v$ is counted as in~\eqref{eq:tsp-Nstar} at
    some anchor $z$ within $l_1$ edges of $x$ in $\mathcal{H}_{\mathrm{aux}}$
    now.
\end{enumerate}
Give each arriving slot the least positive integer absent among its earlier
forbidden same-epoch neighbors, then draw its fresh $R_{\mathrm{e}}$-bit word.
Orient every forbidden edge away from the owning actor $x$ (including edges
triggered when $x$ is earlier), counting over the full growing structures on the
good event of~\eqref{eq:tsp-Nstar}. Rule~(i) yields at most $2^{O(t D_\mu + J)}$
names $v$ per $x$; rule~(ii) yields at most $2^{o(V)} N_*$ names
by~\eqref{eq:tsp-aux-ball} ($2^{o(V)}$ in Regime~(I), $2^{O(V)}$ in Regime~(II)
below). Multiplying by $\max_v |\mathcal{A}(v)| = 2^{o(V)}$ and noting
$t D_\mu = O(J(gT + V/J)) = O(V)$ gives max outdegree $D = 2^{O(V)}$ (preserved
over constantly many streams). If $n_i$ slots in epoch $e$ receive integers
$\ge 1 + 2 i D$, each of the $n_{i+1}$ slots with integer $\ge 1 + 2(i+1)D$ has
at least $2D$ earlier neighbors in $[1 + 2 i D, 2(i+1)D)$ (cf.\
Lemma~\ref{lem:adv-critical-client}(2)), so $2 D n_{i+1} \le D n_i$ and
$n_{i+1} \le n_i/2$. With at most $n$ slots per epoch, every integer is at most
$1 + 2 D \lceil\log_2(2n)\rceil = 2^{O(V)}$, fitting in $O(V)$ bits (at any
first proposed overflow all counts already hold before the new word, so no
overflow precedes a stop).

\paragraph{Exceptional members and common-sequence deletion.}
At a fixed admission ordinal, declare $v$ exceptional when its distinct counted
slots reach $k_1 = \lceil C_9 w / R_{\mathrm{e}}\rceil = O(TJ)$ (since
$W = \Theta(V)$; pick $k_1$ if several count simultaneously). The same
equality-graph word test on these $k_1$ own slots at $v$ (no anchor address)
spends $O(J)$ bits per occurrence and equality label plus $o(V)$ bits per
optional later-partner ordinal against at least $k_1/2$ fresh tests of
probability $\le 2^{-(R_{\mathrm{e}} - o(V))}$, giving probability
$\le 2^{-\Omega(C_9 w)} \le 2^{-\Omega(C_3 w)}$ for large $C_2, C_9$ and
proving~(2).

Fix a nonexceptional $v$ and a completed prefix, set aside clipped colors, and
apply the chronological grouping of Lemma~\ref{lem:tight-coherent-slots}(2) to
the remaining unclipped colors (retaining one site per equal-$(\text{integer},
\text{word})$ group, preferring a common sequence of at most $t$ transfers).
By~(S3) and Lemma~\ref{lem:tight-coherent-slots}(2b), every input change
$x \to y$ between successive actual physical participations is dated to and
stays in one epoch component of the earlier entry (same header, joining path
present by that election, even across several positions), and every old site
taking an epoch-$e$ header owns all its held colors before the draw. Charge each
discarded color and
each color at a remaining counted input once. Every discarded old site $x$
shares its group with a distinct retained old site $y$ in epoch $e$; both are
historical holders of $v$ and hence lie in $\mathcal{A}(v)$ by the later choice,
so $(x, e)$ counts at $v$. At any charged slot $(x, e)$, its arriving transfer
sequence has more than $t$ transfers (else its present transfer paths place $x$
within physical distance $t D_\mu$ of $v$, contradicting rule~(i); in particular
each group has at most one $\le t$-transfer site, which is retained), hence more
than $t$ distinct transfer epochs, so~(S2) limits it to strictly fewer than $t$
surviving colors.

\paragraph{Anchor proximity and interval cover.}
Consider a charged site $x$ at $e \in I_{\mathrm{ep}}$ carrying at least $s$
surviving colors just before epoch $e$'s discards. Every earlier transfer in its
common sequence is shared by all $\ge s$ colors, supplying an edge of
$\mathcal{H}_{\mathrm{aux}}$ present by $x$'s draw. Suppose for contradiction
that $v$ was already critical in $I_{\mathrm{ep}}$ before the later draw making
$(x, e)$ count, and let $\tau$ be the earliest own draw in $v$'s witnessing
size-$k$ matching. Following one shared color along $x$'s transfer sequence from
$v$, let $z$ be $x$ if $x$ was installed by $\tau$, and otherwise the latest
site installed by $\tau$ (via completed elections). By nonclipping through
installation, the length-$\le D_*$ path from $v$ to $z$ existed by $\tau$, so
$v \in L_*(z)$ by $\tau$. If $z \ne x$, the next transfer is still pending at
$\tau$ (possibly with its physical part completed). Because $\tau$'s actor (in
$I_{\mathrm{ep}}$) has a length-$O(D_*)$ path to $v$ and the $v$-to-$z$ path
persists, $z$'s rank at $\tau$ is at least the bottom of $I_{\mathrm{ep}}$ minus
$O(W + D_*)$ (including for isolated initialization), while $z$ cannot yet have
passed the pending transfer's election cut (else the new continuing actor would
be settled). Thus at most $O(1 + l_0 + D_*/W)$ transfer dates remain through
$e \in I_{\mathrm{ep}}$, placing $z$ within $l_1$ edges of $x$ in
$\mathcal{H}_{\mathrm{aux}}$ by $x$'s own choice (whether $x$ is earlier or
later). Hence $v$ is counted at $z$ before the later draw, contradicting
rule~(ii). Every charged site with $\ge s$ surviving colors therefore first
counted no later than $I_{\mathrm{ep}}$'s freezing update.

Slots with fewer than $s$ surviving colors charge at most $s k_1 = O(TJ)$
colors. For the rest, take a maximal matching (size $\le k + 1$) in the frozen
(or current, if unfrozen) graph $G_{v, I_{\mathrm{ep}}}$ for each
$I_{\mathrm{ep}}$: each matched color pays $1$ and each matched slot carries
fewer than $t$ surviving colors. Summing over all $E_0$ intervals gives
\begin{equation}\label{eq:tsp-cover}
  (1 + t)(k + 1) E_0 = O(B^9 J^2) = o(T).
\end{equation}
Removing these $O(TJ)$ charged colors (chosen entirely retrospectively; the
algorithm uses only recorded ownership, earlier comparisons, current ball/roster
entries, and actual election results) leaves no remaining actual epoch input
with a counted slot at $v$.

\paragraph{Extension to longer stages with compatible histories.}
In Regime~(II), require every witnessing matching (for freezing
$G_{v, I_{\mathrm{ep}}}$ at size $k$ and for counting $v$
in~\eqref{eq:tsp-Nstar}) to have \emph{compatible} pre-header records across its
distinct matched colors (checked from stored earlier data), while still
recording \emph{all} ordinary word comparisons through freezing.

Since $R = \Theta(V/J)$, we have $D_*/R = O(J^{A+1}) \le O(J^{A+4})$ (so
$k_* \le J^{A+5}$), and Lemma~\ref{lem:tight-coherent-slots}(1) (with
$b = \lceil J^{b_0}\rceil$, $b_0 = 10A + 100$, $D_{\mathrm{piece}} = O(gT)$)
bounds every compatible $(b+1)$-color family by
\[
  \log_2(2 + M)
  = O\!\bigl((t + 1) D_\mu + J + J^3(BG + bJ + gT)\bigr)
  = O(V),
\]
as $(t + 1) D_\mu = O(J(gT + V/J)) = O(V)$ and $J^3(BG + bJ + gT) = o(V)$ by
$T = B^{100} \le X^{0.02}$. Picking a compatible matching per name in the
extraction for~\eqref{eq:tsp-Nstar}, each restriction picks a distinct color
from the same matching, preserving compatibility hereditarily, so $b + 1$ steps
contradict this bound. The word test is unchanged (error $2^{-\Omega(X)}$), and
$\log_2 N_* = \log_2 M + O(b J) = O(V)$ keeps the greedy outdegree $2^{O(V)}$
and epoch integers in $O(V)$ bits (changing only the constant).

For the cover, restrict each frozen (or current) $G_{v, I_{\mathrm{ep}}}$ to
slot-color incidences of surviving old sites from
Lemma~\ref{lem:tight-coherent-slots}(2) (including their deletion epoch). By
Lemma~\ref{lem:tight-coherent-slots}(2b), every matching in this restricted
graph is compatible, so its matching size is $< k$ just before freezing (or
currently, if unfrozen). Because the freezing update adds at most two left
vertices (by the same two-earlier-slot argument, using \emph{all} ordinary
comparisons through freezing and inserting all edges of a slot on its first
count), a maximal matching in the restricted graph has size at most $k + 1$
regardless of the unrestricted matching size. Rule~(ii) still excludes later
first counts at charged sites with $\ge s$ surviving colors by the identical
anchor-proximity proof.

Put
\[
  s := 4 b_0 + 100, \qquad
  l_0 := \bigl\lfloor J^{2 b_0 + 10}\bigr\rfloor, \qquad
  E_0 = O(1 + TJ / l_0), \qquad
  k = O(J^{b_0}),
\]
noting $(D_* + J)/R_{\mathrm{e}} = O(J^A) \ll J^{b_0}$ in~\eqref{eq:tsp-k-crit}.
Then $D_*/W = o(l_0)$, and~\eqref{eq:tsp-aux-ball} becomes
\[
  \frac{l_1(D_s + sJ)}{V}
  = O_s\!\left(\frac{l_0 B r}{T} + \frac{l_0}{J^s}\right) + o(1)
  = o(1),
\]
since $T = B^{100}$ ($B \ge J^{C_B}$) absorbs $l_0 B r$, $s > 2 b_0 + 10$, and
$T \le X^{0.02}$ gives $l_0(EBG + gTJ + sJ) = o(V)$. Finally,
\eqref{eq:tsp-cover} yields
\[
  (1 + t)(k + 1) E_0
  = O\!\left(J^{b_0 + 1} + \frac{T}{J^{b_0 + 8}}\right)
  = o(T)
\]
(as $T \ge J^{100 C_B} \gg J^{b_0 + 1}$), while sites with $< s$ surviving
colors still charge at most $s k_1 = O(TJ)$.
\end{proof}

\begin{remark}[Header integration and separate budgets]\label{rem:tsp-sync-budget}
A large fixed multiple of $V$ accommodates Lemma~\ref{lem:tight-sync-actors}'s
epoch header, and $R \ge C_1(D_\mu + J)$ fits ordinary binary directed codes
(Lemma~\ref{lem:adv-dircode}, including handoffs from earlier depths) once
minimum menus are a large constant multiple of $V/J$. Paying for the $O(TJ)$
deleted incidences (each contributing degree $\le 2$ on joining paths) and
mandatory departures of exceptional members requires a large fixed price
multiplier (Lemma~\ref{lem:adv-departure}). Neither
Lemma~\ref{lem:tight-sync-actors} nor $\mathcal{H}_{\mathrm{aux}}$ supplies
pending-contact costs, quotas, menus, or mask-occupancy bounds for earlier
colors pending at a cut.
\end{remark}

When $D_\mu$ is small enough that a \emph{single-color} chain of transfers over
$l_0$ epochs has length $o(R_{\mathrm{e}})$, both $\mathcal{H}_{\mathrm{aux}}$
(with its $s$-color wide-mask test) and the $s k_1$ small-group charge drop out.

\begin{lemma}[Short physical addresses for single-color transfers]\label{lem:tight-short-addr}
Consider a stage stream of $u \le X^{C_{\mathrm{p}}}$ epochs of width $W$ and
$P \le X^{C_{\mathrm{p}}}$ colors satisfying the assumptions of
Lemma~\ref{lem:tight-coherent-slots} (fixed $A \ge 1$, $b_0 = 10A + 100$,
$b = \lceil J^{b_0}\rceil$, rectangle parameters $t = s_0 = O(J)$), clipped-path
radius $D_*$, and growing rosters $\mathcal{A}(v)$ of all historical holders.
Set $l_0 := \lfloor J^{2 b_0 + 10}\rfloor$ and fresh epoch-word length
$R_{\mathrm{e}} \ge C_2 J$ ($C_2$ sufficiently large relative to
$C_{\mathrm{p}}, C_{\mathrm{b}}$). Suppose:
\begin{enumerate}
  \item \eqref{eq:tsp-coherent-size} gives $\log_2(2 + M) = O(R_{\mathrm{e}})$
    and $bJ = o(R_{\mathrm{e}})$;
  \item $(D_* + J)/R_{\mathrm{e}} = O(b)$ and
    $\log_2(2 + |\mathcal{A}(v)|) = o(R_{\mathrm{e}})$ for all $v$; and
  \item the single-color transfer radius satisfies
    \begin{equation}\label{eq:tsp-single-color-addr}
      \bigl(1 + l_0 + D_*/W\bigr) D_\mu = o(R_{\mathrm{e}}).
    \end{equation}
\end{enumerate}
Run the Regime~(II) compatible-matching rule of
Lemma~\ref{lem:tight-sync-actors} on consecutive $l_0$-epoch intervals with
$k := \lceil C_8(1 + b + (D_* + J)/R_{\mathrm{e}})\rceil = \Theta(b)$, replacing
$\mathcal{H}_{\mathrm{aux}}$ in rule~(ii) by the growing physical graph at
weighted radius
$D_{\mathrm{addr}} := \lceil C_7(1 + l_0 + D_*/W) D_\mu\rceil = o(R_{\mathrm{e}})$
(large $C_7$; no added rank demands). Then, without $\mathcal{H}_{\mathrm{aux}}$
or any $s$-color wide-mask tail test:
\begin{enumerate}
  \item[(a)] \eqref{eq:tsp-Nstar} holds simultaneously except with probability
    $2^{-\Omega(X)}$, and on this event both the greedy epoch integer and fresh
    word fit in $O(R_{\mathrm{e}})$ bits (with the integer in $o(R_{\mathrm{e}})$
    bits whenever $\log_2(2 + M) = o(R_{\mathrm{e}})$); and
  \item[(b)] on every completed prefix passing~(a), for \emph{every} member $v$
    (with no $s k_1$ term or per-member $k_1$ exception test), retrospectively
    deleting at most $O\bigl((1 + t)(k + 1)(1 + u / l_0)\bigr)$ additional
    unclipped incidences eliminates all remaining actual epoch inputs with a
    counted slot at $v$ (this is $o(T)$ whenever $u = O(TJ)$ and
    $T \ge J^{100 C_B}$).
\end{enumerate}
\end{lemma}

\begin{proof}
By~(1)--(2), Lemma~\ref{lem:tight-sync-actors}'s anchor-count proof applies
verbatim with $R_{\mathrm{e}}$ replacing $\lceil C_2 V\rceil$:
$\frac{1}{2} m_0(k - b)(R_{\mathrm{e}} - o(R_{\mathrm{e}}))$ dominates the
description length $X + O(J + m_0(D_* + J) + m_0(k - b)(J + o(R_{\mathrm{e}})))$
for large $C_2, C_8$, giving error $2^{-\Omega(X)}$ and
$\log_2 N_* = \log_2 M + O(b J) = O(R_{\mathrm{e}})$ (or $o(R_{\mathrm{e}})$ if
$\log_2(2 + M) = o(R_{\mathrm{e}})$). Since $l_0 \gg t$,
\eqref{eq:tsp-single-color-addr} implies $t D_\mu = o(R_{\mathrm{e}})$ and
$D_{\mathrm{addr}} = o(R_{\mathrm{e}})$. By~\eqref{eq:tsp-ball} and the roster
bound, the prohibition graph has log outdegree
$O(t D_\mu + D_{\mathrm{addr}} + \log_2 N_* + o(R_{\mathrm{e}}) + J) = O(R_{\mathrm{e}})$
(or $o(R_{\mathrm{e}})$), so the halving argument gives~(a).

For~(b), apply Lemma~\ref{lem:tight-coherent-slots}(2) to $v$'s unclipped
colors. As before, rule~(i) and the rectangle test limit every charged old site
$x$ to $< t$ surviving colors. Because every actual epoch-input change---even in
a \emph{single} color---stays in one physical component via a length-$\le D_\mu$
physical path present by that election, Lemma~\ref{lem:tight-sync-actors}'s
anchor-proximity argument applies to \emph{every} charged old site $x$ in
$e \in I_{\mathrm{ep}}$ (taking $s = 1$): if $v$ was already critical before the
later draw making $(x, e)$ count, the latest site $z$ of $x$'s transfer sequence
installed by the witnessing matching's earliest own draw has $v \in L_*(z)$ then
and lies at most $O(1 + l_0 + D_*/W)$ transfers---hence physical distance at
most $D_{\mathrm{addr}}$---from $x$ by $x$'s draw, contradicting rule~(ii). Thus
every charged old slot first counted by freezing, and covering the surviving
compatible restriction by a maximal matching of size $\le k + 1$ in each of the
$O(1 + u/l_0)$ intervals deletes at most $O((1 + t)(k + 1)(1 + u/l_0))$
incidences.
\end{proof}

\subsection{Virtual proxy classes and delayed reverse addresses}\label{subsec:tsp-virtual-proxy}

In the final position of a long stage, an issuing tree may bring an invisible
member $w$ to a visible member $v$ of a receiving tree: $w$ immediately gets a
short forward address to $v$, whereas $v \to w$ need not be short. We supply
delayed reverse addresses by registering $s$-color batches of fresh witnesses
linked to a common nearby anchor in the growing address graph, bounding list
sizes via an overlapping-cuts split on \emph{tuples} whose coordinates vary
across colors.

\paragraph{Abstract parameterized setting.}
Consider one normal stream over a stage of $u$ epochs of width $W$ ($\le n$
names, cell width $g \ge 1$, stage scale $T \ge 1$, at most one arriving edge
and hence one updated physical color per update), under the Part~IV standing
conventions for $X, J$. Let $P \ge 1$ be the color count (fixed epoch parity,
position parity, and copy per color), $G \ge 1$ the max physical step length,
$B_f \ge 1$ the position arity, $H \ge 1$ the ordinary visible-list log bound,
$B_* \ge 1$ the invisible-incidence ceiling, $R \ge 1$ the fresh position-word
length, $D_* \ge 1$ the unclipped path radius, $b_{\mathrm{ph}} \ge 1$ the
single-position input-pair bound, $\Gamma_{\mathrm{pos}} \ge 1$ the
single-position component log-size bound (typically $O(B_f G)$), and $s \ge 1$
the proxy batch size. Assume $P, u, B_f, G, H, R, D_*$, the position count
$N_{\mathrm{pos}}$, and the numbers of holder changes, input actors, and actual
word slots per member and color are all $\le X^{C_{\mathrm{p}}}$ for fixed
$C_{\mathrm{p}} \ge 1$ (a holder may receive arbitrarily often without changing
and hold superpolynomially many members). Assume:
\begin{enumerate}
  \item[(P1)] \emph{Physical-and-virtual graph and position words.} The growing
    weighted graph of physical and virtual edges (and no other edges)
    obeys~\eqref{eq:tsp-ball} with constant $C_{\mathrm{b}}$. In each
    $c \in [P]$, true trees only merge, each part has at most one eligible
    holder, each position input actor already held the part at its actual
    position-word draw, each fresh word has conditional point probabilities
    $\le 2^{-R}$ given prior history, and all actors in a physical component of
    a position share that word. Any two distinct position slots form the
    first-meeting input pair in at most $b_{\mathrm{ph}}$ colors. Earlier input
    parts in each color are laminar, first meetings and subsequent draws obey
    Assumption~1 of Lemma~\ref{lem:adv-linear-split}, and every single-position
    component along a trajectory has at most $2^{\Gamma_{\mathrm{pos}}}$ actors.
  \item[(P2)] \emph{Paths, visibility, and ordinary lists.} Every unclipped
    member's path to its current holder in any color (including through one
    final physical draw) has weighted length at most $D_*$. At every completed
    state, every \emph{good} member has at most $B_*$ invisible unclipped
    incidences. Each member maintains a permanent growing list of log size
    $O(H)$ of all previously visible destinations (with colors) in its common
    color trees (starting on singleton entry, when visible), and each holder
    maintains a permanent growing list of log size $O(H)$ of all names
    previously visible there (with colors); both are verified before any new use
    and apply through good, unclipped histories. Each member has
    $\operatorname{poly}(X)$ historical holders across all colors, and each
    holder has at most $2^{O(G)}$ incident physical neighbors.
  \item[(P3)] \emph{Pieces, synchronization, and calendar masks.} Positions are
    partitioned into $n_f \le X^{C_{\mathrm{p}}}$ consecutive pieces $[0, n_f)$,
    with a local-radius function $D(h) \ge 1$, a nondecreasing integer gap
    $\Delta : \Z_{>0} \to \Z_{\ge 1}$, and an integer $\theta \ge 16$ with
    $\Delta(h) \le h/16$ for all $h > \theta$. On any contiguous $h$-piece
    interval $I$, once a member's $d$-holder reaches the inactive threshold
    $s(I)$ preceding $I$ ($s(I) = 0$ initially for isolated actors), subsequent
    $d$-holder transitions through $I$ stay within weighted distance $D(h)$, and
    $\Lambda(h) := \lceil C_3(D(h) + J)\rceil$ is strictly less than the rank
    gap between any draw in pieces $\ge t_0 + \Delta(h)$ and any acting rank in
    pieces $< t_0$ (for every middle-third cut $t_0$ when $h > \theta$). On
    every terminal interval of length $\le \theta$, each color has at most one
    permitted piece, and each piece's physical component has at most
    $2^{\Gamma_{\mathrm{term}}}$ distinct entering actors
    ($\Gamma_{\mathrm{term}} \ge 1$). Static overlapping-window calendar masks
    $\{A_W\}$ (Theorem~\ref{thm:adv-ovl-cuts}) include sample size $s$
    ($C_{\mathrm{s}} J^2 \le s \le P$), so every $s$-set $C \subseteq [P]$ has
    at most $C_{\mathrm{win}} J^2$ passable windows
    ($|C \setminus A_W| \le s / (1000 C_{\mathrm{cal}} J)$). Define
    $\mu_{\mathrm{ovl}}$ by~\eqref{eq:tsp-mu-ovl}.
  \item[(P4)] \emph{Scale inequalities.} Set
    \begin{equation}\label{eq:tsp-proxy-kf}
      k := \left\lceil C_{\mathrm{k}}\!\left(1 + \frac{D_* + J}{R}\right)\right\rceil,
      \qquad
      f_0 := 1 + b_{\mathrm{ph}} k^2,
    \end{equation}
    for a sufficiently large constant $C_{\mathrm{k}} \ge 2$ depending only on
    $C_{\mathrm{p}}, C_{\mathrm{b}}$. Suppose some threshold $F_* \ge 1$
    satisfies, for sufficiently large $X$,
    \begin{equation}\label{eq:tsp-proxy-scales}
    \begin{gathered}
      J^2 H = o(R), \qquad
      G + \Gamma_{\mathrm{pos}} + s \log_2(2P) + s J + J = O(H), \\
      J^2 \mu_{\mathrm{ovl}}\bigl(\Gamma_{\mathrm{pos}} + s J + \Gamma_{\mathrm{term}}\bigr)
      = O(H), \\
      \bigl(\lfloor \log_{4/3}(n_f)\rfloor + 1\bigr)
      \!\left(3 f_0 + \frac{s f_0}{F_*} + 2 F_*\right)
      \le \frac{s}{1000 C_{\mathrm{cal}} J}.
    \end{gathered}
    \end{equation}
\end{enumerate}

\paragraph{Candidates, witness registrations, and the proxy batch rule.}
An ordered pair $(w, v)$ in color $c \in [P]$ is a \emph{candidate} when $w$
(issuing side) and $v$ (receiving side) first meet in $c$, both are good and
unclipped up to the proposal, and $v$ is visible in its tree either just before
the draw or upon incorporating the merger (then both must remain good and
unclipped through that state). Fix any online subset of candidates (e.g.\
omitting a last triggering draw before a visibility update), recording
$c, w, v$, the merger, and both members' earlier states.
\begin{itemize}
  \item \emph{Forward address $w \to v$:} permanent from the hitting update, log
    list size $O(H)$ at $w$ by~(P2) ($\operatorname{poly}(X)$ issuing steps times
    $2^{O(H)}$ opposite-holder visible lists, plus $w$'s own visible list if $v$
    becomes visible upon incorporation).
  \item \emph{Ordinary reverse address $v \to w$:} if $w$ is visible just before
    the draw, available at the hit with log list size $O(H + G + J) = O(H)$
    by~(P2) and~\eqref{eq:tsp-proxy-scales} ($\operatorname{poly}(X)$ holders of
    $v$, each with $2^{O(G)}$ physical neighbors carrying $2^{O(H)}$ visible
    lists); otherwise, available upon $w$'s first visibility in their common tree
    at or after the hit (via $v$'s $2^{O(H)}$ visible list).
  \item \emph{Proxy batch rule:} Let $\mathcal{G}$ be the growing undirected
    graph of pairs $\{w, v\}$ having both addresses (optionally also ordinary
    mutual-visibility edges of log degree $O(H)$), and put
    $d_* = \lceil C_{\mathrm{diam}} J^2\rceil$. For each anchor $z$ and color
    $c$, register $w$ permanently as a \emph{qualifying witness} of $(z, c)$ at
    the first completed state (strictly before a candidate merger) with
    $w \in B_{\mathcal{G}}(z, d_*)$ (closed $d_*$-ball) and $w$ visible in $c$,
    even if $w$ later becomes invisible. Maintain a growing list $\mathcal{L}(v)$
    of pairs $(c, w)$, initially empty. On each update (after adding new
    candidates), repeatedly find $s$ distinct colors with one candidate
    $(w_i, v)$ each sharing $v$ and the \emph{same} qualifying anchor $z$
    (registered strictly before its candidate merger) and every
    $(c_i, w_i) \notin \mathcal{L}(v)$; add all $s$ pairs to $\mathcal{L}(v)$
    and grant $v \to w_i$, repeating until none remains (fixed ties). Earlier
    registration times never change, merely possible future batches create no
    entry, and new reverse addresses become usable only upon batch completion.
    Insert all new edges into $\mathcal{G}$ by the next pre-draw state and
    record any new visibility there before subsequent candidate mergers.
\end{itemize}

\begin{lemma}[Virtual proxy classes, reverse-split blocks, and hidden crossings]\label{lem:tight-virtual-proxy}
Assume~(P1)--(P4) and fix $\delta \in (0, 1)$, determining a sufficiently large
$C_{\mathrm{diam}} = C_{\mathrm{diam}}(\delta, C_{\mathrm{p}})$ for
$d_* := \lceil C_{\mathrm{diam}} J^2\rceil$ in the proxy batch rule. Maintain a
provisional stop triggered by the entire update first causing
$|\mathcal{L}(v)| > 2^{C_{\mathrm{list}} H}$ for some $v$, where
$C_{\mathrm{list}}$ is a sufficiently large constant chosen independently of
$\delta$ (after the constants of~(P1)--(P4) and $C_{\mathrm{k}}$), and take $X$
large enough that $C_{\mathrm{list}} d_* H = o(R)$.
\begin{enumerate}
  \item \emph{Extended cross-coordinate marking and directed demands.}
    At each physical anchor $x$, maintain a chronological list
    $L_{\mathrm{ext}}(x)$ of all $z$ in the current $B_{\mathcal{G}}(\cdot, d_*)$
    balls of names within physical-and-virtual distance $C_{\mathrm{rad}} D_*$
    of $x$ (ordered by first entry, fixed ties), and at each $z$ list
    $B_{\mathcal{G}}(z, d_*)$ chronologically. At each position-word draw
    $(y, \tau)$, register a reference for $(x, z)$ whenever
    $z \in L_{\mathrm{ext}}(x)$ before the draw and $y$ holds some
    $w \in B_{\mathcal{G}}(z, d_*)$ (present before the draw) at position
    $\tau$'s actual input in its color (regardless of later eligibility;
    requiring $w$'s visibility registration is optional). For each ordered
    physical anchor pair $(x, x')$ and
    $(z, z') \in L_{\mathrm{ext}}(x) \times L_{\mathrm{ext}}(x')$ (allowing
    $x = x'$ or $z = z'$), compare registered words of distinct slots of the
    same color and position (allowing different witnesses $w, w'$ across
    comparisons); whenever uncovered matching pairs for $(z, z')$ span at least
    $k$ distinct slots, mark in $\mathcal{R}_{\mathrm{ext}}(x, x')$ the slots of
    a witnessing set of at most $k$ pairs covering at least $k$ slots, repeating
    to stability (fixed ties). Stop on the
    $\ell_{\mathrm{ext}} := \lceil C' X / (R k)\rceil$-th application at any
    $(x, x')$. For sufficiently large $C'$, this stop occurs with probability at most
    $2^{-\Omega(X)}$ (through any first earlier stop); before the stop,
    $|\mathcal{R}_{\mathrm{ext}}(x, x')| \le \operatorname{poly}(X)$, and for
    any fixed $(z, z'), (x, x')$, any two tuples of witnesses with timely
    registrations have at most $f_0 = 1 + b_{\mathrm{ph}} k^2$ first-meeting
    colors avoiding both marked slots. Running the directed synchronizing demands
    of Lemma~\ref{lem:adv-two-anchor}(3) on $\mathcal{R}_{\mathrm{ext}}(x, x')$
    with physical-and-virtual source radius $D(h)$ and allowance
    $\Lambda(h) = \lceil C_3(D(h) + J)\rceil$ (excluding $\mathcal{G}$-balls and
    $L_{\mathrm{ext}}$ from source neighborhoods, using only marks from earlier
    completed updates) has log outdegree $O(D(h) + J)$ and rank-volume cost
    $o(1)$ of the final rank volume.
  \item \emph{Proxy-list bound, tuple preparations, and reverse addresses.}
    On the good event of~(1), simultaneously over all prefixes and all $v$, the
    provisional stop never triggers and
    \begin{equation}\label{eq:tsp-proxy-list}
      \log_2\!\bigl(2 + |\mathcal{L}(v)|\bigr) = O(H),
    \end{equation}
    with implied constant independent of $C_{\mathrm{list}}$ and $\delta$.
    Hence $\log_2(2 + \degop_{\mathcal{G}}(v)) = O(H)$, so every candidate gets
    its forward address at its hit and its reverse address at the earlier of
    ordinary visibility or proxy-batch completion, both of log list size $O(H)$.
    Specifically, for every fixed $s$-set $C \subseteq [P]$ of batches at $v$
    (injective coordinates $\alpha \mapsto w_{\alpha, c}$, common anchor
    $z_\alpha$), the proof yields:
    \begin{enumerate}
      \item[(a)] one initial selection before all splits retaining a $2^{-O(H)}$
        fraction of tuples (constant independent of $C_{\mathrm{list}}, d_*$) so
        that both input words of every pairwise first meeting in every
        $c \in C$ are drawn strictly after the corresponding visibility
        registrations (not in their update);
      \item[(b)] coordinate-wise readiness and two-selection preparations on
        tuples with distinct members per color; and
      \item[(c)] the linear-cost tuple binary split
        $|\mathcal{U}| \le 2^{O(\Gamma_{\mathrm{pos}} + s J)} |\mathcal{U}_L| |\mathcal{U}_R|$
        losing at most $2 f_0 + s f_0 / F_*$ colors on the right and
        $3 f_0 + s f_0 / F_* + 2 F_*$ on the left.
    \end{enumerate}
  \item \emph{Reverse-split stable blocks and hidden-member crossing bound.}
    Fix a completed history passing~(1), let $S$ be a disjoint union of groups
    of good members (each of size $\le \lceil X^3\rceil$, stopped at its own
    prefix) with $m := |S|$, and take any $M$ candidate links (oriented
    $w \to v$) with no cross-group links, degree $\le 2$ per member per chosen
    color, and every participating incidence staying good, unclipped, and within
    the $B_*$ invisibility bound through its group's history. Index each link by
    its \emph{disclosure update} $r$ (the first update $\ge t$, its hit, where
    both addresses are available; omitting links still undisclosed at the end of
    their group's history), and let $G_i$ be the growing multigraph of disclosed
    chosen links through update $i$ (simultaneous disclosures processed
    together; log candidate degree $O(H)$ at both ends). Then for every
    $\Lambda \ge 1$, there exist retrospectively constructed coarsening
    partitions $\mathcal{P}_i$ of $S$ (within groups) and a growing subgraph
    $F_i \subseteq G_i$ of retained disclosed links (released at disclosure)
    such that:
    \begin{enumerate}
      \item[(a)] every block $K \in \mathcal{P}_i$ has diameter at most
        $d_* = O_\delta(J^2)$ in $G_i[K]$ and satisfies the cut-stability
        hypotheses (hence oscillation estimate) of
        Lemma~\ref{lem:adv-oscillation} at scale $\Lambda$, and every component
        of $F_i$ lies in one block of $\mathcal{P}_i$; and
      \item[(b)] for all but at most
        \begin{equation}\label{eq:tsp-crossing}
          \delta M + O_\delta\!\bigl((\Lambda + J(s + B_*)) m\bigr)
        \end{equation}
        chosen links, both endpoints already lie in the same connected component
        of $F$---and hence one stable block of $G$---\emph{immediately before
        their actual hit}, even when disclosure is late.
    \end{enumerate}
  \item \emph{Compatibility with posterior calculations.}
    Growing the prefix spanning forest of retained joining links at their
    disclosure updates (fixed deterministic order within each update, no
    intervening observation) and supplying the online candidate-link lists (log
    degree $O(H)$ at both ends, retaining each link's original draw and both old
    sides) and disclosure times to Lemmas~\ref{lem:adv-edge-info}
    and~\ref{lem:adv-rooted-comp}, every chosen contact
    outside~\eqref{eq:tsp-crossing} has its containing $F$-component and stable
    block of $G$ available as pre-draw events for the conditional probability
    test, without requiring the algorithm to recognize them or know $S$ earlier.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~1 (Extended two-anchor marking and synchronization).}
Before the provisional stop, each $v$ has at most $2^{C_{\mathrm{list}} H}$
proxy neighbors from $\mathcal{L}(v)$, $2^{O(H)}$ ordinary reverse neighbors,
$2^{O(H)}$ forward neighbors (covering $\{v, v'\}$ added when $v$ is the source),
and $2^{O(H)}$ mutual-visibility neighbors, so
$\log_2(2 + \degop_{\mathcal{G}}(v)) = O(C_{\mathrm{list}} H)$. Thus
$|B_{\mathcal{G}}(z, d_*)| \le 2^{O(C_{\mathrm{list}} d_* H)}$ and,
by~\eqref{eq:tsp-ball},
$|L_{\mathrm{ext}}(x)| \le 2^{O(D_* + C_{\mathrm{list}} d_* H + J)}$. Note
$k \ge 2$ in~\eqref{eq:tsp-proxy-kf}; before the stop,
$|\mathcal{R}_{\mathrm{ext}}(x, x')| \le (k + 1)\ell_{\mathrm{ext}} \le \operatorname{poly}(X)$.

For one marking application at $(x, x')$, greedily take $1 \le m_i \le k$
uncovered matching pairs for the triggering $(z_i, z'_i)$ spanning
$k \le |V_i| \le k + 1$ distinct slots (each pair adding at least one new slot).
After $2X$ bits for $(x, x')$, specify $\operatorname{ord}_{L_{\mathrm{ext}}(x)}(z_i)$
and $\operatorname{ord}_{L_{\mathrm{ext}}(x')}(z'_i)$ once per application
($O(D_* + C_{\mathrm{list}} d_* H + J)$ bits), and for each of the $m_i$ pairs
specify its color, position, abstract endpoint labels in $[k + 1]$, two holder
occurrence counters ($O(J)$ bits each), and the two witness ordinals in
$B_{\mathcal{G}}(z_i, d_*)$ and $B_{\mathcal{G}}(z'_i, d_*)$
($O(C_{\mathrm{list}} d_* H + J)$ bits each). Over $\ell_{\mathrm{ext}}$
applications this totals
\[
  2X + C_{\mathrm{desc}} \ell_{\mathrm{ext}}
       \bigl(D_* + J + k(C_{\mathrm{list}} d_* H + J)\bigr)
\]
bits. Every reference is predictably recognized before its word is exposed.
Applications are pairwise slot-disjoint and the equality graph on $\bigsqcup_i V_i$
has no isolated vertices, giving at least $\ell_{\mathrm{ext}} k / 2$ distinct
fresh word matches (probability $\le 2^{-R}$ each, as in
Lemma~\ref{lem:adv-two-anchor}(1)). Since $C_{\mathrm{list}} d_* H + J = o(R)$
by~\eqref{eq:tsp-proxy-scales} (for fixed $C_{\mathrm{list}}, C_{\mathrm{diam}}$
and large $X$), setting $C_{\mathrm{k}} \ge 12 C_{\mathrm{desc}}$ (independent
of $C_{\mathrm{list}}, \delta$) and $C' \ge 16$ bounds the error by
$2^{-\Omega(X)}$ over all anchor pairs and polynomially many streams. At
stability, fewer than $k$
distinct slots enter uncovered matches for $(z, z')$ at $(x, x')$, yielding
$\le k^2$ unordered slot pairs and hence $\le f_0 = 1 + b_{\mathrm{ph}} k^2$
uncovered first-meeting colors (even when witnesses vary across colors). For
directed demands, each source $y$ and $h$-piece interval $I$ inspects only
physical-and-virtual anchor pairs within distance $D(h)$ of $y$ and their
polynomial lists $\mathcal{R}_{\mathrm{ext}}(x, x')$, linking to current actual
holders through $I$ (updating after transfers, keeping earlier targets); log
outdegree is $O(D(h) + J)$, so Lemma~\ref{lem:adv-clock}(4b) gives $o(1)$
rank-volume cost for large $C_3$.

\emph{Part~2 (Single selection before all splits).}
On the good event of~(1), suppose a first provisional overflow occurs at some
update and receiver $v$ (taking that entire update as the proposed stop). Because
qualifying registrations come from completed states strictly before candidate
mergers (and new edges from this update's batches enter $\mathcal{G}$ only
before the next draw), all qualifying registrations for batches in this update
used strictly earlier graphs obeying the provisional cap, so~(1) applies through
the entire triggering update.

Fix an $s$-set $C \subseteq [P]$ and consider all $C$-batches formed at $v$
through this update. Index each by a tuple $\alpha$ with common anchor $z_\alpha$
and, for each $c \in C$, member $w_{\alpha, c}$ and its visibility-registration
state $\tau_{\alpha, c}$ (strictly before $w_{\alpha, c}$'s candidate merger
with $v$ in $c$). Then: (i)~$\alpha \mapsto w_{\alpha, c}$ is injective per
$c \in C$ (only unlisted $(c, w)$ enter $\mathcal{L}(v)$); and (ii)~in each
$c \in C$, all $w_{\alpha, c}$ lie in $v$'s tree by the last of their mergers
with $v$ (state $\sigma_c^{\mathrm{end}}$), with a length-$\le 2 D_* = O(D_*)$
path to $v$'s common holder through $\sigma_c^{\mathrm{end}}$ (via
$w_{\alpha, c}$'s unclipped path to its merger with $v$, then $v$'s unclipped
path; even if $w_{\alpha, c}$ later clips or turns bad, its true component is
$v$'s, and~(1) records all actual inputs). Stop color $c$ at
$\sigma_c^{\mathrm{end}}$, retaining old paths and the terminal holder.

To prove~(2a), fix $c \in C$ and distinct $\alpha, \beta$ with
$w = w_{\alpha, c} \ne w_{\beta, c} = w'$. Declare an exception in $c$ if either
original position input of the first $c$-meeting of $w$ and $w'$ drew its word
at or before its registration (including in the registration's own update,
taking registrations at the update's completed state):
\begin{itemize}
  \item If $w, w'$ already met in $c$ by $\max(\tau_{\alpha, c}, \tau_{\beta, c})$,
    say $\tau_{\alpha, c} \le \tau_{\beta, c}$ (fixed tie-break), then $w'$ was
    visible in their common tree at $\tau_{\beta, c}$, while $w$ was still good
    and unclipped (had $w$ joined $v$ by $\tau_{\beta, c}$, so would $w'$,
    contradicting that $\tau_{\beta, c}$ precedes $w'$'s first meeting with $v$).
    Thus $w'$ lies on $w$'s $2^{O(H)}$-size visible-destination list; orient
    $\alpha \to \beta$.
  \item Otherwise $w, w'$ first meet strictly after
    $\max(\tau_{\alpha, c}, \tau_{\beta, c})$ at some position $\tau$, and $w$'s
    input word was chosen by $\tau_{\alpha, c}$ or in its update (symmetrically
    for $w'$, fixed tie-break). From that draw through the merger at $\tau$,
    $w$'s holder moves strictly within $\tau$, and at $\tau_{\alpha, c}$ the
    still-good, unclipped $w$ was visible at one of those holders (including
    just before $\tau$'s first action). From $w'$, specify $w'$'s input actor at
    $\tau$ ($\operatorname{poly}(X)$ choices), that earlier holder of $w$ in the
    position-$\tau$ component ($\le 2^{\Gamma_{\mathrm{pos}}}$), and $w$ on its
    visible list ($2^{O(H)}$), giving
    $2^{O(J + \Gamma_{\mathrm{pos}} + H)} = 2^{O(H)}$ choices
    by~\eqref{eq:tsp-proxy-scales}; orient $\beta \to \alpha$.
\end{itemize}
Pulling back via injectivity and summing over $c \in C$ gives max outdegree
$\le s \cdot 2^{O(H)} = 2^{O(H)}$. Every induced subgraph has average degree at
most twice this, so greedy selection yields $\mathcal{U}_{\mathrm{init}}$
retaining a $2^{-O(H)}$ fraction of $C$-tuples obeying~(2a) (constant independent
of $C_{\mathrm{list}}, d_*$).

\emph{Part~2 (Readiness and two preparations on tuples).}
Take snapshots after old rank demands settle and just before each update's word
group (trees stay fixed within a word group; readiness credits only words from
strictly earlier groups; extended-list registrations use the current
$\mathcal{G}$, while new disclosures or visibility registrations enter at later
draws). Consider a recursive call on $I = [\ell_0, \ell_0 + h)$ ($h > \theta$),
$\mathcal{U} \subseteq \mathcal{U}_{\mathrm{init}}$, and $C' \subseteq C$
($|C'| > 3 f_0 + s f_0 / F_* + 2 F_*$) such that for every distinct
$\alpha, \beta \in \mathcal{U}$ and $c \in C'$, $w_{\alpha, c}$ and
$w_{\beta, c}$ first meet in $I$ ($|\mathcal{U}| \le 1$ is immediate). Say
$\alpha$ lies in a color-$c$ tree if $w_{\alpha, c}$ does, and call
$\{\alpha, \beta\}$ \emph{ready at $\sigma$ (for $C'' \subseteq C'$)} if both
meeting input words of $w_{\alpha, c}, w_{\beta, c}$ are drawn strictly before
$\sigma$ in all but at most $f_0$ colors of $C''$.

We claim that at any snapshot $\sigma$, any $\mathcal{S} \subseteq \mathcal{U}$
of size $> D_{\mathrm{cut}} := 2^{C_{\mathrm{cut}} s J}$ (large
$C_{\mathrm{cut}}$) whose coordinates $w_{\alpha, d}$ lie in one tree of some
$d \in C'$ contains a pair ready at $\sigma$ for $C''$. Since
$|\mathcal{S}| \ge 2$, every $\alpha \in \mathcal{S}$ has already met another
member of $\mathcal{S}$ in $d$ by $\sigma$, so $\tau_{\alpha, d}$ preceded
$\sigma$ by~(2a). Let $x$ be the $d$-holder at $\sigma$ (or terminal holder at
$\sigma_d^{\mathrm{end}}$ if stopped); by the $O(D_*)$ path to $x$ and
symmetry/monotonicity of $\mathcal{G}$, every $z_\alpha$ ($\alpha \in \mathcal{S}$)
lies on $L_{\mathrm{ext}}(x)$ by $\sigma$. Take a largest cell
$\mathcal{S}_1 \subseteq \mathcal{S}$ (loss $2^{O(sJ)}$) sharing the same vector
over $c \in C''$ of next first-meeting positions of $w_{\alpha, c}$ with
$\{w_{\beta, c} : \beta \in \mathcal{S} \setminus \{\alpha\}\}$ after $\sigma$
(or absence) and the bit for whether $w_{\alpha, c}$'s own input word is
present; then for every distinct pair in $\mathcal{S}_1$ and $c \in C''$, either
both meeting words are present or both lie after $\sigma$. Refine
$\mathcal{S}_1$ by membership of $w_{\alpha, c}$ in the earlier input parts of
all slots on the final list $\mathcal{R}_{\mathrm{ext}}(x, x)$ per $c \in C''$;
pulled back along injective $\alpha \mapsto w_{\alpha, c}$, these parts remain
laminar, giving $\le 1 + |\mathcal{R}_{\mathrm{ext}}(x, x)| = \operatorname{poly}(X)$
patterns per color (loss $2^{O(sJ)}$) and leaving a cell $\mathcal{S}_2$ with
$|\mathcal{S}_2| \ge 2$. For distinct $\alpha, \beta \in \mathcal{S}_2$, in every
$c \in C''$ lacking both meeting words, (2a) gives
$w_{\alpha, c} \in B_{\mathcal{G}}(z_\alpha, d_*)$ and
$w_{\beta, c} \in B_{\mathcal{G}}(z_\beta, d_*)$ before their draws, so both
references are eligible on $((x, x), (z_\alpha, z_\beta))$ and unmarked in
$\mathcal{R}_{\mathrm{ext}}(x, x)$ (else its input part separates
$\alpha, \beta$). By~(1), at most $f_0$ such colors exist, proving readiness.

Next run two selections for~(2b). Let $P_1(\alpha, \sigma)$ state that in all
but at most $f_0$ colors $c \in C'$, $w_{\alpha, c}$'s holder has reached rank
$\ge s(I)$ (automatic if $c$ is stopped, as its meeting words are drawn in $I$)
and $\tau_{\alpha, c}$ preceded $\sigma$. Every ready pair satisfies $P_1$ (by
draw levels in $I$, (2a), and rank monotonicity), so at most $D_{\mathrm{cut}}$
tuples per tree fail $P_1$ at $\sigma$. Counting partners $\beta$ failing $P_1$
right before $w_{\beta, c}$'s input draw for its $c$-meeting with $w_{\alpha, c}$
over $s$ colors, $N_{\mathrm{pos}}$ positions, $2^{\Gamma_{\mathrm{pos}}}$
actors in $w_{\alpha, c}$'s position component, and $D_{\mathrm{cut}}$ failing
tuples per input tree gives hereditary outdegree
$2^{O(\Gamma_{\mathrm{pos}} + s J)}$. Greedy independent selection and
pigeonholing the $|C'| - f_0$ witnessing colors at each $\alpha$'s first passing
snapshot $\sigma_1(\alpha)$ (loss $2^s$) yield $\mathcal{U}_1' \subseteq \mathcal{U}$
of size $\ge |\mathcal{U}| \cdot 2^{-O(\Gamma_{\mathrm{pos}} + s J)}$ sharing
$C_0 \subseteq C'$ ($|C_0| = |C'| - f_0$). Let $x_d(\alpha)$ ($d \in C_0$) be
$w_{\alpha, d}$'s holder at $\sigma_1(\alpha)$; then
$z_\alpha \in L_{\mathrm{ext}}(x_d(\alpha))$ by $\sigma_1(\alpha)$, before every
$\alpha$-side meeting draw with $\mathcal{U}_1' \setminus \{\alpha\}$ in $C'$.
Repeating on $(\mathcal{U}_1', C_0)$ with $P_2(\alpha, \sigma)$ requiring a
witness $\alpha' \in \mathcal{U}_1' \setminus \{\alpha\}$ ready with $\alpha$ at
$\sigma$ for $C_0$ ($\le D_{\mathrm{cut}}$ failures per tree) gives
$\mathcal{U}_2 \subseteq \mathcal{U}_1'$ at loss
$2^{O(\Gamma_{\mathrm{pos}} + s J)}$. At each $\alpha$'s first passing snapshot
$\sigma_2(\alpha)$, fix its witness $\alpha' \in \mathcal{U}_1' \setminus \{\alpha\}$
and ready set $E_\alpha \subseteq C_0$ ($|C_0 \setminus E_\alpha| \le f_0$). For
all $d, c \in E_\alpha$, $(x_d(\alpha), x_d(\alpha'))$ listed
$(z_\alpha, z_{\alpha'})$ by $\sigma_1(\alpha), \sigma_1(\alpha')$ (before both
$c$-draws of $\alpha, \alpha'$), and the $c$-registrations preceded those draws
by~(2a). By~(1) (for the single pair $(z_\alpha, z_{\alpha'})$ across
$E_\alpha$), each $d \in E_\alpha$ leaves at most $f_0$ colors $c \in E_\alpha$
unmarked in $\mathcal{R}_{\mathrm{ext}}(x_d(\alpha), x_d(\alpha'))$ at
$\sigma_2(\alpha)$. Dropping the at most $s f_0 / F_*$ colors $c$ unmarked for
more than $F_*$ choices of $d$ and pigeonholing (loss $2^s$) yields
$\mathcal{U}_2' \subseteq \mathcal{U}_2$ with
$|\mathcal{U}| \le 2^{O(\Gamma_{\mathrm{pos}} + s J)} |\mathcal{U}_2'|$ sharing
$C_1 \subseteq C_0$ with $|C' \setminus C_1| \le 2 f_0 + s f_0 / F_*$.

\emph{Part~2 (Linear-cost tuple product and closing the provisional stop).}
Fix a middle-third cut $t_0$ of $I$ and $\Delta = \Delta(h)$. Suppose distinct
$\alpha, \beta \in \mathcal{U}_2'$ first meet in pieces $< t_0$ in $c \in C_1$
and in pieces $\ge t_0 + \Delta$ in $d \in C_1$, where $d$ is not among the at
most $F_*$ anchor exceptions for $(\alpha, c)$. At the $\alpha$-side input draw
$y$ of the $d$-meeting of $w_{\alpha, d}, w_{\beta, d}$, the witness meeting of
$w_{\alpha, d}, w_{\alpha', d}$ occurred in a strictly earlier $d$-position (its
words preceded $\sigma_2(\alpha)$ and the position input is unique), so $y$
holds both $w_{\alpha, d}, w_{\alpha', d}$ and lies within distance $D(h)$ of
$x_d(\alpha), x_d(\alpha')$ by~(P3). The marked slot in
$\mathcal{R}_{\mathrm{ext}}(x_d(\alpha), x_d(\alpha'))$ for the earlier
$c$-meeting of $w_{\alpha, c}, w_{\alpha', c}$ forces its current actual
$c$-holder to have rank $\ge r_y - \Lambda(h)$, strictly above all acting ranks
in pieces $< t_0$ by~(P3). Thus that witness $c$-meeting is no longer pending,
so $w_{\alpha, c}$'s entire $(< t_0)$-class in $c$ is settled by $y$'s draw (or
$\sigma_c^{\mathrm{end}}$ has passed). All paths stay within single colors $c$
or $d$, with no cross-coordinate transfer.

Let $K^* \subseteq \mathcal{U}_2'$ be a largest $(< t_0)$-class across
$c \in C_1$, attained at $c^*$ with size $m'$ and holder $x_0$ (or terminal
holder if stopped). A maximal family $\mathcal{U}_R \subseteq \mathcal{U}_2'$
separated in all $(< t_0)$-partitions obeys
$|\mathcal{U}_2'| \le s m' |\mathcal{U}_R|$ with $C_R = C_1$. Refining $K^*$ by
laminar earlier-input-part patterns of $\mathcal{R}_{\mathrm{ext}}(x_0, x_0)$
across $C_1$ (loss $2^{O(sJ)}$), take a largest fiber $\mathcal{K}_1$. For
distinct $\alpha, \beta \in \mathcal{K}_1$, outside the at most $2 F_*$
exceptions for $(\alpha, c^*)$ or $(\beta, c^*)$, any $d \in C_1$ where they
meet in pieces $\ge t_0 + \Delta$ has $K^*$ settled before both $d$-draws, so
$z_\alpha, z_\beta \in L_{\mathrm{ext}}(x_0)$ before both draws (using~(2a) for
the $c^*$-registrations), while~(2a) puts the $d$-registrations before those
draws; thus both $d$-slots are eligible on $((x_0, x_0), (z_\alpha, z_\beta))$
and unmarked, leaving at most $f_0$ such $d$. Fixing $\alpha_0 \in \mathcal{K}_1$,
each $\alpha \in \mathcal{K}_1$ meets $\alpha_0$ in $[\ell_0, t_0 + \Delta)$ in
at least $|C_1| - (2 F_* + f_0)$ colors; pigeonholing this set (loss $2^s$) and
using single-color transitivity through $w_{\alpha_0, d}$ yields
$\mathcal{U}_L, C_L$ with $|C' \setminus C_L| \le 3 f_0 + s f_0 / F_* + 2 F_*$
and $m' \le 2^{O(sJ)} |\mathcal{U}_L|$, proving~(2c) (constants independent of
$C_{\mathrm{list}}, d_*$).

On a terminal call ($|I| \le \theta$) with $|\mathcal{U}_I| \ge 2$, pick one
retained color $c$; its single permitted piece by~(P3) has pairwise distinct
entering actors for $w_{\alpha, c}$ in one piece component, giving
$|\mathcal{U}_I| \le 2^{\Gamma_{\mathrm{term}}}$. The randomized middle-third
pivot argument of Theorem~\ref{thm:adv-ovl-cuts} (via the color-loss bound
in~\eqref{eq:tsp-proxy-scales} and the $C_{\mathrm{win}} J^2$ passable windows
of~(P3)) yields
\[
  \log_2(2 + |\mathcal{U}_{\mathrm{init}}|)
  = O\!\bigl(J^2 \mu_{\mathrm{ovl}}(\Gamma_{\mathrm{pos}} + s J + \Gamma_{\mathrm{term}})\bigr)
  = O(H)
\]
by~\eqref{eq:tsp-proxy-scales}. Multiplying by the $2^{O(H)}$ initial-selection
factor, the at most $P^s$ choices of $C$ ($s \log_2(2P) = O(H)$), and $s$ pairs
per batch gives $\log_2(2 + |\mathcal{L}(v)|) \le C_{\mathrm{bd}} H$ with
$C_{\mathrm{bd}}$ independent of $C_{\mathrm{list}}$ and $d_*$. Choosing
$C_{\mathrm{list}} > C_{\mathrm{bd}}$ rules out the first overflow,
proving~\eqref{eq:tsp-proxy-list}.

\emph{Part~3 (Reverse-split stable blocks with short paths).}
On each group $S_\nu \subseteq S$ ($|S_\nu| \le \lceil X^3\rceil$), assign
permanent weights $m'_x := 1 + \degop_{G_{\mathrm{end}}}(x)/\Lambda \ge 1$ and
set $d(U) := \sum_{x \in U} m'_x$. Since degree is $\le 2$ per color and
$\Lambda \ge 1$,
$d(S_\nu) \le \lceil X^3\rceil(1 + 2P/\Lambda) \le \lceil X^3\rceil(1 + 2P) \le 2^{C_{\mathrm{wt}} J}$
for $C_{\mathrm{wt}}$ depending only on $C_{\mathrm{p}}$. Starting from
$\{S_\nu\}$ at the end of $S_\nu$'s history and stepping backward over updates
$i$ (processing each full batch of simultaneous disclosures together),
repeatedly split any current block $K$ into nonempty $U \sqcup U'$ (setting
$\zeta := \min(d(U), d(U'))$) whenever
\begin{equation}\label{eq:tsp-rev-split}
  e_{G_i}(U, U')
  < \Lambda \zeta^{2/3} + \frac{\Lambda \zeta}{C_{\mathrm{rev}} J},
\end{equation}
breaking ties deterministically, yielding forward-coarsening stable partitions
$\mathcal{P}_i$; then delete all links disclosed at update $i$ and continue. By
Lemma~\ref{lem:adv-reverse-cut}(3), the first term of~\eqref{eq:tsp-rev-split}
contributes at most
$5 \Lambda m^{1/3}(m + 2M/\Lambda)^{2/3} \le (\delta/2) M + O_\delta(\Lambda m)$
cut edges across all groups. For the second term, charge
$\Lambda m'_x / (C_{\mathrm{rev}} J)$ to each $x$ on the smaller side $U$
($d(U) = \zeta \le d(K)/2$): each charge at least halves $x$'s block weight in reverse
time from $\le 2^{C_{\mathrm{wt}} J}$ to $\ge 1$, occurring at most
$C_{\mathrm{wt}} J + 1$ times per $x$ and summing to
\[
  \frac{\Lambda (C_{\mathrm{wt}} J + 1)}{C_{\mathrm{rev}} J} \sum_{x \in S} m'_x
  = O\!\left(\frac{\Lambda m + 2M}{C_{\mathrm{rev}}}\right)
  \le \frac{\delta}{2} M + O_\delta(\Lambda m)
\]
for sufficiently large $C_{\mathrm{rev}} = C_{\mathrm{rev}}(\delta, C_{\mathrm{p}})$.

For any $K \in \mathcal{P}_i$ and $x \in K$, let $U_j$ be the closed $j$-ball of
$x$ in $G_i[K]$. Whenever $d(U_j) \le d(K)/2$, stability
against~\eqref{eq:tsp-rev-split} and $\degop_{G_i[K]}(y) \le \Lambda m'_y$ give
\[
  \Lambda d(U_{j+1} \setminus U_j)
  \ge \sum_{y \in U_{j+1} \setminus U_j} \degop_{G_i[K]}(y)
  \ge e_{G_i}(U_j, K \setminus U_j)
  \ge \frac{\Lambda d(U_j)}{C_{\mathrm{rev}} J},
\]
so $d(U_{j+1}) \ge (1 + 1/(C_{\mathrm{rev}} J)) d(U_j)$. Since $d(U_0) \ge 1$
and $d(K) \le 2^{C_{\mathrm{wt}} J}$, we get $d(U_{j_0}) > d(K)/2$ after
$j_0 = O(C_{\mathrm{rev}} J^2)$ steps, so any two $j_0$-balls in $K$ meet and
$\operatorname{diam}(G_i[K]) \le 2 j_0 \le d_*$ for
$C_{\mathrm{diam}}(\delta, C_{\mathrm{p}})$ large after $C_{\mathrm{rev}}$. The
first term of~\eqref{eq:tsp-rev-split} gives $e_{G_i}(U, U') \ge \Lambda \zeta^{2/3}$,
establishing Lemma~\ref{lem:adv-oscillation} at scale $\Lambda$. Retain a
disclosed link if its endpoints lie in one block of $\mathcal{P}_i$ right after
its disclosure update $i$ (at most $\delta M + O_\delta(\Lambda m)$ disclosed
links are separated at some $i' \ge i$ and dropped), and let $F_i$ be all
retained links disclosed through update $i$. Forward coarsening keeps every
component of $F_i$ in one block of $\mathcal{P}_i$ (its diameter in $F_i$ need
not be small; short paths in $G_i \subseteq \mathcal{G}$ suffice), giving~(3a).

\emph{Part~3 (Crossings by hidden members).}
Label completed states $\sigma_0, \sigma_1, \dots$ so update $i \ge 1$ moves
$\sigma_{i-1} \to \sigma_i$. Any chosen link $e = (w \to v)$ in color $c$
undisclosed at the end of its group's history must have $w$ invisible in $c$
there (else an ordinary reverse address disclosed it); by the $B_*$ bound and
degree $\le 2$ per color, at most $2 B_* m$ links are undisclosed.

For a retained link $e = (w \to v)$ in color $c$ with hit $t_e$ and disclosure
$r_e \ge t_e$, call $e$ a \emph{crossing} if $w, v$ lie in distinct
$F$-components at $\sigma_{t_e - 1}$. Let $\sigma_{u_e}$
($0 \le u_e \le t_e - 1$) be the last completed state before $t_e$ where $w$ was
visible in $c$ (singleton entry supplies one). Then $w$ is invisible in $c$ at
every $\sigma_\ell$ with $u_e < \ell < r_e$ (by maximality for $\ell < t_e$, and
because visibility at $\sigma_\ell$ for $t_e \le \ell < r_e$ would disclose $e$
by update $\ell$). Let $A_e$ be $w$'s $F$-component at $\sigma_{u_e}$ and $C_e$
the common $F$-component of $w, v$ at $\sigma_{r_e}$ ($A_e \subseteq C_e$).

First take crossings with $|C_e| \ge 2 |A_e|$. Charge $e$ to $w$ at the first
update $i \in \{u_e + 1, \dots, r_e\}$ where the size of $w$'s $F$-component
reaches at least $2^{\lfloor \log_2 |A_e|\rfloor + 1}$ ($O(J)$ such updates per
$w \in S$). For fixed $(w, i)$: if $i < r_e$, then $w$ is invisible in $c$ at
$\sigma_i$ ($\le 2 B_*$ links); if $i = r_e$ and $u_e < i - 1$, then $w$ is
invisible in $c$ at $\sigma_{i-1}$ ($\le 2 B_*$ links); otherwise $i = r_e$ and
$u_e = i - 1$, forcing $r_e = t_e = i$ from $u_e \le t_e - 1 \le r_e - 1$, so
$e$ is a merger on update $i$ itself ($\le 2$ links, as only one physical color
gets a new edge per update). Thus growth crossings total $O((1 + B_*) J m)$.

For the remaining crossings ($|C_e| < 2 |A_e|$), fix $v \in S$ and a dyadic
range $D \le |C_e| < 2D$ ($D = 2^\ell$, $O(J)$ ranges), and consider all
remaining crossings $e = (w_e \to v)$ into $v$ in this range. Their $C_e$ all
contain $v$ and hence are nested; let $C_{\max}$ be the largest
($|C_{\max}| < 2D$). Each $A_e \subseteq C_{\max}$ has $|A_e| > D/2$. Since $F$
grows monotonically, $\{A_e\}$ is laminar, so its distinct inclusion-minimal
sets are pairwise disjoint and number $< (2D)/(D/2) = 4$ (at most $3$). Assign
each $e$ to a minimal $M_0 \subseteq A_e$; by laminarity, the assigned $A_e$
form a chain sharing some fixed vertex $z \in M_0$. For each $e = (w_e \to v)$
(color $c_e$) in this chain, at $\sigma_{u_e}$ both $w_e, z$ lie in $A_e$, hence
in one block of $G_{u_e}$ of diameter $\le d_*$ by~(3a); since
$G_{u_e} \subseteq \mathcal{G}$ and $w_e$ is visible in $c_e$ at $\sigma_{u_e}$,
$(w_e, c_e)$ has a qualifying registration for $z$ strictly before update $t_e$.
Let $t_*$ be the maximum hit update in the chain, attained at $e_* = (w_* \to v)$.
No $e$ in the chain has $r_e < t_*$, else at $\sigma_{t_* - 1}$ both $v$ (joined
to $w_e$ by $r_e \le t_* - 1$ and hence to $z \in A_e$) and $w_*$ (joined to
$z \in A_{e_*}$ as $u_{e_*} \le t_* - 1$) would share an $F$-component,
contradicting that $e_*$ is a crossing. Thus every $e$ in the chain with
$t_e < t_*$ is still unlisted in $\mathcal{L}(v)$ at $\sigma_{t_* - 1}$ (else
$r_e \le t_* - 1$) while already a candidate at $v$ with qualifying anchor $z$.
By exhaustiveness of the proxy batch rule (even if registered for other chains,
since only actual disclosure times enter), at most $s - 1$ colors appear among
$t_e < t_*$ ($\le 2(s - 1)$ links), and update $t_*$ adds at most $2$ links (one
physical color), giving $\le 2s$ links per chain and $O(s J m)$ over $\le 3$
chains per $(v, D)$, $O(J)$ ranges, and $m$ targets. Summing unretained,
undisclosed, growth, and chain crossings proves~\eqref{eq:tsp-crossing} and~(3b).

\emph{Part~4 (Posterior-calculation compatibility).}
Each pair has at most one first meeting per color ($O(J) = O(H)$ bits per name).
By~\eqref{eq:tsp-proxy-list}, the online candidate-link lists record all newly
disclosed links (with original draw and both old sides) at disclosure without
knowing $S$, with log degree $O(H)$ at \emph{both} ends, replacing physical
degree in Lemmas~\ref{lem:adv-edge-info} and~\ref{lem:adv-rooted-comp}.
Inserting retained joining links in a fixed order within each disclosure update
(no intervening observation) aligns all prior-edge and rooted-component charges
with the disclosure filtration, and every contact outside~\eqref{eq:tsp-crossing}
has its $F$-component and stable $G$-block realized strictly before its hit
(hence pre-draw events, without algorithmic recognition), respecting strict
causal order of registrations, draws, and visibility tests.
\end{proof}

\begin{remark}[Canonical instantiation of Lemma~\ref{lem:tight-virtual-proxy}]\label{rem:tsp-proxy-spec}
Lemma~\ref{lem:tight-virtual-proxy} imposes no fixed relation among $V, W, u$
beyond~\eqref{eq:tsp-proxy-scales}. Canonically, take $H = gT$,
$b_{\mathrm{ph}} = O(a B_f)$, $\Gamma_{\mathrm{pos}} = O(B_f G)$,
$s = \Theta(B_f^2)$ (a multiple of $2 J^4$), $F_* = \lceil B_f^{3/2}\rceil$, and
$\Gamma_{\mathrm{term}} = O(H/\beta)$ for $\beta = \Pow(T^{0.001})$ giving
$\mu_{\mathrm{ovl}} = O(\beta^{1/4})$---either on $\beta$ fine pieces per wide
block with $D(h) = O(\gamma Q_1(1 + \min(h,\beta)/d_1 + h/(d_0 d_1)))$ (cf.\
Corollary~\ref{cor:adv-cc-final}), or on single-scale $Q$-visit pieces with
spacing $d$ (large constant if $\log_2 \beta = \Omega(J)$, or $d = \Omega(J)$
giving $\mu_{\mathrm{ovl}} = O(1)$) and $D(h) = O((H/\beta)(1 + h/d))$. This
covers both $B_f = 2^{\lfloor C_B \log_2 J\rfloor}$ ($G \le g J^A$) and
$B_f = 2^{\lfloor 0.00005 \log_2 X\rfloor}$ ($G \le 2 X^{0.000001}$) at
$W = g\Pow(\sqrt{X/J})$, $R = \Theta(\sqrt{X/J})$, and
$T = 2^{\lfloor 0.012 \log_2 X\rfloor}$.
\end{remark}

\section{Wide-position disclosures, first issues, stationary receivers, and root block labels}\label{sec:tight-wide-pos}

This section develops the simultaneous-reweighting, disclosure,
first-issue, stationary-receiver, and root-block-label primitives for the
wide-position and full-epoch arguments of Part~IV (the reweighting,
chronological-forest, and stopping-comparison lemmas are also reused in the
moving-star sections).
Subsection~\ref{subsec:twp-reweight-blocks} proves simultaneous proposal
reweighting jointly with posterior-triggered signals via a smoothed Brouwer
fixed point (Lemma~\ref{lem:tight-simul-reweight}) and a reverse-order
stable-block decomposition of polylogarithmic diameter
(Lemma~\ref{lem:tight-stable-blocks}).
Subsection~\ref{subsec:twp-disclosures} handles entry certificates,
final-ball disclosures, timely-slot $o(q)$-bit integer exclusions, delayed
contacts, and uncertified-input and earlier-child extensions
(Theorem~\ref{thm:tight-wide-disclosures}).
Subsections~\ref{subsec:twp-issues}--\ref{subsec:twp-receivers} bound large
conditional probabilities, inherited first issues
(Theorem~\ref{thm:tight-wide-issues}), stationary-receiver hits, and total
selected path-concatenation contacts (Theorem~\ref{thm:tight-wide-receivers}).
Subsection~\ref{subsec:twp-root-labels} proves a stopping-time ratio
comparison (Lemma~\ref{lem:tight-stopping-comp}), realizes spatial blocks
chronologically with a rootless entropy potential
(Lemmas~\ref{lem:tight-rootless-pot}--\ref{lem:tight-root-forest}), and
bounds large conditional probabilities at whole-epoch root positions
(Theorem~\ref{thm:tight-root-labels}).

We adopt the Part~IV standing conventions (Lemma~\ref{lem:game}
and~\eqref{eq:adv-params}) with shared nondecreasing integer ranks $r_v$,
local parameter $q = \Theta\bigl(\sqrt{X / J}\bigr)$ (allowing rounding
such as $\Pow(\sqrt{X / J})$), $g := \lceil J / 100 \rceil$, and $\log$
denoting the natural logarithm; asymptotic bounds hold for sufficiently
large $X$ (depending on fixed constants). Recall
$\phi(t) := \log t + 1/t - 1 \ge 0$ ($t > 0$) from~\eqref{eq:tp-phi},
satisfying $\min\{\phi(M), \phi(1/M)\} \ge \frac{1}{4}\log M$ for all
$M \ge 2$, and write $d_0(x, y) := x \log(x/y) - x + y$ for the Poisson
divergence~\eqref{eq:tp-div} (avoiding clash with vertex masses $d(v)$).
All wide-position interfaces are stated abstractly, with no forward
dependencies.

\subsection{Simultaneous reweighting and position-order stable blocks}\label{subsec:twp-reweight-blocks}

We first extend Lemma~\ref{lem:adv-reweight} so one law per proposal
simultaneously controls a weighted family of tilted rows (including the
unbiased law, without paying a factor for the row count) jointly with
posterior-triggered signal policies (Lemmas~\ref{rem:tp-brouwer}
and~\ref{lem:tight-post-prom}).

\begin{lemma}[Simultaneous proposal reweighting and joint signal existence]\label{lem:tight-simul-reweight}
\mbox{}
\begin{enumerate}
  \item \emph{(Single proposal.)} Let $\mathcal{C}$ be a finite set of
    $N \ge 1$ answers, $\mathcal{H}$ a finite row set, $w_{h,c} \ge 0$
    ($h \in \mathcal{H}$, $c \in \mathcal{C}$), and $\delta_h > 0$
    satisfy $\sum_{h \in \mathcal{H}} \delta_h \le 1$. Then some
    probability distribution $p = (p_c)_{c \in \mathcal{C}}$ on
    $\mathcal{C}$ satisfies
    \begin{equation}\label{eq:twp-simul-rew}
      N \delta_h\, p_c w_{h,c} \le \sum_{b \in \mathcal{C}} p_b w_{h,b}
      \qquad \text{for all } h \in \mathcal{H},\ c \in \mathcal{C}.
    \end{equation}
    Whenever $\mu_h := \sum_{b \in \mathcal{C}} p_b w_{h,b} > 0$, the
    $w_h$-tilted law $q_h(c) := p_c w_{h,c} / \mu_h$ obeys
    $q_h(c) \le 1 / (N \delta_h)$ for all $c \in \mathcal{C}$. Including an
    all-ones row with $\delta_{\mathrm{ord}} = 1/2$ gives $p_c \le 2 / N$;
    rows indexed by integers $h \ge 0$ may take
    $\delta_h = 1 / (16(1+h)^2)$ since
    $\sum_{h=0}^\infty (1+h)^{-2} = \pi^2 / 6 < 2$.

  \item \emph{(Joint fixed point with posterior signals.)} Let
    $\mathcal{T}$ be a finite rooted tree whose internal nodes partition
    into: (a)~\emph{choice nodes} $v$ with nonempty finite child set
    $\mathcal{C}(v)$ of size $N_v \ge 1$, finite nonempty row set
    $\mathcal{H}(v)$, weights $\delta_{v,h} > 0$ obeying
    $\sum_{h \in \mathcal{H}(v)} \delta_{v,h} \le 1$, and functions
    $X_{v,h} \ge 0$ on the leaves of $v$'s subtree; (b)~\emph{decision
    nodes} $u$ with available signals $\mathcal{S}(u) \subseteq \mathcal{S}$
    and branches $c(u, R)$ ($R \subseteq \mathcal{S}(u)$) as in
    Subsection~\ref{subsec:tp-posterior}, driven by independent coin
    probabilities $x = (x_{u,e}) \in [0, 1]^D$ ($D := \sum_u |\mathcal{S}(u)|$,
    allowing $D = 0$); and (c)~\emph{fixed chance nodes} (including
    deterministic steps) with fixed child distributions. For
    $(p, x) \in \mathcal{K} := \prod_v \Delta_{\mathcal{C}(v)} \times [0, 1]^D$
    and any bounded leaf-measurable function $g$, let $E_g(w; p, x)$ be its
    backward-recursive subtree expectation at $w$ (defined even if $w$ is
    unreached). Let $\Phi_{\mathrm{sig}} : \mathcal{K} \to [0, 1]^D$ be
    continuous, with coordinates continuous in finitely many values
    $E_g(\cdot; p, x)$ along the respective root-to-node paths (e.g.\ the
    rule~\eqref{eq:tp-brouwer} of Lemma~\ref{lem:tight-post-prom} with fixed
    $A_e \ge 2$ and $\delta_e > 0$, or any compact-cube rule of
    Lemma~\ref{rem:tp-brouwer}(1)).

    Then there exists $(p^*, x^*) \in \mathcal{K}$ with
    $x^* = \Phi_{\mathrm{sig}}(p^*, x^*)$ such that at \emph{every}
    choice node $v$ (reached or not), every $h \in \mathcal{H}(v)$, and
    every $c \in \mathcal{C}(v)$,
    \begin{equation}\label{eq:twp-simul-tree}
      N_v \delta_{v,h}\, p^*_{v,c}\, E_{X_{v,h}}(c; p^*, x^*)
      \le \sum_{b \in \mathcal{C}(v)} p^*_{v,b}\, E_{X_{v,h}}(b; p^*, x^*).
    \end{equation}
    Under the induced leaf law $\Prb$ (fixed chance laws unchanged), every
    fixed-point signal guarantee holds (e.g.\
    Lemma~\ref{lem:tight-post-prom}(1)--(5) for~\eqref{eq:tp-brouwer}); at
    every positively reached choice node $v$ and $h \in \mathcal{H}(v)$
    with $\Exp[X_{v,h} \mid v] > 0$, the tilted law
    $q_{v,h}(c) := \Exp[X_{v,h}\,\ind_{\{\mathrm{child} = c\}} \mid v] / \Exp[X_{v,h} \mid v]$
    obeys $q_{v,h}(c) \le 1 / (N_v \delta_{v,h})$. Choice nodes with
    $\mathcal{H}(v) = \emptyset$ may be treated as fixed chance nodes; when
    $D = 0$, $p^*$ can be built bottom up via part~(1); and arguments using
    the unbiased law at $v$ must accept $1 / (N_v \delta_{\mathrm{ord}})$
    (e.g.\ $2 / N_v$ for $\delta_{\mathrm{ord}} = 1/2$).
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows from part~(2) (vacuously if $\mathcal{H} = \emptyset$;
else take $D = 0$, one choice node $v$, leaf children $\mathcal{C}$, and
$X_{v,h}(c) := w_{h,c}$).

For part~(2), given $\zeta > 0$ and $(p, x) \in \mathcal{K}$, set at each
choice node $v$, $h \in \mathcal{H}(v)$, and $c \in \mathcal{C}(v)$:
$u_{v,h,c} := E_{X_{v,h}}(c; p, x) + \zeta \ge \zeta$,
\[
  \mu_{v,h} := \sum_{b \in \mathcal{C}(v)} p_{v,b}\, u_{v,h,b} \ge \zeta,
  \qquad
  F_{v,c} := \biggl(\sum_{h \in \mathcal{H}(v)}
               \frac{\delta_{v,h}\, u_{v,h,c}}{\mu_{v,h}}\biggr)^{-1},
\]
and
$\widetilde{p}_{v,c}^{(\zeta)}(p, x) := F_{v,c} / \sum_{b \in \mathcal{C}(v)} F_{v,b} \in \Delta_{\mathcal{C}(v)}$.
This map is well-defined and continuous on $\mathcal{K}$ since
$\mathcal{H}(v) \neq \emptyset$, $\delta_{v,h} > 0$,
$u_{v,h,c}, \mu_{v,h} \ge \zeta > 0$, and each $E_{X_{v,h}}(c; \cdot)$ is
continuous (Lemma~\ref{rem:tp-brouwer}(1)). Pairing $\widetilde{p}^{(\zeta)}$
with the $\zeta$-independent map $\Phi_{\mathrm{sig}}$ (keeping its
positive smoothing constants fixed; additional $\zeta$-smoothed continuous
node maps may be paired concurrently), Lemma~\ref{rem:tp-brouwer}(1) yields
$\zeta_k \downarrow 0$ and fixed points
$(p^{(\zeta_k)}, x^{(\zeta_k)}) \to (p^*, x^*) \in \mathcal{K}$ with
$x^* = \Phi_{\mathrm{sig}}(p^*, x^*)$.

At a fixed point $(p^{(\zeta)}, x^{(\zeta)})$, fix $v$ and put
$Z_v := \sum_{b \in \mathcal{C}(v)} F_{v,b} > 0$. Then
$p^{(\zeta)}_{v,c} / F_{v,c} = 1 / Z_v$ for all $c \in \mathcal{C}(v)$;
summing over $c$ gives
\[
  \frac{N_v}{Z_v}
  = \sum_{c \in \mathcal{C}(v)} \frac{p^{(\zeta)}_{v,c}}{F_{v,c}}
  = \sum_{h \in \mathcal{H}(v)} \frac{\delta_{v,h}}{\mu_{v,h}}
    \sum_{c \in \mathcal{C}(v)} p^{(\zeta)}_{v,c}\, u_{v,h,c}
  = \sum_{h \in \mathcal{H}(v)} \delta_{v,h}
  \le 1.
\]
Hence $1 / Z_v \le 1 / N_v$. Each nonnegative summand
$\delta_{v,h} p^{(\zeta)}_{v,c} u_{v,h,c} / \mu_{v,h}$ of
$p^{(\zeta)}_{v,c} / F_{v,c}$ is at most $1 / N_v$; multiplying by
$N_v \mu_{v,h} > 0$ yields
\[
  N_v \delta_{v,h}\, p^{(\zeta)}_{v,c}\,
    \bigl(E_{X_{v,h}}(c; p^{(\zeta)}, x^{(\zeta)}) + \zeta\bigr)
  \le \sum_{b \in \mathcal{C}(v)} p^{(\zeta)}_{v,b}\,
    \bigl(E_{X_{v,h}}(b; p^{(\zeta)}, x^{(\zeta)}) + \zeta\bigr).
\]
Letting $\zeta_k \downarrow 0$ yields~\eqref{eq:twp-simul-tree} for all
$(v, h, c)$, including zero-mean rows (needing no continuous selector).
Fixing $p^*$ makes every choice node a fixed chance node, so
Lemma~\ref{lem:tight-post-prom} applies verbatim to $x^*$ when
$\Phi_{\mathrm{sig}}$ is~\eqref{eq:tp-brouwer}. At any reached $v$,
$p^*_{v,b} E_{X_{v,h}}(b; p^*, x^*) = \Exp[X_{v,h}\,\ind_{\{\mathrm{child} = b\}} \mid v]$,
so dividing~\eqref{eq:twp-simul-tree} by $\Exp[X_{v,h} \mid v] > 0$ gives
$q_{v,h}(c) \le 1 / (N_v \delta_{v,h})$.
\end{proof}

Next we strengthen Lemma~\ref{lem:adv-reverse-cut} by deleting whole
position batches at once and adding an inverse-polylogarithmic conductance
term, yielding diameter $O_{C_2}((1+h)^3)$ at dyadic mass scale $2^h$.

\begin{lemma}[Reverse-order stable blocks with polylogarithmic diameter]\label{lem:tight-stable-blocks}
Let $G$ be an undirected multigraph on a finite nonempty vertex set $U$ of
size $s = |U|$ with $M_1 = |E(G)|$ edges (counting multiplicities),
partitioned into batches $E_1, \dots, E_r$ ($r \ge 0$). Set
$G_0 := (U, \emptyset)$ and $G_j := \bigl(U, \bigcup_{i=1}^j E_i\bigr)$
for $1 \le j \le r$. Fix $K \ge 1$ and $C_2 \ge 1$, and set
\[
  d(v) := 1 + \frac{\degop_G(v)}{K} \ge 1 \quad (v \in U),
  \qquad
  d(A) := \sum_{v \in A} d(v) \quad (A \subseteq U).
\]
Starting from $\{U\}$ at $j = r$ and stepping down to $j = 0$, repeatedly
split any block $C$ into nonempty parts $C = A \sqcup B$ whenever, with
$z := \min\{d(A), d(B)\}$,
\begin{equation}\label{eq:twp-stable-cut}
  e_{G_j}(A, B)
  < K z^{2/3} + \frac{K z}{C_2 \lceil \log_2(2z) \rceil^2},
\end{equation}
breaking ties deterministically until stable; let $\mathcal{P}_j$ be the
resulting partition, then delete $E_j$ before continuing at $j - 1$. For
$v \in U$ and $1 \le j \le r$, let $A_j(v) \in \mathcal{P}_{j-1}$ and
$A_j^+(v) \in \mathcal{P}_j$ be the blocks containing $v$. Then:
\begin{enumerate}
  \item \emph{(Monotonicity and cut stability.)} $\mathcal{P}_0$ is the
    singleton partition, and $\mathcal{P}_0, \dots, \mathcal{P}_r$ coarsen
    in forward order. Every $0 \le j \le r$ and $C \in \mathcal{P}_j$ obey
    $\degop_{G_j[C]}(v) \le K d(v)$ for all $v \in C$, and every nontrivial
    bipartition $C = A \sqcup B$ violates~\eqref{eq:twp-stable-cut}; hence
    $C$ obeys~\eqref{eq:adv-oscillation} of Lemma~\ref{lem:adv-oscillation}
    at scale $K$.
  \item \emph{(Diameter bound.)} If $C \in \mathcal{P}_j$ satisfies
    $2^h \le d(C) < 2^{h+1}$ ($h \ge 0$ integer), then $G_j[C]$ is
    connected with unweighted diameter at most
    $2 C_2 (1+h)^3 = O_{C_2}((1+h)^3)$.
  \item \emph{(Separated edges.)} Call $e = uv \in E_j$ \emph{separated} if
    $u$ and $v$ lie in distinct blocks of $\mathcal{P}_j$. At most
    \[
      5 K s^{1/3}\biggl(s + \frac{2 M_1}{K}\biggr)^{2/3}
      + \frac{2 K}{C_2}\biggl(s + \frac{2 M_1}{K}\biggr)
    \]
    edges are separated; for any fixed $\delta \in (0, 1)$, taking
    $C_2 \ge 8 / \delta$ bounds this by $\delta M_1 + O_\delta(K s)$.
  \item \emph{(Doubling count and disjoint aggregation.)} Each $v \in U$
    has at most
    $\lfloor \log_2 d(U) \rfloor = \lfloor \log_2(s + 2 M_1 / K) \rfloor$
    indices $j \in \{1, \dots, r\}$ with $d(A_j^+(v)) \ge 2 d(A_j(v))$.
    Applying the decomposition separately to pairwise disjoint groups with
    total vertex count $s$ and edge count $M_1$ yields the same total
    separated-edge bound $\delta M_1 + O_\delta(K s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1)} follows directly: $G_0$ is empty so $\mathcal{P}_0$ consists
of singletons, reverse splitting ensures $\mathcal{P}_{j-1}$ refines
$\mathcal{P}_j$, $\degop_{G_j[C]}(v) \le \degop_G(v) \le K d(v)$, and
stability forbids~\eqref{eq:twp-stable-cut}.

\paragraph{Part~(2).}
If $h = 0$, then $d(C) < 2$ and $d(v) \ge 1$ force $|C| = 1$ (diameter $0$).
For $h \ge 1$, fix $u \in C$ and let $B_t$ be the closed radius-$t$ ball
around $u$ in $G_j[C]$. Whenever $d(B_t) \le d(C) / 2$, we have
$2 d(B_t) < 2^{h+1}$, so $\lceil \log_2(2 d(B_t)) \rceil \le h + 1$, and
$B_t$ is proper and nonempty in $C$. Putting
$L_{t+1} := B_{t+1} \setminus B_t$, part~(1) gives
\[
  K d(L_{t+1})
  \ge \sum_{w \in L_{t+1}} \degop_{G_j[C]}(w)
  \ge e_{G_j[C]}(B_t, C \setminus B_t)
  \ge \frac{K d(B_t)}{C_2 (1+h)^2}.
\]
With $\alpha := \bigl(C_2 (1+h)^2\bigr)^{-1} \in (0, 1]$, convexity of
$x \mapsto 2^x$ on $[0, 1]$ gives $1 + \alpha \ge 2^\alpha$, so
$d(B_{t+1}) \ge 2^\alpha d(B_t)$. Set
$t_0 := \lfloor C_2 (1+h)^2 h \rfloor + 1$. If $d(B_{t_0}) \le d(C) / 2$,
then $d(B_{t_0}) \ge 2^{\alpha t_0} d(u) > 2^h > d(C) / 2$, a
contradiction. Hence $d(B_{t_0}) > d(C) / 2$ for every $u \in C$, so any
two radius-$t_0$ balls intersect; $G_j[C]$ is connected of diameter at most
$2 t_0 \le 2 C_2 (1+h)^3$ (as $C_2 (1+h)^2 \ge 1$).

\paragraph{Parts~(3) and~(4).}
Each separated edge $e \in E_j$ is cut by some split $C = A \sqcup B$
($d(A) \le d(B)$, $z = d(A)$) at an index $j' \ge j$ while
$e \in E(G_{j'})$. Charge $K d(v) z^{-1/3}$ and
$K d(v) / \bigl(C_2 \lceil \log_2(2z) \rceil^2\bigr)$ to each $v \in A$ to
cover the two terms of~\eqref{eq:twp-stable-cut}. At each charge to $v$ in
reverse order, its block mass at least halves while staying $\ge d(v) \ge 1$.
For the first term, as in Lemma~\ref{lem:adv-reverse-cut}(3), $v$ pays at
most $\sum_{i=0}^\infty K d(v) (2^i d(v))^{-1/3} \le 5 K d(v)^{2/3}$;
H\"older's inequality and $d(U) = s + 2 M_1 / K$ give
$5 K s^{1/3}(s + 2 M_1 / K)^{2/3} \le \frac{\delta}{2} M_1 + O_\delta(K s)$
by~\eqref{eq:adv-unretained} ($\varepsilon = \delta / 2$). For the second
term, $\lceil \log_2(2z) \rceil$ strictly decreases among integers $\ge 1$,
so $v$ pays at most
$(K d(v) / C_2) \sum_{k=1}^\infty k^{-2} = \frac{\pi^2}{6 C_2} K d(v) \le \frac{2 K}{C_2} d(v)$;
summing over $v \in U$ gives
$\frac{2 K}{C_2} d(U) = \frac{4}{C_2} M_1 + \frac{2}{C_2} K s \le \frac{\delta}{2} M_1 + O_\delta(K s)$
for $C_2 \ge 8 / \delta$, proving part~(3). Part~(4) follows since
$d(A_j(v))$ is nondecreasing from $d(v) \ge 1$ to at most $d(U)$ and
$\delta M_1 + O_\delta(K s)$ is linear in $(M_1, s)$.
\end{proof}

\subsection{Entry certificates, guard disclosures, timely slots, and delayed contacts}\label{subsec:twp-disclosures}

To apply local posterior estimates in spatial order---even when it differs
from insertion order---we ensure earlier edges near a current proposal
endpoint are already final on every continuation. Fix one stream and stage
with $T = X^{\tau + o(1)}$ (fixed $\tau \in (0, 1/2)$), $H = g T$, palette
size $P \le X$ (any $P \le X^{O(1)}$ suffices), and arboricity ceiling
$2 \le a \le X^{1/4}$ (covering both $2 \le a \le J^{10000}$ and
$2 \le a \le X^{\delta_1}$ with $\delta_1 = 10^{-300}$, where
$P = O(a q) \le X$; any $a \ge 2$ obeying the hypotheses below suffices).
Index the stream's active positions $j = 1, 2, \dots$ in increasing
nominal-rank order, polynomially many in $X$. Each position spans $m$ cells
of $g$ ranks (allowing $m = q$, i.e.\ whole epochs of width $W = q g$) and
permits at most $B$ physical transfers along a path within it. Through a
first earlier stop, assume:
\begin{enumerate}
  \item \emph{(Position inputs and integers.)} Each entering part of a
    position in a color has one acting representative, recorded with its
    actual entering roles before choosing a position integer at its input
    slot. Equal integers are required across every physical edge of this
    position in a color. Transfers join two unissued roots and keep the
    receiver as holder, so distinct entering inputs meeting there have
    distinct original actors sharing that integer. Any two specified actors
    co-occur in at most $b_0$ colors of that position in the physical
    forests starting from its inputs.
  \item \emph{(Inter-position transitions and holder links.)} Actual
    memberships and earlier holder histories persist across positions. A
    continuing part keeps its representative or takes the \emph{first}
    eligible crosser at an intervening election (a bar cannot install a
    replacement). Under the stationary-frozen convention on dead parts
    (Lemma~\ref{lem:adv-cooldown}(2)), holder ranks never decrease between
    settled states. Permanent directed rank demands hold from each member
    to every current and earlier holder with allowance $C_1 J$
    ($r_v \le r_x + C_1 J$ when $x$ holds $v$).
  \item \emph{(Rank margins and entry checkpoints.)} Let $s_j$ be the lower
    rank bound at any actual input slot or tested proposal endpoint of
    position $j$ (at or after its bottom), and $b_j$ the exclusive upper
    rank bound for actions in position $j$. Position $j = 1$ starts from
    stage singletons. For $j \ge 2$, fix an integer checkpoint $z_j$ above
    all lower actions and intervening elections feeding position $j$'s
    entering roles, obeying (for a fixed constant $\nu > 0$)
    \begin{equation}\label{eq:twp-disc-gap}
      \max\bigl\{b_{j-1},\; \text{last preceding election level}\bigr\}
      + \nu m g
      \le z_j
      \le s_j - \nu m g
    \end{equation}
    (no vote is required when physical roots simply continue). Every vote
    is settled by its crossing cleanup before any use.
  \item \emph{(Visibility and permanent visible lists.)} At every completed
    state, each good member $v$ is visible in all but at most $B_*$ colors
    (likewise when restricting to incidences surviving an analysis prefix
    and obeying this bound at all earlier states). Every holder keeps
    permanent visible lists of log length $O(H)$ across all colors and
    earlier entries ($\exp(O(H))$ names ever listed). Whenever $v$ is
    visible at holder $x$, $|r_v - r_x| \le C_2' H$, and
    $|r_v - r_x| = O(H)$ persists at every later settled state (via
    permanent endpoint/suffix links, or permanent bidirectional links on
    certified pairs via Lemma~\ref{lem:adv-clock}(4c)).
  \item \emph{(Physical-and-virtual graph.)} Give physical edges weight at
    most $G$ and virtual (election) edges weight $g$. In this growing
    undirected graph, closed balls of weighted radius $\rho$ have log size
    $O(\rho + J)$ and permanent stable rank displacement $O(\rho)$
    (Lemma~\ref{lem:adv-clock}(6)), and physical degrees are $\exp(O(G))$.
    All input-membership paths from a member to its present and past
    holders through the tested history have weighted length at most $D_*$
    (including a last physical step), with all edges present by the role
    time; other demands are excluded from these balls. Each member has
    polynomially many historical holders, slots, and colors in $X$
    (receipts at one holder need not be polynomial).
  \item \emph{(Scale constraints.)} Fix a guard radius $R \ge 1$ and set
    $h_1 := X^{\xi'}$ for a fixed $\xi' \in (0, 1)$. Assume
    \begin{equation}\label{eq:twp-disc-params}
      B G + J = O(H), \qquad
      J^3 D_* = o(q), \qquad
      J^3 (R + 2) H = o(m g).
    \end{equation}
\end{enumerate}
\emph{Completed states} are the settled snapshots just before new groups of
word draws; if further rank demands follow words with no intervening
proposal, retain the earlier snapshot and process the new settlement
separately (so the last completed state before a crossing may include an
earlier slot of the same insertion, and no physical merger occurs within
one word group).

\paragraph{Entry certificates, immediate candidates, and the guard graph.}
For each position $j$, initialize an undirected graph on names (each vertex
in its own closed neighborhood). For $j = 1$, add no entry certificates.
For $j \ge 2$ and member $v$, the \emph{checkpoint} of $(v, j)$ is the
first completed update where $v$ is admitted and $r_v \ge z_j$ (using that
update's settled ranks and holders, even if several thresholds are crossed
together). For every color $c$ in which $v$ is good and visible at its
holder $x$ at that checkpoint, register $(v, x, c, j)$ and add edge $vx$
provided both $v$ and $x$ had ranks at most $z_j + C_2' H$ at the
\emph{preceding} completed state (one may restrict to $x \ne v$). Perform
registrations after preceding decisions and before fresh words, using only
already-identified names and never backfilling earlier slots.

A member is \emph{recent} at a merger if, in the hitting color, it was
visible at some settled state from its original position input slot
(inclusive of that slot's settled state) through the settled state just
before the merger; a contact is \emph{immediate} if both endpoints are
recent, and \emph{delayed} otherwise. At each proposal, for each offered
color and each of the two old parts, list all recent members and their
earlier position inputs by scanning permanent visible lists within weighted
physical radius $O(B G)$ of the endpoint and checking recorded roles and
dates. After the answer, insert an undirected \emph{immediate candidate
edge} between every listed pair across the two old parts of the chosen
color (recording original dates and roles). Let $\mathcal{A}_j$ consist of
all position-$j$ entry certificate edges and all immediate candidate edges
from \emph{strictly earlier} positions $k < j$ of this stream.

\begin{theorem}[Entry disclosures, timely slots, and delayed contacts]\label{thm:tight-wide-disclosures}
Under Hypotheses~1--6 and~\eqref{eq:twp-disc-gap}--\eqref{eq:twp-disc-params},
the following hold for sufficiently large $X$:
\begin{enumerate}
  \item \emph{(Entry certificate bound.)} For every good member $v$,
    position $j$, and specified prefix, every inherited entering actor
    ($x \ne v$) with any eligible offer in position $j$ for $v$ (over time,
    including unchosen options) has $(v, x, c, j)$ registered strictly
    before that proposal, except in at most $2 B_* + 1$ colors $c$. The
    same $2 B_* + 1$ bound holds for inherited entering roles at
    position-$j$ input slots, registered before the slot word is drawn.
  \item \emph{(Guard graph $\mathcal{A}_j$ and final-ball disclosures.)}
    Along any path, every member has at most $\exp(O(H))$ incident
    immediate candidate occurrences (including unselected ones),
    $\mathcal{A}_j$ has log closed degree $O(H)$, and every edge of
    $\mathcal{A}_j$ has permanent stable rank lag $O(H)$ (imposing
    permanent bidirectional links of allowance $\Theta(H)$ on entry and
    candidate edges adds negligible rank-volume cost via
    Lemma~\ref{lem:adv-clock}(4c)). Moreover, at any position-$j$ proposal
    with tested endpoint $x$ ($r_x \ge s_j$) and fixed $C > 0$, the
    currently known ball of radius $C J^3 (R + 2)$ around $x$ in
    $\mathcal{A}_j$ (with all internal candidate occurrences) equals its
    final state on \emph{every} continuation. Consequently:
    \begin{enumerate}
      \item For any certified member $v$ of $x$ in position $j$ and any
        pre-position stable block $A_j(v)$ of immediate contacts of
        diameter $O((1+h)^3)$ with $h = O(J)$, all vertices and internal
        candidate records of $A_j(v)$ are known before the proposal.
      \item For any fixed $C_0 \ge 1$ and $0 \le h = O(J)$, the closed ball
        $C_{x,j,h}$ of radius $C_0 (1+h)^3$ around $x$ in $\mathcal{A}_j$
        is a clique in $\mathcal{A}_j^{\lceil 2 C_0 (1+h)^3 \rceil}$ (log
        closed degree $O((1+h)^3 H)$), and the radius-$R$ ball-disclosure
        guard of Lemmas~\ref{lem:adv-local-posterior}
        and~\ref{lem:adv-two-scale} holds at this observation on every
        continuation.
    \end{enumerate}
  \item \emph{(Timely-slot test and $o(q)$-bit integer exclusion.)} Fix
    selected disjoint groups of size at most $\lceil X^3 \rceil$ of good
    members (each on its own prefix) and selected immediate joining
    contacts (at most one per merger per group, degree at most $2$ per
    member per color across all positions, polynomial-in-$X$ total group
    mass), with spatial stable partitions from
    Lemma~\ref{lem:tight-stable-blocks} (never rebuilt). Write $A_k^+(v)$
    for $v$'s block after position $k$ ($A_0^+(v) = \{v\}$),
    $A_j(v) := A_{j-1}^+(v)$, and
    $h_k(v) := \lfloor \log_2 d(A_k^+(v)) \rfloor$ ($O(J)$ distinct values;
    $h_0(v) = \lfloor \log_2 d(v) \rfloor$). For each nonfinal active
    position $k$, set $y_k := b_k + \lfloor \nu m g \rfloor$. For an actual
    position-$j$ input slot $\sigma$ for $v$ with pre-word recorded rank
    $r_v(\sigma)$, put
    \[
      \ell(\sigma, v)
      := \max\bigl(\{0\} \cup \{k < j : y_k \le r_v(\sigma)\}\bigr),
    \]
    and call the input \emph{timely} if
    \begin{equation}\label{eq:twp-timely}
      h_{\ell(\sigma, v)}(v) = h_{j-1}(v).
    \end{equation}
    Note~\eqref{eq:twp-timely} is testable even on unchosen options from
    observed slot ranks plus an $O(J^2)$-bit terminal decoration recording
    $h_0(v)$ and all changes of $h_k(v)$. Then:
    \begin{enumerate}
      \item Across each group, at most $O(J B_*)$ selected immediate
        joining edges per member have an untimely endpoint.
      \item For fixed sufficiently large $C_3$, assign each position-$j$
        input slot (sequentially within any batch) the least positive
        integer not already assigned at position $j$ to any \emph{other}
        actor within weighted distance $C_3 J^3 (D_* + J)$ in the current
        physical-and-virtual graph. This integer fits in
        $O(J^3 D_* + J^4) = o(q)$ bits, and for every position $j$ and
        prior block $A$, any two timely position-$j$ inputs of members in
        $A$ (possibly the same member or different colors, including
        unchosen options) at \emph{distinct} actors receive distinct
        position-$j$ integers.
    \end{enumerate}
  \item \emph{(Delayed contacts.)} Fix $\delta \in (0, 1)$, and choose
    $C_3$ in part~(3b) sufficiently large given $\delta$. On any selected
    group $U$ of at most $\lceil X^3 \rceil$ good members (up to its own
    completed prefix; omitting a final uncompleted hit at unit cost), take
    any selection of joining edges from actual mergers (at most one per
    merger, degree at most $2$ per member per color across all positions,
    using only incidences obeying Hypothesis~4), and let $M_d$ count its
    delayed contacts. For $v \in U$ and position $j$, let $D_v(j)$ bound
    the distinct colors in which $v$ had an inherited position-$j$ input
    participating in position $j$ (or in the relevant contacts). Then each
    $v \in U$ has a set $I_v$ of $O_{\xi'}(1)$ positions such that
    \begin{equation}\label{eq:twp-delayed}
      M_d
      \le \delta M_d
          + O_{\delta, \xi'}\bigl((1 + h_1 J B_* + b_0) |U|\bigr)
          + 2 \sum_{v \in U} \sum_{j \in I_v} D_v(j).
    \end{equation}
    Contacts with \emph{both} ends continuously hidden from their slots
    through the pre-draw state need no charge in the last sum. The
    constants in~\eqref{eq:twp-delayed} do not depend on price or menu
    multipliers, and the bound sums over pairwise disjoint groups on their
    respective prefixes (giving middle term $o(a T) |U|$ when
    $h_1 J B_* + b_0 = o(a T)$).
  \item \emph{(Uncertified-input variant and earlier-child edges.)} Call a
    personal position-$j$ input self-certified, and an inherited input
    $(v, x, c, j)$ ($x \ne v$) \emph{certified} if $(v, x, c, j)$ was
    registered before its fresh word. Under the same hypotheses (in
    particular, whole active epochs with $m = q$, $W = q g$, checkpoint
    $z_j = s_j - W / 4$ up to rounding, no internal election, and $B$
    bounding epoch transfers), \eqref{eq:twp-delayed} holds verbatim (same
    $o(q)$-bit integer rule, large $C_3$) when $M_d$ counts selected
    joining contacts with an \emph{uncertified} input. For the remaining
    contacts (both inputs certified), replacing recent-pair records by all
    pairs of certified inputs within physical distance $O(B G)$ of each
    merging endpoint (via permanent certificate lists) preserves the
    $\exp(O(H))$ incidence bound, permanent $O(H)$ rank lag, and part~(2)'s
    final-ball disclosures.

    Moreover, if an active epoch of width $W = q g$ splits into $B$
    children of width $W / B$ with consecutive active children separated by
    a full inactive child (separate streams per parity) and directed codes
    fix opposite roles inside each child so every step from an entering
    actor $y \ne x$ to a current issuer $x$ lies in a \emph{strictly
    earlier} active child, adding those prior-child physical edges to
    $\mathcal{A}_j$ preserves log degree $O(H)$, permanent rank lag $O(H)$,
    and final-ball disclosures with gap $W / B$ whenever
    $J^3 (R + 2) H = o(W / B)$ (or $J^3 B (R + 2) H = o(W / B)$ for graph
    powers spanning $B$ physical steps plus $O(J^3)$-step block paths).
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part~(1).}
For $j = 1$ there are no inherited entering actors; assume $j \ge 2$ and
fix a good member $v$ on the prefix. By~\eqref{eq:twp-disc-params},
$C_2' H = o(m g) < \nu m g$ for large $X$.

If $v$ never reaches its checkpoint $(v, j)$ on the prefix, any prior
eligible offer or input slot for $v$ in position $j$ had holder rank
$\ge s_j$ pre-draw; by monotonicity, at the final completed state of the
prefix $v$'s holder in that color still has rank $\ge s_j$, whereas $v$
(already admitted) has $r_v < z_j \le s_j - \nu m g < s_j - C_2' H$, so $v$
is invisible there. Hypothesis~4 bounds this by at most $B_*$ colors.

Suppose now $v$ reaches its checkpoint at completed update $U_*$. Exclude
the at most $B_*$ colors where $v$ is invisible at the completed state
just before $U_*$ (if already admitted then), the at most $B_*$ colors
where $v$ is invisible at $U_*$, and the at most one color of any new
physical merger during $U_*$---at most $2 B_* + 1$ colors total. Fix any
remaining color $c$ in which $v$ has an inherited eligible offer or input
slot in position $j$. No such offer or slot occurred strictly before $U_*$
or on a proposal inside $U_*$, else just before $U_*$ the holder would have
rank $\ge s_j$ while $r_v < z_j \le s_j - \nu m g$, contradicting
visibility of $v$ in $c$ before $U_*$. In particular, $v$ was already
admitted before $U_*$ (otherwise, without a new merger in $c$ during $U_*$,
$v$'s part at $U_*$ is $\{v\}$, leaving no inherited actor). Letting $x$ be
$v$'s holder in color $c$ at $U_*$, visibility gives
\[
  r_x \ge r_v - C_2' H \ge z_j - C_2' H
  > \max\bigl\{b_{j-1},\; \text{last preceding election level}\bigr\}.
\]
Thus $x$ is above every earlier active position and incoming election level
for position $j$, and $v$'s part has not yet acted in position $j$. Its
entering position-$j$ actor is therefore $x$ (so $x \ne v$), and its input
slot and all eligible offers occur after registration at $U_*$
(registrations precede fresh words within a settlement). Writing
$r^{\mathrm{pre}}$ for ranks at the completed state just before $U_*$, we
have $r_v^{\mathrm{pre}} < z_j$. If $x$ already held $v$ before $U_*$,
visibility gives $r_x^{\mathrm{pre}} \le r_v^{\mathrm{pre}} + C_2' H < z_j + C_2' H$.
Otherwise, with no merger in $c$ during $U_*$, the last holder change in
$U_*$ was an election installing $x$ as the first eligible crosser (an
earlier crossing in that part would already have settled the election and
frozen lower actions before $U_*$), so $r_x^{\mathrm{pre}}$ lay below that
election level, which is at most $z_j - \nu m g < z_j$
by~\eqref{eq:twp-disc-gap}. Hence $(v, x, c, j)$ is registered at $U_*$
(even when a combined pressure update crosses multiple thresholds).

\paragraph{Part~(2).}
At any merger, every recent member of an old part was visible at a holder
within weighted physical distance $O(B G)$ of the merging actor (all
intervening transfers stayed in this position). By Hypotheses~4--5 and
$B G + J = O(H)$, that ball holds $\exp(O(B G + J))$ vertices, each with
visible list size $\exp(O(H))$, listing at most $\exp(O(H))$ recent members
per side. Any merger listing a fixed member $v$ has its endpoint within
physical distance $O(B G)$ of one of $v$'s $X^{O(1)}$ historical holders;
each such endpoint joins $\exp(O(G))$ physical mergers, each adding
$\exp(O(H))$ opposite partners, giving $\exp(O(H))$ incident immediate
candidate occurrences at $v$ overall. Each member $v$ receives $X^{O(1)}$
entry certificates, and each holder $x$ pairs only with names in its
permanent visible lists ($\exp(O(H))$ total), so $\mathcal{A}_j$ has log
closed degree $O(H)$.

Entry edges have permanent stable rank lag $O(H)$ by Hypothesis~4;
immediate candidate edges connect two recent members through visibility
lags $O(H)$, within-position physical paths of lag $O(B G)$, and the
joining edge of lag $O(G)$, giving permanent stable rank lag
$O(H + B G) = O(H)$ (equivalently, permanent bidirectional links of
allowance $\Theta(H)$ incur negligible rank-volume cost by
Lemma~\ref{lem:adv-clock}(4c), as each vertex has $\exp(O(H))$ such edges).

Take a position-$j$ proposal with tested endpoint $x$ ($r_x \ge s_j$) and
fixed $C > 0$; assume $j \ge 2$ ($\mathcal{A}_1$ has no edges between
distinct vertices). Every currently known walk of length at most
$C J^3 (R + 2)$ from $x$ in $\mathcal{A}_j$ stays at rank at least
\[
  s_j - O\bigl(J^3 (R + 2) H\bigr)
  > \max\{z_j + C_2' H,\; b_{j-1} + C_1 J\}
\]
by~\eqref{eq:twp-disc-gap}--\eqref{eq:twp-disc-params} (since
$z_j \le s_j - \nu m g$, $b_{j-1} \le s_j - 2 \nu m g$, and
$C_1 J = O(H)$). If some new edge or edge occurrence of $\mathcal{A}_j$
appeared within distance $C J^3 (R + 2)$ of $x$ on a continuation, the
nearer endpoint $u$ of the first such edge along a shortest walk from $x$
would already lie within distance $C J^3 (R + 2)$ in current
$\mathcal{A}_j$, keeping
$r_u > \max\{z_j + C_2' H,\; b_{j-1} + C_1 J\}$ by monotonicity. Yet a
later position-$j$ entry certificate requires preceding-state ranks
$\le z_j + C_2' H$, and a later immediate candidate of position $k < j$
requires pre-draw ranks $\le b_{j-1} + C_1 J$ (Hypothesis~2, as holders sit
below $b_k \le b_{j-1}$), a contradiction. Thus the radius-$C J^3 (R + 2)$
ball around $x$ in $\mathcal{A}_j$ (and all internal candidate occurrences)
is already final. Claim~(2a) follows because $xv \in \mathcal{A}_j$ and
$G_{j-1}[A_j(v)] \subseteq \mathcal{A}_j$ has diameter
$O((1+h)^3) = O(J^3)$. For~(2b), set $d_h := \lceil 2 C_0 (1+h)^3 \rceil$
and $G_{j,h} := \mathcal{A}_j^{d_h}$. Then $C_{x,j,h}$ is a clique in
$G_{j,h}$, which has log closed degree $O(d_h H) = O((1+h)^3 H)$, and every
vertex within $G_{j,h}$-distance $R + 1$ of $C_{x,j,h}$ lies within
$\mathcal{A}_j$-distance $C_0 (1+h)^3 + (R + 1) d_h \le C J^3 (R + 2)$ of
$x$ (for large fixed $C$). Disclosing each ball $B_{3^r}(i)$ of $G_{j,h}$
the first time it lies inside such a finalized region satisfies the
predictable once-only guard of Lemma~\ref{lem:adv-local-posterior} on every
continuation.

\paragraph{Part~(3).}
For~(3a), suppose a selected immediate joining edge in position $j$ has an
untimely endpoint $v$ at input slot $\sigma$, so $h_\ell(v) < h_{j-1}(v)$
for $\ell := \ell(\sigma, v)$. Let $k \in (\ell, j - 1]$ be least with
$h_k(v) > h_{k-1}(v)$ ($O(J)$ such jump indices per $v$); by definition of
$\ell$, $r_v(\sigma) < y_k$. Let $S_{v,k}$ be the last completed state
before $v$ first reaches rank $y_k$ (or the group's final completed state).
Then $S_{v,k}$ is at or after $\sigma$'s pre-word settled state (even if a
jump across $y_k$ occurs in the same cleanup). At $\sigma$, $v$'s holder
has rank $\ge s_j \ge s_{k+1} \ge y_k + \nu m g$ by~\eqref{eq:twp-disc-gap}
and keeps it at $S_{v,k}$, while $r_v < y_k$; since $C_2' H < \nu m g$, $v$
is invisible in that color at $S_{v,k}$. By Hypothesis~4, at most $B_*$
colors are charged to $(v, k)$ across all $j > k$, and degree $\le 2$ per
color gives at most $2 B_*$ edges per $(v, k)$, hence $O(J B_*)$ per member.

For~(3b), by Hypothesis~5 the weighted ball of radius $C_3 J^3 (D_* + J)$
has $\exp(O(J^3 (D_* + J)))$ actors (each with one position-$j$ integer),
so the least unused positive integer uses $O(J^3 D_* + J^4) = o(q)$ bits
by~\eqref{eq:twp-disc-params} (since $J^4 = o(\sqrt{X / J})$). At any
position-$j$ input slot $\sigma$ for $v$ with $\ell := \ell(\sigma, v)$,
every edge of $G_\ell[A_\ell^+(v)]$ is already present before $\sigma$:
vacuously if $\ell = 0$ ($A_0^+(v) = \{v\}$), and for $\ell \ge 1$ because
$r_v(\sigma) \ge y_\ell$, $G_\ell[A_\ell^+(v)]$ has diameter $O(J^3)$
(Lemma~\ref{lem:tight-stable-blocks}(2)), and present immediate edges have
permanent lag $O(H)$, so at a first missing edge along a shortest path from
$v$ the nearer endpoint would have rank
$\ge y_\ell - O(J^3 H) > b_\ell + C_1 J$ (by~\eqref{eq:twp-disc-params}),
contradicting the pre-draw rank bound for positions $\le \ell$; remaining
internal edges follow identically. Each present contact expands to a
physical-and-virtual path of weight at most $2 D_* + G = O(D_* + J)$
(Hypothesis~5, since $G \le D_*$ whenever a physical step occurs). Given
two timely position-$j$ inputs $(\sigma_1, v_1)$ and $(\sigma_2, v_2)$ with
$v_1, v_2 \in A \in \mathcal{P}_{j-1}$ at distinct actors $x_1 \ne x_2$,
put $h := \lfloor \log_2 d(A) \rfloor$ and $\ell_i := \ell(\sigma_i, v_i)$.
By~\eqref{eq:twp-timely}, $A_{\ell_1}^+(v_1), A_{\ell_2}^+(v_2) \subseteq A$
each have mass $\ge 2^h > d(A) / 2$ and hence intersect. At the later of
$\sigma_1, \sigma_2$ (in sequential slot order), both subblock edge sets
and the two $\le D_*$-weight membership paths to $x_1, x_2$ are present,
giving a walk of weight $O(J^3 (D_* + J)) \le C_3 J^3 (D_* + J)$ (for large
fixed $C_3$) and forbidding equal position-$j$ integers.

\paragraph{Part~(4).}
Orient each delayed contact $e$ as $w \to v$, where $w$ is continuously
invisible from its own position input slot through the pre-draw settled
state of the hit (breaking ties arbitrarily); both slots precede the hit.
\emph{Reveal} $e$ at the first completed state at or after the merger where
$w$ is visible in the hitting color (possibly the merger update itself).
Unrevealed edges have $w$ invisible at $U$'s final completed state, giving
at most $2 B_* |U|$ edges (by degree $\le 2$ per color). Every edge has,
from incorporation of its merger (even while unrevealed), a
physical-and-virtual path of weight at most $2 D_* + G = O(D_* + J)$.

Run a reverse-time split on the revealed edges of $U$ with masses
$\tilde{d}(u) := 1 + \degop_{\mathrm{rev}}(u)$ (so
$\tilde{d}(U) \le |U| + 4 P |U| = X^{O(1)}$, in fact $\le X^5$ for $P \le X$).
Deleting one revelation batch at a time in reverse chronological order,
split any block $C = A \sqcup B$ whenever
$e(A, B) < \min\{\tilde{d}(A), \tilde{d}(B)\} / (C_4 J)$ until stable.
Charging $\tilde{d}(u) / (C_4 J)$ to each $u$ on the smaller side charges
each $u$ at most $O(J)$ times (block mass halves from $X^{O(1)}$ down to
$\ge 1$), discarding $O((|U| + M_d) / C_4) \le \delta M_d + O_\delta(|U|)$
edges for $C_4 = \Theta(1 / \delta)$ sufficiently large. In any stable
block $C$, balls of mass $\le \tilde{d}(C) / 2$ grow by a factor
$\ge 1 + 1 / (C_4 J)$ per step, so $\mathrm{diam}(C) \le C_5 J^2$ for a
fixed $C_5 = O(C_4)$. Fix $C_3$ in part~(3b) large enough after $C_5$
(hence depending on $\delta$).

For a retained edge $e = (w \to v)$, let $A_e$ be $w$'s stable block at
$w$'s own input slot (from preceding completed revelations) and $C_e$ the
stable block containing $w, v$ at $e$'s revelation. If
$\tilde{d}(C_e) \ge (1 + 1 / h_1) \tilde{d}(A_e)$, pick the unique integer
$r \ge 1$ with
$(1 + 1 / h_1)^{r-1} \le \tilde{d}(A_e) < (1 + 1 / h_1)^r \le \tilde{d}(C_e)$.
At the completed state just before $w$'s block mass first reaches
$(1 + 1 / h_1)^r$ (strictly after $w$'s slot and at or before $e$'s
revelation; using the pre-draw state if revelation coincides with the hit),
$w$ is invisible in the hitting color. There are
$O(\log \tilde{d}(U) / \log(1 + 1 / h_1)) = O(h_1 J)$ such $r$ per vertex,
charging at most $O(h_1 J B_*) |U|$ edges to pairs $(w, r)$.

Remaining edges obey $\tilde{d}(C_e) < (1 + 1 / h_1) \tilde{d}(A_e)$, so
$\tilde{d}(C_e \setminus A_e) < \tilde{d}(C_e) / (1 + h_1)$. Fix $v \in U$
and group its remaining incoming edges $e = (w \to v)$ into the
$O_{\xi'}(1)$ intervals $\tilde{d}(C_e) \in [b, \sqrt{h_1}\, b)$ with
$b = h_1^{k/2}$ ($k \ge 0$, using $\tilde{d}(U) \le X^{O(1)}$ and
$\sqrt{h_1} = X^{\xi'/2}$). Fix one interval. All $C_e$ contain $v$ and
hence form a chain; whenever $C_e \subseteq C_f$,
\[
  \tilde{d}(C_f \setminus A_f)
  < \frac{\tilde{d}(C_f)}{1 + h_1}
  < \frac{b}{\sqrt{h_1}}
  < \frac{b}{1 + 1 / h_1}
  < \tilde{d}(A_e)
\]
for large $X$, so $A_e \cap A_f \ne \emptyset$. By laminarity, all $A_e$ in
this interval also form a chain.

Let $\tau_0$ be the earliest \emph{actual hit} in this interval, say
$e_0 = (w_0 \to v)$. For every $e = (w \to v)$ in the interval, both
participating input slots must precede $\tau_0$: otherwise, at the later
slot $\sigma_{\mathrm{lat}}$ of a violating $e$ (after $\tau_0$), $A_e$ and
$A_{e_0}$ are nested and already present, so their union is a stable block
connecting $w$ to $w_0$ in $\le C_5 J^2$ revealed edges; concatenating with
$e_0$'s actual hit path from $w_0$ to $v$ (present at $\tau_0$, even if
$e_0$ is unrevealed) and the two $\le D_*$-weight paths to the distinct
original input actors $x_w \ne x_v$ gives a walk of weight
$O(C_5 J^2 (D_* + J)) \le C_3 J^3 (D_* + J)$, contradicting equal position
integers on $e$ (Hypothesis~1).

At the completed state just before $\tau_0$, every edge $e$ in the interval
has its $v$-slot drawn and its merger pending. At most $2 B_*$ edges have
$v$ invisible in the hitting color there (covering all edges whose $v$-end
was also continuously invisible from slot to pre-draw state). On every
remaining $e$ (in some position $j$), $v$ is visible just before $\tau_0$,
so $r_v$ lies within $C_2' H$ of its holder $y$ with $r_y \in [s_j, b_j)$,
giving $r_v \in [s_j - C_2' H, b_j + C_2' H)$. Since distinct active
positions are separated by $\ge 2 \nu m g > 2 C_2' H$
by~\eqref{eq:twp-disc-gap}, only $O(1)$ (indeed at most one) positions $j$
qualify; add them to $I_v$ ($|I_v| = O_{\xi'}(1)$ overall). If $v$'s
position-$j$ input for $e$ is inherited, charge $e$ to that color
($\le 2 D_v(j)$ edges per $(v, j)$). If it is personal, $v$ has a single
position-$j$ integer matched by all opposite entering actors $x_w$ of such
edges in this interval and position. Two distinct opposite actors
$x_1 \ne x_2$ (on $e_1, e_2$) are impossible: at the later of their source
slots, $A_{e_1}$ and $A_{e_2}$ are nested and present, linking $x_1$ to
$x_2$ by weight $\le C_3 J^3 (D_* + J)$ via the $\le C_5 J^2$-step block
path. Thus at most one opposite actor occurs, giving $\le 2 b_0$ edges by
Hypothesis~1. Summing over intervals and $v \in U$
proves~\eqref{eq:twp-delayed}.

\paragraph{Part~(5).}
For the uncertified-input variant, part~(1) bounds uncertified inherited
input colors at $(v, j)$ by $2 B_* + 1$. Declare each participating
uncertified input $(v, c, j)$ \emph{hidden} from its slot until the first
settled state where both $r_v \ge y_j := b_j + \lfloor \nu m g \rfloor$
(using a formal threshold past the last position) and $v$ is genuinely
visible in $c$ (or until $U$'s prefix ends). At every settled state, $v$
has $O(B_* + 1)$ distinct hidden colors across all positions:
\begin{itemize}
  \item if $r_v < z_j$, $v$'s holder already reached
    $s_j \ge z_j + \nu m g$, so $v$ is genuinely invisible in $c$
    ($\le B_*$ colors);
  \item if $z_j \le r_v < y_j$, at most one position $j$ qualifies (as
    $y_j \le b_j + \nu m g \le z_{j+1}$ by~\eqref{eq:twp-disc-gap}), giving
    $\le 2 B_* + 1$ colors by part~(1);
  \item if $r_v \ge y_j$, staying hidden implies $v$ is genuinely invisible
    in $c$ ($\le B_*$ colors).
\end{itemize}
At every position-$j$ hit, $v$'s pre-draw holder lies below $b_j$, so
$r_v < b_j + C_1 J < y_j$ by Hypothesis~2; hence $(v, c, j)$ remains hidden
through the pre-draw state of every hit in position $j$ (even if genuinely
visible earlier). Running the proof of part~(4)---orienting from an
uncertified input and revealing when its hidden period ends---yields the
same bound~\eqref{eq:twp-delayed}: reverse splitting, $(1 + 1 / h_1)$
growth, and unrevealed-end charges use only continuous hiding up to
revelation, $O(B_* + 1)$ simultaneously hidden colors, and degree $\le 2$
per color; just before $\tau_0$, charge hidden (and any genuinely
invisible) opposite inputs at cost $O(B_* + 1)$, leaving only certified
opposite inputs with $r_v$ within $O(H + B G) = O(H)$ of a holder in
$[s_j, b_j)$, again restricting to $O(1)$ positions $j$.

For contacts with both inputs certified, indexing all certified-input pairs
via permanent certificate lists within physical distance $O(B G)$ of each
merging endpoint preserves log incidence $O(H)$, permanent rank lag $O(H)$,
and pre-draw member ranks $\le b_j + C_1 J$, so replacing recent-pair
records by these in $\mathcal{A}_j$ preserves part~(2).

In the child-subdivision setting, every step from an entering actor
$y \ne x$ to a current issuer $x$ in active child $i$ lies in a strictly
earlier active child (a receipt in child $i$ bars $x$ from issuing under
the directed code), leaving a full inactive child of width $W / B$ before
$x$'s rank. Adding these prior-child physical edges to $\mathcal{A}_j$
preserves log degree and permanent rank lag $O(H + G) = O(H)$. Walks of
length $C J^3 (R + 2)$ (resp.\ $C J^3 B (R + 2)$ when spanning $B$ physical
steps) shift ranks by $o(W / B)$, so part~(2)'s first-missing-edge argument
applies verbatim with gap $W / B$. (A member reaching a \emph{receiver} on
an earlier spoke of the same child lacks this gap; it obtains the guarantee
at its earlier issuer's own issue.)
\end{proof}

\begin{remark}[Order of use and illustrative scales]\label{rem:twp-disc-order}
Links, visible lists, and permanent entry certificates are updated and
settled before fresh words (recording preceding ranks at each checkpoint
even during multi-level cleanups), queries inspect only the then-certified
neighborhood, and new candidate edges are inserted after the observation so
they charge only strictly later draws; the integer rule of
Theorem~\ref{thm:tight-wide-disclosures}(3b) requires no knowledge of any
selected group, edge, or rank cut. As a parameter check, for
$T = X^{0.012 + o(1)}$, $T^2 \le m \le q$, $B \le X^{0.00013}$,
$G \le 2 X^{0.000001}$, and $O(T)$ epochs of $q$ cells ($O(T q / m)$
positions, one election each), we have
$D_* = O((B G + g) T q / m) \le q X^{-0.011869 + o(1)}$, so both
$R = \lfloor X^{0.005} \rfloor$ and $R = \lfloor X^{\sigma / 4} \rfloor$
(for $X^\sigma \le m$) satisfy~\eqref{eq:twp-disc-params}. In the
child-subdivision clause of part~(5), $R = \lfloor X^{0.3} \rfloor$,
$B \le T^{0.05}$, and $\tau < 0.01$ satisfy $J^3 B (R + 2) H = o(W / B)$.
\end{remark}

\subsection{First issues by inherited actors in wide positions}\label{subsec:twp-issues}

We now bound large conditional probabilities at either proposal endpoint
and total first issues by inherited entering actors in wide positions,
paying only for members of spatial stable blocks whose mass at least
doubles.

\paragraph{Abstract wide-position setting.}
Fix one stream, stage, and parity (with $X, J, q, g$ as at the start of the
section), and set $T = X^{\tau + o(1)}$, $H = g T$, and
$L = \lceil C_L a T \rceil$ for a fixed constant $C_L \ge 1$. Index the
stream's active positions by $j$ in increasing nominal-rank order, each
spanning $m$ cells of $g$ ranks. Fix constants $\epsilon, \sigma \in (0, 1/2)$,
let $\eta > 0$ be the absolute constant of Lemma~\ref{lem:adv-two-scale}
($3^{4 + 2\eta} = 81.5$), and assume
\begin{equation}\label{eq:twp-iss-params}
  X^\sigma \le m \le q X^{-\epsilon}, \qquad
  T^2 \le m, \qquad
  0 < \tau < \min\{\sigma / 2,\; \sigma \eta / 8\}.
\end{equation}
Fix $\delta_a \in [0, 1/4)$ with
$2 \le a \le \max\{J^{10000},\, X^{\delta_a}\}$ ($\delta_a = \delta_1 = 10^{-300}$
covers $a \le X^{\delta_1}$ whenever $\delta_1 < \epsilon$; $\delta_a = 0$
covers $a \le J^{10000}$ for any $\epsilon \in (0, 1/2)$). Fix $\xi > 0$
with $5\xi < \epsilon$ (and $5\xi + \delta_a < \epsilon$ for part~(3)), set
$M := X^\xi$, and for a fixed $C_1 \ge 1$ put
\begin{equation}\label{eq:twp-K-def}
  K := C_1\bigl(1 + H / \log M\bigr) = \Theta_{C_1, \xi}(T).
\end{equation}

Each position has a single vote on entering parts before use and no further
internal election; at a physical merger only the receiver continues. Each
offered color carries its current pre-answer roles: an entering-part actor
may receive repeatedly before its first issue, and issuing removes its role
in that color for this position. In a finite stopped trial (possibly with
posterior-triggered signals as in Lemma~\ref{lem:tight-post-prom}), assume:
\begin{enumerate}
  \item \emph{(Proposals and inherited offers.)} There are $P \le X$ colors
    ($P \le X^{O(1)}$ suffices) and polynomially many positions in $X$.
    Each tested proposal has $N \ge p_* \gtrsim a q$ choices (fixed lower
    bound $p_*$), and each physical actor makes at most $64 a m$ proposals
    as issuer per position. For each member $v$ and position $j$, at most
    $O(L)$ distinct pairs $(x, c)$ have $x \ne v$ as an entering actor for
    $v$ in color $c$ on any eligible offer through position $j$ while good
    (including unsuccessful offers; a smaller online role subset is
    permitted).
  \item \emph{(Selected groups and bilateral candidate records.)} Each
    terminal history selects pairwise disjoint groups of at most
    $\lceil X^3 \rceil$ good members (each on its own ending prefix), with
    union $S$ and $s := |S|$. Each group carries an undirected multigraph
    batched by position $j$, of $X^{O(1)}$ terminal degree (e.g.\ $\le 2 P$)
    and total edge count $M_1$ across groups. Each edge occurrence is an
    earlier candidate record indexed at both endpoints upon activation
    (before retrospective selection, which may depend on the full terminal
    history), with at most $\exp(O(H))$ incident occurrences per name along
    any path (including unused ones). Apply
    Lemma~\ref{lem:tight-stable-blocks} (with $K$ in~\eqref{eq:twp-K-def}
    and fixed $C_2 \ge 1$) per group in reverse position order, obtaining
    blocks $A_j(v)$ and $A_j^+(v)$.
  \item \emph{(Guard graph $\mathcal{A}_j$.)} Each position $j$ has a
    growing undirected guard graph $\mathcal{A}_j$ on names with log closed
    degree $O(H)$ (each vertex in its own closed neighborhood). For every
    scored position-$j$ occurrence with client $v$ and tested endpoint $x$,
    $\operatorname{dist}_{\mathcal{A}_j}(x, v) \le C_x$ (a fixed constant),
    and all edges of $G_{j-1}[A_j(v)]$ lie in $\mathcal{A}_j$ with
    candidate records activated \emph{strictly before} the scoring answer
    (distant earlier positions need not be globally finished).
  \item \emph{(Local power-graph disclosures.)} For each integer $h \ge 0$
    with $h = O(J)$ (covering all $\lfloor \log_2 d(A_j(v)) \rfloor$), let
    $C_{x,j,h}$ be the currently known closed ball of radius
    $C_0 (1+h)^3$ around physical endpoint $x$ in $\mathcal{A}_j$, where
    $C_0 := 2 C_2 + C_x$. On every tested position-$j$ proposal and either
    endpoint $x$, $C_{x,j,h}$ is a clique in
    $\mathcal{A}_j^{\lceil 2 C_0 (1+h)^3 \rceil}$, and the radius-$R$
    ball-disclosure guard of Lemmas~\ref{lem:adv-local-posterior}
    and~\ref{lem:adv-two-scale} with $R := \lfloor X^{\sigma / 4} \rfloor$
    holds in this power graph on every continuation. (For instance,
    Theorem~\ref{thm:tight-wide-disclosures}(2) gives this when earlier
    edges are installed below $s_j - \Omega(m g)$ with permanent lag
    $O(H)$, since $J^3 (R + 2) H = o(m g)$ by~\eqref{eq:twp-iss-params}.)
\end{enumerate}

At a proposal, let $q$, $q_v$, and $q_E$ denote the conditional next-answer
laws given the pre-answer history alone, additionally given $v \in S$, and
additionally given an event $E$, respectively.

\begin{theorem}[Large conditional probabilities and first issues in wide positions]\label{thm:tight-wide-issues}
Under Conditions~1--4 and~\eqref{eq:twp-iss-params}--\eqref{eq:twp-K-def},
there is a joint law on all tested proposals---constructed via
Lemma~\ref{lem:tight-simul-reweight}(2) jointly with any posterior-triggered
signals, obeying $q(c) \le 2 / N$ on every $N$-choice proposal, and
tolerating any fixed number of extra row families by scaling nonordinary
weights by a fixed constant---such that for large $X$ and any retrospective
selection of occurrences on actual proposals (at most one per group per
proposal; multiple groups may score together):
\begin{enumerate}
  \item \emph{(Large conditional probabilities at either endpoint.)}
    If each selected position-$j$ occurrence specifies a client $v \in S$
    obeying
    \begin{equation}\label{eq:twp-double}
      d\bigl(A_j^+(v)\bigr) \ge 2\, d\bigl(A_j(v)\bigr)
    \end{equation}
    and either physical endpoint $x$ (issuer or receiver; not necessarily an
    issue of the original actor) satisfying Conditions~3--4, then for the
    realized answer $c$,
    \begin{equation}\label{eq:twp-issues-bound}
      \Exp\bigl[\#\{\text{selected occurrences with } q_v(c) > M^3 / p_*\}\bigr]
      \le O_\xi(T)\,\Exp[s] + O(1 / C_1)\,\Exp[M_1 + s],
    \end{equation}
    without bounding receipts or earlier issues. For any fixed $\theta > 0$,
    replacing $M^3 / p_*$ by $M^\theta / p_*$ gives
    $O_{\xi, \theta}(T)\,\Exp[s] + O_\theta(1 / C_1)\,\Exp[M_1 + s]$ with
    the same stable partition and $K$.
  \item \emph{(Extra terminal decorations.)} If each selected occurrence
    also carries a terminal event $D_v \subseteq \{v \in S\}$ from a fixed
    family $\mathcal{D}_v$ satisfying
    \begin{equation}\label{eq:twp-dec-ent}
      \sum_v \sum_{D \in \mathcal{D}_v}
        \Prb(D) \log\frac{\Prb(v \in S)}{\Prb(D)}
      \le J^{O(1)}\,\Exp[s]
    \end{equation}
    (implied if $\log |\mathcal{D}_v| \le J^{O(1)}$ and $\le J^{O(1)}$
    events of $\mathcal{D}_v$ hold at $v$ on any path), then the expected
    count of selected occurrences with $q_{D_v}(c) > M^4 / p_*$ also
    obeys~\eqref{eq:twp-issues-bound}.
  \item \emph{(First issues by inherited actors.)} Assume further that
    $5\xi + \delta_a < \epsilon$ (so $a M^4 J m / q = o(1)$). If each
    selected position-$j$ occurrence is a \emph{first issue}---specifying
    $v \in S$ obeying~\eqref{eq:twp-double}, an actual color $c$, and the
    issuing actor $x \ne v$ obeying Conditions~1, 3, and~4, where $v$ lay
    in $x$'s entering part for position $j$ and $x$ has made no earlier
    position-$j$ issue in color $c$ (need not yield a selected edge)---then
    the expected total count of selected first issues is at most
    $O_\xi(T)\,\Exp[s] + O(1 / C_1)\,\Exp[M_1 + s]$.
\end{enumerate}
The implied constants in $O(1 / C_1)$ are independent of $C_1$ (once
candidate log-count, guard, and $C_2$ constants are fixed independently of
$C_1$), and $C_L$ enters only in $o(T)$ terms for large $X$.
\end{theorem}

\begin{proof}
\textbf{One representative per growing block.}
On each terminal history, for every group, position $j$, and block
$A \in \mathcal{P}_{j-1}$ with $2^h \le d(A) < 2^{h+1}$ and
$d(A_j^+(v)) \ge 2\, d(A)$ ($v \in A$), place one deterministically chosen
member $z \in A$ (say its least name) into the terminal set $W_{j,h}$ (even
if $A$ never scores). Since groups have size $\le \lceil X^3 \rceil$ and
degree $X^{O(1)}$, $1 \le d(A) \le X^{O(1)}$, so only $O(J)$ integer scales
$h \ge 0$ occur. For fixed $h$, the marked blocks contributing to
$\bigcup_j W_{j,h}$ are pairwise disjoint across all groups and positions:
distinct groups are disjoint, and within one group laminarity implies that
after $A$ (of mass $\ge 2^h$) doubles at $j$, any later block meeting $A$
has mass $\ge 2^{h+1}$. Since each marked block has mass $\ge 2^h$,
\begin{equation}\label{eq:twp-Wjh-sum}
  \sum_j |W_{j,h}| \le 2^{-h}\bigl(s + 2 M_1 / K\bigr).
\end{equation}

\paragraph{Choice of the joint law.}
At each tested position-$j$ proposal, apply
Lemma~\ref{lem:tight-simul-reweight}(2) (jointly with any posterior signals)
with: the all-ones row at weight $\delta_{\mathrm{ord}} := 1/2$, and for
each of the two physical endpoints $x$ and each attainable scale
$h = 0, \dots, O(J)$, the leaf-measurable row $|W_{j,h} \cap C_{x,j,h}|$
at weight $\delta_h := 1 / (16(1+h)^2)$ ($C_{x,j,h}$ is pre-answer
measurable). Total row weight is at most
$\frac{1}{2} + 2 \sum_{h=0}^\infty \frac{1}{16(1+h)^2} = \frac{1}{2} + \frac{\pi^2}{48} < 1$
(divide nonordinary weights by $r_0 \ge 1$ if sharing with $r_0 - 1$ extra row
families). For any reached position-$j$ proposal, endpoint $x$, and scale
$h$, write $e := \{z \in W_{j,h}\}$ and $q_C$ for the answer law tilted by
$|W_{j,h} \cap C_{x,j,h}|$ (when its mean is positive). Since $N \ge p_*$,
\eqref{eq:twp-simul-tree} yields
\begin{equation}\label{eq:twp-qC-q}
  q_C(c) \le \frac{16(1+h)^2}{p_*},
  \qquad
  q(c) \le \frac{2}{N}
  \qquad \text{for all } c \in \mathcal{C}.
\end{equation}

\paragraph{Two-scale local information bound.}
Fix $(j, h)$ with $\Exp[|W_{j,h}|] > 0$ and one endpoint orientation
(issuer or receiver). Define
$\widetilde{\Prb}(\omega, z) := \Prb(\omega)\,\ind_{\{z \in W_{j,h}(\omega)\}} / \Exp[|W_{j,h}|]$
on leaf--name pairs $(\omega, z)$. At any pre-answer history
$\mathcal{F}_{t-1}$ reached under $\widetilde{\Prb}$, the marginal is
$\Prb(\mathcal{F}_{t-1}) \Exp[|W_{j,h}| \mid \mathcal{F}_{t-1}] / \Exp[|W_{j,h}|]$,
$\widetilde{\Prb}(Z = z \mid \mathcal{F}_{t-1}) = \Prb(e \mid \mathcal{F}_{t-1}) / \Exp[|W_{j,h}| \mid \mathcal{F}_{t-1}]$,
and the next-answer laws given $Z = z$ and given $Z \in C_{x,j,h}$ (when
positive) are $q_e$ and $q_C$. Apply Lemma~\ref{lem:adv-two-scale}(2) under
$\widetilde{\Prb}$ with $C_t := C_{x,j,h}$ on tested position-$j$ proposals
(fixed orientation) and $C_t := \emptyset$ elsewhere (including signal
choices). By Conditions~3--4, $\mathcal{A}_j^{\lceil 2 C_0 (1+h)^3 \rceil}$
has log closed degree at most $B_h := C_3 (1+h)^3 H$ (fixed $C_3$
independent of $C_1$). Fix $k > \max\{2, 4 / \sigma\}$. With
$R = \lfloor X^{\sigma / 4} \rfloor$, $h = O(J)$, $H = g X^{\tau + o(1)}$,
and $\tau < \sigma \eta / 8$ by~\eqref{eq:twp-iss-params}, we have
$B_h / R^{\eta / 2} = O(g J^3 X^{\tau - \sigma \eta / 8 + o(1)}) = o(1)$
and $X / R^k = O(X^{1 - k \sigma / 4}) = o(1)$, so
$B_h + B_h^2 / R^{\eta / 2} + X / R^k = O(B_h)$ uniformly over $h = O(J)$.
Since $\Exp_{c \sim q_e}[\phi(q_e(c) / q_C(c))] \le \mathrm{KL}(q_e \| q_C)$
whenever $\operatorname{supp}(q_e) \subseteq \operatorname{supp}(q_C)$,
multiplying~\eqref{eq:adv-two-scale-2} by $\Exp[|W_{j,h}|]$ gives
\begin{equation}\label{eq:twp-local-phi}
  \Exp\Biggl[\sum_{\text{proposals in } j}
    \sum_{z \in W_{j,h} \cap C_{x,j,h}}
      \phi\!\left(\frac{q_e(c)}{q_C(c)}\right)\Biggr]
  \le O(B_h)\,\Exp\bigl[|W_{j,h}|\bigr].
\end{equation}

Recall also the posterior-telescoping bound (Lemma~\ref{lem:adv-edge-info}
and~\eqref{eq:tp-mem-kl}): for any leaf-measurable event
$E \subseteq \{u \in S\}$ (omitting zero-mass events), Bayes' rule gives
$\Exp[\phi(q_E(c_t) / q_u(c_t)) \mid E, \mathcal{F}_{t-1}] \le \mathrm{KL}(q_E \| q_u) = \Exp[\log(p_E^+ / p_u^+) - \log(p_E / p_u) \mid E, \mathcal{F}_{t-1}]$,
telescoping to $0$ at the leaves to yield
\begin{equation}\label{eq:twp-sub-kl}
  \Exp\Biggl[\ind_E \sum_t \phi\!\left(\frac{q_E(c_t)}{q_u(c_t)}\right)\Biggr]
  \le \Prb(E) \log\frac{\Prb(u \in S)}{\Prb(E)}.
\end{equation}

\paragraph{Part~(1).}
Take a selected occurrence on a positive-probability path at a position-$j$
proposal with client $v \in S$ obeying~\eqref{eq:twp-double}, endpoint $x$,
realized answer $c$, and $q_v(c) > M^3 / p_*$. Let
$h := \lfloor \log_2 d(A_j(v)) \rfloor$, let $z \in A_j(v) \cap W_{j,h}$ be
$A_j(v)$'s representative, and set $e := \{z \in W_{j,h}\} \subseteq \{z \in S\}$.
By Condition~3 and Lemma~\ref{lem:tight-stable-blocks}(2),
$\operatorname{dist}_{\mathcal{A}_j}(x, z) \le C_x + 2 C_2 (1+h)^3 \le C_0 (1+h)^3$
along already-recorded edges, so $z \in C_{x,j,h}$. All
$q_e(c), q_C(c), q_u(c)$ ($u \in A_j(v)$) are strictly positive. Consider
three cases:
\begin{itemize}
  \item \emph{Case 1: $q_e(c) > M / p_*$.} For large $X$,
    $16 r_0 (1+h)^2 \le \sqrt{M}$ (with $r_0 \ge 1$ as above),
    so~\eqref{eq:twp-qC-q} gives $q_e(c) / q_C(c) > \sqrt{M}$ and
    $\phi(\sqrt{M}) \ge \frac{1}{8}\log M$. By disjoint groups and at most
    one score per group per proposal, each realized
    $z \in W_{j,h} \cap C_{x,j,h}$ is charged at most once per proposal.
    Summing~\eqref{eq:twp-local-phi} over both orientations and all $(j, h)$
    via~\eqref{eq:twp-Wjh-sum}--\eqref{eq:twp-K-def} bounds Case~1 by
    \[
      O\Biggl(\sum_{h \ge 0} \frac{(1+h)^3 H}{\log M}\, 2^{-h}\Biggr)
        \Exp\bigl[s + 2 M_1 / K\bigr]
      = O_\xi(T)\,\Exp[s] + O(1 / C_1)\,\Exp[M_1],
    \]
    with the $O(1 / C_1)$ constant independent of $C_1$.

  \item \emph{Case 2: $q_e(c) \le M / p_*$ and $q_z(c) > M^2 / p_*$.} Then
    $\phi(q_e(c) / q_z(c)) \ge \phi(1 / M) = \Omega(M)$ (at most once per
    $(z, j, h)$ per proposal). Let $N_0 = X^{O(1)}$ bound the number of
    tags $(j, h)$. Using $u \log(w / u) \le u \log N_0 + w / (\mathrm{e} N_0)$
    (from~\eqref{eq:adv-tlog} with $\alpha = \log(\mathrm{e} N_0)$), summing
    \eqref{eq:twp-sub-kl} over all $(z, j, h)$ via~\eqref{eq:twp-Wjh-sum}
    gives total expected $\phi$-charge at most
    $(\log N_0) \sum_{j, h} \Exp[|W_{j,h}|] + \mathrm{e}^{-1}\Exp[s] = O(J)\,\Exp[s + 2 M_1 / K]$.
    Dividing by $\phi(1 / M) = \Omega(M)$ gives $o(1)\,\Exp[s + M_1 / K]$.

  \item \emph{Case 3: $q_z(c) \le M^2 / p_*$.} For $f_t(u) := \log q_u(c)$,
    $f_t(v) - f_t(z) > \log M$. Applying Lemmas~\ref{lem:tight-stable-blocks}(1)
    and~\ref{lem:adv-oscillation} to $G_{j-1}[A_j(v)]$ at scale $K$, the
    edge energy $E := E_{G_{j-1}[A_j(v)]}(f_t)$ obeys
    $\log M < 26(E / K + \sqrt{E / K})$, forcing $E \ge \frac{1}{52} K \log M$
    for large $X$ (once $\log M > 52$). By Condition~3, every edge of
    $G_{j-1}[A_j(v)]$ is already active before proposal $t$ in the growing
    multigraph $G^{\mathrm{act}}$ of all selected group edges (regardless
    of spatial rank order). By~\eqref{eq:adv-edge-energy},
    $G_{j-1}[A_j(v)]$ contributes at least
    $\frac{1}{6} E \ge \frac{1}{312} K \log M$ to the step-$t$ edge
    $\phi$-sum of Lemma~\ref{lem:adv-edge-info}, on edge sets disjoint
    across groups (at most one score per group per step). Lemma~\ref{lem:adv-edge-info}
    with $W = S$, $w_u \equiv 1$, and
    $\log L_{\max} = \alpha = C_{\mathrm{cand}} H$ (Condition~2) bounds the
    total expected edge $\phi$-sum by
    $2 C_{\mathrm{cand}} H\,\Exp[M_1] + \Exp[s] = O(H)\,\Exp[M_1 + s]$.
    Dividing by $\frac{1}{312} K \log M$ yields $O(1 / C_1)\,\Exp[M_1 + s]$,
    with constant depending only on $C_{\mathrm{cand}}$.
\end{itemize}
This proves~\eqref{eq:twp-issues-bound}. For general fixed $\theta > 0$ and
threshold $M^\theta / p_*$, use cutoffs $M^{\theta / 3} / p_*$ and
$M^{2\theta / 3} / p_*$ (with $16 r_0 (1+h)^2 \le M^{\theta / 6}$ for large
$X$), losing only a $\theta$-dependent factor in $\log M$.

\paragraph{Part~(2).}
Applying $u \log(w / u) \le u \log |\mathcal{D}_v| + w / (\mathrm{e} |\mathcal{D}_v|)$
confirms that $\log |\mathcal{D}_v| \le J^{O(1)}$ and
$\sum_{D \in \mathcal{D}_v} \ind_D \le J^{O(1)} \ind_{\{v \in S\}}$
imply~\eqref{eq:twp-dec-ent}. Given a selected occurrence with
$q_{D_v}(c) > M^4 / p_*$, either $q_v(c) > M^3 / p_*$ (counted by part~(1))
or $q_{D_v}(c) / q_v(c) > M$, costing $\phi(M) \ge \frac{1}{4}\log M$ on
$D_v$ (at most once per $(v, D_v)$ per proposal).
Applying~\eqref{eq:twp-sub-kl} to $E = D_v$, summing over $(v, D_v)$, and
dividing~\eqref{eq:twp-dec-ent} by $\frac{1}{4}\log M$ yields at most
$J^{O(1)} \Exp[s] = o(T)\,\Exp[s]$.

\paragraph{Part~(3).}
Put $D_{v,j} := \{v \in S,\; d(A_j^+(v)) \ge 2 d(A_j(v))\}$. There are
$X^{O(1)}$ positions $j$, and at most $O(J)$ hold at $v$ on any path
(Lemma~\ref{lem:tight-stable-blocks}(4)), so~\eqref{eq:twp-dec-ent} holds
and part~(2) bounds selected first issues with $q_{D_{v,j}}(c) > M^4 / p_*$
by $O_\xi(T)\,\Exp[s] + O(1 / C_1)\,\Exp[M_1 + s]$.

For the rest, at each tested position-$j$ proposal $t$ with issuer $x$, let
$n_{v,j}(t)$ be the $\mathcal{F}_{t-1}$-measurable count of distinct
offered colors $c$ where $x \ne v$ is $v$'s entering actor and still holds
that role in position $j$. Given $(\mathcal{F}_{t-1}, D_{v,j})$, a selected
first issue for $(v, j)$ on an answer with $q_{D_{v,j}}(c) \le M^4 / p_*$
occurs with probability at most $(M^4 / p_*)\, n_{v,j}(t)$; weighting by
$\Prb(D_{v,j} \mid \mathcal{F}_{t-1})$ and summing gives expected count at
most $(M^4 / p_*)\,\Exp[\sum_{v,j} \ind_{D_{v,j}} \sum_t n_{v,j}(t)]$. On
any path with $D_{v,j}$ holding, Condition~1 allows $O(L)$ distinct pairs
$(x, c)$ with $x \ne v$ acting as entering actor for $v$ on eligible offers
through position $j$ while good (receipts keep the entering actor, and
issuing permanently ends the role for position $j$), and each $x$ issues at
most $64 a m$ times in position $j$, so $\sum_t n_{v,j}(t) = O(L a m)$.
Summing over $O(J)$ marked positions per $v \in S$ yields
\[
  O\biggl(\frac{M^4}{p_*}\, J L a m\biggr) \Exp[s]
  = O\biggl(C_L\, a M^4 J \frac{m}{q}\biggr) T\,\Exp[s]
  = o(T)\,\Exp[s],
\]
using $p_* \gtrsim a q$, $m / q \le X^{-\epsilon}$, $M = X^\xi$, and
$4\xi + \delta_a < \epsilon$. Thus $C_L$ appears only in this $o(T)\,\Exp[s]$
term.
\end{proof}

\begin{remark}[One-score verification and losing-tree use]\label{rem:twp-issues-filter}
Contracting entering parts in a position $j$ and color $c$, an ending tree
meeting $\ell$ selected entering parts contributes $(\ell - 1)_+$, and even
after receipts an issuer $x$'s original entering part is unique (earlier
received parts had their own initiating issues), so picking one qualifying
client $v$ per group and deleting issuing entering parts once satisfies the
one-score-per-group rule (stationary receivers are handled by
Theorem~\ref{thm:tight-wide-receivers}).
Theorem~\ref{thm:tight-wide-issues} also acts as a deterministic
losing-tree filter: on a finite losing tree with one violating group per
leaf where each surviving proposal keeps at least half its initial width,
apply Lemma~\ref{lem:tight-simul-reweight} on surviving proposals
(replacing $p_*$ by $p_* / 2$) and fix one losing branch at unrelated choices; a strict pathwise
violation of~\eqref{eq:twp-issues-bound} with larger constants on every leaf
contradicts the expectation bound. Note~\eqref{eq:twp-issues-bound} carries
no additive $n$ term, and any signal smoothing parameter $\delta_e$ stays
separate.
\end{remark}

\subsection{Stationary receivers in wide positions}\label{subsec:twp-receivers}

We next bound contacts where a member of a growing spatial block sits at a
stationary receiving actor (unmoved inside the position before the hit),
even when its partner lies in a much larger, unmarked block. The proof
pairs \emph{two} reverse-cut decompositions of the same contacts without
assuming they coincide: the spatial decomposition of
Lemma~\ref{lem:tight-stable-blocks} (position order) chooses where to
measure conditional probabilities, while the chronological decomposition of
Lemma~\ref{lem:tight-stat-budget}(2)--(3) (observation order, decorated
with short spatial block identifiers) supplies testable component events.

Retain the wide-position setting of Subsection~\ref{subsec:twp-issues}
(Conditions~1--4 and~\eqref{eq:twp-iss-params}--\eqref{eq:twp-K-def}) on a
fixed universe $\mathcal{U}$ of $M_{\mathrm{st}} \le n$ potential admission
ordinals (unused ordinals isolated), with $P = O(a q) \le X$ (as
$\delta_a < 1/4$) and $N \ge p_* \gtrsim a q$. Fix $C_B \ge 1$, take
$B \le C_B X^{\tau / 20}$, and choose $\xi > 0$ obeying
\begin{equation}\label{eq:twp-rec-xi}
  0 < 5\xi + \delta_a < \min\{\epsilon,\; \tau / 2\}
\end{equation}
(covering $a \le X^{\delta_1}$ with $\delta_1 = 10^{-300}$ when
$\delta_1 < \min\{\epsilon, \tau / 2\}$, and $a \le J^{10000}$ when
$5\xi < \min\{\epsilon, \tau / 2\}$). Assume each entering actor has an
actual position-$j$ input slot, every physical merger in a color requires
equal position labels, each entering part has at most one acting actor
(even when some members lag), the receiver remains representative after a
merger, no internal vote creates a role, and each member has $O(L)$
possible colors with a \emph{remote} entering actor per position (across
all eligible offers on either side). For the $M_1$ selected contacts (at
most one per group per draw), assume further:
\begin{enumerate}
  \item \emph{(Bilateral hit lists.)} After incorporating each actual hit,
    an $\mathcal{F}_t$-measurable list of possible selected pairs
    (members, color, and date) is revealed before the next scored
    observation, with $\exp(O(H))$ incident pairs per name along the full
    history (including unselected ones).
  \item \emph{(Physical holder limit and partition excess.)} In one color,
    at most $B + 1$ successive physical holders act for an entering part
    through a position. On any actor subset, total excess of the induced
    physical partitions in one position (across all colors) is $O(a B)$ per
    actor (so any two actors share a component in $O(a B)$ colors).
  \item \emph{(Label exclusion within prior spatial blocks.)} Build the
    spatial stable blocks of Lemma~\ref{lem:tight-stable-blocks} on these
    $M_1$ contacts (scale $K$, fixed $C_2 \ge 1$). At every eligible offer
    between two entering parts, their entering actors share the same
    position label. Within any single prior block $A_j \in \mathcal{P}_{j-1}$,
    timely input slots~\eqref{eq:twp-timely} at \emph{distinct} actors carry
    distinct position labels, even across colors and unchosen options.
\end{enumerate}

Mark $(v, j)$ whenever $d(A_j^+(v)) \ge 2 d(A_j(v))$ ($O(J)$ marks per
$v \in S$). Call $A \in \mathcal{P}_{j-1}$ \emph{dominant} in its
post-position block $A^+ \in \mathcal{P}_j$ if $d(A) > \frac{1}{2} d(A^+)$;
$A^+$ contains at most one dominant prior block, and every member of a
nondominant prior block (including ties $d(A) = \frac{1}{2} d(A^+)$) is
marked at $j$.

\begin{theorem}[Stationary receivers and total selected contacts in wide positions]\label{thm:tight-wide-receivers}
Equip the trial with the single reweighted law of
Theorem~\ref{thm:tight-wide-issues} (both endpoints, $q(c) \le 2 / N$,
$q_C(c) \le 16(1+h)^2 / p_*$). Under Conditions~1--3
and~\eqref{eq:twp-rec-xi}, for sufficiently large $X$:
\begin{enumerate}
  \item \emph{(Stationary-receiver hits.)} Call a selected position-$j$
    contact (proposal from $y$ to $x$ in color $c$) a \emph{stationary hit}
    if it is not spatially separated at $j$, both entering input slots are
    timely, it has a distinguished marked member $v$ whose remote entering
    actor $x \ne v$ is still the acting receiver at the hit (no position-$j$
    issue in color $c$ through the hit), and Conditions~3--4 of
    Subsection~\ref{subsec:twp-issues} hold for $v$ at $x$. Then for every
    fixed $\delta \in (0, 1)$,
    \begin{equation}\label{eq:twp-stat-bound}
      \Exp\bigl[\#\{\text{stationary hits}\}\bigr]
      \le \delta\,\Exp[M_1]
          + O_{\delta, \xi}(K + T)\,\Exp[s]
          + O(1 / C_1)\,\Exp[M_1 + s],
    \end{equation}
    with the $O(1 / C_1)$ constant independent of $C_1$ and all leading
    constants independent of $C_L$ for large $X$.
  \item \emph{(Total selected path-concatenation contacts.)} Suppose the
    $M_1$ contacts are a subset of the chronological path-concatenation
    edges per color on each group's selected incidences (contracting
    entering parts gives a forest of joining degree $\le 2$ per entering
    part per position), at most $O(J (B_* + 1)) s$ contacts have an
    untimely end, and at most $b_*$ relevant colors per marked $(v, j)$
    lack the required guard. Fixing $\delta$ small and then $C_1$ large
    (with $C_2 \ge 8 / \delta$ in Lemma~\ref{lem:tight-stable-blocks}(3),
    both chosen before $C_L$), if $J (b_* + B_*) = O(a T)$ (e.g.\ $o(T)$),
    then
    \begin{equation}\label{eq:twp-M1-total}
      \Exp[M_1] \le O_\xi(a T)\,\Exp[s],
    \end{equation}
    with implied constant independent of $C_L$ for large $X$; without
    assuming $J (b_* + B_*) = O(a T)$, the bound is
    $O_\xi\bigl(a T + J (b_* + B_*)\bigr)\,\Exp[s]$.
  \item \emph{(Full-radius verification of Condition~3.)} In the setting of
    Subsection~\ref{subsec:twp-disclosures}, suppose the stage has $O(T)$
    physical epochs of $q$ cells, each with $O(1 + q / m)$ stream positions,
    at most $B$ physical copies per position, and $G = J^{O(1)}$. Setting
    $D_* := C T (1 + q / m) (B G + J)$ (fixed $C$, allowing one virtual
    step per position) gives $J^3 D_* = o(q)$ (via
    $B \le C_B X^{\tau / 20}$, $m \ge T^2$, and $\tau < \sigma / 2 < 1/4$).
    Hence the $o(q)$-bit integer rule of
    Theorem~\ref{thm:tight-wide-disclosures}(3b) (applied sequentially at
    weighted distance $C_3 J^3 (D_* + J)$ before fresh words) enforces
    Condition~3 on all qualifying timely slots, even when $D_* > m g$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Short block identifiers and $O(J^2)$-bit decorations.}
In each selected group $G_\gamma$, assign distinct initial integers in
$\{1, \dots, |G_\gamma|\}$ ($\le \lceil X^3 \rceil$) to its members. At
each spatial union of Lemma~\ref{lem:tight-stable-blocks}, keep the
identifier of one heaviest prior block (deterministic tie-breaking) and
retire the rest. Whenever $v$'s identifier changes at $j$, its prior block
had mass at most half the new block's mass, so $(v, j)$ is marked; thus
$v$'s identifier changes $O(J)$ times.

Attach to each $v \in S$ the leaf-measurable decoration recording: (i)~its
initial identifier and all positions and new values of identifier changes;
(ii)~its marked positions $j$, paired with the identifier of the unique
dominant prior block of $A_j^+(v)$ (or a sentinel if none); and (iii)~its
initial mass index $h_0(v) = \lfloor \log_2 d(v) \rfloor$ and all positions
and new values where $h_k(v)$ changes. Each item has $O(J)$ entries of
$O(J)$ bits (identifiers/positions are $X^{O(1)}$, mass indices $O(J)$),
totaling $B_{\mathrm{dec}} = O(J^2)$ bits per name. Identifiers may be
reused across groups; inside any single chronological component event of
one group they determine all spatial block identities, marks, dominant
blocks, and dyadic mass indices (used solely in conditional events, never
online).

\paragraph{Part~(1).}
Run Lemma~\ref{lem:adv-reverse-cut} at scale $K$ in observation order per
group and form the decorated rooted components $\widehat{A}$ (root
$r(\widehat{A})$, $B_{\mathrm{dec}} = O(J^2)$) of
Lemma~\ref{lem:tight-stat-budget}(2)--(3). Since~\eqref{eq:adv-sparse-cut}
is independent of $\varepsilon$, \eqref{eq:adv-unretained} ($\varepsilon = \delta$)
bounds chronologically unretained contacts by $\delta M_1 + O_\delta(K s)$;
discard these and the at most $s$ retained edges merging distinct
chronological components (Lemma~\ref{lem:adv-reverse-cut}(4)). Since
$H_{\mathrm{cand}} = O(H)$ (Condition~1) and $B_{\mathrm{dec}} = O(J^2) = O(H)$,
Lemma~\ref{lem:tight-stat-budget}(3b) gives (writing $A$ for $\widehat{A}$
and $q_A$ for the conditional next-answer law given
$A \in \widehat{\mathcal{R}}_{t-1}$)
\begin{equation}\label{eq:twp-stat-kl}
  \begin{aligned}
    \Exp\Biggl[\sum_t \sum_{e = uv \in E(\mathcal{G}_{t-1})}
      \biggl(\phi\!\left(\frac{q_{E_e}(c_t)}{q_u(c_t)}\right)
        + \phi\!\left(\frac{q_{E_e}(c_t)}{q_v(c_t)}\right)\biggr)\Biggr]
    &\le O(H)\,\Exp[M_1 + s], \\
    \Exp\Biggl[\sum_t \sum_{A \in \widehat{\mathcal{R}}_{t-1}}
      \phi\!\left(\frac{q_A(c_t)}{q_{r(A)}(c_t)}\right)\Biggr]
    &\le O(H)\,\Exp[s].
  \end{aligned}
\end{equation}

Every remaining stationary hit (proposal $t$ from $y$ to $x$ in position
$j$, answer $c$, marked member $v$, partner $w$) has $v, w$ in the same
realized component $A \in \widehat{\mathcal{R}}_{t-1}$ just before $t$,
inside one chronological reverse-cut block of $v$'s group
(Lemma~\ref{lem:tight-stat-budget}(3a)). Put $z := r(A)$.

First bound stationary hits with $q_A(c) > M^5 / p_*$:
\begin{itemize}
  \item If $q_v(c) > M^3 / p_*$, Theorem~\ref{thm:tight-wide-issues}(1) at
    the stationary receiver $x$ bounds the expected count by
    $O_\xi(T)\,\Exp[s] + O(1 / C_1)\,\Exp[M_1 + s]$.
  \item If $q_v(c) \le M^3 / p_*$ and $q_z(c) \le M^4 / p_*$, then
    $q_A(c) / q_z(c) > M$, costing $\phi(M) \ge \frac{1}{4}\log M$ in the
    second bound of~\eqref{eq:twp-stat-kl} (at most once per realized $A$ per
    draw), giving $O(H / \log M)\,\Exp[s] = O_\xi(T)\,\Exp[s]$.
  \item If $q_v(c) \le M^3 / p_*$ and $q_z(c) > M^4 / p_*$, then
    $\log q_z(c) - \log q_v(c) > \log M$ inside the chronological block
    containing $A$ (all $q_u(c) > 0$ on a positive-probability path). As in
    Case~3 of Theorem~\ref{thm:tight-wide-issues}(1),
    Lemma~\ref{lem:adv-oscillation} and~\eqref{eq:adv-edge-energy} charge
    $\ge \frac{1}{312} K \log M$ to that group's prior edges in the first
    bound of~\eqref{eq:twp-stat-kl} (disjoint across groups, at most once per group
    per draw), yielding $O(1 / C_1)\,\Exp[M_1 + s]$ with constant
    independent of $C_1$.
\end{itemize}

Next bound stationary hits with $q_A(c) \le M^5 / p_*$. At each tested
position-$j$ proposal $t$ from $y$ to $x$ and candidate component event $A$
($p_A > 0$), let $\mathcal{L}_A(t)$ list the offered colors $c$ such that:
\begin{itemize}
  \item some $v \in V_A$ marked at $j$ has $x \ne v$ as its remote entering
    actor in color $c$ in position $j$, with $x$ still acting receiver;
  \item some $w \in V_A \setminus \{v\}$ lies in $y$'s pre-draw issuing
    part in color $c$ and is either marked at $j$, or has prior spatial
    block identifier at $j$ (in $A_{j-1}^+$) matching the non-sentinel
    dominant prior block identifier recorded at $v$'s position-$j$ mark;
  \item both entering input slots (of $v$ at $x$ and of $w$'s entering
    actor) satisfy~\eqref{eq:twp-timely}.
\end{itemize}
These tests depend only on $A$ and $\mathcal{F}_{t-1}$ (not on whether $c$
is chosen or succeeds). Every remaining stationary hit passes all three: as
it is not spatially separated at $j$, $v$ and $w$ share $A_j^+(v)$, so an
unmarked $w$ must lie in $A_j^+(v)$'s unique dominant prior block, whose
identifier matches $v$'s mark (same group). Setting
$n_A(t) := |\mathcal{L}_A(t)|$, conditioning on $\mathcal{F}_{t-1}$ and
$\{A \in \widehat{\mathcal{R}}_{t-1}\}$, weighting by $p_A$, and summing
bounds the expected count by
$(M^5 / p_*)\,\Exp\bigl[\sum_t \sum_{A \in \widehat{\mathcal{R}}_{t-1}} n_A(t)\bigr]$.

On a realized path, pick one witness pair $(v, w)$ per listed triple
$(t, A, c)$ with $A \in \widehat{\mathcal{R}}_{t-1}$ and
$c \in \mathcal{L}_A(t)$:
\begin{itemize}
  \item \emph{Both $v, w$ marked at $j$.} Orient the realized physical
    prefix offline with outdegree $\le a$, and charge $(t, A, c)$ on copy
    $yx$ to the witness $u \in \{v, w\}$ on its tail endpoint. There are
    $s$ choices of $u$, $O(J)$ marked positions $j$, $\le P$ colors $c$,
    $\le B + 1$ successive physical holders of $u$'s entering part
    (Condition~2), and $\le a$ outgoing physical copies per holder;
    $(u, t, c)$ fixes the unique $A \in \widehat{\mathcal{R}}_{t-1}$
    containing $u$. Total: $O\bigl(a J P (B + 1)\bigr) s$ triples.

  \item \emph{Witness $w$ unmarked at $j$.} Fixing $v \in S$, marked
    position $j$, and remote color $c$ fixes $v$'s stationary receiver $x$,
    $x$'s position-$j$ label, and the dominant prior block identifier at
    $v$'s mark. Across all such proposals $t$, every witness $w$ lies in
    $v$'s group and shares that identifier, hence sits in the same block of
    $\mathcal{P}_{j-1}$, with a timely entering actor matching $x$'s
    position-$j$ label. By Condition~3, at most one entering actor $z_0$
    qualifies, representing a unique entering part in color $c$ held by at
    most $B + 1$ successive issuers $y$ (Condition~2). Arboricity $\le a$
    allows $\le a$ parallel copies from each $y$ to $x$, and $(v, t)$ fixes
    $A \in \widehat{\mathcal{R}}_{t-1}$. With $O(J)$ marks per $v$ and
    $O(L)$ remote colors per $(v, j)$, this gives at most
    $O\bigl(a J L (B + 1)\bigr) s$ triples.
\end{itemize}
Multiplying by $M^5 / p_*$ yields expected contribution at most
\[
  O\biggl(\frac{M^5}{p_*}\, a J (P + L) (B + 1)\biggr) \Exp[s]
  = O\biggl(M^5 a J (B + 1)\biggl(1 + \frac{C_L T}{q}\biggr)\biggr) \Exp[s]
  = o(T)\,\Exp[s],
\]
using $p_* \gtrsim a q$, $P = O(a q)$, $L = \lceil C_L a T \rceil$,
$T / q = o(1)$, $B \le C_B X^{\tau / 20}$, and
$5\xi + \delta_a + \tau / 20 < 11\tau / 20 < \tau$ by~\eqref{eq:twp-rec-xi}.
Combining all cases yields~\eqref{eq:twp-stat-bound}.

\paragraph{Part~(2).}
Retain the original spatial blocks, masses, and marks throughout (never
rebuilt). By chronological path concatenation per color, contracting
entering parts yields a forest of joining degree $\le 2$ per entering part
in each position $j$ (no earlier use is added after the triggering actor's
slot).

Discard the $\le \delta M_1 + O_\delta(K s)$ spatially separated edges
(Lemma~\ref{lem:tight-stable-blocks}(3)--(4), $C_2 \ge 8 / \delta$) and the
$\le O(J (B_* + 1)) s$ untimely contacts. Every remaining position-$j$
contact $e$ joins two disjoint actual parts, hence two distinct entering
actors with timely slots and
matching position-$j$ labels inside one post-position block $A_j^+$. By
Condition~3, its endpoints lie in distinct blocks of $\mathcal{P}_{j-1}$,
so at least one lies in a nondominant block and is marked at $j$:
\begin{itemize}
  \item \emph{Some marked end has a remote input.} Pick such an end $v$
    (remote entering actor $x \ne v$, color $c$). Unprotected triples
    $(v, j, c)$ ($\le b_*$ colors per marked $(v, j)$) contribute
    $O(J b_*) s$ contacts by degree $\le 2$ per color. Otherwise, if $x$
    made a first position-$j$ issue in color $c$ (carrying $v$) at or
    before the hit (including when $v$ is on the issuing side or was
    already transferred earlier by $x$), charge $e$ to that unique first
    issuing draw. Picking one such $v$ per group per draw (as $x$'s
    original entering part is unique) and multiplying by $2$ (joining
    degree $\le 2$), Theorem~\ref{thm:tight-wide-issues}(3) bounds the
    expected count by $O_\xi(T)\,\Exp[s] + O(1 / C_1)\,\Exp[M_1 + s]$. If
    $x$ never issued in color $c$ in position $j$ through the hit, $x$ is
    still the acting receiver and $e$ is a stationary hit counted by
    part~(1).
  \item \emph{Both ends are marked personal inputs.} Letting
    $U_j \subseteq S$ be the marked personal actors at $j$, contacts inside
    $U_j$ form a forest per color inside physical components of position
    $j$, bounded by total physical partition excess $O(a B |U_j|)$
    (Condition~2). Summing over $j$ gives $O(a B J) s = o(a T) s$ (as
    $B \le C_B X^{\tau / 20}$).
  \item \emph{One marked personal end $v$ opposite an unmarked end $w$.}
    Here $w$ lies in the unique dominant prior block of $A_j^+(v)$, and
    $v$'s position-$j$ label is fixed. By Condition~3, at most one timely
    entering actor $z_0$ from that dominant block matches $v$'s label
    across all colors and hits for $(v, j)$. By Condition~2, $\{v, z_0\}$
    share a physical component in $O(a B)$ colors of position $j$, giving
    $O(a B)$ contacts per marked personal $(v, j)$ and $O(a B J) s = o(a T) s$
    total.
\end{itemize}
Summing in expectation yields
\[
  \Exp[M_1]
  \le \bigl(2\delta + O(1 / C_1)\bigr)\,\Exp[M_1]
      + O_{\delta, C_1, \xi}(a T)\,\Exp[s]
      + O\bigl(J (b_* + B_*)\bigr)\,\Exp[s]
\]
(using $K = O_{C_1, \xi}(T)$ and absorbing $O(J) s$). Fix $\delta := 1 / 8$,
then fix $C_1$ large (independently of $C_L$) so
$2\delta + O(1 / C_1) \le 1 / 2$. Since $\Exp[M_1] < \infty$ (finite trial),
rearranging gives~\eqref{eq:twp-M1-total} (plus $O(J (b_* + B_*))\,\Exp[s]$
if not $O(a T)$). Delayed or unindexed contacts are handled separately by
Theorem~\ref{thm:tight-wide-disclosures}(4).

\paragraph{Part~(3).}
Across $O(T)$ epochs of $q$ cells, each having $O(1 + q / m)$ positions
with $\le B$ physical edges of weight $\le G$ plus one virtual edge of
weight $g \le J$, every input-membership path has weight at most
$D_* = C T (1 + q / m)(B G + J)$. Since $m \ge T^2$ (so
$T / q \le q^{-1/2} = X^{-1/4 + o(1)}$), $B \le C_B X^{\tau / 20}$,
$G = J^{O(1)}$, and $\tau < \sigma / 2 < 1 / 4$,
\[
  \frac{J^3 D_*}{q}
  = O\biggl(J^{O(1)} \biggl(\frac{T}{q} + \frac{1}{T}\biggr) X^{\tau / 20}\biggr)
  = O\bigl(J^{O(1)} X^{-\tau / 2 + o(1)}\bigr)
  = o(1)
\]
(as $X^{\tau / 20} / T = X^{-19\tau / 20 + o(1)}$).
Theorem~\ref{thm:tight-wide-disclosures}(3b) therefore applies, giving
$O(J^3 D_* + J^4) = o(q)$-bit integers and enforcing Condition~3 (for two
timely slots in one prior block, their subblocks $A_\ell^+$ both exceed
half the block mass and intersect, so their present paths meet at the later
slot even when $D_* > m g$).
\end{proof}

\subsection{Root block labels and changing actor lists}\label{subsec:twp-root-labels}

When a marked spatial block is queried across a whole active epoch (a
\emph{root position} split into $B$ children), a proposal endpoint may hold
members from many entering parts acquired in earlier children. We therefore
promote the \emph{entire} marked block to a terminal label $\ell = (z, A)$
with dynamically growing neighborhoods $N_\ell$, while keeping $z$ in a
coarser query $U$ charged via Lemma~\ref{lem:adv-two-scale}(1). We first
record a stopping-time ratio comparison (Lemma~\ref{lem:tight-stopping-comp})
and a chronological spatial-block realization with a rootless entropy
potential (Lemmas~\ref{lem:tight-rootless-pot}--\ref{lem:tight-root-forest}),
then prove Theorem~\ref{thm:tight-root-labels}.

\begin{lemma}[Stopping-time ratio comparison and integrated tail]\label{lem:tight-stopping-comp}
Let $(\Omega, (\mathcal{F}_t)_{t=0}^{t_{\max}}, \Prb)$ be a finite filtered
probability space, and let $Z, Y \ge 0$ be $\mathcal{F}_{t_{\max}}$-measurable
with $p_t := \Exp[Z \mid \mathcal{F}_t]$ and
$\mu_t := \Exp[Y \mid \mathcal{F}_t]$ ($0 \le t \le t_{\max}$). For every
$u \in \R$,
\begin{equation}\label{eq:twp-stop-comp}
  \Exp\bigl[Z\,\ind_{\{\exists t \in \{0, \dots, t_{\max}\} :\, \mu_t > \mathrm{e}^u p_t\}}\bigr]
  \le \mathrm{e}^{-u}\,\Exp[Y].
\end{equation}
Consequently, for every $\alpha \in \R$, with $(x)_+ := \max\{x, 0\}$,
\begin{equation}\label{eq:twp-stop-tail}
  \Exp\Biggl[Z \max_{\substack{0 \le t \le t_{\max} \\ p_t > 0}}
    \biggl(\log\frac{\mu_t}{p_t} - \alpha\biggr)_{\!+}\Biggr]
  \le \mathrm{e}^{-\alpha}\,\Exp[Y],
\end{equation}
taking $\log 0 := -\infty$ and $\max \emptyset := 0$ (note $Z = 0$ a.s.\ on
$\{p_t = 0\}$ for each $t$).
\end{lemma}

\begin{proof}
Set $\tau := \min\{t \in \{0, \dots, t_{\max}\} : \mu_t > \mathrm{e}^u p_t\}$
($\min \emptyset := t_{\max} + 1$) and $E := \{\tau \le t_{\max}\}$. Since
$\{\tau = t\} \in \mathcal{F}_t$ and $p_t < \mathrm{e}^{-u} \mu_t$ on
$\{\tau = t\}$, the tower property and $Y \ge 0$ give
\[
  \Exp[Z\,\ind_E]
  = \sum_{t=0}^{t_{\max}} \Exp\bigl[p_t\,\ind_{\{\tau = t\}}\bigr]
  \le \mathrm{e}^{-u} \sum_{t=0}^{t_{\max}} \Exp\bigl[\mu_t\,\ind_{\{\tau = t\}}\bigr]
  = \mathrm{e}^{-u}\,\Exp[Y\,\ind_E]
  \le \mathrm{e}^{-u}\,\Exp[Y],
\]
proving~\eqref{eq:twp-stop-comp}. Writing the maximum
in~\eqref{eq:twp-stop-tail} as
$\int_\alpha^\infty \ind_{\{\exists t :\, p_t > 0,\ \mu_t > \mathrm{e}^u p_t\}}\, du$
and applying Tonelli's theorem with~\eqref{eq:twp-stop-comp}
yields~\eqref{eq:twp-stop-tail}.
\end{proof}

We factor out the rootless entropy potential and the chronological cutoff
realization before applying them in Lemma~\ref{lem:tight-root-forest} (and
again in Section~\ref{subsec:tmt-chrono-kl}).

\begin{lemma}[Rootless decorated-forest entropy potential]\label{lem:tight-rootless-pot}
Let $\mathcal{T}$ be a finite observation tree with law $\Prb$ (allowing
arbitrary interleaved observations), where each leaf selects $S \subseteq V$
of size $s := |S|$. At any history $\mathcal{F}$ (with
$p_i := \Prb(i \in S \mid \mathcal{F})$ and, before observation $t$,
next-answer laws $q_i$ given $\{i \in S\}$ and $q_\ell$ given $\ell$), put
$\beta_A := \sum_{i \in A} p_i$ and
$q_{\beta_A} := \beta_A^{-1} \sum_{i \in A} p_i q_i$ for nonempty
$A \subseteq V$ with $\beta_A > 0$. Maintain along each path an
$\mathcal{F}$-measurable finite family $\mathcal{L}$ of \emph{tagged
component events} $\ell$---each leaf-measurable with nonempty vertex set
$A(\ell) \subseteq V$ obeying
$\ell \subseteq \bigcap_{i \in A(\ell)} \{i \in S\}$---such that on every
leaf the holding events in $\mathcal{L}$ have pairwise disjoint vertex sets.
Start at the root with untagged singletons $\{v \in S\}$ on $\{v\}$
($v \in V$). Between observations, execute any sequence of
$\mathcal{F}$-measurable atomic steps (in a fixed observed order, keeping
$p_i$ and $\beta_A$ fixed) of three types:
\begin{enumerate}
  \item[\textup{(i)}] \emph{Coarsening:} replace pairwise disjoint
    $\ell_1, \dots, \ell_k \in \mathcal{L}$ sharing vertex set $A$ by
    $\bigsqcup_{r=1}^k \ell_r$ on $A$.
  \item[\textup{(ii)}] \emph{Tag split:} partition $\ell \in \mathcal{L}$
    on $A$ into pairwise disjoint leaf-measurable sub-events $\{\ell_\tau\}$
    on $A$ with conditional Shannon entropy (given $\mathcal{F}, \ell$) at
    most an $\mathcal{F}$-measurable bound $B(\ell) \ge 0$ nats (e.g.\
    $\log N$ for $\le N$ sub-events).
  \item[\textup{(iii)}] \emph{Predictable merger:} at a scheduled candidate
    edge $e = \{x, y\}$ ($x \neq y$), for each pair
    $(\ell_1, \ell_2) \in \mathcal{L}^2$ with $x \in A(\ell_1)$,
    $y \in A(\ell_2)$, and $A(\ell_1) \cap A(\ell_2) = \emptyset$, choose a
    leaf-measurable sub-event $U_{\ell_1, \ell_2} \subseteq \ell_1 \cap \ell_2$
    (pairwise disjoint across pairs, removing merged portions from
    $\ell_1, \ell_2$), and add each $U_{\ell_1, \ell_2}$ on
    $A(\ell_1) \sqcup A(\ell_2)$ (optionally followed by coarsening).
\end{enumerate}
If on every path each $v \in V$ enters at most $M_{\mathrm{cand}} \ge 1$
scheduled candidate edges, and on each leaf at most $E_{\mathrm{merg}}$
merger events $U_{\ell_1, \ell_2}$ hold, then letting $B_{\mathrm{tot}}$ sum
$B(\ell)$ over all tag-split events $\ell$ holding on the leaf, we have for
every $\alpha > 0$
\begin{equation}\label{eq:twp-rlp}
  \Exp\Biggl[\sum_t \sum_{\ell \in \mathcal{L}_{t-1} :\, p_\ell > 0}
    p_\ell\,\mathrm{KL}\bigl(q_\ell \| q_{\beta_{A(\ell)}}\bigr)\Biggr]
  \le (\alpha + 2)\,\Exp[E_{\mathrm{merg}}]
    + \mathrm{e}^{-\alpha} M_{\mathrm{cand}}\,\Exp[s]
    + \Exp[B_{\mathrm{tot}}].
\end{equation}
In particular, if $E_{\mathrm{merg}} \le s$ (e.g.\ a forest on $S$), taking
$\alpha := \log(2 + M_{\mathrm{cand}})$ bounds the right-hand side by
$\bigl(\log(2 + M_{\mathrm{cand}}) + 3\bigr)\,\Exp[s] + \Exp[B_{\mathrm{tot}}]$.
\end{lemma}

\begin{proof}
Set $\Phi := \sum_{\ell \in \mathcal{L} :\, p_\ell > 0} p_\ell \log(\beta_{A(\ell)} / p_\ell)$,
with $p_\ell := \Prb(\ell \mid \mathcal{F})$. Since
$p_\ell \le p_i \le \beta_{A(\ell)}$ for $i \in A(\ell)$, $\Phi \ge 0$
everywhere; initially $p_{\{v\}} = p_v = \beta_{\{v\}}$, so $\Phi = 0$.
Track $\Delta\Phi$:
\begin{itemize}
  \item \emph{Observation $t$:} With $\mathcal{L} = \mathcal{L}_{t-1}$ fixed,
    Bayes' rule gives $p_\ell' = p_\ell q_\ell(c) / q(c)$ and
    $\beta_A' = \beta_A q_{\beta_A}(c) / q(c)$ ($q(c) > 0$), so
    $\Phi - \sum_{c :\, q(c) > 0} q(c)\,\Phi' =
    \sum_{\ell :\, p_\ell > 0} p_\ell\,\mathrm{KL}(q_\ell \| q_{\beta_{A(\ell)}})$.
  \item \emph{Coarsening~\textup{(i)}:} Let
    $p := \sum_{r=1}^k p_{\ell_r}$. Since $p \ge p_{\ell_r}$ for every $r$, we
    obtain
    $p \log(\beta_A / p) \le \sum_{r=1}^k p_{\ell_r} \log(\beta_A / p_{\ell_r})$,
    so $\Delta\Phi \le 0$.
  \item \emph{Tag split~\textup{(ii)}:} For $p_\ell > 0$,
    $\Delta\Phi = \sum_{\tau :\, p_{\ell_\tau} > 0} p_{\ell_\tau} \log(p_\ell / p_{\ell_\tau}) \le p_\ell B(\ell)$.
    By $\mathcal{F}$-measurability of $\ell$ and $B(\ell)$, summing over
    the tree and taking expectations gives at most $\Exp[B_{\mathrm{tot}}]$.
  \item \emph{Predictable merger~\textup{(iii)}:} At $e = \{x, y\}$, let
    $\mathcal{L}_x, \mathcal{L}_y \subseteq \mathcal{L}$ be the current
    events containing $x$ and $y$ (disjoint inside $\{x \in S\}$ and
    $\{y \in S\}$). For each disjoint pair
    $(\ell_1, \ell_2) \in \mathcal{L}_x \times \mathcal{L}_y$ on $(A, B)$,
    put $u_{\ell_1, \ell_2} := \Prb(U_{\ell_1, \ell_2} \mid \mathcal{F})$,
    $p_{\ell_1}' := p_{\ell_1} - \sum_{\ell_2} u_{\ell_1, \ell_2}$, and
    $p_{\ell_2}' := p_{\ell_2} - \sum_{\ell_1} u_{\ell_1, \ell_2}$. Using
    $p_{\ell_1}' \log(p_{\ell_1} / p_{\ell_1}') \le p_{\ell_1} - p_{\ell_1}' = \sum_{\ell_2} u_{\ell_1, \ell_2}$
    ($\log \xi \le \xi - 1$, $0 \log 0 = 0$),
    \[
      p_{\ell_1}' \log\frac{\beta_A}{p_{\ell_1}'}
      - p_{\ell_1} \log\frac{\beta_A}{p_{\ell_1}}
      \le \sum_{\ell_2} u_{\ell_1, \ell_2}\biggl(1 - \log\frac{\beta_A}{p_{\ell_1}}\biggr),
    \]
    and symmetrically for $\ell_2$. Adding
    $\sum_{\ell_1, \ell_2 :\, u > 0} u_{\ell_1, \ell_2} \log(\beta_{A \sqcup B} / u_{\ell_1, \ell_2})$
    (any subsequent coarsening adds $\le 0$), using
    $\beta_{A \sqcup B} / (\beta_A \beta_B) = \beta_A^{-1} + \beta_B^{-1}$,
    and applying~\eqref{eq:adv-tlog} gives
    \begin{align*}
      \Delta\Phi
      &\le \sum_{\ell_1, \ell_2 :\, u > 0}
        \left[u_{\ell_1, \ell_2} \log\!\left(
          \frac{p_{\ell_1} p_{\ell_2}}{u_{\ell_1, \ell_2}}
          \bigl(\beta_A^{-1} + \beta_B^{-1}\bigr)\right)
          + 2 u_{\ell_1, \ell_2}\right] \\
      &\le (\alpha + 2) \sum_{\ell_1, \ell_2} u_{\ell_1, \ell_2}
        + \mathrm{e}^{-\alpha} \sum_{\ell_1, \ell_2}
          p_{\ell_1} p_{\ell_2} \bigl(\beta_A^{-1} + \beta_B^{-1}\bigr).
    \end{align*}
    Since $\sum_{\ell_1 \in \mathcal{L}_x} p_{\ell_1} \le p_x \le \beta_{A(\ell_1)}$
    (and symmetrically for $y$), we have
    $\sum_{\ell_1 \in \mathcal{L}_x} p_{\ell_1} / \beta_{A(\ell_1)} \le 1$,
    so the second sum is at most $p_y + p_x$. Summing over all scheduled
    candidate edges and taking expectations gives at most
    $(\alpha + 2)\,\Exp[E_{\mathrm{merg}}] + \mathrm{e}^{-\alpha} M_{\mathrm{cand}}\,\Exp[s]$.
\end{itemize}
Telescoping $\Phi$ from $0$ to $\Phi_{\mathrm{final}} \ge 0$
yields~\eqref{eq:twp-rlp}.
\end{proof}

\begin{lemma}[Chronological cutoff realization of stable-block partitions]\label{lem:tight-cutoff-real}
Consider a finite observation tree with shared nondecreasing integer ranks
on $V$. Keep analytical checkpoints frozen at the most recent settled state
during any unfinished rank update; upon completing each update (before the
next observation), process all newly due artificial cutoffs in
\emph{strictly increasing cutoff order} (breaking ties in a fixed observed
order), with no intervening observations. Fix active rank intervals
$I_j = [s_j, s_j^+)$ ($j = 1, \dots, m'$) with
$s_{j+1} - s_j^+ \ge H_{\mathrm{int}}$ ($1 \le j < m'$), hop radius
$R \ge 1$, and step-lag $\Delta_e \ge 0$ obeying
$\Delta_{\mathrm{blk}} := R \Delta_e \le H_{\mathrm{int}} / 16$.

On each leaf, suppose we have $S \subseteq V$, a multigraph $G$ of
candidate records on $S$ partitioned into batches $G_1, \dots, G_{m'}$ with
prefix unions $G^{(j)} := \bigcup_{i=1}^j G_i$ ($G^{(0)} := \emptyset$),
and forward-coarsening partitions $\mathcal{P}_0, \dots, \mathcal{P}_{m'}$
of $S$ ($\mathcal{P}_0$ singletons) such that each $A^+ \in \mathcal{P}_j$
is connected in $G^{(j)}[A^+]$ with $G^{(j)}$-diameter at most $R$ (as in
Lemma~\ref{lem:tight-stable-blocks}). Suppose further that each $j \ge 2$
has a symmetric graph $H_j$ on $V$ containing $G^{(j-1)}$ whose every edge
is realized by a finite chain of physical/candidate links of total
permanent stable rank lag at most $\Delta_e$, each added only while both
endpoints have rank at most $s_j - H_{\mathrm{int}} / 2$ at the preceding
settled state.

On each leaf, for each $j \in \{1, \dots, m'\}$ and $A^+ \in \mathcal{P}_j$,
pick a spanning tree of edges of $G^{(j)}[A^+]$ on the contracted blocks of
$\mathcal{P}_{j-1}$ inside $A^+$, tagged with \emph{union index} $j$. For
every candidate edge $e = \{u, v\}$ created in an interval $\le j$ and
every $j \in \{1, \dots, m'\}$, schedule a tagged copy $(e, j)$ at the
\emph{union cutoff} $s_j^+ + H_{\mathrm{int}} / 4$ (the first settled state
after $e$ is known with $\min\{r_u, r_v\} \ge s_j^+ + H_{\mathrm{int}} / 4$),
activating a chosen forest edge only at $(e, j)$'s cutoff (omitting any
never reached). Then:
\begin{enumerate}
  \item[\textup{(1)}] \emph{(Forest and candidate count.)} Chosen edges form
    a forest on $S$ restricting to a spanning tree of every
    $B \in \mathcal{P}_j$ via tags $\le j$; every activation merges two
    distinct components; and if each vertex has $\le L_{\mathrm{cand}}$
    incident candidate edges, it has $\le m' L_{\mathrm{cand}}$ incident
    tagged copies.
  \item[\textup{(2)}] \emph{(Exact component realization and persistence.)}
    Fix $j \in \{1, \dots, m'\}$, $A \in \mathcal{P}_{j-1}$, and $z \in A$.
    At any settled-state checkpoint step once
    $r_z \ge s_j - H_{\mathrm{int}} / 4$ and cutoff
    $s_j - H_{\mathrm{int}} / 4$ has been processed (for $j = 1$, from the
    start):
    \begin{itemize}
      \item if $j \ge 2$, every edge of $B_R^{H_j}(z)$ (hence
        $G^{(j-1)}[A]$) is finalized, every $u \in B_R^{H_j}(z)$ (hence
        $u \in A$) obeys $|r_u - r_z| \le \Delta_{\mathrm{blk}} \le H_{\mathrm{int}} / 16$,
        and every forest edge inside $A$ is activated;
      \item until cutoff $s_j^+ + H_{\mathrm{int}} / 8$ is processed for
        $z$ (in particular, at every observation with
        $r_z < s_j^+ + H_{\mathrm{int}} / 8$), $z$'s chronological
        component is \emph{exactly} $A$; if $A \in \mathcal{P}_j$
        ($j < m'$), it remains \emph{exactly} $A$ strictly before cutoff
        $s_{j+1} - H_{\mathrm{int}} / 4$ is processed for $z$ (in
        particular, while $r_z < s_{j+1} - H_{\mathrm{int}} / 4$).
    \end{itemize}
  \item[\textup{(3)}] \emph{(Neighbor alignment.)} For $j \ge 2$,
    $A \in \mathcal{P}_{j-1}$, and $z \in A$, every $x \in B_R^{H_j}(z)$
    passes cutoff $s_j - H_{\mathrm{int}} / 2$ before $z$ passes cutoff
    $s_j - H_{\mathrm{int}} / 4$; conversely, at any settled state with
    $s_j \le r_x \le s_j^+$ ($x \in B_R^{H_j}(z)$),
    $r_z \in [s_j - H_{\mathrm{int}} / 16,\, s_j^+ + H_{\mathrm{int}} / 16]
    \subset [s_j - H_{\mathrm{int}} / 4,\, s_j^+ + H_{\mathrm{int}} / 8)$.
  \item[\textup{(4)}] \emph{(Strict nesting of active windows.)} For nested
    blocks $A \subsetneq A'$ on a leaf with $z \in A$ and $z' \in A'$,
    letting $j_1$ be the last index with $A \in \mathcal{P}_{j_1 - 1}$ and
    $j_2 > j_1$ the first with $A' \in \mathcal{P}_{j_2 - 1}$, we have
    $s_{j_1}^+ + H_{\mathrm{int}} / 8 < s_{j_2} - H_{\mathrm{int}} / 4$,
    and when $z'$ processes $s_{j_2} - H_{\mathrm{int}} / 4$, $z$ has
    already processed $s_{j_1}^+ + H_{\mathrm{int}} / 8$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~\textup{(1)} follows by induction on $j$: contracting
$\mathcal{P}_{j-1}$ inside each connected $G^{(j)}[A^+]$ gives one spanning
tree per $A^+$, and each candidate edge gets $m'$ tags.

For~\textup{(2)}, take a settled state with $j \ge 2$ and
$r_z \ge s_j - H_{\mathrm{int}} / 4$. If some link realizing an edge of
$B_R^{H_j}(z)$ is missing, follow a shortest-hop path in $H_j$ from $z$
($\le R$ edges, expanded into chains) to the nearer endpoint $u$ of the
first missing link. All prior links are settled, so
$|r_u - r_z| \le R \Delta_e = \Delta_{\mathrm{blk}} \le H_{\mathrm{int}} / 16$,
giving $r_u \ge s_j - 5 H_{\mathrm{int}} / 16 > s_j - H_{\mathrm{int}} / 2$,
contradicting the creation deadline. Thus $B_R^{H_j}(z)$ (including
$G^{(j-1)}[A]$, as $\mathrm{diam}(G^{(j-1)}[A]) \le R$) is finalized and
$|r_u - r_z| \le H_{\mathrm{int}} / 16$ for all $u \in B_R^{H_j}(z)$. Since
$s_{j-1}^+ \le s_j - H_{\mathrm{int}}$, every $u \in A$ has
$r_u \ge s_j - 5 H_{\mathrm{int}} / 16 > s_{j-1}^+ + H_{\mathrm{int}} / 4$,
so every internal forest edge of $A$ (tag $\le j - 1$) is already activated
(for $j = 1$, $A = \{z\}$ has none).

Conversely, any forest edge $e = uv$ leaving $A$ ($u \in A, v \notin A$)
has union tag $j' \ge j$ ($j' \ge j + 1$ if $A \in \mathcal{P}_j$), hence
cutoff $s_{j'}^+ + H_{\mathrm{int}} / 4$. Put
$c_{\mathrm{cl}} := s_j^+ + H_{\mathrm{int}} / 8$ (resp.\
$s_{j+1} - H_{\mathrm{int}} / 4$ when $A \in \mathcal{P}_j$). Before $z$'s
cutoff $c_{\mathrm{cl}}$ is processed, either $r_z < c_{\mathrm{cl}}$---so
$r_u \le r_z + H_{\mathrm{int}} / 16 < c_{\mathrm{cl}} + H_{\mathrm{int}} / 16 < s_{j'}^+ + H_{\mathrm{int}} / 4$---or
we are at a single settled state processing a cutoff strictly below
$c_{\mathrm{cl}} < s_{j'}^+ + H_{\mathrm{int}} / 4$; either way $(e, j')$
is not yet activated, so $z$'s component is exactly $A$.

For~\textup{(3)}, once $z$ passes $s_j - H_{\mathrm{int}} / 4$, part~\textup{(2)}
gives $r_x \ge r_z - H_{\mathrm{int}} / 16 \ge s_j - 5 H_{\mathrm{int}} / 16 > s_j - H_{\mathrm{int}} / 2$,
and $s_j - H_{\mathrm{int}} / 2$ is processed earlier even within one
cleanup jump. Conversely, for $s_j \le r_x \le s_j^+$, the same
first-missing-link walk from $x$ (by symmetry of $H_j$, as
$s_j - H_{\mathrm{int}} / 16 > s_j - H_{\mathrm{int}} / 2$) gives
$|r_z - r_x| \le H_{\mathrm{int}} / 16$.

For~\textup{(4)}, $j_2 \ge j_1 + 1$ yields
$s_{j_2} - H_{\mathrm{int}} / 4 \ge s_{j_1}^+ + 3 H_{\mathrm{int}} / 4 > s_{j_1}^+ + H_{\mathrm{int}} / 8$.
When $z'$ processes $s_{j_2} - H_{\mathrm{int}} / 4$, part~\textup{(2)} on
$A' \ni z$ gives
$r_z \ge r_{z'} - H_{\mathrm{int}} / 16 \ge s_{j_1}^+ + 11 H_{\mathrm{int}} / 16 > s_{j_1}^+ + H_{\mathrm{int}} / 8$,
so $z$'s smaller cutoff $s_{j_1}^+ + H_{\mathrm{int}} / 8$ was already
processed.
\end{proof}

\begin{lemma}[Chronological realization of spatial blocks and rootless entropy potential]\label{lem:tight-root-forest}
Consider a finite observation tree with shared nondecreasing integer ranks
(including signal coins, using the frozen settled-state checkpoint
convention of Lemma~\ref{lem:tight-cutoff-real}). Fix a width $W \ge 1$ and
$H \ge J$ with $J^3 H = o(W)$ (i.e.\ $J^3 H \le c_0 W$ for a sufficiently
small constant $c_0$ depending on the fixed graph constants below). Index
polynomially many active positions $j = 1, 2, \dots$ in increasing spatial
order with bottoms $s_j$ and widths $W$, separated by
$s_{j+1} \ge s_j + 2 W$.

On each leaf, select pairwise disjoint groups of at most $X^{O(1)}$ good
members (union $S$, $s := |S|$), and per-group multigraphs of selected
records batched by position $j$, of $X^{O(1)}$ terminal degree and total
edge count $M_1$. Assume each record is an actual candidate record indexed
at a predictable settled update, with $\exp(O(H))$ incident occurrences per
name along any path (including unused ones) and permanent stable rank lag
$O(H)$, and that every record of position $< j$ is added only while both
endpoints have rank at most $s_j - W / 2$ at the preceding settled state.

Apply Lemma~\ref{lem:tight-stable-blocks} (any $K \ge 1$, fixed $C_2 \ge 1$)
per group in reverse position order, obtaining blocks $A_j(v), A_j^+(v)$
and masses $d(A)$ (so $h := \lfloor \log_2 d(A) \rfloor$ obeys
$0 \le h = O(J)$). \emph{Mark} every pre-position block
$A \in \mathcal{P}_{j-1}$ that properly unites with another block at $j$
($A_j^+(v) \supsetneq A$ for $v \in A$, including dominant blocks). Then:
\begin{enumerate}
  \item \emph{(Two-slot representative assignment.)} Each marked block $A$
    at position $j$ and scale $h = \lfloor \log_2 d(A) \rfloor$ can be
    deterministically assigned one representative $z \in A$ (forming
    terminal sets $W_{j,h}$) so that each $v \in S$ serves as a
    representative at most twice across all $(j, h)$; in particular,
    \begin{equation}\label{eq:twp-rf-Wsum}
      \sum_{j, h} |W_{j,h}| \le 2 s.
    \end{equation}
  \item \emph{(Chronological union forest and active window.)} Choosing at
    each merging position $j$ a spanning tree of edges of $G_j[A^+]$ on the
    contracted prior blocks inside each new $A^+ \in \mathcal{P}_j$ (tagged
    with \emph{union position} $j$) yields a forest restricting to a
    spanning tree of every $B \in \mathcal{P}_j$. For every candidate
    record of position $\le j$ and tag $j$, index a tagged copy at the
    first settled update where the record is known and both endpoints have
    $r_u \ge s_j + 5 W / 4$ (keeping $\exp(O(H))$ incident copies per
    name), activating each chosen forest edge only at its tagged copy's
    checkpoint (simultaneous copies processed in a fixed observed order
    with no intervening observations; unreached copies stay absent). Every
    activation merges two distinct components. At any observation whose
    settled state obeys
    \begin{equation}\label{eq:twp-rf-win}
      s_j - W / 8 \le r_z < s_j + 9 W / 8
    \end{equation}
    (after due checkpoints, before the answer), on every completion with
    $z \in S$: $z$'s chronological component is \emph{exactly} $A_j(z)$,
    every $u \in A_j(z)$ obeys $|r_u - r_z| \le O(J^3 H) = o(W)$, and every
    edge of $G_{j-1}[A_j(z)]$ is already an activated candidate record (so
    $A_j(z)$ lies in the observed radius-$O(J^3)$ ball of earlier candidate
    records around $z$).
  \item \emph{(Rootless entropy potential.)} Decorate each singleton in the
    chronological forest with its list of at most two representative tags
    $(j, h)$ ($O(J)$ bits; any extra $O(H)$-bit leaf-measurable singleton
    decoration preserves the bound). Before each observation $t$, for each
    possible current decorated component event $D$ on vertex set $A$, write
    $p_D, q_D, p_i, q_i, \beta_A, q_{\beta_A}$ as in
    Lemma~\ref{lem:tight-rootless-pot} (omitting zero-mass terms). Summing
    over all observations (including signal coins),
    \begin{equation}\label{eq:twp-rf-pot}
      \Exp\Biggl[\sum_t \sum_{D : p_D > 0}
        p_D\,\mathrm{KL}(q_D \| q_{\beta_A})\Biggr]
      \le O(H)\,\Exp[s].
    \end{equation}
    Consequently, indexing marked-block labels for $(j, h)$ by
    $\ell = (z, A)$ with $E_\ell := \{z \in W_{j,h},\; A_j(z) = A\}$,
    posterior $p_\ell$, and conditional next-answer law $q_\ell$,
    \begin{equation}\label{eq:twp-rf-label}
      \Exp\Biggl[\sum_t
        \sum_{\substack{j, h, \ell = (z, A) \\ r_z \text{ in~\eqref{eq:twp-rf-win}}}}
          p_\ell\,\mathrm{KL}(q_\ell \| q_{\beta_A})\Biggr]
      \le O(H)\,\Exp[s].
    \end{equation}
  \item \emph{(Representative-conditioned KL bound.)} Writing $q_{z,j,h}$
    for the conditional next-answer law given $\{z \in W_{j,h}\}$ (when
    positive),
    \begin{equation}\label{eq:twp-rf-rep}
      \Exp\Biggl[\sum_t
        \sum_{\substack{j, h, \ell = (z, A) \\ r_z \text{ in~\eqref{eq:twp-rf-win}}}}
          p_\ell\,\mathrm{KL}(q_\ell \| q_{z,j,h})\Biggr]
      \le O(J^3 H)\,\Exp[s].
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).}
Give every singleton in $\mathcal{P}_0$ two unused slots (attached to its
vertex), and maintain inductively that every block in $\mathcal{P}_{j-1}$
holds at least two unused slots. Unmerged blocks stay unmarked. When
$k \ge 2$ blocks $B_1, \dots, B_k \in \mathcal{P}_{j-1}$ unite into
$B^+ \in \mathcal{P}_j$, spend one unused slot per $B_i$ (deterministic
tie-breaking) to pick its representative $z_i \in B_i$, leaving at least
one unused slot in each $B_i$ and hence $\ge k \ge 2$ in $B^+$. This
yields~\eqref{eq:twp-rf-Wsum}.

\paragraph{Part~(2).}
Apply Lemma~\ref{lem:tight-cutoff-real} with $I_j = [s_j, s_j + W)$,
$H_{\mathrm{int}} = W$ (as $s_{j+1} \ge s_j + 2 W$), union cutoff
$s_j + 5 W / 4$, $m' = X^{O(1)}$, $H_j$ the graph of all candidate records
of positions $< j$, $\Delta_e = O(H)$, and $R = O(J^3)$ from
Lemma~\ref{lem:tight-stable-blocks}(2) (so $\Delta_{\mathrm{blk}} = O(J^3 H) \le W / 16$
for small $c_0$). Since records of position $< j$ are added only while both
endpoints are $\le s_j - W / 2$ and
$[s_j - W / 8,\, s_j + 9 W / 8) \subset [s_j - W / 4,\, s_j^+ + W / 8)$,
Lemma~\ref{lem:tight-cutoff-real}(1)--(2) immediately yield all claims
(with $X^{O(1)} \exp(O(H)) = \exp(O(H))$ tagged copies per name).

\paragraph{Part~(3).}
Apply Lemma~\ref{lem:tight-rootless-pot} to part~(2)'s forest with
$M_{\mathrm{cand}} = \exp(O(H))$ and $E_{\mathrm{merg}} \le s$. At the
root, execute one tag split per singleton revealing its at most two
representative tags (and any optional $O(H)$-bit decoration), paying
$B(\{i\}) \le \log 2^{O(H)} = O(H)$ nats; thereafter run only predictable
mergers at tagged copies (coarsening pairs giving the same decorated event).
Setting $\alpha := \log(2 + M_{\mathrm{cand}}) = O(H)$ in~\eqref{eq:twp-rlp}
gives~\eqref{eq:twp-rf-pot}.

For~\eqref{eq:twp-rf-label}, fix $(j, h)$ and $\ell = (z, A)$ with $r_z$
in~\eqref{eq:twp-rf-win}. By part~(2),
$E_\ell = \bigsqcup_{D \in \mathcal{U}_{j,h,\ell}} D$, where
$\mathcal{U}_{j,h,\ell}$ consists of all current decorated component events
$D$ on $A$ whose decoration on $z$ contains $(j, h)$. By convexity of
$\mathrm{KL}(\cdot \| q_{\beta_A})$,
$p_\ell\,\mathrm{KL}(q_\ell \| q_{\beta_A}) \le \sum_{D \in \mathcal{U}_{j,h,\ell}} p_D\,\mathrm{KL}(q_D \| q_{\beta_A})$.
At a fixed observation, the sets $\mathcal{U}_{j,h,\ell}$ are pairwise
disjoint: if $D \in \mathcal{U}_{j,h,(z,A)} \cap \mathcal{U}_{j',h',(z',A')}$
with $p_D > 0$, then $A = A'$ and $|r_z - r_{z'}| \le O(J^3 H) = o(W)$ by
part~(2); since the windows~\eqref{eq:twp-rf-win} for distinct positions
differ by at least $3 W / 4$, we get $j = j'$, hence
$A_j(z) = A = A_j(z')$, $h = h'$, and $z = z'$. Thus~\eqref{eq:twp-rf-pot}
implies~\eqref{eq:twp-rf-label}.

\paragraph{Part~(4).}
First prove~\eqref{eq:twp-rf-rep} with $q_z$ in place of $q_{z,j,h}$. Fix
$(z, j, h)$. Since the frozen rank $r_z$ is nondecreasing, observations $t$
with $r_z$ in~\eqref{eq:twp-rf-win} form an interval (possibly empty)
$\{\tau_{\mathrm{in}}, \dots, \tau_{\mathrm{out}} - 1\}$ between stopping
times depending only on $(z, j)$ ($\tau_{\mathrm{out}}$ is the first
observation with $r_z \ge s_j + 9 W / 8$, or trial end). For any
$\ell = (z, A)$ and $t$ in this interval with $p_\ell > 0$, since
$E_\ell \subseteq \{z \in S\}$ and $z \in A$, Bayes' rule gives
\[
  \mathrm{KL}(q_\ell \| q_z) - \mathrm{KL}(q_\ell \| q_{\beta_A})
  = \Exp\biggl[\log\frac{\beta_A^+}{p_z^+} - \log\frac{\beta_A}{p_z}
               \;\bigg|\; E_\ell, \mathcal{F}_{t-1}\biggr].
\]
At $\tau_{\mathrm{in}}$, $\beta_A / p_z \ge 1$. Multiplying by $p_\ell$ and
telescoping over $t \in \{\tau_{\mathrm{in}}, \dots, \tau_{\mathrm{out}} - 1\}$
gives
\[
  \Exp\Biggl[\sum_{t = \tau_{\mathrm{in}}}^{\tau_{\mathrm{out}} - 1}
    p_\ell\bigl(\mathrm{KL}(q_\ell \| q_z) - \mathrm{KL}(q_\ell \| q_{\beta_A})\bigr)\Biggr]
  \le \Exp\biggl[\ind_{E_\ell}\,\ind_{\{\tau_{\mathrm{in}} < \tau_{\mathrm{out}}\}}
                 \log\frac{\beta_A(\tau_{\mathrm{out}})}{p_z(\tau_{\mathrm{out}})}\biggr].
\]
Condition on $\tau_{\mathrm{in}} < \tau_{\mathrm{out}}$ and
$\mathcal{F}_{\tau_{\mathrm{out}}}$. By part~(2), every $A$ with
$p_{(z,A)}(\tau_{\mathrm{in}}) > 0$ lies in the ball $\mathcal{B}_{z,j}$ of
radius $C_* J^3$ around $z$ in candidate records already observed at
$\tau_{\mathrm{in}}$. Put $b_z := \sum_{u \in \mathcal{B}_{z,j}} p_u(\tau_{\mathrm{out}})$
and
$p_z^* := \Prb(z \in W_{j,h} \mid \mathcal{F}_{\tau_{\mathrm{out}}}) = \sum_A p_{(z,A)}(\tau_{\mathrm{out}}) \le p_z(\tau_{\mathrm{out}})$.
Whenever $p_z^* > 0$, since $\beta_A(\tau_{\mathrm{out}}) \le b_z$,
\eqref{eq:adv-tlog} gives
\[
  \sum_A p_{(z,A)}(\tau_{\mathrm{out}})
    \log\frac{\beta_A(\tau_{\mathrm{out}})}{p_z(\tau_{\mathrm{out}})}
  \le p_z^* \log\frac{b_z}{p_z^*}
  \le C J^3 H p_z^* + \mathrm{e}^{-C J^3 H} b_z.
\]
As $\{\tau_{\mathrm{in}} < \tau_{\mathrm{out}}\}$ and $\mathcal{B}_{z,j}$
are $\mathcal{F}_{\tau_{\mathrm{out}}}$-measurable, taking expectations
replaces $p_z^*$ by $\ind_{\{z \in W_{j,h}\}}$ and $b_z$ by
$\sum_{u \in \mathcal{B}_{z,j}} \ind_{\{u \in S\}}$. Summing over
$(z, j, h)$: the first term is at most $2 C J^3 H\,\Exp[s]$
by~\eqref{eq:twp-rf-Wsum}; for the second, on any path each $u$ lies in
$\mathcal{B}_{z,j}$ for $\exp(O(J^3 H))$ vertices $z$ (final candidate
graph has log degree $O(H)$) and $X^{O(1)}$ pairs $(j, h)$, so large $C$
bounds it by $\Exp[s]$. Combining with~\eqref{eq:twp-rf-label}
gives~\eqref{eq:twp-rf-rep} for $q_z$. Finally, since $q_{z,j,h}$ is the
mixture $\bigl(\sum_A p_{(z,A)}\bigr)^{-1} \sum_A p_{(z,A)} q_{(z,A)}$
(when positive), the KL chain identity
\[
  \sum_A p_{(z,A)}\,\mathrm{KL}(q_{(z,A)} \| q_z)
  = \sum_A p_{(z,A)}\,\mathrm{KL}(q_{(z,A)} \| q_{z,j,h})
    + \Biggl(\sum_A p_{(z,A)}\Biggr) \mathrm{KL}(q_{z,j,h} \| q_z)
\]
and $\mathrm{KL}(q_{z,j,h} \| q_z) \ge 0$ yield~\eqref{eq:twp-rf-rep}.
\end{proof}

\paragraph{Root-position setting.}
Fix one stream and stage (retaining $X, J, g, q$ from the start of the
section), and set $T = X^{\tau + o(1)}$, $H = g T$, $W = q g$,
$B \le T^{0.05}$, $G = J^{O(1)}$, palette ceiling $P \le X$ (or $X^{O(1)}$),
and $2 \le a \le X^{\delta_a}$ for a fixed $\delta_a \in [0, 1/4)$
(covering $a \le J^{10000}$ and $a \le X^{\delta_1}$ with
$\delta_1 = 10^{-300}$). With $\eta > 0$ the absolute exponent of
Lemma~\ref{lem:adv-two-scale}(1) ($3^{4 + 2\eta} = 81.5$), fix $\tau$
obeying
\begin{equation}\label{eq:twp-root-tau}
  0 < \tau < \min\{0.001,\; \eta / 20\}.
\end{equation}
Each active position $j$ is a whole active epoch $[s_j, s_j + W)$
(polynomially many in $X$) separated by $s_{j+1} \ge s_j + 2 W$ and split
into $B$ children of width $w_i = W / B$ (minor dyadic/integer rounding
preserves all strict rank margins below). Consecutive active children of
this stream are separated by a full inactive child (separate streams per
parity): if active child $i$ spans $[a_i, a_i + w_i)$, earlier active
children end $\le a_i - w_i$ and later ones start $\ge a_i + 2 w_i$. Both
tested physical endpoints of a proposal in active child $i$ lie in
$[a_i, a_i + w_i)$, and each proposal has $N \ge p_* \gtrsim a q$ initial
options ($N$ may vary). Assume:
\begin{enumerate}
  \item \emph{(Selected groups and prior records.)} Pairwise disjoint
    selected groups of size $\le \lceil X^3 \rceil$ (union $S$, $s = |S|$,
    each on its own prefix) and per-group multigraphs of $M_1$ total
    records ($X^{O(1)}$ terminal degree, batched by position $j$) satisfy
    all candidate-record hypotheses of Lemma~\ref{lem:tight-root-forest}
    (predictable activation, $\exp(O(H))$ incident occurrences per name
    including unused ones, permanent stable rank lag $O(H)$, and records of
    position $< j$ added only while both endpoints are $\le s_j - W / 2$ at
    the preceding settled state; any separated fixed constants in the same
    order may replace $1/2, 1/4$, etc.).
  \item \emph{(Earlier graph $\mathcal{A}_j$ and entry certificates.)} Let
    $\mathcal{A}_j$ contain all prior records (position $< j$) and
    position-$j$ certified entry edges (as in
    Theorem~\ref{thm:tight-wide-disclosures}), with log closed degree and
    permanent stable rank lag $O(H)$. Entry edges of $j \ge 2$ are
    registered at checkpoint $s_j - W / 4$ with preceding settled ranks
    $\le s_j - W / 4 + O(H)$, settled before tests ($j = 1$ uses only
    personal roles and no old edges). For each $v$, the list $T_v$ of its
    certified entering actors in position $j$ plus $v$ itself has size
    $X^{O(1)}$ (an actor $y$ may lie in $T_v$ for many $v$). All permanent
    links are imposed in stable rounds before use; missed or barred roles
    are never added retroactively.
  \item \emph{(Earlier-child physical paths.)} The epoch's growing
    undirected physical graph has log degree and permanent stable rank lag
    $O(G)$ per copy, with each copy of active child $i'$ added only while
    both endpoints lie strictly below $a_{i'} + w_{i'}$. For every scored
    occurrence in active child $i$ with client $v$ and tested endpoint $x$,
    some $y \in T_v$ is already joined to $x$ by at most $B$ physical
    copies of \emph{strictly earlier} active children of position $j$
    (allowing $y = x$).
\end{enumerate}

Fix $\xi > 0$ so $M := T^\xi$ obeys $B J^5 = o(M^2)$ (e.g.\ $\xi = 0.04$,
any fixed $\xi > 0.025$ works as $B \le T^{0.05}$;
$\log M = \xi \log T = \Theta_{\xi, \tau}(J)$). Fix $C_1, C_2 \ge 1$, set
$K := C_1 (1 + H / \log M) = \Theta_{C_1, \xi, \tau}(T)$, and apply
Lemmas~\ref{lem:tight-stable-blocks} and~\ref{lem:tight-root-forest},
marking every pre-position block $A \in \mathcal{P}_{j-1}$ that unites with
another block at $j$ (including dominant blocks).

\begin{theorem}[Large conditional probabilities via root block labels]\label{thm:tight-root-labels}
Under Hypotheses~1--3 and~\eqref{eq:twp-root-tau}, there is a joint law on
all tested proposals (via Lemma~\ref{lem:tight-simul-reweight}(2),
simultaneously with any posterior signals or fixed number of extra row
families, keeping $q(c) \le 2 / N$ on every $N$-choice proposal) such that
for large $X$ and any retrospective selection of occurrences on actual
proposals---at most one per group per proposal, each specifying $v \in S$
with $A_j(v)$ marked at $j$ and a tested endpoint $x$ satisfying
Hypothesis~3 (need not create a selected edge)---we have
\begin{equation}\label{eq:twp-root-bound}
  \Exp\bigl[\#\{\text{selected occurrences with } q_v(c) > M^5 / p_*\}\bigr]
  \le O_{\xi, \tau}(T)\,\Exp[s] + O(1 / C_1)\,\Exp[M_1 + s],
\end{equation}
where $c$ is the realized answer, $q_v$ is the conditional answer law given
$v \in S$ and the observed history, and the $O(1 / C_1)$ constant is
independent of $C_1$ (once graph, degree, and $C_2$ constants are fixed
independently of $C_1$). Any fixed positive extra separation in the powers
of $M$ is equally supported.
\end{theorem}

\begin{proof}
First verify the scale bounds from~\eqref{eq:twp-root-tau},
$B \le T^{0.05}$, and $G = J^{O(1)}$. Set
$R := \lfloor X^{1/2 - 2\tau} \rfloor$. Since $3^{4 + 2\eta} = 81.5 < 3^5$,
$\eta \in (0, 1)$, so
$(1/2 - 2\tau)(2 + \eta) > 1 + \eta / 2 - 6\tau > 1 + \eta / 5 > 1$,
giving $X / R^{2 + \eta} = o(1)$. Also $B^2 G + B J = o(H)$ (hence
$B G = o(H)$), and using $W / B = q g / B = \Omega(g X^{1/2 - 0.05\tau - o(1)} / \sqrt{J})$,
\begin{equation}\label{eq:twp-root-scales}
  \frac{J^3 (R + 2) (H + B G)}{W / B}
  = O\bigl(J^{3.5} X^{-0.95\tau + o(1)}\bigr)
  = o(1),
\end{equation}
so $J^3 H = o(W / B) = o(W)$, verifying Lemma~\ref{lem:tight-root-forest}.

\paragraph{Static and dynamically growing label neighborhoods.}
Use the marked-block labels $\ell = (z, A)$ at fixed $(j, h)$ from
Lemma~\ref{lem:tight-root-forest}, with
$E_\ell = \{z \in W_{j,h},\; A_j(z) = A\}$, posterior $p_\ell$, and
conditional next-answer law $q_\ell$ (each $N_\ell$ below contains only
labels at the same $(j, h)$; their events need not be disjoint). For any
label set $D$, put $D_+ := \{\ell' \in D : p_{\ell'} > 0\}$ and
\[
  m(D) := \sum_{\ell \in D} p_\ell,
  \qquad
  q_D := \frac{1}{m(D)} \sum_{\ell \in D} p_\ell q_\ell
  \quad (m(D) > 0),
\]
counting each label once regardless of witness multiplicity. At an observed
history, let $T_v$ be $v$'s currently recorded certified position-$j$
entering actors plus $v$, and write $T_v^{\mathrm{fin}}$ for its terminal
value; for $\ell = (z, A)$ and actor $y$, set
\[
  T_\ell := \bigcup_{v \in A} T_v,
  \qquad
  U_y := \{\ell' = (z', A') \text{ at } (j, h) : y \in T_{\ell'}\},
\]
and analogously $T_\ell^{\mathrm{fin}}, U_y^{\mathrm{fin}}$. By Hypothesis~2
and $|A| \le \lceil X^3 \rceil$, $|T_\ell| \le |T_\ell^{\mathrm{fin}}| \le X^{O(1)}$.

For each label $\ell = (z, A)$ at $(j, h)$, define its \emph{neighborhood}
$N_\ell$ analytically (using the frozen settled-state convention of
Lemma~\ref{lem:tight-root-forest}):
\begin{itemize}
  \item \emph{Initialization:} At the first settled state where
    \begin{equation}\label{eq:twp-root-win7}
      r_z \in [s_j - W / 16,\; s_j + 17 W / 16),
    \end{equation}
    activate $\ell$ and set $N_\ell := N_\ell^0 := \bigcup_{y \in T_\ell} U_y$
    ($\ell \in N_\ell^0$ since $z \in A$ and $z \in T_z$).
  \item \emph{Child-checkpoint updates:} For each active child $i$ of
    position $j$ (spanning $[a_i, a_i + w_i)$), let $F_i$ be the currently
    recorded physical graph of \emph{strictly earlier} active children of
    position $j$ ($F_i^{\mathrm{fin}}$ its terminal value). At the first
    settled state with $r_z \in [a_i - w_i / 32,\; a_i + 33 w_i / 32)$
    (inside~\eqref{eq:twp-root-win7} as $w_i \le W$; skip child $i$ if $z$
    skips this interval; initialize first if both trigger together), let
    $D_i(y)$ be the actors within $2 B$ steps of $y$ in recorded $F_i$, and
    permanently enlarge $N_\ell$ by
    \begin{equation}\label{eq:twp-root-enlarge}
      \bigcup_{y \in T_\ell} \bigcup_{y' \in D_i(y)} U_{y'}.
    \end{equation}
    No updates occur for inactive children; neighborhoods update
    asynchronously and need not be symmetric.
\end{itemize}
All sets above already equal their final versions whenever $p_\ell > 0$
(labels with $p_\ell = 0$ stay zero forever). Indeed, \eqref{eq:twp-root-win7}
lies inside~\eqref{eq:twp-rf-win}, so Lemma~\ref{lem:tight-root-forest}(2)
gives $|r_v - r_z| \le O(J^3 H) = o(W)$ for all $v \in A$, hence
$r_v > s_j - W / 4 + O(H)$; by Hypothesis~2, no later position-$j$ entry
certificate touches $v$, so $T_\ell = T_\ell^{\mathrm{fin}}$. Each
$y \in T_\ell$ has $|r_y - r_v| \le O(H)$, so $r_y > s_j - W / 4 + O(H)$,
fixing $\{v' : y \in T_{v'}\}$ and hence $U_y = U_y^{\mathrm{fin}}$. At
$\ell$'s child-$i$ checkpoint ($p_\ell > 0$), $r_z \ge a_i - w_i / 32$, so
every $y \in T_\ell$ and $y'$ within $2 B$ steps of $y$ in recorded $F_i$
obeys
$r_{y'} \ge a_i - w_i / 32 - O(J^3 H + B G) > \max\{a_i - w_i,\; s_j - W / 4 + O(H)\}$
by~\eqref{eq:twp-root-scales}; by Hypothesis~3, no future edge of $F_i$
touches any such vertex, giving $D_i(y) = D_i^{\mathrm{fin}}(y)$ and
$U_{y'} = U_{y'}^{\mathrm{fin}}$ on every continuation.

At a proposal in active child $i$ with tested endpoint $x$
($r_x \in [a_i, a_i + w_i)$), let the query set $C$ (for fixed $(j, h)$)
consist of all $(j, h)$-labels $\ell = (z, A)$ having some $y \in T_\ell$
within $B$ steps of $x$ in recorded $F_i$. For any $\ell = (z, A) \in C_+$,
following the $\le B$-step path in $F_i$ to $y \in T_{v_0}$ ($v_0 \in A$)
and the entry edge $y v_0$ gives $|r_{v_0} - r_x| \le O(H + B G)$, so
$r_{v_0} > s_j - W / 8$. The first-missing-edge argument of
Lemma~\ref{lem:tight-root-forest}(2) from $v_0$ shows $G_{j-1}[A]$ is
already recorded and $|r_u - r_x| \le O(J^3 H + B G) = o(w_i)$ for all
$u \in A$ (by~\eqref{eq:twp-root-scales}). Thus
$r_z \in [a_i - w_i / 32, a_i + 33 w_i / 32)$, so $\ell$ has completed both
initialization and its child-$i$ checkpoint, and \emph{not} any later
active child $i'' > i$ (as
$a_{i''} - w_{i''} / 32 \ge a_i + 63 w_i / 32 > a_i + 33 w_i / 32$). For
any $\ell' \in C$ (witnessed by $y' \in T_{\ell'}$ within $B$ steps of $x$),
$y'$ lies within $2 B$ steps of $y$ in $F_i$, so
$y' \in D_i^{\mathrm{fin}}(y) = D_i(y)$ and
$\ell' \in U_{y'}^{\mathrm{fin}} = U_{y'}$ at $\ell$'s child-$i$
checkpoint. Hence
\begin{equation}\label{eq:twp-root-CinN}
  C \subseteq N_\ell \qquad \text{for every } \ell \in C_+,
\end{equation}
and the label of any selected occurrence at $(x, i, j)$ lies in $C_+$ by
Hypothesis~3.

\paragraph{Normalized first information potential.}
Define the potential (not necessarily nonnegative)
\[
  \Psi_1
  := \sum_{\substack{j, h, \ell = (z, A) \\ r_z \text{ in~\eqref{eq:twp-root-win7}},\ p_\ell > 0}}
       p_\ell \log\frac{m(N_\ell)}{\beta_A}
\]
(well-defined as $m(N_\ell) \ge p_\ell > 0$ and $\beta_A \ge p_z \ge p_\ell > 0$).
We show
\begin{equation}\label{eq:twp-root-first-kl}
  \Exp\Biggl[\sum_t
    \sum_{\substack{j, h, \ell = (z, A) \\ r_z \text{ in~\eqref{eq:twp-root-win7}},\ p_\ell > 0}}
      p_\ell\,\mathrm{KL}(q_\ell \| q_{N_\ell})\Biggr]
  \le O\bigl(H + B (B G + J)\bigr)\,\Exp[s]
  = O(H)\,\Exp[s].
\end{equation}
At observation $t$ (before list or window updates), Bayes' rule scales
$p_\ell, m(N_\ell), \beta_A$ by $q_\ell / q, q_{N_\ell} / q, q_{\beta_A} / q$,
so a term's expected decrease is
$p_\ell \bigl(\mathrm{KL}(q_\ell \| q_{N_\ell}) - \mathrm{KL}(q_\ell \| q_{\beta_A})\bigr)$.
Since~\eqref{eq:twp-root-win7} lies in~\eqref{eq:twp-rf-win}, the
subtracted terms sum in expectation to $O(H)\,\Exp[s]$
by~\eqref{eq:twp-rf-label}. It remains to bound expected increases of
$\Psi_1$ at initializations, child checkpoints, and window exits (including
trial end):
\begin{itemize}
  \item \emph{Entry cost.} Fix $(j, h)$. For each name $v$, let
    $Y_v := \bigl|\{\ell' \text{ realized at } (j, h) : \ell' \in \bigcup_{y \in T_v^{\mathrm{fin}}} U_y^{\mathrm{fin}}\}\bigr|$
    and $\mu_{v,t} := \Exp[Y_v \mid \mathcal{F}_t]$. At $\ell = (z, A)$'s
    activation stopping time $\tau_\ell$ (depending only on $(z, j)$), when
    $p_\ell > 0$, all $T_v, U_y$ ($v \in A, y \in T_v$) are final, so
    $m(N_\ell^0) \le \sum_{v \in A} \mu_{v, \tau_\ell}$ and
    $m(N_\ell^0) / \beta_A \le \max_{v \in A} (\mu_{v, \tau_\ell} / p_{v, \tau_\ell})$.
    Apply $\log_+ \max_v r_v \le C H + \sum_{v \in A} (\log r_v - C H)_+$,
    replace $p_\ell(\tau_\ell)$ by $\ind_{E_\ell}$ in expectation, and sum
    over $\ell$ at $(j, h)$. The $C H$ terms give $C H\,\Exp[|W_{j,h}|]$;
    since $\mathcal{P}_{j-1}$ is disjoint,
    $\sum_{\ell = (z, A) : v \in A} \ind_{E_\ell} \le \ind_{\{v \in S\}}$,
    so~\eqref{eq:twp-stop-tail} on $(\ind_{\{v \in S\}}, Y_v)$ with
    $\alpha = C H$ bounds the excess by $\mathrm{e}^{-C H} \sum_v \Exp[Y_v]$.
    Each realized $(j, h)$-label $\ell'$ has $X^{O(1)}$ actors in
    $T_{\ell'}^{\mathrm{fin}}$, each in $T_v^{\mathrm{fin}}$ for
    $\exp(O(H))$ names $v$ (Hypothesis~2), so
    $\sum_v Y_v \le \exp(O(H)) |W_{j,h}|$. Large $C$ and summing over
    $(j, h)$ via~\eqref{eq:twp-rf-Wsum} give $O(H)\,\Exp[s]$.

  \item \emph{Child-checkpoint increases.} Fix $(j, h)$ and active child
    $i$. For each actor $y$, let $Z_y$ count realized $(j, h)$-labels in
    $U_y^{\mathrm{fin}}$, and $Y_y$ count those in
    $\bigcup_{y' \in D_i^{\mathrm{fin}}(y)} U_{y'}^{\mathrm{fin}}$ (once
    per label), with conditional means $m_{y,t}, b_{y,t}$. At $\ell$'s
    child-$i$ checkpoint ($p_\ell > 0$), all sets in~\eqref{eq:twp-root-enlarge}
    are final and $N_\ell^{\mathrm{old}} \supseteq N_\ell^0 \supseteq U_y$
    for all $y \in T_\ell$ ($m_{y,t} \ge p_\ell > 0$), so
    \[
      \frac{m(N_\ell^{\mathrm{new}})}{m(N_\ell^{\mathrm{old}})}
      \le 1 + \frac{\sum_{y \in T_\ell} b_{y,t}}{m(N_\ell^{\mathrm{old}})}
      \le 1 + \sum_{y \in T_\ell} \frac{b_{y,t}}{m_{y,t}}.
    \]
    Since $|T_\ell| \le X^{O(1)}$, taking $\log$ gives at most
    $O(J) + C(B G + J) + \sum_{y \in T_\ell} \max_s \bigl(\log(b_{y,s} / m_{y,s}) - C(B G + J)\bigr)_+$.
    Replacing $p_\ell$ by $\ind_{E_\ell}$ at $\ell$'s child-$i$ checkpoint
    stopping time and summing over $\ell$: at most $Z_y$ realized labels
    have $y \in T_\ell^{\mathrm{fin}}$ (even across distinct checkpoint
    times), so~\eqref{eq:twp-stop-tail} on $(Z_y, Y_y)$ with
    $\alpha = C(B G + J)$ bounds the excess by
    $\mathrm{e}^{-C(B G + J)} \sum_y \Exp[Y_y]$. Each realized $\ell'$ has
    $X^{O(1)}$ actors $y' \in T_{\ell'}^{\mathrm{fin}}$, each within $2 B$
    steps in $F_i^{\mathrm{fin}}$ of $\exp(O(B G))$ actors $y$
    (Hypothesis~3), so $\sum_y Y_y \le \exp(O(B G + J)) |W_{j,h}|$. Large
    $C$ and summing over $\le B$ active children and $(j, h)$
    via~\eqref{eq:twp-rf-Wsum} give $O(B (B G + J))\,\Exp[s]$.

  \item \emph{Window-exit cost.} When $\ell = (z, A)$ exits
    \eqref{eq:twp-root-win7} ($r_z \ge s_j + 17 W / 16$ or trial end),
    dropping $p_\ell \log(m(N_\ell) / \beta_A)$ adds at most
    $p_\ell \log_+(\beta_A / m(N_\ell))$ to the net potential drop. Let
    $Z_v^*$ indicate that $v \in A'$ for some realized $(j, h)$-label
    $\ell' = (z', A')$, and put
    $p_{v,t}^* := \Exp[Z_v^* \mid \mathcal{F}_t] = \sum_{\ell' = (z', A') : v \in A'} p_{\ell', t}$
    (by disjointness of $\mathcal{P}_{j-1}$). Every $v \in A$ gives
    $v \in T_{\ell'}$ for each such $\ell'$, so $\ell' \in N_\ell^0 \subseteq N_\ell$,
    $m(N_\ell) \ge p_{v,t}^* \ge p_\ell > 0$, and
    $\beta_A / m(N_\ell) \le |A| \max_{v \in A} (p_{v,t} / p_{v,t}^*)$.
    Using $|A| \le \lceil X^3 \rceil$, replacing $p_\ell$ by $\ind_{E_\ell}$
    at the exit stopping time, summing over $\ell$ (each $v$ appears at
    most $Z_v^*$ times), and applying~\eqref{eq:twp-stop-tail} to
    $(Z_v^*, \ind_{\{v \in S\}})$ with $\alpha = C J$ bounds the $(j, h)$
    exit cost by $O(J)\,\Exp[|W_{j,h}|] + \mathrm{e}^{-C J}\,\Exp[s]$;
    summing over $X^{O(1)}$ pairs $(j, h)$ with large $C$ gives
    $O(J)\,\Exp[s]$.
\end{itemize}
Since $B (B G + J) = o(H)$, this proves~\eqref{eq:twp-root-first-kl}.

\paragraph{Coarser query, mixed graph, and joint reweighting.}
For active child $i$ of position $j$, form the \emph{mixed graph} $M_{j,i}$
on names from $\mathcal{A}_j$ plus a shortcut edge between any two names at
distance $\le 2 B$ in $F_i$. By Hypotheses~2--3, $M_{j,i}$ has log closed
degree and permanent stable rank lag $O(H + B G) = O(H)$. At a proposal in
active child $i$ with endpoint $x$, let $U$ be the closed ball of radius
$C_4 (1+h)^3$ around $x$ in recorded $M_{j,i}$, where $C_4 := 4 C_2 + 5$,
identified with all $(j, h)$-labels $\ell' = (z', A')$ having $z' \in U$.

We verify
\begin{equation}\label{eq:twp-root-NinU}
  (N_\ell)_+ \subseteq U \qquad \text{for every } \ell \in C_+.
\end{equation}
Take $\ell = (z, A) \in C_+$ and $\ell' = (z', A') \in (N_\ell)_+$. Since
$z$ has not reached any checkpoint $i'' > i$, $\ell'$ entered $N_\ell$ at
initialization or at some active child $i' \le i$ ($F_{i'} \subseteq F_i$).
In recorded $M_{j,i}$, $x$ reaches the witnessing $y_0 \in T_\ell$ in
$\le 1$ step, $v_0 \in A$ in $\le 1$ entry edge, $v_1 \in A$ (with
$y \in T_{v_1}$) in $\le 2 C_2 (1+h)^3$ recorded edges of
$G_{j-1}[A] \subseteq \mathcal{A}_j$ (Lemma~\ref{lem:tight-stable-blocks}(2)),
$y$ in $\le 1$ entry edge, $y' \in D_{i'}(y)$ (or $y' = y$) in $\le 1$
step, and $v' \in A'$ (since $\ell' \in U_{y'}$) in $\le 1$ entry edge.
Since $r_{v'} \ge r_x - O(J^3 H) > s_j - W / 8$ and $p_{\ell'} > 0$,
$G_{j-1}[A'] \subseteq \mathcal{A}_j$ is already recorded, reaching $z'$ in
$\le 2 C_2 (1+h)^3$ steps. Total distance is at most
$4 C_2 (1+h)^3 + 5 \le C_4 (1+h)^3$, giving~\eqref{eq:twp-root-NinU}.

At each tested proposal in active child $i$ of position $j$, apply
Lemma~\ref{lem:tight-simul-reweight}(2) (jointly with any posterior signals;
scale nonordinary weights by a fixed constant if sharing with other row
families) with: the all-ones row at weight $\delta_{\mathrm{ord}} := 1/2$,
and for each endpoint $x$, each $h = 0, \dots, O(J)$, and each pre-answer
query set $Q \in \{C, U\}$, the row $\sum_{\ell \in Q} \ind_{E_\ell}$ at
weight $\delta_h := 1 / (16(1+h)^2)$. Total weight is at most
$\frac{1}{2} + 4 \sum_{h=0}^\infty \frac{1}{16(1+h)^2} = \frac{1}{2} + \frac{\pi^2}{24} < 1$,
so at every reached proposal ($N \ge p_*$), whenever query masses are
positive,
\begin{equation}\label{eq:twp-root-qCU}
  q_C(c) \le \frac{16(1+h)^2}{p_*}, \qquad
  q_U(c) \le \frac{16(1+h)^2}{p_*}, \qquad
  q(c) \le \frac{2}{N}.
\end{equation}

\paragraph{Coarser information charge.}
Next we prove
\begin{equation}\label{eq:twp-root-coarse-kl}
  \Exp\Biggl[\sum_{\text{proposals}} \sum_{\text{ends}} \sum_{j, h}
    \sum_{\ell \in U_+} p_\ell\,\mathrm{KL}(q_\ell \| q_U)\Biggr]
  \le O(B J^3 H)\,\Exp[s].
\end{equation}
Grouping $U$ by representative $z \in U$ and setting
$p_{z,j,h} := \Prb(z \in W_{j,h} \mid \mathcal{F}_{t-1}) = \sum_A p_{(z,A)}$,
the KL chain identity gives
\[
  \sum_{\ell \in U_+} p_\ell\,\mathrm{KL}(q_\ell \| q_U)
  = \sum_{z \in U} \sum_{A : p_{(z,A)} > 0} p_{(z,A)}\,\mathrm{KL}(q_{(z,A)} \| q_{z,j,h})
    + \sum_{z \in U : p_{z,j,h} > 0} p_{z,j,h}\,\mathrm{KL}(q_{z,j,h} \| q_U).
\]
Every $z \in U$ is within $C_4 (1+h)^3 = O(J^3)$ mixed steps of $x$, so
$|r_z - r_x| \le O(J^3 H) = o(W)$ and $r_z$ lies in~\eqref{eq:twp-rf-win};
hence the first sum contributes $O(J^3 H)\,\Exp[s]$ overall
by~\eqref{eq:twp-rf-rep}. For the second sum, fix $(j, h)$ with
$\Exp[|W_{j,h}|] > 0$, active child $i$, and an endpoint orientation. Tilt
$(\omega, z)$ by $\Prb(\omega)\,\ind_{\{z \in W_{j,h}(\omega)\}} / \Exp[|W_{j,h}|]$
as in Theorem~\ref{thm:tight-wide-issues} and apply
Lemma~\ref{lem:adv-two-scale}(1) with query $U$ (as a vertex set) on
proposals of active child $i$ in position $j$ and $\emptyset$ elsewhere.
Then $U$ is a clique in $M_{j,i}^{\lceil 2 C_4 (1+h)^3 \rceil}$ (log closed
degree $O((1+h)^3 H)$). Every vertex needed for the radius-$R$ disclosure
guard around $U$ lies within $O(J^3 (R + 2))$ mixed steps of $x$; expanding
shortcuts into $\le 2 B$ edges of $F_i$, every involved vertex (including
intermediates) has rank at least
$a_i - O(J^3 (R + 2)(H + B G)) > \max\{a_i - w_i,\; s_j - W / 4 + O(H),\; s_j - W / 2\}$
by~\eqref{eq:twp-root-scales}, so no new edge of $F_i$, position-$j$ entry
certificate, or prior record can touch it on any continuation; all required
radius-$R$ balls are already final. Lemma~\ref{lem:adv-two-scale}(1) gives
expected KL $O((1+h)^3 H + X / R^{2 + \eta}) = O(J^3 H)$ per $(j, h, i)$
(as $X / R^{2 + \eta} = o(1)$). Multiplying by $\Exp[|W_{j,h}|]$ and
summing over $\le B$ children, two orientations, and all $(j, h)$
via~\eqref{eq:twp-rf-Wsum} yields~\eqref{eq:twp-root-coarse-kl}.

\paragraph{Bounding large conditional probabilities.}
Consider a selected occurrence at a proposal in active child $i$ of
position $j$, with $v \in S$, endpoint $x$, answer $c$, marked block
$A := A_j(v)$ of scale $h$, representative $z \in W_{j,h}$, and
$\ell := (z, A) \in C_+$ (each realized $\ell$ is used at most once per
proposal). Write $u_D := q_D(c)$ and $u_\ell := q_\ell(c)$.

First bound occurrences with $u_\ell > M^3 / p_*$ (scaling $16(1+h)^2$ by
any fixed extra-row-family factor):
\begin{itemize}
  \item If $u_{N_\ell} \le M^2 / p_*$, then $u_\ell / u_{N_\ell} > M$, so
    $\phi(u_\ell / u_{N_\ell}) \ge \frac{1}{4}\log M$ ($r_z$ lies
    in~\eqref{eq:twp-root-win7}). Since
    $\Exp_{c \sim q_\ell}[\phi(q_\ell(c) / q_{N_\ell}(c))] \le \mathrm{KL}(q_\ell \| q_{N_\ell})$,
    dividing~\eqref{eq:twp-root-first-kl} by $\frac{1}{4}\log M$ gives
    $O(H / \log M)\,\Exp[s] = O_{\xi, \tau}(T)\,\Exp[s]$.
  \item Otherwise, call an answer $c$ \emph{bad} for $(x, j, h)$ if some
    $\ell_0 \in C_+$ has $u_{N_{\ell_0}} > M^2 / p_*$. Since
    $C_+ \subseteq (N_{\ell_0})_+ \subseteq U_+$
    (\eqref{eq:twp-root-CinN} and~\eqref{eq:twp-root-NinU}) and
    $0 < u_U \le 16(1+h)^2 / p_*$ (\eqref{eq:twp-root-qCU}), we have
    $u_{N_{\ell_0}} / u_U > M^2 / (16(1+h)^2) \ge M$ for large $X$. By
    Jensen's inequality for $d_0$ in~\eqref{eq:tp-div-jensen} (as in
    Lemma~\ref{lem:tight-local-lik}, keeping the sharp $J^2$ factor),
    \[
      \sum_{\ell' \in U_+} p_{\ell'}\, d_0(u_{\ell'}, u_U)
      \ge m(N_{\ell_0})\, d_0(u_{N_{\ell_0}}, u_U)
      \ge m(C)\, u_{N_{\ell_0}}\, \phi\!\left(\frac{u_{N_{\ell_0}}}{u_U}\right)
      \ge \frac{M^2 \log M}{4 p_*}\, m(C).
    \]
    Meanwhile, the conditional expected count of selected occurrences in
    $C_+$ times $\ind_{\{\text{answer} = c\}}$ is at most
    $m(C) u_C \le 16(1+h)^2 m(C) / p_*$ by~\eqref{eq:twp-root-qCU}, so for
    every bad $c$,
    \[
      m(C) u_C
      \le \frac{64 (1+h)^2}{M^2 \log M}
          \sum_{\ell' \in U_+} p_{\ell'}\, d_0(u_{\ell'}, u_U).
    \]
    Summing over all bad $c$ (using $d_0 \ge 0$ and
    $\sum_c d_0(q_{\ell'}(c), q_U(c)) = \mathrm{KL}(q_{\ell'} \| q_U)$),
    all proposals, both endpoints, and all $(j, h)$ via
    \eqref{eq:twp-root-coarse-kl} bounds this case by
    \[
      O\biggl(\frac{J^2}{M^2 \log M} \cdot B J^3 H\biggr) \Exp[s]
      = O\biggl(\frac{B J^5}{M^2} \cdot \frac{H}{\log M}\biggr) \Exp[s]
      = o(T)\,\Exp[s].
    \]
\end{itemize}

Finally, take selected occurrences with $q_v(c) > M^5 / p_*$ and
$q_\ell(c) \le M^3 / p_*$. If $q_{\beta_A}(c) > M^4 / p_*$, then
$q_\ell(c) / q_{\beta_A}(c) < 1 / M$, costing
$\phi(1 / M) \ge \frac{1}{4}\log M$ on $E_\ell$ (at most once per realized $\ell$
per proposal); dividing~\eqref{eq:twp-rf-label} by $\frac{1}{4}\log M$
gives $O_{\xi, \tau}(T)\,\Exp[s]$. Otherwise $q_{\beta_A}(c) \le M^4 / p_*$;
as $q_{\beta_A}(c)$ is a convex combination of $\{q_w(c) : w \in A\}$ (with
$p_w > 0$), some $w \in A$ has $q_w(c) \le M^4 / p_*$, giving
$\log q_v(c) - \log q_w(c) > \log M$ (all $q_u(c) > 0$ on a
positive-probability path). By Lemma~\ref{lem:tight-root-forest}(2), every
edge of $G_{j-1}[A]$ has its \emph{original} candidate record already
active before this proposal. Applying Lemmas~\ref{lem:adv-oscillation}
and~\ref{lem:adv-edge-info} (using only original candidate occurrences, not
checkpoint copies, so $L_{\max} = \exp(O(H))$), each occurrence spends
$\ge \frac{1}{312} K \log M$ on disjoint group edges out of expected budget
$O(H)\,\Exp[M_1 + s]$, yielding $O(1 / C_1)\,\Exp[M_1 + s]$ with constant
independent of $C_1$. This proves~\eqref{eq:twp-root-bound}.
\end{proof}

\begin{remark}[Physical stars inside active children]\label{rem:twp-root-issuer}
Theorem~\ref{thm:tight-root-labels} applies to either endpoint $x$ obeying
Hypothesis~3. For physical stars inside active children where directed
codes bar an actor from issuing after receiving in the same child, the
\emph{current issuer} $x$ can have received only in strictly earlier active
children ($\le B$ physical edges), so every certified entering member of
$x$'s component obeys Hypothesis~3 (no automatic analogue holds for an
earlier spoke at the \emph{receiver} of the same child). Marking both
nondominant and dominant uniting blocks lets us test the actual issuer
whenever its prior block merges at position $j$.
\end{remark}

\section{Anchor promotions, personal replay, full-width epochs, and ordered child codes}\label{sec:tight-epochs}

This section establishes four epoch-level and coding primitives linking the
promotion, synchronization, and virtual-proxy machinery of
Sections~\ref{sec:tight-promotions} and~\ref{sec:tight-sync-proxy} to the
lower-bound scale $q := \Pow(\sqrt{X/J})$.
We follow the Part~IV standing conventions (with~\eqref{eq:adv-params},
Lemma~\ref{lem:game}, and the rounded $q := \Pow(\sqrt{X/J})$ above), and write
$\log$ for the natural logarithm (matching~\eqref{eq:tp-phi} and
Section~\ref{sec:adv-filters}) unless a base is explicit.
Subsection~\ref{subsec:te-anchor} controls all old-end contacts charged to a
retained merger via a single posterior-triggered signal at its \emph{last}
contact, saving a factor $J$ (Theorem~\ref{thm:tight-anchor-prom}).
Subsection~\ref{subsec:te-replay} proves the scale-$q$ large-set replay using
an auxiliary short-personal-path replay and epoch-integer exclusions, adding
only $O(aT)$ per vertex with $O(TJ)$-bit visibility lists
(Lemma~\ref{lem:tight-personal-replay}).
Subsection~\ref{subsec:te-full-width} specializes to full-width epochs
($W = gq$, $P = \lceil C_P a q \rceil$) with one fixed dyadic piece spacing and
one pressure price $L = \lceil C_L a T \rceil$, proving the common-class, proxy,
clipping, queue, replay, anchor, and large-component bounds for all
$G \le 2X^{0.000001}$ (Theorem~\ref{thm:tight-full-width}).
Subsection~\ref{subsec:te-ordered} implements an ordered-alphabet code on the
parent streams of the last two depths, comparing
$\lceil C_{\mathrm{lbl}} a q J \rceil$-bit child labels on an $O(aq)$ palette
and completing parent-level repetition suppression and small-set closure
(Lemma~\ref{lem:tight-ordered-codes}).

\subsection{Anchor promotions: one pending signal per retained merger}\label{subsec:te-anchor}

In a small terminal group, charging a posterior-triggered signal at every marked
interval of a member loses a factor $J$ on old ends. Here one signal controls
all contacts charged to a joining link of the retained disclosed graph: we
attach it to the anchor of the \emph{last} such contact and transfer high
conditional probability to it at every earlier contact via
Lemma~\ref{lem:adv-oscillation}, even on draws in unrelated positions.

\paragraph{Stream and disclosed-graph setup.}
Fix one terminal stream and stage on the shared weighted physical rank process
of Lemma~\ref{lem:adv-clock}, with stage bottom $s_{\mathrm{st}}$, width $w$,
and overlap $\ell$ obeying $w + \ell \le X / 100$. Set
\begin{equation}\label{eq:te-ap-params}
\begin{gathered}
  g := \lceil J/100 \rceil, \qquad
  T := 2^{\lfloor 0.012 \log_2 X \rfloor}, \qquad
  b := gT, \\
  M := X^{0.0001}, \qquad
  \Lambda := C_3\!\left(1 + \frac{b}{\log M}\right), \qquad
  r' := \lceil T^{0.3} \rceil,
\end{gathered}
\end{equation}
where $C_3 \ge 1$ is fixed and the arboricity ceiling obeys
$2 \le a \le X^{C_{\mathrm{a}}}$ for a fixed $C_{\mathrm{a}} \ge 1$.
Let $W, D_*, P, B_f, R_{\mathrm{ep}}, p_*, B_{\mathrm{ep}}, K_{\mathrm{inh}},
B_* \in [1, X^{C_{\mathrm{p}}}]$ (fixed $C_{\mathrm{p}} \ge 1$) denote the
epoch width, full unclipped rank radius, palette size, position width (in
$g$-rank cells), fresh epoch-word entropy (bits), reciprocal color-draw
point-probability bound, whole-epoch movement budget, per-interval
inherited-position-input color count, and invisible unclipped incidence ceiling.
Assume (through any proposed first stop, including the draw under test):
\begin{enumerate}
  \item \emph{(Intervals and positions.)} Active epochs are tiled by disjoint
    half-open intervals $I = [s_I, s_I + b)$ ($s_I \ge s_{\mathrm{st}}$), each
    inside one physical epoch and composed of whole positions; all active-parity
    positions are disjoint $B_f$-cell rank intervals, each inside one $I$. Per
    member (and across polynomially many streams), there are at most
    $X^{C_{\mathrm{p}}}$ possible intervals, positions, slot records, and holder
    records; let $N_{\mathrm{idx}} \le X^{C_{\mathrm{p}}}$ bound the possible
    intervals per member.
  \item \emph{(Draws, band movement, and arboricity.)} Each ordinary color draw
    has a pre-answer fixed physical issuer and receiver, and each offered color
    has conditional probability at most $1/p_*$ given the observed past. In any
    $h$-cell band ($h \in \{T, B_f\}$), each site issues at most $64 a h$ times
    (e.g.\ Lemma~\ref{lem:adv-clock}(3b)), and along any member's path in one
    color the physical holder changes at most $h$ times ($\le h + 1$ successive
    holders), with no intervening election enabling a new role. Every unordered
    vertex pair has at most $a$ physical copies, and the realized physical
    prefix admits an offline outdegree-$a$ orientation.
  \item \emph{(Epoch words and whole-epoch movement budget.)} Epoch and position
    inputs are actual earlier slots recorded before their words are drawn. The
    original epoch inputs on both sides of an offer share one epoch word,
    constant per physical component. Each fresh epoch word has conditional point
    probabilities at most $2^{-R_{\mathrm{ep}}}$ given the preceding history, with $R_{\mathrm{ep}} \ge
    C_0 J$ for a large fixed $C_0(C_{\mathrm{p}})$ so that
    $X^{2 C_{\mathrm{p}}} 2^{-R_{\mathrm{ep}}/2} \le 1$. In any epoch, at most
    $B_{\mathrm{ep}}$ distinct offered issuing pairs $(x, c)$ (holder, color)
    occur both on behalf of any good unclipped member $v$ and across all
    opportunities supplied by any original epoch-input actor $z$ (e.g.\
    Lemma~\ref{lem:tight-stat-budget}(1) at margin and budget
    $D' \ge \max\{D_* + W + d_0 + 10J, P\}$, giving
    $B_{\mathrm{ep}} = O(P + D')$).
  \item \emph{(Inherited-position-input count.)} Per good member and interval
    $I$, at most $K_{\mathrm{inh}}$ colors admit an \emph{inherited position
    input} at any eligible offer in $I$, including receipts and unchosen offers.
    (Under Lemma~\ref{lem:tight-issuer-offers} with true and physical
    earlier-peer bounds $O(L), O(F_\mu)$ across $O(1)$ groups of $O(TJ)$ cells
    meeting $I$, a distinct epoch input supplies a true earlier peer while a
    personal one needs an issue in the group or a preceding root at the earlier
    physical cut, giving $K_{\mathrm{inh}} = O(L + F_\mu + aTJ)$ up to fixed
    $J$-powers.)
  \item \emph{(Visibility lag and permanent holder links.)} At every completed
    cut, each good member has at most $B_*$ invisible unclipped incidences, and
    every visible unclipped incidence lies within rank distance $C_d b$ of its
    holder (fixed $C_d \ge 1$), while every unclipped incidence obeys
    Lemma~\ref{lem:tight-stat-budget}(2b) at radius $D_*$. Every position-input
    holder reaches the position by its slot; while its use remains possible,
    successive holders carrying the member stay inside the position; and the
    permanent directed holder links $v \to x$ of allowance
    $d_0 := \lceil C_4 J \rceil = O(g)$ from
    Lemma~\ref{lem:tight-issuer-ranks}(1) ($r_x \ge r_v - d_0$) connect each
    member to its present and later holders.
\end{enumerate}

Let $\mathcal{U}$ be the universe of $M_{\mathrm{st}} \ge 1$ potential admission
ordinals of the stage (unused ordinals isolated; actual references use only
assigned ordinals). A leaf-measurable rule (fixed on all stopped histories,
never consulting posteriors) selects pairwise disjoint nonempty \emph{groups} of
size at most $s_{\max} := \lceil X^3 \rceil$, each through its own completed
prefix; set $S$ to their union, $m := |S|$, and $\bar m := \Exp[m]$.
Fix a leaf-measurable set of $m_1$ \emph{chosen contacts} inside the groups (no
cross-group edges), each joining opposite sides of a true first meeting, with at
most one contact per physical draw per group, at most two per member and color,
and only good unclipped incidences through each group's prefix.
Let $G$ be the growing multigraph of chosen links indexed at their
\emph{disclosure} updates, each disclosed by an observed candidate record
giving its endpoints, color, original merger date, and disclosure date, so that
along any path every ordinal sees at most $\mathrm{e}^{C_{\mathrm{cand}} b}$
possible candidate occurrences overall (including unchosen ones, at both
endpoints; fixed $C_{\mathrm{cand}}$ independent of $C_3$); one batch may
disclose many links per group.
Let $F \subseteq G$ be a growing subgraph of retained links released at
disclosure (breaking within-batch ties in a fixed deterministic observed order,
with no intervening draw, and processing each update before any following word
draw), obeying:
\begin{enumerate}
  \item[(G1)] \emph{(Cut-stable blocks.)} At every completed state, each
    component of $F$ lies in a block $K$ of a partition of its group in $G$
    obeying Lemma~\ref{lem:adv-oscillation} at scale $\Lambda$: at any
    observation $t$ and outcome $c$, a gap exceeding $\log M$ in $\log q_v(c)$
    within $K$ forces truncated-quadratic edge energy $\Omega(\Lambda \log M)$
    in $G[K]$ (implicit constant independent of $C_3$).
  \item[(G2)] \emph{(Pre-hit containment up to exceptions.)} Apart from at most
    $D$ exception contacts (which may include all discarded or undisclosed
    chosen links), both endpoints of every chosen contact already share one
    $F$-component \emph{immediately before the original hit}, with candidate
    lists for all its edges already observed before the answer.
\end{enumerate}

At most $m$ further chosen contacts coincide in their group with a joining
update of $F$ (each adds at least one joining link, with at most one chosen
contact per draw per group); exclude these whenever a post-update component is
used in a size comparison. For each remaining (\emph{scored}) chosen contact at
draw $t$, let $C_v(t)$ be endpoint $v$'s $F$-component immediately before $t$,
and call $v$ \emph{old} if
\begin{equation}\label{eq:te-ap-old}
  |C_v(t)| \ge 2\,|C_v(\sigma_v)|,
\end{equation}
where $\sigma_v$ is $v$'s actual position-word draw in the hit color.
(Build $G, F$ on all $m_1$ chosen contacts first, using~\eqref{eq:te-ap-old}
only to select scored contacts so cuts do not shift.)

\begin{theorem}[One pending signal per retained merger]\label{thm:tight-anchor-prom}
In~\eqref{eq:te-ap-params} with Assumptions~1--5 and~(G1)--(G2), fix constants
$C_s > C_d + 2$ and $C_5 > 2(C_s + 3)$, and set $A_e := 2^{C_5 b}$ and
$\delta := 2^{-50X}$.
\begin{enumerate}
  \item \emph{(Joint signal policy and old-end bound.)} There is a joint
    randomized posterior-promotion policy over the finite trial (preserving all
    ordinary chance laws) that enrolls one signal per $(z, I)$ upon stage
    admission and rank $l_I := \max(s_{\mathrm{st}}, s_I - C_s b)$ (truncated at
    $N_I := \min(n, \lfloor 4n\,2^{-l_I} \rfloor)$ and at the provisional stop
    $F_{\mathrm{vol}} \ge 3n$), gives each unused enrolled signal a decision
    node after every subsequent ordinary color draw while the stage stays
    usable, and imposes the permanent demand $r_z \ge s_I + b + d_0$ upon use.
    Each interval $I$ exceeds $N_I\,2^{-C_5 b/2}$ uses with probability at most
    $2^{-C_5 b/2}$, and otherwise incurs rank-volume cost at most
    $4n\,2^{(C_s + 1)b + d_0 - C_5 b/2}$---summing to $o(n)$ volume outside
    $o(1)$ failure probability across polynomially many intervals and streams.
    Moreover, if the trial satisfies
    $\bar m \ge M_{\mathrm{st}}\,2^{-6(w + \ell)} > 0$ (never used as an online
    test), the expected number of scored hits with at least one old end is at
    most
    \begin{equation}\label{eq:te-ap-main}
      O(T + J B_* + \Psi_{\mathrm{low}})\,\bar m
      + O(1/C_3)\,\Exp[m_1 + m],
    \end{equation}
    where the constants are independent of $C_3$ and
    \begin{equation}\label{eq:te-ap-low}
    \begin{aligned}
      \Psi_{\mathrm{low}}
      := \frac{M^4}{p_*}\Biggl[
           & a J T^2 (r' + J) K_{\mathrm{inh}}
             + a J (B_f + 1)^2 (r' + J) P \\
           & + a B_{\mathrm{ep}}\!\left(
                 J\!\left(1 + \frac{D_*}{W}\right)
                 + \frac{b + J + (w + \ell)/r'}{R_{\mathrm{ep}}}
               \right)
         \Biggr].
    \end{aligned}
    \end{equation}
    In particular, whenever $\Psi_{\mathrm{low}} = O(T)$ and $J B_* = O(T)$,
    the bound~\eqref{eq:te-ap-main} reduces to
    \begin{equation}\label{eq:te-ap-clean}
      O(T)\,\bar m + O(1/C_3)\,\Exp[m_1 + m],
    \end{equation}
    with no earlier-peer price multiplier on the leading term. This holds (with
    $\Psi_{\mathrm{low}} = o(T)$) whenever $V = X^{1/2 + o(1)}$,
    $2 \le a \le X^{0.001}$, $B_f \le X^{0.0002}$,
    $W + D_* + P + B_{\mathrm{ep}} \le a V X^{0.00001}$,
    $D_*/W \le X^{0.00001}$, $w + \ell \le V T J^{O(1)}$,
    $p_* \ge c a V / J^{O(1)}$, $R_{\mathrm{ep}} \ge V / J^{O(1)}$,
    $K_{\mathrm{inh}} \le a T J^{O(1)}$, and $B_* = O(T/J)$.

  \item \emph{(Two-sided proxy orientation and optional late first record.)}
    Suppose the stream also satisfies~(P1)--(P4) of
    Lemma~\ref{lem:tight-virtual-proxy} with visible-list log bound $H = b$,
    maximum physical step length $G_{\mathrm{phys}}$ obeying
    $B_f G_{\mathrm{phys}} + G_{\mathrm{phys}} = O(b)$, and proxy batch size
    $s_{\mathrm{pr}}$. Orient each candidate first meeting as $w' \to v$ by
    picking as target $v$ (either side) any member visible at some completed
    state from its position input through the hit (breaking ties by observed
    history), and $w'$ as the other member. Expose $w' \to v$ at the hit via
    past visible lists within weighted distance $2 B_f G_{\mathrm{phys}}$ of
    the corresponding physical endpoint (including the new copy, plus $w'$'s
    ordinary growing visible list if $v$ becomes visible at the hit); expose
    $v \to w'$ immediately if both ends qualify, else at the earlier of a later
    visibility of $w'$ in the common tree or a proxy batch of size
    $s_{\mathrm{pr}}$ (Lemma~\ref{lem:tight-virtual-proxy}).
    Optionally, also include pairs with neither member visible from its
    position input through the hit: wait for the first completed state where
    either becomes visible in the common color tree (requiring good unclipped
    histories through both this registration and the original merger; omitting
    pairs with no such visibility in the group's history), take the
    first-visible member as $v$ and expose $w' \to v$ then (both directions if
    visible together), keeping $w'$'s qualifying proxy registrations at
    completed states \emph{strictly before the original hit}.
    Then all forward and reverse candidate lists have log size $O(b)$ uniformly
    in $C_3$, and the reverse-split blocks of
    Lemma~\ref{lem:tight-virtual-proxy}(3) at scale $\Lambda$ for any fixed
    $\delta_0 \in (0, 1)$ give $F \subseteq G$ obeying~(G1)--(G2) with
    \begin{equation}\label{eq:te-ap-D}
      D \le \delta_0 m_1 + O_{\delta_0}\!\bigl((\Lambda + J(s_{\mathrm{pr}} + B_*)) m\bigr),
    \end{equation}
    where $J(s_{\mathrm{pr}} + B_*) = o(T)$ whenever $s_{\mathrm{pr}}, B_* = o(T/J)$.
\end{enumerate}
\end{theorem}

\begin{proof}
We prove Part~(1) and then verify the proxy-orientation extension in Part~(2).

\paragraph{Proof of Part~(1): last contacts and ordinary decorations.}
For each scored hit with an old end, pick one old end $v$ (fixed ties). If $2^j$
is the least power of two strictly exceeding $|C_v(\sigma_v)|$,
then~\eqref{eq:te-ap-old} gives $2^j \le 2|C_v(\sigma_v)| \le |C_v(t)|$. Charge
the hit to the first joining link $\tau$ of $F$ (in disclosure order, with
fixed within-batch ties) where $v$'s component reaches size at least $2^j$.
Since updates precede any following word draw, $\tau$ lies in a batch strictly
after $\sigma_v$ and strictly before $t$; inspect the completed cut immediately
preceding $\tau$'s entire batch, where $\sigma_v$ has already occurred (needing
no cut inside the batch tie order).

Each group has size at most $\lceil X^3 \rceil$, so at most
$\lfloor \log_2 \lceil X^3 \rceil \rfloor = O(J)$ joining links $\tau$ double
$v$'s dyadic component size. If $v$ is invisible in the hit color just before
$\tau$'s batch, charge the hit directly and drop it: by Assumption~5 and degree
at most $2$ per member and color, each $(v, \tau)$ accounts for at most
$2 B_*$ such hits, totaling $O(J B_*) m$ pathwise.

For each remaining scored hit ($v$ visible just before $\tau$'s batch), record
an \emph{ordinary decoration} at $v$: its interval $I$ if $v$'s position input
in the hit color is inherited, or its specific position (determining $I$) if
personal. Each $v$ receives $O(J)$ distinct decorations: just before $\tau$'s
batch, $v$'s current holder $x$ still lies in the position (Assumption~5),
hence in $I = [s_I, s_I + b)$, and visibility gives $|r_v - r_x| \le C_d b$, so
$s_I \in (r_v - (C_d + 1)b, r_v + C_d b)$, leaving $O(1)$ disjoint intervals.
For a personal position $[p_0, p_0 + B_f g)$, $v$ reached $p_0$ by its slot
($r_v \ge p_0$) while $r_v \le r_x + d_0 < p_0 + B_f g + d_0$; since
$d_0 = O(g) = O(B_f g)$, $p_0 \in (r_v - B_f g - d_0, r_v]$, leaving $O(1)$
disjoint positions. By Assumption~1, each decoration uses $O(J)$ bits, so $v$'s
decoration list $\delta_v$ uses $B_{\mathrm{dec}} = O(J^2)$ bits.

For every joining link $\tau$ of $F$ with at least one remaining charged hit,
take its \emph{last} such hit (in chronological order of actual hits) and call
its chosen old end $z$ and containing interval $I_z$ the \emph{anchor} of
$\tau$. For $z \in \mathcal{U}$ and each interval $I$, set
\[
  E_{z, I} := \{z \in S \text{ and } (z, I) \text{ is the anchor of some } \tau\}
\]
(repeated $(z, I)$ share one event). Disjointness of groups and acyclicity of
joining links in each group give at most $m$ joining links, so pathwise
\begin{equation}\label{eq:te-ap-anchor-sum}
  \sum_{z, I} \ind_{E_{z, I}} \le m.
\end{equation}
At every remaining hit charged to $\tau$, both endpoints and $z$ share one
$F$-component immediately before the hit: both chosen ends lie in $\tau$'s
component strictly before the hit (even in multi-link batches), $F$ only grows,
and~(G2) places both endpoints in one pre-hit $F$-component.

\paragraph{Joint signal policy and rank-volume cost.}
Fix the selected groups, $G$, $F$, tie orders, and leaf-measurable events
$E_{z, I}$ on all stopped leaves before choosing the policy (never consulting
posteriors). Apply Lemma~\ref{lem:tight-post-prom}(1)--(3) with
$A_e = 2^{C_5 b}$ and $\delta = 2^{-50X}$: enroll $(z, I)$ upon stage admission
and rank $l_I$ (truncated at $N_I$ enrollments and $F_{\mathrm{vol}} \ge 3n$),
and grant every unused enrolled signal a decision node after every subsequent
ordinary color draw while the stage stays usable (available set fixed before the
answer; append a dummy decision node on a stopping answer if needed). On use,
impose $r_z \ge s_I + b + d_0$ and settle all pending demands before another
draw.

By Lemma~\ref{lem:tight-post-prom}(1), each reached enrollment fires with
conditional probability at most $1/A_e = 2^{-C_5 b}$, regardless of intervening
decision nodes. As in Lemma~\ref{lem:tight-issuer-ranks}(1b) and
Lemma~\ref{lem:tight-post-prom}(4) (\eqref{eq:tp-post-vol}), each interval $I$
exceeds $N_I\,2^{-C_5 b/2}$ uses with probability at most $2^{-C_5 b/2}$ and
otherwise costs at most $N_I\,2^{-C_5 b/2}\,2^{s_I + b + d_0} \le
4n\,2^{(C_s + 1)b + d_0 - C_5 b/2}$ in rank volume; since $C_5 > 2(C_s + 3)$
and $b \gg d_0$, summing over polynomially many intervals and streams gives
$o(1)$ failure probability and $o(n)$ volume.

Whenever $E_{z, I_z}$ occurs with $(z, I_z)$ the anchor of $\tau$ (before the
provisional stop), $(z, I_z)$ is already enrolled before $\tau$'s batch
(admitted, with $r_z \ge s_{I_z} - C_d b > s_{I_z} - C_s b$ by visibility) and
stays unused and eligible at every remaining hit charged to $\tau$ through its
last hit: an earlier use would settle $r_z \ge s_{I_z} + b + d_0$, forcing
every present or later holder $x$ of $z$ to obey $r_x \ge s_{I_z} + b$ and
precluding $\tau$'s last hit in $I_z$, as would an earlier stage departure.
All probabilities below refer to this single policy-equipped trial.

\paragraph{Charging high conditional probabilities.}
Form the decorated rooted prefix components $\widehat{A} = (V_A, r(\widehat{A}),
(\delta_x)_{x \in V_A}, \mathcal{H}(A))$ of $F$ as in
Lemma~\ref{lem:tight-stat-budget}(3) (disclosure-time compatible via
Lemma~\ref{lem:tight-virtual-proxy}(4)), where $\mathcal{H}(A)$ records the
merging links of $F$ in disclosure order with within-batch indices and original
hit dates. Because each candidate record specifies its endpoints and original
and disclosure dates, merging two old histories along a prescribed candidate
link uniquely determines the new $\mathcal{H}$ with no extra history entropy.
With $H_{\mathrm{cand}} = O(b)$ and $B_{\mathrm{dec}} = O(J^2) = o(b)$,
Lemma~\ref{lem:tight-stat-budget}(3b) (\eqref{eq:tp-stat-edge}, \eqref{eq:tp-stat-root})
bounds the expected total prior-edge and rooted-component $\phi$-charges by
$O(b)\,\Exp[m_1 + m]$ and $O(b)\,\bar m$ (constants independent of $C_3$),
where $\phi(x) = \log x + 1/x - 1$.

Consider a remaining scored hit at an ordinary draw $t$ with outcome $c$,
charged to $\tau$ with anchor $(z, I_z)$ and lying in realized pre-draw
component $\widehat{A}$ with root $r = r(\widehat{A})$. Let
$q, q_{\widehat{A}}, q_r, q_z, q_e$ be the conditional laws of draw $t$ given
$\mathcal{F}_{t-1}$, and further given $\widehat{A}$, $\{r \in S\}$,
$\{z \in S\}$, and $e := E_{z, I_z}$, respectively. Suppose
$q_{\widehat{A}}(c) > M^4 q(c)$:
\begin{itemize}
  \item \emph{Case 1: $q_e(c) > M q(c)$.} Charge the eligible signal
    $e = (z, I_z)$. Averaging Lemma~\ref{lem:tight-post-prom}(3)
    (\eqref{eq:tp-post-count}) over disjoint reached enrollment nodes via Bayes'
    rule (since $e$ implies enrollment before any hit charged to $\tau$), the
    expected count of eligible post-enrollment outcomes with $q_e(c) > M q(c)$
    is at most
    \[
      \left(1 + \frac{1 + \log A_e}{\phi(M)}\right)\Prb(e)
      + \frac{\delta}{\phi(M)}.
    \]
    Each $(z, I)$ is charged at most once per draw (disjoint groups, $\le 1$
    chosen contact per draw per group). As $\log A_e = O(b)$,
    $\phi(M) = \Theta(\log M) = \Theta(J)$, and
    $M_{\mathrm{st}} N_{\mathrm{idx}} \delta / \phi(M)
    \le M_{\mathrm{st}} X^{C_{\mathrm{p}}} 2^{-50X} \ll M_{\mathrm{st}}
    2^{-6(w + \ell)} \le \bar m$, summing via~\eqref{eq:te-ap-anchor-sum} gives
    $O(T)\,\bar m$ expected hits.

  \item \emph{Case 2: $q_e(c) \le M q(c)$ and $q_z(c) > M^2 q(c)$.} Then
    $q_e(c)/q_z(c) < 1/M$, so $\phi(q_e(c)/q_z(c)) \ge \phi(1/M) =
    M - 1 - \log M = \Omega(\log M)$. Setting $p_e := \Prb(E_{z, I_z})$ and
    $p_z := \Prb(z \in S)$, Lemma~\ref{lem:tight-post-prom}(5)
    (\eqref{eq:tp-mem-kl}) bounds the expected total $\phi(q_e/q_z)$ charge of
    $(z, I_z)$ by $p_e \log(p_z / p_e)$. Applying
    $x \log(1/x) \le x \log N_{\mathrm{idx}} + (\mathrm{e} N_{\mathrm{idx}})^{-1}$
    (from $\max_{u > 0} u \log(1/u) = \mathrm{e}^{-1}$) to $x = p_e / p_z$ and
    summing via~\eqref{eq:te-ap-anchor-sum} yields
    \[
      \sum_{z, I} p_e \log\frac{p_z}{p_e}
      \le (\log N_{\mathrm{idx}}) \sum_{z, I} p_e
          + \sum_{z, I} \frac{p_z}{\mathrm{e} N_{\mathrm{idx}}}
      \le \bigl(\log N_{\mathrm{idx}} + \mathrm{e}^{-1}\bigr)\bar m
      = O(J)\,\bar m.
    \]
    Dividing by $\Omega(\log M) = \Omega(J)$ contributes $O(1)\,\bar m$.

  \item \emph{Case 3: $q_z(c) \le M^2 q(c)$.} If $q_r(c) \le M^3 q(c)$, then
    $q_{\widehat{A}}(c)/q_r(c) > M$, giving
    $\phi(q_{\widehat{A}}(c)/q_r(c)) = \Omega(\log M)$. Otherwise
    $q_r(c) > M^3 q(c)$, so $\log q_r(c) - \log q_z(c) > \log M$ inside a
    pre-draw block $K$ of $G$ containing $\widehat{A}$; by~(G1) and
    \eqref{eq:adv-edge-energy}, $K$ incurs $\Omega(\Lambda \log M) =
    \Omega(C_3(b + \log M))$ in prior-edge $\phi$-charges. Since each group has
    at most one hit per draw and disjoint blocks,
    \eqref{eq:tp-stat-root} and~\eqref{eq:tp-stat-edge} bound Case~3 in
    expectation by
    \[
      O\!\left(\frac{b}{\log M}\right)\bar m
      + O\!\left(\frac{b}{\Lambda \log M}\right)\Exp[m_1 + m]
      = O(T)\,\bar m + O(1/C_3)\,\Exp[m_1 + m],
    \]
    with constants independent of $C_3$.
\end{itemize}
(Here $E_{z, I_z}$ need not be stored in $\widehat{A}$; only their joint
realization on the charged path is used.)

\paragraph{Counting low conditional probabilities.}
Before the answer of an ordinary draw $t$, for each possible pre-draw decorated
rooted component $\widehat{A}$, let $\mathcal{L}_t(\widehat{A})$ list each
offered color $c$ \emph{once} if the two opposite pre-draw parts of $c$ contain
members $v, w' \in V_A$ with recorded actual epoch inputs, matching epoch words,
and current good unclipped roles, and one distinguished member $v$ (either side)
carries the matching decoration in $\delta_v$ (marked interval $I$ if inherited,
specific marked position if personal). Thus $\mathcal{L}_t(\widehat{A})$ is
determined by $(\mathcal{F}_{t-1}, \widehat{A})$ and lists every remaining
scored hit at $t$ for its realized $\widehat{A} \in \widehat{\mathcal{R}}_{t-1}$.
With $p_{\widehat{A}} := \Prb(\widehat{A} \in \widehat{\mathcal{R}}_{t-1} \mid
\mathcal{F}_{t-1})$ and $q(c) \le 1/p_*$,
\[
  \sum_{\widehat{A}:\, p_{\widehat{A}} > 0} p_{\widehat{A}}
    \sum_{\substack{c \in \mathcal{L}_t(\widehat{A}) \\
                    q_{\widehat{A}}(c) \le M^4 q(c)}} q_{\widehat{A}}(c)
  \le \frac{M^4}{p_*}\,\Exp\!\left[
        \sum_{\widehat{A} \in \widehat{\mathcal{R}}_{t-1}}
          |\mathcal{L}_t(\widehat{A})|
        \,\middle|\, \mathcal{F}_{t-1}
      \right].
\]
Summing over $t$ in expectation reduces matters to bounding
$\Exp\bigl[\sum_t \sum_{\widehat{A} \in \widehat{\mathcal{R}}_{t-1}}
|\mathcal{L}_t(\widehat{A})|\bigr]$. Retrospective charging and the offline
orientation act purely on realized paths.

Define \emph{paid epoch slots} on $F$ (at disclosure updates) as in
Lemma~\ref{lem:tight-stat-budget}(2a) with threshold $r' = \lceil T^{0.3} \rceil$:
at an epoch-word draw, pay once per pre-draw $F$-component $C$ of size
$|C| \ge r'$ containing a member registered at the drawing actor whose epoch
word matches an earlier epoch word drawn at a \emph{different} actor for a
member of $C$ in the same epoch (actual earlier registration). With log
candidate count $O(b)$,
$h_0 := \log(M_{\mathrm{st}} / \bar m) \le 6(w + \ell)\log 2 = O(w + \ell)$,
point probabilities $\le 2^{-R_{\mathrm{ep}}}$, and active-draw and prior-slot
counts $\le X^{C_{\mathrm{p}}}$ (so the exponential remainder in
Lemma~\ref{lem:adv-comp-info}(2) is $O(1)$),
Lemma~\ref{lem:tight-stat-budget}(2a) (\eqref{eq:tp-paid-slots}, applied to
disclosure-time $F$) bounds the total number $N_{\mathrm{pay}}$ of paid
slot-component pairs by
\begin{equation}\label{eq:te-ap-paid}
  \Exp[N_{\mathrm{pay}}]
  = O\!\left(\frac{b + J + (w + \ell)/r'}{R_{\mathrm{ep}}}\right)\bar m.
\end{equation}
Next, call an option witnessed on the issuing side by $w'$ \emph{exceptional} at
$w'$ if $\lfloor \log_2 |C_{w'}| \rfloor$ changed strictly between $w'$'s
epoch-input word draw and the offer. Processing simultaneous batch links against
the same preceding cut (where $w'$'s holder lies in the epoch and $w'$ lies
within rank radius $D_*$), Lemma~\ref{lem:tight-stat-budget}(2b) gives each
$w' \in S$ at most $O(J(1 + D_*/W))$ distinct exceptional epochs across all
colors (including unchosen offers).

On a realized path, fix an offline outdegree-$a$ orientation of the physical
prefix and one witness pair $(v, w')$ in $\widehat{A}$ for each
$(t, c) \in \mathcal{L}_t(\widehat{A})$ (the $\widehat{A} \in
\widehat{\mathcal{R}}_{t-1}$ are vertex-disjoint):
\begin{itemize}
  \item \emph{Distinguished $v$ issuing.} Fix $v \in S$, one of its $O(J)$
    marked bands ($h = T$ inherited, $h = B_f$ personal), and a qualifying color
    $c$. By Assumption~2, $v$ has at most $h + 1$ issuing holders in the band,
    each making at most $64 a h$ proposals, giving $O(a h(h + 1))$ options per
    $(v, \text{band}, c)$.

  \item \emph{Distinguished $v$ receiving; copy oriented out of receiver.} Fix
    $v$, a marked $h$-cell band, and $c$. At most $h + 1$ receiving actors $y$
    of $v$ occur, each with outdegree at most $a$, giving at most $a(h + 1)$ options per
    $(v, \text{band}, c)$.

  \item \emph{Distinguished $v$ receiving; copy oriented out of issuer $x$,
    opposite epoch exceptional or paid.} If exceptional at $w'$, charge
    $(w', \text{epoch})$: Assumption~3 gives $\le B_{\mathrm{ep}}$ offered
    issuing pairs $(x, c)$ for $w'$ in that epoch, and each $x$ has outdegree
    $\le a$, yielding $O(a B_{\mathrm{ep}} J(1 + D_*/W)) m$ options total.
    Otherwise, if $w'$'s epoch-input slot was paid at its pre-slot component
    $C$, charge that payment: by Assumption~3 at the original epoch-input actor
    (still carried in its entering part), $\le B_{\mathrm{ep}}$ issuing pairs
    $(x, c)$ are supplied in that epoch, each $x$ has outdegree $\le a$, and by
    monotonicity of $F$ all of $C$ lies in one $\widehat{A} \in
    \widehat{\mathcal{R}}_{t-1}$ at any later draw (billing each copy and color
    at most once to that payment), giving $\le a B_{\mathrm{ep}} N_{\mathrm{pay}}$
    options total.

  \item \emph{Distinguished $v$ receiving; copy oriented out of issuer $x$,
    opposite epoch neither exceptional nor paid.} Fix $v$, a marked $h$-cell
    band, $c$, and one of the $\le h + 1$ receiving actors $y$ of $v$ there. The
    band lies in one epoch, so $v$'s epoch word in $c$ is fixed and the pre-draw
    components $C_v(t)$ form an increasing chain. We claim only $O(r' + J)$
    distinct opposite epoch inputs occur at $(v, \text{band}, c, y)$. At each
    offer $t$ with opposite witness $w'$, $w'$'s epoch-input slot component lies
    in $C_v(t)$ and shares its dyadic range $[2^j, 2^{j+1})$ (not exceptional).
    For $2^j \ge r'$, two distinct opposite epoch inputs (distinct actors, same
    epoch) would have slot components of size $\ge 2^j$ inside the single
    largest $C_v(t)$ of size $< 2^{j+1}$, so they would intersect; by
    monotonicity of $F$, the earlier witness already lay in the later slot's
    component, with both words equal to $v$'s, making the later slot paid---a
    contradiction. Hence each of the $O(J)$ ranges with $2^j \ge r'$ yields at
    most one input. Across all ranges with $2^j < r'$, every witness $w'$ lies
    in the single largest $C_v(t)$ of size $< 2r'$ and has a unique epoch input
    in $(c, \text{epoch})$, yielding at most $2r' - 1$ inputs. Each of these
    $O(r' + J)$ inputs has $\le h + 1$ issuing holders $x$ in the band, and each
    $(x, y)$ has $\le a$ copies (Assumption~2), giving $O(a(h + 1)^2(r' + J))$
    options per $(v, \text{band}, c)$.
\end{itemize}
Summing over the $O(J)$ marked bands per $v$ gives $O(a J (h + 1)^2 (r' + J))$
times the qualifying color count: $(h, \text{colors}) = (T, K_{\mathrm{inh}})$
when inherited (Assumption~4), and $(B_f, P)$ when personal (restricted to that
single position). Adding the exceptional-epoch and paid-slot totals, taking
expectations via~\eqref{eq:te-ap-paid}, and multiplying by $M^4 / p_*$ gives
$O(\Psi_{\mathrm{low}})\,\bar m$. Combining with $O(J B_*)\,\bar m$ and the
high-ratio cases proves~\eqref{eq:te-ap-main}.
In the stated specialization (with $M^4 T^{3.3}/V = X^{-0.46 + o(1)}$ and
$M^4 T^{0.7} = X^{0.0088 + o(1)}$), the three terms of~\eqref{eq:te-ap-low} are
at most $a M^4 T^{3.3} J^{O(1)}/V \le X^{-0.459 + o(1)}$,
$a M^4 B_f^2 T^{0.3} X^{0.00001 + o(1)} \le X^{0.00541 + o(1)}$, and
$a M^4 T^{0.7} X^{0.00002 + o(1)} \le X^{0.00982 + o(1)}$, all $o(T)$, giving
$\Psi_{\mathrm{low}} = o(T)$ and~\eqref{eq:te-ap-clean}.

\paragraph{Proof of Part~(2): two-sided proxy orientation and late first record.}
Keep~(P1)--(P4) of Lemma~\ref{lem:tight-virtual-proxy} with $H = b$, retaining
for each candidate first meeting its old parts and both actual inputs. If $v$
was visible at some completed state from its position input through the hit,
every holder of $v$ in that span lies within weighted distance
$B_f G_{\mathrm{phys}}$ of $v$'s hit endpoint, hence within
$2 B_f G_{\mathrm{phys}}$ of $w'$'s hit endpoint including the new copy.
Requiring $v$ to have genuinely preceded the draw in its old part, $w'$ has
$\operatorname{poly}(X)$ historical holders across all colors, each with at most
$2^{O(G_{\mathrm{phys}})}$ incident copies, and the closed ball of radius
$2 B_f G_{\mathrm{phys}}$ has log size $O(B_f G_{\mathrm{phys}} + J)$
by~\eqref{eq:tsp-ball} (even with arbitrarily many receipts). With past visible
lists of log size $O(b)$ (plus $w'$'s growing visible list if $v$ becomes
visible on the hit), $w'$'s forward list has log size
$O(b + B_f G_{\mathrm{phys}} + G_{\mathrm{phys}} + J) = O(b)$. If both ends
qualify, $v \to w'$ is exposed at once; otherwise a later visibility of $w'$ in
the common tree enters $v$'s growing list of log size $O(b)$, or a proxy batch
of Lemma~\ref{lem:tight-virtual-proxy}(2) fires first.

In Lemma~\ref{lem:tight-virtual-proxy}(2), an $s_{\mathrm{pr}}$-set of distinct
colors gives tuples of distinct coordinate members $w'$ with qualifying
registrations strictly before their original mergers with $v$. Each $w'$ follows
its unclipped path to its merger with $v$ and then $v$'s unclipped path to the
last merger in that color---total length $O(D_*)$ regardless of which side
received. The initial selection (Lemma~\ref{lem:tight-virtual-proxy}(2a)) uses
only visibility of $w'$ at registration and pairwise first-meeting positions,
not visibility of $v$, and subsequent word comparisons and directed demands use
these same paths and registrations. Thus $\mathcal{L}(v)$ keeps log size $O(b)$
uniformly in the provisional cap and $C_3$. In
Lemma~\ref{lem:tight-virtual-proxy}(3), visibility of $w'$ just before the hit
gives immediate disclosure and later visibility gives disclosure no later than
that update, with candidate records present from the hit onward;
hence~(G1)--(G2) and~\eqref{eq:te-ap-D} hold.

Under the optional late-first-record rule, $w' \to v$ at first visibility in the
common tree lies in $w'$'s ordinary growing visible list of log size $O(b)$
(and $v \to w'$ if simultaneous), and the batch proof uses the same paths
through the original mergers (qualifying registrations of $w'$ remain strictly
pre-hit). Any chosen link still lacking a first visibility or reverse address at
the group's end has an invisible endpoint there ($\le 2 B_* m$ links total). For
any retained crossing $e = (w_e \to v)$ with hit update $t_e$, registration
update $q_e \ge t_e$, disclosure update $r_e \ge q_e$, and last pre-hit
visibility $u_e < t_e$ of $w_e$, $w_e$ is invisible in $c_e$ at every completed
state strictly between $u_e$ and $r_e$ (neither endpoint is visible on
$[t_e, q_e)$; if $w_e$ becomes visible at $q_e$, either $w_e$ is first,
contradicting the choice of $v$, or both are simultaneous, giving $r_e = q_e$;
visibility on $(q_e, r_e)$ would disclose $e$). Thus the growth-crossing bound
$O((1 + B_*) J m)$ stands. In any nested chain of non-growth crossings into $v$
(Lemma~\ref{lem:tight-virtual-proxy}(3)) with largest original hit update $t_*$,
no retained chain edge is disclosed strictly before $t_*$ (same connection via
the common proxy anchor $z$). Just before $t_*$, earlier \emph{registered} edges
($q_e < t_*$) are unlisted in $\mathcal{L}(v)$ with $z$ registered strictly
before $t_e$, giving $< s_{\mathrm{pr}}$ colors ($\le 2(s_{\mathrm{pr}} - 1)$
links) by completed prior batches; earlier \emph{unregistered} edges
($t_e < t_* \le q_e$) have $v$ good, unclipped, and invisible in their color
($\le 2 B_*$ links); and $t_*$ adds $\le 2$ links. Thus each chain has
$O(s_{\mathrm{pr}} + B_*)$ links, preserving~\eqref{eq:te-ap-D} and~(G1)--(G2).
\end{proof}

\subsection{Short personal paths in the large-set replay}\label{subsec:te-replay}

At a true merger, an old member may have entered the current epoch as its own
actor. Over all epochs, personal issues are too numerous for the standard
high-moment replay used on two inherited sides. We add an auxiliary replay in
the physical graph around proposed copies, with much shorter list addresses;
when a vertex has only a small component in this auxiliary contact graph, epoch
integers limit its interacting epochs. Crucially, both endpoints are inspected
\emph{before} choosing a color.

\paragraph{Replay setting.}
Work on one stage and stream through a possible first stopping draw in a finite
trial. Fix $\tau \in (0, 0.012]$ and $\varepsilon_0 \in (0, \tau/60)$ (default
$\tau = 0.012$), and set
\begin{equation}\label{eq:te-pr-params}
  q := \Pow(\sqrt{X/J}), \qquad
  T := 2^{\lfloor \tau \log_2 X \rfloor}, \qquad
  t := \lceil X^3 \rceil, \qquad
  M_{\mathrm{pr}} := X^{\tau / 60},
\end{equation}
and a scale factor $V \in [1, J]$, putting $T' := T V$ (default $V = 1$). Let
$\mathcal{D}$ be a finite set of $O(J)$ real band labels $d \ge 1$ with weights
$\alpha_d \in (0, 1]$ satisfying
\begin{equation}\label{eq:te-pr-alpha}
  \alpha_{\min} := \min_{d \in \mathcal{D}} \alpha_d \ge X^{-\tau / 120},
  \qquad
  \Sigma_1 := \sum_{d \in \mathcal{D}} \frac{1}{d \alpha_d}
\end{equation}
(default single-band: $\mathcal{D} = \{1\}$, $\alpha_1 = 1$, so
$\alpha_{\min} = \Sigma_1 = 1$). Fix ceilings $a \ge 2$ and $G \ge g$ (with
$g = \Theta(J)$) obeying
\begin{equation}\label{eq:te-pr-ceilings}
  \frac{a}{\alpha_{\min}} \le X^{59\tau / 60 - \varepsilon_0},
  \qquad
  g \le G \le X^{\tau / 4 - \varepsilon_0}
\end{equation}
(at $\tau = 0.012$, $59\tau/60 = 0.0118$ and $\tau/4 = 0.003$, covering
$a \le X^{0.01}, G \le X^{0.001}$ for $\alpha_{\min} = 1$, and
$a \le X^{0.001}, G \le X^{0.0001}$ for $\alpha_{\min} \ge X^{-0.0001}$). Assume:
\begin{enumerate}
  \item \emph{(Epochs, thinned per-band issues, and physical graph.)} The stage
    has $u$ active half-open epochs of width $W = g U$ from a contiguous
    width-$W$ partition (all consecutive or single parity, so distinct
    same-parity epochs are separated by at least $W$ ranks), with
    $U \in [q X^{-\tau / 120}, C_U q]$ and $u \le C_u T q / U$ for fixed
    $C_U, C_u \ge 1$ (e.g.\ $U = q / s_*, u = T s_*$ for
    $1 \le s_* \le X^{\tau / 120}$, or $U = q, u = 2T$). Every copy and physical
    step in an epoch stays inside that epoch at both endpoints. For
    $U_{\mathrm{iss}} \in [1, U]$ (default $U$), in each active epoch and band
    $d \in \mathcal{D}$ every site makes at most $C_0 a U_{\mathrm{iss}} / d$
    personal issues of label $d$ (fixed $C_0 \ge 1$). Physical edges persist,
    have rank difference $O(G)$ at settled states, and have growing physical
    $k$-edge balls of log size $O(k G + J)$ (covering degree $2^{O(G)}$ and
    weighted balls of radius $z$ of log size $O(z + J)$ with edge weights
    $\le G$). Stages, epochs, and streams are polynomial in $X$.
  \item \emph{(Palette, band-dependent menus, and veto ordering.)} Choices come
    from $P = a q V X^{o(1)}$ colors. Each proposal $f$ (including unchosen
    offers) carries a recorded pre-answer band label $d(f) \in \mathcal{D}$
    shared by all its offered colors; within each active epoch and color, all
    actual edges and offered options on one true tree share one label
    $d \in \mathcal{D}$. At a proposal $f$ with $d(f) = d$, each offered color
    has conditional point probability at most $1 / p_d$, where
    $p_d := c_1 \alpha_d a q V$ (fixed $c_1 > 0$; thus
    $p_d = \Omega(\alpha_d P)$ if $P = O(a q V)$); put
    $p_{\min} := c_1 \alpha_{\min} a q V$. Per issuer, color, and active epoch,
    the sum of conditional probabilities of issuing that color along any history
    is at most $1/64$. At each proposal, the offered menu (after earlier
    vetoes), $d(f)$, and current personal path lengths are fixed and recorded
    pre-answer, assuming prior test accounting holds.
  \item \emph{(Epoch inputs and inherited-color ceiling.)} In each color, inputs
    entering an active epoch are disjoint true parts with one actor each. At an
    offer, both old parts have unissued roots in the epoch; if selected, the
    issuer transfers its holder role to the receiver and is barred from further
    participation in that color and epoch, with no election supplying another
    opportunity there. Call $v$ \emph{personal} in this epoch and color if its
    entering actor is $v$ itself, and \emph{inherited} otherwise. A still-unused
    input is the old part with its actual actor, all readable pre-answer.
    Surviving inherited inputs of any good member through one epoch use at most
    $L_0 \le X^{0.1}$ colors (including unselected options).
  \item \emph{(Short-path epoch-integer exclusion.)} At each site using an
    active epoch $e$, a fixed integer is assigned in a settled state at or above
    $e$'s bottom before use, and every physical step in $e$ requires equal epoch
    integers. At the later of two assignments in $e$, exclude equality along all
    then-present physical paths of at most $C_1 J D_1$ edges, where
    $D_1 := \lceil X^{3\tau / 4} \rceil$ and $C_1$ is a large fixed constant.
    (Choosing the least unused positive integer in the $(C_1 J D_1)$-edge ball
    takes $O(J D_1 G + J) = o(W)$ and $o(q)$ bits.)
  \item \emph{(True visibility lists.)} Maintain permanent changing-visibility
    lists (Lemma~\ref{lem:adv-discovery}, retaining earlier entries) of log
    length $O(T' J)$, with at most $b_*$ invisible colors per good member at any
    cut. A replay of $l \ge 1$ starts and $m \ge l$ names encodes in
    $O(X l + T' J m)$ bits (including mark positions) and uses only earlier
    discoveries before a draw. Good status does not return within the stage; a
    test may stop following a name once it ceases to be good.
  \item \emph{(Rank closure and holder links.)} Maintain the shared rank closure
    and population comparison of Lemma~\ref{lem:tight-issuer-ranks}(1) (with
    permanent directed holder links of allowance $C_2 J$ from each member to its
    present and later holders, for large fixed $C_2$), letting a personal actor
    be enrolled at epoch entry and forced above the epoch top plus $C_2 J$
    (barring further epoch opportunities carrying it after settlement).
\end{enumerate}

\begin{lemma}[Short personal paths in the large-set replay]\label{lem:tight-personal-replay}
Under Assumptions~1--6 above, set
\begin{equation}\label{eq:te-pr-Trep}
  T_{\mathrm{rep}}
  := T' + T\,\frac{U_{\mathrm{iss}}}{U}\,\frac{\Sigma_1}{V}
\end{equation}
($T_{\mathrm{rep}} = 2T$ in the single-band unthinned case $V = 1$,
$\mathcal{D} = \{1\}$, $\alpha_1 = 1$, $U_{\mathrm{iss}} = U$).
With the two personal-path cutoff rules in the proof (adding $o(1)$ failure
probability and $o(n)$ rank-volume cost across polynomially many epochs, stages,
and streams), simultaneously through every prefix outside a summable
$2^{-\Omega(X)}$ stopped error: if every set $A$ of strictly fewer than $t$ good
members obeys $\excop_{\mathrm{true}}(A) \le D\,|A|$, then every set $S$ of good
members obeys
\begin{equation}\label{eq:te-pr-main}
  \sum_{c, Q} (|Q \cap S| - 1)_+
  \le \bigl(D + b_* + O(a T_{\mathrm{rep}})\bigr)\,|S|,
\end{equation}
where $Q$ runs over the stage's true trees in color $c$; the same bound holds
restricted to any per-vertex color subset $A(v)$
(Lemma~\ref{lem:adv-discovery}(1)). The implicit constant on
$a T_{\mathrm{rep}}$ is independent of the fixed multiplier in $L_0$ (with
$\tau, \varepsilon_0$ and the other menu, width, and address constants fixed),
and the coefficient of $D$ is exactly~$1$.
\end{lemma}

\begin{proof}
Set the upward-rounded personal-path cutoffs
\begin{equation}\label{eq:te-pr-cutoffs}
  D_0 := \lceil X^{\tau / 6} \rceil, \quad
  S_0 := \lceil q X^{-\tau / 12} \rceil, \qquad
  D_1 := \lceil X^{3\tau / 4} \rceil, \quad
  S_1 := \lceil q X^{-5\tau / 12} \rceil,
\end{equation}
and $s_* := \max(1, q / U) \le X^{\tau / 120}$, so $u \le C_u T s_*$ and
$W = g U \in [g q X^{-\tau / 120}, C_U g q]$. By~\eqref{eq:te-pr-ceilings},
$D_1 G = O(X^{\tau - \varepsilon_0}) = o(T)$, so $J D_1 G = o(W)$ and
$J D_1 G + J = o(q)$ (as $\tau \le 0.012$).

\paragraph{Two cutoffs on personal paths.}
For a personal input of $v$ in epoch $e$ and color $c$, its \emph{personal path
length} is the number of physical edges along actual issues carrying $v$ from
$v$ to its current actor in $e$. We enforce that for each $i \in \{0, 1\}$, at
most $S_i$ colors at any $v$ in any $e$ ever have personal path length $> D_i$
during an opportunity.

Upon $v$'s entry to $e = [s_e, s_e + W)$ (before personal action; skipped epochs
have none), enroll both tests $i \in \{0, 1\}$, truncated at
$N_e := \min(n, \lfloor 4n\,2^{-s_e} \rfloor)$ and $F_{\mathrm{vol}} \ge 3n$.
Track actual physical paths from $v$ in $e$ (including its initial personal
issue). When the $S_i$-th color reaches $D_i$ steps, impose the permanent demand
$r_v \ge s_e + W + C_2 J$, checking the inserted copy before acting on its
demands (a stopping draw supplies no second opportunity in cleanup). Each draw
increments at most one such path of $v$, and once settled the holder links bar
any further opportunity carrying $v$ in $e$ (polynomially many holder changes
give $o(F_{\mathrm{vol}})$ link cost by Lemma~\ref{lem:tight-issuer-ranks}(1a)).

Fix $i \in \{0, 1\}$, a reached enrollment of $v$, and an $S_i$-set of colors
($\binom{P}{S_i} \le 2^{O(S_i J)}$ choices). Track the first $D_i$ issues on
each path; the qualifying answer at each draw is fixed pre-answer, with at most
one success per draw. Since receipts preserve holders, at most $D_i + 1$
distinct actors are tested per color, giving predictable sum at most
$S_i(D_i + 1)/64$ (Assumption~2). Lemma~\ref{lem:adv-moment}(2) at $\theta = 2$
bounds reaching $S_i D_i$ successes by
$\exp(S_i(D_i + 1)/64)\,2^{-S_i D_i} = \exp(-\Omega(S_i D_i))$. Because
$S_i J = o(S_i D_i)$ and $D_i S_i / W \ge X^{\tau / 12 - o(1)}$
($D_0 S_0 \ge q X^{\tau / 12}$, $D_1 S_1 \ge q X^{\tau / 3}$), a union bound
gives conditional trigger probability at most $2^{-\omega(W)} \le 2^{-8W}$. By
Lemma~\ref{lem:tight-issuer-ranks}(1b), $(e, i)$ exceeds $N_e\,2^{-4W}$ triggers
with probability at most $2^{-4W}$, and otherwise incurs volume at most
$N_e\,2^{-4W}\,2^{s_e + W + C_2 J} \le 4n\,2^{-3W + C_2 J}$---summably $o(1)$ in
probability and $o(n)$ in volume.

\paragraph{The graph of possible contacts.}
Fix a prefix obeying these cutoffs and a set $S$ of good members. Follow a true
replay discovering a subset of $S$ in discovery order; call a name \emph{active}
from discovery onward (new discoveries activate only for later draws).

At a proposal in epoch $e$ between actors $x$ and $y$, inspect all offered
colors on both sides. For every active personal witness $v$ in an old part with
personal path length $\le D_1$, insert $v$ into both cumulative lists $B_{x, e}$
and $B_{y, e}$, and add an undirected edge between every pair of distinct names
in each updated list, all \emph{before} observing the answer. This yields a
growing graph $\mathcal{P}$ on discovered members of $S$. Each epoch-$e$ edge of
$\mathcal{P}$ comes from two personal paths of length $\le D_1$ and at most two
proposals (possibly in different unchosen colors), witnessed by a path of at
most $2(D_1 + 1)$ physical epoch-$e$ copies (including the current proposal),
all of whose actors share one epoch-$e$ integer.

Call a vertex \emph{reached} in $\mathcal{P}$ once its component has size
$\ge t$. Put $e \in E_v$ if at some proposal $v$ lies in an updated nonsingleton
list $B_{x, e}$ (even if already present) whose $\mathcal{P}$-component still
has size $< t$ \emph{after} that update. We claim that for a fixed $C_3$,
\begin{equation}\label{eq:te-pr-Ev}
  \sum_{v} |E_v| \le C_3 J |S|.
\end{equation}
Partition $\mathcal{P}$'s vertices into the separate old components just before
each component first reaches size $\ge t$, plus all remaining components of size
$< t$ at the end. Every part $U_0$ has $|U_0| < t$, and each insertion of $e$
into $E_v$ puts $v$ in a clique of size $\ge 2$ inside a post-update component
of size $< t$, giving an epoch-$e$ adjacency of $v$ inside $U_0$.

Fix $U_0$ and process its indicated epoch adjacencies in increasing spatial
epoch order, separately per epoch parity (adapting
Lemma~\ref{lem:adv-personal-contacts}). For each epoch $e$ of the chosen parity,
pick a spanning forest $F_e$ of its epoch-$e$ edges in $U_0$; $F_e$ has at least
half as many edges as participating vertices, and each tree shares one
epoch-$e$ integer. Set $R_0 := \lceil C_4 J \rceil$ with $C_4 \ge 16$ (so
$R_0 \ge 4 \log t$). No two distinct vertices of one tree of $F_e$ have distance
$\le 2 R_0$ in $\bigcup_{e' \le e - 2} F_{e'}$: otherwise concatenating
witnessing paths yields $\le 4 R_0 (D_1 + 1) \le C_1 J D_1$ physical copies
(large $C_1$ after $C_4$) all from epochs $e' \le e - 2$. At the later of the
two epoch-$e$ integer assignments (rank $\ge s_e$, settled), walking from that
actor reaches any first missing copy within rank distance $O(J D_1 G) = o(W)$ of
$s_e$, hence strictly above $s_e - W \ge s_{e'} + W$, impossible by rank
monotonicity (Assumption~1). Thus all copies were already present, contradicting
Assumption~4 (no chronological order between epochs is assumed).

Apply Lemma~\ref{lem:adv-reference} on $U_0$ with radius ceiling $R_0$ (uniform
radius $r \in \{1, \ldots, R_0\}$). By
part~(1), each edge of $F_e$ has endpoints sharing a reference after adding
$F_e$ with probability $\ge 1/2$. In any tree $K$ of $F_e$, for any reference
$z$, at most one vertex of $K$ contained $z$ in its radius-$r$ ball
\emph{before} batch $e$ (else earlier distance $\le 2r \le 2 R_0$); since the
vertices of $K$ assigned $z$ after batch $e$ induce a forest, agreeing edges in
$K$ with reference $z$ number at most the vertices of $K$ newly assigned $z$.
Summing over $z, K, e$ and applying Lemma~\ref{lem:adv-reference}(2)
($\le 1 + \log t = O(J)$ references per vertex in expectation) gives
$\frac{1}{2}\sum_e |E(F_e)| = O(J)|U_0|$. Summing over parities and parts $U_0$
proves~\eqref{eq:te-pr-Ev}.

\paragraph{Descriptions, codes, and triple counts.}
We run simultaneous stopped probability bounds over two families of fixed
descriptions (truncating lists at their bounds and stopping if a required name
ceases to be good), extracting codes only from completed histories:
\begin{itemize}
  \item A \emph{true description} is a changing-visibility replay with
    $l \ge 1$ starts and $m \ge l$ names (Assumption~5), optionally giving an
    epoch subset $E_v$ at each discovery with $d_{\mathrm{mk}} := \sum_v |E_v|$.
    Encoding $(|E_v|, E_v)$ adds $O(m + J d_{\mathrm{mk}})$ bits, so a code
    costs $O(F)$ bits where
    \[
      F := X l + T' J m + J d_{\mathrm{mk}}.
    \]

  \item A \emph{short description} has $l' \ge 1$ starts and $m' \ge l'$ names,
    encoded as a directed forest rooted at the $l'$ starts in preorder
    ($O(X l' + m')$ bits, cf.~\eqref{eq:adv-descriptions}). Each vertex $v$
    keeps the append-only list of vertices entering its closed physical
    $2(D_1 + 1)$-edge ball (including the current proposal, fixed order; log
    size $O(D_1 G)$ by Assumption~1). Marks give children's ordinals and are
    closed \emph{before} each answer. Each name $v$ may also carry an
    \emph{ordinal restriction} in the chronological list of proposals where $v$
    is a personal witness of length $\le D_1$ in some offered color (or $\bot$
    for none); every such proposal touches $v$'s $D_1$-edge ball, so the list
    has length $\exp(O(D_1 G))$ and the ordinal is checkable pre-answer. Given a
    true description, choosing the first such proposal at or after $v$ activated
    reconstructs at every draw the exact restriction of the original active
    profile to currently identified members on all earlier proposals, without
    reading the true replay or later answers. Total code cost is $O(F')$ bits,
    where
    \[
      F' := X l' + D_1 G m'.
    \]
\end{itemize}

Count a triple $(x, e, c)$ (actor, epoch, color) on its first qualifying offer
at either endpoint (even if unchosen). Call a witness \emph{low} if inherited or
personal with length $> D_0$; \emph{long} if inherited or personal with length
$> D_1$; \emph{short} if personal with length $\le D_1$; and \emph{brief} if
personal with length $\le D_0$. A short or brief triple is \emph{remote} when
its witness $v \ne x$ (equivalently, $v$ already issued personally in $(e, c)$).
Using current prior identifications, let $N_0, N_1$ count low and long triples
of a true description, $N_E$ count remote short triples with $e \in E_v$, and
$N'_d$ ($d \in \mathcal{D}$) count remote short triples of a short description on
their first qualifying offer at a label-$d$ proposal (ignoring ordinal
restrictions). We claim that outside a summable $2^{-\Omega(X)}$ stopped error
over all codes and $d \in \mathcal{D}$,
\begin{equation}\label{eq:te-pr-triples}
  N_i = O\bigl(u(L_0 + S_i) m + F\bigr) \ (i = 0, 1), \quad
  N_E = O(a U_{\mathrm{iss}} d_{\mathrm{mk}} J + F), \quad
  N'_d = O\!\left(\frac{a u U_{\mathrm{iss}} m'}{d} + F'\right).
\end{equation}
Indeed (cf.\ Lemma~\ref{lem:adv-remote-triples}), each witness's first
appearance in $(e, c)$ in a category supplies one seed: $\le u(L_0 + S_i) m$ for
$N_i$ (Assumption~3 and cutoffs);
$\le \sum_{d \in \mathcal{D}} C_0 a U_{\mathrm{iss}} d_{\mathrm{mk}} / d =
O(a U_{\mathrm{iss}} d_{\mathrm{mk}} J)$ for $N_E$ (Assumption~1, since
$|\mathcal{D}| = O(J)$, $d \ge 1$, and each remote color required a personal
issue of $v$ in $e$); and $\le C_0 a u U_{\mathrm{iss}} m' / d$
for $N'_d$ (by Assumption~2, a remote short option at label $d$ requires an
earlier personal issue of $v$ of label $d$). Later holders in the same category
require an earlier actual issue carrying it (a short path exceeding $D_1$ stays
non-short), and one answer creates at most one successor triple. Thus the count
is at most $\text{seeds} + Z_{\mathrm{iss}}$, where the actual issues
$Z_{\mathrm{iss}}$ on active triples have predictable sum $\le 1/64$ times the
current triple count (Assumption~2, including the triggering offer). Stopping at
$z_* := \lceil \text{seeds} + C F \rceil$ (or $C F'$) gives predictable sum
$\le (2\,\text{seeds} + C F)/64$, so Lemma~\ref{lem:adv-moment}(2) at
$\theta = 2$ bounds failure by $\exp((2\,\text{seeds} + C F)/64)\,2^{-z_*} \le
2^{-z_*/2}$, paying $2^{O(F)}$ (or $2^{O(F')}$) codes and leaving
$2^{-\Omega(X l)}$ (or $2^{-\Omega(X l')}$ per $d \in \mathcal{D}$), summable
over all parameters. Subsequent tests stop if~\eqref{eq:te-pr-triples} fails.

Note also that a direct personal witness ($v = x$) contributes at most $a P$
options total on copies oriented out of $v$ in an offline outdegree-$a$
orientation, with no factor $u$.

\paragraph{Scale-free band-weighted hot test.}
Fix an endpoint ordering $(x, y)$ of each proposal $f$ (also run the reverse),
let $n_f$ count qualifying offered colors on the $y$-side of $f$ (once per
color), and set $\widetilde{w}_f := n_f / \alpha_{d(f)} \ge 0$ (pre-answer
measurable by Assumption~2). Let $\widetilde{h}_f$ be the $k$-th largest weight
among strictly earlier proposals at the same $(x, e)$ ($0$ if fewer than $k$).
For $k > a$ and $A_{\mathrm{hot}} \ge 1$, call $f$ \emph{hot} if
\begin{equation}\label{eq:te-pr-hot}
  0 < \widetilde{w}_f \le A_{\mathrm{hot}} \widetilde{h}_f.
\end{equation}
We use $(k, A_{\mathrm{hot}}) = (8a, 2)$ in the true tests and $(4a, 4)$ in the
short test. In an offline outdegree-$a$ orientation, if $\widetilde{w}_{f'}$
sums to at most $\widetilde{B}$ on copies oriented out of $y$, then
$\widetilde{w}_f$ sums to at most
$(1 + A_{\mathrm{hot}} a / (k - a)) \widetilde{B} = O(\widetilde{B})$ over all
hot copies: at each $(x, e)$, let $f_{\max}$ maximize $\widetilde{h}_f$; at
least $k - a$ of its $k$ certifying earlier proposals are oriented out of $y$
(disjoint across $(x, e)$), so
$\sum_{x, e} \widetilde{h}_{f_{\max}} \le \widetilde{B} / (k - a)$, while the
$\le a$ hot copies oriented out of $x$ in $e$ add at most
$A_{\mathrm{hot}} \widetilde{h}_{f_{\max}}$ each. When
$n_f \in \{0, \ldots, P\}$ are fixed chronologically and
$(k, A_{\mathrm{hot}}) = (8a, 2)$, every nonzero weight lies in
$[1, P / \alpha_{\min}] \subseteq [1, X^{O(1)}]$ (by~\eqref{eq:te-pr-alpha}), so each $(x, e)$ has only
$O(a J)$ non-hot proposals with $n_f > 0$ (after $8a$ occurrences in a dyadic
band $[2^j, 2^{j+1})$, every later one has
$\widetilde{w}_f < 2^{j+1} \le 2 \widetilde{h}_f$). The same $O(\widetilde{B})$
hot-sum bound holds when earlier $n_{f'}$ are \emph{reconstructed} at each
proposal using current information (keeping stored $d(f')$), provided
$\widetilde{B}$ bounds both current weights and the reconstructed certifying
weights at each $f_{\max}$ on copies oriented out of $y$.

\paragraph{The two true tests.}
For a fixed true description, let $n_f$ count currently active brief colors at
$y$ (once per color) and $\widetilde{w}_f := n_f / \alpha_{d(f)}$. The
\emph{first true test} (run with $d_{\mathrm{mk}} = 0$ and with epoch codes)
counts actual outcomes whose chosen color satisfies, pre-answer:
\begin{enumerate}
  \item[(i)] a low witness on both sides; or
  \item[(ii)] in either ordering $(x, y)$, a long witness at $x$ and a brief
    witness at $y$, with $f$ either not hot (for $(8a, 2)$) or having
    $|B_{x, e}| = 1$ (where $B_{x, e}$ collects all active short witnesses seen
    on the $y$-side at $(x, e)$ through $f$, pre-answer).
\end{enumerate}
Using $1 / p_{d(f)} \le 1 / p_{\min}$, its predictable sum is at most
\begin{equation}\label{eq:te-pr-pred1}
  O\!\left(\frac{a N_0 + a(J + D_0) N_1}{p_{\min}}\right):
\end{equation}
for~(i), charge the offline orientation tail ($\le a$ copies per low triple);
for~(ii), non-hot copies contribute $O(a J)$ per long triple $(x, e, c)$, while
in the singleton case cumulative $B_{x, e}$ carries only one brief name $v$ per
$(x, e)$, and for fixed $c$ that name has $\le D_0 + 1$ brief actors $y$, each
joined to $x$ by $\le a$ copies, giving $\le a(D_0 + 1)$ options per long triple
(including unchosen offers).

The \emph{second true test} (for $d_{\mathrm{mk}} \le C_3 J m$) restricts all
short and brief witnesses to $e \in E_v$, counting actual outcomes with either:
(i)~such a restricted short witness on both sides; or (ii)~in either ordering, a
restricted brief option at $y$ on a proposal $f$ that is hot (for $(8a, 2)$)
under restricted brief weights (each evaluated chronologically). Charging the
offline tail via~\eqref{eq:te-pr-triples} and the direct $a P m$ bound gives
total restricted brief weight on copies oriented out of $y$ (and two-short
counts divided by $\alpha_{\min}$) at most $O(a(P m + N_E) / \alpha_{\min})$; as
$n_f / p_{d(f)} = \widetilde{w}_f / (c_1 a q V)$, the hot-test bound yields
predictable sum at most
\begin{equation}\label{eq:te-pr-pred2}
  O\!\left(\frac{a(P m + N_E)}{p_{\min}}\right).
\end{equation}

Apply Lemma~\ref{lem:adv-moment}(2) at $\theta = M_{\mathrm{pr}} = X^{\tau / 60}$
to both tests (stopping at the first excess). Using
$a / p_{\min} = (c_1 \alpha_{\min} q V)^{-1}$, $u \le C_u T s_*$,
$s_*, \alpha_{\min}^{-1} \le X^{\tau / 120}$, $L_0 \le X^{0.1}$,
$S_0 / q \le 2 X^{-\tau / 12}$, $D_0 S_1 / q \le 4 X^{-\tau / 4}$,
$D_0 L_0 / q \le X^{\tau / 6 - 0.4 + o(1)}$, $P = a q V X^{o(1)}$,
$U_{\mathrm{iss}} \le U \le C_U q$, and~\eqref{eq:te-pr-ceilings}, we get
(uniformly in the fixed constant in $L_0$)
\begin{align}
  \frac{M_{\mathrm{pr}} a u}{p_{\min} T}\Bigl(
    L_0 + S_0 + (J + D_0)(L_0 + S_1)
  \Bigr)
  &\le \frac{C_u M_{\mathrm{pr}} s_*}{c_1 \alpha_{\min} q}
    \bigl(S_0 + 2 D_0 S_1 + 3 D_0 L_0\bigr)
  \le X^{-\tau / 20 + o(1)} = o(1),
  \label{eq:te-pr-true1} \\
  \frac{M_{\mathrm{pr}} a (P + a U_{\mathrm{iss}} J^2)}{p_{\min} T}
  &\le \frac{M_{\mathrm{pr}} a}{c_1 \alpha_{\min} T}
    \left(\frac{P}{a q V} + \frac{C_U J^2}{V}\right)
  \le X^{-\varepsilon_0 + o(1)} = o(1),
  \label{eq:te-pr-true2}
\end{align}
plus $M_{\mathrm{pr}} a (J + D_0) / p_{\min} = o(1)$. Hence the penalty
$(M_{\mathrm{pr}} - 1)\Lambda$ is $o(T m + F) = o(F)$ through the testing draw.
Since $\log M_{\mathrm{pr}} = (\tau / 60)\log X = \Theta_\tau(J)$ and
$J d_{\mathrm{mk}} \le C_3 J^2 m = o(T' J m)$, threshold $C F / J$ (large fixed
$C(\tau)$) pays $2^{O(F)}$ codes with failure probability
$2^{-\Omega(F)} \le 2^{-\Omega(X l)}$, summable over
$l \ge 1, m \ge l, d_{\mathrm{mk}} \le C_3 J m$. Simultaneously, both tests
have at most
\begin{equation}\label{eq:te-pr-true-out}
  O(X l / J + T' m)
\end{equation}
successes.

\paragraph{The short test.}
For a fixed short description, at each proposal $f$ form the eligible profile
from \emph{current} short identifications (closing marks pre-answer) and their
ordinal restrictions. Count actual outcomes (either ordering) with two short
sides, or a brief option at $y$ on $f$ hot for $(4a, 4)$, where earlier weights
$\widetilde{w}_{f'} = n_{f'} / \alpha_{d(f')}$ in~\eqref{eq:te-pr-hot} are reconstructed from these same
current identifications, their ordinal restrictions, and the stored path
lengths, labels $d(f')$, and offered options (never reading the current answer
or rescoring past answers).

In an offline outdegree-$a$ orientation, bound the weighted qualifying options
on copies $f'$ oriented out of $y$ (two-short copies, plus current and
certifying reconstructed earlier brief copies at each $f_{\max}$ per $(x, e)$).
Direct options ($v = y$) add weight $\le a P m' / \alpha_{\min}$; currently
identified remote short options add $\le \sum_{d \in \mathcal{D}} a N'_d / \alpha_d$.
Options certified \emph{retrospectively} by a witness $v$ first identified
strictly after $f'$ add, per $d \in \mathcal{D}$, at most
\begin{equation}\label{eq:te-pr-retro}
  O\!\left(\frac{a^2 U_{\mathrm{iss}} D_1 m'}{d}\right)
\end{equation}
label-$d$ options (plus $a P m'$ direct): by the end of $f'$ (including edge
$f'$), a physical path of $\le D_1 + 1$ edges joins $v$ to $x$, all settled
before the proposal first identifying $v$ (strictly after $f'$ and $\le f_{\max}$).
Since $x$ is in epoch $e$ at both $f'$ and $f_{\max}$, rank monotonicity places
$x$ in $e$ at $v$'s identification, putting $v$ within rank distance
$O(D_1 G) = o(W)$ of $e$---at most three possible epochs $e$ for $v$. For remote options
($v \ne y$), in each $v$ makes $\le C_0 a U_{\mathrm{iss}} / d$ personal issues of label $d$
(Assumptions~1--2), each giving $\le D_1$ later short holders $y$ of label $d$,
each with outdegree $\le a$, proving~\eqref{eq:te-pr-retro}.

With point probability $\le 1 / p_{d(f)} = (c_1 \alpha_{d(f)} a q V)^{-1}$,
substituting~\eqref{eq:te-pr-triples} and~\eqref{eq:te-pr-retro} into the
hot-test bound bounds the short test's predictable sum by
\[
  O\!\left(\frac{1}{q V}\left[
    \frac{P m'}{\alpha_{\min}}
    + \sum_{d \in \mathcal{D}}
        \frac{a (u + D_1) U_{\mathrm{iss}} m' / d + F'}{\alpha_d}
  \right]\right).
\]
Using $P = a q V X^{o(1)}$, $\alpha_{\min}^{-1} \le X^{\tau / 120} = o(T)$,
$u U \le C_u T q$, $D_1 U \le C_U D_1 q = o(T q)$, and $|\mathcal{D}| = O(J)$,
the three terms are $o(a T m')$,
$O(a T (U_{\mathrm{iss}} / U)(\Sigma_1 / V) m')$, and
$O(J F' / (q V \alpha_{\min})) = o(F')$, totaling
$O(a T_{\mathrm{rep}} m') + o(F')$ by~\eqref{eq:te-pr-Trep}.
Lemma~\ref{lem:adv-moment}(2) at $\theta = 2$ with threshold
$C(F' + a T_{\mathrm{rep}} m')$ pays $2^{O(F')}$ codes and leaves error
$2^{-\Omega(X l')}$, summable over $l' \ge 1, m' \ge l'$. Since $D_1 G = o(T)$,
$F' = X l' + o(T m')$, giving simultaneously
\begin{equation}\label{eq:te-pr-short-out}
  O(X l' + a T_{\mathrm{rep}} m')
\end{equation}
successes. (All tests~\eqref{eq:te-pr-triples}, \eqref{eq:te-pr-true-out},
and~\eqref{eq:te-pr-short-out} are stopped tests without conditioning.)

\paragraph{Covering all hits of a true description and concluding.}
Fix a completed history passing all tests above and a true description $(l, m)$
of names all remaining good. Build $\mathcal{P}$ and $(E_v)$ on these $m$ names
in discovery order; $\sum_v |E_v| \le C_3 J m$ by~\eqref{eq:te-pr-Ev},
so~\eqref{eq:te-pr-true-out} applies. For any hit with an already-identified
witness on both old sides, pick one per side:
\begin{itemize}
  \item If both are low, \eqref{eq:te-pr-pred1} counts the hit. If both are
    short, they are distinct names entering the same updated $B_{x, e}$: if its
    post-update $\mathcal{P}$-component has size $< t$, both receive $e$ in
    $E_v$ and~\eqref{eq:te-pr-pred2} counts the hit; else both are reached in
    $\mathcal{P}$ and we retain the hit for~\eqref{eq:te-pr-short-out}.
  \item Otherwise orient $(x, y)$ with a long witness at $x$ and a brief witness
    at $y$. If $f$ is not $(8a, 2)$-hot in unrestricted active brief weights, or
    $|B_{x, e}| = 1$ after updating on $f$, \eqref{eq:te-pr-pred1} counts the
    hit. Else every witness of every brief option at $f$ or earlier at $(x, e)$
    lies in $B_{x, e}$, hence in one $\mathcal{P}$-component. If its size after
    $f$ is $< t$, then when $B_{x, e}$ last grew (at or before $f$, already of
    size $\ge 2$ inside a component of size $< t$) every member of $B_{x, e}$
    gained $e \in E_v$;
    thus restricted and unrestricted brief counts coincide at $f$ and all
    earlier proposals at $(x, e)$, so~\eqref{eq:te-pr-pred2} counts the hit. If
    its size is $\ge t$, all these witnesses are reached by $f$, and we retain
    the hit for~\eqref{eq:te-pr-short-out}.
\end{itemize}

On this fixed history, include each of the $m$ names as a start independently
with probability $10 / t$, and close $\mathcal{P}$-edges pre-answer at each
proposal. Keep one mark per first discovery (fixed order), forming a directed
forest of $l'$ starts and $m'$ names encoded in preorder with $2(D_1 + 1)$-ball
ordinals and each name's true ordinal restriction. A child's ordinal may appear
on its parent's ball list before the $\mathcal{P}$-edge, which can only hasten
discovery, while ordinal restrictions keep the reconstructed profile a subset of
the original active profile at every proposal. (If $l' = 0$, $0$ hits are
counted.)

Each reached name lies in a component of size $\ge t$, so it is discovered with
probability $\ge 1 - (1 - 10/t)^t \ge 1 - \mathrm{e}^{-10}$. Any retained
two-short hit is thus counted with probability $\ge 1 - 2\mathrm{e}^{-10} > 1/2$.
For a retained long-brief hot hit at $(x, e)$ with original weighted brief score
$w_{\mathrm{cur}} > 0$, pick $8a$ earlier proposals $f_r$ at $(x, e)$ with
$n_{f_r} / \alpha_{d(f_r)} \ge w_{\mathrm{cur}} / 2$ and one witness per counted
option. By Markov's inequality, each $f_r$ fails to keep half its chosen options
(weight $\ge w_{\mathrm{cur}} / 4$, as $d(f_r)$ is fixed) with probability
$\le 2\mathrm{e}^{-10}$; by a second Markov, strictly more than $4a$ fail with
probability $\le 4\mathrm{e}^{-10}$. Since the reconstructed score obeys
$\widetilde{w}'_f \le w_{\mathrm{cur}}$ and the hitting option survives with
probability $\ge 1 - \mathrm{e}^{-10}$ (giving
$0 < \widetilde{w}'_f \le 4 \widetilde{h}'_f$), the hit is counted with probability
$\ge 1 - 5\mathrm{e}^{-10} > 1/2$. Taking expectations
in~\eqref{eq:te-pr-short-out} ($\Exp[l'] = 10 m / t$, $m' \le m$) bounds
retained hits by $O(X m / t + a T_{\mathrm{rep}} m) = O(a T_{\mathrm{rep}} m)$.
Combining with~\eqref{eq:te-pr-true-out} ($d_{\mathrm{mk}} = 0$ for the first
test, $d_{\mathrm{mk}} \le C_3 J m$ for the second, $T' \le T_{\mathrm{rep}}$),
every true description $(l, m)$ counts at most
\begin{equation}\label{eq:te-pr-total}
  O(X l / J + a T_{\mathrm{rep}} m)
\end{equation}
hits.

Finally, apply Lemma~\ref{lem:adv-discovery} to the true permanent lists
restricted to $S$ (every member of $S$ stayed good throughout), with
$t = \lceil X^3 \rceil$, invisible bound $b_*$, and~\eqref{eq:te-pr-total}
($m = l + u_{\mathrm{mk}}$ gives $A_0 = O(X/J + a T_{\mathrm{rep}})$ and
$A_1 = O(a T_{\mathrm{rep}})$, so $A_0 / t + A_1 = O(a T_{\mathrm{rep}})$). This
yields~\eqref{eq:te-pr-main}, including on the last prefix before a list update
(its single extra hit is absorbed into $O(a T_{\mathrm{rep}})|S|$ for
$|S| \ge 2$), and Lemma~\ref{lem:adv-discovery}(1) extends it to any per-vertex
color subset $A(v)$ (leaving lists and descriptions unrestricted). The
coefficient of $D$ is $1$, and the $O(a T_{\mathrm{rep}})$ constant is
independent of the fixed multiplier in $L_0$.
\end{proof}

\subsection{Full-width epochs with one spacing and one pressure price}\label{subsec:te-full-width}

We now specialize to epochs of width $W = g q = \Theta(\sqrt{X J})$ and palette
size $\Theta(a \sqrt{X/J})$, proving the menu, common-class, proxy, clipping,
queue, earlier-peer, replay, anchor, and large-component estimates conditional on
an external small-set bound and preliminary routing. Physical tree pressure
follows by restricting the preceding true tree bound, and one fixed dyadic piece
spacing replaces future-mask intersection tests and physical visibility queues.

\paragraph{Parameters, arity regimes, and interface.}
Following the Part~IV standing conventions, set
\begin{equation}\label{eq:te-fw-params}
\begin{gathered}
  q := \Pow(\sqrt{X/J}), \qquad U := q, \qquad g := \lceil J/100 \rceil, \qquad
  W := g U, \\
  T := 2^{\lfloor 0.012 \log_2 X \rfloor}, \qquad u := 2T, \qquad
  w := u W, \qquad H := g T, \qquad \beta := \Pow(T^{0.001}), \\
  P := \lceil C_P a q \rceil, \qquad R := \lceil C_R q \rceil, \qquad
  L := \lceil C_L a T \rceil, \qquad h_c := q, \qquad
  \ell := \lfloor g/4 \rfloor,
\end{gathered}
\end{equation}
so $w = o(X)$, $X / W = O(q)$, and $(1 + X / w) L = O(C_L a q)$ (as
$q^2 \ge X / J$). One stream uses a fixed epoch and position parity on the
shared physical rank process (Lemma~\ref{lem:adv-clock}, cap $4X$) with aligned
Mode~I stages of bottom $s$, capacity
$M_{\mathrm{st}} := \min(n, \lfloor 4n\,2^{-s} \rfloor)$, trailing strip $\ell$,
departure maximizer and Hall designations (Lemma~\ref{lem:adv-departure} at
price a fixed multiple of $L$), and rank-volume closure
(Lemma~\ref{lem:adv-volume}), allocated disjointly from other streams. Stream
indices refer to fixed true colors throughout the stage (prior missed
designations excluded directly or absorbed into a fixed eligibility field via
Lemma~\ref{lem:adv-field-pool}). Use stationary-frozen elections
(Lemma~\ref{lem:adv-cooldown}(2)) and the unissued-root rule, each cooldown
group being one active epoch ($\le T$ genuine virtual election changes along any
path).

Arriving proposals have pre-insertion gap $\lambda \ge g$ and share a common
position of $B$ cells of $g$ ranks (only cross-cell proposals are required); the
issuer is the lower endpoint and mergers retain the receiver. Put $G := r g$ for
an integer $r \ge 1$ and assume maximum degree $\le 2^G$ on this subsequence. We
work in \emph{Regime~(F)}:
\begin{equation}\label{eq:te-fw-regime}
  G \le 2 X^{0.000001},
  \qquad
  2^{\lfloor 0.00005 \log_2 X \rfloor} \le B \le X^{0.00018}
  \ \text{($B$ dyadic)},
  \qquad
  2 \le a \le X^{0.00002},
\end{equation}
which covers rounding $X^{0.000001}$ up to a multiple of $g$ (in particular
$G \le g J^{O(1)}$), includes $a \le J^{10000}$ and $a \le X^{\delta_1}$ for
$\delta_1 \in (0, 2 \times 10^{-5}]$, and permits $B \le X^{0.00018}$ for
Subsection~\ref{subsec:te-ordered}.
Give each physical copy truncated weight $j_e := \min\{r, \lfloor \lambda / g
\rfloor\}$ and length $g j_e$, and each virtual election edge length $g$
(polynomial degree). By Lemma~\ref{lem:adv-clock}(5a),(6) (incident weight-$j$
copies number $\le 64 a (4X + 1) 2^{(j+1)g}$ below truncation, and degree is
$\le 2^G$ at truncation), permanent undirected links of allowance a large fixed
multiple of each length cost $o(F_{\mathrm{vol}})$ rank volume and give every
growing closed weighted ball of radius $z$ log size $O(z + J)$ (keeping other
rank demands separate).

Assume preliminary routing delivers only copies with equal epoch headers
(carrying the epoch integer of Lemma~\ref{lem:tight-personal-replay},
Assumption~4) and supplies at each position a fresh $R$-bit word required to
agree on its edges, plus actual pre-word position-input registration (recorded
only after earlier votes, holder links, and rank demands settle; never
retrospectively, though a later eligibility test may disallow it).

\begin{theorem}[Full-width epoch reduction]\label{thm:tight-full-width}
In~\eqref{eq:te-fw-params} under Regime~(F)~\eqref{eq:te-fw-regime}, fix the
absolute constants in acyclic order: first the link/ball constants
(Lemma~\ref{lem:adv-clock}(6)), two-anchor constants $C, C', C''$
(Lemma~\ref{lem:adv-two-anchor}), overlap-gap constant $C_5$, terminal threshold
$\theta$, fixed dyadic piece spacing $d > \theta$ (independent of $X$), calendar
constants (Theorem~\ref{thm:adv-ovl-cuts}), queue constants $C_h, C_A, C_D$
(Lemma~\ref{lem:adv-queues}(6)), proxy constants
$C_{\mathrm{list}}, C_{\mathrm{diam}}$ (for any fixed $\delta_0 \in (0, 1)$,
Lemma~\ref{lem:tight-virtual-proxy}), rank-cut multiplier $C_{\mathrm{cut}}$,
anchor-promotion constants, and personal-replay constants; next any fixed
$C_L \ge 1$ large enough to absorb the $C_L$-independent large-set and clipping
constants; finally $C_P$ large enough after $C_L$ and $d$ (giving
$p_* \ge a q$ uniformly). Equip the stream with:
\begin{itemize}
  \item $H$-rank intervals $I$ tiling each active epoch, separated by physical
    earlier-peer cuts of price $L$ in inactive position gaps (plus one true
    earlier-peer cut of price $L$ per election between active epochs, at
    distinct integer residues across the $O(1)$ streams);
  \item fine pieces of $Q := T / (B \beta)$ allowed-parity visits, equitable
    fixed residues modulo $d$ on $[P]$, and static overlapping-window calendar
    masks (Theorem~\ref{thm:adv-ovl-cuts}) for $s_{\mathrm{sam}} = \Theta(B^2)$
    (rounded to a multiple of $2 J^4$);
  \item ordinary and extended two-anchor marked-slot lists with directed
    synchronizing demands (Lemmas~\ref{lem:adv-two-anchor}
    and~\ref{lem:tight-virtual-proxy}(1)) at full radius
    $D_* := \lceil C(G q + g u + G + J) \rceil$ and local radius
    $D_h := B g Q (1 + h / d) = (H / \beta)(1 + h / d)$;
  \item clipping of each member-color incidence on its $h_c$-th physical holder
    move, declaring a member \emph{bad} (mandatory departure) at
    $\lceil L / 100 \rceil$ clipped colors; and
  \item weighted unit-letter true queues (Lemma~\ref{lem:adv-queues}(6)) with
    $b_{\mathrm{om}} := B^6$, $h_0 := \lceil C_h T \rceil$, $B_q := 64 h_0$,
    $A_q := \lceil C_A G \rceil$, and $D_q := \lceil C_D r H \rceil$.
\end{itemize}
Then, outside a summable $o(1)$ stopped failure probability and $o(n)$ auxiliary
rank-volume cost (plus an arbitrarily small constant fraction of final rank
volume for large $C_{\mathrm{cut}}$):
\begin{enumerate}
  \item \emph{(Menus and issuing weights.)} At every proposal, $\ge c' P / d$
    colors survive (fixed $c' > 0$, even after an extra small fixed fraction of
    deletions before uniform choice), giving $p_* \ge a q$; per issuer, color,
    and epoch, the $j_e$-weighted sum of conditional issuing probabilities is at
    most $1/64$.

  \item \emph{(Physical pressure and earlier peers.)} Whenever true trees obey
    $\excop_{\mathrm{true}}(S) \le L |S|$ on all good sets $S$ after the
    previous update, every spatial-prefix physical partition in one epoch obeys
    $Z_{\mathrm{phys}}(S) \le Z_{\mathrm{true}}(S)$ for all $S$; at the next
    proposal, each good member $v$ has $O(L)$ offered colors with a distinct
    epoch input in a given epoch and $O(L + aT)$ offered colors with an
    inherited position input across any single $H$-rank interval $I$ (either
    role, including unchosen offers). If at most
    $\nu = O(M_{\mathrm{st}}\,2^{-4(w + \ell)})$ names ever become bad in the
    stage, the additive bad-name rank-cut volume charge is
    $O(2^{s + w + \ell} P \nu / L)$, summing to $o(n)$ over polynomially many
    stages.

  \item \emph{(Unrestricted and virtual-proxy common classes.)} On every prefix,
    for any $b_{\mathrm{om}} + 1$ distinct colors, any family of vertices
    sharing one true part (in particular, the old issuing part of one insertion
    per color, unclipped before that insertion) at a specified snapshot per
    color has size $< M_{\mathrm{cc}}$ with
    \begin{equation}\label{eq:te-fw-cc}
      \log_2(2 + M_{\mathrm{cc}})
      = O\!\bigl(J^2 \beta^{1/4}(B G + s_{\mathrm{sam}} J + H / \beta)\bigr)
      = o(H).
    \end{equation}
    Likewise, Lemma~\ref{lem:tight-virtual-proxy} applies with $H = g T$,
    $s_{\mathrm{pr}} = s_{\mathrm{sam}}$, and (optional) two-sided/late-record
    orientation (Theorem~\ref{thm:tight-anchor-prom}(2)): the provisional
    proxy-list cap never triggers, all proxy and ordinary candidate lists have
    log size $O(H)$ (constant independent of $C_{\mathrm{list}}$ and
    $\delta_0$), and~\eqref{eq:te-ap-D} holds with
    $J(s_{\mathrm{sam}} + B_*) = o(T)$.

  \item \emph{(Clipping, weighted true queues, and large-set replay.)} Each
    admission ordinal becomes clipping-bad with probability at most
    $2^{-10(w + \ell)}$ (or $2^{-C' w}$ for any prescribed $C'$ via large
    $C_L$). No weighted queue paid list overflows; true visible rank lag and
    permanent historical visible-list log length are both $O(H)$; and at every
    cut each good member has at most
    \begin{equation}\label{eq:te-fw-Bstar}
      B_* = O\bigl(G J + G + (b_{\mathrm{om}} + 1) J^2\bigr)
          \le X^{0.00108 + o(1)} = o(T)
    \end{equation}
    invisible unclipped incidences ($\le X^{0.0003 + o(1)}$ if
    $B = 2^{\lfloor 0.00005 \log_2 X \rfloor}$). Hence
    Lemma~\ref{lem:tight-personal-replay} applies (with $O(B_* + L/100)$
    invisible and clipped incidences), adding $O(aT)$ per vertex to any
    small-set excess bound $D$ on good sets of size $< \lceil X^3 \rceil$.

  \item \emph{(Anchor promotions and large-component slot projection.)} If epoch
    words also carry $\Theta(q)$ fresh bits, then
    Theorem~\ref{thm:tight-anchor-prom}(1)--(2) holds with
    $\Psi_{\mathrm{low}} = o(T)$, $J B_* = o(T)$, whole-epoch budget
    $O(P + W + D_* + J) = O(a q + q X^{0.000001 + o(1)})$, and old-end bound
    $O(T)\,\bar m + O(1/C_3)\,\Exp[m_1 + m]$. With $r_* := \lceil T^{0.3} \rceil$,
    the large-component position-slot projection costs at most
    $O(a B (D_* + J + (w + \ell)/r_*) / R) = o(T)$ per expected selected member,
    and all roster log sizes $O(r_* H + J)$ are $o(R)$.
\end{enumerate}
\end{theorem}

\begin{proof}
We proceed in acyclic dependency order. Since $B, \beta, T, q$ are powers of two
with $B \beta \ll T \ll q$, the integers $T/B$, $T/(2B)$, $N := U/B$ (positions
per epoch), $Q = T/(B\beta)$ (visits per piece), and $N/(2Q)$ (pieces per epoch)
are powers of two, with $Q \ge X^{0.011808 - o(1)}$
($\ge X^{0.011938 - o(1)}$ if $B = 2^{\lfloor 0.00005 \log_2 X \rfloor}$) and
$N/(2Q) = q \beta / (2T) \gg d$.

\paragraph{Part~(2): physical pressure from true trees and update order.}
In each active epoch, start physical trees from singleton actors on stage names
and add only actual copies of that epoch and stream. For any spatial prefix
ending between positions, every physical tree formed by its copies seen to date
lies inside one true tree of the same color; since merging parts only increases
$(|Q \cap S| - 1)_+$, every single such prefix, set $S$, and history obeys
\begin{equation}\label{eq:te-fw-phys-le-true}
  Z_{\mathrm{phys}}(S) \le Z_{\mathrm{true}}(S),
\end{equation}
retaining old memberships even if a voting winner is disabled or an actor leaves
(this holds per prefix, not summed over epochs).

Tile each active epoch from its bottom by $H$-rank intervals $I$ ($T/B$
positions, $T/(2B)$ allowed-parity visits). Between consecutive $I$, put one
physical earlier-peer cut of price $L$ (Lemma~\ref{lem:adv-rankcut}) in the
inactive position gap: an unissued physical root continues above the cut only if
it crossed its physical part first there, and any site with an earlier peer in a
color is barred from both roles in that color for the rest of the epoch (no
election, replacement, or tree change). Between active epochs, use one true
earlier-peer cut of price $L$ for the election
(Lemma~\ref{lem:adv-cooldown}(2)--(3)). Place both cut families of the $O(1)$
streams at distinct integer residues in their inactive gaps so level multiplicity is $m_{\mathrm{cut}} = O(1)$.

Maintain the induction across each insertion without circularity:
\begin{enumerate}
  \item Assume $\excop_{\mathrm{true}}(S) \le L |S|$ on all good sets $S$ after
    the preceding insertion and good-status updates; only finalized pressure
    decisions apply at the new proposal. For a good member $v$ and a given
    epoch, every offered color with a distinct epoch input had that actor cross
    the entering true election cut before $v$ (at $v$'s crossing or while $v$ is
    still behind, including frozen trees), giving $O(L)$ colors by
    Lemma~\ref{lem:adv-cooldown}(3). If instead $v$ has a personal epoch input,
    a distinct position input in $I$ needs an actual personal issue of $v$ in
    that color: $\le 64 a T$ occurred earlier in $I$
    (Lemma~\ref{lem:adv-clock}(3b)), and otherwise the continuing root was the
    first crosser of $v$'s physical part at the physical cut just before $I$
    (no cut before the first group). Across all offers in $I$ (either role,
    including unchosen offers; skipped uses add none), $v$'s inherited position
    inputs use $O(L + aT)$ colors (cf.\ Lemma~\ref{lem:tight-issuer-offers}).
  \item Test the new edge first for the position, two-anchor, and common-class
    bounds, next for weighted true queues, the external small-set bound, and
    bad-name declarations (including clipping), then invoke
    Lemma~\ref{lem:tight-personal-replay} for $\excop_{\mathrm{true}}(S) \le
    L |S|$ on remaining good sets.
  \item Only now apply~\eqref{eq:te-fw-phys-le-true} to generate rank-cut
    pressure, running all rank closures and crossing batches with this bound
    fixed throughout cleanup (any offer authorized by a cut occurs strictly
    afterward).
  \item At each cut, count \emph{all} earlier crossers of $v$'s part as peers
    (including bad and frozen ones), forcing a good $v$ to the cut upon reaching
    $C_{\mathrm{cut}} L$ earlier peers. In each crossing batch, peel the good
    part $B_0$ first (Lemma~\ref{lem:adv-rankcut}(2)): by~\eqref{eq:adv-peer-sum}
    and~\eqref{eq:te-fw-phys-le-true} (or the true bound), every subset of $B_0$
    has average within-batch peer count $\le 2L$. Starting strictly below
    $C_{\mathrm{cut}} L$, adding $\le 1$ from the new insertion ($0$ during
    cleanup) and $\le 2L$ from peeling $B_0$ before appending bad sites, each
    good vertex ends with $\le (C_{\mathrm{cut}} + 2) L + 1 = O(L)$ total
    earlier peers.
\end{enumerate}
If $\le \nu$ names ever become bad in the stage, then every $S \subseteq V$
obeys $\excop(S) \le L |S| + P \nu$. On any cut $\gamma$'s final crossing set
$A_\gamma^{\mathrm{final}}$, earlier forced requests keep their witnesses
(including in frozen completion), so their count times $C_{\mathrm{cut}} L$ is
at most $2\,\excop(A_\gamma^{\mathrm{final}})$. By
Lemma~\ref{lem:adv-rankcut}(1) (\eqref{eq:adv-cut-vol}, $m_{\mathrm{cut}} = O(1)$),
this gives proportional charge $O(1/C_{\mathrm{cut}}) F_{\mathrm{vol}}$ plus
additive charge $O(2^{s + w + \ell} P \nu / L)$ (summed geometrically over cut
levels up to $s + w + \ell$). For $\nu = O(M_{\mathrm{st}}\,2^{-4(w + \ell)})$,
since $M_{\mathrm{st}} \le 4n\,2^{-s}$ and $P/L = O(C_P q / (C_L T))$, this is
$O(n (q/T) 2^{-3(w + \ell)})$, summing to $o(n)$ over polynomially many stages
(all demands persist across good-status changes; cf.~\eqref{eq:adv-vol-cut-bad}).

\paragraph{Part~(1): fixed residues, calendar masks, and menus.}
Group allowed-parity visits into consecutive pieces of $Q = T/(B\beta)$ visits,
aligned at epoch bottoms and numbered across active epochs ($n_f \le TN/(2Q)$
pieces). Partition $[P]$ equitably modulo $d$, permitting each color only in its
residue's pieces (domain size $\Theta(P/d)$). Apply
Theorem~\ref{thm:adv-ovl-cuts} on canonical windows $[k' h, (k' + 2) h) \cap
[0, n_f)$ (dyadic $1 \le h \le \Pow(n_f)$) with $s_{\mathrm{sam}} = \Theta(B^2)$
a multiple of $2 J^4$ (note $s_{\mathrm{sam}} \gg J^3$), optionally repeating on
per-epoch pieces and overlaying independent fair epoch permissions (retaining a
fixed fraction by Chernoff). Each piece lies in $O(J)$ windows; deleting colors
with probability $1/(C_0 J)$ per window retains at least a quarter of each
residue domain ($\exp(-\Omega(P/d)) \ll X^{-O(1)}$), while any
$s_{\mathrm{sam}}$-set of colors suffers fewer than $s_{\mathrm{sam}}/(1000 C_0 J)$
deletions in a fixed window with probability $\exp(-\Omega(s_{\mathrm{sam}}/J))$,
beating $O(s_{\mathrm{sam}} J + J^3)$ choice bits across a large multiple of
$J^2$ independent windows and leaving $O(J^2)$ passable windows.

Per endpoint, color losses total: $O(L(1 + U/T)) = O(C_L a q)$ from physical
earlier-peer bars; $\le 64 a U = 64 a q$ from own issues
(Lemma~\ref{lem:adv-clock}(3b)); $O(u L) = O(C_L a T^2) = o(a q)$ from true
election bars; $O(L)$ from departure vetoes (Lemma~\ref{lem:adv-departure}(1));
and $O((1 + X/w) L) = O(C_L a q)$ from missed Hall designations
(Lemma~\ref{lem:adv-departure}(2)), with no extra child-code bar. Fixing $d$ and
calendar constants first, large $C_P$ after $C_L$ leaves $\ge c' P / d$ colors
(even after an extra small fixed fraction of deletions) and $p_* \ge a q$. Each
color is allowed in $\le 1 + N/(2 Q d)$ pieces per epoch, so by
Lemma~\ref{lem:adv-clock}(3b) its total offered proposal weight is
$O(a B Q (1 + N/(Q d))) = O(a U / d)$; dividing by $\Omega(P/d) =
\Omega(C_P a q / d)$ gives $\sum j_e p_{e, c} \le 1/64$ for large $C_P$
(independent of $d$).

\paragraph{Part~(3): unrestricted and proxy common-class bounds.}
In one position, every physical part has a unique unissued root and all other
actors issued there, so single-position physical excess is $\le 64 a B$ per
actor (Lemma~\ref{lem:adv-clock}(3b)) and $\le b_{\mathrm{ph}} := 128 a B$
colors per pair (including the triggering edge). Telescoping pre-insertion gaps
bounds each path to a root by weighted length $B g \le B G$, so each position
component has $\le 2^{\Gamma_{\mathrm{pos}}}$ actors with
$\Gamma_{\mathrm{pos}} = O(B G)$.

Set
\begin{equation}\label{eq:te-fw-kf}
  D_* := \lceil C(G q + g u + G + J) \rceil, \qquad
  k := \left\lceil C'\!\left(1 + \frac{D_* + J}{R}\right)\right\rceil, \qquad
  f_0 := 1 + 128 a B k^2, \qquad
  F_* := \lceil B^{3/2} \rceil,
\end{equation}
with $C$ covering a final full step and two-path concatenation, so unclipped
paths have weighted length $O(D_*)$. Maintain growing physical-and-virtual balls
of radius $C_{\mathrm{rad}} D_*$ at each anchor (activating ordinals on entry;
referencing a position slot requires prior entry and the actual role at that
word draw, even if later disallowed or clipped). By
Lemma~\ref{lem:adv-two-anchor}(1)--(2) (stopping at application
$\lceil C'' X / (R k) \rceil$ per anchor pair, costing $O(D_* + k J)$ bits and
winning $\ge k/2$ fresh $R$-bit matches per application), overflow occurs with
probability $2^{-\Omega(X)}$ for large $C', C''$, leaving $< k$ uncovered slots
and $\le f_0$ uncovered first-meeting colors per pair after any marking update.

Across $h$ consecutive pieces, a color is active in $\le 1 + h/d$ pieces
(physical length $O(B g Q (1 + h/d))$) with $O(1 + h/(N/(2Q))) = O(1 + h/d)$
elections (length $O(g(1 + h/d))$), so $D_h = B g Q (1 + h/d) =
(H/\beta)(1 + h/d)$ bounds local motion. For the extended proxy test
(Lemma~\ref{lem:tight-virtual-proxy}(1)), under provisional log cap
$C_{\mathrm{list}} H$ and proxy radius $d_* = O_{\delta_0}(J^2)$, each
application specifies two extended anchor ordinals and coordinate witnesses in
$d_*$-balls of log size $O(C_{\mathrm{list}} J^2 H)$, costing
$O(D_* + k(C_{\mathrm{list}} J^2 H + J))$ bits. Since
$C_{\mathrm{list}} J^2 H = X^{0.012 + o(1)} = o(R)$, $C'$ is independent of
$C_{\mathrm{list}}$, the same $2^{-\Omega(X)}$ overflow bound holds per physical
anchor pair, and $f_0$ holds across varying coordinate witnesses for fixed
$(z, z')$.

Install directed synchronizing demands (Lemmas~\ref{lem:adv-two-anchor}(3)
and~\ref{lem:tight-virtual-proxy}(1)) from each source $x$ to the current holder
(in every color) of every previously marked slot in the $h$-piece interval
across both marked lists, using local physical-and-virtual anchors within
$O(D_h)$ of $x$ (no proxy-graph neighborhoods in source degree). Log outdegree
is $O(D_h + J)$, so allowance $\Lambda(h) := \lceil C_3'(D_h + J) \rceil$ (large
$C_3'$) costs $o(F_{\mathrm{vol}})$ volume (completed marks impose demands
before later word groups; within one group only earlier groups are credited).
For a middle-third cut $t_0$, set $\Delta_h := \lceil C_5(1 + h/d) \rceil$, with
children $[\ell_0, t_0 + \Delta_h)$ and $[t_0, \ell_0 + h)$. The rank gap
between pieces $< t_0$ and draws in pieces $\ge t_0 + \Delta_h$ is at least
$(2 \Delta_h Q - 2) B g > \Lambda(h)$ for large $C_5$ (as $B g Q = H/\beta \gg J$).
Fix $\theta \ge \max(16, 32(C_5 + 1))$ and dyadic $d > \max(\theta, 32 C_5)$
large after $C_7$ below; then $\Delta_h \le h/16$ for $h > \theta$ (children
have size $\le 3h/4$) and $\theta < d$. By~\eqref{eq:adv-ovl-mult}
and~\eqref{eq:tsp-mu-ovl}, expected call multiplicity per canonical window obeys
\begin{equation}\label{eq:te-fw-mu}
  \mu_{\mathrm{ovl}}
  \le O(1)\exp\!\bigl(C_7(1 + J / d)\bigr)
  = O(\beta^{1/4}),
\end{equation}
since $\log_2 \beta \ge 0.000012 \log_2 X - O(1)$ and $J \le \log_2 X + 2$.

In Regime~(F), $k \le X^{0.000001 + o(1)}$,
$a k^2 \le X^{0.000022 + o(1)} \ll B^{1/2} / J^2$ (as
$B^{1/2} \ge X^{0.000025 - o(1)}$), so $f_0 = o(F_* / J^2)$ and
$s_{\mathrm{sam}} f_0 / F_* = o(s_{\mathrm{sam}} / J^2)$; with
$F_* = \lceil B^{3/2} \rceil = o(s_{\mathrm{sam}} / J^2)$, the path color loss
$O(J(f_0 + s_{\mathrm{sam}} f_0 / F_* + F_*))$ is $o(s_{\mathrm{sam}} / J)$.
On terminal calls ($h \le \theta < d$), each surviving color uses at most one
piece of $Q$ visits, giving $\Gamma_{\mathrm{term}} = O(B g Q) = O(H / \beta)$.

For the ordinary test, pick $s_{\mathrm{sam}}$ of the $b_{\mathrm{om}} + 1$
colors and stop each at its snapshot. Theorem~\ref{thm:adv-ovl-cuts}(c)
with~\eqref{eq:te-fw-mu} yields~\eqref{eq:te-fw-cc} since
$\beta^{1/4} \le X^{0.000003 + o(1)}$, $B G \le X^{0.000181}$,
$s_{\mathrm{sam}} J \le X^{0.00036 + o(1)}$, and
$H / \beta = X^{0.011988 + o(1)}$ (product $\le X^{0.011991 + o(1)} = o(H)$),
without referencing visibility or proxy lists.

For the extended proxy test (invoked after Part~(4) gives the $O(H)$ ordinary
visible-list bound), fix $v$ and an $s_{\mathrm{sam}}$-set of colors of batches
adding new pairs $(c, w_c)$ to $\mathcal{L}(v)$, giving tuples
$A = (w_{A, c})_c$ with injective coordinates and common anchor $z_A$, stopping
each color at its last original merger with $v$ (paths of length $O(D_*)$, also
under the late-first-record rule of Theorem~\ref{thm:tight-anchor-prom}(2)).
Hypotheses~(P1)--(P4) of Lemma~\ref{lem:tight-virtual-proxy} hold: the single
initial selection (part~(2a)) costs $O(H + B G + J) = O(H)$ independently of
$C_{\mathrm{list}}$; in parts~(2b)--(2c), the inactive threshold before a call's
first visit uses the post-election gap (or initial state), per-color laminar
classes let common-tree holders list $z_A$, exception pruning costs
$O(B G + s_{\mathrm{sam}} J)$ per call, local anchors at first passing snapshots
list $z_A, z_{A'}$ via anchor color $i$ to enforce $f_0$, omitting the
$\le s_{\mathrm{sam}} f_0 / F_*$ colors with $> F_*$ exceptions lets directed
demands push the earlier marked slot above the left range, and the recursive
split adds~\eqref{eq:te-fw-cc} $= o(H)$ plus $O(s_{\mathrm{sam}} \log_2(2P)) =
o(H)$ for color sets and batch entries. Thus log list size is $O(H)$ uniformly
in $C_{\mathrm{list}}$ and $\delta_0$, preventing the provisional stop and
completing Part~(3) (with $J(s_{\mathrm{sam}} + B_*) = o(T)$ from Part~(4)).

\paragraph{Part~(4): clipping, weighted true queues, and personal replay.}
Clip each member-color incidence on its $h_c$-th physical move (keeping the
clipping edge's full string in the unit simulation; actual trees are unchanged),
and declare a member bad at $d_{\mathrm{clip}} := \lceil L / 100 \rceil$ clipped
colors. By~\eqref{eq:te-fw-params} and $p_* \ge a q$,
\[
  u X^{1/4} = 2 T X^{1/4} = o(q), \qquad
  \frac{a U B}{X^{1/4} p_*} \le \frac{B}{X^{1/4}} \le X^{-0.24}, \qquad
  \frac{L q J}{w} = \frac{\lceil C_L a T \rceil q J}{2 T g q}
                  = \Omega(C_L a),
\]
so Lemma~\ref{lem:adv-ordered-clipping} gives per-ordinal clipping-bad
probability $\le 2^{-C' w}$ (in particular $\le 2^{-10(w + \ell)}$) for large
$C_L$.

Run the weighted unit-letter true queues of Lemma~\ref{lem:adv-queues}(6)
(case~(c)) with $b_{\mathrm{om}} = B^6$, $h_0 = \lceil C_h T \rceil$,
$B_q = 64 h_0$, $A_q = \lceil C_A G \rceil$, and $D_q = \lceil C_D r H \rceil$.
Pre-draw issuing classes obey~\eqref{eq:te-fw-cc}, and
$(b_{\mathrm{om}} + 1) J = O(B^6 J) \le X^{0.00108 + o(1)} = o(H)$, so the
paid-list cap $N_*$ per tag $(\text{holder}, \text{epoch}, \text{color})$ obeys
$\log_2(2 + N_*) = o(H)$. A registration of size in $[z, 2z)$ thus has ordinal
log cost $O(g(z + r) + g u + H) = O(g(z + T))$ (note $u_{\mathrm{virt}} \le T$
gives $u_{\mathrm{virt}} g \le H$, and $r = G/g = o(T/J)$ gives
$h_0 \ge C_h r J$). After whole-draw extraction (Lemma~\ref{lem:adv-queues}(2),
$\le b_{\mathrm{om}}$ omitted donors), any prescribed donor trajectory targeting
$d_c := t_c + h_0 - r \ge h_0 - r$ units strictly after registration has
overshoot $< r$ and visits $\le d_c + r + T + 1$ distinct (issuer, epoch) pairs,
so by Part~(1) its normalized predictable sum is at most
$(d_c + r + T + 1)/(64 r) \le d_c/(16 r)$ for $C_h \ge 3$ (with each entire
physical answer weighted by $j_e / r$). Lemma~\ref{lem:adv-queues}(6) (with
$\lceil X^2 \rceil$ extracted registrations) thus bounds first paid-list
overflow by $2^{-\Omega(X)}$. Since $D_q / B_q = O(r g) = O(G)$ and
$A_q J = O(G J)$, Lemma~\ref{lem:adv-queues}(1) ($\phi \equiv 1$, cutoff
$2 B_q$, word length $H_w \le q r$) gives~\eqref{eq:te-fw-Bstar}. Imposing
permanent bidirectional links at actual payments after the list test incurs log
cost and rank allowance $O(H)$; the remaining unpaid suffix has length
$O(g B_q) = O(H)$ and the $\le T$ virtual steps have length $O(H)$, so true
visible rank lag and permanent historical visible-list log length are $O(H)$.

Lemma~\ref{lem:tight-personal-replay}'s hypotheses now hold: $U = q$, $u = 2T$,
$g = \lceil J/100 \rceil$, $G \le 2 X^{0.000001} \le X^{0.001}$ (so
$D_1 G \le X^{0.009001 + o(1)} = o(T)$ and the epoch integer uses
$O(J D_1 G + J) = o(q)$ bits), $2 \le a \le X^{0.00002}$,
$P = \lceil C_P a q \rceil = a q X^{o(1)}$, $p_* \ge a q$,
$L_0 = O(C_L a T) \le a X^{0.012 + o(1)}$, and true visible lists of log length
$O(H) = O(TJ)$. Setting aside the $\le \lceil L / 100 \rceil$ clipped incidences
per good vertex via Lemma~\ref{lem:adv-discovery}(1) alongside the $B_*$
invisible unclipped ones yields the $O(aT)$ large-set bound.

\paragraph{Part~(5): anchor promotions and large-component slot projection.}
Suppose fresh epoch words have length $R_{\mathrm{ep}} = \Theta(q)$. By
Part~(3), log candidate count is $O(H)$ and $J(s_{\mathrm{sam}} + B_*) = o(T)$.
By Lemma~\ref{lem:tight-stat-budget}(1) and~(2b), the whole-epoch budget and
enrollment margin are $O(P + W + D_* + J) \le a q X^{0.000001 + o(1)}$, and each
member has $O(J(1 + D_*/W)) \le X^{0.000001 + o(1)}$ exceptional epochs;
by~\eqref{eq:te-ap-paid}, paid epoch slots per expected member number
$O((H + J + (w + \ell)/T^{0.3})/q) \le X^{0.0084 + o(1)}$. With
$K_{\mathrm{inh}} = O(C_L a T)$, $B_f = B \le X^{0.00018}$,
$2 \le a \le X^{0.00002}$, $p_* \ge a q$, $P = O(a q)$, and $M = X^{0.0001}$,
\eqref{eq:te-ap-low} is at most
\begin{equation}\label{eq:te-fw-low}
  \frac{M^4 X^{o(1)}}{p_*}\Bigl(
    a^2 T^{3.3}
    + a P B^2 (T^{0.3} + J)
    + a^2 q X^{0.000001}(X^{0.000001} + X^{0.0084})
  \Bigr) = o(T),
\end{equation}
as the three base-$X$ exponents are $\le -0.46 + 0.00002$,
$0.0004 + 0.00036 + 0.0036 + 0.00002 = 0.00438$, and
$0.0004 + 0.008401 + 0.00002 = 0.008821$, all $< 0.012$. With $J B_* = o(T)$,
Theorem~\ref{thm:tight-anchor-prom} gives
$O(T)\,\bar m + O(1/C_3)\,\Exp[m_1 + m]$.

Finally, for $r_* = \lceil T^{0.3} \rceil$, Lemma~\ref{lem:adv-comp-info}(2)
(\eqref{eq:adv-comp-info-word}, via the projection in
Lemma~\ref{lem:tight-ordered-codes}(3)) with $H_{\mathrm{cand}} \le O(D_* + J)$,
$h_0 \le 6(w + \ell)\log 2$, and fresh $R$-bit position words gives $O(a B)$ per
paid position-slot pair (single-position forest excess), totaling
\[
  O\!\left(a B\,\frac{D_* + J + (w + \ell)/r_*}{R}\right)
  = O\bigl(a B (X^{0.000001 + o(1)} + X^{0.0084 + o(1)})\bigr)
  = o(T)
\]
per expected selected member (exponent $\le 0.00002 + 0.00018 + 0.0084 = 0.0086
< 0.012$), while $O(r_* H + J) = X^{0.0156 + o(1)} = o(R)$.
\end{proof}

\subsection{Ordered child codes at the last two depths}\label{subsec:te-ordered}

A binary difference code (Lemma~\ref{lem:adv-dircode}(1)) compares only
$O(a q)$-bit labels on an $O(a q)$ palette. At the last two depths of
Theorem~\ref{thm:tight-full-width}, we compare $\lceil C_{\mathrm{lbl}} a q J
\rceil$-bit child labels on an $O(a q)$ parent palette using an ordered alphabet
of size $H_{\mathrm{ord}} := 2^{\lfloor 0.00001 \log_2 X \rfloor}$ with
complementary coordinate pairs: unequal-label copies go strictly from smaller to
larger symbols, bounding physical paths inside a child by $H_{\mathrm{ord}} - 1$
transfers (without stars) while keeping the parent's physical epoch diameter
$D_\mu = o(q / \operatorname{poly}(J))$. This enables single-color short
physical addresses (Lemma~\ref{lem:tight-short-addr}) and closes both large and
small sets on the two parent streams.

\paragraph{Parent-child interface.}
Retain~\eqref{eq:te-fw-params} (writing $b := g T$, $R = \lceil C_R q \rceil$,
$R_{\mathrm{e}} = \lceil C_{\mathrm{e}} q \rceil$, and
$2 \le a \le X^{0.00002}$). Assume the physical step-length ceiling
$G = r g \ge g$ is polynomial in $J$, so for a large fixed constant $A \ge 1$,
\begin{equation}\label{eq:te-oc-GA}
  G \le J^A \qquad \text{and} \qquad \frac{D_*}{q} \le J^A,
  \qquad \text{where } D_* := \lceil C(G q + g u + G + J) \rceil
\end{equation}
(for gaps $\le C_g J$, Lemma~\ref{lem:adv-clock}(5a) bounds incident degree by
$(4X + 1)(64 a\,2^{C_g J} + 1) = 2^{O(J)}$, allowing $G = O(J)$). Set
\begin{equation}\label{eq:te-oc-BH}
\begin{aligned}
  B_f &:= 2^{\lfloor 0.00005 \log_2 X \rfloor}, &
  H_{\mathrm{ord}} &:= 2^{\lfloor 0.00001 \log_2 X \rfloor}, \\
  2 \le B_p &\le X^{0.00013} \text{ dyadic}, &
  B &:= B_p B_f \le X^{0.00018}.
\end{aligned}
\end{equation}
Each \emph{child} position has $B_f$ cells of $g$ ranks, and each \emph{parent}
position has $B_p$ consecutive children ($B$ cells); both $B_f$ and $B$ divide
$T/\beta, T, q$.

All streams share the physical rank process (Lemma~\ref{lem:adv-clock}), actual
holders, fixed color order per stage, unissued-root rule, true elections, and
physical earlier-peer cuts. Preliminary routing delivers only lower-to-higher
proposals of gap $\lambda \ge g$ inside one parent position with equal epoch
headers and equal parent position labels, each of $O(a q)$ bits and containing:
\begin{itemize}
  \item \emph{epoch header:} a fresh $R_{\mathrm{e}}$-bit epoch word
    ($R_{\mathrm{e}} = \lceil C_{\mathrm{e}} q \rceil$), the
    $O(J D_1 G + J) = o(q)$-bit personal-replay integer
    (Lemma~\ref{lem:tight-personal-replay}), and the $O(q)$-bit greedy
    compatible-matching epoch integer below (plus any required stage fields);
  \item \emph{parent position label:} a fresh $R$-bit position word and the
    $O(q)$-bit greedy near-actor position integer below.
\end{itemize}
Each child also carries an immutable $\lceil C_{\mathrm{lbl}} a q J \rceil$-bit
label (any fixed $C_{\mathrm{lbl}} \ge 1$), which may include its own epoch word
(drawn before physical activity in that epoch) or reuse the common header
(actual input registrations precede every original epoch word), plus a separate
position integer and independent position word chosen on the child appointment
after prior votes and rank demands settle.
Route proposals inside a parent position to three stream families (separate
epoch/position parities, disjoint palettes): (i)~the \emph{parent crossing
stream} (width $B$) for distinct children; (ii)~the \emph{parent unequal-label
stream} (width $B$) for one child with unequal child labels; and (iii)~the
\emph{child stream} (width $B_f$) for one child with equal child labels (passed
onward).

\begin{lemma}[Ordered child codes and parent-stream closure]\label{lem:tight-ordered-codes}
Under~\eqref{eq:te-oc-GA}--\eqref{eq:te-oc-BH} with $2 \le a \le X^{0.00002}$
and any fixed $C_{\mathrm{lbl}} \ge 1$, choose $C_L$ large after the universal
anchor, queue, proxy, and replay constants, and $C_P$ large after $C_L$,
$C_{\mathrm{lbl}}$, and the fixed spacing $d$. Then:
\begin{enumerate}
  \item \emph{(Ordered-alphabet code and path diameter.)} On each fixed
    residue-and-calendar raw domain of the parent unequal-label stream, a static
    code maps $\{0, 1\}^{\lceil C_{\mathrm{lbl}} a q J \rceil}$ into
    $\{0, \ldots, H_{\mathrm{ord}} - 1\}$ (on paired complementary coordinates)
    so that offering a color only when the issuer's symbol is strictly smaller
    than the receiver's retains $\Omega(P/d)$ surviving colors ($p_* \ge a q$)
    on every unequal-label proposal and keeps the per-actor, per-color,
    per-epoch weighted issuing probability sum at most $1/64$. In the
    unequal-label stream, any physical path makes $< H_{\mathrm{ord}}$ transfers
    inside one child and $\le B_p H_{\mathrm{ord}}$ inside one parent position
    ($\le B_p$ in the crossing stream). In either parent stream, a
    single-position path has weighted length $\le \min(B g, B_p H_{\mathrm{ord}}
    G)$, the physical epoch diameter on entering actors (including any path
    realizing an actual epoch-input change by the next election) obeys
    \begin{equation}\label{eq:te-oc-Dmu}
      D_\mu \le 2(q / B) B_p H_{\mathrm{ord}} G
            = \frac{2 q H_{\mathrm{ord}} G}{B_f}
            = q X^{-0.00004 + o(1)},
    \end{equation}
    and single-position physical excess is $\le 64 a B$ per actor ($\le 128 a B$
    colors per pair).

  \item \emph{(Parent-stream full-width and repetition-suppression estimates.)}
    Both parent streams (width $B$) satisfy Theorem~\ref{thm:tight-full-width}(1)--(5)
    (with $b = g T$, $Q = T/(B\beta) \ge X^{0.011808 - o(1)}$, and
    $B_* \le X^{0.00108 + o(1)}$). Putting
    \begin{equation}\label{eq:te-oc-coh}
      b_{\mathrm{coh}} := \lceil J^{10 A + 100} \rceil, \qquad
      l_0 := \lfloor J^{2(10 A + 100) + 10} \rfloor, \qquad
      t_{\mathrm{rec}} := \lceil 32 J \rceil,
    \end{equation}
    adding static fair epoch permissions, calendar sample size
    $s_{\mathrm{cal}} \in [b_{\mathrm{coh}}/2, b_{\mathrm{coh}}]$ (multiple of
    $2 J^4$), the greedy epoch integer of Lemma~\ref{lem:tight-short-addr}, and
    the greedy near-actor parent position integer (both $O(q)$ bits, rosters
    including mutual-visibility and proxy-disclosed walks of log size
    $O(r_* b + J)$ for $r_* := \lceil T^{0.3} \rceil$), the compatible-history
    common-class bound is $2^{o(q)}$, the compatible-matching anchor-count test
    fails with probability $\le 2^{-\Omega(X)}$, and on every passing prefix
    each good member loses
    $O((1 + t_{\mathrm{rec}})(1 + b_{\mathrm{coh}})(1 + u / l_0)) = o(T)$
    unclipped incidences to eliminate all remaining actual epoch inputs with a
    counted slot.

  \item \emph{(Parent-stream small- and large-set closure.)} In each parent
    stream ($O(a q)$ colors across all parities), combining
    Theorem~\ref{thm:tight-anchor-prom} (with the optional late-first-record
    rule), clipping badness, and repeated disjoint removal of any good set $S$
    of size $\le \lceil X^3 \rceil$ with excess $> (L/10)|S|$ as bad ensures
    that the expected total size $\bar m$ of selected small-set violators obeys
    $\bar m < M_{\mathrm{st}}\,2^{-6(w + \ell)}$ (hence $O(M_{\mathrm{st}}\,
    2^{-4(w + \ell)})$ total bad vertices per stage outside probability
    $O(2^{-2(w + \ell)})$), and every remaining good set $S$ obeys
    $\excop_{\mathrm{true}}(S) \le L |S|$ (outside $o(1)$ failure probability,
    incurring $o(n)$ auxiliary rank-volume cost).
\end{enumerate}
\end{lemma}

\begin{proof}
We prove Parts~(1)--(3) in turn.

\paragraph{Part~(1): ordered-alphabet code and physical paths.}
Fix the static residue and calendar tables before play (including the extra
$s_{\mathrm{cal}}$ calendar and fair epoch permissions of Part~(2)). In each raw
domain of the unequal-label stream, pair the coordinates using one fixed common
ordering and pairing at each parent position (discarding at most one; no
vertex-specific veto alters the table). By Theorem~\ref{thm:tight-full-width}(1),
the pair count $l_{\mathrm{pair}}$ obeys $l_{\mathrm{pair}} \ge c_1 P$ for a
fixed $c_1 > 0$ (absorbing $1/d$ and the extra static tables).

Draw an independent uniform codeword in
$\{0, \ldots, H_{\mathrm{ord}} - 1\}^{l_{\mathrm{pair}}}$ for each of the
$N_{\mathrm{str}} := 2^{\lceil C_{\mathrm{lbl}} a q J \rceil}$ child labels.
Two distinct labels agree in $\ge l_{\mathrm{pair}}/2$ coordinates with
probability at most
\[
  \binom{l_{\mathrm{pair}}}{\lceil l_{\mathrm{pair}} / 2 \rceil}
    H_{\mathrm{ord}}^{-l_{\mathrm{pair}} / 2}
  \le 2^{l_{\mathrm{pair}}}\,H_{\mathrm{ord}}^{-l_{\mathrm{pair}} / 2}
  = 2^{-\bigl(\frac{1}{2}\log_2 H_{\mathrm{ord}} - 1\bigr) l_{\mathrm{pair}}}.
\]
Since $\log_2 H_{\mathrm{ord}} \ge 0.00001 \log_2 X - 1 = \Theta(J)$ and
$l_{\mathrm{pair}} \ge c_1 C_P a q$, we get
$(\frac{1}{2}\log_2 H_{\mathrm{ord}} - 1) l_{\mathrm{pair}} =
\Omega(c_1 C_P a q J) > 2 \lceil C_{\mathrm{lbl}} a q J \rceil + O(J)$ for large
$C_P$ after $C_{\mathrm{lbl}}, c_1$ ($a$ cancels). A union bound over
$\binom{N_{\mathrm{str}}}{2}$ pairs and polynomially many domains fixes tables
where every two distinct labels differ in $\ge l_{\mathrm{pair}}/2$ pairs.

In pair $i = (c_{i, 1}, c_{i, 2})$, assign codeword entry $z_i$ the
complementary symbols $(z_i, H_{\mathrm{ord}} - 1 - z_i)$, offering a color only
when the issuer's symbol is strictly smaller than the receiver's. If
$z_i < z'_i$, then $c_{i, 1}$ qualifies from $z$ to $z'$ and $c_{i, 2}$ from
$z'$ to $z$, and symmetrically if $z'_i < z_i$. Thus $\ge l_{\mathrm{pair}}/2
\ge c_1 P / 2$ colors qualify in each direction before menu losses. Since prior
losses are $O(C_L a q)$ (Theorem~\ref{thm:tight-full-width}(1)), large $C_P$
after $C_{\mathrm{lbl}}, C_L, d$ retains $\Omega(P/d)$ colors ($p_* \ge a q$).
Because the symbol test only deletes options while keeping denominator
$\Omega(P/d)$, the weighted issuing probability sum stays $\le 1/64$ (no pairing
is needed in calendar tests).

Along a fixed-color physical path in an epoch (joining distinct unissued roots,
retaining the receiver), an actor's child label and table are fixed inside one
child, so strictly increasing symbols force $< H_{\mathrm{ord}}$ transfers per
child (the first-crosser cut between $b$-intervals still checks the actual
physical root). Since edges move upward in rank, child indices are nondecreasing,
giving $\le B_p H_{\mathrm{ord}}$ transfers per parent position ($\le B_p$ in
the crossing stream, where each edge increases the child index). Thus a
single-position path has weighted length $\le \min(B g, B_p H_{\mathrm{ord}} G)$.
Across $q/B$ parent positions in an epoch, every path from an entering actor to
its component's unissued root takes $\le (q/B) B_p H_{\mathrm{ord}}$ transfers,
so any two entering actors in one physical component lie within distance
$2(q/B) B_p H_{\mathrm{ord}} G = 2 q H_{\mathrm{ord}} G / B_f =
q X^{-0.00004 + o(1)}$ by~\eqref{eq:te-oc-GA}--\eqref{eq:te-oc-BH},
giving~\eqref{eq:te-oc-Dmu} (and likewise without $H_{\mathrm{ord}}$ for the
crossing stream). Contracting entering parts of one parent position, every actor
in a nonsingleton component except its last root issued in that color there, so
Lemma~\ref{lem:adv-clock}(3b) bounds excess by $64 a B$ per actor and
$128 a B$ colors per pair.

\paragraph{Part~(2): full-width checks and repetition suppression.}
Since $G \le J^A \le 2 X^{0.000001}$, $B_f < B \le X^{0.00018}$, and
$2 \le a \le X^{0.00002}$, both parent streams lie in Regime~(F) of
Theorem~\ref{thm:tight-full-width} (none of its proofs uses one-child stars, and
child labels never enter parent synchronizing addresses). Setting $b = g T$,
$\beta = \Pow(T^{0.001})$, and $Q = T/(B\beta)$:
\begin{itemize}
  \item $Q \ge X^{0.011808 - o(1)}$; by~\eqref{eq:te-oc-GA},
    $k = O(1 + (D_* + J)/R) = O(J^A)$, so
    $f_0 = 1 + 128 a B k^2 \le X^{0.00002} B J^{O(1)} \ll B^{3/2} / J^{C'}$
    for every fixed $C'$ (as $B^{1/2} \ge X^{0.000025 - o(1)}$).
  \item Bound~\eqref{eq:te-fw-cc} gives
    $O(J^2 \beta^{1/4}(B G + B^2 J + b/\beta)) = o(b)$ ($\beta^{1/4} =
    X^{0.000003 + o(1)}$, $B^2 \le X^{0.00036}$); the proxy cap is $O(b)$
    uniformly in $C_{\mathrm{list}}, \delta_0$; queue omissions are $B^6$ with
    $B^6 J \le X^{0.00108 + o(1)} = o(b)$, giving visible lag and list log size
    $O(b)$ and $B_* = O(G J + G + (B^6 + 1) J^2) \le X^{0.00108 + o(1)} = o(T)$.
  \item Clipping uses $u X^{1/4} = o(q)$, $a q B / (X^{1/4} p_*) \le X^{-0.24}$,
    and $L q J / w = \Omega(C_L a)$; proxy crossing slack has
    $J(B^2 + B_*) = o(T)$; and with $D_*/W = J^{O(1)}$ and
    $B_{\mathrm{ep}} = O((a + J^A) q)$, \eqref{eq:te-fw-low} becomes
    \[
      \frac{M^4 J^{O(1)}}{p_*}\bigl(
        a^2 T^{3.3} + a P B^2 (T^{0.3} + J) + a^2 q (1 + T^{0.7})
      \bigr) = o(T)
    \]
    (personal-term exponent $\le 0.0004 + 0.00036 + 0.0036 + 0.00002 = 0.00438$).
  \item For $r_* = \lceil T^{0.3} \rceil$, large-component paid-slot cost is
    $O(a B (D_* + J + (w + \ell)/r_*)/q) = o(T)$ (exponent
    $\le 0.00002 + 0.00018 + 0.0084 = 0.0086 < 0.012$), and
    $r_* B_* J^{O(1)} \le X^{0.0036 + 0.00108 + o(1)} = o(T)$.
\end{itemize}

Next, apply Lemmas~\ref{lem:tight-coherent-slots} and~\ref{lem:tight-short-addr}
with~\eqref{eq:te-oc-coh}. Overlay independent fair epoch permissions (probability
$1/2$ per color and active epoch): since $P \le X^{0.51} \le 2^J$ and
$u = 2T \le 2^{0.013 J}$, some $t_{\mathrm{rec}}$ active epochs share
$t_{\mathrm{rec}}$ permitted colors with probability at most
$\binom{u}{t_{\mathrm{rec}}}\binom{P}{t_{\mathrm{rec}}} 2^{-t_{\mathrm{rec}}^2}
\le 2^{(0.013 + 1 - 32) J t_{\mathrm{rec}}} \ll X^{-O(1)}$, while Chernoff
(and a second calendar mask of Theorem~\ref{thm:adv-ovl-cuts} for
$s_{\mathrm{cal}} \in [b_{\mathrm{coh}}/2, b_{\mathrm{coh}}]$) retains a fixed
fraction of each raw domain. Keep pre-header membership and earlier transfer
records, testing compatibility strictly on recorded histories before picking
matched rows (unused by the unrestricted queue estimates).

Conditions~1--4 of Lemma~\ref{lem:tight-coherent-slots} hold with
$t = s_0 = t_{\mathrm{rec}}$: epoch components have diameter $\le D_\mu$
(\eqref{eq:te-oc-Dmu}) and ball growth~\eqref{eq:tsp-ball}; first-crossing,
stationary-frozen elections, and the rectangle test hold;
$k_* = k = O(J^A) \le J^{A + 5}$; contracted single-position components have
$\le 2^{O(B G)}$ input actors; $\Gamma_{\mathrm{term}} = O(b/\beta) =
O(D_{\mathrm{piece}})$ for $D_{\mathrm{piece}} := b/\beta + J$; and
$\mu_{\mathrm{ovl}} = O(\beta^{1/4})$ (\eqref{eq:te-fw-mu}).
By~\eqref{eq:tsp-coherent-size}, compatible common classes have size
$\le M_{\mathrm{coh}}$ with
\[
  \log_2(2 + M_{\mathrm{coh}})
  = O\!\bigl((t_{\mathrm{rec}} + 1) D_\mu + J
      + J^2 \beta^{1/4}(B G + b_{\mathrm{coh}} J + b / \beta)\bigr)
  = o(q),
\]
as the single initial selection $(t_{\mathrm{rec}} + 1) D_\mu =
q X^{-0.00004 + o(1)} = o(q)$ sits outside the window sum.

Let $\mathcal{A}(v)$ collect all historical holders of vertices reachable from
$v$ by $\le 4 r_* + 4$ steps in the mutual-visibility graph $K_{\mathrm{vis}}$
(plus one optional outgoing visibility arrow) or $\le d_* = O(J^2)$ steps in the
proxy-disclosed graph $\mathcal{G}$ (Lemma~\ref{lem:tight-virtual-proxy}, log
degree $O(b)$). Since $d_* = o(r_*)$,
$\log_2(2 + |\mathcal{A}(v)|) = O(r_* b + J) = X^{0.0156 + o(1)} = o(R_{\mathrm{e}})$.
Conditions~1--3 of Lemma~\ref{lem:tight-short-addr} hold at
$R_{\mathrm{e}} = \lceil C_{\mathrm{e}} q \rceil$:
$\log_2(2 + M_{\mathrm{coh}}) + b_{\mathrm{coh}} J = o(R_{\mathrm{e}})$,
$(D_* + J)/R_{\mathrm{e}} = O(J^A) = O(b_{\mathrm{coh}})$ (so
$k_{\mathrm{coh}} = \Theta(b_{\mathrm{coh}})$),
$\log_2(2 + |\mathcal{A}(v)|) = o(R_{\mathrm{e}})$, and
\begin{equation}\label{eq:te-oc-addr}
  \bigl(1 + l_0 + D_* / W\bigr) D_\mu
  = J^{O(1)}\,q X^{-0.00004 + o(1)}
  = o(q) = o(R_{\mathrm{e}}),
\end{equation}
so the physical graph supplies the address from the anchor at the first own draw
of a witnessing compatible matching even for a single color (installed transfer
paths were present at installation, and the pending one dates $\le O(1 + D_*/W)$
epochs before the $l_0$-epoch interval). By Lemma~\ref{lem:tight-short-addr}(a),
the anchor-count test fails with probability $\le 2^{-\Omega(X)}$, and the
greedy epoch integer (enforcing $t_{\mathrm{rec}} D_\mu$, $D_{\mathrm{addr}}$,
and $\mathcal{A}(v)$ exclusions) fits in $o(q)$ bits. By part~(b), each charged
old slot carries $< t_{\mathrm{rec}}$ surviving colors (a later first count
after the matching freezes violates critical-name exclusion), so suppressing
\[
  O\bigl((1 + t_{\mathrm{rec}})(1 + b_{\mathrm{coh}})(1 + u / l_0)\bigr)
  = O\!\left(J^{10 A + 101} \cdot \frac{T}{J^{20 A + 210}}\right)
  = o(T)
\]
unclipped incidences per good member eliminates all remaining actual epoch
inputs with a counted slot.

Finally, fix $\zeta > 0$ (e.g.\ $\zeta = 1$) and call a parent position-input
slot $(y, \tau)$ \emph{near} $v$ if at the settled state of its draw, $y$ lies
within weighted distance $\zeta q$ of a historical holder $h_v$ of $v$ visible
strictly before the draw. Before drawing the fresh $R$-bit position word at a
settled cut (in deterministic order across new actors of $\tau$, no intervening
graph update), assign $y$ the least positive integer unused by any
earlier-assigned actor $y'$ of $\tau$ for which there exist $u, w$ and their
historical visible holders $h_u, h_w$ with $\operatorname{dist}(y, h_u) \le
\zeta q$, $\operatorname{dist}(y', h_w) \le \zeta q$, and $w$ reachable from
$u$ in $\le 4 r_* + 4$ steps in $K_{\mathrm{vis}}$ or $\le d_*$ steps in
$\mathcal{G}$. By~\eqref{eq:tsp-ball} and the $O(b)$ log-size bounds, at most
$2^{O(\zeta q + r_* b + J)} = 2^{O(q)}$ earlier actors $y'$ are forbidden, so
this integer fits deterministically in $O(q)$ bits.

\paragraph{Part~(3): parent-stream small- and large-set closure.}
Fix one parent stream (earlier membership and routing estimates depend only on
actual proposals and pre-draw inputs, independent of the ordered-alphabet test).
After updating clipping badness at each insertion, repeatedly select any subset
$S_\gamma$ of $\le \lceil X^3 \rceil$ remaining good vertices with true excess
$> (L/10)|S_\gamma|$ (fixed ties) and declare $S_\gamma$ bad (mandatory
departure). Let $S := \bigsqcup_\gamma S_\gamma$ (each $S_\gamma$ frozen at its
selection prefix), $m := |S|$, and $\bar m := \Exp[m]$.

In each $S_\gamma$, discard clipped incidences ($\le \lceil L/100 \rceil
|S_\gamma|$) and repeated-epoch incidences suppressed by Part~(2)
($o(T)|S_\gamma|$). Maintaining one path on each nontrivial $Q \cap S_\gamma$
per color and adding one chosen contact between two path ends whenever a true
merger joins two nonempty intersections yields $m_1 \ge
(L/10 - L/100 - 1 - o(T)) m$ chosen contacts across $S$, joining opposite sides
of true first meetings, with $\le 1$ contact per draw per group, degree $\le 2$
per member and color, and all participating incidences good and unclipped
through $S_\gamma$'s prefix. Apply Theorem~\ref{thm:tight-anchor-prom}(2) (with
the optional late-first-record rule, $\delta_0 := 1/10$, and
$\Lambda = C_3(1 + b/\log M) = \Theta(C_3 T)$ for large fixed $C_3$) to obtain
the disclosure-time graph $G$ and retained subgraph $F \subseteq G$ (used
jointly below).

Suppose for contradiction that $\bar m \ge M_{\mathrm{st}}\,2^{-6(w + \ell)}$
under the policy of Theorem~\ref{thm:tight-anchor-prom}(1) (so $\bar m > 0$ as
$M_{\mathrm{st}} \ge 1$). Classify the $m_1$ chosen contacts:
\begin{enumerate}
  \item \emph{Exceptions and update-coinciding contacts.} By~\eqref{eq:te-ap-D}
    and $J(B^2 + B_*) = o(T)$, at most $\frac{1}{10} m_1 + O(C_3 T) m$ fail
    pre-hit containment in $F$, and at most $m$ coincide in their group with a
    joining update of $F$.
  \item \emph{Old ends.} By Part~(2) and Theorem~\ref{thm:tight-anchor-prom}(1),
    remaining contacts with $|C_v(t)| \ge 2|C_v(\sigma_v)|$ at some endpoint
    number at most $O(T)\,\bar m + O(1/C_3)\,\Exp[m_1 + m]$ in expectation.
  \item \emph{Neither end old; large component ($|C(t)| \ge 2 r_*$).} For such a
    contact $\{v, w\}$ in position $\tau$ (word draws $\sigma_v, \sigma_w$),
    $C_v(\sigma_v)$ and $C_w(\sigma_w)$ each have size $> |C(t)|/2 \ge r_*$
    inside $C(t)$, so they intersect. By monotonicity of $F$, the later slot
    forms a paid pair $((x, \tau), C)$ ($|C| \ge r_*$) matching an earlier
    same-position slot of $C$. Each paid pair $((x, \tau), C)$ meets at most one
    \emph{unpaid} earlier non-old opposite slot: two distinct ones with slot
    components $C_1, C_2$ at contacts $t_1, t_2$ obey $C_i \subseteq C$ and
    $|C_i| > |C(t_i)|/2 \ge \max(r_*, |C|/2)$, so $C_1 \cap C_2 \ne \varnothing$
    and the later would itself be paid. By Part~(1), a position's physical
    forest has excess $\le 64 a B$ per actor ($\le 1$ contact per draw per
    group), so $P_{\mathrm{paid}}$ paid pairs in $\tau$ plus their
    $\le P_{\mathrm{paid}}$ unpaid opposite slots span $O(a B) P_{\mathrm{paid}}$
    contacts. By Part~(2) ($H_{\mathrm{cand}} = O(b) \le O(D_* + J)$), the
    expected total is $o(T)\,\bar m$.
  \item \emph{Neither end old; small component ($|C(t)| < 2 r_*$).} Partition
    each $S_\gamma$ into maximal $F$-components $S_0$ of size $< 2 r_*$ (taken
    just before reaching size $\ge 2 r_*$, or at the prefix's end); every such
    $\{v, w\}$ lies in one $S_0$.
    \begin{itemize}
      \item \emph{Both ends near.} As neither end is old,
        $C_v(\sigma_v) \cap C_w(\sigma_w) \ne \varnothing$, so by the later of
        $\sigma_v, \sigma_w$ both lie in one $F$-component, hence in one stable
        $G$-block of diameter $\le d_* = O(J^2)$
        (Lemma~\ref{lem:tight-virtual-proxy}(3a)). Since $v, w$ lie in disjoint
        input parts, their position-input actors $y_v, y_w$ are distinct, and
        the greedy near-actor position integer (assigned before that cut's word
        draws, no intervening $F$-update) forbids equality. Thus zero such
        contacts occur.
      \item \emph{At least one end non-near.} Fix an unordered pair
        $\{v, w\} \subseteq S_0$. Contacts before the first
        $K_{\mathrm{vis}}$-adjacency of $\{v, w\}$ (or prefix end) have an
        invisible endpoint just before that adjacency, giving $\le 4 B_* + 1$.
        Afterward, $v$ and $w$ list each other's historical holders in
        $\mathcal{A}(w), \mathcal{A}(v)$, so two subsequent epoch-input headers
        cannot agree (the later is a counted slot, suppressed in Part~(2)).
        Otherwise one endpoint's epoch-input header was drawn before the
        adjacency and remains pending there; $O(W + D_*)$ rank proximity fixes
        one of $O(1 + D_*/W) = O(J^A)$ epochs $e = [s_e, s_e + W)$. For each
        such $e$, the non-near endpoint $v$'s rank at $\sigma_v$ lies in
        $[s_e - O(D_*), s_e + W + O(D_*)]$, tiled by $O((W + D_*)/q) = O(J^A)$
        strips $[z_j, z_{j+1})$ of width $\lfloor \zeta q / 8 \rfloor$. Let
        $\alpha_j$ be the first completed state (at or after $v$'s admission)
        with $r_v \ge z_j$ and $\beta_j$ the last with $r_v < z_{j+1}$ (through
        the prefix). Then $v$ is invisible in the contact's color at $\alpha_j$
        or $\beta_j$: if visible at $\alpha_j$ with holder $h_v$, non-nearness
        gives $\operatorname{dist}(y_v, h_v) > \zeta q$, so physical transfers
        raise holder rank by $> \zeta q$ while virtual moves drop it by
        $O(g u) = o(q)$, forcing $\alpha_j < \sigma_v \le \beta_j$ and holder
        rank $\ge z_j + \frac{1}{2}\zeta q - o(q)$ at $\beta_j$, contradicting
        the $O(b) = o(q)$ visible lag (as $r_v(\beta_j) < z_j + \frac{1}{8}
        \zeta q$). Each strip thus gives $\le 2 B_*$ colors per endpoint;
        summing over pairs in $S_0$ ($< 2 r_*$ partners each) costs
        $O(r_* B_* J^{2A})|S_0| = o(T)|S_0|$ by Part~(2).
    \end{itemize}
\end{enumerate}

Choose $C_3$ large so the $O(1/C_3)$ coefficient in item~2 is $\le 1/10$.
Summing items~1--4 gives $\Exp[m_1] \le \frac{1}{5}\Exp[m_1] + O_{C_3}(T)\,\bar m$,
so $\Exp[m_1] = O_{C_3}(T)\,\bar m$, contradicting
$m_1 \ge (L/10 - L/100 - 1 - o(T)) m$ for $C_L$ large after $C_3$ (as
$\bar m > 0$ and $L \ge C_L T$). Hence $\bar m < M_{\mathrm{st}}\,2^{-6(w + \ell)}$.
By Markov's inequality (combining with clipping-bad probability
$\le 2^{-10(w + \ell)}$), the stage has $O(M_{\mathrm{st}}\,2^{-4(w + \ell)})$
bad vertices outside probability $O(2^{-2(w + \ell)})$, summable over stages.
Every remaining good set $A$ of size $< \lceil X^3 \rceil$ obeys
$\excop_{\mathrm{true}}(A) \le (L/10)|A|$, so Part~(2)'s invocation of
Lemma~\ref{lem:tight-personal-replay} yields
$\excop_{\mathrm{true}}(S) \le (L/10 + O(B_* + L/100) + O(aT))|S| \le L |S|$
for every good $S$ (large $C_L$, since the $O(aT)$ constant is independent of
$C_L$).
\end{proof}

\section{Wide-position rules and polynomial-gap fixed-depth subdivisions}\label{sec:tight-subdiv}

We now assemble the wide-position primitives of
Sections~\ref{sec:tight-promotions}--\ref{sec:tight-epochs} into a
nonterminal fixed-depth subdivision on the shared physical rank clock of
Section~\ref{sec:adv-closure}, valid across the full subpolynomial arboricity
range $2 \le a \le X^{\delta_1}$ ($\delta_1 := 10^{-300}$).
Section~\ref{subsec:ts-wide-rules} implements a single nonroot stream of wide
positions (Theorem~\ref{thm:tight-wide-rules}), handling both child-to-child
crossings and same-child unequal-label comparisons via a two-price crossing
order, capped position vetoes, zero-omission overlapping-cut common classes,
weighted unit-letter queues, joint proposal reweighting, and $\tau$-scaled
personal replay. Section~\ref{subsec:ts-poly-gaps} builds the constant-depth
subdivision above two terminal levels of arities
$B_p = B_f = 2^{\lfloor 0.00005 \log_2 X \rfloor}$, treats the root level
($m = q$) via Theorem~\ref{thm:tight-root-labels}, tallies the immutable common
$W$-epoch header at $O(a q / J^3)$ bits, and verifies every exponent and
arboricity margin uniformly for $g \le G \le X^{\zeta_{\mathrm{sub}}}$ and
for observed-gap routing $g \le \lambda \le D$ with $G = O(D + J)$
(Theorem~\ref{thm:tight-deg-ranks}), matching $[g, F_{\mathrm{gap}}]$ with
$F_{\mathrm{gap}} = 2^{\lfloor \xi \log_2 X \rfloor}$ and leaving the two
terminal levels as a plug-in interface for the next section with no forward
dependency.

We follow the Part~IV standing conventions (Lemma~\ref{lem:game}
and~\eqref{eq:adv-params}), keeping the explicit upward dyadic rounding of~$q$
and setting the cell width $g := \lceil J / 100 \rceil$:
\begin{equation}\label{eq:ts-base-scales}
  X := \lceil \log_2(4n) \rceil, \quad
  J := \lceil \log_2(2X) \rceil, \quad
  Y := \lceil \log_2(2J) \rceil, \quad
  q := \Pow\bigl(\sqrt{X / J}\bigr), \quad
  g := \lceil J / 100 \rceil.
\end{equation}
Write $F_{\mathrm{vol}} := \sum_{v \in V} 2^{r_v}$ for the rank volume of the
shared physical rank process $E_{\mathrm{phys}}$ of Lemma~\ref{lem:adv-clock}
(Algorithm~\ref{alg:adv-clock}, cap $r_{\mathrm{cap}} = 4X$), and let
$\eta_{\mathrm{ts}} > 0$ be the exponent of Lemma~\ref{lem:adv-two-scale}
defined by $3^{4 + 2\eta_{\mathrm{ts}}} = 81.5$.

\subsection{Implementing a stream of wide positions}\label{subsec:ts-wide-rules}

Consider first a single nonroot stream whose positions span $m$ cells of $g$
ranks each, with $m$ a power of two dividing $q$. Fix constants
$\epsilon, \sigma \in (0, 1/2)$, $\tau > 0$, and an integer multiple $G = g r$
($r \ge 1$) obeying
\begin{equation}\label{eq:ts-wp-tau}
  0 < \tau < \min\{0.01,\; \sigma / 2,\; \sigma \eta_{\mathrm{ts}} / 8\},
  \qquad
  \beta := \frac{\tau}{1000},
  \qquad
  X^\sigma \le m \le q X^{-\epsilon},
\end{equation}
with either $1 \le r \le J^A$ (fixed $A \ge 1$) or $g \le G \le X^\zeta$
(fixed $0 < \zeta < \beta / 10$). Thus $2\tau < \sigma$,
$m \ge X^\sigma \ge T^2$ (for~$T$ below), and
$\tau + \beta + \zeta < 1.0011\tau < \sigma$, with $g \le X^\zeta$ for large
$X$. Fix $\delta_a \in [0, 1/4)$ and $u_0 > 0$ satisfying
\begin{equation}\label{eq:ts-wp-arbor}
  5 u_0 + \delta_a < \min\{\epsilon,\; \tau / 2\},
  \qquad
  \delta_a < \min\Bigl\{\epsilon - 4 u_0,\;
    \tau - 5 u_0 - \beta,\;
    \frac{59}{60}\tau,\;
    0.5\tau - 2\beta\Bigr\},
\end{equation}
and any integer $2 \le a \le \max\{J^{10000},\; X^{\delta_a}\}$. Set
\begin{equation}\label{eq:ts-wp-params}
\begin{gathered}
  T := 2^{\lfloor \tau \log_2 X \rfloor}, \qquad
  H := g T, \qquad
  W := g q, \qquad
  u_{\mathrm{ep}} := 2 T, \qquad
  w := u_{\mathrm{ep}} W, \qquad
  \ell := \lfloor g / 4 \rfloor, \\
  B := 2^{\lfloor \beta \log_2 X \rfloor}, \qquad
  P := \lceil C_P a q \rceil, \qquad
  L := \lceil C_L a T \rceil,
\end{gathered}
\end{equation}
for large fixed $C_L, C_P \ge 1$ chosen acyclically below. Each physical epoch
spans $q$ cells ($W = g q$ ranks). The stream uses active epochs of one parity
and active positions of one parity per active epoch, separating consecutive
active positions by at least $m g$ inactive ranks (for $m < q$, and by a full
inactive epoch of $W \ge m g$ ranks across epoch boundaries). Each stage
comprises $u_{\mathrm{ep}} = 2T$ consecutive epochs ($T$ active), aligned at
multiples of $w$. Since $\tau < 0.01$ and $g q^2 = \Theta(X)$, for large $X$
we have $w = O(\sqrt{X J}\, X^\tau) = o(X)$, $X / W = O(q)$,
\begin{equation}\label{eq:ts-wp-stagecost}
  \Bigl(1 + \frac{X}{w}\Bigr) L
  = O\Bigl(\Bigl(1 + \frac{q}{T}\Bigr) C_L a T\Bigr)
  = O(C_L a q),
\end{equation}
$P \le X^{1/2 + \delta_a + o(1)} \le X$ (as $\delta_a < \tau / 2 < 0.005$), and
$n_{\mathrm{pos}} \le T (1 + q / m) = O(T q / m) \le X$ active positions per
stage.

\paragraph{Routing and entry-label assumptions.}
The stream runs inside an aligned Mode~I stage system
(Lemmas~\ref{lem:adv-departure} and~\ref{lem:adv-volume}) with its own private
palette $[P]$ in a fixed order per stage, plus private inter-stage crossing
palettes of $16a$ colors per lower stage. A stage of nominal bottom
$s_{\mathrm{st}}$ has capacity
$M_{\mathrm{st}} := \min(n, \lfloor 4n\, 2^{-s_{\mathrm{st}}} \rfloor)$,
departure floor $s_{\mathrm{st}} + w$, and trailing overlap
$\ell = \lfloor g / 4 \rfloor$. Each active position is subdivided into at most
$B$ consecutive children (in increasing rank order), and the stream has one of
two types:
\begin{enumerate}
  \item[(I)] \emph{Crossing stream:} every routed copy crosses from a lower to
    a higher child of the active position.
  \item[(II)] \emph{Unequal-child-label stream:} every routed copy lies in one
    child and carries unequal binary child labels of length at most
    $\lceil C_{\mathrm{lbl}} a q \rceil$ bits (fixed $C_{\mathrm{lbl}} \ge 1$),
    immutable throughout that child; one palette $[P]$ serves all children via
    a directed binary difference code.
\end{enumerate}
Every delivered copy $e = xy$ satisfies $r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}}$
(issuer $x$), gap $\lambda := r_y^{\mathrm{pre}} - r_x^{\mathrm{pre}} \ge g$,
and both endpoints in the same active position and active stage (neither in a
prior stage's trailing $\ell$-strip). It receives truncated weight
$j_e := \min(r, \lfloor \lambda / g \rfloor) \in \{1, \ldots, r\}$ and weighted
length $g j_e$; routed copies are assumed to have maximum degree at most $2^G$
(at least on the truncated-weight copies), while unrelated streams stay in
$E_{\mathrm{phys}}$ outside this stream's ball graph. Fix a constant $b' > 0$.
Before any epoch activity, both endpoints share an immutable common epoch
header holding the short-path epoch integer below ($o(q / J^{b'})$ bits);
before any use in active position $j$, they share an immutable position-$j$
label consisting of the greedy position integer below and an independent
uniform fresh word of length $R_p \ge q / J^{b'}$ (assumed actually compared by
the parent), with all actual entering roles and ranks registered before drawing
the fresh word. The initial degree split, unequal-header comparison, and parent
position-label comparison are priced separately.

\begin{theorem}[Wide-position stream implementation]\label{thm:tight-wide-rules}
Fix $\epsilon, \sigma, \tau, \beta, \delta_a, u_0, C_{\mathrm{lbl}}, b'$,
either $A$ (for $1 \le r \le J^A$) or $\zeta \in (0, \beta/10)$ (for
$g \le G \le X^\zeta$) obeying~\eqref{eq:ts-wp-tau}--\eqref{eq:ts-wp-arbor},
and a rank-volume margin $\gamma_0 \in (0, 1/8)$. Then there exist fixed
constants $C_\mu, C_2, C_L, C_P \ge 1$ (independent of $n, a, m, G$, chosen
acyclically before the threshold on $X$) such that, for all sufficiently large
$X$, all dyadic $m$ dividing $q$ obeying~\eqref{eq:ts-wp-tau}, all
$2 \le a \le \max\{J^{10000}, X^{\delta_a}\}$, and every fixed deterministic
adaptive adversary, the Type~\textup{(I)} or~\textup{(II)} randomized trial
uses $O(a q)$ real colors total (stage pool plus private inter-stage palettes)
and, embedded in any finite observation tree with finitely many other streams
and continuous posterior-signal decision nodes via
Lemma~\ref{lem:tight-simul-reweight}(2), satisfies the following---apart from
explicit pathwise stopped failure events of total probability $o(1)$, summable
over polynomially many streams, stages, and positions, with all error and
volume constants uniform in $m$ and $G$:
\begin{enumerate}
  \item \emph{(Menus, reweighted probabilities, and single-position excess.)}
    Every tested proposal retains $N \ge 2 p_*$ surviving colors, where
    $p_* := \frac{1}{2}\lceil C_5 a q \rceil \ge a q$ ($C_5 \ge 8192$). The
    joint proposal law gives each surviving color ordinary probability at most
    $2 / N \le 1 / p_*$ (leaving all fixed-chance fresh-word laws unchanged),
    ensuring $\sum_e j_e q(c) \le 1 / 64$ for every actor, color, and epoch.
    In each active position $j$, the physical forest of position $j$'s assigned
    edges (started from singletons) has all-set excess at most
    $F_{\mathrm{phys}} := \lceil C_\mu a B \rceil$ per vertex on every prefix,
    so any two actors share a physical component in at most
    $2 F_{\mathrm{phys}}$ colors of position $j$.

  \item \emph{(Two-price cuts, dormancy, and retained-record overlap.)}
    Each nonfinal active position $j$ is followed in its inactive gap by a
    single election cut (thresholds $C_2 L$ on the through-position-$j$ true
    trees and $C_2 F_{\mathrm{phys}}$ on position $j$'s physical partition,
    with good-before-bad peeling and all witnesses retained) and an entry
    checkpoint $z_{j+1}$ for position $j+1$, leaving margins
    $\ge \frac{1}{5} m g$ before and after both. Along any member's trace in
    any color, at most one genuine virtual election change occurs per active
    epoch (at most $T$ per stage), and active physical suffixes within an epoch
    contain no intervening election. Every good member $v$ obeys
    $D_v(j) \le C_3 \theta \log(2/\theta) L$ for every position $j$, for a
    small fixed $\theta > 0$ chosen before $C_L$ and $C_3$ independent of
    $\theta, C_L$.

  \item \emph{(Common classes, weighted queues, and position fields.)}
    For $b := \lceil J^4 \rceil$, every pre-draw common class across $b + 1$
    colors has size at most $M_0$ with
    $\log_2(2 + M_0) = O(J^2(B G + b J)) = o(H)$. Weighted unit-letter queues
    keep permanent visible lists of log size $O(H)$ and permanent rank lag
    $O(H)$, with at most $B_* = O(G J + G + (b + 1) J)$ invisible colors per
    good member at every completed state. The greedy position integer and
    short-path epoch integer fit deterministically in $o(q / J^{b'})$ bits each:
    $O(J^3(D_* + J))$ and $O(J D_1 G + J)$ bits, where
    $D_* = O((B G + g) T (1 + q/m))$ and $D_1 = \lceil X^{3\tau/4} \rceil$.

  \item \emph{(Bad population and all-set true-tree excess.)}
    Declaring each detected group of at most $\lceil X^3 \rceil$ good members
    with true-tree excess exceeding $(L / 10)$ times its size bad (with
    mandatory stage departure) yields $\Exp[|S|] < M_{\mathrm{st}}\, 2^{-6(w + \ell)}$
    for the union $S$ of all selected groups per stage, hence
    $|S| \le M_{\mathrm{st}}\, 2^{-4(w + \ell)}$ outside probability
    $2^{-2(w + \ell)}$. On every prefix, every set $U$ of remaining good
    members satisfies $\excop_{\mathrm{true}}(U) \le L |U|$, and every color
    class is globally acyclic (Lemma~\ref{lem:adv-departure}(3)--(4)).

  \item \emph{(Rank-volume and cut-multiplicity budgets.)}
    Every integer rank level carries $O(1)$ rank-cut demands of this stream
    (displaceable by $O(1)$ integer ranks to avoid other streams). Counting all
    permanent physical, virtual, paid-list, certificate, candidate, holder, and
    synchronizing links, both rank-cut pressures, both personal-path cutoff
    demands, and Mode~I departure-floor demands (at departure price
    $\delta_{\mathrm{dep}} := 4 L$, verifying~\eqref{eq:adv-mode1-hyp}), the
    stream's total non-physical rank-volume charge at every frozen-completed
    state is at most $\gamma_0 F_{\mathrm{vol}} + o(n)$, with $o(n)$ summable
    over polynomially many stages and streams.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Acyclic order of constants.}
Fix all constants before choosing the threshold on $X$: first the rank-link and
ball-growth constants (Lemma~\ref{lem:adv-clock}(6)), $C_{\mathrm{psf}}$ and
$C_\mu$ (Theorem~\ref{thm:adv-psf}), and $C_2$ (large enough for $\gamma_0$,
fixing the retained-record constant $C_E$ independently of $\theta, C_L$); next
$C_6, C_7, C_8, \theta_{\mathrm{ovl}}$, calendar constants $C_4, C_9$, queue
constants $C_{10}, C_A, C_D$, and the disclosure/stable-block constants
$\delta, C_1, C_2^{\mathrm{blk}}, C_3^{\mathrm{int}}$ of
Theorems~\ref{thm:tight-wide-disclosures}--\ref{thm:tight-wide-receivers}
(using only the preset bound $p_* \ge a q$); next $\eta_{\mathrm{cv}} := 1/64$
and $\theta \in (0, 1/16)$ making the delayed-contact coefficient
in~\eqref{eq:ts-wp-delayed} at most $1/100$; next $C_L$ large enough to absorb
the $C_L$-independent immediate-contact, personal-replay, and single-insertion
terms, setting $\delta_{\mathrm{dep}} := 4 L$ ($R_\delta = 1$); and finally
$C_5 \ge 8192$ ($p_* := \frac{1}{2}\lceil C_5 a q \rceil \ge a q$) and $C_P$
large after $\theta, C_L, C_5, C_{\mathrm{lbl}}$ to absorb all structural,
code, veto, and filter deductions.

\paragraph{Actors, single-position rules, and physical excess.}
In each aligned Mode~I stage ($\delta_{\mathrm{dep}} = 4 L$; cf.\
Theorem~\ref{thm:tight-full-width} and Lemma~\ref{lem:adv-departure}), true
local color trees start as singletons and keep all assigned edges until stage
end. The first departure freezes a tree for the rest of the stage; the Hall
matching of Lemma~\ref{lem:adv-departure}(2) keeps at most one eligible
designation per frozen tree and preserves eligible isolated members. Nothing
acts in the trailing $\ell$-strip of an outgoing stage; inter-stage crossings
use the lower stage's private $16a$-color palette (mandatory departure on
exhaustion), totaling $16a \lceil 4X / w \rceil = O(a q)$ colors.

Each active epoch begins from its entering true parts, and each active position
from its entering actors. Only a part's single unissued actor may act in a
color $c$; on a physical issue $x \to y$, $y$ becomes holder and $x$ is barred
from \emph{both} issuing and receiving $c$ for the rest of the physical epoch.

In Type~\textup{(II)}, add the child-top bar rule
(Lemma~\ref{lem:adv-dircode}(2)): in each child $i$, the directed difference
code assigns disjoint issuer ($c \notin A_z$) and receiver ($c \in A_z$) sets.
If the issuer $x$ of a receipt $x \to y$ in color $c$ inside child $i$ crosses
child $i$'s top $b_i$ strictly before $y$ (comparing individual unit steps in
the fixed order of Algorithm~\ref{alg:adv-clock}), bar $y$ in $c$ when $y$
crosses $b_i$, for the rest of the position. Since $r_y < b_i \le r_x$ when $x$
crosses $b_i$, Lemma~\ref{lem:adv-clock}(2) gives at most $64a$ such bars at
$y$ per child, hence at most $64 a B$ per position, in addition to earlier
votes and bars.

In both types, every physical color path inside one position has at most $B$
steps: Type~\textup{(I)} jumps strictly upward between children, while in
Type~\textup{(II)} a receiver in child $i$ cannot issue $c$ there (opposite
code roles) and issues cannot descend. Lemma~\ref{lem:adv-clock}(3b) (with
$L_{\mathrm{int}} = m g$ and $W = q g$) bounds every actor's weighted issue sum
$\sum j_e$ by $64 a m$ per position (hence $\le 64 a m$ issues) and $64 a q$
per epoch. In Type~\textup{(I)}, every issue from child $i$ straddles $b_i$, so
summing Lemma~\ref{lem:adv-clock}(2) over the $\le B - 1$ internal child tops
gives at most $64 a B$ issues per actor per position.

For the physical partition of a single active position $j$ (its assigned edges,
started from singletons), we claim that for large fixed $C_\mu$, every vertex
set $U$ and prefix obey
\begin{equation}\label{eq:ts-wp-F}
  \sum_{c \in [P]} \sum_{Q} \bigl(|Q \cap U| - 1\bigr)_+
  \le F_{\mathrm{phys}}\, |U|,
  \qquad
  F_{\mathrm{phys}} := \lceil C_\mu a B \rceil.
\end{equation}
In Type~\textup{(I)}, every nonroot of a physical tree $Q$ issued in position
$j$, bounding the sum by at most $64 a B |U|$. In Type~\textup{(II)}, apply
Theorem~\ref{thm:adv-psf} to position $j$ after prior structural exclusions,
with one batch $A_{y, c}$ per receiving actor $y$ and color $c$, immediate
certification, $M = 2$, and the preliminary lower bound $p \ge a q$ verified
below. Issuers in $A_{y, c}$ are distinct (at most one issue of $c$ per actor
per epoch), each earlier spoke lies in one offered option,
$D_{\mathrm{cert}} \le 64 a m$, and physical degree is at most $2^G$.
By~\eqref{eq:adv-psf}, on every surviving history (including under the
nonuniform reweighted law below),
\[
  Z_{\mathrm{leaf}}(U)
  \le C_{\mathrm{psf}}
      \biggl(a + \frac{2 a (64 a m)}{a q} + \frac{\log(2 + 2^G)}{\log 2}\biggr) |U|
  = O(a + G + a m / q)\, |U|
  = o(a B)\, |U|,
\]
since $m \le q$ and either $G \le X^\zeta$ ($\zeta < \beta$) or
$G \le g J^A = o(B)$. In each color $c$ and physical tree $Q$ with unique
unissued root $r_Q$, delete every $(x, c)$ ($x \in U$) where $x$ issued
$x \to y$ in some child $i$ and $y$ later issued $c$ in a strictly higher
child. Because $y$ was not barred at $b_i$, $y$ crossed $b_i$ before $x$, so
$r_x < b_i \le r_y$ then; Lemma~\ref{lem:adv-clock}(2) deletes at most $64a$
incidences per $x \in U$ per child, at most $64 a B |U|$ total. Every remaining
nonroot $x \in U$ in $Q$ belongs to $U_{r_Q, c} \subseteq A_{r_Q, c} \cap U$
(having issued directly to $r_Q$). The residual excess in $Q$ is
$(|U_{r_Q, c}| - 1)_+ \le (|A_{r_Q, c} \cap U| - 1)_+$ if $r_Q \notin U$, and
$|U_{r_Q, c}| \le (|A_{r_Q, c} \cap U| - 1)_+ + \ind[U_{r_Q, c} \neq \varnothing]$
if $r_Q \in U$. Each nonzero indicator with $r_Q \in U$ witnesses a distinct
edge inside $U$, totaling at most $a |U|$ by arboricity. Summing
gives~\eqref{eq:ts-wp-F}; in particular, any two actors meet in at most
$2 F_{\mathrm{phys}}$ colors in position $j$, with no knowledge of future
surviving roots needed at any proposal.

\paragraph{One crossing order for both prices and dormancy after winning.}
Index the stage's active positions in increasing rank order as
$j = 1, \ldots, n_{\mathrm{pos}}$, where position $j$ is $[s_j, b_j)$ with
$b_j = s_j + m g$ and $s_{j+1} \ge s_j + 2 m g$. For $j < n_{\mathrm{pos}}$,
place one election cut $\gamma_j$ at
$z(\gamma_j) := s_j + m g + \lfloor m g / 4 \rfloor$ and one entry checkpoint
$z_{j+1} := s_{j+1} - \lfloor m g / 4 \rfloor$, each shifted by $O(1)$ integer
ranks for disjointness across concurrent streams; for large $X$, this
gives~\eqref{eq:twp-disc-gap} with $\nu = 1/5$.

At $\gamma_j$, impose two simultaneous permanent rank-cut demands
(Lemma~\ref{lem:adv-rankcut}) on good members: threshold $C_2 L$ on the true
partitions \emph{through position $j$}, and $C_2 F_{\mathrm{phys}}$ on position
$j$'s physical partitions. Whenever the whole true trees obey
$\excop_{\mathrm{true}}(U) \le L |U|$ on all good sets $U$, containment gives
the same price $L$ through position $j$ without summing over prefixes (as in
Theorem~\ref{thm:tight-full-width}(2)); \eqref{eq:ts-wp-F} is independent of
this. Both excess bounds are verified on the triggering insertion \emph{before}
installing new demands. All earlier crossers (including bad vertices and
subsequently frozen parts) remain witnesses; restoring $\nu_{\mathrm{bad}}$ bad
vertices adds slack $\Delta_{\gamma_j} \le P \nu_{\mathrm{bad}}$ to each
relation. In each phase of multi-round cleanup (Lemma~\ref{lem:adv-rankcut}(2),
$t = 2$), peel newly crossed good members before bad ones: in any remaining
good subset $R$, the two average peer counts are at most $2 L$ and
$2 F_{\mathrm{phys}}$, so some member simultaneously has counts at most $4 L$
and $4 F_{\mathrm{phys}}$ (hence $\le 8 L, 8 F_{\mathrm{phys}}$) and is placed
last; bad batch members are appended afterward, keeping earlier settled batch
order. Prior to the phase, every good member's counts against earlier settled
crossers (including bad ones) were at most $C_2 L$ and $C_2 F_{\mathrm{phys}}$,
plus at most $1$ from the triggering insertion ($0$ in later phases of the same
cleanup). Thus every good member sees $O(L)$ true and $O(F_{\mathrm{phys}})$
physical earlier peers both at crossing and below $\gamma_j$ (including bad
witnesses). Crossed levels are processed in increasing rank order.

At a true part's first crossing of $\gamma_j$, freeze it against actions in
position $j$ or lower. Only the first crosser may continue in this stage; later
crossers with an earlier peer incur a permanent bar in that color. If the first
crosser is already barred or ineligible, install no replacement and freeze the
dead part at its previous holder (stationary-frozen convention,
Lemma~\ref{lem:adv-cooldown}(2)). An idle part's crossing preserves its
isolated eligible input. Below $\gamma_j$, the veto against merging with a tree
meeting an earlier crosser of $\gamma_j$ is bounded by the same unfinished
true-peer count (reaching any higher cut required crossing $\gamma_j$ first).
All freezes and bars take effect immediately.

Before its next physical participation, a true part has at most one member with
a possible continuing right: an earlier loser below its own cut cannot reach a
new cut without first crossing the earlier one and incurring its bar. Thus,
when a position physically merges parts, any new continuing winner must be one
of its physical input actors (another member ends activity), and an idle
position cannot switch continuing rights to a different member. If an eligible
first crosser differs from the unissued root of position $j$'s physical
component, install it as winner and add a permanent virtual edge (weight $1$,
length $g$) from the previous holder. Being a nonroot, this winner
\emph{issued} color $c$ in position $j$, so the two-sided epoch cooldown keeps
it \emph{dormant} (unable to issue or receive $c$) until the next active epoch.
At each subsequent idle vote in that epoch, either this same dormant winner
crosses first (no virtual edge) or the tree dies permanently. Charging a change
at an epoch's last active position to that epoch, every member's trace in $c$
makes at most \emph{one genuine virtual move per active epoch} ($\le T$ per
stage). In the whole-epoch physical partition (started from singleton entering
actors, ignoring dormant rights), a virtual change ends further epoch use, and
otherwise the sole continuing actor is the unissued root; hence every active
physical suffix in an epoch follows the original physical issues (enabling
Lemma~\ref{lem:tight-personal-replay}), and no vote enlarges a physical
component.

Holder ranks are nondecreasing between settled snapshots: physical issues raise
rank strictly, and before a virtual change at $\gamma_j$ no member of the true
part (including old merger sides) had reached $\gamma_j$, whereas the new
holder has (no assertion is needed for intermediate unit-round overshoots).
Each virtual edge joins one old and new actor of one part at one cut and color,
giving virtual degree $\le 2 P n_{\mathrm{pos}} = \operatorname{poly}(X)$.
Permanent directed holder links from each member to every current and past
holder of allowance $\lceil C_{\mathrm{dir}} J \rceil$ (large fixed
$C_{\mathrm{dir}}$) have outdegree
$O(P (T + n_{\mathrm{pos}} B)) = \operatorname{poly}(X)$. Both families cost
$2^{-\Omega(J)} F_{\mathrm{vol}} = o(F_{\mathrm{vol}})$ rank volume by
Lemma~\ref{lem:adv-clock}(4b) and~(6a).

\paragraph{Retained records and capped position vetoes.}
At each good member $v$, apply Lemma~\ref{lem:adv-cooldown}(3) with active
positions as epochs: set $S_1(v) := \varnothing$; at $\gamma_j$, let $F_j(v)$
be the colors where $v$ has an earlier physical peer from position $j$
($|F_j(v)| = O(F_{\mathrm{phys}})$) and $P_{j+1}(v)$ the colors where $v$ has
an earlier true peer through $\gamma_j$ ($|P_{j+1}(v)| = O(L)$); set
$S_{j+1}(v) := (S_j(v) \cup F_j(v)) \cap P_{j+1}(v)$, retaining the prior
record plus unfinished $F_j(v)$ while $v$ sits below $\gamma_j$. Since
$F_{\mathrm{phys}} = O(a B) = o(L)$, both $|S_{j+1}(v)|$ and
$|S_j(v) \cup F_j(v)|$ are at most $C_E L$ for a fixed $C_E$ depending only on
$C_2$. Moreover, $c \in F_j(v)$ requires $v$'s personal participation in
position $j$.

For any target position $j$ and good $v$, all colors in which $v$ has a remote
entering actor $x \ne v$ on any position-$j$ offer (either role, including
unchosen offers) lie in one record state: $S_j(v)$ if $v$ crossed
$\gamma_{j-1}$, else $S_i(v) \cup F_i(v)$ at the first unfinished $i < j$.
Indeed, at the first position $i_0$ whose vote switched the continuing actor
away from $v$, both $v$ and the new actor were physical inputs with the new
actor crossing first, putting $c \in F_{i_0}(v)$ (even if $v$ stays below
$\gamma_{i_0}$, so $i_0 \le i$); at every later cut $\gamma_k$ ($i_0 \le k < j$)
crossed by $v$, a witness preceded $v$, putting $c \in P_{k+1}(v)$. Thus $v$
has $O(L)$ distinct remote pairs $(x, c)$ across position-$j$ offers (stopping
at $v$'s last required use if $v$ becomes bad).

Partition $[P]$ equitably into $K_{\mathrm{bin}} := J^8$ bins (shared by all
sites), and include each bin in $A_j \subseteq [P]$ independently over
$j \in \{1, \ldots, n_{\mathrm{pos}}\}$ with probability
$\theta \in (0, 1/16)$. Since $K_{\mathrm{bin}} \theta^2 \gg J$ and
$n_{\mathrm{pos}} \le X$, Lemma~\ref{lem:tight-capped-veto}(2) implies that
outside static probability $X^{-\omega(1)}$, every $A_i$ has between
$\theta K_{\mathrm{bin}} / 2$ and $2\theta K_{\mathrm{bin}}$ bins
($|A_i| \ge \theta P / 4$), distinct $A_i, A_j$ share at most
$2\theta^2 K_{\mathrm{bin}}$ bins, and $A_i$ obeys~\eqref{eq:tp-veto-dom} for
all $j \ne i$ with an absolute constant $C_{\mathrm{dom}}$ independent of
$\theta$. At each $v$, run the two-stage capped veto of
Lemma~\ref{lem:tight-capped-veto}(1) on $S_i(v)$ with capacity $C_E L$,
deletion fraction $\eta_{\mathrm{cv}} := 1/64$, and targets
$\mathcal{I}_i := \{j : i < j \le n_{\mathrm{pos}}\}$ (freezing weights at
position-$i$ start, keeping target $j$ through the final posting before $j$
even if unfinished, and dropping $j$ at entry to $j$), requiring approval on
$v$'s personal position-$i$ uses as \emph{either} issuer or receiver. Since
$K_{\mathrm{bin}} F_{\mathrm{phys}} = O(J^8 a B) = o(a T) = o(L)$, we have
$|F_i(v)| \le \min\{\theta C_E L,\, C_E L / (\theta K_{\mathrm{bin}})\}$ for
large $X$, verifying~\eqref{eq:tp-veto-upd} for the whole batch $F_i(v)$ at
once (no per-bin election). Hence (with $D_v(1) = 0$)
\begin{equation}\label{eq:ts-wp-Dv}
  D_v(j) \le C_3 \theta \log(2 / \theta)\, L
\end{equation}
uniformly for every good $v$ and position $j$, with
$C_3 := C_*(C_{\mathrm{dom}}, 1/64) C_E$ independent of $\theta, C_L$, where
$D_v(j)$ counts all colors (all in $A_j$) in which $v$ has an entering
opportunity at a different actor on either side in position $j$.

\paragraph{Menus, calendar masks, and path-length bounds.}
Condition on $\{A_i\}$ (indexed by $i \in [0, n_{\mathrm{pos}})$) and overlay
calendar masks as in Theorem~\ref{thm:adv-ovl-cuts}: for each dyadic
$h = 2^k \le \Pow(n_{\mathrm{pos}})$ and integer $i_0 \ge 0$ with
$i_0 h < n_{\mathrm{pos}}$, exclude each $c \in [P]$ from
$W_{h, i_0} := [i_0 h, (i_0 + 2) h) \cap [0, n_{\mathrm{pos}})$ independently
with probability $1 / (C_4 J)$ ($n_{\mathrm{win}} = O(X J)$ windows, each
position in $\le C_4' J$ windows). For $C_4 \ge 8 C_4'$, each $c \in A_i$
survives all windows containing $i$ with probability $\ge 7/8$; since
$|A_i| = \Omega(\theta a q) \gg J$, Chernoff bounds give surviving domains
$D_{\mathrm{cal}, i} \subseteq A_i$ with $|D_{\mathrm{cal}, i}| \ge |A_i| / 2$
for all $i$ outside probability $\exp(-\Omega(\theta a q))$. Setting
$b := \lceil J^4 \rceil$, a fixed $b$-set survives a window with probability at
most $(1 - 1/(C_4 J))^b \le \exp(-b / (C_4 J))$, so the probability that some
$b$-set survives at least $t_W := \lceil C_9 J^2 \rceil$ canonical windows is
at most
\[
  \binom{P}{b} \binom{n_{\mathrm{win}}}{t_W}
  \exp\!\Bigl(-\frac{t_W b}{C_4 J}\Bigr)
  \le \exp\!\Bigl(O(b J + C_9 J^3) - \frac{C_9}{C_4} b J\Bigr)
  = 2^{-\Omega(J^5)}
\]
for large $C_9$. Thus deterministic static bin grants and calendar masks
satisfying both properties exist across all stages and streams.

In Type~\textup{(II)}, Lemma~\ref{lem:adv-dircode}(1) applied to
$\{D_{\mathrm{cal}, i}\}$ ($N_{\mathrm{dom}} = n_{\mathrm{pos}} \le X$,
$P_{\mathrm{dom}} = \theta P / 8$, $L_{\mathrm{bit}} = \lceil C_{\mathrm{lbl}} a q \rceil$)
with $C_P$ large after $\theta, C_{\mathrm{lbl}}$ gives
$L_{\mathrm{bit}} + \log_2(2 N_{\mathrm{dom}}) \le P_{\mathrm{dom}} / 64$, so
one static code $\{A_z\}$ ensures
$|(A_{z_y} \setminus A_{z_x}) \cap D_{\mathrm{cal}, i}| \ge |D_{\mathrm{cal}, i}| / 8 \ge |A_i| / 16$
for all $z_x \ne z_y$ (in Type~\textup{(I)}, the domain stays
$D_{\mathrm{cal}, i}$ of size $\ge |A_i| / 2$). Subtracting the capped-veto
exclusions on $A_i$ at both endpoints removes at most $2 |A_i| / 64 = |A_i| / 32$
colors, leaving at least $|A_i| / 32 \ge \theta P / 128$ colors (requiring no
bin-uniformity of $D_{\mathrm{cal}, i}$ or $A_{z_y} \setminus A_{z_x}$). Next
subtract the gross structural exclusions at both endpoints:
\begin{itemize}
  \item true earlier-peer exclusions across all $n_{\mathrm{pos}} - 1$ cuts
    (which also bound summed physical-cut counts):
    \begin{equation}\label{eq:ts-wp-gross}
      O\bigl(L (1 + T q / m)\bigr)
      = O\bigl(C_L a T (1 + T q / m)\bigr)
      = O(C_L a q),
    \end{equation}
    since $T^2 \le m$ by~\eqref{eq:ts-wp-tau};
  \item child-top direct bars, $O(a B) = o(a q)$, and own issues held through
    the current epoch, $O(a q)$;
  \item unfinished crossing veto, $O(L)$, and current stage departure veto,
    $< \delta_{\mathrm{dep}} = 4 L$ (Lemma~\ref{lem:adv-departure}(1));
  \item earlier-stage missed designations, at most
    $(1 + 4X / w) \delta_{\mathrm{dep}} = O(C_L a q)$
    by~\eqref{eq:ts-wp-stagecost}.
\end{itemize}
For $C_P$ large after $\theta, C_L, C_5$, these remove at most $\theta P / 256$,
leaving at least $\theta P / 256 \ge \frac{8}{7} C_5 a q$ colors (verifying
$p \ge a q$ for~\eqref{eq:ts-wp-F}). In Type~\textup{(II)},
Theorem~\ref{thm:adv-psf} removes at most $1/8$ of these, leaving
$N \ge C_5 a q$ colors (directly so in Type~\textup{(I)}). With
$p_* := \frac{1}{2}\lceil C_5 a q \rceil \ge a q$ ($C_5 \ge 8192$), any law
from Lemma~\ref{lem:tight-simul-reweight}(2) with $\delta_{\mathrm{ord}} = 1/2$
satisfies $q(c) \le 2 / N \le 1 / p_*$, so every actor, color, and epoch obeys
$\sum_e j_e q(c) \le 64 a q / p_* \le 128 / C_5 \le 1 / 64$ (including on any
triggering proposal).

For earlier contacts and holder paths, set
\begin{equation}\label{eq:ts-wp-Dstar}
  D_* := C_6 (B G + g) T (1 + q / m)
\end{equation}
for large fixed $C_6$. Since every path uses at most $B$ physical steps of
length $\le G$ per active position (over $\le T(1 + q/m)$ positions) and at
most $T$ virtual steps of length $g$, every historical path (including through
a final action) has weighted length at most $D_*$. Because
$B G + g = O(X^{0.0011\tau + o(1)})$ and $m \ge T^2 = X^{2\tau - o(1)}$
($\tau < 0.01$), we have $(B G + g) T / m = O(X^{-0.9989\tau + o(1)})$ and
$(B G + g) T = O(X^{1.0011\tau + o(1)}) = o(q / X^{0.4})$, so
$J^d D_* = o(q)$ for every fixed $d > 0$ (in particular $J^3 D_* = o(q / J^{b'})$
and $J^{b'} D_* = o(q)$). By Lemma~\ref{lem:adv-clock}(6), closed balls of
weighted radius $\rho$ in the physical-and-virtual graph have log size
$O(\rho + J)$ and permanent stable rank displacement $O(\rho)$. At each active
position $j$, assign each entering actor (sequentially within a batch, after
registering all current holders of actual entering parts and present ranks,
before drawing the fresh word) the least positive integer avoiding all earlier
position-$j$ actors within weighted distance $C_3^{\mathrm{int}} J^3 (D_* + J)$;
this uses $O(J^3(D_* + J)) = o(q / J^{b'})$ bits, and inactive actors obey the
same pre-word registration (later holder changes cannot supply earlier slots).
The fresh uniform word has length $R_p \ge q / J^{b'}$, so $D_* + J = o(R_p)$.

\paragraph{Common classes before service.}
With $b = \lceil J^4 \rceil$, we claim that on every completed prefix passing
the covering stop below, for any $b + 1$ distinct colors with one specified
insertion draw per color, any family lying together in the old issuing true
part \emph{before} that draw in all $b + 1$ colors has size at most $M_0$ with
\begin{equation}\label{eq:ts-wp-M0}
  \log_2(2 + M_0) = O\bigl(J^2 (B G + b J)\bigr) = o(H),
\end{equation}
using no physical or true service conclusion (since
$J^2 B G = O(X^{0.0011\tau + o(1)}) = o(T)$ and $J^2 b J = O(J^7) = o(T)$).

Apply Lemma~\ref{lem:tight-sync-split}(2) on the physical-and-virtual graph
with $D_{\mathrm{rad}} := D_*$ (noting
$R_p \ge q / J^{b'} \ge C_1^{\mathrm{cov}}(D_* + J)$) and
$q_{\mathrm{b}} = n_{\mathrm{pos}} \le X$: each anchor $u_{\mathrm{anc}}$
records entering member ordinals in its growing $(C_{\mathrm{rad}} D_*)$-ball;
at each position-word draw, register eligible pre-word memberships and roles
already listed; for each ordered anchor pair $(u_1, u_2)$, greedily cover and
mark to stability (fixed order) every pair of distinct uncovered same-position
slots with equal words and compatible references (one mark covers a slot for
all qualifying colors at $(u_1, u_2)$; colors, positions, and holder changes
per member are $\operatorname{poly}(X)$), stopping if any pair reaches
$\lceil C_7 X / R_p \rceil$ markings. This stop fails with probability
$2^{-\Omega(X)}$ ($O(X)$ anchor bits plus $O(D_* + J) = o(R_p)$ per matched
pair), leaving \emph{zero omissions} ($f = 0$) among eligible pairs. Input
parts at one position are disjoint, and across positions of a color they are
laminar: even when insertions cross position order, an entering part is frozen
against lower-position uses by the preceding vote, fixing its earlier
memberships at its own slot.

On any contiguous interval $I$ of $h$ active positions
($1 \le h \le n_{\mathrm{pos}}$), paths from the first passing snapshot (after
the preceding inactive vote) through $I$ have weighted length at most
$D_I := C_I h (B G + g)$. Impose the directed synchronizing demands of
Lemma~\ref{lem:tight-sync-split}(2) with allowance
$\Lambda_I := \lceil C_3^{\mathrm{dir}} (D_I + J) \rceil$ from each source $x$
through all ordered anchor pairs $(u_1, u_2)$ within distance $D_I$ of $x$ to
the current holders of their previously marked slots in $I$, recomputed after
every physical or virtual update on newly available anchor paths (keeping old
targets, using only marks from earlier completed word groups, before the next
word group). Summing over the $O(J)$ scales (and $n_{\mathrm{pos}} \le X$
intervals) yields log outdegree $O(h(B G + g) + J)$ and volume cost
$o(F_{\mathrm{vol}})$ for large $C_3^{\mathrm{dir}}$; a target already above
$I$ never uses a position remaining in $I$.

Set the middle-third overlap
$\Delta_h := \lceil C_8 (1 + h (B G + g) / (m g)) \rceil$. At least $\Delta_h$
inactive gaps of width $m g$ separate positions $< j$ from positions
$\ge j + \Delta_h$, giving rank separation $\Omega(\Delta_h m g) > \Lambda_I$
for large $C_8$ (allowing for entry appointments, since
$m g \ge X^\sigma g \gg B G + g + J$). Since $(B G + g) / (m g) = o(1/J)$, we
have $\Delta_h \le h / 16$ for all $h$ above a large fixed constant
$\theta_{\mathrm{ovl}} \ge 16$, and in~\eqref{eq:adv-ovl-mult} of
Theorem~\ref{thm:adv-ovl-cuts},
\[
  \sum_{\substack{d' = 2^k \\ 1 \le d' \le \Pow(n_{\mathrm{pos}})}}
    \frac{\Delta_{d'}}{d'}
  = O\biggl(1 + \frac{J (B G + g)}{m g}\biggr)
  = O(1),
\]
so every canonical window has expected multiplicity
$\Exp[M(W_{d, i_0})] = O(1)$ under the analytical randomized middle-third pivot
tree.

Fix a $b$-subset $C_0$ of the $b + 1$ colors. Starting from singletons, any two
distinct vertices of the common family $U_{\mathrm{init}}$ first meet inside
$[0, n_{\mathrm{pos}})$ in every $c \in C_0$. Stopping each color separately at
its pre-draw snapshot (Lemma~\ref{lem:tight-sync-split}(1)), every
single-position physical component has at most $2^{O(B G + J)}$ actors
($\Gamma_{\mathrm{sp}} = O(B G + J)$). At each nonleaf $I$
($h > \theta_{\mathrm{ovl}}$) of the random pivot tree,
Lemma~\ref{lem:tight-sync-split}(3) splits $U$ into $U_L, U_R$ with pairwise
first meetings in $[\ell_0, j + \Delta_h)$ and $[j, \ell_0 + h)$ across
\emph{all} $c \in C_0$, and $|U| \le 2^{O(B G + b J)} |U_L| |U_R|$. At any leaf
$|I| \le \theta_{\mathrm{ovl}}$, members whose pairwise first meetings in some
$c \in C_0$ lie in $I$ share one terminal holder at the end of $I$ yet have
pairwise distinct entering actors into $I$ (all within weighted distance
$O(\theta_{\mathrm{ovl}}(B G + g))$ of that holder), giving
$\log_2(2 + |U|) \le O(B G + J)$ without a terminal spacing rule. Every
nonsingleton interval $I$ lies in a canonical window $W(I) \supseteq I$
admitting all $b$ colors of $C_0$; at most $\lceil C_9 J^2 \rceil$ windows
qualify. Summing $O(B G + b J)$ per nonsingleton node and averaging over the
pivots gives~\eqref{eq:ts-wp-M0} (using only word addresses, not queue
visibility).

\paragraph{Weighted service queues and entry disclosures.}
No trajectory clipping is needed: in one color, a member's holder makes at most
$B T (1 + q / m) = O(q X^{-0.999\tau}) = o(q)$ physical moves per stage and
emits at most $H_w := r B T (1 + q / m) = \operatorname{poly}(X)$ unit letters
($j_e$ letters per actual issue of the holder, including its first personal
issue; none for virtual elections). Run Lemma~\ref{lem:adv-queues}(6) case~(c)
with $b = \lceil J^4 \rceil$, $\phi \equiv 1$, and
\[
  h_0 := \lceil C_{10} T \rceil, \qquad
  B_q := 64 h_0, \qquad
  A_q := \lceil C_A G \rceil, \qquad
  D_q := \lceil C_D r H \rceil
\]
for large fixed $C_{10}, C_A, C_D$. Because $r = G / g \le X^\zeta = o(T/J)$ we
have $h_0 \ge C_h r J$, and with $u_{\mathrm{virt}} = T$ virtual steps of
length $g$, \eqref{eq:ts-wp-M0} gives
$\log_2(2 + M_0) + (b + 1) J + T g = O(H)$, meeting the lower bound on $D_q$.
Tag each registration by (new holder, epoch, color, and one bit for whether the
epoch's at-most-one virtual step has occurred), costing $O(J)$ bits and
separating dormant returns to an earlier actor within an epoch. Since each
registration consumes all waiting letters and any remainder of the triggering
draw has fewer than $r < B_q$ letters, each member registers at most once per
tag; earlier paid entries and links persist.

Core extraction (Lemma~\ref{lem:adv-queues}(2)) uses~\eqref{eq:ts-wp-M0} before
applying the new insertion for pressure, giving paid cap
$N_* = (1 + \lfloor \log_2 H_w \rfloor) M_0 (2 s_* P H_w + 1)^{b + 1}$ with
$s_* = \lceil X^2 \rceil$, so $\log_2(2 + N_*) = o(H)$. For case~(c), test each
extracted donor color $c$ (prescribed $t_c \ge 0$ units) through the first full
physical draw reaching $d_c := t_c + h_0 - r \ge h_0 - r$ units starting on the
next draw after registration. Before reaching $d_c$, there are at most $d_c$
physical-loss successors, the initial actor, and at most $T$ initial actors of
later active epochs (a dormant mid-epoch virtual installation creates no
issuing opportunity in that epoch). Since each actor-epoch pair has weighted
issuing probability sum $\le 1/64$, the normalized predictable sum is at most
$(d_c + r + T + 1) / (64 r) \le d_c / (16 r)$ for $C_{10} \ge 3$ and large $X$
(as $h_0 - r \ge r + T + 1$). A registration of size in $[z, 2z)$ crosses at
most $2z + r$ units and at most $T$ virtual steps to its earlier paid endpoint,
costing $O(g(z + r) + J T + H) = O(g(z + T))$ bits (relying on zero virtual
moves at idle position votes), and $(h_0 - r) / r \gg J$ pays donor
prescriptions. Thus paid-list overflow has probability $2^{-\Omega(X)}$.

By Lemma~\ref{lem:adv-queues}(1) at cutoff $2 B_q$, each good member has at
most
\begin{equation}\label{eq:ts-wp-Bstar}
  B_* := O\bigl((b + 1) J + A_q J + D_q / B_q\bigr)
       = O\bigl(G J + G + (b + 1) J\bigr)
\end{equation}
invisible colors at every completed state (as $D_q / B_q = O(G)$; thus
$B_* = J^{O(1)}$ for $r \le J^A$ and $B_* = O(X^{\zeta + o(1)})$ for
$G \le X^\zeta$). Retain every visible entry permanently at its holder and
earlier addresses (with color, role, and date metadata; first occurrence counts
dates, and updates per holder-name-color triple are $\operatorname{poly}(X)$).
Permanent bidirectional links between paid tags and members have log degree
$O(\log_2(2 + N_*) + J) = o(H)$ and allowance $\Theta(H)$; with $< 2 B_q + r$
unpaid units and $\le T$ virtual steps, every visible pair keeps permanent
stable rank lag $O(H)$ and every holder's permanent visible list has log size
$O(H)$ (an extra incidence at each of an actor's $\exp(O(G))$ copies fits since
$G = o(H)$).

Install the entry certificates, immediate candidate records, and guard graphs
$\mathcal{A}_j$ of Theorem~\ref{thm:tight-wide-disclosures} at checkpoints
$z_j = s_j - \lfloor m g / 4 \rfloor$, with $R := \lfloor X^{\sigma / 4} \rfloor$,
$b_0 := 2 F_{\mathrm{phys}}$, and $\xi_{\mathrm{del}} := \tau / 10$
($h_1 := X^{\tau / 10}$). Hypotheses~1--5 and~\eqref{eq:twp-disc-gap} hold (a
slot chosen while a member sits below the preceding inactive threshold is not a
certified short address), and~\eqref{eq:twp-disc-params} holds since
\begin{equation}\label{eq:ts-wp-disc-check}
  B G + J = o(H), \qquad
  J^3 D_* = o(q), \qquad
  J^3 (2 + X^{\sigma / 4}) H
  = O\bigl(g J^3 X^{\sigma / 4 + \tau}\bigr)
  = o(m g),
\end{equation}
using $\tau < \sigma / 2$ and $m \ge X^\sigma$. Hence
Theorem~\ref{thm:tight-wide-disclosures}(1)--(4) apply, with permanent
bidirectional links of allowance $\Theta(H)$ costing $o(F_{\mathrm{vol}})$
volume.

\paragraph{Small sets, joint reweighted law, and bad-population bound.}
At every insertion, before applying new pressures, inspect the completed
history through the preceding insertion (allowing at most one extra hit per
group on the triggering insertion) and repeatedly extract pairwise disjoint
groups of at most $\lceil X^3 \rceil$ good members with true-tree excess
strictly exceeding $(L / 10)$ times their size (fixed ties), marking them bad
with mandatory stage departure (there is no clipping badness). Index admitted
stage members by ordinals in $\{1, \ldots, M_{\mathrm{st}}\}$ (truncating at
capacity, unused ordinals isolated). Let $S$ be the union of all selected
groups on a full stopped history, each tracked through its own selection prefix,
and put $s := |S|$. Canonically concatenating member paths on actual color
mergers within each group yields joining edges of degree at most $2$ per member
per color (at most one per merger per group). Since each selected group $U$ has
$|U| \ge 2$ and excess $> (L / 10)|U|$, dropping at most one triggering-insertion
hit per group leaves at least $(L / 10 - 1) s$ completed-insertion joining
edges. Partition them into $M_d$ delayed and $M_1$ immediate contacts (a member
becoming visible after its position slot but before the hit sits in $M_1$ via
the $O(B G)$ movement bound; an endpoint hidden through the pre-hit state sits
in $M_d$ even if restored immediately afterward).

Applying Theorem~\ref{thm:tight-wide-disclosures}(4) with $\delta = 1/2$,
$\xi_{\mathrm{del}} = \tau / 10$, $b_0 = 2 F_{\mathrm{phys}} = o(a T)$,
and~\eqref{eq:ts-wp-Dv} (with $|I_v| = O_\tau(1)$ and
$h_1 J B_* = O(X^{\tau/10 + \zeta + o(1)}) = o(T)$, setting $\zeta := 0$ when
$r \le J^A$), and absorbing $\frac{1}{2} M_d$, gives
\begin{equation}\label{eq:ts-wp-delayed}
  M_d \le C_{11} \theta \log(2 / \theta)\, L s + o(a T)\, s,
\end{equation}
with $C_{11}$ independent of $\theta, C_L$.

Next apply Theorems~\ref{thm:tight-wide-issues}
and~\ref{thm:tight-wide-receivers} (taking $u_0$ for $\xi$, so
$M_{\mathrm{wid}} := X^{u_0}$ and
$K_{\mathrm{wid}} := C_1(1 + H / \log M_{\mathrm{wid}})$) to the $M_1$
immediate contacts alone. All inputs hold: $P = O(a q) \le X$,
$N \ge 2 p_* \ge p_* \ge a q$, $\le 64 a m$ issuing proposals per actor per
position, $O(L)$ remote entering pairs $(x, c)$ per member per position,
$B \le X^{\tau / 1000} \le X^{\tau / 20}$, $\le B + 1$ successive physical
holders per entering part per color per position, excess
$F_{\mathrm{phys}} = O(a B)$ by~\eqref{eq:ts-wp-F}, candidate incident counts
$\exp(O(H))$, and the guard graphs $\mathcal{A}_j$ with radius-$R$ disclosures.
Conditions~\eqref{eq:twp-iss-params} and~\eqref{eq:twp-rec-xi} follow
from~\eqref{eq:ts-wp-tau}--\eqref{eq:ts-wp-arbor}: in particular, the
small-probability first-issue term in Theorem~\ref{thm:tight-wide-issues}(3) is
$O(C_L a J X^{4 u_0} m / q)\, T \Exp[s] = o(T)\,\Exp[s]$ (as
$4 u_0 + \delta_a < \epsilon$), and the stationary-receiver term in
Theorem~\ref{thm:tight-wide-receivers}(1) is
$O(a J X^{5 u_0} (B + 1)(1 + C_L T / q))\,\Exp[s] = o(T)\,\Exp[s]$ (as
$5 u_0 + \delta_a + \beta < \tau$ and $T / q = o(1)$). Since
$J^3 D_* = o(q)$, Theorem~\ref{thm:tight-wide-disclosures}(3b) directly
enforces Condition~3 of Theorem~\ref{thm:tight-wide-receivers} (distinct timely
position-$j$ integers for distinct actors in any prior spatial block $A_j$,
including unchosen options). By Theorem~\ref{thm:tight-wide-disclosures}(1)
and~(3a), at most $O(J B_*) s$ immediate contacts have an untimely end and at
most $b_* := 2 B_* + 1$ colors per marked member and position lack the guard
(keeping original spatial partition masses unchanged in~\eqref{eq:twp-timely}),
with $J (b_* + B_*) = O(J(B_* + 1)) = o(T)$.

Equip all tested proposals with the joint reweighted law of
Theorems~\ref{thm:tight-wide-issues} and~\ref{thm:tight-wide-receivers}
(all-ones ordinary row with $\delta_{\mathrm{ord}} = 1/2$, plus row families
for both endpoints at all scales) via Lemma~\ref{lem:tight-simul-reweight}(2)
on the finite observation tree jointly with concurrent streams and
posterior-signal decision nodes, specifying all terminal events pathwise on
stopped leaves (fixed ties), leaving fixed-chance uniform position words
untouched, and keeping all candidate, queue, and replay stops pathwise (never
conditioned on $S$). In Type~\textup{(II)}, Theorem~\ref{thm:adv-psf}
guarantees~\eqref{eq:ts-wp-F} on every surviving choice sequence, hence under
this law as well. Theorem~\ref{thm:tight-wide-receivers}(2) (with small
$\delta$ and large $C_1$, independent of $C_L$) yields
$\Exp[M_1] = O_{u_0}(a T)\,\Exp[s]$ independently of $C_L$.

Choose $\theta$ so $C_{11} \theta \log(2 / \theta) \le 1 / 100$
in~\eqref{eq:ts-wp-delayed}, then $C_L$ large enough that
$\Exp[M_1] + o(a T)\,\Exp[s] + \Exp[s] \le (L / 50)\,\Exp[s]$. If (purely
analytically, never tested online) $\Exp[s] \ge M_{\mathrm{st}}\, 2^{-6(w + \ell)} > 0$,
then
\[
  (L / 10 - 1)\,\Exp[s]
  \le \Exp[M_d + M_1]
  \le \Bigl(\frac{1}{100} + \frac{1}{50}\Bigr) L\,\Exp[s] - \Exp[s],
\]
contradicting $\Exp[s] > 0$ (and if $M_{\mathrm{st}} = 0$, then $s = 0$). Hence
$\Exp[s] < M_{\mathrm{st}}\, 2^{-6(w + \ell)}$, and Markov's inequality gives
$s \le M_{\mathrm{st}}\, 2^{-4(w + \ell)}$ outside probability
$2^{-2(w + \ell)}$, summable over stages and streams.

\paragraph{Replay on arbitrary sets and per-insertion closure.}
To lift $\excop_{\mathrm{true}}(A) \le (L / 10) |A|$ (for all remaining good
$A$ of size $< t := \lceil X^3 \rceil$) to every remaining good set $U$, apply
Lemma~\ref{lem:tight-personal-replay} with $V = 1$, $\mathcal{D} = \{1\}$,
$\alpha_1 = 1$, $U_{\mathrm{iss}} = U_{\mathrm{ep}} = q$,
$u_{\mathrm{ep}} = 2T$, $\tau \in (0, 0.012]$ from~\eqref{eq:ts-wp-tau}, and
cutoffs~\eqref{eq:te-pr-cutoffs} ($D_1 = \lceil X^{3\tau / 4} \rceil$). For
Assumptions~1--6 of Section~\ref{subsec:te-replay}, a witness is personal in
epoch $e$ if its entering actor in $e$ is itself (even after later within-epoch
moves). Any different epoch input required an earlier true crosser at the cut
before $e$'s first active position; inside $e$, each part has one potential
actor until participation, idle votes preserve it or end rights, and any new
post-participation winner is dormant until the next active epoch. Thus
$L_0 = O(L) = O(C_L a T) \le X^{0.1}$ covers all inherited epoch inputs
(including unchosen offers), and active personal paths in $e$ cross no
intervening election supplying another opportunity. Place the greedy short-path
epoch integer (Assumption~4, avoiding equality along
$(C_1^{\mathrm{pr}} J D_1)$-edge physical paths in $e$) in the common immutable
epoch header; it uses $O(J D_1 G + J) = o(q / J^{b'})$ bits (as
$3\tau / 4 + \zeta < \tau < 0.01 < 1/2$). Permanent visible lists have log size
$O(H) = O(T J)$ with $\le B_*$ invisible colors per good member, and
$p_* \ge a q$ with ordinary probabilities $\le 1 / p_*$ and weighted issuing
sum $\le 1 / 64$ (the two per-epoch personal cutoffs are separate from stage
clipping, and tested issue counts use only the same ordinary conditional law,
inferring no later actor). Ceilings~\eqref{eq:te-pr-ceilings} hold with
$\varepsilon_0 := \frac{1}{2}\min\{\tau / 60,\, \tau / 4 - \zeta,\,
59\tau / 60 - \delta_a\} > 0$ by~\eqref{eq:ts-wp-tau}--\eqref{eq:ts-wp-arbor},
and $P = O(a q)$. Hence, outside a summable $2^{-\Omega(X)}$ stopped error,
every remaining good set $U$ obeys
\[
  \excop_{\mathrm{true}}(U)
  \le \bigl(L / 10 + B_* + O(a T)\bigr)\, |U|
  \le L |U|
\]
for large fixed $C_L$ (as $B_* = o(T)$ and the $O(a T)$ constant is independent
of $C_L$).

On each actual insertion, execute in strict order: using the prior settled
records, surviving menu, and point-probability bound, check~\eqref{eq:ts-wp-F}
and~\eqref{eq:ts-wp-M0} before queue payments; confirm paid lists, covering-mark
caps, personal-path cutoffs, and candidate records; run small-set bad-group
selection and verify the all-set bound $L$ before imposing new rank-cut
pressures; run multi-round cleanup, crossing batches, elections, and link
installations (recomputing directed synchronizing demands from earlier completed
marks on newly available anchor paths before later word groups); finally
register entry certificates, greedy integers, and fresh words, with no
intervening color choice. By Lemmas~\ref{lem:adv-rankcut}(1)
($m_{\mathrm{cut}} = O(1)$, large $C_2$), \ref{lem:adv-clock}(4b)--(4c)
and~(6a), and~\ref{lem:adv-volume}(1a) (using~\eqref{eq:adv-mode1-hyp} with
$\delta_{\mathrm{dep}} = 4 L$, $R_\delta = 1$,
$|S| \le M_{\mathrm{st}}\, 2^{-4(w + \ell)}$, and
$k_{\mathrm{st}} := \lceil 4X / w \rceil$: \eqref{eq:adv-vol-cut-bad} is
$O(k_{\mathrm{st}} (P / F_{\mathrm{phys}})\, 2^{-3(w + \ell)} n) = o(n)$ since
$w = \Omega(\sqrt{X J})$, and $4 \cdot 2^{-\ell} F_{\mathrm{vol}} = o(F_{\mathrm{vol}})$
since $\ell = \Omega(J)$), the total non-physical rank-volume charge is at most
$\gamma_0 F_{\mathrm{vol}} + o(n)$ at every frozen-completed state.
\end{proof}

\begin{remark}[Word-length headroom and parent comparisons]\label{rem:ts-wp-concrete}
In Theorem~\ref{thm:tight-wide-rules}, $R_p$ need only satisfy
$R_p \ge q / J^{b'}$ (so polylogarithmic reductions are free) and stay within
the parent comparison's capacity; an ordinary $O(a q)$-bit parent comparison
accommodates any fixed $\lceil C_{\mathrm{lbl}} a q \rceil$-bit field by
choosing $C_P$ after $C_{\mathrm{lbl}}$ (wider fields need separate
comparisons). All stopped errors sum over polynomially many tests with no union
over adaptive strategies, so the guarantee holds against any fixed
deterministic adaptive adversary even when the reweighted law depends on it.
\end{remark}

\subsection{Fixed-depth subdivision, root block labels, and common headers}\label{subsec:ts-poly-gaps}

We now partition the shared $W$-epochs ($W = g q$) into a fixed-depth dyadic
hierarchy above two terminal levels, covering both nonroot depths and the root
($m = q$), and tally the common $W$-epoch header.

\paragraph{Concrete exponents and subdivision geometry.}
Recalling $\eta_{\mathrm{ts}} > 0$ from $3^{4 + 2\eta_{\mathrm{ts}}} = 81.5$,
fix the concrete exponents
\begin{equation}\label{eq:ts-concrete}
\begin{gathered}
  \sigma := 9 \times 10^{-5}, \qquad
  \tau_{\mathrm{sub}} := 2 \times 10^{-9}, \qquad
  \beta_{\mathrm{sub}} := 2 \times 10^{-12}, \qquad
  \zeta_{\mathrm{sub}} := 10^{-13}, \\
  \xi := 2 \times 10^{-14}, \qquad
  u_{\mathrm{sub}} := 10^{-13}, \qquad
  \delta_1 := 10^{-300},
\end{gathered}
\end{equation}
write $F_{\mathrm{gap}} := 2^{\lfloor \xi \log_2 X \rfloor}$ (denoted $F_*$
in Section~\ref{subsec:ov-adaptive}), and set
\begin{equation}\label{eq:ts-term-arities}
  B_f := 2^{\lfloor 0.00005 \log_2 X \rfloor}, \qquad
  B_p := B_f, \qquad
  m_* := B_p B_f, \qquad
  N := \lceil 0.6 / \beta_{\mathrm{sub}} \rceil = 3 \times 10^{11},
\end{equation}
with $T := 2^{\lfloor \tau_{\mathrm{sub}} \log_2 X \rfloor}$, $H := g T$,
$W := g q$, $u_{\mathrm{ep}} := 2 T$, $w := u_{\mathrm{ep}} W$,
$\ell := \lfloor g / 4 \rfloor$, and
$B := 2^{\lfloor \beta_{\mathrm{sub}} \log_2 X \rfloor}$. (All bounds below
hold verbatim for any fixed tuple obeying
$0 < \tau < \min\{\sigma \eta_{\mathrm{ts}} / 100,\, \sigma / 100\}$,
$\beta = \tau / 1000$, $N = \lceil 0.6 / \beta \rceil$,
$5 u_0 + \delta_a < \beta / 2$, and $\delta_a < 0.5\tau - 2\beta$.) Since
$q, B_p, B_f$ are powers of two with $m_* \le X^{0.0001} < q$ for large $X$,
split $\log_2(q / m_*)$ equitably into integers
$k_0, \ldots, k_{N-1} \in \{\lfloor \log_2(q / m_*) / N \rfloor,\, \lceil \log_2(q / m_*) / N \rceil\}$
summing to $\log_2(q / m_*)$, set $B_d := 2^{k_d}$ ($0 \le d \le N - 1$), and
define $m_0 := q$, $m_{d+1} := m_d / B_d$ (so $m_N = m_* = B_p B_f$). Since
$\log_2(q / m_*) / \log_2 X \to 0.4999$ and
$0.4999 / N = \frac{0.4999}{0.6}\beta_{\mathrm{sub}} \in (0.83\beta_{\mathrm{sub}},\, 0.84\beta_{\mathrm{sub}})$,
for large $X$ every $0 \le d \le N - 1$ obeys
\begin{equation}\label{eq:ts-arity-range}
  X^{\beta_{\mathrm{sub}} / 2} \le B_d \le B
  = 2^{\lfloor \beta_{\mathrm{sub}} \log_2 X \rfloor}.
\end{equation}
Each depth-$d$ position is an aligned $m_d$-cell ($m_d g$-rank) interval inside
its $W$-epoch, split into $B_d$ consecutive depth-$(d+1)$ positions; the root
($d = 0$) is the full $W$-epoch, and each depth-$N$ penultimate position spans
$m_* = B_p B_f$ cells split into $B_p$ terminal positions of $B_f$ cells (where
crossings alone suffice since $\lambda \ge g$). For every $1 \le d \le N - 1$,
as $m_{N-1} > m_* > \frac{1}{4} X^{0.0001} \ge X^\sigma$ and
$m_1 = q / B_0 \le q X^{-\beta_{\mathrm{sub}} / 2}$, large $X$ gives
\begin{equation}\label{eq:ts-md-range}
  X^\sigma \le m_d, \qquad
  T^2 \le m_d \le q X^{-\beta_{\mathrm{sub}} / 2}
  \qquad (1 \le d \le N - 1),
\end{equation}
with each $m_d$ a power of two dividing $q$. Moreover,
$\eta_{\mathrm{ts}} = \ln(81.5 / 81) / (2 \ln 3) > 2.8007 \times 10^{-3}$, so
$\sigma \eta_{\mathrm{ts}} / 100 > 2.5206 \times 10^{-9} > 2 \times 10^{-9} = \tau_{\mathrm{sub}}$
(hence $\tau_{\mathrm{sub}} < \min\{\sigma / 100,\, 0.001,\, \eta_{\mathrm{ts}} / 20\}$),
$\beta_{\mathrm{sub}} = \tau_{\mathrm{sub}} / 1000$,
$5 u_{\mathrm{sub}} = 5 \times 10^{-13} < 10^{-12} = \beta_{\mathrm{sub}} / 2$,
$\zeta_{\mathrm{sub}} = 10^{-13} < 2 \times 10^{-13} = \beta_{\mathrm{sub}} / 10$,
$\xi = 2 \times 10^{-14} < 2.5 \times 10^{-14} = \min\{\zeta_{\mathrm{sub}} / 4,\, 10^{-4}\}$,
and for $\delta_1 = 10^{-300}$,
\begin{equation}\label{eq:ts-arbor-margins}
\begin{aligned}
  \delta_1 &< \frac{\beta_{\mathrm{sub}}}{2} - 4 u_{\mathrm{sub}}
            = 6 \times 10^{-13}, \\
  \delta_1 &< \min\Bigl\{
    \tau_{\mathrm{sub}} - 5 u_{\mathrm{sub}} - \beta_{\mathrm{sub}},\;
    \frac{59}{60}\tau_{\mathrm{sub}},\;
    0.72\tau_{\mathrm{sub}} - \beta_{\mathrm{sub}},\;
    0.5\tau_{\mathrm{sub}} - 2\beta_{\mathrm{sub}}
  \Bigr\}
  = 9.96 \times 10^{-10}.
\end{aligned}
\end{equation}
Thus~\eqref{eq:ts-wp-tau}--\eqref{eq:ts-wp-arbor} hold with
$\epsilon = \beta_{\mathrm{sub}} / 2$, $\tau = \tau_{\mathrm{sub}}$,
$\beta = \beta_{\mathrm{sub}}$, $u_0 = u_{\mathrm{sub}}$, and
$\delta_a = \delta_1$, covering all $2 \le a \le X^{\delta_1}$.

\paragraph{Plug-in interface for unequal headers and the terminal two levels.}
Fix $C_{\mathrm{lbl}}, C_{\mathrm{hdr,bit}} \ge 1$. On the shared process
$E_{\mathrm{phys}}$ (cap $4X$, all arriving copies retained), a
\emph{compatible external two-level terminal handler}
$\mathcal{H}_{\mathrm{term}}$ (with color count $C_{\mathrm{term}}$ and
volume margin $\gamma_{\mathrm{term}} \in (0, 1/4)$) comprises:
\begin{enumerate}
  \item[(T1)] $O(1)$ aligned Mode~I stage systems (or $W$-epoch-aligned local
    appointments, e.g.\ $2 T_f$-epoch stages) with trailing strip
    $\ell = \lfloor g / 4 \rfloor$ (any subepochs requiring a terminal label
    being unions of whole $B_f$-cell positions), whose admissions and incoming
    elections settle before the common $W$-epoch header is assigned, and whose
    private inter-stage palettes cost $O(a q)$ (included in $C_{\mathrm{term}}$).
  \item[(T2)] An optional epoch-header field of at most
    $\lceil C_{\mathrm{hdr,bit}} a q / J^3 \rceil$ bits per vertex and
    $W$-epoch (drawn at the $W$-epoch header appointment, immutable through the
    epoch, with actual pre-word ownership registered strictly before each fresh
    word), plus a penultimate position label of at most
    $\lceil C_{\mathrm{lbl}} a q \rceil$ bits per vertex and $m_*$-cell
    position (drawn upon entering that position after prior votes, holder
    links, and rank demands settle). Longer short-epoch words or bottom-level
    eligibility fields stay internal to $\mathcal{H}_{\mathrm{term}}$ at its
    own short-epoch or $B_f$-cell checkpoints, never in the common $W$-epoch
    header.
  \item[(T3)] On a disjoint palette of $C_{\mathrm{term}}$ real colors,
    $\mathcal{H}_{\mathrm{term}}$ receives only copies $x \to y$
    ($r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}}$, $\lambda \ge g$) sharing a
    $W$-epoch, a nominal stage in every registered Mode~I system (neither in a
    trailing $\ell$-strip), equal common $W$-epoch headers, a common $m_*$-cell
    position, and equal $m_*$-cell labels. Its randomness lives on the same
    finite observation tree via Lemma~\ref{lem:tight-simul-reweight}(2) (fixed
    chance nodes, continuous posterior-signal decision nodes, and/or disjoint
    choice-node rows with probability at most twice uniform mass). Against any
    fixed deterministic adaptive adversary, outside $o(1)$ stopped failure
    probability, each assigned color is a global forest, its rank cuts sit on a
    reserved constant fraction of integer residues with $m_{\mathrm{cut}} = O(1)$,
    its stage systems obey~\eqref{eq:adv-mode1-hyp}, and its total non-physical
    rank-volume charge is at most $\gamma_{\mathrm{term}} F_{\mathrm{vol}} + o(n)$
    at every frozen-completed state.
\end{enumerate}
Analogously, a \emph{compatible external unequal-header handler}
$\mathcal{H}_{\mathrm{hdr}}$ (colors $C_{\mathrm{hdr}}$, margin
$\gamma_{\mathrm{hdr}}$) receives all copies $x \to y$
($r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}}$, $\lambda \ge g$) sharing a
$W$-epoch and nominal stages in all registered Mode~I systems with
\emph{unequal} common $O(a q / J^3)$-bit $W$-epoch headers, using disjoint real
colors and obeying the same global-forest, $o(1)$ failure, $O(1)$ separated
cut-multiplicity, and $\gamma_{\mathrm{hdr}} F_{\mathrm{vol}} + o(n)$
rank-volume guarantees on the same tree. Passing unhandled copies with
$C_{\mathrm{term}} = 0$ (or $C_{\mathrm{hdr}} = 0$) gives a standalone partial
procedure while keeping all copies in $E_{\mathrm{phys}}$.

\begin{algbox}{alg:ts-subdiv}{Fixed-depth subdivision trial with external header and terminal hooks}
\AlgInput{Shared physical rank process $E_{\mathrm{phys}}$ (Algorithm~\ref{alg:adv-clock}, cap $4X$); log-degree parameter $G = g r$; constants $C_{\mathrm{lbl}}, C_{\mathrm{hdr,bit}} \ge 1$; compatible external handlers $\mathcal{H}_{\mathrm{hdr}}$ and $\mathcal{H}_{\mathrm{term}}$ (or pass-through); pairwise disjoint real-color palettes for $W$-epoch crossings, all $O(1)$ nonterminal streams across depths $d = 0, \ldots, N - 1$ (and their Mode~I stage systems), $\mathcal{H}_{\mathrm{hdr}}$, and $\mathcal{H}_{\mathrm{term}}$.}
\AlgState{Ranks $r_v \ge 0$; for each nonterminal stream: Mode~I stages of $2T$ epochs, static bin grants $\{A_j\}$, calendar masks, directed codes, retained records, capped-veto tables, two-anchor marked lists, weighted queues, visible lists, entry certificates, and candidate records; common $W$-epoch headers and depth-$d$ position labels ($0 \le d \le N$).}
\AlgOutput{Global forest coloring (or partial coloring passing terminal/unequal-header streams) on every non-failing path, derandomized by Lemma~\ref{lem:adv-standard-closure}.}
\AlgRuleSep
\AlgLine{\label{line:ts-arr}\kw{on arrival of} a routed copy $e = xy$ with $r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}}$ and gap $\lambda = r_y^{\mathrm{pre}} - r_x^{\mathrm{pre}} \ge g$ \kw{do}}
\begin{algblock}
  \AlgLine{insert $e$ permanently into $E_{\mathrm{phys}}$ \AlgComment{Phase~1: routing and coloring}}
  \AlgLine{\kw{if} $x, y$ lie in distinct $W$-epochs $[k W, (k+1) W)$ \kw{then} assign first color unused at $x$ in the lower epoch's private $64a$-color palette}
  \AlgLine{\kw{else if} $x, y$ differ in nominal stage in any registered Mode~I system (checking all $2T$-epoch systems and $\mathcal{H}_{\mathrm{term}}$'s systems) \kw{then} assign from that lower stage's private inter-stage palette (mandatory departure on exhaustion)}
  \AlgLine{\label{line:ts-hdr}\kw{else if} $x, y$ have unequal common $W$-epoch headers \kw{then} invoke $\mathcal{H}_{\mathrm{hdr}}(e)$}
  \AlgLine{\kw{else} \AlgComment{equal $W$-epoch headers; descend depths $d = 0, \ldots, N - 1$}}
  \begin{algblock}
    \AlgLine{\label{line:ts-loop}\kw{for} $d = 0, 1, \ldots, N - 1$ \kw{do}}
    \begin{algblock}
      \AlgLine{\kw{if} $x, y$ lie in distinct children of their common depth-$d$ position \kw{then} route $e$ to the depth-$d$ crossing stream (matching epoch/position parity) and \kw{break}}
      \AlgLine{\kw{else if} $x, y$ have unequal depth-$(d+1)$ child position labels \kw{then} route $e$ to the depth-$d$ unequal-child-label stream (matching epoch/position parity, and child parity at $d = 0$) and \kw{break}}
    \end{algblock}
    \AlgLine{\label{line:ts-term}\kw{if} $e$ was not colored above \kw{then} invoke $\mathcal{H}_{\mathrm{term}}(e)$ \AlgComment{common $m_*$-cell position, equal labels}}
    \AlgLine{\kw{if} $e$ was routed to a nonterminal stream \kw{then} apply static domains, capped veto, structural exclusions, and (for unequal-child-label) Theorem~\ref{thm:adv-psf}; draw color from the joint reweighted law of Lemma~\ref{lem:tight-simul-reweight}(2)}
  \end{algblock}
  \AlgLine{\label{line:ts-p2}in the stream receiving $e$, verify~\eqref{eq:ts-wp-F} and~\eqref{eq:ts-wp-M0} before queue payments; update paid lists, covering stops, personal-path cutoffs, and candidate records; run repeated disjoint small-set bad-group selection at $L / 10$ (checking $s \le M_{\mathrm{st}} 2^{-4(w+\ell)}$) and verify the all-set bound $L$ \AlgComment{Phase~2: checks}}
  \AlgLine{\label{line:ts-p3}update Mode~I departure maximizers and Hall designations (Lemma~\ref{lem:adv-departure}); install physical ($C_{\mathrm{phys}} j_e g$), paid-list, candidate, holder, rank-cut ($C_2 L, C_2 F_{\mathrm{phys}}$), and departure-floor demands \AlgComment{Phase~3: cleanup}}
  \AlgLine{\kw{run} multi-round cleanup (Algorithm~\ref{alg:adv-clock}): settle child-top direct bars in unit steps; process crossed rank-cut batches (good before bad, Lemma~\ref{lem:adv-rankcut}(2)), elections (Lemma~\ref{lem:adv-cooldown}(2)), and stage admissions in increasing rank order; after each physical or virtual update, install virtual links and recompute directed synchronizing demands from earlier completed marks on newly available anchor paths, until stable}
  \AlgLine{\label{line:ts-p4}register entry certificates at newly reached checkpoints $z_j$ and update visible lists and balls \AlgComment{Phase~4: labels}}
  \AlgLine{process newly reached label thresholds in increasing rank order (handling simultaneous/skipped thresholds in rank order; headers $\to$ positions, wide $\to$ fine, parents $\to$ children): first register current roles, holders, and ranks; then assign deterministic bits and greedy integers sequentially; then draw fresh uniform words (and $\mathcal{H}_{\mathrm{term}}$ words at $m_*$-cell/$B_f$-cell thresholds)}
  \AlgLine{\label{line:ts-end}update two-anchor covered-slot marks to stability (Lemma~\ref{lem:tight-sync-split}(2)); if any new rank demands or bad-status updates arise (including in $\mathcal{H}_{\mathrm{hdr}}, \mathcal{H}_{\mathrm{term}}$), repeat Lines~\ref{line:ts-p2}--\ref{line:ts-end} with no intervening color choice}
\end{algblock}
\end{algbox}

\begin{theorem}[Degree-sensitive nonterminal subdivision for $2 \le a \le X^{\delta_1}$]\label{thm:tight-deg-ranks}
Adopt~\eqref{eq:ts-base-scales}, \eqref{eq:ts-concrete}--\eqref{eq:ts-term-arities},
and $F_{\mathrm{gap}} = 2^{\lfloor \xi \log_2 X \rfloor}$ (so
$B_p = B_f = 2^{\lfloor 0.00005 \log_2 X \rfloor}$, $m_* = B_p B_f$, and
$N = 3 \times 10^{11}$). Fix arbitrary constants
$C_{\mathrm{lbl}}, C_{\mathrm{hdr,bit}} \ge 1$ and $\gamma_0 \in (0, 1/8)$.
Then there exist fixed constants (independent of $n, a, G, D$, chosen
acyclically before $X$) such that for all sufficiently large $X$, every integer
$2 \le a \le X^{\delta_1}$, and every integer multiple $G = g r$ of $g$
satisfying
\begin{equation}\label{eq:ts-G-range}
  g \le G \le X^{\zeta_{\mathrm{sub}}}
  \qquad (\zeta_{\mathrm{sub}} = 10^{-13} < \beta_{\mathrm{sub}} / 10),
\end{equation}
the following hold on the shared physical rank process $E_{\mathrm{phys}}$
(cap $4X$):
\begin{enumerate}
  \item \emph{(Uniform nonterminal subdivision up to degree $2^G$.)} On any
    adaptive loopless multigraph stream of arboricity at most $a$ on at most
    $n$ vertices whose routed $\lambda \ge g$ substream has maximum degree at
    most $2^G$ (equivalently, maximum degree $\le \Delta$ via
    $G := g \lceil \max\{g, \lceil \log_2(2 + \Delta) \rceil\} / g \rceil$),
    Algorithm~\ref{alg:ts-subdiv} uses $O(1)$ concurrent $2T$-epoch Mode~I
    stage systems and $O(1)$ disjoint $O(a q)$-color palettes, and satisfies
    uniformly in $G$: all $W$-epoch crossings, nonterminal Mode~I inter-stage
    crossings, and nonterminal equal-header copies at depths
    $d = 0, \ldots, N - 1$ are colored in $O(a q)$ real colors; the nonterminal
    streams contribute $O(q / J^3)$ bits to the common immutable $W$-epoch
    header (no $a$-dependent growth in their individual entropic lengths),
    totaling $O(a q / J^3)$ bits with slot~\textup{(T2)} (e.g.\ accommodating a
    penultimate epoch field of $O(q X^{-0.000003})$ bits and its
    $o(q / J^3)$-bit replay integer); the nonterminal streams incur
    $m_{\mathrm{cut}} = O(1)$ on separated integer residues and non-physical
    rank-volume charge at most $\gamma_0 F_{\mathrm{vol}} + o(n)$ at every
    frozen-completed state; every nonterminal stream obeys
    Theorem~\ref{thm:tight-wide-rules}(1)--(4) outside a summable $o(1)$
    stopped failure probability; and every remaining routed copy exits at
    Line~\ref{line:ts-hdr} to $\mathcal{H}_{\mathrm{hdr}}$ or at
    Line~\ref{line:ts-term} to $\mathcal{H}_{\mathrm{term}}$.

  \item \emph{(Observed-gap routing on unrestricted-degree inputs.)} On an
    arbitrary adaptive input of arboricity at most $a$ (no ambient degree
    ceiling), for any $D \ge g$ with
    $G := g \lceil (D + 3 J) / g \rceil \le X^{\zeta_{\mathrm{sub}}}$
    ($G = O(D + J)$; covering $D = F_{\mathrm{gap}}$, $D = g F_{\mathrm{gap}}$,
    and $D = 2^{\lfloor \sqrt{J} \rfloor}$), routing only copies with
    $g \le \lambda \le D$ into Algorithm~\ref{alg:ts-subdiv} and taking
    $\mathcal{H}_{\mathrm{hdr}}$ from Theorem~\ref{thm:tight-two-release}
    colors \emph{all} $W$-epoch crossings, nonterminal inter-stage crossings,
    equal-epoch unequal-header copies, and nonterminal equal-header copies in
    $O(a q)$ real colors total (as $D \le X^{\zeta_{\mathrm{sub}}} \ll g X^{0.001}$),
    with combined non-physical rank-volume charge at most
    $\gamma_0 F_{\mathrm{vol}} + o(n)$ and $m_{\mathrm{cut}} = O(1)$ separated
    cut residues. Every remaining copy with $g \le \lambda \le D$ exits at
    Line~\ref{line:ts-term} to $\mathcal{H}_{\mathrm{term}}$, satisfying
    the input condition of~\textup{(T3)}.

  \item \emph{(Terminal-level plug-in completion.)} Plugging in any compatible
    $\mathcal{H}_{\mathrm{term}}$ obeying~\textup{(T1)}--\textup{(T3)} (colors
    $C_{\mathrm{term}}$, with
    $2(\gamma_0 + \gamma_{\mathrm{hdr}} + \gamma_{\mathrm{term}}) < 1/2$,
    keeping separate choice-node rows for reweighted terminal words so twice
    uniform mass adds at most one extra bit per prescribed value) and---in
    part~(1) when copies with $\lambda > g X^{0.001}$ are routed---a compatible
    $\mathcal{H}_{\mathrm{hdr}}$ of $C_{\mathrm{hdr}}$ colors yields a
    deterministic online forest-partitioning algorithm using
    $O(a q) + C_{\mathrm{hdr}} + C_{\mathrm{term}}$ real colors
    ($O(a q) + C_{\mathrm{term}}$ in part~(2), or a standalone deterministic
    partial procedure in $O(a q)$ colors when passing the terminal stream).
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Concrete exponents and arboricity margins.}
The exponents~\eqref{eq:ts-concrete}--\eqref{eq:ts-term-arities} already
satisfy~\eqref{eq:ts-arity-range}--\eqref{eq:ts-md-range} and all inequalities
verified above~\eqref{eq:ts-arbor-margins}. Because
$2 \le a \le X^{\delta_1}$ ($\delta_1 = 10^{-300}$) is not absorbed by
$J^{O(1)}$, every place where $a$ enters a strict bound is checked directly
against~\eqref{eq:ts-arbor-margins}:
\begin{center}
\small
\begin{tabular}{@{}l l l@{}}
\toprule
Quantity (with $2 \le a \le X^{\delta_1}$, $B \le X^{\beta_{\mathrm{sub}}}$) & Required exponent bound & Concrete margin \\
\midrule
First-issue $a J X^{4 u_{\mathrm{sub}}} m_d / q = o(1)$ &
  $\delta_1 < \beta_{\mathrm{sub}} / 2 - 4 u_{\mathrm{sub}}$ &
  $6 \times 10^{-13}$ \\
Root crossing $a J X^{4 u_{\mathrm{sub}}} B / q = o(1)$ &
  $\delta_1 < \frac{1}{2} - \beta_{\mathrm{sub}} - 4 u_{\mathrm{sub}}$ &
  $> 0.49$ \\
Receiver $a J X^{5 u_{\mathrm{sub}}} (B + 1) = o(T)$ &
  $\delta_1 < \tau_{\mathrm{sub}} - 5 u_{\mathrm{sub}} - \beta_{\mathrm{sub}}$ &
  $1.9975 \times 10^{-9}$ \\
Replay $M' a (P + a q J) / p_* = o(T)$ &
  $\delta_1 < \frac{59}{60}\tau_{\mathrm{sub}}$ &
  $> 1.966 \times 10^{-9}$ \\
Replay $M' a u_{\mathrm{ep}} (J + D_0) L / p_* = o(T)$ &
  $\delta_1 < \frac{1}{2} - \frac{71}{60}\tau_{\mathrm{sub}}$ &
  $> 0.49$ \\
Root Case~3 $a J T^{0.28} (B + 1) = o(T)$ &
  $\delta_1 < 0.72\tau_{\mathrm{sub}} - \beta_{\mathrm{sub}}$ &
  $1.438 \times 10^{-9}$ \\
Small-law $a J X^{0.5\tau_{\mathrm{sub}}} (B + 1)^2 = o(T)$ &
  $\delta_1 < 0.5\tau_{\mathrm{sub}} - 2\beta_{\mathrm{sub}}$ &
  $9.96 \times 10^{-10}$ \\
\bottomrule
\end{tabular}
\end{center}
Likewise, $a J T^{0.28} (B + 1)^2 / q \le a J X^{0.5\tau_{\mathrm{sub}}} (B + 1)^2 / q = o(T / q) = o(1)$,
$P = \lceil C_P a q \rceil \le X^{1/2 + \delta_1 + o(1)} \le X$, and
$\delta_1 \ll 0.001$ in Theorem~\ref{thm:tight-two-release}; linear-in-$a$
issue counts and physical-excess ratios cancel upon dividing by $p_* \ge a q$
(e.g.\ $a \cdot 64 a m / (a q)$ and $64 a q / p_* \le 1 / 64$). Every table row holds
with huge margin, confirming~\eqref{eq:ts-wp-arbor} and~\eqref{eq:ts-arbor-margins}.

\textbf{Subdivision geometry, boundary crossings, and stage alignment.}
All streams share $E_{\mathrm{phys}}$ (cap $4X$, Lemma~\ref{lem:adv-clock}) and
the aligned $W$-epoch grid $[k W, (k+1) W)$. Any routed copy $x \to y$ crossing
$(k+1) W$ takes the first color unused at $x$ from $[k W, (k+1) W)$'s private
$64a$-color palette: by Lemma~\ref{lem:adv-clock}(2), at most $64a$ copies at
$x$ straddle $(k+1) W$, each color has outdegree $\le 1$ with strictly
increasing endpoint ranks (hence a global forest), and the total cost is
$64a \lceil 4X / W \rceil = O(a q)$.

Each nonterminal stream runs its own $W$-epoch-aligned Mode~I stage system of
$u_{\mathrm{ep}} = 2T$ epochs ($w = 2 T W$, trailing strip
$\ell = \lfloor g / 4 \rfloor$, separate local forests and palettes, private
$16a$-color inter-stage palettes with mandatory departure on exhaustion via
Lemma~\ref{lem:adv-departure}(4)). With fixed $N$ and at most two epoch
parities, two position parities, two stream types, and (at $d = 0$,
Type~\textup{(II)}) two child parities, there are $C_{\mathrm{str}} = O(1)$
nonterminal streams and stage systems, using $O(a(1 + X / w)) = O(a q)$
inter-stage colors. Inside a single $W$-epoch $[k W, (k+1) W)$ (contained in
one nominal interval $[h_i, h_{i+1})$ of any $W$-epoch-aligned Mode~I system),
a vertex can belong to stage $i - 1$ only inside $[h_i, h_i + \ell)$. Because
$\lambda \ge g > \ell$, $x$ and $y$ cannot both sit in $[h_i, h_i + \ell)$, so
passing every registered stage-mismatch test (including those of
$\mathcal{H}_{\mathrm{term}}$) places both endpoints in true stage $i$ with
immutable roles (departures into stage $i$ impose floor $h_i$).

For part~(1), the routed substream has maximum degree $\le 2^G$ with
$g \le G \le X^{\zeta_{\mathrm{sub}}}$ and $r = G / g \le X^{\zeta_{\mathrm{sub}}}$
(part~(2) derives this below). Assign each routed copy weight
$j_e = \min(r, \lfloor \lambda / g \rfloor)$ and permanent undirected physical
link of allowance $C_{\mathrm{phys}} j_e g$ (Lemma~\ref{lem:adv-clock}(6));
unrelated streams remain in $E_{\mathrm{phys}}$ outside nonterminal ball graphs.
Give each nonterminal stream volume margin $\gamma_0' := \gamma_0 / C_{\mathrm{str}}$.
For each depth $d$, the depth-$(d+1)$ position label (its $o(q)$-bit greedy
integer plus its $\lceil q \rceil$-bit fresh word, or
$\lceil C_{\mathrm{lbl}} a q \rceil$ bits at $d + 1 = N$ for
$\mathcal{H}_{\mathrm{term}}$) fits in $\lceil C_{\mathrm{lbl}} a q \rceil$
bits (taking $C_{\mathrm{lbl}} \ge 2$ without loss of generality) and is
compared by the depth-$d$ Type~\textup{(II)} stream.

\paragraph{Earlier nonroot positions.}
At each depth $1 \le d \le N - 1$, apply Theorem~\ref{thm:tight-wide-rules}
with $m = m_d$, $\epsilon = \beta_{\mathrm{sub}} / 2$,
$\tau = \tau_{\mathrm{sub}}$, $\beta = \beta_{\mathrm{sub}}$,
$u_0 = u_{\mathrm{sub}}$, $\delta_a = \delta_1$, and $b' = 3$
($R_p = \lceil q \rceil \ge q / J^3$; having $B_d \le B$ children does not
affect the analysis). Every hypothesis holds by~\eqref{eq:ts-concrete}
and~\eqref{eq:ts-arity-range}--\eqref{eq:ts-arbor-margins}:
$D_* = C_6 (B G + g) T (1 + q / m_d) = o(q / J^{d'})$ for every fixed $d' > 0$;
the small-probability first-issue charge divided by $T$ is
$O(C_L a J X^{4 u_{\mathrm{sub}}} m_d / q) = o(1)$ (using
$m_d / q \le X^{-\beta_{\mathrm{sub}} / 2}$ and
$\delta_1 < \beta_{\mathrm{sub}} / 2 - 4 u_{\mathrm{sub}}$); and the
stationary-receiver charge is
$O(a J X^{5 u_{\mathrm{sub}}} (B + 1)(1 + C_L T / q)) = o(T)$ (using
$\delta_1 < \tau_{\mathrm{sub}} - 5 u_{\mathrm{sub}} - \beta_{\mathrm{sub}}$).
Thus all bounds of Theorem~\ref{thm:tight-wide-rules}(1)--(5) hold at
$L = \lceil C_L a T \rceil$ and palette $O(a q)$.

\paragraph{The root position: shared setup and crossing stream.}
At $d = 0$, $m_0 = q$: each active epoch of the chosen parity is one active
position $[s_j, s_j + W)$ ($j = 1, \ldots, T$, $s_{j+1} = s_j + 2 W$), split
into $B_0 \le B$ children of width $w_{\mathrm{ch}} := W / B_0 \ge W / B$, with
the same $u_{\mathrm{ep}} = 2 T$, $H = g T$, $B$,
$F_{\mathrm{phys}} = \lceil C_\mu a B \rceil$, $P = \lceil C_P a q \rceil$, and
$L = \lceil C_L a T \rceil$. We check the changes at $m_0 = q$:
\begin{itemize}
  \item \emph{Physical excess:} In Type~\textup{(I)}, the $B_0 - 1$ internal
    child tops give $\le 64 a B_0 \le 64 a B$ issues per actor per root
    position. In Type~\textup{(II)} (split into two streams by child parity, so
    consecutive active children are separated by an inactive child of width
    $w_{\mathrm{ch}}$), each actor has $\le 64 a q$ weighted issues per epoch,
    so Theorem~\ref{thm:adv-psf} ($M = 2$, $p \ge a q$) gives leaf price
    $O(a + 64 a^2 q / (a q) + G) = O(a + G) = o(a B)$ (for both $G \le g J^A$
    and $G \le X^{\zeta_{\mathrm{sub}}}$). With child-top direct bars and the
    two-sided epoch ban, \eqref{eq:ts-wp-F} holds verbatim.
  \item \emph{Cuts, checkpoints, and menus:} For $j < T$, place $\gamma_j$ at
    $s_{j+1} - \lfloor 3 W / 4 \rfloor$ and $z_{j+1}$ at
    $s_{j+1} - \lfloor W / 4 \rfloor$ (with $O(1)$ shifts across streams),
    giving~\eqref{eq:twp-disc-gap} with $\nu = 1/5$. Dormancy, retained
    records, and~\eqref{eq:ts-wp-Dv} are unchanged. In~\eqref{eq:ts-wp-gross},
    true earlier-peer exclusions total $O(C_L a T^2) = o(C_L a q)$, and all
    remaining deductions fit in $P = \lceil C_P a q \rceil$, giving
    $N \ge 2 p_* \ge 2 a q$ ($C_5 \ge 8192$) and weighted issuing sum
    $\le 1 / 64$.
  \item \emph{Paths, common classes, queues, disclosures, and replay:}
    $D_* = C_6 T (B G + g)$ (as $1 + q / m_0 = 2$) obeys
    $J^{d'} D_* = o(q)$ for every fixed $d' > 0$. Take fresh root word length
    $R_p := \lceil q / J^3 \rceil$ ($b' = 3$); the greedy root integer uses
    $O(J^3(D_* + J)) = o(q / J^3)$ bits, and both sit in the common $W$-epoch
    header. Covering, calendar masks, and directed synchronizing demands
    (Lemma~\ref{lem:tight-sync-split}(2)--(3)) act across the $T$ active epochs
    with inactive gaps of width $W$ (never dividing by $q / m_0$), yielding
    \eqref{eq:ts-wp-M0}, Lemma~\ref{lem:adv-queues}(6) with~\eqref{eq:ts-wp-Bstar},
    Theorem~\ref{thm:tight-wide-disclosures} (since
    $J^3(2 + X^{\sigma/4}) H = o(W)$), and Lemma~\ref{lem:tight-personal-replay}
    verbatim.
\end{itemize}
For the \emph{root crossing stream} (Type~\textup{(I)}), each actor makes at
most $64 a B$ issuing proposals per root position, replacing $64 a m$ in
Theorem~\ref{thm:tight-wide-issues}(3) and giving small-probability first-issue
term
\[
  O\biggl(\frac{X^{4 u_{\mathrm{sub}}}}{p_*}\, J L a B\biggr) \Exp[s]
  = O\biggl(C_L\, a J X^{4 u_{\mathrm{sub}}} \frac{B}{q}\biggr) T\,\Exp[s]
  = o(T)\,\Exp[s],
\]
since $B \le X^{\beta_{\mathrm{sub}}} \ll q X^{-\beta_{\mathrm{sub}} / 2}$ and
$\delta_1 + 4 u_{\mathrm{sub}} < \beta_{\mathrm{sub}} / 2$.
Theorem~\ref{thm:tight-wide-issues}(1)--(2) and
Theorem~\ref{thm:tight-wide-receivers}(1)--(2) require only
$m_0 \ge \max\{X^\sigma, T^2\}$, $J^3(R + 2) H = o(W)$, and
$B \le X^{\tau_{\mathrm{sub}} / 20}$, with no earlier-child neighborhood
(crossing edges need not arrive when the lower child ends). Hence the root
crossing stream satisfies Theorem~\ref{thm:tight-wide-rules}(1)--(4) by the
same proof.

\paragraph{Root unequal-child-label stream: artificial hiding and issuer block labels.}
Fix one child parity of the root Type~\textup{(II)} stream (the other uses a
disjoint copy). Because an actor may issue $\Theta(a q)$ same-child copies per
epoch, we replace Theorem~\ref{thm:tight-wide-issues}(3) by
Theorem~\ref{thm:tight-root-labels}. Consecutive active children
$[a_i, a_i + w_{\mathrm{ch}})$ are separated by an inactive child of width
$w_{\mathrm{ch}} = W / B_0 \ge W / B$. Inside active child $i$, the directed
code $A_{z_y} \setminus A_{z_x}$ gives disjoint issuer and receiver roles per
color $c$, so each same-child physical color graph is a disjoint union of stars.
Hence, at any actual merger $y \to x$ in active child $i$ in color $c$, every
member $v$ on the \emph{issuing} side ($y$) has a path of $\le B_0 \le B$
physical color-$c$ edges from its root-position entering actor to $y$, \emph{all
in strictly earlier active children} (no such restriction is needed on the
receiving side $x$).

On the same disjoint selected small-set groups (size $\le \lceil X^3 \rceil$,
union $S$, $s = |S|$, leaving $\ge (L / 10 - 1) s$ completed-insertion
concatenation contacts), apply Theorem~\ref{thm:tight-wide-disclosures}(5),
keeping every uncertified entering input analytically hidden through its whole
root position ($\le 2 B_* + 1 = O(B_*)$ colors fail checkpoint certification
per good member and position by Theorem~\ref{thm:tight-wide-disclosures}(1)).
With $\delta = 1/2$, $\xi_{\mathrm{del}} = \tau_{\mathrm{sub}} / 10$,
$b_0 = 2 F_{\mathrm{phys}} = o(a T)$, and~\eqref{eq:ts-wp-Dv}, the count $M_d$
of selected contacts with at least one uncertified entering input satisfies
(after absorbing $\frac{1}{2} M_d$)
\begin{equation}\label{eq:ts-rt-delayed}
  M_d \le C_{11}^{\mathrm{rt}} \theta \log(2 / \theta)\, L s + o(a T)\, s,
\end{equation}
with $C_{11}^{\mathrm{rt}}$ independent of $\theta, C_L$. Let $M_1$ count the
remaining selected contacts (both entering inputs certified). By
Theorem~\ref{thm:tight-wide-disclosures}(5), replacing recent-pair records by
all certified-input pairs within physical distance $O(B G)$ of each merging
endpoint via permanent certificate lists yields bilateral candidate records
(determined upon each actual merger, including unselected pairs) of log
incident count $O(H)$, permanent stable rank lag $O(H)$, and the final-ball
disclosures of Theorem~\ref{thm:tight-wide-disclosures}(2).

Set $M_{\mathrm{rt}} := T^{0.04}$,
$K_{\mathrm{rt}} := C_1(1 + H / \log M_{\mathrm{rt}}) = \Theta_{C_1, \tau_{\mathrm{sub}}}(T)$,
$\delta := 1/8$, and $C_2^{\mathrm{blk}} \ge 8 / \delta$. Run
Lemma~\ref{lem:tight-stable-blocks} (scale $K_{\mathrm{rt}}$, constant
$C_2^{\mathrm{blk}}$, final-degree weights) separately on each group's $M_1$
certified contacts, erasing each root position $j$ in one batch; by parts~(3)--(4),
at most $\delta M_1 + O_\delta(K_{\mathrm{rt}} s)$ contacts are spatially
separated. Applying~\eqref{eq:twp-timely} on the original spatial partition
(never rebuilt), Theorem~\ref{thm:tight-wide-disclosures}(3a) discards at most
$O(J B_*) s = o(T) s$ contacts with an untimely endpoint. Each remaining
contact $\{v, w\}$ in root position $j$ lies in one post-position block
$A_j^+ \in \mathcal{P}_j$ and joins two disjoint actual parts---hence two
distinct entering actors sharing a timely position-$j$ integer---so
Lemma~\ref{lem:tight-stable-blocks}(2) and
Theorem~\ref{thm:tight-wide-disclosures}(3b) place $v$ and $w$ in
\emph{distinct} prior blocks of $\mathcal{P}_{j-1}$.

Mark \emph{every} prior block $A \in \mathcal{P}_{j-1}$ uniting with at least
one other block at position $j$ (including the dominant block);
Lemma~\ref{lem:tight-root-forest}(1) bounds the total marked blocks by $2 s$.
For each remaining contact $\{v, w\}$ at $y \to x$ in active child $i$ of
position $j$ ($v$ on issuing side $y$), $A_j(v)$ is marked at $j$, $v$'s
entering actor $u_{\mathrm{in}} \in T_v$ is certified, and $u_{\mathrm{in}}$
reaches $y$ via $\le B$ physical edges of this Type~\textup{(II)} stream in
strictly earlier active children. Check the hypotheses of
Lemma~\ref{lem:tight-root-forest} and Theorem~\ref{thm:tight-root-labels}:
$\tau_{\mathrm{sub}} < \min\{0.001,\, \eta_{\mathrm{ts}} / 20\}$;
$B_0 \le B \le X^{\tau_{\mathrm{sub}} / 1000} \le T^{0.05}$; prior-position
records ($< j$) are added while merging endpoints sit below $s_j - W$ and
certified/visible members within rank distance $O(H + B G) = o(W)$, hence below
$s_j - W / 2$; checkpoint $z_j = s_j - \lfloor W / 4 \rfloor$, vote
$s_j - \lfloor 3 W / 4 \rfloor$, and activation window
$[s_j - W / 8,\, s_j + 9 W / 8)$ (up to $O(1)$ shifts); and with
$R_0 := \lfloor X^{1/2 - 2\tau_{\mathrm{sub}}} \rfloor$,
\begin{equation}\label{eq:ts-rt-scales}
  J^3 (R_0 + 2)(H + B G) = o(W / B), \qquad
  \frac{X}{R_0^{2 + \eta_{\mathrm{ts}}}} = o(1), \qquad
  B^2 G + B J = o(H), \qquad
  B J^5 = o(M_{\mathrm{rt}}^2),
\end{equation}
since $J^3(R_0 + 2) H / (W / B) = O(J^{3.5} X^{-0.999\tau_{\mathrm{sub}} + o(1)}) = o(1)$,
$(1/2 - 2\tau_{\mathrm{sub}})(2 + \eta_{\mathrm{ts}}) > 1 + \eta_{\mathrm{ts}} / 5$,
$2\beta_{\mathrm{sub}} + \zeta_{\mathrm{sub}} < \tau_{\mathrm{sub}}$ (giving
$B^2 G = o(H)$ for both $G \le g J^A$ and $G \le X^{\zeta_{\mathrm{sub}}}$),
and $\beta_{\mathrm{sub}} < 0.08\tau_{\mathrm{sub}}$ (giving
$B J^5 = o(T^{0.08}) = o(M_{\mathrm{rt}}^2)$, paying the rootless entropy
potential, $O(B G + J)$-per-child first neighborhoods, and $O(B J^3 H)$
larger-query comparison via Lemma~\ref{lem:tight-local-lik}). Hence
Theorem~\ref{thm:tight-root-labels} (with $q(c) \le 2 / N \le 1 / p_*$) bounds
the expected number of remaining contacts with issuing-side $v$ satisfying
$q_v(c) > M_{\mathrm{rt}}^5 / p_*$ by
\begin{equation}\label{eq:ts-rt-high}
  O_{\tau_{\mathrm{sub}}}(T)\,\Exp[s] + O(1 / C_1)\,\Exp[M_1 + s],
\end{equation}
with the $O(1 / C_1)$ constant independent of $C_1, C_L$.

\paragraph{Root unequal-child-label stream: remaining hits and closure.}
Run a second reverse sparse-cut decomposition (Lemma~\ref{lem:adv-reverse-cut},
scale $K_{\mathrm{rt}}$) in \emph{actual chronological observation order} on
each group's $M_1$ certified contacts. By~\eqref{eq:adv-unretained}
($\varepsilon = \delta$) and Lemma~\ref{lem:adv-reverse-cut}(4), this discards
at most $\delta M_1 + O_\delta(K_{\mathrm{rt}} s)$ unretained contacts and at
most $s$ retained contacts merging distinct chronological components. Call
$(u, j)$ \emph{doubling-marked} if $d(A_j^+(u)) \ge 2 d(A_j(u))$ in the spatial
partition ($O(J)$ per $u \in S$ by Lemma~\ref{lem:tight-stable-blocks}(4),
distinct from the all-participating marks in~\eqref{eq:ts-rt-high}). Attach to
each $u \in S$ the $B_{\mathrm{dec}} = O(J^2)$-bit identifier decoration from
Theorem~\ref{thm:tight-wide-receivers}: initial in-group identifier in
$\{1, \ldots, \lceil X^3 \rceil\}$ (keeping a heaviest prior block's identifier
at each spatial union), all $O(J)$ identifier changes, all $O(J)$
doubling-marked positions paired with the unique dominant prior-block
identifier in $A_j^+(u)$ (or a sentinel), and all $O(J)$ values
$h_k(u) = \lfloor \log_2 d(A_k^+(u)) \rfloor$. Form the decorated rooted
chronological components $\widehat{A} \in \widehat{\mathcal{R}}_{t-1}$ (root
$r(\widehat{A})$) of Lemma~\ref{lem:tight-stat-budget}(2)--(3). Since
$H_{\mathrm{cand}} = O(H)$ and $B_{\mathrm{dec}} = O(J^2) = O(H)$,
\eqref{eq:tp-stat-edge} and~\eqref{eq:tp-stat-root} give expected edge $\phi$-sum
$O(H)\,\Exp[M_1 + s]$ and expected root $\phi$-sum $O(H)\,\Exp[s]$ (disjoint
across groups).

Consider any remaining contact $\{v, w\}$ at proposal $t$ ($y \to x$, child $i$
of root position $j$, color $c$, $v$ on issuing side $y$). By
Lemma~\ref{lem:tight-stat-budget}(3a), $v, w$ share a realized component
$A \in \widehat{\mathcal{R}}_{t-1}$ (inside one chronological block) with root
$z := r(A)$, and since $v, w$ lie in distinct prior spatial blocks of $A_j^+$,
at least one is doubling-marked at $j$. Split on $q_A(c)$:
\begin{itemize}
  \item \emph{Case~1: $q_A(c) > M_{\mathrm{rt}}^7 / p_*$.} If
    $q_v(c) > M_{\mathrm{rt}}^5 / p_*$, charge to~\eqref{eq:ts-rt-high}.
    Otherwise $q_v(c) \le M_{\mathrm{rt}}^5 / p_*$. If
    $q_z(c) \le M_{\mathrm{rt}}^6 / p_*$, then
    $q_A(c) / q_z(c) > M_{\mathrm{rt}}$ pays
    $\phi(M_{\mathrm{rt}}) = \Omega(\log M_{\mathrm{rt}})$
    in~\eqref{eq:tp-stat-root} ($\le 1$ per realized $A$ per draw), giving
    expected count
    $O(H / \log M_{\mathrm{rt}})\,\Exp[s] = O_{\tau_{\mathrm{sub}}}(T)\,\Exp[s]$.
    Otherwise $q_z(c) > M_{\mathrm{rt}}^6 / p_*$, so
    $\log q_z(c) - \log q_v(c) > \log M_{\mathrm{rt}}$ inside the chronological
    block of $A$ (all conditional probabilities strictly positive there);
    Lemmas~\ref{lem:adv-oscillation} and~\ref{lem:adv-edge-info}
    (\eqref{eq:adv-edge-energy}) charge
    $\Omega(K_{\mathrm{rt}} \log M_{\mathrm{rt}})$ to that group's prior edges
    in~\eqref{eq:tp-stat-edge} ($\le 1$ per group per draw, disjoint across
    groups), giving expected count
    $O(H / (K_{\mathrm{rt}} \log M_{\mathrm{rt}}))\,\Exp[M_1 + s] = O(1 / C_1)\,\Exp[M_1 + s]$.
    (The two edge-energy bounds, here and in~\eqref{eq:ts-rt-high}, are summed
    in expectation.)

  \item \emph{Case~2: $q_A(c) \le M_{\mathrm{rt}}^7 / p_*$, some
    doubling-marked personal end.} As in Theorem~\ref{thm:tight-wide-receivers}(2):
    if both ends are doubling-marked personal entering actors in $(j, c)$,
    their edges stay in position-$j$ physical components, costing
    $\le F_{\mathrm{phys}} = O(a B)$ per doubling-marked personal vertex at
    $j$, or $O(a B J) s$ total; if one doubling-marked personal end $u_1$ meets
    a non-doubling-marked end $u_2$ (in the unique dominant prior block of
    $A_j^+(u_1)$), $u_1$'s position-$j$ integer fixes at most one timely
    entering actor $z_0$ of that dominant block
    (Theorem~\ref{thm:tight-wide-disclosures}(3b)) across all colors and hits,
    and $\{u_1, z_0\}$ meet in $\le 2 F_{\mathrm{phys}}$ colors of position
    $j$, again giving $O(a B J) s = o(a T) s$.

  \item \emph{Case~3: $q_A(c) \le M_{\mathrm{rt}}^7 / p_*$, remaining hits.}
    Adapting Theorem~\ref{thm:tight-wide-receivers}(1), work at the \emph{actual
    hit} $t$, allowing the doubling-marked entering actor to have moved in
    \emph{either} role. For each proposal $t$ in position $j$ and candidate
    decorated component $A$ ($p_A > 0$), let $\mathcal{L}_A(t)$ be the
    $\mathcal{F}_{t-1}$-measurable set of offered colors $c$ admitting
    $u_1, u_2 \in V_A$ on opposite pre-draw sides of $t$ in color $c$ (with
    timely entering slots via~\eqref{eq:twp-timely}) such that either (i)~both
    are doubling-marked at $j$, or (ii)~$u_1$ is doubling-marked at $j$ with a
    \emph{remote} entering input $x_1 \ne u_1$ in $(j, c)$ while $u_2$ is not
    doubling-marked at $j$ and its position-$j$ prior-block identifier equals the non-sentinel dominant prior-block
    identifier recorded at $u_1$'s position-$j$ mark. (Membership in
    $\mathcal{L}_A(t)$ uses only $A$'s decoration and $\mathcal{F}_{t-1}$, not
    unchosen-color futures.) Every Case~3 hit lies in $\mathcal{L}_A(t)$, so conditioning on $\mathcal{F}_{t-1}$ and
    $\{A \in \widehat{\mathcal{R}}_{t-1}\}$ bounds the expected Case~3 count by
    $(M_{\mathrm{rt}}^7 / p_*)\,\Exp\bigl[\sum_t \sum_{A \in \widehat{\mathcal{R}}_{t-1}} |\mathcal{L}_A(t)|\bigr]$.

    On a fixed realized path, pick one witness $(u_1, u_2)$ per triple
    $(t, A, c)$ ($A \in \widehat{\mathcal{R}}_{t-1}$). For~(i), orient the
    realized physical prefix offline with outdegree $\le a$ and charge the
    endpoint of $\{u_1, u_2\}$ on the tail of $t$: $s$ members, $O(J)$
    doubling-marked positions $j$, $\le P$ colors $c$, $\le B + 1$ successive
    physical holders in $(j, c)$, and $\le a$ outgoing copies $t$ (with
    the chosen member and $t$ fixing $A \in \widehat{\mathcal{R}}_{t-1}$), giving
    $O(a J P (B + 1)) s$. For~(ii), fix $u_1 \in S$ ($s$), a doubling-marked
    $j$ ($O(J)$), and a remote color $c$ ($O(L)$), fixing $x_1$, its
    position-$j$ label, and the dominant prior block of $A_j^+(u_1)$; by
    Theorem~\ref{thm:tight-wide-disclosures}(3b), at most one opposing timely
    entering actor $x_2$ in that dominant block shares $x_1$'s label across all
    offers. Each of $x_1, x_2$ has $\le B + 1$ successive physical holders in
    $(j, c)$, at most $a$ parallel copies join any holder pair, and $(u_1, t)$
    fixes $A$, giving $O(a J L (B + 1)^2) s$. Multiplying by
    $M_{\mathrm{rt}}^7 / p_*$ ($M_{\mathrm{rt}}^7 = T^{0.28}$, $P = O(a q)$,
    $L = \lceil C_L a T \rceil$, $p_* \ge a q$) gives expected Case~3 count
    \begin{equation}\label{eq:ts-rt-low}
    \begin{aligned}
      O\!\left(\frac{M_{\mathrm{rt}}^7}{p_*}\, a J
        \bigl(P (B + 1) + L (B + 1)^2\bigr)\right) \Exp[s]
      &= O\!\left(a J T^{0.28} (B + 1)
        + \frac{C_L T a J T^{0.28} (B + 1)^2}{q}\right) \Exp[s] \\
      &= o(T)\,\Exp[s],
    \end{aligned}
    \end{equation}
    since $\delta_1 < 0.72\tau_{\mathrm{sub}} - \beta_{\mathrm{sub}}$ gives
    $a J T^{0.28} (B + 1) = o(T)$, and
    $\delta_1 < 0.5\tau_{\mathrm{sub}} - 2\beta_{\mathrm{sub}}$ gives
    $a J T^{0.28} (B + 1)^2 \le a J X^{0.5\tau_{\mathrm{sub}}} (B + 1)^2 = o(T) = o(q)$.
\end{itemize}
Summing discarded terms and Cases~1--3 gives
$\Exp[M_1] \le (2\delta + O(1 / C_1))\,\Exp[M_1] + O_{\delta, C_1, \tau_{\mathrm{sub}}}(a T)\,\Exp[s]$.
With $\delta = 1/8$ and $C_1$ large (before $C_L$) so
$2\delta + O(1 / C_1) \le 1/2$, finiteness yields
$\Exp[M_1] = O_{\tau_{\mathrm{sub}}}(a T)\,\Exp[s]$ independently of $C_L$.
Choosing $\theta$ small for~\eqref{eq:ts-rt-delayed} and then $C_L$ large rules
out $\Exp[s] \ge M_{\mathrm{st}}\, 2^{-6(w + \ell)} > 0$ as in
Theorem~\ref{thm:tight-wide-rules}, and Lemma~\ref{lem:tight-personal-replay}
yields the all-set excess bound $L$.

\paragraph{Comparing epoch headers and the \texorpdfstring{$O(a q / J^3)$}{O(aq/J^3)} tally.}
At each $W$-epoch start, settle all admissions and incoming elections of every
registered Mode~I stage system before forming or reading the common $W$-epoch
header, and test stage mismatches first (as shown above, this never blocks a
required use).
Register actual ownership strictly before drawing each field's fresh word. The
common immutable $W$-epoch header concatenates only:
\begin{enumerate}
  \item[(i)] \emph{Root position fields:} for each of the $O(1)$ root streams,
    its greedy integer ($O(J^3(D_* + J)) = o(q / J^3)$ bits) and fresh word
    ($R_p = \lceil q / J^3 \rceil$ bits), totaling $O(q / J^3)$ bits.
  \item[(ii)] \emph{Personal-replay integers:} for each of the $O(1)$
    nonterminal streams, its short-path epoch integer
    (Lemma~\ref{lem:tight-personal-replay},
    $D_1 = \lceil X^{3\tau_{\mathrm{sub}} / 4} \rceil$), taking
    $O(J D_1 G + J) = o(q / J^3)$ bits each.
  \item[(iii)] \emph{External terminal epoch slot:} the optional
    $\lceil C_{\mathrm{hdr,bit}} a q / J^3 \rceil$-bit field of~\textup{(T2)}.
\end{enumerate}
No list of earlier designation misses enters the header: every wide-position,
root, and penultimate domain has rate $\Omega(1)$, so prior misses are
subtracted directly at both endpoints in the fixed global order of color
indices. Thus the header uses $O(q / J^3)$ bits from~(i)--(ii) alone and
$O(a q / J^3)$ bits total with~(iii). If the bottom $B_f$-cell level needs an
eligibility field for missed real colors, Lemma~\ref{lem:adv-field-pool} embeds
it in $O(a q)$ bits inside the $B_f$-cell terminal label (compared via
Lemma~\ref{lem:tight-ordered-codes}(1), outside the $W$-epoch header).

Whenever all routed copies obey $g \le \lambda \le g X^{0.001}$ (in particular,
for $D \le X^{\zeta_{\mathrm{sub}}}$), every dyad
$d = 2^{\lfloor \log_2(\lambda / g) \rfloor} = 2^i \le X^{0.001}$ has
$i = O(J)$, so our $O(a q / J^3)$-bit header fits in
$\lfloor C_{\mathrm{lab}} a q / (1 + i)^2 \rfloor$. Since
$2 \le a \le X^{\delta_1} \le X^{0.001}$, Theorem~\ref{thm:tight-two-release}
supplies a deterministic $\mathcal{H}_{\mathrm{hdr}}$ using
$C_{\mathrm{hdr}} = O(a q)$ colors, $m_{\mathrm{cut}} = O(1)$ separated cut
residues, and $o(F_{\mathrm{vol}})$ non-physical rank-volume charge
($\gamma_{\mathrm{hdr}}$ arbitrarily small), preserving global forests.

\paragraph{Joining the estimates, constant order, and derandomization.}
Algorithm~\ref{alg:ts-subdiv} processes every arrival on pre-insertion ranks
with disjoint palettes across the $O(1)$ streams and distinct stage lengths. At
Line~\ref{line:ts-p4}, simultaneous and skipped thresholds run sequentially in
increasing rank order (an actor skipping a position never supplies a later use
there), registering all required roles, holders, and ranks before any fresh
word is drawn; all graphs, tags, witnesses, and stops are defined pathwise even
on early-stopped histories. Apply Lemma~\ref{lem:tight-simul-reweight}(2) once
to the full finite observation tree against a fixed deterministic adaptive
adversary: nonterminal proposals are choice nodes ($\delta_{\mathrm{ord}} = 1/2$,
$q(c) \le 2 / N \le 1 / p_*$); posterior-triggered signals of
$\mathcal{H}_{\mathrm{term}}$ or $\mathcal{H}_{\mathrm{hdr}}$ are decision
nodes; ordinary fresh words (and uniform terminal color laws) stay fixed chance
nodes; and any reweighted terminal words or proposals keep separate choice-node
rows with twice-uniform coordinate bounds. Deterministic filters
(Theorem~\ref{thm:adv-psf}) hold pathwise against every surviving sequence.

Placing the cuts of the $O(1)$ nonterminal streams on separated integer ranks
inside inactive gaps gives $m_{\mathrm{cut}} = O(1)$ and leaves a constant
fraction of residues for $\mathcal{H}_{\mathrm{hdr}}$ and
$\mathcal{H}_{\mathrm{term}}$. Summing Theorem~\ref{thm:tight-wide-rules}(5)
(and the matching root estimate) at margin $\gamma_0 / C_{\mathrm{str}}$ yields
at most $\gamma_0 F_{\mathrm{vol}} + o(n)$ across all nonterminal streams
(using Lemma~\ref{lem:adv-volume}(1a) with factor $2^{-\ell}$, including the
last insertion and frozen completion).

Constants are fixed acyclically before $X$: first~\eqref{eq:ts-concrete},
rank-link constants, and volume margins; next menu fractions and capped-veto
rates $\theta$ for~\eqref{eq:ts-wp-delayed} and~\eqref{eq:ts-rt-delayed}; next
queue, guard, covering, and information constants, taking $C_1$ large before
$C_L$ (using $p_* \ge a q$ for activation and replay terms); finally
$\delta_{\mathrm{dep}} = 4 L$ and each $C_P$ after $C_L$, choosing parent code
multipliers $C_P$ after child-label lengths from $d = N - 1$ up to $d = 0$
(accommodating $C_{\mathrm{lbl}}$ and $C_{\mathrm{hdr,bit}}$). All
$G \le X^{\zeta_{\mathrm{sub}}}$ and $J^{O(1)}$ factors enter only the strict
power-of-$X$ bounds verified next.

\paragraph{Uniform checks for \texorpdfstring{$g \le G \le X^{\zeta_{\mathrm{sub}}}$}{g <= G <= X\^{}\{zeta\_sub\}} at earlier nonroot and root levels.}
With $N, \tau_{\mathrm{sub}}$ fixed before~\eqref{eq:ts-G-range}, write
$G = g r$ ($1 \le r \le X^{\zeta_{\mathrm{sub}}}$) and $m = m_d$ for
$d \in \{0, \ldots, N - 1\}$ ($m_0 = q$, and
$X^\sigma \le m_d \le q X^{-\beta_{\mathrm{sub}} / 2}$ for $1 \le d \le N - 1$).
We have $G = o(B)$ ($\zeta_{\mathrm{sub}} < \beta_{\mathrm{sub}} / 10$),
$\tau_{\mathrm{sub}} + \beta_{\mathrm{sub}} + \zeta_{\mathrm{sub}} = 2.0021 \times 10^{-9} < 9 \times 10^{-5} = \sigma$,
and $2\beta_{\mathrm{sub}} + \zeta_{\mathrm{sub}} = 4.1 \times 10^{-12} < 2 \times 10^{-9} = \tau_{\mathrm{sub}}$.
We check every step for $g \le G \le X^{\zeta_{\mathrm{sub}}}$:
\begin{enumerate}
  \item[(i)] \emph{Single-position physical excess and retained records:}
    Theorem~\ref{thm:adv-psf} gives leaf price
    $O(a + G + a m_d / q) = O(a + G) = o(a B)$, and child-top bars plus
    internal edges add $\le (64 B + 1) a$. Thus
    $F_{\mathrm{phys}} = \lceil C_\mu a B \rceil$ and
    $L = \lceil C_L a T \rceil$ hold unchanged, and
    $K_{\mathrm{bin}} F_{\mathrm{phys}} = O(J^8 a B) = o(a T) = o(L)$ for
    Lemma~\ref{lem:tight-capped-veto} ($K_{\mathrm{bin}} = J^8$). Appointment
    order and the at-most-one-per-epoch virtual move bound are unchanged.

  \item[(ii)] \emph{Stage path bound, covering, and common classes:}
    For $D_* = C_6 T (1 + q / m_d)(B G + g)$, since
    $T (B G + g) = O(X^{\tau_{\mathrm{sub}} + \beta_{\mathrm{sub}} + \zeta_{\mathrm{sub}}})$,
    $\tau_{\mathrm{sub}} + \beta_{\mathrm{sub}} + \zeta_{\mathrm{sub}} < \sigma$,
    $m_d \ge X^\sigma$, and $q \ge X^{0.5 - o(1)}$, every fixed $d' > 0$ obeys
    $J^{d'} D_* = o(q)$. Thus greedy position integers
    ($O(J^3(D_* + J)) = o(q / J^3)$ bits) and the two-anchor covering stop
    ($O(D_* + J) = o(R_p)$) fit at $R_p = \lceil q / J^3 \rceil$ (hence also
    $\lceil q \rceil$). For any $h$ positions,
    $\Lambda_I = O(h(B G + g) + J)$ fits
    $\Delta_h = \lceil C_8(1 + h(B G + g) / (m_d g)) \rceil$, whose
    multiplicity in~\eqref{eq:adv-ovl-mult} stays $O(1)$ because
    $J(B G + g) / (m_d g) = O(J X^{\beta_{\mathrm{sub}} + \zeta_{\mathrm{sub}} - \sigma}) = o(1)$
    (and $\Delta_h \le h / 16$ for $h > \theta_{\mathrm{ovl}}$). With
    $b = \lceil J^4 \rceil$, \eqref{eq:ts-wp-M0} gives
    $\log_2(2 + M_0) = O(J^2(B G + J^5)) = O(J^2 X^{\beta_{\mathrm{sub}} + \zeta_{\mathrm{sub}}} + J^7) = o(H)$.

  \item[(iii)] \emph{Weighted queues, invisible colors, and disclosures:} Run
    Lemma~\ref{lem:adv-queues}(6) case~(c) with the actual $G, r$ and the same
    $h_0 = \lceil C_{10} T \rceil$, $B_q = 64 h_0$, $A_q = \lceil C_A G \rceil$,
    $D_q = \lceil C_D r H \rceil$. Since
    $r \le X^{\zeta_{\mathrm{sub}}} = o(T / J)$, we still have
    $h_0 \ge C_h r J$, $(h_0 - r) / r \gg J$, and
    $(d_c + r + T + 1) / (64 r) \le d_c / (16 r)$. Visible-entry log list size
    and permanent rank lag stay $O(H)$ (physical log degree $O(G) = o(H)$,
    single-position path length $O(B G) = o(H)$). By~\eqref{eq:ts-wp-Bstar},
    $B_* = O(G J + G + J^5) = O(X^{\zeta_{\mathrm{sub}} + o(1)})$, so
    \[
      J (B_* + 1) = O\bigl(X^{\zeta_{\mathrm{sub}} + o(1)}\bigr) = o(T),
      \qquad
      X^{\tau_{\mathrm{sub}} / 10} J B_*
      = O\bigl(X^{0.1\tau_{\mathrm{sub}} + \zeta_{\mathrm{sub}} + o(1)}\bigr)
      = o(T)
    \]
    (since $0.1\tau_{\mathrm{sub}} + \zeta_{\mathrm{sub}} = 2.001 \times 10^{-10} < \tau_{\mathrm{sub}}$),
    covering the timely-slot exception (Theorem~\ref{thm:tight-wide-disclosures}(3a)),
    the guard exception $J(b_* + B_*) = O(J(B_* + 1)) = o(T)$
    (Theorem~\ref{thm:tight-wide-receivers}(2)), and the delayed-contact bounds
    \eqref{eq:ts-wp-delayed} and~\eqref{eq:ts-rt-delayed}
    (Theorem~\ref{thm:tight-wide-disclosures}(4)--(5)). Since
    $J^3 D_* = o(q)$ and $B G + J = o(H)$,
    Theorem~\ref{thm:tight-wide-disclosures}(3b) enforces Condition~3 of
    Theorem~\ref{thm:tight-wide-receivers} directly (replacing the
    $G = J^{O(1)}$ phrasing in Theorem~\ref{thm:tight-wide-receivers}(3)).

  \item[(iv)] \emph{Root block labels and earlier-child guards:} In the root
    Type~\textup{(II)} stream, Theorem~\ref{thm:tight-root-labels} uses
    $G = J^{O(1)}$ only for $B^2 G + B J = o(H)$ and
    $J^3 (R_0 + 2)(H + B G) = o(W / B)$ at
    $R_0 = \lfloor X^{1/2 - 2\tau_{\mathrm{sub}}} \rfloor$. Since
    $2\beta_{\mathrm{sub}} + \zeta_{\mathrm{sub}} < \tau_{\mathrm{sub}}$, we
    get $B^2 G + B J = O(X^{2\beta_{\mathrm{sub}} + \zeta_{\mathrm{sub}}}) = o(H)$
    and $J^3 (R_0 + 2)(H + B G) / (W / B) = O(J^{3.5} X^{-0.999\tau_{\mathrm{sub}} + o(1)}) = o(1)$,
    while $B J^5 = o(T^{0.08}) = o(M_{\mathrm{rt}}^2)$ and
    $X / R_0^{2 + \eta_{\mathrm{ts}}} = o(1)$ hold unchanged
    (\eqref{eq:ts-rt-scales}). Thus Theorem~\ref{thm:tight-root-labels}
    and~\eqref{eq:ts-rt-high}--\eqref{eq:ts-rt-low} hold uniformly over
    \eqref{eq:ts-G-range} (and at nonroot depths,
    $R = \lfloor X^{\sigma / 4} \rfloor$ and
    $m_d / q \le X^{-\beta_{\mathrm{sub}} / 2}$ in
    Theorem~\ref{thm:tight-wide-issues}(3) are unchanged).

  \item[(v)] \emph{Personal replay:} With
    $D_1 = \lceil X^{3\tau_{\mathrm{sub}} / 4} \rceil$, we have
    $D_1 G = O(X^{3\tau_{\mathrm{sub}} / 4 + \zeta_{\mathrm{sub}} + o(1)}) = o(T)$
    (since $3\tau_{\mathrm{sub}} / 4 + \zeta_{\mathrm{sub}} = 1.5001 \times 10^{-9} < \tau_{\mathrm{sub}}$)
    and $J D_1 G + J = o(q / J^3)$. Because $G$ enters
    Lemma~\ref{lem:tight-personal-replay} only through $D_1 G$, the rank lag
    $O(D_1 G) = o(W)$, and the epoch integer $O(J D_1 G + J)$ (while
    personal-issue counts, earlier eligible actors, $D_i S_i / W$, and
    \eqref{eq:te-pr-true1}--\eqref{eq:te-pr-true2} depend only on
    $\tau_{\mathrm{sub}}, p_*, P, L, a$ and $1 / p_* = O(1 / (a q))$),
    Lemma~\ref{lem:tight-personal-replay} holds uniformly
    over~\eqref{eq:ts-G-range}.
\end{enumerate}
All constants are independent of $G$, proving part~(1).

\paragraph{Terminal-level plug-in assembly.}
For part~(3), compose Algorithm~\ref{alg:ts-subdiv} with any compatible
$\mathcal{H}_{\mathrm{term}}$ obeying~\textup{(T1)}--\textup{(T3)} and any
compatible $\mathcal{H}_{\mathrm{hdr}}$ (for instance, a growing-weight
terminal handler for $G = O(X^{10^{-7}})$ places an
$O(q X^{-0.000003}) = o(q / J^3)$-bit penultimate epoch field inside~\textup{(T2)},
a $\Theta(q)$-bit $m_*$-cell label compared by the depth-$(N - 1)$
Type~\textup{(II)} stream, and any longer short-epoch word only inside
$B_f$-cell terminal labels). By~\textup{(T1)}--\textup{(T2)}, votes and
admissions precede every fresh word, the common $W$-epoch header is read only
after all stage-mismatch tests, and $\mathcal{H}_{\mathrm{hdr}}$ runs its own
checks before assigning unequal-header copies. Under
Lemma~\ref{lem:tight-simul-reweight}(2), any reweighted terminal-word rows sit
on separate choice nodes (at most twice uniform mass adds $\le 1$ bit per
prescribed value), and all rank demands and witnesses persist. Whenever
$2(\gamma_0 + \gamma_{\mathrm{hdr}} + \gamma_{\mathrm{term}}) < 1/2$,
Lemma~\ref{lem:adv-standard-closure} (via Lemma~\ref{lem:adv-volume}(2) and
Proposition~\ref{prop:toolkit-minimax}) yields a deterministic online algorithm
in $O(a q) + C_{\mathrm{hdr}} + C_{\mathrm{term}}$ real colors (or a standalone
partial procedure in $O(a q)$ colors when passing the terminal stream).

\paragraph{Observed-gap routing on unrestricted-degree inputs.}
For part~(2), take any adaptive stream of arboricity $\le a$ (no ambient degree
ceiling) and $D \ge g$ with
$G := g \lceil (D + 3 J) / g \rceil \le X^{\zeta_{\mathrm{sub}}}$. On copies
with $g \le \lambda \le D$, Lemma~\ref{lem:adv-clock}(5) ($r_{\max} \le 4X$,
$4X + 1 \le 2^{J+2}$, $a \le X^{\delta_1} \le 2^J$) bounds every vertex's
degree by $64a (4X + 1) 2^D \le 2^{D + 3J} \le 2^G$ for large $X$; copies
outside $[g, D]$ stay in $E_{\mathrm{phys}}$ outside the routed ball graphs.
Applying part~(1) at margin $\gamma_0 / 2$ costs $O(a q)$ colors, an
$O(a q / J^3)$-bit header, and $\le \frac{1}{2}\gamma_0 F_{\mathrm{vol}} + o(n)$
non-physical rank volume. Since
$g \le \lambda \le D \le X^{\zeta_{\mathrm{sub}}} \le g X^{0.001}$,
Theorem~\ref{thm:tight-two-release} provides $\mathcal{H}_{\mathrm{hdr}}$ at
Line~\ref{line:ts-hdr} in $O(a q)$ extra colors, $m_{\mathrm{cut}} = O(1)$
separated residues, and $o(F_{\mathrm{vol}}) \le \frac{1}{2}\gamma_0 F_{\mathrm{vol}}$
rank volume. In particular, for $D = g F_{\mathrm{gap}}$ (hence also
$D = F_{\mathrm{gap}}$ and $D = 2^{\lfloor \sqrt{J} \rfloor}$),
$\xi = 2 \times 10^{-14} < 10^{-13} = \zeta_{\mathrm{sub}}$ gives
$G = O(J X^\xi) \le X^{\zeta_{\mathrm{sub}}}$ for large $X$. Remaining copies
in $[g, D]$ exit at Line~\ref{line:ts-term} satisfying~\textup{(T3)}, and
composing with $\mathcal{H}_{\mathrm{term}}$ follows from part~(3). Gaps
$\lambda > D$ are not priced here.
\end{proof}

\begin{remark}[Scope and parallel composition]\label{rem:ts-scope}
Because all arriving copies stay in $E_{\mathrm{phys}}$ and the nonterminal
stream consumes $m_{\mathrm{cut}} = O(1)$ separated residues and at most
$\gamma_0 F_{\mathrm{vol}} + o(n)$ rank volume (for any fixed $\gamma_0 > 0$),
Theorem~\ref{thm:tight-deg-ranks} composes in parallel on the shared rank clock
with any concurrent procedures for $\lambda < g$ and $\lambda > D$, plus any
compatible $\mathcal{H}_{\mathrm{term}}$ (with $O(q / J^3)$ nonterminal header
overhead, independent of $a$). For instance, a terminal handler using
$C_{\mathrm{term}} = O(a q \sqrt{M_{\mathrm{tr}}})$ colors at
$M_{\mathrm{tr}} = O(Y + \log_2(2 + G))$ (giving $O(a q J^{1/4})$ for
$D = 2^{\lfloor \sqrt{J} \rfloor}$, or $C_{\mathrm{term}} = O(a q)$ with the
adaptive terminal issue shares of the next section) yields total cost
$O(a q) + C_{\mathrm{term}}$.
\end{remark}

\section{Shared transfer entropy, growing terminal weights, and terminal issue shares}\label{sec:tight-terminal}

Section~\ref{sec:tight-epochs} (Theorem~\ref{thm:tight-full-width} and
Lemma~\ref{lem:tight-ordered-codes}) closed a single full-width epoch stream and
the parent level of the last two subdivision depths on $O(a q)$ colors for
$G \le J^A$ and $\Theta(q)$-bit parent epoch words. To extend the parent and
terminal levels to all weighted step ceilings $G = g r = O(X^\nu)$ (covering all
pre-insertion gaps in $[g_0, F)$) and $2 \le a \le X^{\delta_1}$ without losing
$\operatorname{poly}(G)$ or $\sqrt{Y}$, we proceed in four steps.
Subsection~\ref{subsec:tt-dyad-replay} splits each $W$-epoch into $s_*$ short
epochs under a two-sided cooldown preserving at most $T$ genuine virtual
election changes, and records three instantiations of
Lemma~\ref{lem:tight-personal-replay} (Corollary~\ref{rem:tt-replay-specs}).
Subsection~\ref{subsec:tt-shared-entropy} replaces per-band terminal headers
with one $\lceil C_{\mathrm{e}} W \rceil$-bit short-epoch word biased
simultaneously against earlier reference-cut classes via
Lemmas~\ref{lem:tight-simul-reweight} and~\ref{lem:tight-local-lik}, bounding
marked repeated-slot incidences by $O(T)$ per selected vertex across all bands
(Lemma~\ref{lem:tight-shared-entropy}). Subsection~\ref{subsec:tt-growing-term}
closes the parent level at $G = O(X^\nu)$ with a shortened
$O(R_{\mathrm{e}})$-bit epoch header ($R_{\mathrm{e}} = o(a q / J^3)$) and gives
a modular terminal closure criterion
(Proposition~\ref{prop:tight-growing-term}).
Subsection~\ref{subsec:tt-term-shares} eliminates the $\sqrt{Y}$
static-partition loss by dynamically reserving fresh index blocks per site as
terminal issue weight accumulates, encoding the $O(T s_0 J^2)$-bit earlier-issue
table in the short-epoch label, and gating menus with a telescoping exposure
counter, yielding stage price $L = \lceil C_L a T \rceil$ and $O(a q)$ total
colors (Theorem~\ref{thm:tight-term-shares}).

\paragraph{Standing parameters and conventions.}
We follow the Part~IV standing conventions (and~\eqref{eq:te-fw-params}),
rounding $q := \Pow(\sqrt{X/J}) = X^{1/2 - o(1)}$ to a power of two, using $\ln$
for relative entropies $\mathrm{KL}(\cdot \| \cdot)$ and local potentials, and
writing $\log$ for the natural logarithm:
\begin{equation}\label{eq:tt-base-params}
\begin{gathered}
  X := \lceil \log_2(4n) \rceil, \qquad
  J := \lceil \log_2(2X) \rceil, \qquad
  Y := \lceil \log_2(2J) \rceil, \\
  q := \Pow(\sqrt{X/J}), \qquad
  g := g_0 := \lceil J/100 \rceil, \qquad
  W := g q, \qquad
  \ell := \lfloor g/4 \rfloor, \\
  T := 2^{\lfloor 0.012 \log_2 X \rfloor}, \qquad
  w := 2 T W, \qquad
  H := g T, \qquad
  \beta := \Pow(T^{0.001}),
\end{gathered}
\end{equation}
together with the fixed exponents
\begin{equation}\label{eq:tt-exponents}
  \delta_1 := 10^{-300}, \qquad
  \xi := 2 \times 10^{-14}, \qquad
  \zeta_{\mathrm{sub}} := 10^{-13}, \qquad
  \nu := 10^{-7}, \qquad
  F := 2^{\lfloor \xi \log_2 X \rfloor}.
\end{equation}
All streams run on the shared weighted physical rank process $E_{\mathrm{phys}}$
of Lemma~\ref{lem:adv-clock} (cap $4X$, all routed copies retained) with aligned
Mode~I stages of nominal width $w$, bottom $s_{\mathrm{st}}$, capacity
$M_{\mathrm{st}} := \min(n, \lfloor 4n\,2^{-s_{\mathrm{st}}} \rfloor)$, and
trailing overlap $\ell$; note $X / W = O(q)$ and
$(1 + X / w) \lceil C_L a T \rceil = O(C_L a q)$. Also
$\xi < \zeta_{\mathrm{sub}} / 4$, $\zeta_{\mathrm{sub}} \ll \nu < 10^{-6}$,
and $\delta_1 < \nu$, while $2 \le a \le X^{\delta_1}$ implies
$\log_2 a \le \delta_1 J = O(J)$ and $a q \le X^{1/2 + \delta_1 + o(1)} \le X$.

\subsection{Short-epoch clocks and dyad-weighted personal replay}\label{subsec:tt-dyad-replay}

Let $s_* \ge 1$ be a power of two with $s_* \le X^{0.0001}$ (e.g.\ $s_* = 1$,
$2^{\lceil C_0 \log_2 J \rceil}$, or $s_0 := \Pow(X^{0.000006})$). Retain the
child position width $B_f := 2^{\lfloor 0.00005 \log_2 X \rfloor}$ cells of $g$
ranks, and subdivide each $q$-cell base epoch into $s_*$ \emph{short epochs} of
\begin{equation}\label{eq:tt-short-clock}
  U' := \frac{q}{s_*}, \qquad
  W' := g U', \qquad
  u' := T s_*
\end{equation}
cells and ranks, giving $2 T s_*$ short epochs per stage of unchanged nominal
width $w = 2 T W = 2 u' W'$. Then $U'$ is a power of two with $u' U' = T q$ and
$B_f \mid U'$ (as $0.00005 + 0.0001 < 0.5$). Any copy confined to one $B_f$-cell
child position lies within a single short epoch, requiring no new cross-epoch
color pool.

Fix one parity of short epochs ($u' = T s_*$ active short epochs per stage) and
partition them from the stage bottom into $T$ consecutive \emph{cooldown groups}
of $s_*$ active short epochs. Under the two-sided cooldown and stationary-frozen
election convention of Lemma~\ref{lem:adv-cooldown}(1)--(2), the first-crosser
vote after each active short epoch occurs in the next inactive short epoch
(leaving any unneeded last vote frozen), and any actor issuing a color in a
cooldown group is barred from \emph{both} issuing and receiving that color
through that group's end. Since a genuine virtual election change installs a
participating input that issued in the preceding active epoch
(Lemma~\ref{lem:adv-cooldown}(2)) and idle elections create no new active roles,
every member-color trace has at most $T$ genuine virtual election changes per
stage.

For a copy of pre-insertion gap $\lambda \ge g$ and truncation integer $r \ge 1$
($G := g r$), assign truncated weight
$j := \min\{r, \lfloor \lambda / g \rfloor\} \in \{1, \ldots, r\}$ and weighted
length $g j$, charging its first $g j$ rank boundaries at each site
(Lemma~\ref{lem:adv-clock}(3b)). For a power-of-two dyad $d \le r$ with
$d \le j < 2d$, each site makes at most $64 a U' / d$ issues of dyad $d$ per
short epoch and $64 a q / d$ per cooldown group. When used, a short-epoch word
is drawn at short-epoch entry after registering entering roles and repeated
verbatim in every terminal position label of that short epoch for parent
comparison (Lemma~\ref{lem:tight-ordered-codes}(1) handles $\Theta(W)$-bit
labels).

We record the three instantiations of Lemma~\ref{lem:tight-personal-replay}
on~\eqref{eq:tt-short-clock} used below.

\begin{corollary}[Short-epoch and band-weighted replay instantiations]\label{rem:tt-replay-specs}
Under~\eqref{eq:tt-base-params} and~\eqref{eq:tt-short-clock} (for sufficiently large $X$), apply
Lemma~\ref{lem:tight-personal-replay} with $\tau = 0.012$, powers of two
$1 \le s_* \le X^{0.0001} = X^{\tau / 120}$ and $1 \le V \le J$ ($T' := T V$),
$2 \le a \le X^{0.001}$, $g \le G = g r \le X^{0.0001}$, a single-parity stream
of $u' = T s_*$ active short epochs of width $W' = g U'$, palette
$P = \lceil C_P a q V \rceil$ (fixed $C_P \ge 1$), and $O(J)$ band labels
$d \in \mathcal{D}$ ($d \ge 1$) with weights $\alpha_d \in (0, 1]$ satisfying
$\alpha_{\min} := \min_{d \in \mathcal{D}} \alpha_d \ge X^{-0.0001}$ and
per-band probability ceilings $1 / (c_1 \alpha_d P)$, obeying Assumptions~1--6
of Section~\ref{subsec:te-replay} ($L_0 \le a X^{0.02}$, permanent true
visibility lists of log length $O(T' J)$ and at most $b_*$ invisible colors per
good member, weighted physical $z$-balls of log size $O(z + J)$, and short-epoch
integer exclusion along $(C_1 J D_1)$-edge paths for
$D_1 = \lceil X^{0.009} \rceil$). Set
$\Sigma_1 := \sum_{d \in \mathcal{D}} 1 / (d \alpha_d)$ and
$T_{\mathrm{rep}} := T' + T (U_{\mathrm{iss}} / U')(\Sigma_1 / V)$ for
$U_{\mathrm{iss}} \in [1, U']$. Outside a summable $2^{-\Omega(X)}$ stopped
error (with $o(1)$ failure probability and $o(n)$ rank-volume cost from the
cutoff rules~\eqref{eq:te-pr-cutoffs}), if every set $A$ of fewer than
$t_{\mathrm{rep}} := \lceil X^3 \rceil$ good members satisfies
$\excop_{\mathrm{true}}(A) \le D_{\mathrm{sm}} |A|$, then every set $S$ of good
members satisfies
\[
  \sum_{c, Q} (|Q \cap S| - 1)_+
  \le \bigl(D_{\mathrm{sm}} + b_* + O(a T_{\mathrm{rep}})\bigr)\,|S|
\]
(and likewise restricted to any per-vertex color subset $A(v)$), with
coefficient~$1$ on $D_{\mathrm{sm}}$ and implicit constant independent of the
fixed multiplier in $L_0$. In particular:
\begin{enumerate}
  \item[(a)] \emph{Dyadic short epochs:} $V = 1$ ($T' = T$),
    $U_{\mathrm{iss}} = U'$, $\mathcal{D} = \{2^i \le r\}$ (or a finite pooled
    family $\mathcal{B}$ of size $O(J)$), and $\alpha_d = \rho_d$ (or
    $f_d \rho_d$ in Theorem~\ref{thm:tight-term-shares}) with $\Sigma_1 = O(1)$,
    giving $T_{\mathrm{rep}} = O(T)$ and additive price $O(a T)$. For
    $s_* = s_0 = \Pow(X^{0.000006})$, $\alpha_{\min} \ge X^{-3\nu / 4 - o(1)}$,
    and $2 \le a \le X^{\delta_1}$, the true-test
    ratios~\eqref{eq:te-pr-true1} and~\eqref{eq:te-pr-true2} are at most
    $X^{0.0002 + 0.000006 + 3\nu / 4 - 0.001 + o(1)} = o(1)$ and
    $X^{0.0002 + \delta_1 + 3\nu / 4 - 0.012 + o(1)} = o(1)$.
  \item[(b)] \emph{Sparse single-epoch transfers:} $s_* = 1$ ($U' = q$,
    $u' = T$), $V = 1$, $\mathcal{D} = \{1\}$,
    $U_{\mathrm{iss}} = \Theta(q / J^{\delta_0})$, and $\alpha_1 = 1 / D$ with
    $D = O(J^{\delta_0})$ (so $p_* = \Omega(a q / D)$ and
    $(U_{\mathrm{iss}} / U') \Sigma_1 = O(1)$), giving $T_{\mathrm{rep}} = O(T)$
    and additive price $O(a T)$ with epoch width $W$ unchanged in physical
    exclusion and rank comparisons.
  \item[(c)] \emph{Pooled static bands:} $s_* = s_0$,
    $V = \Pow(\sqrt{K_0}) \le J$, $T' = T V$, $U_{\mathrm{iss}} = U'$, and
    $\alpha_D = f_D \rho_D$ with $\Sigma_1 = \sum_D 1 / (D f_D \rho_D) =
    O(K_0) = O(V^2)$, giving $T_{\mathrm{rep}} = O(T V) = O(T')$ and additive
    price $O(a T')$.
\end{enumerate}
\end{corollary}

\begin{proof}
With $\tau = 0.012$ and $\varepsilon_0 := 0.0001$, we have
$\tau / 120 = 0.0001$, $59\tau / 60 - \varepsilon_0 = 0.0117$, and
$\tau / 4 - \varepsilon_0 = 0.0029$, so $\alpha_{\min} \ge X^{-0.0001}$,
$a / \alpha_{\min} \le X^{0.0011}$, $G \le X^{0.0001}$,
$L_0 \le a X^{0.02} \le X^{0.1}$, $c_1 \alpha_d P \ge c_1 C_P \alpha_d a q V$,
and $u' U' = T q$ satisfy~\eqref{eq:te-pr-alpha}, \eqref{eq:te-pr-ceilings}, and
Assumptions~1--6 of Lemma~\ref{lem:tight-personal-replay}. The general bound
follows from~\eqref{eq:te-pr-Trep} and~\eqref{eq:te-pr-main}, and~(a)--(c)
substitute directly into~\eqref{eq:te-pr-Trep} (using $3\nu / 4 < 0.0001$
from~\eqref{eq:tt-exponents} in~(a)).
\end{proof}

\subsection{Shared transfer entropy for repeated terminal epoch slots}\label{subsec:tt-shared-entropy}

Unlike the parent level (where $D_\mu \ll R_{\mathrm{e}}$ permits single-color
physical addresses), terminal physical paths span the full short epoch width
$W'$, so compatible-matching exclusion cannot cover all repeated epoch slots on
$O(a q)$ colors once gap weight grows. Instead, we draw a \emph{single}
$R' = \lceil C_{\mathrm{e}} W \rceil$-bit epoch word at short-epoch entry,
repeat it in every terminal position label of that short epoch, and bias its law
simultaneously against earlier reference-cut classes across all gap scales.

\paragraph{Terminal shared-word setup.}
Fix one terminal stream in an aligned Mode~I stage (nominal width $w = 2 T W$,
bottom $s_{\mathrm{st}}$, capacity $M_{\mathrm{st}} \le n$, overlap $\ell$) on
the short-epoch clock~\eqref{eq:tt-short-clock} with a power of two
$s_0 \in [J^3, X^{0.0001}]$ (so $W' = W / s_0$, $u' = T s_0$, and $T$ cooldown
groups of $s_0$ active epochs, giving at most $T$ genuine virtual election
changes per trajectory). Positions have $B_f$ cells ($B_f \mid U'$), the palette
has $P \le X^{0.6}$ indices (prior designation misses absorbed into a fixed
stage eligibility field via Lemma~\ref{lem:adv-field-pool}, mapping indices to
disjoint trees per field), and $2 \le a \le X^{0.001}$. Set
$t_{\mathrm{rec}} := \lceil 32 J \rceil$, and let $\mathcal{B}$ be a finite
family of $O(J)$ powers of two $D \in [1, r_{\max}]$ with
$r_{\max} \le X^{0.0001}$ and $\sum_{D \in \mathcal{B}} 1 / D \le 4$. Give each
$D \in \mathcal{B}$ a permission rate $0 < \rho_D \le c_\rho / \sqrt{D}$ (fixed
$c_\rho \le 1/4$) and a static permission subset $A_{e, D} \subseteq [P]$ for
each active short epoch $e$. Assume throughout the stage (up to any first stop):
\begin{enumerate}
  \item[(E1)] \emph{(Scale persistence and no large rectangle.)} Every physical
    edge of a true tree in index $c \in [P]$ has a fixed scale
    $D \in \mathcal{B}$ throughout that tree's stage history (permanently
    assigned to $c$, or fixed at the tree's first edge and preserved by equal
    allocation fields across disjoint trees), and every actual edge using
    $(c, D)$ in active short epoch $e$ requires $c \in A_{e, D}$. No
    $t_{\mathrm{rec}}$ distinct pairs $(c, D) \in [P] \times \mathcal{B}$ satisfy
    $c \in A_{e, D}$ simultaneously in $t_{\mathrm{rec}}$ distinct active short
    epochs $e$.
  \item[(E2)] \emph{(Windowed common permissions.)} For every power of two
    $m \in [8, t_{\mathrm{rec}}]$, every $m$-set of distinct pairs
    $(c^{(1)}, D^{(1)}), \ldots, (c^{(m)}, D^{(m)}) \in [P] \times \mathcal{B}$
    with $D := \min_i D^{(i)}$, and every interval of $l_{\mathrm{ep}}$
    consecutive active short epochs, at most
    \begin{equation}\label{eq:tt-tab-win}
      C_{\mathrm{tab}}\bigl(m J + l_{\mathrm{ep}} \rho_D^m\bigr)
    \end{equation}
    epochs simultaneously permit all $m$ pairs, for an absolute constant
    $C_{\mathrm{tab}} \ge 1$.
  \item[(E3)] \emph{(Balls, per-scale clipped radius, elections, and rosters.)}
    Growing weighted physical-and-virtual $z$-balls have log size $O(z + J)$.
    Every physical path within one short epoch has weighted length at most $W'$
    (so two actors in one physical component of that epoch lie within distance
    $2 W'$ on existing edges). For each $D \in \mathcal{B}$, every unclipped
    (and clipping-instant) path from a member $v$ to its current or earlier
    holder along a true tree of index $c$ at scale $D$ (including virtual steps)
    has weighted length and settled rank distance at most
    \begin{equation}\label{eq:tt-Ds-scale}
      D_*(D) := C_* D^2 W
    \end{equation}
    for a fixed $C_* \ge 1$. The stream obeys the stationary-frozen election
    convention (Lemma~\ref{lem:adv-cooldown}(2)) and carries permanent directed
    holder links of allowance $d_{\mathrm{link}} = O(J)$
    (Lemma~\ref{lem:tight-issuer-ranks}(1)). Each vertex $v$ maintains a growing
    historical-holder roster $\mathcal{A}(v)$ (closed under earlier
    mutual-visibility and proxy-graph walks in both directions, as in
    Lemma~\ref{lem:tight-ordered-codes}(2)) with
    $\log_2(2 + |\mathcal{A}(v)|) = O(T'^{0.3} g T' + J) = o(W)$
    ($1 \le T' / T \le J$).
\end{enumerate}

\paragraph{Epoch-integer exclusion and marked slots.}
At actor $x$'s appointment in active short epoch $e$---once stage admission and
all votes, pressure, and holder-link requests needed for the entering role have
settled---record the actual pre-word entering roles of all good unclipped
members $v$ held by $x$ in each color (including idle epochs kept for future
participation, even without assured future permission). Before drawing the epoch
word, let $z_{x, e}$ be the least positive integer avoiding all strictly
earlier-assigned actors of epoch $e$ already in $\mathcal{A}(v)$ for any own
member $v$ of $x$ within physical distance $2 t_{\mathrm{rec}} W'$ on existing
paths, also incorporating the $O(J D_1 G + J) = o(W)$ short-path exclusion of
Lemma~\ref{lem:tight-personal-replay}. Since $s_0 \ge J^3$, the prohibited
earlier actors have log count
$O(t_{\mathrm{rec}} W' + \log_2(2 + |\mathcal{A}|) + J D_1 G + J) = o(W)$, so
$z_{x, e}$ takes $o(W)$ bits. Next draw $\omega_{x, e} \in \{0, 1\}^{R'}$ with
$R' := \lceil C_{\mathrm{e}} W \rceil$, repeating $(z_{x, e}, \omega_{x, e})$ in
every terminal position label of epoch $e$. Every terminal physical edge in
epoch $e$ must join endpoints with equal $(z_{x, e}, \omega_{x, e})$, stage
eligibility fields, and any additional immutable short-epoch fields.

Call $(x, e)$ \emph{marked} for a good unclipped member $v$ (with a pre-word
entering role at $x$ in at least one color) if
$(z_{x, e}, \omega_{x, e}) = (z_{x', e}, \omega_{x', e})$ for some
\emph{strictly earlier} actor $x'$ of epoch $e$ already in $\mathcal{A}(v)$ at
$x$'s word draw. One slot may be marked for many members, and an old slot is
never newly marked later.

\begin{lemma}[Shared transfer entropy for repeated terminal slots]\label{lem:tight-shared-entropy}
In the terminal shared-word setup obeying~\textup{(E1)--(E3)}, let
$\mathcal{U}$ be the $M_{\mathrm{st}}$ potential stage admission ordinals
(unassigned ordinals isolated), and fix any leaf-measurable rule---specified at
all leaves of the stopped finite trial without consulting posteriors or the
suppression below---selecting pairwise disjoint small violating groups of good
members, each frozen at its completed prefix; set $S \subseteq \mathcal{U}$ to
their union, $n_S := |S|$, and $\bar n_S := \Exp[n_S]$. For a sufficiently large
fixed $C_{\mathrm{e}}$ (chosen after $C_*, C_{\mathrm{tab}}$, and the
ball-growth constant, independently of $P, C_L, C_P, |\mathcal{B}|$), there is a
simultaneous-reweighting law for all $R'$-bit terminal epoch-word draws,
constructed jointly via Lemma~\ref{lem:tight-simul-reweight}(2) with any
finite-tree fixed-point posterior-promotion policy (e.g.\
Theorem~\ref{thm:tight-anchor-prom}), leaving all fixed color-draw and
position-word chance laws unchanged (using successive draws, or a constant
reweighting-budget share per stream, when $O(1)$ streams expose words at one
cut), such that:
\begin{enumerate}
  \item \emph{(Unconditioned word entropy.)} Every $\omega_{x, e}$ has
    unconditioned conditional point probabilities at most $2^{1 - R'}$ given the
    preceding observed history.
  \item \emph{(Common-history deletion at one member.)} For any member $v$ and
    completed prefix, run the chronological grouping of
    Lemma~\ref{lem:tight-coherent-slots}(2) on $v$'s unclipped colors: track
    each color's input for its next physical participation (including across
    intervening idle epochs) until its last participation; at each epoch $e$,
    group old sites sharing $(z_{x, e}, \omega_{x, e})$ and required extra epoch
    fields, keep the \emph{earliest} observed site per group and discard the
    rest and their colors, and discard all colors at every other old site marked
    for $v$ (including idle roles kept for future participation), before
    advancing surviving colors along their epoch-$e$ transfers. Then:
    \begin{enumerate}
      \item[(a)] every old site $x$ discarded at epoch $e$ is marked for $v$
        (including every non-earliest site of an equal-header group), and just
        before epoch-$e$ deletion all surviving colors at $x$ share one history
        of earlier actor changes and dates (each actual change using its color's
        fixed scale from~\textup{(E1)});
      \item[(b)] every discarded marked old site carries fewer than
        $t_{\mathrm{rec}}$ surviving colors; and
      \item[(c)] if two surviving inputs of two members have an earlier
        mutual-visibility or proxy relation placing either actor on the other's
        roster by the later epoch-word draw, their headers $(z, \omega)$ cannot
        agree.
    \end{enumerate}
  \item \emph{(Expected suppressed incidences.)} Whenever the resulting trial
    obeys
    \begin{equation}\label{eq:tt-pop-hyp}
      \bar n_S \ge M_{\mathrm{st}}\,2^{-6(w + \ell)} > 0
    \end{equation}
    (never used as an online test), the expected number of member-color
    incidences discarded by marks in part~\textup{(2)}, summed over $v \in S$
    through each member's group prefix, is at most
    \begin{equation}\label{eq:tt-ent-total}
      O\!\left(
        t_{\mathrm{rec}} \sum_{D \in \mathcal{B}} D^2
        + T \sum_{D \in \mathcal{B}} \frac{1}{D}
      \right)\bar n_S
      = O(T)\,\bar n_S,
    \end{equation}
    with implicit constant independent of $P, C_L, C_P$, and $|\mathcal{B}|$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first verify~(2), then construct the reference classes and biased word law
for~(1), and finally bound the expected discarded incidences for~(3).

\paragraph{Part~(2): marked slots and common transfer histories.}
Fix a member $v$ and trace the chronological grouping on $v$'s unclipped colors.
If an old site $x$ is non-earliest in an equal-header group at epoch $e$, the
group's earliest site $x'$ already held a pre-word entering role of $v$ at
$x'$'s strictly earlier epoch-$e$ draw, so $x' \in \mathcal{A}(v)$ before $x$'s
draw and $(x, e)$ is marked for $v$. By induction on epochs (as in
Lemma~\ref{lem:tight-coherent-slots}(2a)), all surviving colors at $x$ just
before epoch-$e$ deletion share one sequence of earlier actor changes and dates:
every incoming transfer came from the unique surviving site of its equal-header
group, any other old location at that destination carrying a header lay in the
same group, unchanged locations preserve their sequence across idle epochs
(allowing return to a former actor; a surviving color cannot gain a new
representative on a skipped vote of an idle epoch), and actual pre-word roles
are recorded at word appointments even for idle epochs. Any color with an actual
change uses its fixed scale by~(E1); one with none stays at $v$ (distance~$0$).

Suppose for contradiction that a marked old site $(x, e)$ carries at least
$t_{\mathrm{rec}}$ surviving colors. If their common history had at least
$t_{\mathrm{rec}}$ distinct transfer epochs, then~(E1) would give
$t_{\mathrm{rec}}$ distinct pairs $(c, D)$ (distinct in $c$) simultaneously
permitted in those $t_{\mathrm{rec}}$ epochs, contradicting rectangle-freeness.
Hence there are fewer than $t_{\mathrm{rec}}$ transfers, each inside a physical
epoch of weighted diameter at most $2 W'$ on paths already present at its
election by~(E3). Thus $v$ lies within physical distance $2 t_{\mathrm{rec}} W'$
of $x$ on edges present before $x$'s epoch-$e$ integer draw, so $z_{x, e}$
avoided every strictly earlier epoch-$e$ actor in $\mathcal{A}(v)$,
contradicting that $(x, e)$ is marked. This proves~(a) and~(b). For~(c), at the
later epoch-word draw the earlier actor lies on the later member's roster, so
equal $(z, \omega)$ marks the later slot and discards all its colors.

\paragraph{Earlier reference classes and spatial windows.}
Fix a power of two $m \in [8, t_{\mathrm{rec}}]$ and $D \in \mathcal{B}$, and
set
\begin{equation}\label{eq:tt-win-h}
  h := m^3 D^3.
\end{equation}
Partition the stage's $u' = T s_0$ active short epochs spatially into
consecutive windows of at most $h s_0$ active short epochs, giving
$O(1 + T / h)$ windows.

For a window starting at rank $s \ge s_{\mathrm{st}}$, choose an earlier
reference election cut of this stream at $s_{\mathrm{ref}}$ within $O(W')$ of
$s - C_4 D_*(D)$ for a sufficiently large fixed $C_4 \ge 10$ (treating every
vertex as an initial singleton if $s - C_4 D_*(D) < s_{\mathrm{st}}$). At
$s_{\mathrm{ref}}$, for each $c \in [P]$, partition vertices by their actual
entering parts formed solely by \emph{scale-$D$ edges} of index $c$: label each
nonsingleton part $(c, D, s_{\mathrm{ref}}, z)$ using its first elected actor
$z$, and treat vertices clipped by $s_{\mathrm{ref}}$, frozen parts with no
future use, late singleton admissions above $s_{\mathrm{ref}}$, and vertices
without scale-$D$ edges in $c$ as singletons. Later disabling or retirement
leaves the original cut record intact.

\emph{Activate} this window for an admission ordinal $v$ when $v$ has both
entered the stage and attained rank at least $\max\{s_{\mathrm{st}}, s - 2 D_*(D)\}$
(even if several ranks are crossed in one cleanup; activation is asynchronous).
At activation, record all scale-$D$ reference classes $(c, D, s_{\mathrm{ref}}, z)$
containing $v$ across $c \in [P]$ (omitting any unverified entry, e.g.\ for an
already bad vertex), let $N_v \subseteq \mathcal{U}$ be $\{v\}$ together with
those classes' admission ordinals, and freeze $N_v$ for the window. Three
properties hold:
\begin{itemize}
  \item \emph{Timely activation:} if $v$ is good and unclipped in a scale-$D$
    color with entering holder $x$ in this window ($r_x \ge s$, whether or not
    $x$ issues), then~(E3) gives $r_v \ge r_x - D_*(D) > s - 2 D_*(D)$, so $v$
    activated by $x$'s pre-word slot.
  \item \emph{Immutability at activation:} by the permanent directed holder
    links of~(E3), at and after activation every holder $y$ of $v$ satisfies
    $r_y \ge r_v - d_{\mathrm{link}} \ge s - 2 D_*(D) - O(J) > s_{\mathrm{ref}}$
    (for large $C_4$, since $W' \le W \le D_*(D)$). Thus no role below
    $s_{\mathrm{ref}}$ can gain a new action involving $v$ afterward: the first
    crossing of $s_{\mathrm{ref}}$ already froze the entering part, and later
    clipping or retirement preserves the cut record (late admissions above
    $s_{\mathrm{ref}}$ keep the singleton record). Hence every scale-$D$
    reference class relevant to a good unclipped member at a later comparison is
    recorded in $N_v$ and persists on all continuations.
  \item \emph{Forward and reverse overlap:} each nonsingleton class
    $(c, D, s_{\mathrm{ref}}, z)$ consists of unclipped members within weighted
    distance $O(D_*(D))$ of $z$ at $s_{\mathrm{ref}}$ (including the election
    link), so its size is $\exp(O(D_*(D) + J)) = \exp(O(D_*(D)))$ by~(E3). On
    every history, all activations consult the \emph{same} reference partition
    per $(c, D)$ (up to omissions), so $u \in N_v$ only if $u = v$ or $u, v$
    share a scale-$D$ reference class for some $c \in [P]$. Since
    $P \le X^{0.6}$, each ordinal $u$ lies in at most $\exp(O(D_*(D)))$ recorded
    sets $N_v$ for this window.
\end{itemize}

Suppose a marked old site $(x, e)$ of $v$ lies in this window, carries between
$m$ and $2m - 1$ surviving colors in~(2), and has minimum scale $D \in \mathcal{B}$
among them. Pick $m$ surviving colors including one color $c_0$ of scale $D$. By
part~(2a), all $m$ colors share one transfer history and thus had a common
location $z$ at $s_{\mathrm{ref}}$ ($z = v$ if no transfer preceded
$s_{\mathrm{ref}}$). Every subsequent transfer from $z$ to $x$ required
simultaneous permission of all $m$ distinct index-scale pairs by~(E1). Between
$s_{\mathrm{ref}} = s - O(D^2 W)$ and epoch $e$ lie at most
$l_{\mathrm{ep}} = O((h + D^2) s_0)$ consecutive active short epochs (plus one
boundary epoch of cost $O(W')$). By~(E2) and~\eqref{eq:tt-tab-win}, there are
at most $O(m J + (h + D^2) s_0 \rho_D^m)$ transfers from $z$ to $x$, so at
$x$'s slot, $z$ lies within physical distance
\begin{equation}\label{eq:tt-ref-rad}
  O\!\Bigl(\bigl(m J + (h + D^2) s_0 \rho_D^m\bigr) W'\Bigr)
  = O(W)
\end{equation}
of $x$ on existing edges, since $m J \le t_{\mathrm{rec}} J = O(J^2) = o(s_0)$,
$h + D^2 \le 2 m^3 D^3$, $s_0 W' = W$, and for all $m \ge 8$ and $D \ge 1$,
\[
  m^3 D^3 \rho_D^m
  \le m^3 D^{3 - m/2} c_\rho^m
  \le m^3 4^{-m}
  \le 8^3 \cdot 4^{-8}
  = O(1).
\]
Thus $v$ is identified with $z$ via $\{v\}$ (if $z = v$) or via
$(c_0, D, s_{\mathrm{ref}}, z) \subseteq N_v$, while $v$ is good and unclipped
in $x$'s pre-word entering role in the scale-$D$ color $c_0$.

\paragraph{Part~(1): simultaneous reweighting of epoch words.}
At a word-draw node $t$ for $(x, e)$, before exposing $\omega_{x, e}$, build
query sets $C \subseteq \mathcal{U}$ as follows. For each dyadic
$m \in [8, t_{\mathrm{rec}}]$ and $D \in \mathcal{B}$, take the $(m, D)$-window
containing $e$, enumerate every available scale-$D$ reference class
$(c, D, s_{\mathrm{ref}}, z)$ ($c \in [P]$) with $z$ inside the $O(W)$-radius
physical ball of~\eqref{eq:tt-ref-rad} around $x$, and retain those admitted
ordinals $v$ whose $(m, D)$-window is active, whose $N_v$ contains that class,
and that are good and unclipped in $x$'s pre-word entering role in color $c$.
Also list the singleton $\{v\}$ for every admitted $v$ in that $O(W)$-ball with
active $(m, D)$-window that is good and unclipped in $x$'s pre-word role in some
scale-$D$ color. For each fixed $(m, D)$, assign any ordinal $v$ qualifying in
multiple listed sets to just one in fixed deterministic order, keeping all
nonempty resulting sets $C$ as $(m, D)$-queries. Then: (i)~the $(m, D)$-queries
at $t$ are pairwise disjoint (queries may overlap across distinct $(m, D)$);
(ii)~$C \subseteq N_v$ for all $v \in C$; (iii)~by~\eqref{eq:tt-ref-rad}, every
member $v$ with a marked slot at $(x, e)$ of multiplicity in $[m, 2m - 1]$ and
minimum scale $D$ lies in a unique $(m, D)$-query $C$ (without inspecting which
$m$ colors survive); and (iv)~all queries depend strictly on the observed past,
never on posteriors or $\omega_{x, e}$. By~(E3) and the polynomial counts of
$m, D, c$, at most $K := \lceil \mathrm{e}^{C_6 W} \rceil$ queries exist at $t$
in total (for a fixed $C_6$ depending only on $C_*, C_{\mathrm{tab}}$, and the
ball constant).

In the finite rooted game tree, make every terminal epoch-word draw $t$ a choice
node on $\{0, 1\}^{R'}$, any posterior-promotion signal draws decision nodes,
and all color and position-word draws fixed chance nodes (ordering simultaneous
stream word draws successively at a cut). At each choice node $t$, apply
Lemma~\ref{lem:tight-simul-reweight}(2) with rows: all-ones (budget $1 / 2$),
$n_S = |S|$ (budget $1 / 4$), and $|C \cap S|$ (budget $1 / (4K)$) for each of
the at most $K$ queries $C$. At any reached choice node $t$, set
$p_v := \Prb(v \in S \mid \mathcal{F}_{t-1})$, $p(A) := \sum_{i \in A} p_i$,
$\mu(\omega) := \Prb(\omega_{x, e} = \omega \mid \mathcal{F}_{t-1})$,
$\mu_v(\omega) := \Prb(\omega_{x, e} = \omega \mid \mathcal{F}_{t-1}, \{v \in S\})$
(when $p_v > 0$), and
$\mu_A(\omega) := p(A)^{-1} \sum_{i \in A} p_i \mu_i(\omega)$
(when $p(A) > 0$). By Lemma~\ref{lem:tight-simul-reweight}(1)--(2), every
$\omega \in \{0, 1\}^{R'}$ satisfies
\begin{equation}\label{eq:tt-rew-bounds}
  \mu(\omega) \le 2^{1 - R'}, \qquad
  \mu_{\mathcal{U}}(\omega),\; \mu_C(\omega) \le b_0 := 4 K\,2^{-R'}
\end{equation}
(whenever $p(\mathcal{U}) > 0$ or $p(C) > 0$), establishing~(1) while preserving
all fixed chance laws and the joint fixed-point signal policy.

\paragraph{Part~(3): local likelihood tails and total suppression cost.}
Assume~\eqref{eq:tt-pop-hyp}. Fix dyadic $m \in [8, t_{\mathrm{rec}}]$,
$D \in \mathcal{B}$, and one of its $O(1 + T / h)$ windows. When an ordinal $v$
activates this window (fixing $N_v$ thereafter, even if $v$ later has no
opportunities), initialize the nonnegative potential
$\Phi_v := p_v \ln(p(N_v) / p_v)$ ($0$ if $p_v = 0$; $p(N_v) \ge p_v$ as
$v \in N_v$). At every subsequent observation of any kind (allowing arbitrary
interleaving across windows and streams) with laws $\mu', \mu'_i$, Bayes' rule
updates $(p_v, p(N_v))$ to $(p_v \mu'_v(\omega), p(N_v) \mu'_{N_v}(\omega)) /
\mu'(\omega)$ whenever $\mu'(\omega) > 0$, so the expected decrease of $\Phi_v$
is
\[
  p_v \sum_\omega \mu'_v(\omega) \ln\!\frac{\mu'_v(\omega)}{\mu'_{N_v}(\omega)}
  = p_v\,\mathrm{KL}(\mu'_v \| \mu'_{N_v}) \ge 0.
\]
Since $\ln u \le u$ for $u > 0$ gives
$y \ln(z / y) \le C_7 D_*(D) y + \mathrm{e}^{-C_7 D_*(D)} z$, at activation we
have $\Phi_v^{\mathrm{init}} \le C_7 D_*(D)\,p_v + \mathrm{e}^{-C_7 D_*(D)}\,p(N_v)$.
Inside the expectation, replacing posteriors at activation by membership
indicators (valid since activation and $N_v$ are measurable at activation), each
$u \in S$ contributes once to the first sum and at most $\exp(O(D_*(D)))$ times
to the second by reverse overlap. Taking large fixed $C_7$ and telescoping
$\Phi_v \ge 0$ over the trial yields
\begin{equation}\label{eq:tt-loc-pot}
  \Exp\!\left[\sum_{t \in \mathcal{W}} \sum_{v \text{ active}}
    p_v\,\mathrm{KL}(\mu_v \| \mu_{N_v})\right]
  \le \Exp\!\left[\sum_{v \in \mathcal{U}} \Phi_v^{\mathrm{init}}\right]
  = O(D_*(D))\,\bar n_S,
\end{equation}
where $\mathcal{W}$ spans all terminal epoch-word draws in this window. Applying
the same potential once globally with $N_i := \mathcal{U}$ from the root---where
concavity of $x \mapsto x \ln(1 / x)$ gives
$\sum_{i \in \mathcal{U}} p_i(0) \ln(\bar n_S / p_i(0)) \le \bar n_S \ln M_{\mathrm{st}}
\le (X \ln 2)\,\bar n_S$---gives, over \emph{all} observations $t$,
\begin{equation}\label{eq:tt-glob-pot}
  \Exp\!\left[\sum_t \sum_{i \in \mathcal{U}}
    p_i\,\mathrm{KL}(\mu_i \| \mu_{\mathcal{U}})\right]
  \le \bar n_S \ln M_{\mathrm{st}}
  = O(X)\,\bar n_S.
\end{equation}

Put $M := \mathrm{e}^{C_8 W}$ with $C_8 := C_6 + 2$ ($M \ge 8$,
$\ln M = C_8 W$). At each word draw $t$ and $(m, D)$-query $C$ with $p(C) > 0$,
we have $\mu_C(\omega), \mu_{\mathcal{U}}(\omega) \le b_0$
by~\eqref{eq:tt-rew-bounds} and $C \subseteq N_v \subseteq \mathcal{U}$ for all
$v \in C$. Applying Lemma~\ref{lem:tight-local-lik} (\eqref{eq:tp-local-lik})
with $b = b_0$ and $u_i = \mu_i(\omega)$ and summing over
$\omega \in \{0, 1\}^{R'}$ (using
$\sum_\omega (\mu_i \ln(\mu_i / \mu_A) - \mu_i + \mu_A) = \mathrm{KL}(\mu_i \| \mu_A)$)
yields
\[
  \sum_{v \in C} \sum_{\substack{\omega \in \{0, 1\}^{R'} \\ \mu_v(\omega) \ge M^3 b_0}}
    p_v \mu_v(\omega)
  \le \frac{2}{\ln M} \sum_{v \in C} p_v\,\mathrm{KL}(\mu_v \| \mu_{N_v})
      + \frac{1}{M^2 \ln M} \sum_{i \in \mathcal{U}}
          p_i\,\mathrm{KL}(\mu_i \| \mu_{\mathcal{U}}).
\]
Since the $(m, D)$-queries $C$ at each draw $t$ are pairwise disjoint and at
most $K$ in number, summing over the $O(1 + T / h)$ windows
via~\eqref{eq:tt-loc-pot} and~\eqref{eq:tt-glob-pot} bounds the expected number
of queried pairs $(t, v)$ with $v \in S$ and $\mu_v(\omega_t) \ge M^3 b_0$ for
$(m, D)$ by
\begin{equation}\label{eq:tt-hi-bound}
  O\!\left(
    \left(1 + \frac{T}{h}\right)\frac{D_*(D)}{\ln M}
    + \frac{K X}{M^2 \ln M}
  \right)\bar n_S
  = O\!\left(D^2 + \frac{T}{D m^3}\right)\bar n_S,
\end{equation}
as $D_*(D) / \ln M = (C_* / C_8) D^2$, $h = m^3 D^3$, and
$K X / (M^2 \ln M) = O(X \mathrm{e}^{-(C_6 + 4) W} / W) = o(1)$.

For low-likelihood outcomes $\mu_v(\omega_t) < M^3 b_0$, a mark at $(t, v)$
requires $\omega_t \in A_t(v)$, the $\mathcal{F}_{t-1}$-measurable set of
epoch-$e$ words drawn by strictly earlier actors in $\mathcal{A}(v)$, which has
$|A_t(v)| \le |\mathcal{A}(v)| = \mathrm{e}^{o(W)}$ by~(E3). Fixing
$C_{\mathrm{e}} > (3 C_8 + C_6 + 2) / \ln 2$ gives
$|A_t(v)| M^3 b_0 \le 8 \exp((3 C_8 + C_6 - C_{\mathrm{e}} \ln 2 + o(1)) W)
\le \mathrm{e}^{-W}$ for large $X$. Conditional on $\mathcal{F}_{t-1}$, each
queried $(t, v)$ has probability at most $p_v |A_t(v)| M^3 b_0 \le p_v \mathrm{e}^{-W}$
of having $v \in S$ and a low-likelihood mark. Because querying is
$\mathcal{F}_{t-1}$-measurable and each $v$ has at most $X^{O(1)}$ own pre-word
slots per path, the tower property yields expected low-likelihood marks at most
\[
  \mathrm{e}^{-W} \sum_{v \in \mathcal{U}}
    \Exp\!\left[\ind_{\{v \in S\}} \sum_t \ind_{\{v \text{ queried at } t\}}\right]
  \le X^{O(1)} \mathrm{e}^{-W}\,\bar n_S = o(1)\,\bar n_S.
\]
Multiplying~\eqref{eq:tt-hi-bound} plus this term by $2m - 1 < 2m$ and summing
over dyadic $m \in [8, t_{\mathrm{rec}}]$ and $D \in \mathcal{B}$ (using
$\sum_{m \ge 8} 2m / m^3 = O(1)$,
$\sum_D D^2 \le |\mathcal{B}| r_{\max}^2 \le X^{0.0002 + o(1)}$,
$t_{\mathrm{rec}} = O(J)$, and $\sum_D 1 / D \le 4$) bounds all discarded
incidences at marked sites with $8$ to $t_{\mathrm{rec}} - 1$ surviving colors
by $O(t_{\mathrm{rec}} \sum_{D \in \mathcal{B}} D^2 + T \sum_{D \in \mathcal{B}} 1 / D)\,\bar n_S
= O(T)\,\bar n_S$, regardless of which subset of marks a group's prefix
retrospectively selects.

For marked old sites with fewer than $8$ surviving colors, apply
Lemma~\ref{lem:adv-comp-info}(2) (\eqref{eq:adv-comp-info-word}) to singletons
$r = 1$ on $S$ (no candidate links, so $H_{\mathrm{cand}} = 1$) across all
terminal epoch-word draws $t$, with $h_0 := \ln(M_{\mathrm{st}} / \bar n_S) \le
6(w + \ell) \ln 2 = O(w)$ by~\eqref{eq:tt-pop-hyp}, entropy parameter $R' - 1$
from part~(1) ($\eta = \frac{1}{2}(R' - 1) \ln 2$), $D_{\mathrm{act}} = X^{O(1)}$,
and $\mathcal{F}_{t-1}$-measurable target set $A_t(\{v\}) = A_t(v)$ of size
$\mathrm{e}^{o(W)}$. The expected number of marked own slots of vertices in $S$
is at most
\[
  \frac{2 \bar n_S}{(R' - 1) \ln 2}\Bigl(
    20 + O(w) + X^{O(1)} \mathrm{e}^{o(W)} 2^{-(R' - 1)/2}
  \Bigr)
  = O\!\left(\frac{w}{R'}\right)\bar n_S
  = O(T)\,\bar n_S,
\]
since $w = 2 T W$ and $R' = \lceil C_{\mathrm{e}} W \rceil$. Multiplying by $7$
gives~\eqref{eq:tt-ent-total}.
\end{proof}

\begin{remark}[Single-band, sparse-transfer, and static pooled-band variants]\label{rem:tt-pooled-bands}
Three special cases motivate the adaptive terminal shares below:
\begin{enumerate}
  \item[(a)] \emph{Single band:} for one range $[D, D^2)$ with $D \le J^A$ and
    $s_0 = \Pow(J^{10 A + 100})$, taking $\mathcal{B} = \{D\}$ and
    $h = m^3 D^2$ in Lemma~\ref{lem:tight-shared-entropy} gives
    $O(T)\,\bar n_S$ suppressed incidences, closing that band on $O(a q)$ colors
    with price $L = \lceil C_L a T \rceil$.
  \item[(b)] \emph{Sparse single-epoch transfers:} for a single-epoch stream
    ($s_0 = 1$, $B = B_f$, $D = J^{O(1)}$, $p_* \ge a q / D$, eligibility fields
    via Lemma~\ref{lem:adv-field-pool}), Lemma~\ref{lem:tight-ordered-codes}(3)
    and Theorem~\ref{thm:tight-anchor-prom}(2) close small sets (as verified
    uniformly in Proposition~\ref{prop:tight-growing-term}), while
    Corollary~\ref{rem:tt-replay-specs}(b) handles large sets.
  \item[(c)] \emph{Static pooled bands:} for $r \le J^A$ and
    $s_0 = \Pow(J^{10 A + 100})$, partitioning $[1, r]$ into
    $[2, 4)$, $[4, 16)$, $[16, 256)$, $\ldots$ (placing weight~$1$ in $[2, 4)$) gives
    $K_0 = |\mathcal{B}| = O_A(\log(2 + Y))$ bands. Setting
    $V := \Pow(\sqrt{K_0})$, $T' := T V$, $P := \lceil C_P a q V \rceil$,
    $L := \lceil C_L a T' \rceil$,
    $f_D := (K_0^{-1} + D^{-1/2}) / (1 + \sum_{D' \in \mathcal{B}} (D')^{-1/2})$,
    and $\rho_D := c_\rho / \sqrt{D}$ gives $p_D = c_1 f_D \rho_D P$, donor sum
    at most $q_{\mathrm{don}} / (16 r)$ for $q_{\mathrm{don}} \ge C_h T' - r$,
    suppression $O(T)\,\bar n_S$ via Lemma~\ref{lem:tight-shared-entropy}, and
    replay via Corollary~\ref{rem:tt-replay-specs}(c) (since
    $\sum_D 1 / (D f_D \rho_D) = O(V^2)$), using
    $O_A(a q \sqrt{\log(2 + Y)})$ colors. For $r = X^\nu$, a static partition
    needs $K_0 = O(Y)$ and $V = O(\sqrt{Y})$, which
    Subsection~\ref{subsec:tt-term-shares} removes.
\end{enumerate}
\end{remark}

\subsection{Growing terminal weights and shortened parent headers}\label{subsec:tt-growing-term}

We now raise the weighted step-length ceiling to $G = g r = O(X^\nu)$ (integer
$r \ge 1$) for $2 \le a \le X^{\delta_1}$, keeping $V = 1$ ($T' = T$).
Retaining~\eqref{eq:tt-base-params} and~\eqref{eq:tt-exponents}, fix
\begin{equation}\label{eq:tt-gt-params}
\begin{gathered}
  B_f := 2^{\lfloor 0.00005 \log_2 X \rfloor}, \qquad
  2 \le B_p \le X^{0.00013} \text{ dyadic}, \qquad
  B_{\mathrm{par}} := B_p B_f, \\
  H_0 := 2^{\lfloor 0.00001 \log_2 X \rfloor}, \qquad
  s_0 := \Pow(X^{0.000006}), \qquad
  U' := \frac{q}{s_0}, \qquad
  W' := g U', \\
  R_{\mathrm{e}} := \bigl\lceil q X^{-0.000003} \bigr\rceil, \qquad
  R_{\mathrm{pos}} := \lceil C_R q \rceil, \qquad
  R' := \lceil C_{\mathrm{e}} W \rceil, \qquad
  L := \lceil C_L a T \rceil.
\end{gathered}
\end{equation}
Here $H_0$ is the ordered-alphabet size $H_{\mathrm{ord}}$ of
Lemma~\ref{lem:tight-ordered-codes}, a terminal (child) position spans $B_f$
cells, and a parent position spans $B_p$ consecutive children
($B_{\mathrm{par}}$ cells). Set $B := B_{\mathrm{par}}$ ($s_0 = 1$, $U' = q$,
$W' = W$) for a parent stream and $B := B_f$ for a terminal stream; then
$X^{0.00005 - o(1)} \le B \le X^{0.00018}$ and, as powers of two,
$B_f \mid B_{\mathrm{par}} \mid (T / \beta) \mid T \mid U' \mid q$.

\paragraph{Two-level interface and weighted degrees.}
Every routed copy $x \to y$ ($r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}}$) has
pre-insertion gap $\lambda \ge g$, truncated weight
$j = \min\{r, \lfloor \lambda / g \rfloor\} \in \{1, \ldots, r\}$, and weighted
length $g j$. Assume Theorem~\ref{thm:tight-full-width}'s weighted degree
hypothesis: the truncated class ($j = r$) has incident log degree $O(G)$ (at
most $2^G$ on the routed subsequence; below truncation, $\lambda < (j + 1) g$
gives last-state incident count at most $64 a (4X + 1) 2^{(j+1)g}$ by
Lemma~\ref{lem:adv-clock}(5a)). Thus a degree ceiling $\Delta$ with
$r = \max\{1, \lceil \log_2(\max\{2, \Delta\}) / g \rceil\}$ and
$G = g r = O(X^\nu)$ truncates larger gaps to weight $r$ (charging $g r$
boundaries, with log degree paid by $\log_2 \Delta$), whereas all gaps
$g \le \lambda \le D$ with $G = \Theta(D + J) = O(X^\nu)$ avoid truncation and
satisfy the bound automatically. By Lemma~\ref{lem:adv-clock}(4c) and~(6),
permanent undirected physical links of allowance a large fixed multiple of $g j$
(plus virtual election links of length $g$ and allowance $O(J)$) cost
$o(F_{\mathrm{vol}})$ in rank volume and keep every growing closed weighted
$z$-ball of log size $O(z + J)$, keeping other rank demands separate.

Preliminary routing confines incoming copies to one base $W$-epoch and one
$B_{\mathrm{par}}$-cell parent position (of the chosen parity), with equal
parent epoch headers ($O(R_{\mathrm{e}})$ bits, or up to $O(q)$) and equal
parent position labels ($O(q)$-bit parent position integer and
$R_{\mathrm{pos}}$-bit fresh word). Before entering a Mode~I stage of width
$w = 2 T W$, if $x$ and $y$ lie in different stages ($x$ in the preceding
stage's trailing $\ell$-strip), color the copy from the lower stage's private
$16 a$-color inter-stage crossing palette with mandatory departure upon
exhaustion (Lemma~\ref{lem:adv-departure}(4)), costing
$16 a \lceil 4 X / w \rceil = O(a q / T) = o(a q)$ colors overall. Every
remaining copy shares a $W$-epoch and has $\lambda \ge g > \ell$, so its
endpoints cannot both lie in $[s_{\mathrm{st}}, s_{\mathrm{st}} + \ell)$ and
hence share one nominal stage of width $w$. Inside a parent position, route
copies across $O(1)$ epoch/position-parity streams to: (i)~the \emph{parent
crossing stream} (distinct children); (ii)~the \emph{parent unequal-label
stream} (same child, unequal immutable child labels); and (iii)~the
\emph{terminal stream} (same child, equal child labels). Since $B_f \mid U'$,
endpoints in distinct short epochs lie in distinct children and require no new
cross-epoch palette.

\paragraph{Appointment order and cut placement.}
At every common threshold, execute updates in strict prerequisite order: earlier
pressure, vote, and holder-link requests settle before registering pre-word
inputs, and no later transfer adds ownership at a previous slot. The parent
emits its $O(R_{\mathrm{e}})$-bit epoch field at whole-epoch entry (before first
use) and its $O(q)$-bit position integer and $R_{\mathrm{pos}}$-bit word at each
parent position (for the level above). On the terminal clock, after settling
stage admission and preceding votes at entry to an active short epoch (or on
admission if later), record entering roles and histories, earlier reference
records, immutable epoch fields (e.g.\ stage eligibility and issue-history
tables), and query lists; fix the terminal epoch integer and reweighting rows
before exposing the $R'$-bit epoch word; then embed that short-epoch field into
each terminal position label of that short epoch, drawing each position's own
integer and $R_{\mathrm{pos}}$-bit word after recording its pre-word position
input (including when one cleanup crosses several positions). Label appointments
run on either side of a possible comparison even if a later proposal is
diverted, and neither level uses skipped appointment answers. Both levels place
physical earlier-peer cuts every $T$ cells inside inactive positions and true
first-crosser election cuts inside inactive epochs ($W' \gg G + g T$,
$B_f g \to \infty$), shifting by bounded offsets onto distinct integer residues
to avoid each other and concurrent systems.

\begin{proposition}[Growing-weight parent closure and modular terminal closure]\label{prop:tight-growing-term}
In the two-level setting~\eqref{eq:tt-base-params}--\eqref{eq:tt-short-clock}
and~\eqref{eq:tt-gt-params} with $G = g r = O(X^\nu)$ (integer $r \ge 1$) and
$2 \le a \le X^{\delta_1}$, for sufficiently large $X$:
\begin{enumerate}
  \item \emph{(Parent level at $G = O(X^\nu)$ and shortened epoch word
    $R_{\mathrm{e}}$.)} For any fixed $C_{\mathrm{lbl}} \ge 1$, choose $C_L$
    sufficiently large after the universal link, calendar, queue, proxy, anchor,
    and replay constants, and $C_{P, \mathrm{par}}$ sufficiently large after
    $C_L, C_{\mathrm{lbl}}$, and the fixed piece spacing $d_0$. Equip the parent
    crossing and unequal-label streams with palettes
    $P_{\mathrm{par}} := \lceil C_{P, \mathrm{par}} a q \rceil$ (subtracting the
    $O((1 + X / w) L) = O(C_L a q)$ prior missed Hall designations directly),
    fixed-residue fine-piece domains, individual-index calendar masks, fair
    epoch permissions, the ordered-alphabet code of
    Lemma~\ref{lem:tight-ordered-codes}(1) on alphabet $H_0$ for child labels in
    $\{0, 1\}^{\lceil C_{\mathrm{lbl}} a q J \rceil}$, the compatible-history
    thresholds~\eqref{eq:tt-par-coh} below, and fresh $R_{\mathrm{e}}$-bit
    parent epoch words ($R_{\mathrm{e}} = \lceil q X^{-0.000003} \rceil$). Then:
    \begin{enumerate}
      \item[(a)] every parent proposal retains a surviving menu of size at least
        $p_* \ge a q$ with per-$(\text{issuer}, \text{color}, \text{epoch})$
        gap-weighted conditional issuing probability sum at most $1 / 64$, every
        physical path makes at most $B_p H_0$ transfers inside one parent
        position, and the parent's physical whole-epoch diameter is
        $D_\mu = O(q H_0 G / B_f) \le q X^{-0.00004 + \nu + o(1)}$;
      \item[(b)] the parent's combined epoch integer (compatible-matching plus
        short-path personal-replay) fits deterministically in
        $o(R_{\mathrm{e}})$ bits (so the parent epoch header fits in
        $O(R_{\mathrm{e}}) = o(a q / J^3)$ bits), and the parent position
        integer and word fit in $O(q)$ bits; and
      \item[(c)] both parent streams (across all $O(1)$ parities, using
        $O(a q)$ real colors total) satisfy clipping, weighted true queues,
        small-set closure ($\bar n_S < M_{\mathrm{st}}\,2^{-6(w + \ell)}$, hence
        $O(M_{\mathrm{st}}\,2^{-4(w + \ell)})$ bad vertices per stage outside
        probability $O(2^{-2(w + \ell)})$), and large-set closure
        $\excop_{\mathrm{true}}(S) \le L |S|$ on all remaining good sets, apart
        from $o(1)$ failure probability and $o(n)$ auxiliary rank-volume cost
        (plus $O(1 / C_{\mathrm{cut}}) F_{\mathrm{vol}}$ from permanent rank
        cuts).
    \end{enumerate}

  \item \emph{(Modular terminal-level closure criterion.)} Consider one terminal
    stream with $B = B_f$, $2 T s_0$ short epochs of width $W' = g U'$, $T$
    cooldown groups of $s_0$ active epochs, physical cuts every $T$ cells,
    $P = \lceil C_P a q \rceil$, $L = \lceil C_L a T \rceil$, independent
    $R_{\mathrm{pos}}$-bit position words, common $R'$-bit short-epoch words
    (Lemma~\ref{lem:tight-shared-entropy}), and all immutable terminal fields
    per short epoch and position fitting in
    $\lceil C_{\mathrm{lbl}} a q J \rceil$ bits. Suppose it carries a
    power-of-two scale family $\mathcal{B} \subseteq [1, r]$ of size $O(J)$ with
    $\sum_{D \in \mathcal{B}} 1 / D \le 4$, rates $\rho_D \le 1 / (4 \sqrt{D})$,
    and shares $\alpha_D \in (0, 1]$ with
    $\alpha_{\min} := \min_{D \in \mathcal{B}} \alpha_D \ge
    X^{-3\nu / 4 - o(1)}$ and $\sum_{D \in \mathcal{B}} 1 / (D \alpha_D) = O(1)$,
    such that (after absorbing prior designation misses into a fixed
    $O(a q)$-bit stage eligibility field via Lemma~\ref{lem:adv-field-pool}):
    \begin{enumerate}
      \item[(T1)] conditions~\textup{(E1)--(E2)} and the scale-persistence and
        clipped-radius properties of~\textup{(E3)} in
        Lemma~\ref{lem:tight-shared-entropy} hold, overlaid with fixed-residue
        domains modulo the fixed dyadic spacing $d_0$ and static
        overlapping-window calendar masks (Theorem~\ref{thm:adv-ovl-cuts},
        $s_{\mathrm{sam}} = \Theta(B_f^2)$ rounded to a multiple of $2 J^4$) on
        $[P]$;
      \item[(T2)] every terminal proposal of scale $D$ retains a surviving menu
        of size at least $p_D := c_1 \alpha_D P$ (fixed $c_1 > 0$), drawn
        uniformly and independently of the biased epoch-word draws (so
        conditional point probabilities are at most $1 / p_D$, with
        $p_* := \min_{D \in \mathcal{B}} p_D \ge c_1 a q X^{-3\nu / 4 - o(1)}$),
        every $(\text{issuer}, \text{color}, \text{short epoch})$ has
        gap-weighted conditional issuing probability sum at most $1 / 64$, each
        site makes at most $C_0 a U' / D$ personal issues of scale $D$ per
        active short epoch, and all options/menus and scale labels are recorded
        before each answer; and
      \item[(T3)] every extracted donor trajectory targeting
        $q_{\mathrm{don}} \ge C_h T - r$ weight units strictly after its
        registration draw (Lemma~\ref{lem:adv-queues}(6), case~(c)) obeys
        $\sum j_e p_{e, c} / r \le q_{\mathrm{don}} / (16 r)$ on every history
        (fixed $C_h \ge 1$).
    \end{enumerate}
    Then, under the joint finite-tree fixed point of
    Lemma~\ref{lem:tight-simul-reweight}(2) combining the biased epoch-word laws
    of Lemma~\ref{lem:tight-shared-entropy} with the anchor-promotion signals of
    Theorem~\ref{thm:tight-anchor-prom}---choosing $C_{\mathrm{e}}$ after the
    ball and query constants, $C_L$ large after the anchor, queue, proxy, and
    replay constants, $C_P$ large after $C_L$ to sustain~\textup{(T2)--(T3)},
    and $C_{\mathrm{lbl}}$ and $C_{P, \mathrm{par}}$ last---the terminal stream
    satisfies the same clipping, small-set, large-set closure, failure, and
    rank-volume bounds as in~\textup{(1c)}, weighted true queues with log
    visible list size and rank lag $O(H)$ and $B_* \le X^{0.0003 + o(1)}$
    invisible incidences, and uses $O(a q)$ real colors (including the
    eligibility-field pool).
\end{enumerate}
\end{proposition}

\begin{proof}
We verify the calendar, common-class, queue, clipping, epoch-comparison,
small-set, and replay bounds uniformly for both levels (summarizing the
governing base-$X$ exponents in the table below). Note
$G = O(X^\nu) \le 2 X^{0.000001}$, $2 \le a \le X^{\delta_1} \le X^{0.00002}$,
and $B_f \le B \le X^{0.00018}$, placing the parent streams directly in
Regime~(F) of Theorem~\ref{thm:tight-full-width}.

\paragraph{Parent menus and ordered-alphabet code.}
For~(1), run both parent streams as in Lemma~\ref{lem:tight-ordered-codes}(1) on
alphabet $H_0$. Its code-existence union bound and complementary-pair
construction are independent of $G$, and $a$ cancels between
$(\frac{1}{2} \log_2 H_0 - 1) l_{\mathrm{pair}} = \Omega(C_{P, \mathrm{par}} a q J)$
and $2 \lceil C_{\mathrm{lbl}} a q J \rceil$. Thus large $C_{P, \mathrm{par}}$
(after $C_L, C_{\mathrm{lbl}}, d_0$) yields a fixed coding table per raw
unequal-label domain (before vertex-specific removals) retaining $p_* \ge a q$
after subtracting the $O((1 + X / w) L) = O(C_L a q)$ prior missed designations
and local cut/bar/departure losses. Because every issue charges its $j$ boundary
units in $E_{\mathrm{phys}}$ regardless of parent stream, each
$(\text{issuer}, \text{color}, \text{epoch})$ has gap-weighted conditional
issuing probability sum at most $1 / 64$. By strict increase of symbols inside a
child, every physical path makes at most $B_p H_0$ transfers per parent position
(at most $B_p$ in the crossing stream), giving whole-epoch physical diameter
\begin{equation}\label{eq:tt-Dmu}
  D_\mu
  \le 2\,\frac{q}{B_{\mathrm{par}}}\,B_p H_0 G
  = \frac{2 q H_0 G}{B_f}
  \le q X^{-0.00004 + \nu + o(1)},
\end{equation}
with every actual epoch-input change bearing that short address at its election.
This gives~(1a); moreover, Theorem~\ref{thm:tight-full-width}(1)--(4) (which do
not depend on the parent epoch-word length) hold verbatim for both parent
streams.

\paragraph{Common-class tests, clipping, and weighted queues.}
Verify these bounds jointly for the terminal stream ($B = B_f$,
$s_0 = \Pow(X^{0.000006})$, $U' = q / s_0$, $W' = g U'$,
$p_* \ge c_1 a q X^{-3\nu / 4 - o(1)}$) and parent stream ($B = B_{\mathrm{par}}$,
$s_0 = 1$, $U' = q$, $W' = W$, $p_* \ge a q$). Put $Q := T / (B \beta)$ visits
per fine piece (fixed dyadic spacing $d_0$ as in
Theorem~\ref{thm:tight-full-width}); then
$Q \ge X^{0.012 - 0.00018 - 0.000012 - o(1)} = X^{0.011808 - o(1)}$,
$B g Q = H / \beta$, and
$U' / (2 B Q) \ge X^{0.499994 - 0.012 + 0.000012 - o(1)} \gg 1$.
Since $U' / (2 B Q) \gg d_0$ (with exact power-of-two divisibility), across any
$l_{\mathrm{pc}}$ consecutive fine pieces a color changes epochs and visits
pieces $O(1 + l_{\mathrm{pc}} / d_0)$ times, so directed synchronizing links
keep allowance and log degree $O((H / \beta)(1 + l_{\mathrm{pc}} / d_0) + J)$,
and the canonical-window overlap remains $\mu_{\mathrm{ovl}} = O(\beta^{1/4})$
by~\eqref{eq:te-fw-mu} (fixed $d_0$ independent of $X$). Current roles and
ordinals are registered before each position word; counting nonroot issues keeps
projected physical excess at most $64 a B$ per actor ($128 a B$ colors per actor
pair), with physical paths of length at most $B g$.

Since there are at most $T$ genuine virtual election changes (via two-sided
cooldown over $s_0$-epoch groups at the terminal), every unclipped (or $q$-th
clipping-move) weighted path has cost at most
\begin{equation}\label{eq:tt-Dstar}
  D_* := \lceil C(G q + g T + G + J) \rceil \le q X^{\nu + o(1)}.
\end{equation}
For the two-anchor ordinary and extended position-word comparisons at
$R_{\mathrm{pos}} = \lceil C_R q \rceil$, the uncovered-slot threshold is
$k := \lceil C'(1 + (D_* + J) / R_{\mathrm{pos}}) \rceil \le X^{\nu + o(1)}$,
and extended proxy references per slot cost $O(J^2 H + J) = X^{0.012 + o(1)} =
o(q)$ in log size for any fixed $C_{\mathrm{list}}$. At
$s_{\mathrm{sam}} = \Theta(B^2)$ (rounded to a multiple of $2 J^4$, valid since
$B^2 \ge B_f^2 = X^{0.0001 - o(1)} \gg J^4$), the uncovered-color allowance is
$f_0 = 1 + 128 a B k^2$; setting $F_* := \lceil B^{3/2} \rceil$ and using
$\delta_1 < 2.48 \times 10^{-5} = 0.000025 - 2\nu$ yields
\begin{equation}\label{eq:tt-uncov}
  \frac{J^2 f_0}{F_*}
  = O\!\left(\frac{J^2(1 + a B k^2)}{B^{3/2}}\right)
  \le X^{\delta_1 + 2\nu - 0.000025 + o(1)} = o(1),
  \qquad
  \frac{J^2 F_*}{B^2}
  \le X^{-0.000025 + o(1)} = o(1),
\end{equation}
verifying~\eqref{eq:adv-ovl-colloss} (independently of scale-specific pruning,
as the calendar tests all $s_{\mathrm{sam}}$-sets of $[P]$). By
Theorem~\ref{thm:adv-ovl-cuts}(c) and Lemma~\ref{lem:tight-virtual-proxy}(2),
the ordinary and extended common-class log bounds are at most
$O(J^2 \beta^{1/4}(B G + B^2 J + H / \beta)) = o(H)$ (since
$\beta^{1/4} \le X^{0.000003 + o(1)}$, $B G \le X^{0.00018 + \nu + o(1)}$,
$B^2 \le X^{0.00036}$, and $H / \beta = X^{0.011988 + o(1)}$, giving exponent
$\le 0.011991 + o(1) < 0.012$). Initial proxy selection costs $O(H)$ once
($B G = o(H)$), the provisional list cap never triggers, and every disclosed
proxy candidate list has log size $O(H)$
(Theorem~\ref{thm:tight-full-width}(3), Lemma~\ref{lem:tight-virtual-proxy}(1)--(2)).

For terminal clipping (at $h_c = q$ physical moves, marking a member bad at
$\lceil L / 100 \rceil$ clipped colors without altering earlier memberships or
grants), Lemma~\ref{lem:adv-ordered-clipping}'s inequalities hold:
\begin{equation}\label{eq:tt-clip}
\begin{gathered}
  T s_0 X^{1/4} = X^{0.262006 + o(1)} = o(q),
  \qquad
  \frac{L q J}{w} = \Omega(C_L a), \\
  \frac{a U' B_f}{X^{1/4} p_*}
  \le \frac{X^{-0.000006 + 0.00005 + 3\nu / 4 + o(1)}}{c_1 X^{1/4}}
  \le X^{-0.24},
\end{gathered}
\end{equation}
with $a$ canceling against $p_* \ge c_1 a q X^{-3\nu / 4 - o(1)}$. Because the
starting label is fixed on each short-epoch physical component and deterministic
vetoes only shrink menus, large $C_L$ makes the per-ordinal clipping-bad
probability at most $2^{-10(w + \ell)}$.

For terminal weighted true queues, apply Lemma~\ref{lem:adv-queues}(6)
(case~(c)) with $b_{\mathrm{om}} := B_f^6$ ($B_f^6 J = X^{0.0003 + o(1)} = o(H)$),
$h_0 := \lceil C_h T \rceil$, $B_q := 64 h_0$, $A_q := \lceil C_A G \rceil$, and
$D_q := \lceil C_D r H \rceil$. Here $r = G / g = O(X^\nu) = o(T / J)$ (so
$h_0 \ge C_h r J$ and $T / r \gg J$), $u_{\mathrm{virt}} \le T$
($u_{\mathrm{virt}} g \le H$), and a registration of size in $[z, 2z)$ has
ordinal log cost $O(g(z + r) + g T + H) = O(g(z + T))$ (any extra $O(J)$ scale
bits are negligible). A prescribed service contribution $t_c$ targets
$q_{\mathrm{don}} := t_c + h_0 - r \ge C_h T - r$ strictly after its
registration draw, and~(T3) supplies the normalized predictable sum bound
$q_{\mathrm{don}} / (16 r)$ on whole-draw extracted trajectories
(Lemma~\ref{lem:adv-queues}(2)). Thus paid-list overflow has probability at most
$2^{-\Omega(X)}$, paid-list log sizes and true visible rank lag are $O(H)$, and
Lemma~\ref{lem:adv-queues}(1) bounds invisible unclipped incidences per good
member at any cut by
\begin{equation}\label{eq:tt-Bstar}
  B_* = O\bigl(G J + G + (B^6 + 1) J^2\bigr)
  \le \begin{cases}
    X^{0.00108 + o(1)} & \text{(parent, $B = B_{\mathrm{par}}$)}, \\
    X^{0.0003 + o(1)} & \text{(terminal, $B = B_f$)}.
  \end{cases}
\end{equation}
True-to-physical pressure comparisons and earlier-peer counts follow as in
Theorem~\ref{thm:tight-full-width}(2): since $T \mid U'$ and physical cuts fall
every $T$ cells, there are $L_0 = O(L)$ inherited epoch-input colors per short
epoch and $K_{\mathrm{inh}} = O(L + a T) = O(C_L a T)$ inherited position-input
colors per $H$-rank interval.

\paragraph{Part~(1b): parent epoch comparison at length $R_{\mathrm{e}}$.}
On each parent stream ($B = B_{\mathrm{par}}$, $u = T$ active $W$-epochs,
$D_\mu \le q X^{-0.00004 + \nu + o(1)}$ by~\eqref{eq:tt-Dmu}), replace the
polylogarithmic thresholds~\eqref{eq:te-oc-coh} of
Lemmas~\ref{lem:tight-coherent-slots} and~\ref{lem:tight-short-addr} by
\begin{equation}\label{eq:tt-par-coh}
  b_{\mathrm{coh}} := \Pow(X^{0.00001}), \qquad
  F_0 := \Pow(X^{0.000004}), \qquad
  l_0 := \Pow(X^{0.000023}), \qquad
  t_{\mathrm{rec}} := \lceil 32 J \rceil,
\end{equation}
with static independent fair epoch permissions (rate $1 / 2$, forbidding
$t_{\mathrm{rec}} \times t_{\mathrm{rec}}$ rectangles since
$P_{\mathrm{par}} \le 2^J$ and $u = T \le 2^{0.013 J}$) and a second calendar
mask table (Theorem~\ref{thm:adv-ovl-cuts},
$s_{\mathrm{cal}} \in [b_{\mathrm{coh}} / 2, b_{\mathrm{coh}}]$ rounded to a
multiple of $2 J^4$). Since $k \le X^{\nu + o(1)}$ is no longer
$\operatorname{poly}(J)$, we check Lemmas~\ref{lem:tight-coherent-slots}(1)
and~\ref{lem:tight-short-addr} directly:
\begin{itemize}
  \item \emph{Compatible common-class bound:} extracting a maximal
    $(2 t_{\mathrm{rec}} + 3) D_\mu$-separated $S' \subseteq S$ costs
    $O((t_{\mathrm{rec}} + 1) D_\mu + J)$ in log size. As in
    Lemma~\ref{lem:tight-coherent-slots}(1), compatibility and
    rectangle-freeness let each position-slot pair witness first meetings of
    distinct $v, w \in S'$ in fewer than $t_{\mathrm{rec}}$ colors of
    $G_{\mathrm{all}}$, giving $f_{\mathrm{coh}} := 1 + t_{\mathrm{rec}} k^2
    \le X^{2\nu + o(1)}$. Then
    $J^2 f_{\mathrm{coh}} / F_0 \le X^{2\nu - 0.000004 + o(1)} = o(1)$ and
    $J^2 F_0 / s_{\mathrm{cal}} \le X^{0.000004 - 0.00001 + o(1)} = o(1)$,
    verifying~\eqref{eq:adv-ovl-colloss}. Theorem~\ref{thm:adv-ovl-cuts}(c)
    ($\mu_{\mathrm{ovl}} = O(\beta^{1/4})$) bounds every compatible common class
    by $M_{\mathrm{coh}}$ with
    \[
      \log_2(2 + M_{\mathrm{coh}})
      = O\!\bigl(t_{\mathrm{rec}} D_\mu + J
          + J^2 \beta^{1/4}(B G + b_{\mathrm{coh}} J + H / \beta)\bigr)
      = o(R_{\mathrm{e}}),
    \]
    as $t_{\mathrm{rec}} D_\mu \le q X^{-0.00004 + \nu + o(1)}$ and the second
    term is $\le X^{0.011991 + o(1)}$, while $R_{\mathrm{e}} = X^{0.499997 - o(1)}$.
  \item \emph{Compatible-matching test and single-color address:} run the
    Regime~(II) compatible-matching rule of Lemmas~\ref{lem:tight-sync-actors}
    and~\ref{lem:tight-short-addr} on consecutive $l_0$-epoch intervals with
    fresh $R_{\mathrm{e}}$-bit epoch words and
    $k_{\mathrm{coh}} := \lceil C'_8(1 + b_{\mathrm{coh}}
    + (D_* + J) / R_{\mathrm{e}}) \rceil$ (large fixed $C'_8$).
    By~\eqref{eq:tt-Dstar}, $(D_* + J) / R_{\mathrm{e}} \le
    X^{0.000003 + \nu + o(1)} = o(b_{\mathrm{coh}})$, so
    $k_{\mathrm{coh}} = \Theta(b_{\mathrm{coh}})$. Also
    $b_{\mathrm{coh}} J = o(R_{\mathrm{e}})$, and with
    $r_* := \lceil T^{0.3} \rceil$ the rosters $\mathcal{A}(v)$ (including
    mutual-visibility and proxy-graph walks) satisfy
    $\log_2(2 + |\mathcal{A}(v)|) = O(r_* H + J) = X^{0.0156 + o(1)} =
    o(R_{\mathrm{e}})$. With $m_0 := \lceil X^2 \rceil$ extracted critical names
    and $N_* := M_{\mathrm{coh}}(2 m_0 k_{\mathrm{coh}} P_{\mathrm{par}} +
    1)^{b_{\mathrm{coh}} + 1}$, we have
    $\log_2 N_* = \log_2 M_{\mathrm{coh}} + O(b_{\mathrm{coh}} J) = o(R_{\mathrm{e}})$;
    for large $C'_8$, the gain
    $\frac{1}{2} m_0 (k_{\mathrm{coh}} - b_{\mathrm{coh}})(R_{\mathrm{e}} - o(R_{\mathrm{e}}))$
    dominates $X + O(J + m_0(D_* + J) + m_0(k_{\mathrm{coh}} - b_{\mathrm{coh}})(J + o(R_{\mathrm{e}})))$,
    giving anchor-count failure $\le 2^{-\Omega(X)}$. Even for one shared color,
    the address radius from a charged actor to the earlier anchor is
    \[
      O\!\left(\left(1 + l_0 + \frac{D_*}{W}\right) D_\mu\right)
      \le q X^{0.000023 - 0.00004 + \nu + o(1)}
      = q X^{-0.000017 + \nu + o(1)} = o(R_{\mathrm{e}}),
    \]
    with all witnessing paths and votes preceding the comparisons. The
    personal-replay short-path integer uses
    $O(J D_1 G + J) = X^{0.009 + \nu + o(1)} = o(R_{\mathrm{e}})$ bits, so the
    combined greedy epoch integer fits in $o(R_{\mathrm{e}})$ bits and the
    parent epoch header in $O(R_{\mathrm{e}})$ bits; the near-actor position
    integer fits in $O(\zeta q + r_* H + J) = O(q)$ bits. The matching cover on
    compatible surviving records (retaining the deletion epoch,
    Lemma~\ref{lem:tight-coherent-slots}(2)) suppresses at most
    $O((1 + t_{\mathrm{rec}})(1 + k_{\mathrm{coh}})(1 + T / l_0))
    = T \cdot X^{0.00001 - 0.000023 + o(1)} = o(T)$
    unclipped incidences per good member, proving~(1b).
\end{itemize}

\paragraph{Terminal epoch comparison.}
On the terminal stream, (T1) and $\log_2(2 + |\mathcal{A}(v)|) = O(r_* H + J) =
o(W)$ verify~(E1)--(E3) of Lemma~\ref{lem:tight-shared-entropy} (and
$t_{\mathrm{rec}} W' + r_* H + J D_1 G + J = o(W)$, so the terminal epoch
integer fits in $o(W)$ bits). Let $S = \bigsqcup_\gamma S_\gamma$ be the union
of disjoint small violating groups ($|S_\gamma| \le \lceil X^3 \rceil$,
$\excop_{\mathrm{true}}(S_\gamma) > (L / 10) |S_\gamma|$, selected on actual
online answers after clipping updates and frozen at each group's selection
prefix), with $n_S := |S|$ and $\bar n_S := \Exp[n_S]$. Under the joint
fixed-point policy of Lemma~\ref{lem:tight-simul-reweight}(2), every terminal
epoch-word draw has conditional point probabilities at most $2^{1 - R'}$
(keeping position words and uniform color draws unchanged), and
under~\eqref{eq:tt-pop-hyp} the expected total incidences $R_{\mathrm{mk}}$
discarded by marks across $S$ in Lemma~\ref{lem:tight-shared-entropy}(2) is
$O(T)\,\bar n_S$ (since $t_{\mathrm{rec}} \sum_D D^2 \le X^{2\nu + o(1)} = o(T)$,
$\sum_D 1 / D \le 4$, and $h = m^3 D^3 \le X^{3\nu + o(1)} = o(T)$, with each
band $D$ partitioned individually and the same fixed $C_{\mathrm{e}}$).

\paragraph{Small-set closure (both levels).}
On either level, follow Lemma~\ref{lem:tight-ordered-codes}(3) at
$r_* := \lceil T^{0.3} \rceil = X^{0.0036 + o(1)}$: in each $S_\gamma$, discard
clipped incidences ($\le \lceil L / 100 \rceil |S_\gamma|$) and repeated-epoch
incidences ($o(T) |S_\gamma|$ pointwise at the parent; $R_{\mathrm{mk}}$ total
at the terminal), and pick $m_1$ chosen contacts on surviving incidences (at
most one per draw per group, degree $\le 2$ per member and color), so
$m_1 \ge (\frac{9}{100} L - 1) n_S - R_{\mathrm{mk}}$ (with
$R_{\mathrm{mk}} = o(T) n_S$ at the parent). Build $\mathcal{G}_{\mathrm{disc}}$
and $\mathcal{F}_{\mathrm{ret}} \subseteq \mathcal{G}_{\mathrm{disc}}$ via
Theorem~\ref{thm:tight-anchor-prom}(2) (using the pooled proxy graph across all
scales at the terminal, optional late-first-record rule, $\delta_0 = 1/10$, and
$\Lambda = C_3(1 + H / \ln M) = \Theta(C_3 T)$ for $M = X^{0.0001}$). At the
terminal, the same greedy near-actor position integer (from the pooled proxy
graph and mutual-visibility rosters) fits in $O(\zeta q + r_* H + J) = O(q)$
bits.

Suppose for contradiction that
$\bar n_S \ge M_{\mathrm{st}}\,2^{-6(w + \ell)} > 0$. Split the $m_1$ contacts:
\begin{enumerate}
  \item \emph{Exceptions and update-coinciding contacts:} since
    $J(B^2 + B_*) = o(T)$, at most $\frac{1}{10} m_1 + O(C_3 T) n_S + n_S$
    contacts fail pre-hit containment in $\mathcal{F}_{\mathrm{ret}}$ or
    coincide with a joining update of $\mathcal{F}_{\mathrm{ret}}$.
  \item \emph{Large pre-hit components ($|C(t)| \ge 2 r_*$):} with fresh
    $R_{\mathrm{pos}} = \lceil C_R q \rceil$-bit position words and
    single-position excess $64 a B$ per actor,
    Lemma~\ref{lem:adv-comp-info}(2) (\eqref{eq:adv-comp-info-word}) bounds the
    expected projected cost per expected member by
    \[
      O\!\left(a B\,\frac{D_* + J + (w + \ell) / r_*}{R_{\mathrm{pos}}}\right)
      \le X^{\delta_1 + 0.00018 + 0.0084 + o(1)}
      = X^{0.00858 + \delta_1 + o(1)} = o(T).
    \]
  \item \emph{Small pre-hit components ($|C(t)| < 2 r_*$):} contacts with both
    ends near vanish by the greedy near-actor position integer. When at least
    one end is non-near, after first $K_{\mathrm{vis}}$-adjacency (before which
    invisibility costs $\le 4 B_* + 1$ per pair), two later epoch-input headers
    cannot agree after suppression (by~(1b) at the parent and
    Lemma~\ref{lem:tight-shared-entropy}(2c) at the terminal). A pending earlier
    epoch lies within $O(W' + D_*)$ of the member at adjacency (uniformly across
    bands by~\eqref{eq:tt-Dstar}), giving $O(1 + D_* / W') \le
    X^{\nu + 0.000006 + o(1)}$ candidate epochs; partitioning the member's rank
    range into strips of width $\lfloor \zeta R_{\mathrm{pos}} / 8 \rfloor =
    \Theta(q)$ gives $O(1 + (D_* + W') / q) \le X^{\nu + o(1)}$ strips (virtual
    drop is $O(g T) = o(q)$; even $g T s_0 = o(q)$). Charging only chosen
    contacts and using~\eqref{eq:tt-Bstar} gives per-member cost at most
    \begin{align*}
      O\!\left(r_* B_*\left(1 + \frac{D_*}{W'}\right)
        \left(1 + \frac{D_* + W'}{q}\right)\right)
      &\le X^{0.0036 + 0.00108 + 2\nu + 0.000006 + o(1)} \\
      &= X^{0.004686 + 2\nu + o(1)} = o(T)
    \end{align*}
    (the parent has $W \ge W'$, obeying the same bound).
  \item \emph{Old ends:} apply Theorem~\ref{thm:tight-anchor-prom}(1) with
    $b = H = g T$, $M = X^{0.0001}$, $r' = r_*$, $K_{\mathrm{inh}} = O(C_L a T)$,
    candidate log degree $O(H)$, $O(J^2)$-bit decorations, and
    $J(B^2 + B_*) = o(T)$. By Lemma~\ref{lem:tight-stat-budget}(1) (using
    $P = O(a q)$, \eqref{eq:tt-Dstar}, and $\delta_1 < \nu$),
    \begin{equation}\label{eq:tt-Bep}
      B_{\mathrm{ep}}
      = O(P + D_* + W' + J)
      = O\bigl(a q + q X^{\nu + o(1)}\bigr)
      \le q X^{\nu + o(1)}.
    \end{equation}
    By Lemma~\ref{lem:tight-stat-budget}(2b), each member has
    $O(J(1 + D_* / W')) \le X^{\nu + 0.000006 + o(1)}$ exceptional epochs. The
    epoch-word entropy is $R_{\mathrm{ep}} = R_{\mathrm{e}}$ at the parent and
    $R_{\mathrm{ep}} = R' - 1 \ge R_{\mathrm{e}}$ at the terminal (allowing one
    bit for the $2^{1 - R'}$ bias of Lemma~\ref{lem:tight-shared-entropy}(1)),
    giving $O((H + J + (w + \ell) / r_*) / R_{\mathrm{e}}) \le
    X^{0.008403 + o(1)}$ paid epoch-word slots per expected member. Substituting
    \eqref{eq:tt-Bep}, $P = O(a q)$, $B \le X^{0.00018}$, and
    $p_* \ge c_1 a q X^{-3\nu / 4 - o(1)}$ into~\eqref{eq:te-ap-low} yields
    \begin{equation}\label{eq:tt-low-ratio}
    \begin{aligned}
      \Psi_{\mathrm{low}}
      &\le \frac{M^4 X^{o(1)}}{p_*}\Bigl(
             a^2 T^{3.3}
             + a^2 q B^2 (T^{0.3} + J)
             + a q X^\nu\bigl(X^{\nu + 0.000006} + X^{0.008403}\bigr)
           \Bigr) \\
      &\le \Bigl(
             X^{-0.46 + \delta_1 + 0.75\nu + o(1)}
             + X^{0.00436 + \delta_1 + 0.75\nu + o(1)}
             + X^{0.008803 + 1.75\nu + o(1)}
           \Bigr)
       = o(T),
    \end{aligned}
    \end{equation}
    as all three exponents are $< 0.012$. Since $J B_* = o(T)$,
    Theorem~\ref{thm:tight-anchor-prom}(1) bounds expected old-end contacts by
    $O(T)\,\bar n_S + O(1 / C_3)\,\Exp[m_1 + n_S]$.
\end{enumerate}
Summing expectations over items~1--4 and choosing $C_3$ large so the
$O(1 / C_3)$ factor is $\le 1 / 10$ gives
$\Exp[m_1] \le \frac{1}{5} \Exp[m_1] + O_{C_3}(T)\,\bar n_S$, hence
$\Exp[m_1] = O_{C_3}(T)\,\bar n_S$. Thus
$(\frac{9}{100} L - 1) \bar n_S \le \Exp[m_1 + R_{\mathrm{mk}}] =
O_{C_3}(T)\,\bar n_S$, contradicting $\bar n_S > 0$ for $C_L$ large after $C_3$
($L \ge C_L T$). Hence $\bar n_S < M_{\mathrm{st}}\,2^{-6(w + \ell)}$; Markov's
inequality plus the $2^{-10(w + \ell)}$ clipping probability leaves
$O(M_{\mathrm{st}}\,2^{-4(w + \ell)})$ bad vertices outside probability
$O(2^{-2(w + \ell)})$.

\paragraph{Large-set replay and completion.}
Every remaining good set $A$ with $|A| < \lceil X^3 \rceil$ obeys
$\excop_{\mathrm{true}}(A) \le (L / 10) |A|$. At the parent,
Lemma~\ref{lem:tight-personal-replay} applies directly; at the terminal, (T2)
and the $O(H) = O(T J)$ permanent visibility lists verify
Corollary~\ref{rem:tt-replay-specs}(a) with $s_* = s_0$, $V = 1$,
$U_{\mathrm{iss}} = U'$, $\mathcal{D} = \mathcal{B}$, $\alpha_D$
($\alpha_{\min} \ge X^{-3\nu / 4 - o(1)}$, $\Sigma_1 = O(1)$), and
$L_0 = O(C_L a T) \le a X^{0.02}$. Setting aside the $\le \lceil L / 100 \rceil$
clipped and $B_*$ invisible incidences per member gives
$\excop_{\mathrm{true}}(S) \le (L / 10 + O(B_* + L / 100) + O(a T)) |S| \le
L |S|$ for every good set $S$ once $C_L$ is sufficiently large (the $O(a T)$
constant is independent of $C_L$). The bad-population rank-cut volume charge is
$o(n)$ as in Theorem~\ref{thm:tight-full-width}(2), and all checks compose
acyclically in the same finite game.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}l l l >{\raggedright\arraybackslash}X@{}}
\toprule
Quantity / ratio & Upper exponent in $X$ & Required & Key constraint \\
\midrule
$f_0 / F_*$ (two-anchor loss) &
  $\delta_1 + 2\nu - 0.000025$ & $< 0$ &
  $\delta_1 < 2.48 \times 10^{-5}$ \\
Common-class $\log_2 M_{\mathrm{cc}}$ &
  $0.011991$ & $< 0.012$ &
  $\beta^{1/4} = X^{0.000003 + o(1)}$ \\
Clipping $a U' B_f / (X^{1/4} p_*)$ &
  $-0.249956 + 0.75\nu$ & $\le -0.24$ &
  $a$ cancels against $p_*$ \\
Parent $(1 + l_0 + D_*/W) D_\mu / R_{\mathrm{e}}$ &
  $-0.000014 + \nu$ & $< 0$ &
  $D_\mu \le q X^{-0.00004 + \nu + o(1)}$ \\
Parent $f_{\mathrm{coh}} / F_0$, $F_0 / b_{\mathrm{coh}}$, $b_{\mathrm{coh}} / l_0$ &
  $-3.8\times 10^{-6}$, $-6\times 10^{-6}$, $-1.3\times 10^{-5}$ & $< 0$ &
  $b_{\mathrm{coh}} = \Pow(X^{10^{-5}})$, $l_0 = \Pow(X^{2.3\times 10^{-5}})$ \\
Whole-epoch budget $B_{\mathrm{ep}} / q$ &
  $\nu$ & $\le \nu$ &
  $\delta_1 < \nu = 10^{-7}$ \\
Large-comp.\ proj.\ / small strip &
  $0.00858 + \delta_1$, $0.004686 + 2\nu$ & $< 0.012$ &
  $B \le X^{0.00018}$, $B_* \le X^{0.00108 + o(1)}$ \\
Old-end low-ratio $\Psi_{\mathrm{low}}$ &
  $0.008803 + 1.75\nu$ & $< 0.012$ &
  $R_{\mathrm{e}} = X^{0.499997 - o(1)}$, $M = X^{0.0001}$ \\
Replay true tests~(1), (2) &
  $-0.000794 + 0.75\nu$, $-0.0118 + \delta_1 + 0.75\nu$ & $< 0$ &
  $M_1 = X^{0.0002}$, $s_0 = X^{6\times 10^{-6} + o(1)}$ \\
\bottomrule
\end{tabularx}
\end{center}
\end{proof}

\subsection{Reserving terminal colors as issue counts grow}\label{subsec:tt-term-shares}

We now build the adaptive dyad-reservation terminal level removing the
$\sqrt{Y}$ loss of Remark~\ref{rem:tt-pooled-bands}(c) and
satisfying~\textup{(T1)--(T3)} of Proposition~\ref{prop:tight-growing-term}(2)
on $O(a q)$ colors with price $L = \lceil C_L a T \rceil$.

\paragraph{Adaptive dyad reservations at a site.}
Fix one terminal stream and stage
under~\eqref{eq:tt-base-params}--\eqref{eq:tt-short-clock}
and~\eqref{eq:tt-gt-params} ($G = g r = O(X^\nu)$, $2 \le a \le X^{\delta_1}$,
canonically $B_p = B_f$ or any dyadic $2 \le B_p \le X^{0.00013}$). Set
$P := C_P a q$ (large fixed integer $C_P$) and allocate a stage pool of
$P_{\mathrm{pool}} := 4 P$ real colors. For $C_P$ large after $C_L$ and the
departure multiplier $C_\delta$, each entering vertex has
$O((1 + X / w) C_\delta L) = O(C_\delta C_L a q) \le P_{\mathrm{pool}} / 4$
prior missed Hall designations, so Lemma~\ref{lem:adv-field-pool}
($\varepsilon_0 = 1 / 4$) encodes its fixed stage eligibility field $E(v)$ in
$O(P_{\mathrm{pool}}) = O(a q) = o(a q J)$ bits (mapping $[P]$ to the first $P$
allowed real colors in a fixed common order). Requiring equal eligibility fields
on every terminal edge keeps each nontrivial real-color tree inside one field
and one index in $[P]$, preserving local excess on every set
(Lemma~\ref{lem:adv-field-pool}(1)--(2)); external stage departures and vetoes
act on real colors.

Let $\mathcal{D} := \{d = 2^i : 0 \le i \le i_{\max}\}$ with
$i_{\max} := \lfloor \log_2 r \rfloor$ ($|\mathcal{D}| = O(J)$,
$\sum_{d \in \mathcal{D}} 1 / d < 2$), assigning weight
$j = \min\{r, \lfloor \lambda / g \rfloor\} \ge 1$ to the unique
$d \in \mathcal{D}$ with $d \le j < 2d$. For each $d = 2^i \in \mathcal{D}$, set
\begin{equation}\label{eq:tt-res-params}
  f_d := 2^{-\lfloor i / 4 \rfloor}, \qquad
  \rho_d := 2^{-3 - \lceil i / 2 \rceil}, \qquad
  P_d := \lfloor c_0 f_d P \rfloor, \qquad
  R_d := \lceil a T q f_d \rceil, \qquad
  c_0 := \frac{1}{128}.
\end{equation}
A \emph{reservation} for dyad $d$ at site $x$ is a contiguous interval
$I \subseteq [P]$ of $P_d$ indices ($C_P \ge 128$;
$P_d \ge X^{1/2 - \nu / 4 - o(1)} \gg 1$), maintained deterministically as
follows:
\begin{itemize}
  \item \emph{Initialization:} place one reservation of length $P_d$ per
    $d \in \mathcal{D}$ consecutively from the start of $[P]$ in increasing
    order of $d$; the remaining indices form an unused suffix.
  \item \emph{Epoch-start retirement and replacement:} at $x$'s appointment at
    the start of active short epoch $e$ (or on admission if later), let
    $n_{x, e', d}$ be the total designated weight $j$ of issues actually
    assigned to \emph{this} terminal stream at $x$ in earlier active short epoch
    $e' < e$ and dyad $d$ (excluding diverted proposals, and $0$ for skipped or
    pre-admission epochs). Replaying $e' < e$ chronologically from zero
    accumulated weight per dyad: add $n_{x, e', d}$ to the weight of $x$'s
    current reservation $I$ for $d$; if it reaches $R_d$, permanently
    \emph{retire} $I$ at $x$ after epoch $e'$, append a fresh $P_d$-index
    reservation for $d$ from the start of $x$'s unused suffix (breaking ties at
    the same boundary by increasing $d$), and reset $d$'s weight to~$0$.
  \item \emph{Within-epoch immutability and permanent retirement:} $x$'s active
    reservations stay fixed throughout active short epoch $e$ even if a reservation's weight
    reaches or exceeds $R_d$. No index in $[P]$ is ever assigned twice at $x$
    (even to the same dyad). Retirement affects only future terminal use of $I$
    at $x$: it leaves earlier assignments and existing true trees intact and
    authorizes no other member to act (an installed actor that can no longer act
    stays stationary).
  \item \emph{Earlier-issue table:} include in $x$'s immutable short-epoch label
    (repeated in every terminal position label of epoch $e$, fixed before $x$'s
    epoch integer and $R'$-bit word, and required equal on every edge of this
    stream in epoch $e$) the full table $(n_{x, e', d})$ over all $e' < e$ and
    $d \in \mathcal{D}$ (including zeros). Since each entry lies in
    $\{0, \ldots, 64 a U'\}$ (Lemma~\ref{lem:adv-clock}(3b)) across at most
    $T s_0$ dates and $O(J)$ dyads, each entry uses $O(J)$ bits and the table
    (summed over all $O(1)$ terminal streams) uses
    \begin{equation}\label{eq:tt-table-bits}
      O(T s_0 J^2) = X^{0.012006 + o(1)} = o(q) = o(a q J)
    \end{equation}
    bits, uniquely determining $x$'s allocation history through the start of
    epoch $e$ (start epoch, interval, dyad, and retirement epoch of every
    reservation).
\end{itemize}

\paragraph{Static tables and cumulative exposure counter.}
Before play, sample $A_{e, d} \subseteq [P]$ for each active short epoch $e$ and
$d \in \mathcal{D}$ by including each $c \in [P]$ independently with probability
$\rho_d$ across all $(c, d, e)$. Partition $[P]$ into cyclic residues modulo the
fixed dyadic spacing $d_0$ (each $P_d$-interval has residue counts within~$1$ of
$P_d / d_0$), and overlay an independent overlapping-window calendar mask table
(Theorem~\ref{thm:adv-ovl-cuts}, $s_{\mathrm{sam}} = \Theta(B_f^2)$ rounded to a
multiple of $2 J^4$) directly on $[P]$, independent of dyads or reservations.
Fix one deterministic realization obeying~(P1)--(P3) below.

Fix $C_1$ in~\eqref{eq:tt-C1} (depending only on $d_0$ and the static raw-domain
fraction, \emph{before} $C_P$) and set $\gamma := 1 / 1024$. At site $x$ and
active short epoch $e$, if $I$ is $x$'s active reservation for $d \in \mathcal{D}$,
define for each $c \in I$ the deterministic \emph{cumulative exposure counter}
\begin{equation}\label{eq:tt-counter}
  H_{x, c}(e)
  := \frac{C_1}{P_d \rho_d}
     \sum_{\substack{e' < e \\ I \text{ active at } x \text{ in } e'}}
       n_{x, e', d}\,\ind_{\{c \in A_{e', d}\}},
\end{equation}
determined by $x$'s earlier-issue table at the start of epoch $e$ (charging all
raw permissions $c \in A_{e', d}$ even on indices not offered in $e'$). At every
terminal proposal of dyad $d$ from $x$ to $y$ in epoch $e$ (where $x$ and $y$
share the same earlier-issue table, active reservation $I$, and counters),
require $c \in I \cap A_{e, d}$, the fixed-residue and calendar masks, the
ordinary cooldown, cut, bar, and departure vetoes, and the \emph{counter veto}
\begin{equation}\label{eq:tt-counter-veto}
  \text{veto index } c \text{ at the issuer } x \text{ whenever }
  H_{x, c}(e) \ge \gamma T,
\end{equation}
then draw uniformly from surviving indices (imposing no rank demands and needing
no future counter).

\paragraph{Imported parent-subdivision interface.}
Fix $2 \le a \le X^{\delta_1}$,
parameters~\eqref{eq:tt-base-params}--\eqref{eq:tt-short-clock}
and~\eqref{eq:tt-gt-params} ($B_p = B_f$, or any dyadic
$2 \le B_p \le X^{0.00013}$), and $G = g r = O(X^\nu)$ (covering all gaps
$g_0 \le \lambda \le D$ with $G = \Theta(D + J) \le X^{\zeta_{\mathrm{sub}}}$,
including $g_0 \le \lambda < F$, plus larger gaps truncated to weight $r$ with
routed degree $\le 2^G$). Assume an outer subdivision supplies:
\begin{enumerate}
  \item[(I1)] \emph{(Shared clock and Mode~I stages.)} $E_{\mathrm{phys}}$
    (Lemma~\ref{lem:adv-clock}, cap $4X$, all copies retained), aligned Mode~I
    stages of nominal width $w = 2 T W$ and overlap $\ell = \lfloor g / 4 \rfloor$,
    and local departure maximizers with Hall designations
    (Lemma~\ref{lem:adv-departure}), on real-color palettes disjoint from
    concurrent systems.
  \item[(I2)] \emph{(Parent-position routing and headers.)} Observed-history
    routing (allowing earlier diversions, keeping their loads in
    $E_{\mathrm{phys}}$) delivering lower-to-higher copies $x \to y$ ($\lambda \ge g_0$) in one
    base $W$-epoch and one $B_{\mathrm{par}} = B_p B_f$-cell parent position (of
    the chosen parity), with equal parent epoch headers of
    $O(R_{\mathrm{e}}) = O(q X^{-0.000003}) = o(a q / J^3)$ bits (comparable via
    Theorem~\ref{thm:tight-two-release}, whose extra cuts occupy separate
    residues) and equal $O(q)$-bit parent position labels (integer plus fresh
    $R_{\mathrm{pos}}$-bit word); copies spanning two Mode~I stages are absorbed
    internally by our private $16 a$-color crossing palettes ($O(a q / T) = o(a q)$
    total).
  \item[(I3)] \emph{(Cut residues and appointment order.)} Integer residues in
    inactive position gaps and inactive epochs for $O(1)$-multiplicity permanent
    rank cuts, disjoint from external strips, plus strict prerequisite execution
    of Subsection~\ref{subsec:tt-growing-term}'s appointment order (no skipped
    appointment answers used; every claim tested before its pressure or
    departure demand acts).
\end{enumerate}

\begin{theorem}[Adaptive terminal issue shares at optimal \texorpdfstring{$O(a q)$}{O(aq)} cost]\label{thm:tight-term-shares}
Under~\textup{(I1)--(I3)}, fix any constant
$\gamma_{\mathrm{term}} \in (0, 1/8)$. For all $2 \le a \le X^{\delta_1}$, all
$G = g r = O(X^\nu)$ (in particular all gaps $g_0 \le \lambda \le D$ with
$G = \Theta(D + J) \le X^{\zeta_{\mathrm{sub}}}$, including $D = F$, $D = g F$,
and $[g_0, F)$), and sufficiently large $X$, combining
Proposition~\ref{prop:tight-growing-term}(1) with the adaptive dyad-reservation
terminal level~\eqref{eq:tt-res-params}--\eqref{eq:tt-counter-veto} yields a
randomized online trial---jointly compatible via
Lemma~\ref{lem:tight-simul-reweight}(2) with any concurrent fixed-point
posterior-promotion or reweighting policy, using separate choice-node rows for
reweighted terminal epoch words so conditional masses are at most twice
uniform---such that, for sufficiently large fixed constants
$C_{\mathrm{cut}}, C_L, C_\delta, C_P, C_{\mathrm{lbl}}, C_{P, \mathrm{par}}$
chosen in acyclic order:
\begin{enumerate}
  \item \emph{(Optimal palette and stage price.)} Both levels together (across
    all $O(1)$ parent crossing, unequal-label, and terminal streams and
    parities, including Hall-designation pools via Lemma~\ref{lem:adv-field-pool}
    and boundary allowances) use $O(a q)$ real colors, with true stage price
    $L = \lceil C_L a T \rceil$ (cumulative $(1 + X / w) L = O(a q)$) and
    constant departure price $\delta = \lceil C_\delta L \rceil$ ($R_\delta = 1$).
  \item \emph{(Exported upward labels and child comparison.)} Upper levels
    compare only the $O(R_{\mathrm{e}})$-bit parent epoch header
    ($R_{\mathrm{e}} = \lceil q X^{-0.000003} \rceil$) and $O(q)$-bit parent
    position label. Every terminal label (combining $O(a q)$-bit eligibility
    fields, $O(T s_0 J^2)$-bit earlier-issue tables, $o(W)$-bit short-epoch
    integers, repeated $R' = \lceil C_{\mathrm{e}} W \rceil$-bit short-epoch
    words, and $O(q)$-bit position integers and words) fits in
    $\lceil C_{\mathrm{lbl}} a q J \rceil$ bits and is handled by the parent's
    ordered-alphabet code.
  \item \emph{(Global forest legality, Mode~I closure, and rank volume.)}
    Outside a summable $o(1)$ failure probability: every assigned real color forms a
    forest globally at all times; every routed weight-$j$ copy gets a permanent
    symmetric physical link allowance $O(g j)$; in each stage, at most
    $O(M_{\mathrm{st}}\,2^{-4(w + \ell)})$ vertices become bad (outside
    probability $O(2^{-2(w + \ell)})$), and every remaining good set $S$ obeys
    $\excop_{\mathrm{true}}(S) \le L |S|$ in every stream; all permanent
    physical, virtual, synchronizing, paid-list, and promotion links plus
    additive bad-name rank-cut charges cost $o(n)$ (and $o(F_{\mathrm{vol}})$)
    in rank volume; and permanent rank cuts incur proportional charge at most
    $(4 m_{\mathrm{cut}} / C_{\mathrm{cut}}) F_{\mathrm{vol}} \le
    \gamma_{\mathrm{term}} F_{\mathrm{vol}}$ ($m_{\mathrm{cut}} = O(1)$, total
    non-physical charge $\le \gamma_{\mathrm{term}} F_{\mathrm{vol}} + o(n)$),
    satisfying Lemma~\ref{lem:adv-volume}(1a) and~\textup{(2)}.
\end{enumerate}
\end{theorem}

\begin{proof}
Fix constants in strictly acyclic order: first $c_0 = 1/128$, $\gamma = 1/1024$,
the universal link/ball, two-anchor, overlap, threshold $\theta$, dyadic spacing
$d_0 > \theta$, calendar, and static permission-table constants
$c_{\mathrm{raw}}, C_{\mathrm{pair}}, C_{\mathrm{tab}}$; next $C_1$
in~\eqref{eq:tt-C1} (from $d_0, c_{\mathrm{raw}}$ alone); next
$C_*, C_6, C_8, C_7, C_{\mathrm{e}}$ (Lemma~\ref{lem:tight-shared-entropy}) and
$C_R$; next the queue, proxy, compatible-matching, anchor-promotion (including
$C_3$), personal-replay, and rank-cut ($C_{\mathrm{cut}}$) constants; next $C_L$
and $C_\delta$; next the integer $C_P$ (large after $C_1, C_{\mathrm{pair}},
c_0, \gamma, d_0, c_{\mathrm{raw}}, C_L, C_\delta$); and finally
$C_{\mathrm{lbl}}$ (after $C_{\mathrm{e}}, C_R, C_P$) and $C_{P, \mathrm{par}}$
(after $C_L, C_\delta, C_{\mathrm{lbl}}, d_0$). Dependence
of~\eqref{eq:tt-table-bits} and polynomial counts on $C_P$ enters only
lower-order bits, causing no circularity. By
Proposition~\ref{prop:tight-growing-term}, it suffices to verify reservation
capacity, path persistence, the static tables, the counter veto,
and~\textup{(T1)--(T3)} with $\mathcal{B} := \mathcal{D}$ and
$\alpha_d := f_d \rho_d$ ($V = 1$, $P = C_P a q$).

\paragraph{Dyad bounds, capacity, and reservation weight.}
For each $d = 2^i \in \mathcal{D}$, since
$\lfloor i / 4 \rfloor + \lceil i / 2 \rceil \le \frac{3}{4} i + \frac{1}{2}$
and $\lceil i / 2 \rceil \ge i / 2$,~\eqref{eq:tt-res-params} gives
$\rho_d \le 1 / (8 \sqrt{d})$ and
\begin{equation}\label{eq:tt-dyad-sums}
\begin{aligned}
  f_d \rho_d &\ge 2^{-7/2} d^{-3/4} \ge X^{-3\nu / 4 - o(1)}, \\
  \sum_{d \in \mathcal{D}} \frac{1}{d f_d \rho_d}
    &= \sum_{i = 0}^{i_{\max}} 2^{-i + \lfloor i / 4 \rfloor + 3 + \lceil i / 2 \rceil}
    \le \sum_{k = 0}^{\infty} 24 \cdot 2^{-k} = 48 = O(1), \\
  \sum_{d \in \mathcal{D}} \frac{1}{f_d \rho_d}
    &\le 8\sqrt{2} \sum_{i = 0}^{i_{\max}} 2^{3i / 4} = O(r^{3/4}),
\end{aligned}
\end{equation}
and $1 / d = O(f_d \rho_d)$. Thus $\alpha_{\min} \ge X^{-3\nu / 4 - o(1)}$,
$1 / (s_0 \alpha_{\min}) \le X^{-0.000006 + 3\nu / 4 + o(1)} = o(1)$, and
$\sum_d 1 / (d \alpha_d) \le 48$.

At any site $x$, Lemma~\ref{lem:adv-clock}(3b) gives
$\sum_d n_{x, e, d} \le 64 a U'$ per active short epoch, so
$\sum_{e, d} n_{x, e, d} \le 64 a T s_0 U' = 64 a T q$ across the stage. If
$k_d$ fresh reservations after the initial one open for dyad $d$ at $x$, each
prior retirement consumed at least $R_d \ge a T q f_d$ of its own earlier
weight, so $\sum_d k_d f_d \le 64$. With
$\sum_d f_d \le 4 \sum_{k = 0}^{\infty} 2^{-k} = 8$, the total indices allocated
at $x$ are at most
\[
  \sum_{d \in \mathcal{D}} (1 + k_d) P_d
  \le c_0 P \sum_{d \in \mathcal{D}} (1 + k_d) f_d
  \le \frac{8 + 64}{128}\,P = \frac{9}{16}\,P < P,
\]
so every reservation fits in $[P]$. Each reservation $I$ for dyad $d$ at $x$ has
weight $< R_d$ before its final active epoch (which adds $\le 64 a U'$ before
retirement at the next epoch start), so its lifetime weight satisfies
\begin{equation}\label{eq:tt-res-wt}
  \sum_{e :\, I \text{ active at } x \text{ in } e} n_{x, e, d}
  \le R_d + 64 a U'
  \le a T q f_d + 1 + \frac{64 a q}{s_0}
  \le 2 a T q f_d
\end{equation}
for large $X$, since $s_0 T f_d \ge X^{0.012006 - \nu / 4 - o(1)} \to \infty$
uniformly and $a T q f_d \gg 1$.

\paragraph{Persistence along real paths and election count.}
Fix $c \in [P]$ on a nontrivial actual true tree inside one stage eligibility
field. Its first edge at a site fixes a reservation $I$ and dyad
$d \in \mathcal{D}$ for $c$ there; equal earlier-issue tables across each
terminal edge ensure $(I, d)$ matches at both endpoints. Since no index is
reassigned at any site (even after retirement), propagating along the tree gives
every edge of that tree the same $(I, d)$ across all appointments and actor
changes, even if some sites later retire $I$ (disjoint trees need not share the
same dyad for $c$).

At an election after an active short epoch, a continuing actor either stays
unchanged or belonged to the preceding physical component (whose actors shared
the same earlier-issue table). The two-sided cooldown covers the $s_0$-epoch
group---including a winning child that later retires its old reservation---and
idle elections cannot install new active roles (Lemma~\ref{lem:adv-cooldown}(2)),
so every trajectory has at most $T$ genuine virtual election changes (with no
monotonicity assumed between different sites' issuing counts).

\paragraph{Static tables (verifying~\textup{(T1)}).}
We show that $\{A_{e, d}\}$ and the overlapping-window calendar masks
simultaneously satisfy, for \emph{every} contiguous $P_d$-index interval
$I \subseteq [P]$ (whether or not used by any site):
\begin{enumerate}
  \item[(P1)] for every active short epoch $e$ and $d \in \mathcal{D}$,
    $|I \cap A_{e, d}| = \Theta(\rho_d P_d)$, every applicable raw position
    domain inside $I$ (intersected with its cyclic residue modulo $d_0$ and the
    calendar masks) has size at least $c_{\mathrm{raw}} \rho_d P_d / d_0$ (fixed
    $c_{\mathrm{raw}} > 0$), and for all $e \ne e'$,
    $|I \cap A_{e, d} \cap A_{e', d}| \le C_{\mathrm{pair}} P_d \rho_d^2$ (fixed
    $C_{\mathrm{pair}} \ge 1$);
  \item[(P2)] no $t_{\mathrm{rec}} = \lceil 32 J \rceil$ distinct pairs
    $(c, d) \in [P] \times \mathcal{D}$ satisfy $c \in A_{e, d}$ at the same
    $t_{\mathrm{rec}}$ distinct active short epochs $e$, and for every dyadic
    $m \in [8, t_{\mathrm{rec}}]$, every $m$-set of distinct pairs $(c, d)$ of
    minimum dyad $D$, and every interval of $l_{\mathrm{ep}}$ consecutive active
    short epochs, at most $C_{\mathrm{tab}}(m J + l_{\mathrm{ep}} \rho_D^m)$
    epochs permit all $m$ pairs; and
  \item[(P3)] Theorem~\ref{thm:adv-ovl-cuts}(b)'s calendar-sparsity property
    holds on every $s_{\mathrm{sam}}$-subset of $[P]$.
\end{enumerate}
There are at most $P$ intervals $I$ per dyad and $O(J)$ dyads (polynomially many
in $X$). Since $P_d \rho_d^2 / d_0 \ge X^{1/2 - 5\nu / 4 - o(1)} \gg J$
uniformly (and cyclic residues shift counts inside $I$ by at most~$1$), Chernoff
bounds give the $\{A_{e, d}\}$ bounds of~(P1) with failure probability
$2^{-\Omega(P_d \rho_d^2 / d_0)} \ll 1/6$. For~(P2),
$|[P] \times \mathcal{D}| u' \le X^{0.6} \cdot O(J) \cdot T s_0 \le 2^{0.7 J}$
and $\rho_d \le 1 / 8 < 1 / 2$, so the expected number of
$t_{\mathrm{rec}} \times t_{\mathrm{rec}}$ rectangles is at most
$(|[P] \times \mathcal{D}| u')^{t_{\mathrm{rec}}} 2^{-t_{\mathrm{rec}}^2} \le
2^{-(32 - 0.7) J t_{\mathrm{rec}}} \ll 1/6$; for the windowed bound, there are
at most $|[P] \times \mathcal{D}|^m (u')^2 = 2^{O(m J)}$ choices of $m$-set and
interval, each with binomial count of mean $\le l_{\mathrm{ep}} \rho_D^m$, so
Chernoff's upper tail fails with probability
$2^{-\Omega(C_{\mathrm{tab}} m J)}$ per choice, summing to $< 1/6$ for large
absolute $C_{\mathrm{tab}}$. Finally, Theorem~\ref{thm:adv-ovl-cuts} on the
polynomially many nominal menus $(I \cap A_{e, d} \cap R_{\mathrm{res}(p)}, p)$
(each of size $\Omega(\rho_d P_d / d_0) \gg J$, so
$\sum \exp(-|\mathcal{M}_0| / 16) < 1/2$) gives~(P3) and the raw-domain survival
in~(P1). Hence one deterministic realization obeys~(P1)--(P3). (Distinct
index-dyad pairs in~(P2) cover one index used across disjoint trees with
different dyads; (P3) tests indices directly, matching the ordinary and proxy
tests.)

For scale persistence and clipped radius in~(E3), at each reference cut
$s_{\mathrm{ref}}$ for scale $D \in \mathcal{D}$, partition each $c \in [P]$ by
its \emph{dyad-$D$ edges} alone (clipped vertices or those without dyad-$D$
edges in $c$ are singletons, regardless of future allocation). Every
nonsingleton true tree of dyad $D$ has exclusively dyad-$D$ edges of length
$< 2 g D$, so after clipping at $q$ physical moves every unclipped (or
clipping-instant) path to its holder has weighted length
$O(g D q + g T) = O(D^2 W) = D_*(D)$. Thus~(T1) holds, with the eligibility and
earlier-issue table fields included in epoch-header grouping, with the table
fitting~\eqref{eq:tt-table-bits} (and the eligibility field using $O(a q) = o(a q J)$ bits).

\paragraph{Surviving menus and counter veto (verifying~\textup{(T2)}).}
Set
\begin{equation}\label{eq:tt-C1}
  C_1 := \left\lceil \frac{2 d_0}{c_{\mathrm{raw}}} \right\rceil.
\end{equation}
At a terminal proposal of dyad $d$ from $x$ to $y$ in active short epoch $e$
(shared active reservation $I$ of size $P_d$), the raw position domain has at
least $c_{\mathrm{raw}} \rho_d P_d / d_0$ indices by~(P1). The removals are:
\begin{itemize}
  \item \emph{Counter veto~\eqref{eq:tt-counter-veto} at $x$:} summing~\eqref{eq:tt-counter}
    over $c \in I \cap A_{e, d}$ via~(P1) and~\eqref{eq:tt-res-wt} gives
    \[
      \sum_{c \in I \cap A_{e, d}} H_{x, c}(e)
      = \frac{C_1}{P_d \rho_d}
        \sum_{\substack{e' < e \\ I \text{ active at } x \text{ in } e'}}
          n_{x, e', d}\,|I \cap A_{e, d} \cap A_{e', d}|
      \le C_1 C_{\mathrm{pair}} \rho_d (2 a T q f_d),
    \]
    so at most $2 C_1 C_{\mathrm{pair}} \rho_d a q f_d / \gamma \le
    (4 C_1 C_{\mathrm{pair}} / (c_0 \gamma C_P)) \rho_d P_d$ indices in
    $I \cap A_{e, d}$ satisfy $H_{x, c}(e) \ge \gamma T$.
  \item \emph{Cooldown own issues:} prior own issues in $I$ in the current
    $s_0$-epoch cooldown group remove $O(a q / d)$ indices per endpoint (no index
    can have been used in a prior reservation). Since $1 / d = O(f_d \rho_d)$
    and $P_d \rho_d = \Theta(c_0 C_P a q f_d \rho_d)$, this is
    $O(1 / C_P) \rho_d P_d$.
  \item \emph{Cuts, true bars, and departure veto:} physical cuts in epoch $e$
    remove $O((U' / T) L) = O(C_L a U')$, true bars across the stage remove
    $O(T s_0 L) = O(C_L a T^2 s_0) = a X^{0.024006 + o(1)}$, and the current
    departure veto removes $O(C_\delta L)$ indices---all
    $o(\min_d \rho_d P_d)$ since $1 / (s_0 \alpha_{\min}) = o(1)$ (earlier
    missed designations are already excluded by the eligibility field).
\end{itemize}
With $C_1$ already fixed in~\eqref{eq:tt-C1}, taking $C_P$ large caps combined
losses at $\frac{c_{\mathrm{raw}}}{2 d_0} \rho_d P_d$, leaving at least
$\frac{c_{\mathrm{raw}}}{2 d_0} \rho_d P_d \ge P_d \rho_d / C_1 =: p_d \ge
c_1 f_d \rho_d P$ surviving indices ($c_1 := c_0 / (2 C_1) > 0$ for large $X$).
Uniform draws over surviving indices give conditional point probability at most
$1 / p_d = C_1 / (P_d \rho_d)$, matching $C_1$ in~\eqref{eq:tt-counter}.

Every terminal proposal $f$ at $x$ in epoch $e$ offering $c \in I$ has dyad $d$,
$c \in A_{e, d}$, and $H_{x, c}(e) < \gamma T$, and is assigned to this terminal
stream, so its weight $j_f$ enters
$n_{x, e, d}$ regardless of the chosen color. Thus the gap-weighted conditional
issuing probability sum for $c$ at $x$ in epoch $e$ is at most
$(C_1 / (P_d \rho_d)) n_{x, e, d}\,\ind_{\{c \in A_{e, d}\}}$, matching the
increment of $H_{x, c}$ across epoch $e$ whenever $I$ stays active. Whether or
not $I$ retires after epoch $e$, $n_{x, e, d} \le 64 a U'$ bounds this sum by
\begin{equation}\label{eq:tt-estar}
  e_* := \frac{64 C_1 a U'}{\min_{d \in \mathcal{D}} P_d \rho_d}
  = O\!\left(\frac{1}{s_0 \min_{d \in \mathcal{D}} f_d \rho_d}\right)
  = O\bigl(X^{-0.000006 + 3\nu / 4 + o(1)}\bigr) = o(1),
\end{equation}
so $e_* < 1 / 64$ for large $X$. Each site makes at most $64 a U' / d$ personal
issues of dyad $d$ in epoch $e$, and all menus, counters, and dyad labels are
determined and recorded before each answer, verifying~\textup{(T2)}.

\paragraph{Following a donor across holder changes (verifying~\textup{(T3)}).}
Consider an extracted donor trajectory (Lemma~\ref{lem:adv-queues}(6), case~(c))
for a fixed member $v$ and index $c \in [P]$ strictly after its registration
draw through $q_{\mathrm{don}}$ weight units inclusive (or an earlier stop,
including trajectories starting mid-epoch or uncompleted final trajectories). At
registration, $v$ has suffered a physical loss in $c$, so $c$'s true tree
containing $v$ has a permanently fixed $(I, d)$ along the trajectory. Each
physical issue moving $v$ adds in $[1, r]$ weight units and there are at most
$T$ genuine virtual election changes, giving at most $q_{\mathrm{don}} + r - 1$
physical holder changes and at most $T$ election changes (without assuming the
test succeeds).

Split at every holder change and keep only maximal contiguous runs
$y_1, \ldots, y_s$ having at least one positive-probability terminal opportunity
for $(v, c)$; then $s \le q_{\mathrm{don}} + r + T + 1$ (if $s = 0$, the sum
is~$0$). Let $e_k^- \le e_k^+$ be the first and last active short epochs of run
$k$ with a positive-probability opportunity for $(v, c)$ at $y_k$. Since $I$ is
active at $y_k$ in $e_k^+$ and retirement is permanent, $I$ stays active at
$y_k$ throughout $e_k^- \le e \le e_k^+$. Summing counter increments over
$e_k^- \le e < e_k^+$ telescopes to $H_{y_k, c}(e_k^+) - H_{y_k, c}(e_k^-)$
(covering all proposals at $y_k$, including unselected ones), and epoch $e_k^+$
adds at most $e_*$ by~\eqref{eq:tt-estar}, giving total weighted sum at most
$H_{y_k, c}(e_k^+) - H_{y_k, c}(e_k^-) + e_*$ for run $k$.

For $1 \le k < s$, let $z_0 = y_k, z_1, \ldots, z_m = y_{k+1}$ be all successive
holders between $(y_k, e_k^+)$ and $(y_{k+1}, e_{k+1}^-)$ (including
zero-opportunity runs). Each step $z_{\iota - 1} \to z_\iota$ is either: (i)~a
physical issue of $c$ in some active short epoch $e^{(\iota)}$; or (ii)~a
genuine election change right after some active short epoch $e^{(\iota)}$, in
which $z_{\iota - 1}, z_\iota$ lay in the same epoch-$e^{(\iota)}$ physical
component. In both cases $z_{\iota - 1}$ and $z_\iota$ shared the same
earlier-issue table at the start of $e^{(\iota)}$, so $I$ is active at both and
$H_{z_{\iota - 1}, c}(e^{(\iota)}) = H_{z_\iota, c}(e^{(\iota)})$. Since
retiring $I$ forbids later issuing or receiving $c$ and idle epochs cannot
change holders, $e_k^+ \le e^{(1)} \le \cdots \le e^{(m)} \le e_{k+1}^-$ and $I$
stays active at each $z_\iota$ between its incoming and outgoing epochs. By
nonnegativity of increments in~\eqref{eq:tt-counter},
\[
  H_{y_k, c}(e_k^+)
  \le H_{z_0, c}(e^{(1)})
  = H_{z_1, c}(e^{(1)})
  \le \cdots
  = H_{z_m, c}(e^{(m)})
  \le H_{y_{k+1}, c}(e_{k+1}^-)
\]
(covering skipped epochs, idle elections, and $e_{k+1}^- = e_k^+$, where $e_*$
is charged again on run $k + 1$, with no assumption on consecutive holders'
subsequent counts). Summing over $k = 1, \ldots, s$ yields
\[
  \sum_{k = 1}^{s} \bigl(H_{y_k, c}(e_k^+) - H_{y_k, c}(e_k^-) + e_*\bigr)
  \le H_{y_s, c}(e_s^+) - H_{y_1, c}(e_1^-) + s e_*
  < \gamma T + e_*(q_{\mathrm{don}} + r + T + 1),
\]
using $H_{y_1, c}(e_1^-) \ge 0$ and $H_{y_s, c}(e_s^+) < \gamma T$
from~\eqref{eq:tt-counter-veto} at $(y_s, e_s^+)$. Since $\gamma = 1 / 1024$,
$r = O(X^\nu) = o(T)$, and $e_* = o(1)$, dividing by $r$ yields
\begin{equation}\label{eq:tt-traj}
  \frac{1}{r} \sum j_e p_{e, c}
  \le \frac{\gamma T + e_*(q_{\mathrm{don}} + r + T + 1)}{r}
  \le \frac{q_{\mathrm{don}}}{16 r}
  \qquad \text{whenever } q_{\mathrm{don}} \ge C_h T - r,
\end{equation}
for large fixed $C_h$ (e.g.\ $C_h = 1$, for large $X$), verifying~\textup{(T3)}
in every dyad.

\paragraph{Child-label length, palette, and Mode~I closure.}
Each terminal position's immutable child label concatenates (across the $O(1)$
terminal streams) the $O(a q)$-bit eligibility fields, $O(T s_0 J^2)$-bit
earlier-issue tables~\eqref{eq:tt-table-bits}, $o(W)$-bit short-epoch integers,
repeated $R' = \lceil C_{\mathrm{e}} W \rceil$-bit short-epoch words, and
$O(q)$-bit terminal position integers and $R_{\mathrm{pos}}$-bit words. Since
$W = g q \le a q J$ and $a q = o(a q J)$, this fits in
$\lceil C_{\mathrm{lbl}} a q J \rceil$ bits for fixed $C_{\mathrm{lbl}}$ after
$C_{\mathrm{e}}, C_R, C_P$. Proposition~\ref{prop:tight-growing-term}(1)--(2)
now applies, using $O(C_{P, \mathrm{par}} a q)$ parent and
$P_{\mathrm{pool}} = 4 C_P a q$ per-terminal-stream real colors ($O(a q)$ total
across $O(1)$ streams), with $(1 + X / w) L = O(C_L a q)$.

At each new insertion, physical pressure uses the previous settled true excess
bound and actual physical trees; pre-word tests use settled earlier votes,
pre-draw inputs, earlier dates, and strictly earlier issues per site;
common-class checks precede service tests, and resulting disclosures precede new
pressure or departure demands; and color draws remain uniform after
deterministic gates (separate from the biased epoch-word laws). Applying
Lemma~\ref{lem:adv-departure}(1)--(5) with $\delta = \lceil C_\delta L \rceil$
(absorbing the $O(1)$ streams' good-set bounds $\excop_{\mathrm{true}}(S) \le
L |S|$ and mandatory bad-name departures, with global forest legality from
unissued roots, first-departure freeze, and Lemma~\ref{lem:adv-field-pool}(1))
and Lemma~\ref{lem:adv-volume}(1a) and~\textup{(2)} yields all three conclusions.
\end{proof}

\section{Assembling the outer-gap bound}\label{sec:tight-large-gap}

This section combines Sections~\ref{sec:tight-promotions}--\ref{sec:tight-terminal} into a single shared-clock trial on $E_{\mathrm{phys}}$ (Lemma~\ref{lem:adv-clock}, Algorithm~\ref{alg:adv-clock}) that irrevocably colors all arriving edge copies of pre-insertion rank gap $\lambda \ge g_0 := \lceil J/100 \rceil$ in $O(a q)$ real colors, uniformly for $2 \le a \le X^{\delta_1}$ ($\delta_1 \in (0, 10^{-300}]$), leaving $0 \le \lambda < g_0$ to any compatible concurrent small-gap procedure on a disjoint palette.

On $[g_0, F_*)$, we compose Theorems~\ref{thm:tight-deg-ranks} and~\ref{thm:tight-term-shares} on equal epoch headers with Theorem~\ref{thm:tight-two-release} on unequal headers. On $[F_*, E)$, Corollary~\ref{cor:tight-weighted-logg} colors equal-first-label copies across $O(1)$ dyadic wide groups, while Section~\ref{subsec:tlg-vote} gives a deterministic multiplicity-one multi-piece bounded-delay vote (Lemma~\ref{lem:tight-multi-piece-vote}) for each group's unequal-first-label handoff; on $[E, \infty)$, Theorem~\ref{thm:tight-direct-bands} colors all remaining copies (including $\lambda \ge q \Pow(J)$). Section~\ref{subsec:tlg-combined} assembles all branches on disjoint palettes and separated cut residues via a joint fixed point of Lemma~\ref{lem:tight-simul-reweight}(2), proving forest legality, rank-volume closure, and $o(1)$ failure probability (Theorem~\ref{thm:tight-large-gap}).

\subsection{Standing scales, exponents, and shared-rank routing}\label{subsec:tlg-setup}

Adopt the Part~IV standing conventions ($n, a \ge 2$, large $X$, and~\eqref{eq:adv-params}). Every arriving copy is permanently inserted into the shared weighted physical rank process $E_{\mathrm{phys}}$ of Lemma~\ref{lem:adv-clock} (Algorithm~\ref{alg:adv-clock}, rank cap $r_{\mathrm{cap}} := 4X$), contributing to physical load regardless of which branch assigns it. Write $F_{\mathrm{vol}} := \sum_{v \in V} 2^{r_v}$ for total physical rank volume.

\paragraph{Base scales and concrete exponents.}
Retaining $X, J, Y$ from~\eqref{eq:adv-params} (cf.\ \eqref{eq:ts-base-scales}, \eqref{eq:tt-base-params}), set (with $q$ rounded up to a power of two, matching $q_0$ in Section~\ref{sec:tight-voting}):
\begin{equation}\label{eq:tlg-scales}
\begin{gathered}
  q := \Pow\bigl(\sqrt{X / J}\bigr), \qquad
  g_0 := \lceil J / 100 \rceil, \qquad
  J_0 := \Pow(J), \\
  W_0 := q g_0, \qquad
  W_1 := q J_0, \qquad
  Q_{\mathrm{res}} := \Pow(J^6).
\end{gathered}
\end{equation}
Here $q, J_0, W_1, Q_{\mathrm{res}}$ are powers of two; for large $X$, $Q_{\mathrm{res}} \le 2 J^6 \ll q$ yields $Q_{\mathrm{res}} \mid q \mid W_0$ and $Q_{\mathrm{res}} \mid q \mid W_1$, while $q^2 \ge X / J$ yields $X / W_0 \le 100 X / (q J) \le 100 q$ and $X / W_1 \le X / (q J) \le q$.

With $\eta_{\mathrm{ts}} := \ln(81.5 / 81) / (2 \ln 3) > 2.8007 \times 10^{-3}$ (Lemma~\ref{lem:adv-two-scale}), adopt the fixed exponents of~\eqref{eq:ts-concrete}, \eqref{eq:tt-exponents}, and Section~\ref{sec:tight-voting}:
\begin{equation}\label{eq:tlg-exponents}
\begin{gathered}
  \sigma := 9 \times 10^{-5}, \qquad
  \tau_{\mathrm{sub}} := 2 \times 10^{-9}, \qquad
  \beta_{\mathrm{sub}} := 2 \times 10^{-12}, \qquad
  \zeta_{\mathrm{sub}} := 10^{-13}, \\
  \xi := 2 \times 10^{-14}, \qquad
  u_{\mathrm{sub}} := 10^{-13}, \qquad
  \nu := 10^{-7}, \qquad
  \beta_{\mathrm{mid}} := 0.25004,
\end{gathered}
\end{equation}
and fix $\delta_1 \in (0, 10^{-300}]$. Define the dyadic cutoff scales
\begin{equation}\label{eq:tlg-cutoffs}
  H_{\mathrm{mid}} := \Pow(J^{10^8}), \qquad
  F_* := 2^{\lfloor \xi \log_2 X \rfloor}, \qquad
  E := 2^{1 + \lfloor \beta_{\mathrm{mid}} \log_2 X \rfloor}
     = 2^{1 + \lfloor 0.25004 \log_2 X \rfloor},
\end{equation}
where $F_*$ denotes $F_{\mathrm{gap}}$ of Theorem~\ref{thm:tight-deg-ranks} and $F$ of Theorem~\ref{thm:tight-term-shares} (avoiding conflict with $F_{\mathrm{vol}}$). The exponents~\eqref{eq:tlg-exponents} satisfy
\begin{equation}\label{eq:tlg-exp-margins}
\begin{gathered}
  \tau_{\mathrm{sub}} = 2 \times 10^{-9}
    < 2.52 \times 10^{-9}
    < \frac{\sigma \eta_{\mathrm{ts}}}{100}, \qquad
  \beta_{\mathrm{sub}} = \frac{\tau_{\mathrm{sub}}}{1000}, \qquad
  5 u_{\mathrm{sub}} = 5 \times 10^{-13} < \frac{\beta_{\mathrm{sub}}}{2}, \\
  \zeta_{\mathrm{sub}} = 10^{-13} < \frac{\beta_{\mathrm{sub}}}{10}, \qquad
  \xi = 2 \times 10^{-14} < \min\!\left\{\frac{\zeta_{\mathrm{sub}}}{4},\; 10^{-4}\right\}, \qquad
  \zeta_{\mathrm{sub}} < \nu < 0.001 < \beta_{\mathrm{mid}}, \\
  \delta_1 \le 10^{-300}
    < 10^{-4}\xi = 2 \times 10^{-18}
    < \frac{\beta_{\mathrm{sub}}}{2} - 4 u_{\mathrm{sub}} = 6 \times 10^{-13}
    < 0.5\tau_{\mathrm{sub}} - 2\beta_{\mathrm{sub}} = 9.96 \times 10^{-10},
\end{gathered}
\end{equation}
and $\delta_1 < 2.48 \times 10^{-5} < 5 \times 10^{-5} < 0.001 < 0.4499$. Thus, for large $X$ and all $2 \le a \le X^{\delta_1}$,
\begin{equation}\label{eq:tlg-scale-order}
  1 \le g_0 < H_{\mathrm{mid}} < \Pow(a J^{10^8}) < F_* < E < W_1 < X,
  \qquad
  2 \le a \le F_*^{0.0001},
  \qquad
  F_* \le g_0 X^{0.001},
\end{equation}
since $X^{\delta_1} \le (\frac{1}{2} X^\xi)^{0.0001} \le F_*^{0.0001}$, $a J^{10^8} \le X^{\delta_1} J^{10^8} < \frac{1}{4} X^\xi \le F_*/2$, $F_* \le X^\xi \le g_0 X^{0.001}$, and $E \le 2 X^{0.25004} \ll \sqrt{X J} \le W_1 \ll X$. Write $T_{\mathrm{sub}} := 2^{\lfloor \tau_{\mathrm{sub}} \log_2 X \rfloor}$, $T_{\mathrm{term}} := 2^{\lfloor 0.012 \log_2 X \rfloor}$, and $N_{\mathrm{sub}} := \lceil 0.6 / \beta_{\mathrm{sub}} \rceil = 3 \times 10^{11}$ for the parameters of Theorems~\ref{thm:tight-deg-ranks} and~\ref{thm:tight-term-shares}.

\paragraph{Overview of the gap routing.}
On arrival of $e = uv$ ($r_u^{\mathrm{pre}}, r_v^{\mathrm{pre}} < 4X$), set $\lambda := |r_u^{\mathrm{pre}} - r_v^{\mathrm{pre}}|$. Copies with $0 \le \lambda < g_0$ go to the concurrent small-gap procedure $\mathcal{A}_{\mathrm{in}}$; copies with $\lambda \ge g_0$ ($\ge 1$) are oriented $x \to y$ ($r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}}$) and routed as follows (each row covers its own boundary crossings and diversions; $\gamma_{\mathrm{out}} \in (0, 1/8)$ is a fixed volume margin):

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}l >{\raggedright\arraybackslash}X l l l@{}}
\toprule
Gap $\lambda$ & Branch and assignment mechanism & Colors & Vol.\ charge & Failure \\
\midrule
$[0, g_0)$ &
  External compatible $\mathcal{A}_{\mathrm{in}}$ (incl.\ $\lambda = 0$) &
  $C_{\mathrm{in}}$ &
  $\le \gamma_{\mathrm{in}} F_{\mathrm{vol}} + \eta_{\mathrm{in}} n$ &
  $p_{\mathrm{fail}}^{\mathrm{in}}$ \\
\addlinespace[3pt]
$[g_0, F_*)$ &
  Unequal $W_0$-epoch header: Theorem~\ref{thm:tight-two-release} &
  $O(a q)$ &
  $o(F_{\mathrm{vol}})$ &
  $0$ (det.) \\
$[g_0, F_*)$ &
  Equal header, nonterminal: Theorem~\ref{thm:tight-deg-ranks} &
  $O_{\gamma_{\mathrm{out}}}(a q)$ &
  $\le \frac{\gamma_{\mathrm{out}}}{4} F_{\mathrm{vol}} + o(n)$ &
  $o(1)$ \\
$[g_0, F_*)$ &
  Equal header, terminal: Theorem~\ref{thm:tight-term-shares} &
  $O_{\gamma_{\mathrm{out}}}(a q)$ &
  $\le \frac{\gamma_{\mathrm{out}}}{4} F_{\mathrm{vol}} + o(n)$ &
  $o(1)$ \\
\addlinespace[3pt]
$[F_*, E)$ &
  Equal first label: Corollary~\ref{cor:tight-weighted-logg} ($O(1)$ groups) &
  $O(a q)$ &
  $o(F_{\mathrm{vol}})$ &
  $2^{-\Omega(X)}$ \\
$[F_*, E)$ &
  Unequal first label: Lemma~\ref{lem:tight-multi-piece-vote} ($f = 1$) &
  $O(a q)$ &
  $o(F_{\mathrm{vol}}) + o(n)$ &
  $0$ (det.) \\
\addlinespace[3pt]
$[E, \infty)$ &
  Direct bands \& $\lambda \ge W_1$: Theorem~\ref{thm:tight-direct-bands} &
  $O_{\gamma_{\mathrm{out}}}(a q)$ &
  $\le \frac{\gamma_{\mathrm{out}}}{4} F_{\mathrm{vol}}$ &
  $0$ (det.) \\
\bottomrule
\end{tabularx}
\end{center}

Every header or position label is drawn once at its rank appointment (even if unused), stays immutable throughout its site, and is discarded without retroactive use if skipped. No later-revealed color is ever consulted when choosing a current role.

\subsection{Multi-piece bounded-delay voting at \texorpdfstring{$f = 1$}{f = 1}}\label{subsec:tlg-vote}

We first establish the deterministic rule handling each wide group's unequal-first-label handoff in $O(a q)$ colors at multiplicity $f = 1$. Fix constants $\delta_{\mathrm{vote}} \in (0, 0.4499]$ and $C_G, C_{\mathrm{str}} \ge 1$, an integer $2 \le a \le X^{\delta_{\mathrm{vote}}}$, a power of two $b$, and a real $G$ obeying
\begin{equation}\label{eq:tlg-vote-params}
  \frac{1}{2} H_{\mathrm{mid}} \le b \le 2 X^{0.25004},
  \qquad
  b \le G \le C_G b^{1.01}.
\end{equation}
With $W_1 = q J_0$ and $k := \Pow(b^{0.2})$, define three nested zero-aligned rank grids:

\begin{center}
\small
\begin{tabular}{@{}l l l@{}}
\toprule
Unit & Width in ranks & Constituents \\
\midrule
Piece (base interval) & $W_1 = q J_0$ & $1$ base interval ($f = 1$) \\
Segment & $w := q b$ & $b / J_0$ pieces \\
Stage & $w_{\mathrm{stg}} := k w = k q b$ & $k := \Pow(b^{0.2})$ segments \\
\bottomrule
\end{tabular}
\end{center}

Even segments ($t \in \{0, 2, \ldots, k - 2\}$) and odd segments ($t \in \{1, 3, \ldots, k - 1\}$) of each stage use disjoint real-color pools of size $P := \lceil C_P a q \rceil$, reused across stages via Mode~I departure designations (Lemma~\ref{lem:adv-departure}). Thus each active segment $t \le k - 3$ is immediately followed by a segment $t + 1$ inactive for its parity, hosting one simultaneous two-cut vote (Lemma~\ref{lem:tight-voting-cuts}) for all $b / J_0$ pieces of segment~$t$; contested stars in $t \in \{k - 2, k - 1\}$ have no later same-parity segment and remain pending until departure (Algorithm~\ref{alg:tlg-multi-piece}).

\begin{algbox}{alg:tlg-multi-piece}{Multi-piece bounded-delay vote for a single middle band ($f = 1$)}
\AlgInput{Shared physical rank process $E_{\mathrm{phys}}$ (cap $4X$); scales $b, G$ obeying~\eqref{eq:tlg-vote-params}; $k = \Pow(b^{0.2})$, $W_1 = q J_0$, $w = q b$, $w_{\mathrm{stg}} = k w$, $\ell_{\mathrm{mv}} = 100 J$; static directed code $\{A_z\} \subseteq [P]$ (Lemma~\ref{lem:adv-dircode}(1), $P = \lceil C_P a q \rceil$); disjoint parity palettes $[P]_{\mathrm{even}}, [P]_{\mathrm{odd}}$; private $64a$-color piece-crossing palettes and $16a$-color inter-stage palettes; four distinct residues $r_{\pi, 1}, r_{\pi, 2} \in \{0, \ldots, Q_{\mathrm{res}} - 1\}$ ($\pi \in \{0, 1\}$).}
\AlgState{Aligned Mode~I stages $s \in \{0, \ldots, k_{\mathrm{stg}} - 1\}$ ($h_s = s w_{\mathrm{stg}}$, $k_{\mathrm{stg}} = \lceil 4X / w_{\mathrm{stg}} \rceil$, overlap $\ell_{\mathrm{mv}}$, capacity $M_s = \min(n, \lfloor 4n\, 2^{-h_s} \rfloor)$, price $\delta = \lceil C_\delta a k b / J \rceil$, single pool $[P]_{\mathrm{even}} \sqcup [P]_{\mathrm{odd}}$); per-vertex missed designations, current-stage disqualifications, and active-segment locks; permanent current-rank certificates (Lemma~\ref{lem:tight-current-cert}); three deterministic filters per parity.}
\AlgOutput{Deterministic irrevocable forest assignment of every routed copy $x \to y$ with $b \le \lambda < G$ and unequal fixed piece strings $z_x \neq z_y$.}
\AlgRuleSep
\AlgLine{\label{line:tlg-mp-arr}\kw{on arrival of} routed copy $e = (x \to y)$ with $b \le \lambda < G$ \kw{do}}
\begin{algblock}
  \AlgLine{install permanent symmetric physical link $|r_x - r_y| \le D_{\mathrm{disp}} := \lceil C_{\mathrm{ph}} G \rceil$}
  \AlgLine{\label{line:tlg-mp-pc}\kw{if} $x, y$ lie in distinct $W_1$-pieces $[m W_1, (m+1) W_1)$ \kw{then} assign first color unused at $x$ in $x$'s piece's private $64a$-color palette \kw{and return}}
  \AlgLine{\label{line:tlg-mp-stg}\kw{if} $x, y$ lie in distinct stages \kw{then} assign from the lower stage's private $16a$-color crossing palette (mandatory departure on exhaustion, Lemma~\ref{lem:adv-departure}(4)) \kw{and return}}
  \AlgLine{let $s$ be the unique nominal stage, $I$ the common $W_1$-piece, $t \in \{0, \ldots, k - 1\}$ its segment index in stage $s$, and $\pi := t \bmod 2$; let $\hat z_x, \hat z_y \in \{0, 1\}^{L_{\mathrm{bit}}}$ be the padded piece strings ($\hat z_x \neq \hat z_y$)}
  \AlgLine{\label{line:tlg-mp-menu}form pre-filter menu $\mathcal{M}_0 \subseteq [P]_\pi$ by starting from $A_{\hat z_y} \setminus A_{\hat z_x}$ and removing at each $v \in \{x, y\}$: (a)~earlier missed stage designations, (b)~current-stage disqualifications, (c)~colors whose local stage-$s$ tree meets the departure set, and (d)~colors locked at $v$ in parity $\pi$}
  \AlgLine{\label{line:tlg-mp-filt}apply the three deterministic filters to $\mathcal{M}_0$ (menu floor $p := a q$, each deleting $\le |\mathcal{M}_0|/8$): per-segment and per-stage Posterior Star Filters (Theorem~\ref{thm:adv-psf}, $M = 2$, immediate certification) and per-segment bounded-delay filter (Theorem~\ref{thm:tight-bounded-delay}(1), $L = \lceil b^{3/2} \rceil$, $M = 2$, $h = 64a$)}
  \AlgLine{\label{line:tlg-mp-pick}assign the smallest surviving color $c \in \mathcal{M}'$; lock $c$ at $x$ on both roles through the end of segment $\min(t + 1, k - 1)$ (until stage end if $t \ge k - 2$); record $e$ immediately in physical batch $(I, y, c)$}
  \AlgLine{verify stage excess $\excop_s(S) \le \frac{1}{4}\delta |S|$; update stage-$s$ departure maximizer and Hall designations (Lemma~\ref{lem:adv-departure}), freezing any local tree meeting the departure set}
\end{algblock}
\AlgLine{\label{line:tlg-mp-clean}\kw{during} shared unit-round rank cleanup (Algorithm~\ref{alg:adv-clock}) \kw{do}}
\begin{algblock}
  \AlgLine{at each unit step, certify any uncertified $u \to z$ reaching $r_u = r_z < 4X$ inside its piece (Lemma~\ref{lem:tight-current-cert}); at each piece top, apply direct bars (Lemma~\ref{lem:tight-voting-cuts}(1)) and hold contested stars pending}
  \AlgLine{\label{line:tlg-mp-cuts}for each stage $s$ and segment $t \in \{0, \ldots, k - 3\}$ (parity $\pi = t \bmod 2$) whose top $e_t := h_s + (t + 1) w$ satisfies $e_t + w \le 4X$, set $s_0$ (resp.\ $z_2$) to be the smallest integer $\equiv r_{\pi, 1}$ in $[e_t + \lceil w/6 \rceil, e_t + \lfloor w/3 \rfloor]$ (resp.\ $\equiv r_{\pi, 2}$ in $[e_t + \lceil 2w/3 \rceil, e_t + \lfloor 5w/6 \rfloor]$); iterate until no new addition or rank demand arises:}
  \begin{algblock}
    \AlgLine{stabilize physical links and $s_0$ earlier-peer pressure ($C_2^{\mathrm{cut}} = Y$), run $s_0$ peeling on newly crossing vertices (Lemma~\ref{lem:tight-voting-cuts}(1)), elect provisional winners, bar all other early children, and disable any provisional winner with certification delay $> L$}
    \AlgLine{register each newly crossing vertex's frozen row of short-certified provisional wins at $z_1 := s_0$, and advance the second-cut monotone closure $(U_{\mathrm{proc}}, S_{\mathrm{proc}})$ at $(s_0, z_2)$ with $K_{\mathrm{row}} := Y$ (Lemma~\ref{lem:tight-voting-cuts}(2))}
  \end{algblock}
  \AlgLine{upon stabilization, run post-stabilization peeling on $(S_{\mathrm{new}}, U_{\mathrm{new}})$ (barring rejected items; releasing approved items for use once both endpoints enter segment $t + 2$); expire locks of segment $t$ at rank $e_t + w$}
\end{algblock}
\end{algbox}

\begin{lemma}[Multi-piece bounded-delay vote]\label{lem:tight-multi-piece-vote}
Fix constants $\delta_{\mathrm{vote}} \in (0, 0.4499]$ and $C_G, C_{\mathrm{str}} \ge 1$. There exist $C_{\mathrm{ph}}, C_\delta, C_P \ge 1$ and $X_0 \ge 2$ depending only on $(\delta_{\mathrm{vote}}, C_G, C_{\mathrm{str}})$ such that for all $X \ge X_0$, all integers $2 \le a \le X^{\delta_{\mathrm{vote}}}$ (no bound $a \le b^{0.0001}$ is required), and all power-of-two $b$ and real $G$ obeying~\eqref{eq:tlg-vote-params}, the following holds on the shared rank process $E_{\mathrm{phys}}$ of Lemma~\ref{lem:adv-clock} (cap $4X$, all copies retained, allowing arbitrary concurrent observed-history routing, monotone rank demands, and interleaved external procedures). Suppose a routed substream of directed copies $x \to y$ ($r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}}$) obeys $b \le \lambda < G$ and, whenever $x, y$ share an aligned $W_1$-piece $[m W_1, (m+1) W_1)$, equips each $v \in \{x, y\}$ with a binary string $z_v$ of length at most $\lfloor C_{\mathrm{str}} a q \rfloor$---determined before any applicable use and immutable throughout that piece---with $z_x \neq z_y$. For any four distinct residues $r_{\pi, 1}, r_{\pi, 2} \in \{0, \ldots, Q_{\mathrm{res}} - 1\}$ ($\pi \in \{0, 1\}$), Algorithm~\ref{alg:tlg-multi-piece} is a deterministic online procedure using $O(a q)$ real colors total (implied constant independent of $n, a, b, G$, covering piece and inter-stage crossings; the piece-crossing palette may be omitted if diverted upstream) such that, prior to any putative rank $4X$ or stage capacity overflow:
\begin{enumerate}
  \item \emph{(Forest legality and menus.)} Every routed copy receives a permanent color (with $|\mathcal{M}_0| \ge p = a q$ and $|\mathcal{M}'| \ge 5p / 8 \ge 1$ on every main assignment), and every assigned real color forms a forest globally at all times.
  \item \emph{(Physical links.)} Every routed copy carries a permanent symmetric link $|r_u - r_v| \le D_{\mathrm{disp}} = \lceil C_{\mathrm{ph}} G \rceil$ (or any smaller existing allowance).
  \item \emph{(Cut placement, Mode~I closure, and rank volume.)} All permanent first- and second-cut levels lie in $\bigcup_{\pi, j} (r_{\pi, j} + Q_{\mathrm{res}} \Z)$ and are pairwise distinct integers ($m_{\mathrm{cut}} \le 1$). Every Mode~I stage $s$ obeys $\excop_s(S) \le \frac{1}{4}\delta |S|$ for all $S \subseteq V$ (i.e.\ \eqref{eq:adv-mode1-hyp} with $R_\delta = 1, \beta_s = 0$). Whenever all recorded non-physical demands are satisfied (in particular after frozen completion), permanent links and departure floors incur non-physical rank-volume charge at most $O(2^{-100 J}) F_{\mathrm{vol}} + o(n)$, and any family of invocations assigned pairwise disjoint $4$-tuples of residues modulo $Q_{\mathrm{res}}$ has combined cut multiplicity $m_{\mathrm{cut}} \le 1$ and combined cut rank-volume charge at most
  \begin{equation}\label{eq:tlg-vote-cutvol}
    \left(\frac{4}{Y} + \frac{14}{3 Y}\right) F_{\mathrm{vol}} = o(F_{\mathrm{vol}}).
  \end{equation}
  In particular, one invocation has total non-physical charge $o(F_{\mathrm{vol}}) + o(n)$, and all guarantees hold deterministically against all interleaved external randomness and continuations.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Geometry, divisibilities, physical links, and preliminary crossings.}
Write $A := A_{\mathrm{bd}} = 64a$. Since $b, q, J_0, Q_{\mathrm{res}}$ are powers of two with $b \ge \frac{1}{2} H_{\mathrm{mid}} \ge \frac{1}{2} J^{10^8} > 2 J_0$ for large $X$, both $b / J_0 \ge 2$ and $k = \Pow(b^{0.2}) \ge 2$ are powers of two ($k$ even), so $W_1 \mid w \mid w_{\mathrm{stg}}$ and each stage has $k / 2$ even and $k / 2$ odd segments. By $b \le 2 X^{0.25004}$, $k < 2 b^{0.2}$, and $q \le 2 \sqrt{X / J}$,
\begin{equation}\label{eq:tlg-stage-width}
  k b \le 2 b^{1.2} \le 2 \cdot (2 X^{0.25004})^{1.2} = O\bigl(X^{0.300048}\bigr),
  \qquad
  w_{\mathrm{stg}} = k q b = O\bigl(X^{0.800048} J^{-1/2}\bigr) \ll 4X,
\end{equation}
so $1 \le k_{\mathrm{stg}} = \lceil 4X / w_{\mathrm{stg}} \rceil \le 8X / (k q b)$ for large $X$.

On Line~\ref{line:tlg-mp-pc}, a copy $x \to y$ crossing $(m + 1) W_1$ takes the first color unused at $x$ from $[m W_1, (m + 1) W_1)$'s $64a$ private colors. By Lemma~\ref{lem:adv-clock}(2), at most $64a$ copies incident to $x$ straddle $(m + 1) W_1$, so a color exists; each color has outdegree $\le 1$, strictly increasing pre-insertion ranks along arcs, and strictly decreasing arrival times along paths, giving a global forest. Total cost is $64a \lceil 4X / W_1 \rceil = O(a q)$.

On Line~\ref{line:tlg-mp-stg}, a remaining copy $x \to y$ spanning distinct stages uses the lower stage's $16a$-color palette (mandatory departure on exhaustion, Lemma~\ref{lem:adv-departure}(4), $R_\delta = 1$), costing $16a k_{\mathrm{stg}} = O(a X / (k q b)) = O(a q J / (k b)) = o(a q)$ colors (as $X / q \le q J$ and $J = O(b^{10^{-8}}) = o(k b)$). Every surviving copy lies in one $W_1$-piece $I \subseteq [h_s, h_{s+1})$ and one Mode~I stage, which must be $s$ or $s - 1$ (since $h_{s-1} + \ell_{\mathrm{mv}} < h_s \le r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}} < h_{s+1}$). It cannot be $s - 1$, as $r_x^{\mathrm{pre}}, r_y^{\mathrm{pre}} \in [h_s, h_s + \ell_{\mathrm{mv}})$ would force $\lambda < \ell_{\mathrm{mv}} = 100 J < \frac{1}{2} H_{\mathrm{mid}} \le b$. Thus $x, y$ share nominal stage $s$, segment $t \in \{0, \ldots, k - 1\}$ (parity $\pi = t \bmod 2$), and piece $I$.

Since routed gaps lie in $[b, G) \subseteq [b, \lceil G \rceil)$ and $r_{\max} \le 4X$, Lemma~\ref{lem:adv-clock}(5a) bounds every vertex's incident routed degree by
\begin{equation}\label{eq:tlg-band-deg}
  \Delta_{\mathrm{band}} \le 64a (4X + 1)\, 2^{\lceil G \rceil},
  \qquad
  \ln(2 + \Delta_{\mathrm{band}}) \le C_g (G + J) = O(G),
\end{equation}
for an absolute constant $C_g$ (using $a \le X$ and $J \le (2b)^{10^{-8}} = o(G)$), needing no ambient degree ceiling; upstream filtering only shrinks the routed subgraph. For a large constant $C_{\mathrm{ph}} \ge 1$, imposing permanent links $|r_x - r_y| \le D_{\mathrm{disp}} := \lceil C_{\mathrm{ph}} G \rceil$ (or keeping any smaller existing allowance) incurs charge
\begin{equation}\label{eq:tlg-link-vol}
  2^{1 - D_{\mathrm{disp}}} \Delta_{\mathrm{band}}\, F_{\mathrm{vol}}
  \le 2^{-\Omega(G)}\, F_{\mathrm{vol}}
  \le 2^{-100 J}\, F_{\mathrm{vol}}
\end{equation}
by Lemma~\ref{lem:adv-clock}(4c) (as $G \ge b \ge \frac{1}{2} J^{10^8} \gg 100 J$), proving~(2).

\paragraph{Directed code, locks, and role separation.}
Encode each string $z$ of length $\le \lfloor C_{\mathrm{str}} a q \rfloor$ injectively as $\hat z \in \{0, 1\}^{L_{\mathrm{bit}}}$ by prepending its length in $\lceil \log_2(\lfloor C_{\mathrm{str}} a q \rfloor + 1) \rceil$ bits and zero-padding to
\[
  L_{\mathrm{bit}} := \lfloor C_{\mathrm{str}} a q \rfloor + \lceil \log_2(\lfloor C_{\mathrm{str}} a q \rfloor + 1) \rceil \le 2 C_{\mathrm{str}} a q
\]
(for large $X$), preserving $z_x \neq z_y \implies \hat z_x \neq \hat z_y$ and immutability on $I$. On $[P]$ ($P = \lceil C_P a q \rceil$, reused on both parities and all pieces/stages), $C_P \ge 256 C_{\mathrm{str}}$ yields $L_{\mathrm{bit}} + \log_2 2 \le 2 C_{\mathrm{str}} a q + 1 \le P / 64$ for large $X$, so Lemma~\ref{lem:adv-dircode}(1) ($N_{\mathrm{dom}} = 1$) gives static subsets $\{A_{\hat z}\} \subseteq [P]$ with $|A_{\hat z'} \setminus A_{\hat z}| \ge P / 8$ for all $\hat z \neq \hat z'$.

Because $\hat z_v$ is immutable on $I$, $v$ may issue $c \in [P]_\pi$ only if $c \notin A_{\hat z_v}$ and receive $c$ only if $c \in A_{\hat z_v}$, keeping roles disjoint throughout $I$. Issuing $c$ in active segment $t$ (Line~\ref{line:tlg-mp-pick}) locks $c$ at $x$ on \emph{both} roles through segment $\min(t + 1, k - 1)$ (retained even if later disqualified). Hence:
\begin{itemize}
  \item no vertex issues $c \in [P]_\pi$ twice in one active segment $t$, nor acts in $c$ on either role during $t$ or $t + 1$ after issuing it;
  \item during active segment $t$ of parity $\pi$, locks from segments $\le t - 2$ expired at $h_s + t w$, so every color locked at $v$ in $[P]_\pi$ was issued by $v$ in segment $t$;
  \item every routed issue $v \to y$ in segment $t$ lies inside $[h_s + t w, h_s + (t + 1) w)$ with gap $\ge b$, placing all $b$ initial charged boundaries inside segment $t$; Lemma~\ref{lem:adv-clock}(3b) ($g = b$, $j_e = 1$, $L_{\mathrm{int}} = w = q b$) bounds $v$'s issues in segment $t$---and thus exclusion set~(d)---by $A w / b = 64 a q$ (and across the stage by $A k q / 2 \le 64 a k q$).
\end{itemize}
Because $f = 1$, each piece's raw domain is all of $[P]_\pi$ (rate $1$), so no future label is ever consulted to fix a role in $I$.

\paragraph{Crossings, two-cut adjudication, and global acyclicity.}
In each piece $I$ and color $c \in [P]_\pi$, role disjointness and issuer locking satisfy the preamble of Lemma~\ref{lem:tight-voting-cuts} (receivers are not locked and may keep receiving in $I$). At $I$'s top, Lemma~\ref{lem:tight-voting-cuts}(1) contracts entering parts into directed stars: late children are permanently barred for stage $s$; if a star has no early child, its center $y$ keeps the acting role in later pieces of segment $t$ (and may later issue $c$, since it has not issued $c$ in $t$); if it has an early child, $y$ is permanently barred for stage $s$ and the part waits pending segment $t$'s vote. Across $[P]_\pi$, each vertex incurs $\le 64a$ direct losses per piece, and each center has $\le 64a$ early children per piece.

For stage $s$ and active segment $t \in \{0, \ldots, k - 3\}$ ($\pi = t \bmod 2$) with $e_t := h_s + (t + 1) w$ and $e_t + w \le 4X$, the inactive interval $[e_t, e_t + w)$ lies inside $[h_s, h_{s+1})$ and below $4X$. Since $w = q b \ge \frac{1}{2} q J^{10^8} \ge X^{0.5 - o(1)}$ and $Q_{\mathrm{res}} = \Pow(J^6) = o(w)$, both $[e_t + \lceil w/6 \rceil, e_t + \lfloor w/3 \rfloor]$ and $[e_t + \lceil 2w/3 \rceil, e_t + \lfloor 5w/6 \rfloor]$ hold at least $w / 6 - 3 \ge Q_{\mathrm{res}}$ integers for large $X$, so $s_0$ and $z_2$ on Line~\ref{line:tlg-mp-cuts} exist and satisfy
\begin{equation}\label{eq:tlg-cut-gaps}
  s_0 - e_t \ge \frac{w}{6}, \qquad
  z_2 - s_0 \ge \frac{w}{3}, \qquad
  (e_t + w) - z_2 \ge \frac{w}{6}.
\end{equation}
Since $D_{\mathrm{disp}} / w = O(b^{0.01} / q) = O(X^{0.0025004 - 0.5 + o(1)}) = o(1)$, we have $s_0 - e_t > 2 D_{\mathrm{disp}}$. Within parity $\pi$, the intervals $[e_t, e_t + w)$ are pairwise disjoint, and the four classes $r_{\pi, j} + Q_{\mathrm{res}} \Z$ are pairwise disjoint, so all cut levels (and those of any family using disjoint $4$-tuples modulo $Q_{\mathrm{res}}$) are pairwise distinct integers ($m_{\mathrm{cut}} \le 1$).

Take segment $t$'s voting interval to be all $b / J_0$ of its pieces. Since no vertex issues $c$ twice in $t$, the physical batches $(I, y, c)$ (including uncontested stars and nonvoters), completed with singletons, partition $V$ in each $c \in [P]_\pi$. By Lemma~\ref{lem:tight-voting-cuts}(1a) and $s_0 - e_t > 2 D_{\mathrm{disp}}$, once a contender reaches $s_0$ after links and first-cut pressures stabilize, every competing issuer and its star's center have cleared the piece top, finalizing all voters, certificates, and direct bars. Peeling at $s_0$ elects each contested star's first early child as provisional winner (never replaced, barring all other early children); any provisional winner with issuer certification delay $> L := \lceil b^{3/2} \rceil$ is disabled without replacement. Each vertex crossing $s_0$ freezes one row of all its short-certified provisional wins in segment $t$ (including items whose trees were already disabled/frozen) together with each star's other early children as losers; every sibling either crossed $s_0$ earlier, lies in the current cohort, or lies strictly below $s_0$ (so loses), giving non-retroactivity~(ii) of Lemma~\ref{lem:tight-voting-cuts}(2) at $z_1 := s_0$ (losers in $S_{\mathrm{old}}$ already had rank $\ge s_0$). Line~\ref{line:tlg-mp-cuts} stabilizes both $s_0$ and $(s_0, z_2)$ before peeling $(S_{\mathrm{new}}, U_{\mathrm{new}})$. Since $s_0 < z_2 < e_t + w$ and locks expire at $e_t + w$, both tests finish before segment $t + 2$; segments $t \in \{k - 2, k - 1\}$ (or $e_t + w > 4X$) stay pending until stage end.

For global forest legality in~(1): inside stage $s$ and each $c \in [P]_\pi$, eligible entrants start as isolated singletons (sole acting vertices) while ineligible entrants cannot act. By induction across segments and pieces, every unfrozen local color-$c$ tree has at most one acting vertex: uncontested stars keep their center; contested stars stay barred until their vote releases at most one approved short-certified winner; disabled, pending, barred, and departure-meeting trees stay frozen. Exclusions~(a)--(d) ensure every assignment joins two distinct unfrozen trees at their sole acting vertices. Across stages, Lemma~\ref{lem:adv-departure}(2)--(3) designates at most one representative per entire local tree (including disabled/pending ones), so with the private palettes every real color is a global forest.

\paragraph{The four cost estimates.}
Fix $p := a q$ (independent of $C_\delta, C_P$). Up to a putative first menu shortage, Line~\ref{line:tlg-mp-filt} receives $|\mathcal{M}_0| \ge p$ colors; the three deterministic filters delete $\le |\mathcal{M}_0|/8$ each, leaving $|\mathcal{M}'| \ge \frac{5}{8}|\mathcal{M}_0| \ge 1$ (pathwise against all external continuations). On each parity $\pi \in \{0, 1\}$:
\begin{enumerate}
  \item \emph{Physical star excess.} Apply Theorem~\ref{thm:adv-psf} per active segment ($D_{\mathrm{seg}} := 64 a q$) and per stage ($D_{\mathrm{stg}} := 64 a k q$), both with $M := 2$ and \emph{immediate} recording/certification in batch $(I, y, c)$ (separate from voting certificates; batches have distinct issuers, and each earlier spoke at $y$ belongs to at most one offered color; in the per-stage instance a vertex may issue a color in multiple segments, always in distinct batches). By~\eqref{eq:adv-psf}, \eqref{eq:tlg-band-deg}, and $p = a q$,
  \begin{equation}\label{eq:tlg-psf-prices}
  \begin{aligned}
    L_{\mathrm{phys,seg}}
      &:= \left\lceil C_{\mathrm{psf}}\!\left(a + \frac{2 a D_{\mathrm{seg}}}{a q}
          + \frac{C_g (G + J)}{\ln 2}\right)\right\rceil
        = O(a + G), \\
    L_{\mathrm{phys,stg}}
      &:= \left\lceil C_{\mathrm{psf}}\!\left(a + \frac{2 a D_{\mathrm{stg}}}{a q}
          + \frac{C_g (G + J)}{\ln 2}\right)\right\rceil
        = O(a + G + a k).
  \end{aligned}
  \end{equation}
  At $s_0$ with $C_2^{\mathrm{cut}} := Y$, Lemma~\ref{lem:tight-voting-cuts}(1b) limits every vertex (above or below $s_0$) to at most $(Y + 2) L_{\mathrm{phys,seg}} + 1 = O(Y(a + G))$ gross first-cut losses in segment $t$ (including losses to later-disabled/barred provisional winners and unfinished second-cut decisions).

  \item \emph{Bounded-delay excess and long-winner exclusions.} On each active segment $t$, Theorem~\ref{thm:tight-bounded-delay} applies with $b, G$, $D := D_{\mathrm{seg}} = 64 a q \le X^2$ ($C_a = 1$, $C_D = 2$, $C_0 = C_{\mathrm{ph}}$, $C_g$ from~\eqref{eq:tlg-band-deg}), $p = a q$, $L := \lceil b^{3/2} \rceil$, $M := 2$, and $h := A = 64a$: (H1)--(H4) follow from Lemma~\ref{lem:adv-clock}(1)--(2), \eqref{eq:tlg-band-deg} and links $D_{\mathrm{disp}}$, unique batches $(I, y, c)$ with distinct issuers and $\le 1$ offered option per earlier spoke, and Lemma~\ref{lem:tight-current-cert} halting at piece tops and $4X$. Every early child certifies by its piece top (Lemma~\ref{lem:tight-current-cert}(1)), and each batch has $\le 64a$ early children, so~\eqref{eq:tv-bd-bound} gives $I(S, U) \le L_* |S| + B_* |U|$ on all prefixes, loser sets $S$, and registered short-winner row sets $U$, with
  \begin{equation}\label{eq:tlg-bd-prices}
  \begin{aligned}
    L_* &:= \left\lceil C_{\mathrm{bd}} a\!\left(1 + \frac{L + G}{b}
            + \frac{J}{\ln 2}\right)\right\rceil
          = O(a \sqrt{b}), \\
    B_* &:= \left\lceil C_{\mathrm{bd}} a\!\left(1 + \frac{G + J}{\ln 2}
            + a\!\left(1 + \frac{2 D_{\mathrm{seg}}}{a q}\right)\right)\right\rceil
          = O\bigl(a(G + a)\bigr),
  \end{aligned}
  \end{equation}
  using $L / b = O(\sqrt{b})$, $G / b = O(b^{0.01})$, $J = O(b^{10^{-8}})$, and $D_{\mathrm{seg}} / (a q) = 64$ (the $a^2$ term matters when $a > G$).

  In Lemma~\ref{lem:tight-voting-cuts}(2) at $(s_0, z_2)$ with $K_{\mathrm{row}} := Y \ge 16$, every loser (processed or not, even if approved before its crossing) joins $< 8 L_* = O(a \sqrt{b})$ approved items of processed rows, and every processed row has $< (Y + 4) B_* = O(Y a (G + a))$ barred items. Since all issues and certifications of segment $t$ stay in $[h_s + t w, h_s + (t + 1) w)$ below $4X$, Theorem~\ref{thm:tight-bounded-delay}(3) limits disabled long provisional winners (delay $> L$) per vertex in segment $t$ to
  \begin{equation}\label{eq:tlg-long-dis}
    \frac{(A + 1) w}{L}
    \le \frac{65 a q b}{b^{3/2}}
    = \frac{65 a q}{\sqrt{b}}.
  \end{equation}
  By~\eqref{eq:tlg-cut-gaps} and~\eqref{eq:tlg-bd-prices}, for large $X$ ($a \le X$, $G \le C_G X^{0.26}$, $q b \ge X^{0.5 - o(1)}$),
  \[
    \frac{B_*}{3 L_*}\, 2^{-(z_2 - s_0)}
    \le B_*\, 2^{-w / 3}
    = O(X^2)\, 2^{-q b / 3}
    \le \frac{1}{Y} = \frac{1}{K_{\mathrm{row}}}.
  \]

  \item \emph{Stage-wide local-tree excess.} Set
  \begin{equation}\label{eq:tlg-delta}
    \delta := \left\lceil \frac{C_\delta a k b}{J} \right\rceil.
  \end{equation}
  At any prefix of stage $s$ (including right after Line~\ref{line:tlg-mp-pick}), apply Lemma~\ref{lem:tight-voting-cuts}(3) to $[P]_\pi$: parity $\pi$ has $k b / (2 J_0)$ pieces ($\le A k b / (2 J_0) = O(a k b / J)$ direct losses/vertex) and $k / 2$ active segments ($< 8 L_* = O(a \sqrt{b})$ approved-winner losses/vertex each; omitted segments add $0$), so $B_{\mathrm{rem}} = O(a k b / J + a k \sqrt{b})$. With $B_{\mathrm{leaf}} = L_{\mathrm{phys,stg}}$ in~\eqref{eq:tv-star-proj}, every $S \subseteq V$ satisfies
  \[
    \excop_{s, \pi}(S)
    \le O\!\left(\frac{a k b}{J} + a k \sqrt{b} + a + G + a k\right) |S|
    = O\!\left(\frac{a k b}{J}\right) |S|,
  \]
  as $J = O(b^{10^{-8}}) = o(\sqrt{b})$ and $G J / (a k b) = O(J b^{-0.19}) = o(1)$. Summing over $\pi \in \{0, 1\}$ gives $\excop_s(S) \le \frac{1}{4}\delta |S|$ for large $C_\delta$ (independent of $C_P$).

  \item \emph{Menu-size guarantee.} At a putative first shortage on Line~\ref{line:tlg-mp-menu}, $|A_{\hat z_y} \setminus A_{\hat z_x}| \ge P / 8$, and exclusions~(a)--(d) at each $v \in \{x, y\}$ are bounded from earlier settled states:
  \begin{itemize}
    \item \emph{(a) Earlier misses:} each stage $s' < s$ adds $\le \delta$ misses at $v$ across $[P]_{\mathrm{even}} \sqcup [P]_{\mathrm{odd}}$ (Lemma~\ref{lem:adv-departure}(2)), totaling
    \[
      k_{\mathrm{stg}} \delta
      \le \frac{8 X}{k q b} \cdot \frac{2 C_\delta a k b}{J}
      = \frac{16 C_\delta a X}{q J}
      \le 16 C_\delta a q
    \]
    (using $X / J \le q^2$ and $C_\delta a k b / J \ge 1$), subtracted directly from $[P]_\pi$ with no cross-stage permutation veto.
    \item \emph{(d) Locks:} at most $64 a q$ colors in $[P]_\pi$.
    \item \emph{(b)--(c) Within-stage exclusions:} summing the departure veto ($< \delta$, Lemma~\ref{lem:adv-departure}(1)), direct losses ($O(a k b / J) \le \delta$), gross first-cut losses ($O(k Y (a + G))$), second-cut barred winners ($O(k Y a (G + a))$), and disabled long winners ($O(k a q / \sqrt{b})$ from~\eqref{eq:tlg-long-dis}) over $k / 2$ active segments yields
    \begin{equation}\label{eq:tlg-menu-excl}
      O\!\left(\delta + k Y (a + G) + k Y a (G + a) + \frac{k a q}{\sqrt{b}}\right)
      = O\!\left(\delta + k Y a G + k Y a^2 + \frac{k a q}{\sqrt{b}}\right)
      = o(a q).
    \end{equation}
    Indeed, dividing by $a q$ via~\eqref{eq:tlg-stage-width}, $G \le C_G b^{1.01}$, $b \le 2 X^{0.25004}$, $k < 2 b^{0.2}$, and $a \le X^{\delta_{\mathrm{vote}}}$:
    \begin{align*}
      \frac{\delta}{a q} &= O\!\left(\frac{C_\delta k b}{J q}\right)
                          = O\bigl(C_\delta X^{0.300048 - 0.5 + o(1)}\bigr) = o(1), \\
      \frac{k Y G}{q} &= O\!\left(\frac{Y b^{1.21}}{q}\right)
                       = O\bigl(Y X^{0.3025484 - 0.5 + o(1)}\bigr) = o(1), \\
      \frac{k Y a}{q} &= O\bigl(Y X^{\delta_{\mathrm{vote}} + 0.050008 - 0.5 + o(1)}\bigr)
                       = O\bigl(Y X^{\delta_{\mathrm{vote}} - 0.449992 + o(1)}\bigr) = o(1), \\
      \frac{k}{\sqrt{b}} &< 2 b^{-0.3} = o(1),
    \end{align*}
    with the third line uniform over $\delta_{\mathrm{vote}} \le 0.4499 < 0.449992$.
  \end{itemize}
\end{enumerate}

\paragraph{Acyclic constant hierarchy, color count, and rank volume.}
Fix constants in strict acyclic order: $C_g, C_{\mathrm{ph}}$ (from $\delta_{\mathrm{vote}}, C_G$); $p = a q$, $M = 2$; $C_{\mathrm{psf}}$ (Theorem~\ref{thm:adv-psf}) and $C_{\mathrm{bd}}$ (Theorem~\ref{thm:tight-bounded-delay}(1)); $C_\delta \ge 32$ enforcing $\excop_s(S) \le \frac{1}{4}\delta |S|$ (hence $A k b / (2 J_0) \le 32 a k b / J \le \delta$); $C_P := \max\{256 C_{\mathrm{str}},\, 1024 C_\delta,\, 4096\}$; and $X_0$ large enough that all asymptotics above hold, \eqref{eq:tlg-menu-excl} is $\le a q \le P / 64$, and $Y \ge 16$. Each endpoint removes $\le (16 C_\delta + 64 + 1) a q \le (3/64) P$ colors, leaving $|\mathcal{M}_0| \ge P / 8 - 2 \cdot (3 P / 64) = P / 32 \ge a q = p$ and $|\mathcal{M}'| \ge 5p / 8 \ge 1$, completing~(1). Total real colors are $2 P + O(a q) + o(a q) = O(a q)$, independent of $n, a, b, G$.

For~(3), whenever all recorded non-physical demands hold:
\begin{itemize}
  \item physical links cost $\le 2^{-100 J} F_{\mathrm{vol}}$ by~\eqref{eq:tlg-link-vol};
  \item by Lemma~\ref{lem:adv-volume}(1a) (\eqref{eq:adv-vol-mode1}, $R_\delta = 1$, $\ell_{\mathrm{mv}} = 100 J$, $\beta_s = 0$, $P_{\mathrm{all}} = 2 P$), departure floors cost at most $4 \cdot 2^{-100 J} F_{\mathrm{vol}} + 8 k_{\mathrm{stg}} (1 + 2 P / \delta) 2^{-3 w_{\mathrm{stg}} - 400 J} n = 4 \cdot 2^{-100 J} F_{\mathrm{vol}} + o(n)$ (the additive term is $0$ since $\beta_s = 0$);
  \item across any family of invocations with pairwise disjoint residue $4$-tuples modulo $Q_{\mathrm{res}}$, all first cuts ($C_2^{\mathrm{cut}} = Y$) and all second cuts ($K_{\mathrm{row}} = Y$, $(B_*/(3 L_*)) 2^{-(z_2 - s_0)} \le 1/Y$) have $m_{\mathrm{cut}} \le 1$, so Lemma~\ref{lem:tight-voting-cuts}(1c) and~(2) yield~\eqref{eq:tlg-vote-cutvol}. \qedhere
\end{itemize}
\end{proof}

\begin{remark}[Single-domain simplification and offline filter laws]\label{rem:tlg-vote-note}
At $f = 1$ (sufficient since Theorem~\ref{thm:tight-two-release} handles unequal headers below $F_*$), $[P]_\pi$ is a single rate-$1$ domain, so earlier misses $k_{\mathrm{stg}} \delta \le 16 C_\delta a q$ subtract directly from $P / 64$ without Lemma~\ref{lem:adv-ovl-inventory}. Moreover, the three filters of Algorithm~\ref{alg:tlg-multi-piece} are deterministic online maps whose proofs invoke Lemma~\ref{lem:adv-reweight} only offline on hypothetical losing trees, leaving all concurrent probability laws untouched.
\end{remark}

\subsection{The combined outer-gap trial}\label{subsec:tlg-combined}

\paragraph{Compatible concurrent small-gap procedure.}
Fix a volume margin $\gamma_{\mathrm{out}} \in (0, 1/8)$, a power-of-two modulus $M_0 \ge 2$, and a residue class $R_{\mathrm{out}} := r_{\mathrm{out}} + M_0 \Z$ (e.g.\ $M_0 := 2$, $R_{\mathrm{out}} := 1 + 2\Z$, leaving $2\Z$ free). Call an online randomized procedure $\mathcal{A}_{\mathrm{in}}$ with parameters $C_{\mathrm{in}}, \gamma_{\mathrm{in}}, \eta_{\mathrm{in}} \ge 0$ and $p_{\mathrm{fail}}^{\mathrm{in}} \in [0, 1]$ a \emph{compatible concurrent small-gap procedure} if, for fixed ceilings $(n, a)$:
\begin{enumerate}
  \item[\textup{(S1)}] \emph{(Palette and forest legality.)} $\mathcal{A}_{\mathrm{in}}$ permanently colors every arriving copy $e = uv$ with $0 \le |r_u^{\mathrm{pre}} - r_v^{\mathrm{pre}}| < g_0$ (including $\lambda = 0$, with its own tie-breaking) from $C_{\mathrm{in}}$ real colors disjoint from all outer-gap palettes, and every assigned color forms a global forest on every realization avoiding its pathwise stopped failures.
  \item[\textup{(S2)}] \emph{(Shared clock and separated cuts.)} $\mathcal{A}_{\mathrm{in}}$ shares $E_{\mathrm{phys}}$ (cap $4X$, all arriving copies retained), posts only monotone permanent rank demands (links, rank cuts, Mode~I/II stage systems) and updates that neither alter outer-gap state nor inspect unrevealed outer-gap labels/words, places no permanent rank-cut level in $R_{\mathrm{out}}$, and preserves cleanup termination without retroactively altering settled outer-gap appointments.
  \item[\textup{(S3)}] \emph{(Rank-volume charge.)} Prior to any first stopped failure, whenever all recorded non-physical demands are satisfied (in particular after frozen completion), $\mathcal{A}_{\mathrm{in}}$'s total non-physical rank-volume charge (links, cuts, departure floors) is at most $\gamma_{\mathrm{in}} F_{\mathrm{vol}} + \eta_{\mathrm{in}} n$.
  \item[\textup{(S4)}] \emph{(Joint observation-tree compatibility.)} Against any fixed deterministic adaptive adversary, $\mathcal{A}_{\mathrm{in}}$ embeds into the shared finite observation tree $\mathcal{T}$ of Lemma~\ref{lem:tight-simul-reweight}(2) on internal nodes disjoint from all outer-gap nodes---using its own choice nodes (finite nonempty row sets with weight sum $\le 1$), signal decision nodes with continuous coordinatewise map $\Phi_{\mathrm{sig}}^{\mathrm{in}} : \mathcal{K} \to [0, 1]^{D_{\mathrm{in}}}$ ($D_{\mathrm{in}} \ge 0$) depending continuously on finitely many subtree expectations along root-to-node paths, and/or fixed chance nodes (including deterministic steps/filters)---and under any joint fixed point $(p^*, x^*)$ obeying $\mathcal{A}_{\mathrm{in}}$'s row and signal equations, $\mathcal{A}_{\mathrm{in}}$'s stopped failures have union probability at most $p_{\mathrm{fail}}^{\mathrm{in}}$.
\end{enumerate}
The trivial pass-through (leaving $\lambda < g_0$ uncolored while retaining all copies in $E_{\mathrm{phys}}$, with no rank demands or randomness) is compatible with $C_{\mathrm{in}} = \gamma_{\mathrm{in}} = \eta_{\mathrm{in}} = p_{\mathrm{fail}}^{\mathrm{in}} = 0$.

\paragraph{Group partition of \texorpdfstring{$[F_*, E)$}{[F\_*, E)}.}
Starting at $b_0 := F_*$, inductively define powers of two
\begin{equation}\label{eq:tlg-groups}
  b_{j+1} := \min\!\left\{E,\; D_{\mathrm{mid}}(b_j),\; 2^{\lfloor 0.00001 \log_2 b_j \rfloor} b_j\right\}
  \qquad (j = 0, 1, \ldots, K_{\mathrm{grp}} - 1)
\end{equation}
until $b_{K_{\mathrm{grp}}} = E$, where $D_{\mathrm{mid}}(b) := \Pow(X^{0.01})$ if $b < \Pow(X^{0.01})$ and $D_{\mathrm{mid}}(b) := E$ otherwise (matching Corollary~\ref{cor:tight-weighted-logg}(3)). Each $[b_j, b_{j+1})$ obeys $b_j \le E / 2 \le X^{0.25004}$ and $b_{j+1} \le b_j^{1.00001} \le 2 b_j^{1.01}$.

\begin{algbox}{alg:tight-outer-routing}{Shared-clock combined trial for all pre-insertion gaps $\lambda \ge g_0$}
\AlgInput{Ceilings $n, a$ ($2 \le a \le X^{\delta_1}$, large $X$); scales~\eqref{eq:tlg-scales}--\eqref{eq:tlg-cutoffs}; margin $\gamma_{\mathrm{out}} \in (0, 1/8)$; residue class $R_{\mathrm{out}} = r_{\mathrm{out}} + M_0 \Z$ (fixed power of two $M_0 \ge 2$, subdivided modulo $4 M_0$); wide-group partition $\{[b_j, b_{j+1})\}_{j=0}^{K_{\mathrm{grp}}-1}$ of~\eqref{eq:tlg-groups}; compatible small-gap procedure $\mathcal{A}_{\mathrm{in}}$; pairwise disjoint real-color palettes for $\mathcal{A}_{\mathrm{in}}$, Theorem~\ref{thm:tight-deg-ranks}, Theorem~\ref{thm:tight-term-shares}, Theorem~\ref{thm:tight-two-release}, each group's Corollary~\ref{cor:tight-weighted-logg} instance, each group's Algorithm~\ref{alg:tlg-multi-piece} instance, and Theorem~\ref{thm:tight-direct-bands}.}
\AlgState{Shared physical rank clock $E_{\mathrm{phys}}$ (Algorithm~\ref{alg:adv-clock}, cap $4X$); internal states, Mode~I/II stage systems, deterministic filters, and immutable headers/labels of all registered subsystems; joint fixed-point law $(p^*, x^*)$ of Lemma~\ref{lem:tight-simul-reweight}(2) on the finite observation tree $\mathcal{T}$.}
\AlgOutput{Irrevocable global forest coloring of every arriving copy on every non-failing path.}
\AlgRuleSep
\AlgLine{\label{line:tlg-or-arr}\kw{on arrival of} copy $e = uv$ (with $r_u^{\mathrm{pre}}, r_v^{\mathrm{pre}} < 4X$) \kw{do}}
\begin{algblock}
  \AlgLine{insert $e$ permanently into $E_{\mathrm{phys}}$; set $\lambda := |r_u^{\mathrm{pre}} - r_v^{\mathrm{pre}}|$ \AlgComment{Phase~1: routing}}
  \AlgLine{\label{line:tlg-or-in}\kw{if} $0 \le \lambda < g_0$ \kw{then} dispatch $e$ to $\mathcal{A}_{\mathrm{in}}$}
  \AlgLine{\label{line:tlg-or-int}\kw{else if} $g_0 \le \lambda < F_*$ \kw{then} orient $x \to y$ ($r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}}$) and run Algorithm~\ref{alg:ts-subdiv} (without re-inserting $e$ into $E_{\mathrm{phys}}$; Theorem~\ref{thm:tight-deg-ranks} with $G := g_0 \lceil (F_* + 3 J) / g_0 \rceil$), hooking $\mathcal{H}_{\mathrm{hdr}} := \text{Theorem~\ref{thm:tight-two-release}}$ at Line~\ref{line:ts-hdr} and $\mathcal{H}_{\mathrm{term}} := \text{Theorem~\ref{thm:tight-term-shares}}$ at Line~\ref{line:ts-term}}
  \AlgLine{\label{line:tlg-or-mid}\kw{else if} $F_* \le \lambda < E$ \kw{then} orient $x \to y$ and let $j$ be the unique index with $\lambda \in [b_j, b_{j+1})$:}
  \begin{algblock}
    \AlgLine{run group $[b_j, b_{j+1})$ of Corollary~\ref{cor:tight-weighted-logg} (coloring inter-position, inter-stage, and equal-initial-label copies)}
    \AlgLine{\label{line:tlg-or-mid-neq}\kw{if} group $[b_j, b_{j+1})$ hands off $x \to y$ (unequal initial-position labels) \kw{then} assign $x \to y$ via group $j$'s instance of Algorithm~\ref{alg:tlg-multi-piece} (with $b = b_j$, $G = b_{j+1}$)}
  \end{algblock}
  \AlgLine{\label{line:tlg-or-dir}\kw{else} ($\lambda \ge E$) orient $x \to y$ and assign $x \to y$ via Theorem~\ref{thm:tight-direct-bands} (with $\varepsilon_{\mathrm{dir}} := \gamma_{\mathrm{out}} / 4$, handling both $[E, W_1)$ and $[W_1, \infty)$)}
  \AlgLine{\label{line:tlg-or-p2}in the receiving subsystem, check deterministic and probabilistic local guards in strict first-failure order (physical excess before first-cut pressures; local-tree excess and bad-group caps before departure updates; pre-draw common-class cap before queue payments); stop immediately if a probabilistic failure triggers \AlgComment{Phase~2: checks}}
  \AlgLine{update departure maximizers and Hall designations (Lemma~\ref{lem:adv-departure}) and install all new permanent rank demands (physical, holder, virtual, synchronizing, paid-list, cut-pressure, and departure-floor); if a putative first capacity overflow or rank $4X$ is proposed, halt and execute frozen completion (Lemma~\ref{lem:adv-volume}(2))}
  \AlgLine{\label{line:tlg-or-p3}run Algorithm~\ref{alg:adv-clock} until no active demand remains: process piece-top/child-top direct bars and certifications (Lemma~\ref{lem:tight-current-cert}) in individual unit steps; at stabilized round boundaries, settle crossed rank-cut levels (first cuts before second cuts; good before bad), elections, and stage admissions in increasing rank order, iterating Line~\ref{line:tlg-mp-cuts} and updating virtual/synchronizing links and departures to stability \AlgComment{Phase~3: cleanup}}
  \AlgLine{\label{line:tlg-or-p4}at the stabilized state, register entry certificates, visible lists, and current ownership records; process newly reached label/header/position thresholds in increasing rank order (headers $\to$ positions, wide $\to$ fine, parents $\to$ children; fixed canonical order across systems; ignoring skipped appointments): fix deterministic bits, greedy integers, and reweighting rows, then expose fresh uniform/reweighted words and update signal decision nodes via $x^*$ \AlgComment{Phase~4: labels}}
  \AlgLine{\label{line:tlg-or-loop}\kw{if} any new rank demand, bad-status update, or $\mathcal{A}_{\mathrm{in}}$ callback arises \kw{then} repeat Lines~\ref{line:tlg-or-p2}--\ref{line:tlg-or-loop} with no intervening arrival or color choice}
\end{algblock}
\end{algbox}

\begin{theorem}[Combined outer-gap bound for \texorpdfstring{$\lambda \ge g_0$}{lambda >= g\_0}]\label{thm:tight-large-gap}
Adopt the scales~\eqref{eq:tlg-scales}, fixed exponents~\eqref{eq:tlg-exponents}, and cutoffs $g_0$ of~\eqref{eq:tlg-scales} and $F_*, E$ of~\eqref{eq:tlg-cutoffs}. Fix any constants $\delta_1 \in (0, 10^{-300}]$, $\gamma_{\mathrm{out}} \in (0, 1/8)$, and a periodic residue class $R_{\mathrm{out}} = r_{\mathrm{out}} + M_0 \Z$ for a fixed power of two $M_0 \ge 2$ (e.g.\ $M_0 = 2$, $R_{\mathrm{out}} = 1 + 2\Z$). Then there exist constants $C_{\mathrm{out}} = C_{\mathrm{out}}(\gamma_{\mathrm{out}}, M_0)$ and $X_0 = X_0(\gamma_{\mathrm{out}}, M_0)$ (independent of $n, a, \delta_1, \mathcal{A}_{\mathrm{in}}$) such that for all $X \ge X_0$, all integers $2 \le a \le X^{\delta_1}$, and every compatible concurrent small-gap procedure $\mathcal{A}_{\mathrm{in}}$ obeying~\textup{(S1)--(S4)}, Algorithm~\ref{alg:tight-outer-routing} defines a randomized online trial (under a joint fixed-point law $(p^*, x^*)$ of Lemma~\ref{lem:tight-simul-reweight}(2) against any fixed deterministic adaptive adversary) satisfying:
\begin{enumerate}
  \item \emph{(Color budget.)} All outer-gap branches ($\lambda \ge g_0$) combined use at most $C_{\mathrm{out}} a q$ real colors, pairwise disjoint from one another and from $\mathcal{A}_{\mathrm{in}}$'s $C_{\mathrm{in}}$ colors. Specifically:
  \begin{enumerate}
    \item[\textup{(a)}] on $[g_0, F_*)$, one invocation of Theorem~\ref{thm:tight-two-release} covers all unequal-$W_0$-epoch-header copies, while Theorem~\ref{thm:tight-deg-ranks} (at $G = g_0 \lceil (F_* + 3 J) / g_0 \rceil \le X^{\zeta_{\mathrm{sub}}}$) composed with Theorem~\ref{thm:tight-term-shares} covers all equal-header copies, using $O_{\gamma_{\mathrm{out}}, M_0}(a q)$ colors total;
    \item[\textup{(b)}] on $[F_*, E)$, Corollary~\ref{cor:tight-weighted-logg} (over $K_{\mathrm{grp}} = O(1)$ wide groups, with $a \le b_j^{0.0001}$) covers inter-position, inter-stage, and equal-first-label copies in $O(\sqrt{a X / \log_2 F_*}) = O(\sqrt{a}\, q) = O(a q)$ colors, while $K_{\mathrm{grp}}$ instances of Lemma~\ref{lem:tight-multi-piece-vote} ($f = 1$) cover all unequal-first-label copies in $O(a q)$ colors;
    \item[\textup{(c)}] on $[E, \infty)$, Theorem~\ref{thm:tight-direct-bands} covers $[E, W_1)$ and $[W_1, \infty)$ (via an unissued-root private palette) in $O_{\gamma_{\mathrm{out}}}(a q)$ colors.
  \end{enumerate}

  \item \emph{(Separated cut residues and rank-volume headroom.)} All permanent outer-gap rank-cut levels (first and second cuts) lie in $R_{\mathrm{out}}$ (disjoint from $\Z \setminus R_{\mathrm{out}}$) with combined multiplicity $m_{\mathrm{cut}} = O(1)$ and no level shared between distinct outer-gap blocks. Prior to any first stopped failure, whenever all recorded non-physical demands are satisfied (in particular after frozen completion), every outer-gap Mode~I stage system obeys~\eqref{eq:adv-mode1-hyp}, and the combined outer-gap non-physical rank-volume charge is at most
  \begin{equation}\label{eq:tlg-vol-out}
    \gamma_{\mathrm{out}} F_{\mathrm{vol}} + o(n)
    \qquad \bigl(\le \tfrac{1}{16} F_{\mathrm{vol}} + o(n) \text{ at } \gamma_{\mathrm{out}} = \tfrac{1}{16}\bigr),
  \end{equation}
  with the $o(1)$ coefficient of $n$ vanishing as $X \to \infty$ (independent of $a, \mathcal{A}_{\mathrm{in}}$).

  \item \emph{(Joint fixed point, failure probability, and forest legality.)} Against any fixed deterministic adaptive adversary, $(p^*, x^*)$ preserves every fixed chance distribution (including all draws of Corollary~\ref{cor:tight-weighted-logg}, uniform outer-gap words, and fixed chance nodes of $\mathcal{A}_{\mathrm{in}}$) and every prescribed row inequality and continuous signal equation of Theorems~\ref{thm:tight-deg-ranks} and~\ref{thm:tight-term-shares} and $\mathcal{A}_{\mathrm{in}}$. All outer-gap stopped failures have union probability $o(1)$ ($\le 1/4$ for $X \ge X_0$). On every realization avoiding all outer-gap and $\mathcal{A}_{\mathrm{in}}$ stopped failures, every assigned real color forms a global forest at all times.

  \item \emph{(Volume closure and derandomization.)} Whenever $2(\gamma_{\mathrm{out}} + \gamma_{\mathrm{in}}) + \eta_{\mathrm{in}} < 1/2$ (e.g.\ $2\gamma_{\mathrm{in}} + \eta_{\mathrm{in}} < 3/8$ at $\gamma_{\mathrm{out}} = 1/16$), for $X$ large enough that the $o(1)$ term in~\eqref{eq:tlg-vol-out} is at most $\frac{1}{2} - 2(\gamma_{\mathrm{out}} + \gamma_{\mathrm{in}}) - \eta_{\mathrm{in}}$, every realization avoiding all stopped failures suffers no stage capacity overflow, keeps every rank strictly below $X$, finishes each cleanup in at most $4 n X$ unit increments, and satisfies $F_{\mathrm{vol}} \le 2n$. If also $p_{\mathrm{fail}}^{\mathrm{in}} < 3/4$, the combined trial derandomizes to a deterministic online forest-partitioning algorithm using at most $C_{\mathrm{out}} a q + C_{\mathrm{in}}$ real colors. In particular, the trivial pass-through ($\gamma_{\mathrm{out}} = 1/16$, $M_0 = 2$) yields a deterministic partial online procedure coloring all $\lambda \ge g_0$ copies in $O(a q)$ real colors while retaining all copies in $E_{\mathrm{phys}}$ and passing a residual multigraph ($\lambda < g_0$) of maximum degree at most $64a (4X + 1)\, 2^{g_0}$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Arboricity, shared clock, and residue split.}
Since $\delta_1 \le 10^{-300}$, every $2 \le a \le X^{\delta_1}$ satisfies $a \le X^{10^{-300}}$, so Theorems~\ref{thm:tight-deg-ranks} and~\ref{thm:tight-term-shares} apply with constants independent of $\delta_1, a$. Every arriving copy enters $E_{\mathrm{phys}}$ on Line~\ref{line:tlg-or-arr}, and each branch routes solely from observed pre-insertion ranks and past history; copies outside a branch add to Lemma~\ref{lem:adv-clock}'s physical load without entering that branch's substream, palettes, or ball graphs. Set $\gamma_0 := \gamma_{\mathrm{term}} := \varepsilon_{\mathrm{dir}} := \gamma_{\mathrm{out}} / 4 \in (0, 1/32)$, and split $R_{\mathrm{out}} = r_{\mathrm{out}} + M_0 \Z$ into four disjoint subclasses modulo $4 M_0$:
\begin{equation}\label{eq:tlg-res-split}
  R_\ell := r_{\mathrm{out}} + \ell M_0 + 4 M_0 \Z
  \qquad (\ell \in \{0, 1, 2, 3\}),
\end{equation}
each of density $1 / (4 M_0)$. We verify the three outer gap ranges.

\paragraph{Range 1: Intermediate gaps \texorpdfstring{$g_0 \le \lambda < F_*$}{g\_0 <= lambda < F\_*}.}
Set $r := \lceil (F_* + 3 J) / g_0 \rceil$ and $G := g_0 r = O(F_* + J)$. By~\eqref{eq:tlg-exp-margins}, $F_* \le X^\xi$, $J = O(\log_2 X)$, and $g_0 = \lceil J / 100 \rceil$, for large $X$,
\begin{equation}\label{eq:tlg-G-check}
  g_0 \le G \le F_* + 3 J + g_0
  \le X^{2 \times 10^{-14}} + 4 J
  \le X^{10^{-13}} = X^{\zeta_{\mathrm{sub}}}
  \ll X^{10^{-7}} = X^\nu,
\end{equation}
satisfying~\eqref{eq:ts-G-range} (with $D := F_*$) and Theorem~\ref{thm:tight-term-shares}'s $G = O(X^\nu)$. On $[g_0, F_*)$, Lemma~\ref{lem:adv-clock}(5a) ($r_{\max} \le 4X$, $4X + 1 \le 2^{J + 2}$, $a \le X^{\delta_1} \le 2^J$) bounds incident degree by $64a (4X + 1)\, 2^{F_*} \le 2^{F_* + 3 J} \le 2^G$; since $\lambda < F_* \le G = g_0 r$, weights $j = \min\{r, \lfloor \lambda / g_0 \rfloor\}$ never truncate, and each lower weight $j$ has incident degree $\le 64a (4X + 1)\, 2^{(j + 1) g_0}$.

Run Algorithm~\ref{alg:ts-subdiv} on $[g_0, F_*)$ with nonterminal handler Theorem~\ref{thm:tight-deg-ranks}, $\mathcal{H}_{\mathrm{term}}$ from Theorem~\ref{thm:tight-term-shares} (margin $\gamma_{\mathrm{term}} = \gamma_{\mathrm{out}} / 4$), and $\mathcal{H}_{\mathrm{hdr}}$ from Theorem~\ref{thm:tight-two-release}. Match hypotheses~\textup{(T1)--(T3)} of Theorem~\ref{thm:tight-deg-ranks} with~\textup{(I1)--(I3)} of Theorem~\ref{thm:tight-term-shares}:
\begin{itemize}
  \item \emph{Geometry and arities.} Both share $X, J, Y, q, g_0$, $W_0 = g_0 q$, and $\ell = \lfloor g_0 / 4 \rfloor$ (\eqref{eq:ts-base-scales}, \eqref{eq:tt-base-params}). At depth $N_{\mathrm{sub}} = 3 \times 10^{11}$, \eqref{eq:ts-term-arities} gives $B_f = B_p = 2^{\lfloor 0.00005 \log_2 X \rfloor}$ and $m_* = B_p B_f$, matching~\eqref{eq:tt-gt-params} ($B_f \in [2, X^{0.00013}]$ a power of two, $B_{\mathrm{par}} = B_p B_f = m_*$).

  \item \emph{\textup{(T1)} and~\textup{(I1)}.} Both share $E_{\mathrm{phys}}$ (cap $4X$) with disjoint palettes and register $O(1)$ aligned Mode~I stage systems of $2 T_{\mathrm{sub}}$ and $2 T_{\mathrm{term}}$ ($w_{\mathrm{term}} = 2 T_{\mathrm{term}} W_0$) base epochs respectively, overlap $\ell = \lfloor g_0 / 4 \rfloor$, departures via Lemma~\ref{lem:adv-departure}, and constant price $\delta = \lceil C_\delta L \rceil$ ($R_\delta = 1$, Theorem~\ref{thm:tight-term-shares}(1)). Each terminal short epoch has width $W' = g_0 U'$ with $U' = q / s_0$ ($s_0 = \Pow(X^{0.000006})$); since $B_f \mid U'$ (powers of two), it is an exact union of $B_f$-cell positions. By Subsection~\ref{subsec:tt-growing-term}, $\mathcal{H}_{\mathrm{term}}$'s stage admissions and elections settle before the $W_0$-epoch header is drawn, and its $16a$-color inter-stage palettes cost $O(a q / T_{\mathrm{term}}) = o(a q)$ (inside $C_{\mathrm{term}}$). Because $\lambda \ge g_0 > \ell$ excludes trailing strips, every copy reaching Line~\ref{line:ts-term} shares a $W_0$-epoch and a nominal stage of width $w_{\mathrm{term}}$.

  \item \emph{\textup{(T2)} and~\textup{(I2)}.} Fix Theorem~\ref{thm:tight-term-shares}'s constants ($C_R$ for $R_{\mathrm{pos}} = \lceil C_R q \rceil$, and $C_{\mathrm{lbl}}^{\mathrm{ch}}$) first. By Theorem~\ref{thm:tight-term-shares}(2), at $W_0$-epoch entry $\mathcal{H}_{\mathrm{term}}$ exports a parent epoch header of $O(R_{\mathrm{e}}) = O(q X^{-0.000003}) \le \lceil a q / J^3 \rceil$ bits ($R_{\mathrm{e}}$-bit word plus $o(R_{\mathrm{e}})$-bit matching/replay integer, pre-word ownership registered beforehand), fitting~\textup{(T2)} with $C_{\mathrm{hdr,bit}} := 1$. At each $m_*$-cell parent position, $\mathcal{H}_{\mathrm{term}}$ exports an $O(q)$-bit parent position label (integer plus $R_{\mathrm{pos}}$-bit word, drawn after prior votes, holder links, and demands settle), fitting $\lceil C_{\mathrm{lbl}}^{\mathrm{par}} a q \rceil$ for large $C_{\mathrm{lbl}}^{\mathrm{par}} \ge 1$ after $C_R$. Longer internal fields ($O(a q)$-bit eligibility, $O(T_{\mathrm{term}} s_0 J^2)$-bit earlier-issue tables, $o(W_0)$-bit short-epoch integers, $R'$-bit short-epoch words) stay internal to $\mathcal{H}_{\mathrm{term}}$, fitting $\lceil C_{\mathrm{lbl}}^{\mathrm{ch}} a q J \rceil$ bits via the parent's ordered-alphabet code. Conversely, Algorithm~\ref{alg:ts-subdiv} checks $W_0$-epoch, Mode~I stage, common $W_0$-epoch header, and depths $d = 0, \ldots, N_{\mathrm{sub}} - 1$ before Line~\ref{line:ts-term}, so every delivered copy shares epoch, stage, parent epoch header, $m_*$-cell position, and parent position label (routed by epoch and parent-position parity), giving~\textup{(I2)}.

  \item \emph{\textup{(T3)} and~\textup{(I3)}.} Give $R_0$ to Theorem~\ref{thm:tight-deg-ranks} and $R_1$ to $\mathcal{H}_{\mathrm{term}}$. Restricting cuts inside inactive position gaps (width $\ge B_f g_0 \ge X^{0.00005}$) and inactive epochs ($\ge W' \ge X^{0.49}$) to $R_\ell$ shifts each cut by $\le 4 M_0 - 1 = O(1)$ ranks, keeping cut separations and $m_{\mathrm{cut}} = O(1)$ (absorbing the factor into $C_{\mathrm{cut}}$ for $\gamma_0, \gamma_{\mathrm{term}}$). Lines~\ref{line:tlg-or-p3}--\ref{line:tlg-or-p4} match Algorithm~\ref{alg:ts-subdiv} and Subsection~\ref{subsec:tt-growing-term}: prior pressures, votes, links, and admissions settle before pre-word registrations; thresholds run in increasing rank order (headers $\to$ positions, wide $\to$ fine, parents $\to$ children); skipped appointments are discarded. By Theorem~\ref{thm:tight-term-shares}(1),(3), $\mathcal{H}_{\mathrm{term}}$ uses $C_{\mathrm{term}} = O_{\gamma_{\mathrm{out}}, M_0}(a q)$ colors, uses separate choice-node rows (at most twice uniform conditional mass) plus continuous signal decision nodes on Lemma~\ref{lem:tight-simul-reweight}(2), preserves forest legality and~\eqref{eq:adv-mode1-hyp} outside $o(1)$ failure (summing $O(2^{-2(w_{\mathrm{term}} + \ell)})$ over $O(X / w_{\mathrm{term}})$ stages), and incurs charge $\le \gamma_{\mathrm{term}} F_{\mathrm{vol}} + o(n)$.
\end{itemize}
By Theorem~\ref{thm:tight-deg-ranks}(1)--(2), nonterminal streams use $O_{\gamma_{\mathrm{out}}, M_0}(a q)$ colors (including $W_0$-epoch and nonterminal inter-stage crossings), fail with probability $o(1)$, incur charge $\le \gamma_0 F_{\mathrm{vol}} + o(n)$, and produce a common immutable $W_0$-epoch header of $O(a q / J^3)$ bits (containing $\mathcal{H}_{\mathrm{term}}$'s $\lceil a q / J^3 \rceil$-bit slot).

At Line~\ref{line:ts-hdr}, every unequal-header copy $x \to y$ shares a $W_0$-epoch and nominal stages, has unequal $O(a q / J^3)$-bit headers, and obeys $g_0 \le \lambda < F_* \le g_0 X^{0.001}$ and $2 \le a \le X^{\delta_1} \le X^{0.001}$ by~\eqref{eq:tlg-scale-order}. For every dyad $d = 2^i \le X^{0.001}$, $i \le \lfloor 0.001 \log_2 X \rfloor = O(J)$, so $O(a q / J^3) \le \lfloor a q / (1 + i)^2 \rfloor$ for large $X$ ($C_{\mathrm{lab}} := 1$). Thus a single invocation of Theorem~\ref{thm:tight-two-release}---running its own Mode~I stage check on $\Pow(X^{0.02})$ base epochs (overlap $\lfloor g_0 / 4 \rfloor$)---deterministically colors all unequal-header copies in $[g_0, F_*)$ using $O(a q)$ colors, zero failure probability, global forests, permanent links, $O(J)$ cut streams in $R_2$, and charge $o(F_{\mathrm{vol}})$. (Note $2(\gamma_0 + \gamma_{\mathrm{hdr}} + \gamma_{\mathrm{term}}) = \gamma_{\mathrm{out}} + o(1) < 1/2$; we keep the trial open on $\mathcal{T}$ rather than derandomizing Range~1 alone.)

\paragraph{Range 2: Weighted-epoch gaps \texorpdfstring{$F_* \le \lambda < E$}{F\_* <= lambda < E}.}
By~\eqref{eq:tlg-scale-order}, $g_{\mathrm{bot}} = \Pow(a J^{10^8}) < F_* < E$ and $2 \le a \le F_*^{0.0001} \le b_j^{0.0001}$ for large $X$, so each $[b_j, b_{j+1})$ in~\eqref{eq:tlg-groups} obeys~\eqref{eq:tv-we-range}, with routed physical degree $\le 64a (4X + 1)\, 2^{b_{j+1}} \le 2^{200 b_{j+1}} = 2^{G_j}$ by Lemma~\ref{lem:adv-clock}(5a). Since $\log_2 F_* \ge \frac{1}{2}\xi \log_2 X$ and $0.00001 \log_2 F_* \ge 2$ for large $X$, each non-truncated step gives $\log_2 b_{j+1} = \log_2 b_j + \lfloor 0.00001 \log_2 b_j \rfloor \ge 1.000005 \log_2 b_j$. With $\log_2 E \le 0.25005 \log_2 X$ and at most two truncated steps (at $\Pow(X^{0.01})$ and $E$),
\begin{equation}\label{eq:tlg-Kgrp}
  K_{\mathrm{grp}}
  \le \left\lceil \frac{\ln(0.5001 / \xi)}{\ln(1.000005)} \right\rceil + 2
  = O_\xi(1) = O(1),
\end{equation}
an absolute constant since $\xi = 2 \times 10^{-14}$ is fixed.

Applying Corollary~\ref{cor:tight-weighted-logg} (and Theorem~\ref{thm:adv-weighted-group}, with~\eqref{eq:tv-we-params}) to all $K_{\mathrm{grp}}$ groups colors all inter-position, inter-stage, and equal-initial-label copies in $[F_*, E)$ as global forests using $O(\sqrt{a X / \log_2 F_*}) = O(\sqrt{a X / (\xi J)}) = O_\xi(\sqrt{a}\, q) = O(a q)$ colors (as $a \ge 2$), with charge $o(F_{\mathrm{vol}})$ and failure probability $\le K_{\mathrm{grp}} \cdot 2^{-\Omega(X)} = 2^{-\Omega(X)}$.

Every remaining copy $x \to y$ with $\lambda \in [b_j, b_{j+1})$ is handed off (Line~\ref{line:tlg-or-mid-neq}) to group $j$'s instance of Algorithm~\ref{alg:tlg-multi-piece} (Lemma~\ref{lem:tight-multi-piece-vote}, $f = 1$) with $b := b_j$, $G := b_{j+1}$, $\delta_{\mathrm{vote}} := 0.4499$, $C_G := 2$, and $C_{\mathrm{str}} := 1$:
\begin{itemize}
  \item $b_j$ is a power of two with $\frac{1}{2} H_{\mathrm{mid}} < F_* \le b_j \le E / 2 \le X^{0.25004}$ and $b_j < b_{j+1} \le b_j^{1.00001} \le 2 b_j^{1.01}$, giving~\eqref{eq:tlg-vote-params};
  \item $2 \le a \le X^{\delta_1} \le X^{0.4499}$;
  \item $x \to y$ shares an aligned initial position of width $U_{b_j} b_j / N_{b_j}$ with distinct immutable labels; by Corollary~\ref{cor:tight-weighted-logg}(2) ($a \le b_j^{0.0001}$, $\log_2 b_j \le J$),
  \[
    \frac{U_{b_j} b_j}{N_{b_j} W_1}
    = \Omega\!\left(\frac{\sqrt{X}\, b_j^{0.88} / \sqrt{a \log_2 b_j}}{\sqrt{X J}}\right)
    = \Omega\!\left(\frac{b_j^{0.87995}}{J}\right) \longrightarrow \infty,
  \]
  so $W_1 \mid U_{b_j} b_j / N_{b_j}$ (zero-aligned powers of two) for large $X$; thus each $W_1$-piece sits inside one initial position, and endpoints sharing a $W_1$-piece carry fixed immutable unequal strings of length $\le 2 R_{\mathrm{word}} = o(a q / J^3) \le \lfloor a q \rfloor$.
\end{itemize}
By Lemma~\ref{lem:tight-multi-piece-vote}, each group $j$ deterministically colors all $W_1$-piece crossings ($64a$ private colors/piece), inter-stage crossings, and unequal-first-label copies in $O(a q)$ colors (uniformly in $j$), with global forests, zero failure probability, and links $|r_x - r_y| \le \lceil C_{\mathrm{ph}} b_{j+1} \rceil$ (keeping the tighter of this and Corollary~\ref{cor:tight-weighted-logg}'s link). Over all $K_{\mathrm{grp}} = O(1)$ groups, this costs $O(a q)$ colors and $O(K_{\mathrm{grp}} \cdot 2^{-100 J}) F_{\mathrm{vol}} + o(n) = o(F_{\mathrm{vol}}) + o(n)$ charge for links and departure floors (cuts are counted jointly below).

\paragraph{Range 3: Largest gaps \texorpdfstring{$\lambda \ge E$}{lambda >= E}.}
Line~\ref{line:tlg-or-dir} invokes Theorem~\ref{thm:tight-direct-bands} with $\varepsilon := \varepsilon_{\mathrm{dir}} = \gamma_{\mathrm{out}} / 4 \in (0, 1/32)$ (matching $E$ in~\eqref{eq:tlg-cutoffs}, with $a \le X^{\delta_1} \le X^{5 \times 10^{-5}}$). Using no earlier labels, it handles $\lambda \ge W_1$ via an $O(a q)$ unissued-root palette (no extra demands; Lemma~\ref{lem:adv-clock}(3a) limits such issues to $O(a X / W_1) = O(a q)$ per vertex) and $[E, W_1)$ via $O(Y)$ bands of summable palettes, using $O_{\gamma_{\mathrm{out}}}(a q)$ colors deterministically, with global forests, $O(Y)$ cut streams in $R_2$, and charge $\le \frac{1}{4}\gamma_{\mathrm{out}} F_{\mathrm{vol}}$.

\paragraph{Separated rank-cut residues.}
Recall $R_{\mathrm{out}} = R_0 \sqcup R_1 \sqcup R_2 \sqcup R_3$ modulo $4 M_0$ in~\eqref{eq:tlg-res-split}, disjoint from $\Z \setminus R_{\mathrm{out}}$. Since $M_0 \ge 2$ is a fixed power of two and $Q_{\mathrm{res}} = \Pow(J^6)$, we have $16 M_0 \mid Q_{\mathrm{res}}$ for large $X$, so each $R_\ell$ is a union of $Q_{\mathrm{res}} / (4 M_0) = \Omega_{M_0}(J^6)$ residue classes modulo $Q_{\mathrm{res}}$:
\begin{itemize}
  \item $R_0$ and $R_1$ host Theorems~\ref{thm:tight-deg-ranks} and~\ref{thm:tight-term-shares}, respectively, each with $m_{\mathrm{cut}} = O(1)$.
  \item Split $R_2$ modulo $16 M_0$ into four equal progressions (each holding $Q_{\mathrm{res}} / (16 M_0) = \Omega_{M_0}(J^6)$ classes modulo $Q_{\mathrm{res}}$) and assign one each to: Theorem~\ref{thm:tight-two-release} ($O(J)$ streams, five per dyad, gaps $\Theta(W_0) \gg Q_{\mathrm{res}}$), Corollary~\ref{cor:tight-weighted-logg} ($K_{\mathrm{grp}} = O(1)$ groups, $O(J)$ streams each, gaps $\Omega(m_{\mathrm{cell}} b_j) \gg Q_{\mathrm{res}}$), and Theorem~\ref{thm:tight-direct-bands} ($O(Y)$ bands, four streams each, gaps $\Omega(q g / f) \ge X^{0.74} \gg Q_{\mathrm{res}}$). Giving each of these $O(J) \ll Q_{\mathrm{res}} / (16 M_0)$ streams a distinct class modulo $Q_{\mathrm{res}}$ keeps combined multiplicity $m_{\mathrm{cut}} \le 1$ and preserves each theorem's separation and volume bounds.
  \item Inside $R_3$, assign the $K_{\mathrm{grp}} = O(1)$ instances of Algorithm~\ref{alg:tlg-multi-piece} pairwise disjoint $4$-tuples modulo $Q_{\mathrm{res}}$ ($4 K_{\mathrm{grp}} \ll Q_{\mathrm{res}} / (4 M_0)$). By~\eqref{eq:tlg-vote-cutvol}, their combined multiplicity is $m_{\mathrm{cut}} \le 1$ and combined cut charge is $\le (4 / Y + 14 / (3 Y)) F_{\mathrm{vol}} = o(F_{\mathrm{vol}})$ (piece tops use unit-step order, not pressure cuts).
\end{itemize}
\begin{center}
\small
\begin{tabular}{@{}l l l l@{}}
\toprule
Residue class & Density & Assigned subsystem(s) & Multiplicity \\
\midrule
$\Z \setminus R_{\mathrm{out}}$ & $1 - 1/M_0$ & Concurrent small-gap $\mathcal{A}_{\mathrm{in}}$ ($[0, g_0)$) & Per $\mathcal{A}_{\mathrm{in}}$ \\
$R_0 \pmod{4 M_0}$ & $1 / (4 M_0)$ & Theorem~\ref{thm:tight-deg-ranks} (nonterminal $[g_0, F_*)$) & $O(1)$ \\
$R_1 \pmod{4 M_0}$ & $1 / (4 M_0)$ & Theorem~\ref{thm:tight-term-shares} (terminal $[g_0, F_*)$) & $O(1)$ \\
$R_2 \pmod{4 M_0}$ & $1 / (4 M_0)$ & Theorems~\ref{thm:tight-two-release}, \ref{thm:tight-direct-bands} \& Corollary~\ref{cor:tight-weighted-logg} (mod $Q_{\mathrm{res}}$) & $\le 1$ \\
$R_3 \pmod{4 M_0}$ & $1 / (4 M_0)$ & $K_{\mathrm{grp}}$ instances of Lemma~\ref{lem:tight-multi-piece-vote} (mod $Q_{\mathrm{res}}$) & $\le 1$ \\
\bottomrule
\end{tabular}
\end{center}
Thus no two distinct outer-gap blocks (nor any block and $\mathcal{A}_{\mathrm{in}}$) share a cut level, and $m_{\mathrm{cut}} = O(1)$.

\paragraph{Rank-volume total and Mode~I closure.}
Prior to any first stopped failure, whenever all recorded non-physical demands hold (in particular after frozen completion, at any putative overflow/rank $4X$, or at any completed arrival), summing all outer-gap non-physical charges gives at most
\begin{align*}
  &\bigl(\gamma_0 F_{\mathrm{vol}} + o(n)\bigr)
   + \bigl(\gamma_{\mathrm{term}} F_{\mathrm{vol}} + o(n)\bigr)
   + o(F_{\mathrm{vol}})
   + o(F_{\mathrm{vol}})
   + \bigl(\tfrac{26}{3 Y} F_{\mathrm{vol}} + o(F_{\mathrm{vol}}) + o(n)\bigr)
   + \varepsilon_{\mathrm{dir}} F_{\mathrm{vol}} \\
  &\qquad = \tfrac{3}{4}\gamma_{\mathrm{out}} F_{\mathrm{vol}} + o(F_{\mathrm{vol}}) + o(n)
   \le \gamma_{\mathrm{out}} F_{\mathrm{vol}} + o(n)
\end{align*}
for large $X$, with the $o(1)$ coefficient of $n$ independent of $a, \mathcal{A}_{\mathrm{in}}$. Every outer-gap Mode~I stage system obeys~\eqref{eq:adv-mode1-hyp} prior to any first stopped failure (Theorems~\ref{thm:tight-deg-ranks}(1), \ref{thm:tight-term-shares}(3), \ref{thm:tight-two-release}, \ref{thm:tight-direct-bands}, Corollary~\ref{cor:tight-weighted-logg}(1), and Lemma~\ref{lem:tight-multi-piece-vote}(3), each with overlap $\ell \ge \lfloor g_0 / 4 \rfloor$), proving~(2).

\paragraph{Joint Brouwer fixed point, failure probability, and forest legality.}
Fix a deterministic adaptive adversary. Since the multigraph has $\le a(n - 1)$ copies, all labels, words, signals, and palettes are finite, and the trial halts at any putative rank $4X$, overflow, or stopped failure ($\le 4 n X$ unit increments per cleanup), Algorithm~\ref{alg:tight-outer-routing} plus $\mathcal{A}_{\mathrm{in}}$ forms a single finite rooted observation tree $\mathcal{T}$, with all objects and stopping events defined pathwise even on early-stopped histories. Partition its internal nodes as in Lemma~\ref{lem:tight-simul-reweight}(2):
\begin{itemize}
  \item \emph{Choice nodes:} nonterminal proposal nodes of Theorem~\ref{thm:tight-deg-ranks} (all-ones ordinary row weight $\delta_{\mathrm{ord}} = 1/2$), reweighted terminal epoch-word nodes of Theorem~\ref{thm:tight-term-shares} ($\le 2\times$ uniform conditional mass), and $\mathcal{A}_{\mathrm{in}}$'s choice nodes from~\textup{(S4)}---pairwise disjoint, each with row-weight sum $\le 1$.
  \item \emph{Decision nodes:} signal nodes of Theorem~\ref{thm:tight-term-shares} ($\Phi_{\mathrm{sig}}^{\mathrm{out}} : \mathcal{K} \to [0, 1]^{D_{\mathrm{out}}}$) and $\mathcal{A}_{\mathrm{in}}$ ($\Phi_{\mathrm{sig}}^{\mathrm{in}} : \mathcal{K} \to [0, 1]^{D_{\mathrm{in}}}$), combined as $\Phi_{\mathrm{sig}} := (\Phi_{\mathrm{sig}}^{\mathrm{out}}, \Phi_{\mathrm{sig}}^{\mathrm{in}})$, continuous in finitely many subtree expectations along root-to-node paths.
  \item \emph{Fixed chance nodes:} all deterministic steps (arrivals, cleanups, deterministic filters, and assignments of Theorem~\ref{thm:tight-two-release}, Algorithm~\ref{alg:tlg-multi-piece}, and Theorem~\ref{thm:tight-direct-bands}), all uniform fresh-word draws of Theorem~\ref{thm:tight-deg-ranks}, all uniform draws and fresh position/parent-epoch words of Theorem~\ref{thm:tight-term-shares}, all menu and initial-position word draws of Corollary~\ref{cor:tight-weighted-logg}, and all fixed chance nodes of $\mathcal{A}_{\mathrm{in}}$.
\end{itemize}
Lemma~\ref{lem:tight-simul-reweight}(2) yields $(p^*, x^*) \in \mathcal{K}$ obeying $x^* = \Phi_{\mathrm{sig}}(p^*, x^*)$ and every~\eqref{eq:twp-simul-tree}, preserving every fixed chance distribution:
\begin{itemize}
  \item Theorems~\ref{thm:tight-deg-ranks} and~\ref{thm:tight-term-shares} obey their row and signal equations, so their combined failure probability is $o(1)$ (allowing arbitrary interleaved fixed chance nodes and disjoint choice/decision nodes);
  \item for each group $[b_j, b_{j+1})$ of Corollary~\ref{cor:tight-weighted-logg}, external behavior under $(p^*, x^*)$ depends only on past history while group $j$'s draws stay exact uniform fixed chance nodes; treating external behavior as a behavioral (convex combination of deterministic) adaptive adversary preserves the $2^{-\Omega(X)}$ failure probability;
  \item Theorem~\ref{thm:tight-two-release}, Algorithm~\ref{alg:tlg-multi-piece}, and Theorem~\ref{thm:tight-direct-bands} are deterministic with offline-reweighted filters, contributing failure probability $0$ pathwise without altering other distributions;
  \item by~\textup{(S4)}, $\mathcal{A}_{\mathrm{in}}$'s stopped failures have union probability $\le p_{\mathrm{fail}}^{\mathrm{in}}$.
\end{itemize}
By a union bound, outer-gap failure probability is $o(1) + o(1) + K_{\mathrm{grp}} \cdot 2^{-\Omega(X)} = o(1)$ ($\le 1/4$ for $X \ge X_0$). Disjoint palettes and the strict prerequisite settlement order of Lines~\ref{line:tlg-or-p2}--\ref{line:tlg-or-loop} (never using skipped intervals retroactively) ensure every assigned real color forms a global forest on every realization avoiding all stopped failures, proving~(3).

\paragraph{Acyclic constant hierarchy, closure, and derandomization.}
Choose constants in strict acyclic order (independent of $n, a, \delta_1, \mathcal{A}_{\mathrm{in}}$): (i)~exponents~\eqref{eq:tlg-exponents}, $N_{\mathrm{sub}} = 3 \times 10^{11}$, and the bound~\eqref{eq:tlg-Kgrp} on $K_{\mathrm{grp}}$; (ii)~$\gamma_{\mathrm{out}} \in (0, 1/8)$, power of two $M_0 \ge 2$, and $\gamma_0 = \gamma_{\mathrm{term}} = \varepsilon_{\mathrm{dir}} = \gamma_{\mathrm{out}} / 4$; (iii)~Theorem~\ref{thm:tight-term-shares}'s constants (for $\gamma_{\mathrm{term}}, 4 M_0$), then $C_{\mathrm{hdr,bit}} := 1$ and $C_{\mathrm{lbl}}^{\mathrm{par}}$ large after $C_R$, then Theorem~\ref{thm:tight-deg-ranks}'s constants (for $C_{\mathrm{lbl}}^{\mathrm{par}}, C_{\mathrm{hdr,bit}}, \gamma_0, 4 M_0$), then Theorem~\ref{thm:tight-two-release}'s constants ($C_{\mathrm{lab}} := 1$); (iv)~Corollary~\ref{cor:tight-weighted-logg}'s constants, then Lemma~\ref{lem:tight-multi-piece-vote}'s constants ($\delta_{\mathrm{vote}} = 0.4499, C_G = 2, C_{\mathrm{str}} = 1$); (v)~Theorem~\ref{thm:tight-direct-bands}'s constants ($\varepsilon_{\mathrm{dir}}$); (vi)~$X_0$ large after all above. Summing Ranges~1--3 gives $O_{\gamma_{\mathrm{out}}, M_0}(a q) \le C_{\mathrm{out}} a q$ colors, proving~(1).

For~(4), if $\mathcal{A}_{\mathrm{in}}$ obeys~\textup{(S3)} with $2(\gamma_{\mathrm{out}} + \gamma_{\mathrm{in}}) + \eta_{\mathrm{in}} < 1/2$, then once the $o(1)$ term $\eta_{\mathrm{out}}(X)$ in~\eqref{eq:tlg-vol-out} satisfies $\eta_{\mathrm{out}}(X) \le \frac{1}{2} - 2(\gamma_{\mathrm{out}} + \gamma_{\mathrm{in}}) - \eta_{\mathrm{in}}$, the combined non-physical charge satisfies~\eqref{eq:adv-vol-budget} with coefficients $\gamma_{\mathrm{out}} + \gamma_{\mathrm{in}}$ and $\eta_{\mathrm{out}}(X) + \eta_{\mathrm{in}}$. On every realization avoiding all stopped failures, Lemma~\ref{lem:adv-volume}(2) (frozen completion) rules out capacity overflow and rank $4X$, keeping ranks $< X$, cleanups $\le 4 n X$ unit increments, and $F_{\mathrm{vol}} \le 2n$. If $p_{\mathrm{fail}}^{\mathrm{in}} < 3/4$, total failure probability is $\le p_{\mathrm{fail}}^{\mathrm{in}} + 1/4 < 1$, so Lemma~\ref{lem:adv-standard-closure} (Proposition~\ref{prop:toolkit-minimax}) yields a deterministic online forest-partitioning algorithm in $\le C_{\mathrm{out}} a q + C_{\mathrm{in}}$ colors. Taking the trivial pass-through ($\gamma_{\mathrm{out}} = 1/16$, $M_0 = 2$) with Lemma~\ref{lem:game}'s pass action gives a deterministic partial procedure in $O(a q)$ colors whose passed copies satisfy $\lambda < g_0$ while $r_{\max} < X < 4X$, so Lemma~\ref{lem:adv-clock}(5b) bounds residual maximum degree by $64a (4X + 1)\, 2^{g_0}$.
\end{proof}

\begin{remark}[No interference with the small-gap clock or final restarts]\label{rem:tlg-interface}
Theorem~\ref{thm:tight-large-gap} inspects nothing of $\mathcal{A}_{\mathrm{in}}$ beyond~\textup{(S1)--(S4)} and applies uniformly to each fixed $2 \le a \le X^{\delta_1}$, leaving dyadic restarts and parallel handoff above $X^{\delta_1}$ to Section~\ref{sec:tight-main}. At $\gamma_{\mathrm{out}} = 1/16$, \eqref{eq:tlg-vol-out} spends only $2\gamma_{\mathrm{out}} + o(1) = 1/8 + o(1)$ of the $1/2$ budget in~\eqref{eq:adv-vol-budget}, leaving over three quarters of that budget (and half of $\Z$ when $M_0 = 2$) for $\mathcal{A}_{\mathrm{in}}$.
\end{remark}

\clearpage
\phantomsection
\label{sec:ov-part4-inner}

\paragraph{Part~IV-B: small gaps ($0 \le \lambda < g_0$).}
Sections~\ref{sec:tight-appointments}--\ref{sec:tight-main} construct the small-gap concurrent procedure $\mathcal{A}_{\mathrm{in}}$ for pre-insertion rank gaps $0 \le \lambda < g_0 = \lceil J / 100 \rceil$ (including ties $\lambda = 0$) and assemble the full uniform theorem. Throughout, we retain the Part~IV standing conventions with $q := \Pow(\sqrt{X / J})$ and $J_0 := \Pow(J)$ rounded upward to powers of two so all grid steps divide cleanly. We write $\log_2$ and $\ln$ (Section~\ref{sec:tight-moving-tools} writes $\log$ for~$\ln$ and allows $a \ge 1$). All permanent rank cuts of $\mathcal{A}_{\mathrm{in}}$ live on even integers $2\Z$, disjoint from the odd-integer strip $R_{\mathrm{out}} = 1 + 2\Z$ of Theorem~\ref{thm:tight-large-gap}.

\paragraph{Smooth declarations, moving-star collisions, and three-level appointments (Section~\ref{sec:tight-appointments}).}
On a finite losing decision tree, declarations, ratio monitors, and reweighted choice nodes shift each other's subtree posteriors simultaneously, so hard indicator thresholds break continuity. Lemma~\ref{lem:tight-smooth-decl} replaces each declaration test with the continuous ramp $q_{u, c}^{(\varepsilon)}(\pi) := [(P_u h_c - \kappa_u h) / (\kappa_u (h + \varepsilon))]_0^1$ of~\eqref{eq:ta-smooth-decl} over the legal sets $\mathcal{L}_u$ in~\eqref{eq:ta-legal-sets}, then sends $\varepsilon \downarrow 0$ via the joint Brouwer limit (Lemma~\ref{rem:tp-brouwer}). In the limit, $P_u h_c > 2\kappa_u h$ forces omission ($q_{u, c}^* = 1$), surviving colors obey $P_u h_c \le 2\kappa_u h$, and the asynchronous tower bound~\eqref{eq:ta-tower} follows. Likewise, Lemma~\ref{lem:tight-smooth-monitor} applies the continuous ramp~\eqref{eq:ta-smooth-mon} pushed through greedy insertion to bar any color whose posterior share $h_c / h$ exceeds $2 P^{-0.3}$, while capping the barred set at $K_{\mathrm{cap}} := \lceil P^{0.5} \rceil$. Under the tilted measure, each ratio $h_c / h$ forms a nonnegative martingale, so Doob's maximal inequality bounds the expected overflow mass by $P^{-0.2}$ times the entry expectation~\eqref{eq:ta-overflow}.

The combinatorial core of Section~\ref{sec:tight-appointments} replaces short-cycle girth tests, which fail at $a = X^{\delta_1}$ because $Y \log_2 a$ is no longer $o(J)$ (and fail at constant~$\sigma$). In a moving star, a transmitter can join a receiving star whose center later yields the color to a subsequent transmitter. Consider a near-singleton score $e_2 = (x_2 \to y_2)$ on a final date~$d$ colliding with an earlier request~$e_1$ on~$d$ from a continuing arm~$\alpha_1$. Pinning down the participating actors inside slot~$\tau$ involves at most \emph{two} extra earlier spokes $e_1'$ and $e_2'$ (one for $\alpha_1$, one for the score's arm~$\alpha_2$). To isolate this two-hop collision, define three strongly separated exponents in~\eqref{eq:ta-exponents} and~\eqref{eq:ta-date-counts}:
\[
  (b_1, b_2, b_3) := (10^{-80},\, 10^{-30},\, 10^{-3}),
  \qquad
  (e_1, e_2, e_3) := (10^{-180},\, 10^{-70},\, 10^{-20}),
\]
with $b_\circ := b_1 + b_2 + b_3$, $U_i := \Pow(P^{b_i / 2})$, $B_i := U_i^2$, $A_i := \prod_{k < i} B_k$, and $B := \prod_{i=1}^3 B_i$, obeying $\sum_{k < i} b_k \le 10^{-9} e_i$ in~\eqref{eq:ta-exp-sep}. Every earlier extra spoke $e_r'$ with date $d^{(r)} < d$ has a unique first level $i_r \in \{1, 2, 3\}$ where $d^{(r)}$ differs from~$d$. At levels $i > i_r$, spoke $e_r'$ already finishes strictly before $d$'s level-$i$ parent~$\mathfrak{a}$. At levels $i < i_r$, it shares both parent~$\mathfrak{a}$ and child date $(d_{i, 1}, d_{i, 2}) \in [U_i]^2$.

Because there are three levels and at most two extra spokes, some level $i \in \{1, 2, 3\} \setminus \{i_1, i_2\}$ exists. Inside~$d$'s level-$i$ parent~$\mathfrak{a}$, both extra spokes are either already finished or share $(d_{i, 1}, d_{i, 2})$. The collision therefore collapses to three distinct actor--color entries fixed before~$\mathfrak{a}$'s key cuts. Lemma~\ref{lem:tight-three-entries} places $1 + 2 U_i$ separated key cuts: first priority keys $\pi \in [N]$, then first-digit symbol keys in increasing priority order, and finally second-digit symbol keys in decreasing priority order. If two designated entries share a priority ($p_1 = p_2$), at most $2 N / U_i$ priority keys permit them. If $p_1 < p_2$, then either $p_2$ is strictly last on the first digit ($p_3 < p_2$) or $p_1$ is strictly last on the second digit ($p_3 \ge p_2$). Because the remaining two distinct elementary entries share at most $r_{\mathrm{int}} := \lfloor J^2 \ln N \rfloor$ symbols, at most $2 M_{\mathrm{list}} r_{\mathrm{int}} N / \sqrt{U_i}$ keys permit the collision across $M_{\mathrm{list}} \le P^{o(1)}$ candidate triples~\eqref{eq:ta-three-entries}. Lemma~\ref{lem:tight-nested-tables} establishes the underlying $12$-field raw domains ($|D| \in [0.99, 1.01] P_S / B$), header codes, Gram orthogonality~\eqref{eq:ta-gram}, and omitted-date counts ($\le B P^{-b_1 / 5}$ initial, $\le A_i^2 B P^{-e_i + o(1)}$ later at level~$i$). Lemma~\ref{lem:tight-omitted-dates} diverts omitted dates cleanly into four star palettes (split into $m' A_\ell$ parts, filtered via Theorem~\ref{thm:adv-psf}) plus one matching palette when both endpoints mark the same pair.

\paragraph{Chronological tag potentials and restoration crossings (Section~\ref{sec:tight-moving-tools}).}
Section~\ref{sec:tight-moving-tools} turns moving-star events into KL charges on arbitrary observation trees. Lemma~\ref{lem:tight-low-prob-sharp} trims low-probability exception links and builds five standalone girth-free guarded filters using $r = \lceil \sqrt{m'} \rceil$. Lemma~\ref{lem:tight-rootless-kl} combines the chronological cutoff realization of Lemma~\ref{lem:tight-cutoff-real} with the rootless decorated-forest potential of Lemma~\ref{lem:tight-rootless-pot} to obtain~\eqref{eq:tmt-rootless-kl}, together with the anchored KL bound~\eqref{eq:tmt-anchored-kl}. For each tracked label~$\ell$ of block~$A$, Lemma~\ref{lem:tight-pot-step} analyzes $\Psi_\ell := p_\ell \ln(M_\ell / \beta_A) \ge 0$, which drops by $p_\ell(\mathrm{KL}(q_\ell \| q_{M_\ell}) - \mathrm{KL}(q_\ell \| q_{\beta_A}))$ on each draw. Using $u \ln(1 + r) - d(u, b) \le b r$, it leaves non-requesting outcomes free and bounds entry, scaling, and stopping transfers.

To prevent conflicting auxiliary signals, Lemma~\ref{rem:tmt-filter-order} sets the composition rule. Apply all auxiliary-passive deterministic filters first, treating auxiliary nodes as adversarial single-child continuations. Then run the unique core small-set filter that actively selects declarations, monitors, and keys on surviving menus. Lemma~\ref{lem:tight-marked-block} caps links into merging blocks via static ball queries. To charge repeated denominator restorations, Lemma~\ref{lem:tight-disjoint-odds} tracks $Y_t := \ln(p_U(t) / p_E(t))$ for $E \subseteq U$: by Bayes' rule, $\mathrm{e}^{Y_t}$ is a nonnegative $\Prb_E$-supermartingale, so optional stopping bounds the total variation across pairwise disjoint retrospective intervals~\eqref{eq:tmt-crossing}. Telescoping along a path of at most $D_{\mathrm{blk}}$ retained links converts each share drop from $\theta_{\mathrm{hi}}$ to $\theta_{\mathrm{lo}}$ into disjoint interval crossings~\eqref{eq:tmt-restorations}. Finally, Lemmas~\ref{lem:tight-near-key-info}, \ref{lem:tight-simul-signals}, and~\ref{lem:tight-post-mask-gate} bound local key information, verify the composite-draw chain rule~\eqref{eq:tmt-chain-dom} and roster dominance~\eqref{eq:tmt-roster-dom}, and pay for post-mask gates installed between key cuts and declaration cuts.

\paragraph{Short star grids and observation ordering (Section~\ref{sec:tight-short-grids}).}
Section~\ref{sec:tight-short-grids} lays out the rank grid on $2 \le a \le X^{\delta_1}$~\eqref{eq:tsg-standing}. With $T := \Pow(X^{0.08})$ and $\pi := J_0^{-8}$, it sets long-stage width $W := q J_0 T$, short-stage width $W_0 := q J_0 / \sigma$, subdivision width $D := \pi q$, and dyad step lengths $h_g := D 2^{-3g}$ and $h'_g := h_g / (g 2^{2g})$~\eqref{eq:tsg-lengths}. (The coarse step $h := C_0 q / \sigma$, step count $m := J_0 / C_0$, and budget $p := 128 a h$ appear in Sections~\ref{sec:tight-active-periods} and~\ref{sec:tight-main}.) Using $\delta := 1 / (C_0 \sigma^2)$, it splits dyads at $G := \Pow_\le(\delta J_0)$~\eqref{eq:tsg-split}.

Algorithm~\ref{alg:tsg-cascade} routes every copy with $\lambda < g_0$ through a four-stage cascade. Cross-stage edges take private $16a$-color palettes, and edges near $h_{\min} \Z$ enter a strip matching reserve. Equal-header pairs enter the decoupled long procedure of Lemma~\ref{lem:tight-long-grid}, which separates density-$\pi$ static $W_0$-block masks from $D$-subdivision cooldowns and discounted queues. Its failure probability is $2^{-\Omega(X)}$, the sole randomized failure inside the entire small-gap engine. Unequal-header pairs with $G < g < g_0$ enter the upper short pool (Lemma~\ref{lem:tight-upper-short}), costing $O(C_P^{\mathrm{up}} C_0 a q \sigma)$ colors. Remaining pairs with $g \in E_0 = \{1, 2, 4, \dots, G\}$ enter the lower short pool (Lemma~\ref{lem:tight-short-rights}), where micro- and fine-boundary votes cap losses and inactive roster cuts~$\gamma_\tau$ bound $|R_\tau(v)| \le Q$. Lemma~\ref{lem:tight-obs-order} orders all observation-only cutoffs (join, $\gamma_\tau$, tag checkpoint, $\Delta_{\mathrm{cut}} = \lceil X^{0.42} \rceil$-spaced parent-start cuts, and window end) in strictly increasing rank with zero rank-volume cost, guarded by~\eqref{eq:tsg-guard}. Theorem~\ref{thm:tight-short-closure} supplies five standalone girth-free filters $F_1, \dots, F_5$ handling all personal-end and large-volume ($s > (m')^2$) hits, reducing closure to proving $b \le C_{\mathrm{sm}} (a + 1) s$ for $s \le (m')^2$.

\paragraph{Two-account potentials and accelerated active periods (Section~\ref{sec:tight-active-periods}).}
When each coarse step is subdivided into $K_* \gg 1$ fine slots ($m' = K_* m$, $\ln(2 m') = o(J^{1/3})$), charging per-slot rosters $R_x$ would cost $O(m' Q s)$, which breaks the $O(a s)$ target (Remark~\ref{rem:tap-unaccel} records the simpler all-visit analysis for $K_* = 1$). Instead, Section~\ref{sec:tight-active-periods} replaces per-slot rosters with terminal period weights $R_{x, c, D}$ counting only the~$b$ selected arms once per $(x, c, D)$, satisfying $\sum R_{x, S, D} \le 3 (C_T(m + G) + 1) b$, with $U_{x, S, D} := R_{x, S, D} + R_{x, S, D^+}$.

The base denominator~\eqref{eq:tap-denom} takes the form $W_\ell^{\mathrm{base}} = D_A B_A + \sum_{(x, S, D) \in T_\ell} R_{x, S, D}$, where $D_A \in \{1, B^{12}\}$ and $M_\ell$ adds $\lambda_\ell B_\ell$ ($\lambda_\ell = P^{0.30}$ for multiple blocks, $B^5$ for far singletons, and $1$ otherwise) plus active gates. Running \emph{two} coupled accounts handles both physical and near-singleton scores simultaneously. \emph{Account~1} keeps $D_A = B^{12}$ permanently, so it pays no restorations. It charges all physical scores and all \emph{favorable} near scores (some tracked~$v$ has $p_v > P^{-0.2} \beta_A$), using level-$i$ coarsened copies~\eqref{eq:tight-ms-coarse} to avoid dividing $2 e_3$ by~$b_1$. \emph{Account~2} starts at $D_A = B^{12}$ and runs \emph{Drop~(a)} ($D_A : B^{12} \to 1$, free) before a near-singleton key test whenever every tracked~$v$ obeys $p_v \le P^{-0.2} \beta_A$. It runs \emph{Restoration~(b)} ($D_A : 1 \to B^{12}$) only in birth slots when the listed birth member has $p_v > \beta_A / B^{12}$, paying at most $12 \ln B$.

Under an abstract clocked slice schedule~\textup{(S1)}--\textup{(S4)}, Lemmas~\ref{lem:tight-visiting-menus}, \ref{lem:tight-visiting-gates}, and~\ref{lem:tight-visiting-scores} establish per-period receipt caps $L_g = C_1^{\mathrm{rec}} g 2^{2g}$, surviving menus $|C_{e, S}| \ge \frac{1}{25} P_S / B$, and three-entry parent resolution. They also install asymmetric gates ($F_g = 2^{C_F(g + 1)}$ on transmitters, $1$ on receivers), keeping mixed-origin sums at most $2 / P_S$. Algorithm~\ref{alg:tms-filters} layers three filters (marked-block, fresh-family, and remote-at-entry) after $F_1, \dots, F_5$. Lemma~\ref{lem:tap-phys} extracts at least $0.05 \ln P$ net per physical score, Lemma~\ref{lem:tap-near} extracts at least $0.04 b_i \ln P$ per near score, and Lemma~\ref{lem:tap-rest} bounds the restoration count via Lemma~\ref{lem:tight-disjoint-odds}. Because $b_\circ e_i < 10^{-10} b_i^2$, Lemma~\ref{lem:tap-solve} solves the two-account system with amplification factor at most $8000 b_\circ / b_1^2$~\eqref{eq:tms-amplified}.

\begin{quote}\small\noindent
\textbf{Small-set engine (Informal, Theorem~\ref{thm:tight-accel-periods}).}\enspace
\emph{Given any clocked slice schedule obeying~\textup{(S1)}--\textup{(S4)} with fine-slot ceiling $m'$ satisfying $\ln(2 m') = o(J^{1/3})$, the layered filters of Algorithm~\ref{alg:tms-filters} enforce $b \le C_{\mathrm{sm}} (a + 1) s$ for all $s \le (m')^2$ without incurring an $m' Q$ penalty. Combined with Theorem~\ref{thm:tight-short-closure}, the lower-pool excess stays at most $C_s a |V_*|$ for every subset~$V_*$, using total small-gap palette $O(C_0 a q \sigma + P)$ whenever $P \ge C_P a q \sigma$.}
\end{quote}

\paragraph{Tiled thin-tier clocks and six local MW filters (Section~\ref{sec:tight-clocks-mw}).}
As noted in Remark~\ref{rem:tcm-lower-bounds}, unsubdivided slots ($K_* = 1$) with arbitrary clocks, or irreversible receiver wins that kill a losing transmitter's color, force an $\Omega(\log^* G)$ palette overhead above~$p$. Section~\ref{sec:tight-clocks-mw} eliminates that loss while providing the schedule~\textup{(S1)}--\textup{(S4)} for Theorem~\ref{thm:tight-accel-periods} (Figure~\ref{fig:tiled-clock}).

\begin{figure}[htbp!]
  \centering
  \begingroup
\definecolor{archSlateBorder}{HTML}{1B446B}
\definecolor{archSlateFill}{HTML}{EDF3F8}
\definecolor{archTealBorder}{HTML}{165446}
\definecolor{archTealFill}{HTML}{ECF5F2}
\definecolor{archRustBorder}{HTML}{7D271A}
\definecolor{archRustFill}{HTML}{F9EFEA}
\definecolor{archGrayBorder}{HTML}{4A5568}
\definecolor{archGrayFill}{HTML}{F4F6F8}
\setlength{\fboxrule}{0.75pt}
\setlength{\fboxsep}{2.5pt}
\setlength{\unitlength}{1mm}
\begin{picture}(156,74)
  \put(4,64){\makebox(148,9)[c]{%
    \fcolorbox{archGrayBorder}{archGrayFill}{\parbox{144mm}{\centering\footnotesize
      \textbf{Short stage} of width $W_0 = q J_0 / \sigma$ \quad ($\delta = 1/(C_0 \sigma^2)$, lower-pool dyads $E_0 = \{1, 2, 4, \dots, G\}$)
    }}}}

  \put(25,64){\vector(0,-1){8}}
  \put(27,58.5){\makebox(56,3)[l]{\scriptsize $m = J_0 / C_0$ coarse steps}}

  \put(4,40){\makebox(42,16)[c]{%
    \fcolorbox{archSlateBorder}{archSlateFill}{\parbox{38mm}{\centering\footnotesize
      \textbf{Coarse step} $h$\\[1pt]
      {\scriptsize $h = C_0 q/\sigma$, $p = 128 a h$}
    }}}}
  \put(46,48){\vector(1,0){8}}
  \put(54,40){\makebox(98,16)[c]{%
    \fcolorbox{archSlateBorder}{archSlateFill}{\parbox{94mm}{\centering\scriptsize
      {\footnotesize\textbf{Shared bank of $R = O(Z)$ thin tiers} (Alg.~\ref{alg:tight-tiled-sched})}\\[2pt]
      $V = 2G$, $k_i = V^i$ copies of $6\gamma_{\max}$ slices; $K_* = (2G)^{R-1} = P^{o(1)}$ slots\\
      jump $2G+1 > G$ across parent blocks; $\le M+2G$ periods; $P = O(C_P p)$
    }}}}

  \put(103,40){\line(0,-1){6}}
  \put(38,34){\line(1,0){80}}
  \put(38,34){\vector(0,-1){6}}
  \put(118,34){\vector(0,-1){6}}
  \put(40,35.2){\makebox(60,3)[c]{\scriptsize fractional slice law $p_S(e)$}}

  \put(4,16){\makebox(68,12)[c]{%
    \fcolorbox{archRustBorder}{archRustFill}{\parbox{64mm}{\centering\scriptsize
      {\footnotesize\textbf{3 local MW filters at TX $x$}}\\[1pt]
      $F_1$: blocks $\cdot$ $F_2$: dates $\cdot$ $F_3$: microintervals ($N_j \le P$)
    }}}}
  \put(84,16){\makebox(68,12)[c]{%
    \fcolorbox{archRustBorder}{archRustFill}{\parbox{64mm}{\centering\scriptsize
      {\footnotesize\textbf{3 local MW filters at RX $y$}}\\[1pt]
      $F_4$: periods $\cdot$ $F_5$: dates $\cdot$ $F_6$: microintervals ($N_j \le P$)
    }}}}

  \put(38,16){\line(0,-1){4}}
  \put(118,16){\line(0,-1){4}}
  \put(38,12){\line(1,0){80}}
  \put(78,12){\vector(0,-1){4}}

  \setlength{\fboxrule}{0.95pt}
  \put(4,0){\makebox(148,8)[c]{%
    \fcolorbox{archTealBorder}{archTealFill}{\parbox{144mm}{\centering\scriptsize
      \textbf{Surviving slices $\mathcal{S}_{\mathrm{ok}}(e)$:} $> 58/64$ mass (slack $O(J)$) $\to$ $|C_S| \ge \frac{1}{25} P_S / B$ $\to$ filters + slice pruning (Alg.~\ref{alg:tight-short-policy})
    }}}}
\end{picture}
\endgroup
  \caption{Hierarchical subdivision and local slice-filter pipeline for the lower short pool $E_0 = \{1, 2, 4, \dots, G\}$ (Sections~\ref{sec:tight-clocks-mw} and~\ref{sec:tight-main}). Each short stage of width $W_0 = q J_0 / \sigma$ splits into $m = J_0 / C_0$ coarse steps of width~$h$, which a shared bank of $R = O(Z)$ vanishingly thin tiers subdivides into $K_* = (2G)^{R - 1} = P^{o(1)}$ fine slots (Algorithm~\ref{alg:tight-tiled-sched}). On each arrival, six local deterministic multiplicative-weights filters (three at transmitter~$x$, three at receiver~$y$) keep strictly more than $58/64$ of the fractional slice weight while paying only $\ln N_j = O(J)$ slack (Lemma~\ref{lem:tight-mw-filter}).}
  \label{fig:tiled-clock}
\end{figure}

First, Lemma~\ref{lem:tight-path-weight} enforces the pre-issue clock rule $T_c(j) - T_c(i) \ge g$ against the \emph{new} dyad~$g$, bounding outgoing path weight by $G + T_c(m) - T_c(0)$ and encoding every reverse-address tree in $1 + 2m + (C + 2)(G + T_c(m) - T_c(0))$ bits, hence $2^{O_C(m + G)}$ members~\eqref{eq:tcm-rev-addr}. Second, Lemma~\ref{lem:tight-band-part} partitions $E_0 = \{1, 2, \dots, 2^E\}$ bottom-up into clamped bands with $R \le 8 + 8\lceil \log_2 E \rceil = O(Z)$ shared tiers, $\sum b_k / \gamma_k < 1/2$, and $R_k \gamma_k \le 2^{14} g$~\eqref{eq:tcm-band-ratio}, while Lemma~\ref{lem:tight-phi-pot} supplies the slab-covering potential~$\phi_R$. Setting $V := 2G$ and $k_i := V^i$, Algorithm~\ref{alg:tight-tiled-sched} subdivides each coarse step into $K_* := V^{R - 1} = (2G)^{R - 1} = 2^{O(YZ)} = P^{o(1)}$ fine slots, rotating $k_i$ copies of $6 \gamma_{\max}$ slices on tier~$i$. Across active parent blocks, $T_S$ jumps by $2G + 1 > G$, keeping each slice to at most $M + 2G$ active periods while total slice reservations stay below $\frac{1}{2} \gamma_{\max} + 4 \gamma_{\max} = \frac{9}{2} \gamma_{\max} < 6 \gamma_{\max}$~\eqref{eq:tcm-slice-budget} and total palette stays $P \le 120 C_P p + 12 \gamma_{\max} K_* = O(C_P p)$ (Theorem~\ref{thm:tight-tiled-sched}).

Third, Algorithm~\ref{alg:tight-mw-filter} and Lemma~\ref{lem:tight-mw-filter} convert this fractional allocation into a deterministic per-slice guarantee using multiplicative weights with $\varepsilon = 1 / (2 C_{\mathrm{filt}})$ and $C_{\mathrm{filt}} = 64$. Excluding options whose weighted hit sum exceeds $C_{\mathrm{filt}}$ times the average drops strictly less than $1 / 64$ of the mass per filter. We intersect six filters: three local to transmitter~$x$ (blocks, dates, microintervals) and three local to receiver~$y$ (periods, dates, microintervals). This keeps strictly more than $58 / 64 > 7 / 8$ of the mass (Remark~\ref{rem:tcm-six-filters}, Table~\ref{tab:tight-mw-filters}). Because every filter lives on a single endpoint, its universe satisfies $N_j \le \#\{\text{slices}\} \cdot m' \cdot |E_0| \cdot B \cdot K_0 \le P$, yielding additive slack $O(\ln N_j) = O(J)$ rather than $\ln n \approx X$, which each unit slice $P_{\mathrm{unit}, i} = P^{1 - o(1)}$ absorbs.

\paragraph{Final assembly and uniform closure (Section~\ref{sec:tight-main}).}
Algorithm~\ref{alg:tight-short-policy} combines the tiled scheduler, six MW filters, omitted-date diversion, and up to $K_f \le 16$ downstream filters. Four details close the proof. First, suppose a downstream filter fails on a losing tree over the weighted multi-slice menu $\mu_e(c) = \tilde{p}_S(e) / |C_S|$. Averaging over $\tilde{p}_S(e)$ picks one slice $S^*(u)$ per node retaining at least $\frac{1}{400 K_f} P_{S^*(u)} / B$ losing colors, restoring single-slice reweighting while keeping all six MW bounds. Second, enforcing $L_g = C_1^{\mathrm{rec}} g 2^{2g}$ across each entire active period via one cross-slot receipt test eliminates fine-slot offsets from tags, recording only $k_D(\alpha) \in \{0, 1, 2\}$ ($2$ bits per period) plus unary dyad lengths~\eqref{eq:tm-tags}. Third, cumulative initial declarations $Z_{v, S, \tau}^{\mathrm{cum}} := \bigcup_{\tau' = \tau_{\mathrm{start}}(D)}^\tau Z_{v, S, \tau'}$~\eqref{eq:tm-Zcum} keep size below $P_S / \kappa$ across internal period slots (even when crossed during cleanup), and Table~\ref{tab:tight-gate-lifecycle} governs all eight gate transitions per boundary.

Fourth, fixing $C_0 = \sigma = 2^{k_0}$ to a large absolute constant sets $p = 128 a q$ and $\delta = 2^{-3 k_0} \le 10^{-3000}$, verifying every constant-$\sigma$ margin (Table~\ref{tab:tight-const-sigma}) and giving $P = O(a q)$. Placing all lower-pool roster cuts and long-stage block cuts on disjoint even ranks $2\Z$ with $\gamma_{\mathrm{in}} = 1/16$ composes cleanly with Theorem~\ref{thm:tight-large-gap} on $R_{\mathrm{out}} = 1 + 2\Z$ ($\gamma_{\mathrm{out}} = 1/16$, so $2(\gamma_{\mathrm{out}} + \gamma_{\mathrm{in}}) = 1/4 < 1/2$), yielding Theorem~\ref{thm:tight-small-arb} for all $2 \le a \le A(J)$~\eqref{eq:tm-AJ}. Finally, because $K_*$, $m'$, $G$, $m$, the slice count, and $\ln N$ do not depend on~$a$, shrinking $\delta_1 = 10^{-m_1}$ ($m_1 \ge 300$) and enlarging $k_0$ lifts the $O(a q)$ bound to all $2 \le a \le X^{\delta_1}$ (Table~\ref{tab:tight-uniform-margins}). Pairing this engine below $A_{\mathrm{pow}}(J) := 2^{\max(1, \lfloor (J - 2) / D_1 \rfloor)} < X^{\delta_1}$~\eqref{eq:tm-Apow} ($D_1 = 10^{m_1}$) with Theorem~\ref{thm:adv-subpower} above $A_{\mathrm{pow}}(J)$, and removing both advance ceilings via unpadded geometric restarts on $N_i = 2^{4^i}$ (Proposition~\ref{prop:toolkit-restarts}), establishes Theorem~\ref{thm:tight-uniform}.

\section{Smooth posterior declarations and nested star appointments}
\label{sec:tight-appointments}

This section supplies the shared appointment-table and posterior-declaration
machinery for Sections~\ref{sec:tight-moving-tools}--\ref{sec:tight-main}, with
all estimates simultaneous throughout play and no independence assumed among
adversarial arrivals. We adopt the Part~IV standing conventions (and write
$\log$ for $\ln$). Section~\ref{subsec:ta-smooth} constructs smoothed posterior
omission declarations and capped running-ratio monitors on finite decision trees,
compatible with Lemmas~\ref{lem:tight-post-prom}
and~\ref{lem:tight-simul-reweight}; Section~\ref{subsec:ta-weights} records the
deterministic multiplicative-weights tests; Section~\ref{subsec:ta-nested} builds
the three-level nested appointment tables, Gram and omitted-date bounds, and
primary menu width; Section~\ref{subsec:ta-three} proves the three-entry
collision test; and Section~\ref{subsec:ta-omitted} handles omitted-date
proposals using four star palettes and one matching palette.

Throughout, $[t]_0^1 := \min\{1, \max\{0, t\}\}$, $\mathrm{e}$ denotes the base
of $\ln$ (distinct from exponents $e_i$ and row indices $e$), and
$\Delta(\Omega)$ is the probability simplex on a finite nonempty set $\Omega$.
In a finite rooted decision tree $\mathcal{T}$ with transition laws $\pi_w$,
recall that the \emph{subtree expectation} $E_g(w; \pi)$ of a leaf-measurable
function $g$ is defined recursively by $E_g(\ell; \pi) := g(\ell)$ at leaves and
$E_g(w; \pi) := \sum_v \pi_w(v)\, E_g(v; \pi)$ internally; it is a polynomial in
$\pi$, avoids dividing by reach probabilities, and equals $\Exp_\pi[g \mid w]$
whenever $w$ has positive reach probability (Lemma~\ref{rem:tp-brouwer}).

\subsection{Smooth posterior declarations and window monitors}
\label{subsec:ta-smooth}

We first select small posterior omission sets at declaration nodes jointly with
posterior promotions and simultaneous reweighting, preserving losing-tree
legality and an asynchronous enrollment tower bound.

\begin{lemma}[Smooth posterior declarations]
\label{lem:tight-smooth-decl}
Let $\mathcal{T}$ be a finite rooted decision tree whose internal nodes are
partitioned into:
\begin{enumerate}
  \item[(i)] \emph{ordinary chance nodes} (including deterministic steps), each
    with a fixed distribution over its children;
  \item[(ii)] \emph{declaration nodes} $u \in \mathcal{U}_{\mathrm{decl}}$,
    each specified by history and equipped with a finite nonempty color set
    $S_u$ ($P_u := |S_u| \ge 1$), threshold $\kappa_u > 0$, a prescribed family
    of \emph{legal sets} containing
    \begin{equation}\label{eq:ta-legal-sets}
      \mathcal{L}_u := \bigl\{ R \subseteq S_u : |R| < P_u / \kappa_u \bigr\}
    \end{equation}
    (with a designated child $c(u, R)$ for each $R \in \mathcal{L}_u$; note
    $\varnothing \in \mathcal{L}_u$), and nonnegative leaf-measurable weights
    $(Z_{u,c})_{c \in S_u}$ on the leaves of $\mathcal{T}$ (or of $u$'s
    subtree), with $Z_u := \sum_{c \in S_u} Z_{u,c}$;
  \item[(iii)] optionally, finitely many \emph{posterior-signal nodes} governed
    by the continuous subtree-expectation maps of
    Lemmas~\ref{rem:tp-brouwer}(1) and~\ref{lem:tight-post-prom} (with fixed
    strictly positive shifts); and
  \item[(iv)] optionally, finitely many \emph{simultaneous-reweighting choice
    nodes} $v$ as in Lemma~\ref{lem:tight-simul-reweight}(2), each with
    $N_v \ge 1$ answers (children) and a finite nonempty family of rows $r$
    carrying weights $\delta_r > 0$, $\sum_r \delta_r \le 1$, and entries
    $w_{r,b} \ge 0$ equal to child-subtree expectations of prescribed
    nonnegative leaf-measurable functions.
\end{enumerate}
Then there exists a joint randomized policy $\pi^*$ on $\mathcal{T}$---leaving
ordinary chance laws untouched, placing $\pi^*_u \in \Delta(\mathcal{L}_u)$ at
each $u \in \mathcal{U}_{\mathrm{decl}}$, satisfying
Lemma~\ref{lem:tight-post-prom} at all nodes of~(iii), and satisfying
$N_v \delta_r p_{v,b} w_{r,b} \le \sum_{b'} p_{v,b'} w_{r,b'}$ for all $r, b$
(including zero rows) at every node of~(iv) (so other estimates using $p_v$ pay
factor $1/(N_v \delta_{\mathrm{ord}})$, e.g., $2/N_v$ for an all-ones row with
$\delta_{\mathrm{ord}} = 1/2$)---such that:
\begin{enumerate}
  \item \emph{(Product limit and forced omission.)} At every
    $u \in \mathcal{U}_{\mathrm{decl}}$, writing
    $h_c := E_{Z_{u,c}}(u; \pi^*)$ and
    $h := E_{Z_u}(u; \pi^*) = \sum_{c \in S_u} h_c$, $\pi^*_u$ is supported on
    $\mathcal{L}_u$ as a product law with independent inclusion marginals
    $q^*_{u,c} \in [0, 1]$ satisfying:
    \begin{enumerate}
      \item[(a)] if $h > 0$ and $P_u h_c > 2\kappa_u h$, then $q^*_{u,c} = 1$
        ($c$ is omitted with probability~$1$); if $P_u h_c < \kappa_u h$, then
        $q^*_{u,c} = 0$;
      \item[(b)] whenever $q^*_{u,c} < 1$ (in particular, if $c$ passes with
        positive probability at $u$), $P_u h_c \le 2\kappa_u h$;
      \item[(c)] if $u$ has positive reach probability and $h = 0$, then
        $Z_u = 0$ (hence $Z_{u,c} = 0$ for all $c \in S_u$) on every
        positive-probability continuation from $u$.
    \end{enumerate}
    In particular, $P_u$ and $\kappa_u$ may vary by node---e.g., $P_u = P$ with
    $\kappa_u \in \{\kappa, P^{e_i}, B^\eta\}$, or $P_u = P_S$ on a slice $S$
    with $\kappa_u = \theta_\tau \in \{2\kappa, 2\kappa L_D\}$. Finitely many
    simultaneous declarations $j \in \mathcal{J}_u$ may share one node $u$ via
    the product of their laws on $\prod_{j \in \mathcal{J}_u} \mathcal{L}_{u,j}$,
    with every $(h_{u,j,c}, h_{u,j})$ evaluated at $u$.
  \item \emph{(Asynchronous enrollment tower property.)} Let
    $\mathcal{E} \subseteq \mathcal{U}_{\mathrm{decl}}$ meet each root-to-leaf
    path at most once, representing one enrollment of a site $x$ on a common
    color set $S$ ($P_S = |S|$) with common nonnegative leaf-measurable weights
    $(Z_{x,c})_{c \in S}$, $Z_x = \sum_{c \in S} Z_{x,c}$, and thresholds
    $\kappa_u \le \theta$ for fixed $\theta > 0$ (possibly at varying depths).
    For fixed $c \in S$, let $\mathrm{pass}$ be the event of visiting some
    $u \in \mathcal{E}$ and drawing $R_u \in \mathcal{L}_u$ with $c \notin R_u$
    ($\ind_{\mathrm{pass}} = 0$ if $\mathcal{E}$ is not visited). At every node
    $w$ with positive reach probability and no strict ancestor in $\mathcal{E}$
    (including $w \in \mathcal{E}$),
    \begin{equation}\label{eq:ta-tower}
      \Exp_{\pi^*}\bigl[P_S Z_{x,c}\, \ind_{\mathrm{pass}} \mid w\bigr]
      \le 2\theta\, \Exp_{\pi^*}\bigl[Z_x \mid w\bigr],
    \end{equation}
    while $P_S Z_{x,c}\, \ind_{\mathrm{pass}} = P_S Z_{x,c}$ identically on
    every passing child of a reached $u \in \mathcal{E}$.
  \item \emph{(Losing-tree semantics.)} In a losing-tree proof for a
    deterministic online filter, each declaration is a procedure choice: if the
    target guarantee fails, backward induction retains a losing continuation for
    \emph{every} $R \in \mathcal{L}_u$ at each $u \in \mathcal{U}_{\mathrm{decl}}$
    (alongside all keys surviving deterministic tests, or a prescribed losing
    fraction for an added key filter, at key nodes, and the prescribed losing
    fraction of colors at proposal nodes). The construction applies to this
    finite tree---even under arbitrary stopped tests along the prefix---because
    deterministic menu and key-survival bounds hold for all legal declared sets
    independently of the trial law.
\end{enumerate}
The same holds verbatim when $\mathcal{T}$ includes finitely many additional
simplex-valued nodes whose maps depend continuously on $\pi$ and a common
smoothing parameter $\varepsilon > 0$ (such as the monitor nodes of
Lemma~\ref{lem:tight-smooth-monitor}).
\end{lemma}

\begin{proof}
\textbf{Smoothed map, limit $\varepsilon \downarrow 0$, and part~(1).}
Let $\mathcal{K}$ be the product of $\Delta(\mathcal{L}_u)$ over
$u \in \mathcal{U}_{\mathrm{decl}}$, the signal cubes $[0, 1]^{|\mathcal{S}(w)|}$
of~(iii), the choice simplices $\Delta(\mathcal{C}(v))$ of~(iv), and any
additional continuous-node simplices. For $\varepsilon > 0$, $\pi \in \mathcal{K}$,
and $u \in \mathcal{U}_{\mathrm{decl}}$, set
$h_c := E_{Z_{u,c}}(u; \pi) \ge 0$,
$h := E_{Z_u}(u; \pi) = \sum_{c \in S_u} h_c \ge 0$, and define via~\eqref{eq:tp-smooth-ramp}
\begin{equation}\label{eq:ta-smooth-decl}
  q_{u,c}^{(\varepsilon)}(\pi)
  := \rho_{\kappa_u, \varepsilon}(P_u h_c, h)
  = \left[\frac{P_u h_c - \kappa_u h}{\kappa_u (h + \varepsilon)}\right]_0^1
  \in [0, 1]
  \qquad (c \in S_u).
\end{equation}
Put $A_u(\pi) := \{c \in S_u : q_{u,c}^{(\varepsilon)}(\pi) > 0\}$. If
$A_u(\pi) \neq \varnothing$, then $h > 0$ (since $h = 0$ forces $h_c = 0$ for
all $c$) and $h_c > (\kappa_u / P_u) h$ for all $c \in A_u(\pi)$; summing gives
$|A_u(\pi)| < P_u / \kappa_u$, which also holds if $A_u(\pi) = \varnothing$.
Thus $R \subseteq A_u(\pi) \implies R \in \mathcal{L}_u$, while
$R \not\subseteq A_u(\pi) \implies \prod_{c \in R} q_{u,c}^{(\varepsilon)}(\pi) = 0$.
Hence
\[
  \Phi_u^{(\varepsilon)}(\pi)(R)
  := \prod_{c \in R} q_{u,c}^{(\varepsilon)}(\pi)
     \prod_{c \in S_u \setminus R} \bigl(1 - q_{u,c}^{(\varepsilon)}(\pi)\bigr)
  \qquad (R \in \mathcal{L}_u)
\]
lies in $\Delta(\mathcal{L}_u)$ and is continuous in $\pi \in \mathcal{K}$ by
Lemma~\ref{rem:tp-brouwer}(1), even when $u$ has reach probability~$0$; for a
simultaneous batch $\mathcal{J}_u$, take
$\prod_{j \in \mathcal{J}_u} \Phi_{u,j}^{(\varepsilon)}(\pi)(R_j)$.

Combine $\Phi_u^{(\varepsilon)}$ with the $\varepsilon$-independent maps
of~(iii), the smoothed choice maps $\widetilde{p}^{(\varepsilon)}$ from the proof of
Lemma~\ref{lem:tight-simul-reweight}(2) ($\zeta = \varepsilon$), and any
additional $\varepsilon$-smoothed maps, and apply Lemma~\ref{rem:tp-brouwer}(1)
with auxiliary coordinates $q_{u,c}^{(\varepsilon)}$. Along the resulting
$\varepsilon_k \downarrow 0$ with fixed points $\pi^{(k)} \to \pi^*$ and
$q_{u,c}^{(k)} := q_{u,c}^{(\varepsilon_k)}(\pi^{(k)}) \to q^*_{u,c} \in [0, 1]$,
all guarantees of~(iii) and all inequalities~\eqref{eq:twp-simul-tree} of~(iv)
(including zero rows) pass to the limit, and each $\pi_u^*$ is supported on
$\mathcal{L}_u$ with
$\pi_u^*(R) = \prod_{c \in R} q_{u,c}^* \prod_{c \in S_u \setminus R} (1 - q_{u,c}^*)$
(so every $R \notin \mathcal{L}_u$ has limiting product weight~$0$, giving
marginal $q_{u,c}^*$). Lemma~\ref{rem:tp-brouwer}(2) applied to
$(P_u h_c^{(k)}, h^{(k)}) \to (P_u h_c, h)$ at $\tau = \kappa_u$ (using
$h = 0 \implies h_c = 0$) yields~(1a) and~(1b). For~(1c),
$0 = h = \Exp_{\pi^*}[Z_u \mid u]$ and $Z_u = \sum_{c \in S_u} Z_{u,c} \ge 0$
force $Z_u = 0$ on every positive-probability leaf below $u$.

\textbf{Parts~(2) and~(3).}
For~(2), let $\mathcal{E}_+(w)$ comprise all $u \in \mathcal{E}$ in $w$'s
subtree (including $w$ if $w \in \mathcal{E}$) with $\Prb_{\pi^*}(u \mid w) > 0$;
their reach events are pairwise disjoint since $\mathcal{E}$ meets each path at
most once. For $u \in \mathcal{E}_+(w)$, put $\mathrm{pass}_u := \{c \notin R_u\}$,
$h_c := \Exp_{\pi^*}[Z_{x,c} \mid u]$, and $h := \Exp_{\pi^*}[Z_x \mid u]$.
If $q_{u,c}^* = 1$, then
$\Exp_{\pi^*}[P_S Z_{x,c}\, \ind_{\mathrm{pass}_u} \mid u] = 0 \le 2\theta h$.
If $q_{u,c}^* < 1$, then $Z_{x,c} \ge 0$, $\ind_{\mathrm{pass}_u} \le 1$,
part~(1b), and $\kappa_u \le \theta$ give
$\Exp_{\pi^*}[P_S Z_{x,c}\, \ind_{\mathrm{pass}_u} \mid u] \le P_S h_c \le 2\kappa_u h \le 2\theta\, \Exp_{\pi^*}[Z_x \mid u]$.
Weighting by $\Prb_{\pi^*}(u \mid w)$, summing over $u \in \mathcal{E}_+(w)$,
and using $Z_x \ge 0$ gives
\begin{align*}
  \Exp_{\pi^*}\bigl[P_S Z_{x,c}\, \ind_{\mathrm{pass}} \mid w\bigr]
  &= \sum_{u \in \mathcal{E}_+(w)} \Prb_{\pi^*}(u \mid w)\,
      \Exp_{\pi^*}\bigl[P_S Z_{x,c}\, \ind_{\mathrm{pass}_u} \mid u\bigr] \\
  &\le 2\theta \sum_{u \in \mathcal{E}_+(w)} \Prb_{\pi^*}(u \mid w)\,
      \Exp_{\pi^*}[Z_x \mid u]
  \le 2\theta\, \Exp_{\pi^*}[Z_x \mid w],
\end{align*}
proving~\eqref{eq:ta-tower}. On any child $c(u, R)$ with $c \notin R$,
$\ind_{\mathrm{pass}} = 1$ identically on its subtree. For~(3), since every
$R \in \mathcal{L}_u$ is available online regardless of $\pi^*$, failure of the
target guarantee yields via backward induction a finite losing tree retaining a
losing subtree beneath every $R \in \mathcal{L}_u$ (and the surviving/losing
sets at key and proposal nodes), to which parts~(1) and~(2) apply.
\end{proof}

Next we construct a running monitor that permanently bars any color whose
posterior share of a terminal mass $Z_x$ spikes above $2 P^{-0.3}$ during an
observation window (e.g., from roster entry to an observed local stop before
any proposal at $x$).

\begin{lemma}[Smooth running monitor and overflow bound]
\label{lem:tight-smooth-monitor}
Let $\mathcal{T}$ be as in Lemma~\ref{lem:tight-smooth-decl}, fix $P \ge 2$, and
set $K_{\mathrm{cap}} := \lceil P^{0.5} \rceil$. Attach a finite family of
monitors $\alpha \in \mathcal{M}$ as follows. Each $\alpha$ has a finite
nonempty, deterministically ordered color domain $S_\alpha$, nonnegative
leaf-measurable weights $(Z_{\alpha, c})_{c \in S_\alpha}$ with
$Z_\alpha := \sum_{c \in S_\alpha} Z_{\alpha, c}$, and at most one \emph{entry
node} $w_0$ per root-to-leaf path, initialized to
$(B_{w_0}, \mathrm{ov}_{w_0}) := (\varnothing, 0)$. Immediately after each
designated original observation in $\alpha$'s active window (inside $w_0$'s
subtree, ending at an observed local stop, and never after auxiliary monitor or
signal nodes), insert a \emph{monitor node} $u$ (testing finitely many monitors
jointly via the product of their updated state sets), with a \emph{reference
node} $\mathrm{ref}_\alpha(u)$ on the $w_0$--$u$ path inclusive:
\begin{itemize}
  \item \emph{post-draw:} $\mathrm{ref}_\alpha(u) := u$ (after the original
    observation, before the monitor transition);
  \item \emph{pre-draw:} insert $u$ immediately after every child of an original
    node $w$ and set $\mathrm{ref}_\alpha(u) := w$.
\end{itemize}
From the inherited state $(B_u, \mathrm{ov}_u)$ ($B_u \subseteq S_\alpha$,
$|B_u| \le K_{\mathrm{cap}}$, $\mathrm{ov}_u \in \{0, 1\}$), define
$f_{u,\alpha} : 2^{S_\alpha} \to \mathcal{L}_{u,\alpha}^{\mathrm{mon}}$ by
scanning $c \in R \setminus B_u$ in the fixed order of $S_\alpha$, inserting $c$
into the barred set while its size is below $K_{\mathrm{cap}}$, and setting
$\mathrm{ov}' := 1$ iff $\mathrm{ov}_u = 1$ or some $c \in R \setminus B_u$
cannot be inserted; here $\mathcal{L}_{u,\alpha}^{\mathrm{mon}}$ is the set of
reachable states $(B', \mathrm{ov}')$ with $|B'| \le K_{\mathrm{cap}}$. (In a
losing-tree proof, retain a losing continuation beneath every state in
$\mathcal{L}_{u,\alpha}^{\mathrm{mon}}$ and include monitor outcomes in the
observation filtration for all posterior charges.)

Then there exists a joint policy $\pi^*$ on $\mathcal{T}$---preserving all
guarantees of Lemma~\ref{lem:tight-smooth-decl} (including
Lemmas~\ref{lem:tight-post-prom} and~\ref{lem:tight-simul-reweight})---such
that for every $\alpha \in \mathcal{M}$:
\begin{enumerate}
  \item \emph{(Cap and legality.)} Along every realization, $B$ is
    nondecreasing, $|B| \le \lceil P^{0.5} \rceil$, and vetoing $B$ stays legal
    even when $\mathrm{ov} = 1$.
  \item \emph{(Forced bar or overflow, and request threshold.)} At every
    monitor node $u$ for $\alpha$, with
    $h_c := E_{Z_{\alpha, c}}(\mathrm{ref}_\alpha(u); \pi^*)$ and
    $h := E_{Z_\alpha}(\mathrm{ref}_\alpha(u); \pi^*)$:
    \begin{enumerate}
      \item[(a)] if $h > 0$ and $h_c / h > 2 P^{-0.3}$, then with probability~$1$
        under $\pi^*_u$ the updated state $(B', \mathrm{ov}')$ satisfies
        $c \in B'$ or $\mathrm{ov}' = 1$;
      \item[(b)] $\pi^*_u$ is the pushforward under $f_{u,\alpha}$ of
        independent $\mathrm{Bern}(r^*_{u,c})$ requests ($c \in S_\alpha$) with
        $P^{0.3} h_c \ge h$ whenever $r^*_{u,c} > 0$ (so $h_c / h \ge P^{-0.3}$
        if $h > 0$);
      \item[(c)] if $\mathrm{ref}_\alpha(u)$ has positive reach probability and
        $h = 0$, then $Z_\alpha = 0$ on every positive-probability continuation
        from $\mathrm{ref}_\alpha(u)$.
    \end{enumerate}
  \item \emph{(Overflow mass bound.)} Letting $\mathrm{overflow}_\alpha$ be the
    event that $\mathrm{ov}$ ever becomes~$1$ for $\alpha$, every reached entry
    node $w_0$ of $\alpha$ satisfies
    \begin{equation}\label{eq:ta-overflow}
      \Exp_{\pi^*}\bigl[Z_\alpha\, \ind_{\mathrm{overflow}_\alpha} \mid w_0\bigr]
      \le P^{-0.2}\, \Exp_{\pi^*}[Z_\alpha \mid w_0],
    \end{equation}
    and unconditionally
    $\Exp_{\pi^*}[Z_\alpha\, \ind_{\mathrm{overflow}_\alpha}]
    \le P^{-0.2}\, \Exp_{\pi^*}[Z_\alpha]$.
    (Replacing $P^{0.3}$ by $\rho_0^{-1}$ for $\rho_0 \in (0, 1)$ and
    $\lceil P^{0.5} \rceil$ by any integer $K_{\mathrm{cap}} \ge 1$ replaces
    $P^{-0.2}$ by $(\rho_0 K_{\mathrm{cap}})^{-1}$.)
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Smoothed pushforward map and parts~(1) and~(2).}
For $\varepsilon > 0$, policy $\pi$, monitor node $u$, active monitor $\alpha$
at $u$, and $c \in S_\alpha$, set
$h_c := E_{Z_{\alpha, c}}(\mathrm{ref}_\alpha(u); \pi) \ge 0$,
$h := E_{Z_\alpha}(\mathrm{ref}_\alpha(u); \pi) = \sum_{c' \in S_\alpha} h_{c'} \ge 0$,
and define via~\eqref{eq:tp-smooth-ramp}
\begin{equation}\label{eq:ta-smooth-mon}
  r_{u,\alpha,c}^{(\varepsilon)}(\pi)
  := \rho_{P^{-0.3}, \varepsilon}(h_c, h)
  = \left[\frac{P^{0.3} h_c - h}{h + \varepsilon}\right]_0^1
  \in [0, 1].
\end{equation}
Let $\Psi_{u,\alpha}^{(\varepsilon)}(\pi) \in \Delta(\mathcal{L}_{u,\alpha}^{\mathrm{mon}})$
be the pushforward under $f_{u,\alpha}$ of
$\bigotimes_{c \in S_\alpha} \mathrm{Bern}(r_{u,\alpha,c}^{(\varepsilon)}(\pi))$
(taking products over simultaneous monitors at $u$); it is continuous in $\pi$
by Lemma~\ref{rem:tp-brouwer}(1). Applying Lemma~\ref{lem:tight-smooth-decl}
with auxiliary coordinates $r_{u,\alpha,c}^{(\varepsilon)}$ gives
$\pi^{(k)} \to \pi^*$ and $r_{u,\alpha,c}^{(k)} \to r^*_{u,\alpha,c} \in [0, 1]$.

Part~(1) follows from the definition of $\mathcal{L}_{u,\alpha}^{\mathrm{mon}}$,
and continuity yields the product-pushforward structure in~(2b). Applying
Lemma~\ref{rem:tp-brouwer}(2) at $\tau = P^{-0.3}$ to
$(h_c^{(k)}, h^{(k)}) \to (h_c, h)$ yields~(2a) ($h > 0$ and
$h_c > 2 P^{-0.3} h \implies r^*_{u,\alpha,c} = 1$, forcing $c \in B'$ or
$\mathrm{ov}' = 1$) and the threshold in~(2b)
($r^*_{u,\alpha,c} > 0 \implies P^{0.3} h_c \ge h$). Part~(2c) follows from
$Z_\alpha \ge 0$ as in Lemma~\ref{lem:tight-smooth-decl}(1c).

\textbf{Martingale maximal inequality and part~(3).}
Fix $\alpha \in \mathcal{M}$ (dropping the subscript) and a reached entry node
$w_0$. If $\Exp_{\pi^*}[Z \mid w_0] = 0$, both sides of~\eqref{eq:ta-overflow}
vanish since $Z \ge 0$. Assume $\Exp_{\pi^*}[Z \mid w_0] > 0$, and define on the
subtree $\mathcal{T}_{w_0}$ rooted at $w_0$ the probability measure
\[
  \mathbb{Q}(A)
  := \frac{\Exp_{\pi^*}[Z\, \ind_A \mid w_0]}{\Exp_{\pi^*}[Z \mid w_0]}.
\]
Every $v \in \mathcal{T}_{w_0}$ with $\mathbb{Q}(v) > 0$ has
$\Prb_{\pi^*}(v \mid w_0) > 0$ and $h(v) := \Exp_{\pi^*}[Z \mid v] > 0$. Let
$(V_t)_{t=0}^T$ be the node at depth $t$ below $w_0$ (repeating leaves once
reached, where $T$ is the height of $\mathcal{T}_{w_0}$), with natural
filtration $(\mathcal{F}_t)_{t=0}^T$. For $c \in S$ and $v \in \mathcal{T}_{w_0}$
with $h(v) > 0$, put $Y_c(v) := h_c(v) / h(v) \ge 0$, where
$h_c(v) := \Exp_{\pi^*}[Z_c \mid v]$. Then $\sum_{c \in S} Y_c(v) = 1$, and at
every non-leaf $v$ with $\mathbb{Q}(v) > 0$, children $v'$ satisfy
$\mathbb{Q}(v' \mid v) = \pi^*_v(v') h(v') / h(v)$, so (since
$h(v') = 0 \implies h_c(v') = 0$)
\[
  \Exp_{\mathbb{Q}}\bigl[Y_c(V_{t+1}) \mid V_t = v\bigr]
  = \sum_{v' :\, h(v') > 0} \frac{\pi^*_v(v') h(v')}{h(v)} \cdot
    \frac{h_c(v')}{h(v')}
  = \frac{\sum_{v'} \pi^*_v(v') h_c(v')}{h(v)}
  = Y_c(v),
\]
while $V_{t+1} = v$ deterministically at leaves. Thus each $(Y_c(V_t))_{t=0}^T$
is a nonnegative $(\mathcal{F}_t)$-martingale under $\mathbb{Q}$.

By Doob's maximal inequality (optional stopping at
$\tau_c := \min(\{t : Y_c(V_t) \ge P^{-0.3}\} \cup \{T\})$),
\[
  \mathbb{Q}\!\left(\max_{0 \le t \le T} Y_c(V_t) \ge P^{-0.3}\right)
  \le P^{0.3}\, \Exp_{\mathbb{Q}}\bigl[Y_c(V_{\tau_c})\bigr]
  = P^{0.3}\, Y_c(w_0).
\]
Summing over $c \in S$,
$N_{\mathrm{hit}} := \sum_{c \in S} \ind_{\{\max_{0 \le t \le T} Y_c(V_t) \ge P^{-0.3}\}}$
satisfies $\Exp_{\mathbb{Q}}[N_{\mathrm{hit}}] \le P^{0.3}$. Along any
root-to-leaf path in $\mathcal{T}_{w_0}$ of positive $\mathbb{Q}$-mass, every
node has $h > 0$, and every monitor step $(B_u, \mathrm{ov}_u) \to (B', \mathrm{ov}')$
comes from some $R \subseteq S$ with $f_u(R) = (B', \mathrm{ov}')$ and
$r^*_{u,c} > 0$ for all $c \in R$. Since $\mathrm{ref}(u)$ lies on the
$w_0$--$u$ path and has $h(\mathrm{ref}(u)) > 0$, part~(2b) gives
$Y_c(\mathrm{ref}(u)) \ge P^{-0.3}$ for all $c \in R$. On $\mathrm{overflow}$,
the sets $R \setminus B_u$ must produce at least $K_{\mathrm{cap}} + 1$ distinct
colors ($K_{\mathrm{cap}}$ inserted into $B$, plus one triggering
$\mathrm{ov}' = 1$), so $N_{\mathrm{hit}} \ge K_{\mathrm{cap}} + 1$
$\mathbb{Q}$-almost surely on $\mathrm{overflow}$. By Markov's inequality,
\[
  \mathbb{Q}(\mathrm{overflow})
  \le \frac{\Exp_{\mathbb{Q}}[N_{\mathrm{hit}}]}{K_{\mathrm{cap}} + 1}
  < \frac{P^{0.3}}{\lceil P^{0.5} \rceil}
  \le P^{-0.2},
\]
yielding~\eqref{eq:ta-overflow} upon multiplying by $\Exp_{\pi^*}[Z \mid w_0]$.
Since $\mathrm{overflow}$ requires visiting a (unique) entry node $w_0$,
summing~\eqref{eq:ta-overflow} against $\Prb_{\pi^*}(w_0)$ over disjoint reached
entry nodes gives
$\Exp_{\pi^*}[Z\, \ind_{\mathrm{overflow}}] \le P^{-0.2}\, \Exp_{\pi^*}[Z]$.
Replacing $P^{0.3}$ by $\rho_0^{-1}$ and $\lceil P^{0.5} \rceil$ by
$K_{\mathrm{cap}}$ gives the general bound.
\end{proof}

\begin{remark}[Scope of the monitor bound]
\label{rem:ta-monitor-mass}
Even across $P^{o(1)}$ intervals and slices, $\lceil P^{0.5} \rceil$ permanent
bars per monitor total only $P^{0.5 + o(1)} \ll P / B$ (and may cover unused
roles as well as active contenders). Because~\eqref{eq:ta-overflow} bounds
$Z_\alpha$-\emph{mass}, applications must separately bound how many exceptional
counts one unit of $Z_\alpha$ can trigger.
\end{remark}

\subsection{Date, slot, and cross-stage weight tests}
\label{subsec:ta-weights}

We now record the deterministic multiplicative-weights tests that spread
personal uses across future dates or slots, and transition-revealed misses
across later stages of varying target density, given full target lists in
advance.

\begin{lemma}[Deterministic date, slot, and cross-stage weight tests]
\label{lem:tight-date-weight-tests}
Let $\mathcal{U}$ be a finite color universe and fix $C_{\mathrm{ov}} \ge 1$
and $C_1 > 0$ (canonically $C_{\mathrm{ov}} = 2$).
\begin{enumerate}
  \item \emph{(Online target-weight test: within-slot and cross-slot.)} Let
    $\mathcal{T}$ be a finite nonempty family of targets $T \subseteq \mathcal{U}$,
    each with a round $t(T) \in \{1, \dots, R\}$; put
    $\mathcal{T}_{>t} := \{T \in \mathcal{T} : t(T) > t\}$. Over online steps
    $s = 1, 2, \dots$ in nondecreasing rounds $t_s \in \{1, \dots, R\}$, suppose
    step $s$ supplies a nonempty domain $D_s \subseteq \mathcal{U}$ and rates
    $r_{s,T} \in [0, r_{\max}]$ ($T \in \mathcal{T}_{>t_s}$) with
    $|D_s \cap T| \le C_{\mathrm{ov}}\, r_{s,T}\, |D_s|$. Fix $C_2 \ge 2 C_1$
    with $C_2 r_{\max} \le 1$, initialize $w_T := 1$ for all $T \in \mathcal{T}$,
    and at step $s$:
    \begin{itemize}
      \item \emph{Veto:} exclude every $c \in D_s$ satisfying
        \begin{equation}\label{eq:ta-mw-veto}
          \sum_{T \in \mathcal{T}_{>t_s} :\, c \in T} w_T
          > C_1 \sum_{T \in \mathcal{T}_{>t_s}} r_{s,T}\, w_T
        \end{equation}
        (none if $\mathcal{T}_{>t_s} = \varnothing$).
      \item \emph{Update and expiry:} if step $s$ records an actual use on a
        surviving color $c_s \in D_s$, update every $T \in \mathcal{T}_{>t_s}$ by
        \begin{equation}\label{eq:ta-mw-upd}
          w_T \leftarrow (1 + \ind_{\{c_s \in T\}})\exp(-C_2 r_{s,T})\, w_T;
        \end{equation}
        otherwise (e.g., a use in a different slice or role), leave all weights
        unchanged. Drop each $T$ once the round reaches $t(T)$.
    \end{itemize}
    Then~\eqref{eq:ta-mw-veto} excludes at most $(C_{\mathrm{ov}} / C_1)|D_s|$
    colors per step, the active weight sum never increases, and deterministically
    for every $T \in \mathcal{T}$ the number $n_T$ of recorded uses (with
    multiplicity) landing in $T$ during rounds $t_s < t(T)$ satisfies
    \begin{equation}\label{eq:ta-mw-hits}
      n_T
      \le \frac{1}{\ln 2}\!\left(\ln|\mathcal{T}|
            + C_2 \sum_{s :\, t_s < t(T)} r_{s,T}\right),
    \end{equation}
    summing over actual recorded uses $s$ with $t_s < t(T)$. In particular:
    \begin{enumerate}
      \item[(a)] \emph{(Within-slot nested dates.)} If rounds index the
        $B = \prod_{i=1}^3 U_i^2$ final dates
        $d = ((d_{i,1}, d_{i,2}))_{i=1}^3 \in \prod_{i=1}^3 [U_i]^2$
        lexicographically, with rate
        \begin{equation}\label{eq:ta-rate-nested}
          r(D_s, T) := r(d_s, d(T)) := \prod_{\substack{(i,j) \in \{1,2,3\} \times \{1,2\} \\ d_{s,i,j} \neq d(T)_{i,j}}} U_i^{-1},
        \end{equation}
        where $d_s$ and $d(T)$ are the dates of $D_s$ and $T$ (one factor
        $U_i^{-1}$ per differing digit, so $r_{\max} = \max_i U_i^{-1}$), and at
        most $M_{\mathrm{date}}$ recorded uses occur per final date, then
        $\sum_{d < d(T)} r(d, d(T)) < 2^6 = 64$, so
        $n_T \le \frac{1}{\ln 2}(\ln|\mathcal{T}| + 64 C_2 M_{\mathrm{date}})$,
        and including at most $M_{\mathrm{date}}$ uses on $d(T)$ gives at most
        $\frac{1}{\ln 2}\ln|\mathcal{T}| + (\frac{64 C_2}{\ln 2} + 1) M_{\mathrm{date}}$
        total uses in $T$.
      \item[(b)] \emph{(Cross-slot rate-$1/B$ variant.)} If rounds index slots
        (or intervals) in a stage (or subset, such as an active period) with
        uniform rate $r_{s,T} \equiv 1/B$ ($C_2 \le B$), and at most
        $N_{\mathrm{use}}$ recorded uses occur before $t(T)$, then
        $n_T \le \frac{1}{\ln 2}(\ln|\mathcal{T}| + C_2 N_{\mathrm{use}} / B)$.
        More generally, any uniform rate $r_* \le 1/C_2$ gives the same bound
        with $r_*$ in place of $1/B$.
    \end{enumerate}
  \item \emph{(Cross-stage frozen-weight test with varying densities $\pi_T$.)}
    Across ordered stages $k = 1, \dots, K_{\mathrm{st}}$, let $\mathcal{T}$ be
    a finite nonempty family of targets $T \subseteq \mathcal{U}$, each with a
    stage $k(T) \in \{1, \dots, K_{\mathrm{st}}\}$ and rate
    $\pi_T \in (0, \pi_{\max}]$; put
    $\mathcal{T}_{>k} := \{T \in \mathcal{T} : k(T) > k\}$. Assume
    $|D \cap T| \le C_{\mathrm{ov}}\, \pi_T\, |D|$ for every stage $k$, every
    personal-use domain $D$ in stage $k$, and every $T \in \mathcal{T}_{>k}$.
    Fix $d \ge 1$ and $C_3 \ge 4 C_1$ with $C_3 \pi_{\max} \le 1$, and
    initialize $w_T := 1$. Throughout stage $k$, keep
    $(w_T)_{T \in \mathcal{T}_{>k}}$ \emph{frozen}, and at every personal use on
    a domain $D$ exclude every $c \in D$ with
    \begin{equation}\label{eq:ta-frozen-veto}
      \sum_{T \in \mathcal{T}_{>k} :\, c \in T} w_T
      > C_1 \sum_{T \in \mathcal{T}_{>k}} \pi_T\, w_T
    \end{equation}
    (none if $\mathcal{T}_{>k} = \varnothing$). At the end of stage $k$, given a
    revealed multiset $B_k$ of $n_k := |B_k| \in [0, d]$ new permanent misses,
    each licensed by surviving~\eqref{eq:ta-frozen-veto} at some personal use in
    stage $k$, set $n_{k,T} := |B_k \cap T|$ (with multiplicity) and update
    every $T \in \mathcal{T}_{>k}$ by
    \begin{equation}\label{eq:ta-frozen-upd}
      w_T \leftarrow w_T \exp\!\left(\frac{n_{k,T} - C_3 \pi_T n_k}{d}\right)
    \end{equation}
    (unchanged if $n_k = 0$), then drop targets with $k(T) = k + 1$. Then
    \eqref{eq:ta-frozen-veto} excludes at most $(C_{\mathrm{ov}} / C_1)|D|$
    colors from every $D$, the active weight sum never increases, and
    deterministically for every $T \in \mathcal{T}$,
    \begin{equation}\label{eq:ta-frozen-hits}
      \sum_{k < k(T)} n_{k,T}
      \le d \ln|\mathcal{T}| + C_3 \pi_T \sum_{k < k(T)} n_k.
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).}
Summing the left-hand side of~\eqref{eq:ta-mw-veto} over $c \in D_s$ gives
$\sum_{T \in \mathcal{T}_{>t_s}} |D_s \cap T|\, w_T \le C_{\mathrm{ov}} |D_s| \sum_{T \in \mathcal{T}_{>t_s}} r_{s,T}\, w_T$,
so Markov's inequality bounds the number of vetoed colors below
$(C_{\mathrm{ov}} / C_1)|D_s|$ (and at~$0$ if the right-hand side vanishes).

Expiry only drops nonnegative weights. On a recorded use $c_s \in D_s$, since
$0 \le C_2 r_{s,T} \le 1$, we have
$\exp(-C_2 r_{s,T}) \le \min\{1, 1 - \frac{1}{2} C_2 r_{s,T}\}$. Because $c_s$
survives~\eqref{eq:ta-mw-veto} and $C_2 \ge 2 C_1$,
\begin{align*}
  \sum_{T \in \mathcal{T}_{>t_s}} (1 + \ind_{\{c_s \in T\}})\exp(-C_2 r_{s,T})\, w_T
  &\le \sum_{T \in \mathcal{T}_{>t_s}} \Bigl(1 - \frac{C_2}{2} r_{s,T}\Bigr) w_T
       + \sum_{T \in \mathcal{T}_{>t_s} :\, c_s \in T} w_T \\
  &\le \sum_{T \in \mathcal{T}_{>t_s}} w_T
       + \Bigl(C_1 - \frac{C_2}{2}\Bigr) \sum_{T \in \mathcal{T}_{>t_s}} r_{s,T}\, w_T
  \le \sum_{T \in \mathcal{T}_{>t_s}} w_T.
\end{align*}
Thus the active weight sum stays at most $|\mathcal{T}|$. Just before $T$
expires at round $t(T)$,
\[
  2^{n_T} \exp\!\Bigl(-C_2 \sum_{s :\, t_s < t(T)} r_{s,T}\Bigr)
  = w_T \le |\mathcal{T}|;
\]
taking $\ln$ gives~\eqref{eq:ta-mw-hits}.

For~(1a), summing~\eqref{eq:ta-rate-nested} over $d \in \prod_{i=1}^3 [U_i]^2$
factorizes across the six digit positions:
$\sum_{d < d(T)} r(d, d(T)) \le \prod_{i=1}^3 (1 + (U_i - 1)/U_i)^2 < 2^6 = 64$.
Multiplying by $M_{\mathrm{date}}$ recorded uses per date and adding at most
$M_{\mathrm{date}}$ uses on $d(T)$ yields~(1a). Part~(1b) follows
from~\eqref{eq:ta-mw-hits} since
$\sum_{s :\, t_s < t(T)} r_{s,T} \le N_{\mathrm{use}} / B$ (or
$r_* N_{\mathrm{use}}$).

\textbf{Part~(2).}
Averaging~\eqref{eq:ta-frozen-veto} over $c \in D$ again bounds exclusions by
$(C_{\mathrm{ov}} / C_1)|D|$. At the end of stage $k$, since weights stayed
frozen and every $c \in B_k$ survived~\eqref{eq:ta-frozen-veto},
\[
  \sum_{T \in \mathcal{T}_{>k}} n_{k,T}\, w_T
  = \sum_{c \in B_k} \sum_{T \in \mathcal{T}_{>k} :\, c \in T} w_T
  \le C_1 n_k \sum_{T \in \mathcal{T}_{>k}} \pi_T\, w_T.
\]
Setting $z_T := n_{k,T} / d \in [0, 1]$ and
$y_T := C_3 \pi_T n_k / d \in [0, 1]$, the bounds
$\mathrm{e}^{z_T} \le 1 + (\mathrm{e} - 1) z_T$ and
$\mathrm{e}^{-y_T} \le \min\{1, 1 - y_T / 2\}$ yield
$\mathrm{e}^{z_T - y_T} \le 1 - y_T / 2 + (\mathrm{e} - 1) z_T$. Since
$C_3 \ge 4 C_1 > 2(\mathrm{e} - 1) C_1$, summing against $w_T$ gives
\[
  \sum_{T \in \mathcal{T}_{>k}} w_T \exp(z_T - y_T)
  \le \sum_{T \in \mathcal{T}_{>k}} w_T
      + \frac{n_k}{d}\Bigl((\mathrm{e} - 1) C_1 - \frac{C_3}{2}\Bigr)
        \sum_{T \in \mathcal{T}_{>k}} \pi_T\, w_T
  \le \sum_{T \in \mathcal{T}_{>k}} w_T.
\]
Dropping expired targets preserves $w_T \le |\mathcal{T}|$; evaluating $w_T$
upon entering stage $k(T)$ and taking $\ln$ yields~\eqref{eq:ta-frozen-hits}.
\end{proof}

Lemma~\ref{lem:tight-date-weight-tests}(2) extends the sequential
($h_{\mathrm{ovl}} = 0$) case of Lemma~\ref{lem:adv-ovl-inventory}(2) to
target-dependent densities $\pi_T$, and sites may retain earlier-stage misses
through stages in which they do not act.

\subsection{Three-level nested appointment tables and menu width}
\label{subsec:ta-nested}

Let $P \to \infty$ be an integer palette size and let $J = \Theta(\log P)$. Fix
\begin{equation}\label{eq:ta-exponents}
  (b_1, b_2, b_3) := (10^{-80},\, 10^{-30},\, 10^{-3}),
  \qquad
  (e_1, e_2, e_3) := (10^{-180},\, 10^{-70},\, 10^{-20}),
\end{equation}
and set $b_\circ := b_1 + b_2 + b_3 \in (10^{-3}, 1.001 \times 10^{-3})$. For
$i \in \{1, 2, 3\}$ define (with $A_1 := 1$)
\begin{equation}\label{eq:ta-date-counts}
  U_i := \Pow(P^{b_i / 2}), \quad
  \rho_i := U_i^{-1/2}, \quad
  B_i := U_i^2, \quad
  A_i := \prod_{k < i} B_k, \quad
  B := \prod_{i=1}^3 B_i.
\end{equation}
Direct arithmetic gives, for every $i \in \{1, 2, 3\}$,
\begin{equation}\label{eq:ta-exp-sep}
  \sum_{k < i} b_k \le 10^{-9} e_i,
  \qquad
  \Bigl(e_i + \sum_{k < i} b_k\Bigr) b_\circ < 10^{-10} b_i^2,
\end{equation}
since $\sum_{k<i} b_k$ equals $0$, $10^{-80} = 10^{-10} e_2$, and
$10^{-80} + 10^{-30} < 10^{-29} = 10^{-9} e_3$, while
$(e_i + \sum_{k<i} b_k) b_\circ$ is at most $2 \cdot 10^{-183} < 10^{-170}$,
$2 \cdot 10^{-73} < 10^{-70}$, and $2 \cdot 10^{-23} < 10^{-16}$. Also
$U_1 \le U_2 \le U_3$, $B \in [P^{b_\circ}, 64 P^{b_\circ})$, and
$\sum_{i=1}^3 U_i \le 6 P^{b_3 / 2} = 6 P^{0.0005}$.

A \emph{level-$i$ parent} is a prefix
$a_i = ((d_{k,1}, d_{k,2}))_{k < i} \in \prod_{k < i} [U_k]^2$ ($A_i$ in total),
and its \emph{child date} $(d_{i,1}, d_{i,2}) \in [U_i]^2$ runs
lexicographically, giving $B$ \emph{final dates}
$d = ((d_{i,1}, d_{i,2}))_{i=1}^3 \in \prod_{i=1}^3 [U_i]^2$. Actors advance
through dates in lexicographic order (not necessarily synchronously); every
proposal's endpoints share the same stage, interval (slot), final date $d$, and
slice, with one transmitting ($\mathrm{TX}$) and one receiving ($\mathrm{RX}$).

\paragraph{Table indexing, priorities, and raw domains.}
Consider at most $K_{\mathrm{st}} \le P^{O(1)}$ stages and at most $m'$
intervals (slots) per stage with $1 \le m' = P^{o(1)}$ (canonically $J^{O(1)}$).
In each stage $k$, partition (a subset of) $[P]$ into fixed disjoint slices
$S \in \mathcal{S}_k$ of sizes $P_S := |S| \ge P_{\min} = P^{1 - o(1)}$, with
$|\mathcal{S}_k| \le S_{\mathrm{tot}}$ and $J S_{\mathrm{tot}} = P^{o(1)}$, and
apply a stage-wide permutation $\sigma_k$ of $[P]$. Fix $N \in \Z_{\ge 1}$ with
$J^{20} \le \ln N = P^{o(1)}$ (e.g., $N = \lceil \exp(J^K) \rceil$ for fixed
integer $K \ge 20$, or $\ln N = \Theta(J^{20}(1 + m')^{10})$), and set
\[
  r_{\mathrm{int}} := \lfloor J^2 \ln N \rfloor = P^{o(1)}
\]
(which equals $J^{K+2}$ when $N = \lceil \mathrm{e}^{J^K} \rceil$ and $J$ is
large, as $J^2 \ln \lceil \mathrm{e}^{J^K} \rceil \in [J^{K+2}, J^{K+2} + 1)$).

For each stage, interval, level $i \in \{1, 2, 3\}$, level-$i$ parent $a$,
digit $j \in \{1, 2\}$, and $\mathrm{role} \in \{\mathrm{TX}, \mathrm{RX}\}$,
use fresh static tables (found before play):
\begin{itemize}
  \item A \emph{priority key} $\pi \in [N]$ (indexed by stage, interval, $i$,
    $a$, $\mathrm{role}$) assigns each $c \in [P]$ a priority $p(c) \in [U_i]$.
  \item For each $p \in [U_i]$ and $\pi \in [N]$, a \emph{symbol key}
    $\sigma \in [N]$ (indexed by stage, interval, $i$, $a$, $j$, $\mathrm{role}$,
    $\pi$, $p$) assigns each $c \in [P]$ a subset of $[U_i]$. Call the tuple
    (stage, interval, $i$, $a$, $j$, $\mathrm{role}$, $\pi$, $\sigma$, $p$, $c$)
    an \emph{elementary entry}, and its indicator on the priority-$p$ class of a
    slice $S$ for one symbol $s \in [U_i]$ an \emph{elementary row}.
\end{itemize}
At parent $a$, an actor picks a priority key $\pi \in [N]$ per role (ordering
roles deterministically at a common cut), optionally forbidden from repeating
any same-role priority key already chosen in a prescribed known neighborhood of
size $\exp(O(J^4))$ (more generally $o(N)$). It then picks a symbol key
$\sigma(p) \in [N]$ for each $p \in [U_i]$, role, and digit, processing digit~$1$
in \emph{increasing} order ($p = 1, \dots, U_i$) and digit~$2$ in
\emph{decreasing} order ($p = U_i, \dots, 1$), using $1 + 2 U_i = O(U_i)$
separate rank cuts spaced beyond the maximum rank distance of compared actors
(breaking ties by chronological time).

Let $\mathcal{F}_{12} := \{1, 2, 3\} \times \{\mathrm{TX}, \mathrm{RX}\} \times \{1, 2\}$.
On a slice $S$ (fixed stage and interval) and final date $d$, a full-slice
symbol row for field $f = (i, \mathrm{role}, j)$ uses $\pi_{i,\mathrm{role}}$
(at parent $a_i(d)$) and $(\sigma_f(p))_{p \in [U_i]} \in [N]^{U_i}$, accepting
$c \in S$ iff $c$ passes symbol $d_{i,j}$ under $\sigma_f(p(c))$. For
$F \subseteq \mathcal{F}_{12}$, a \emph{partial raw domain} $D_F$ intersects $S$
with the full-slice rows of $F$ (expected density
$\rho_F := \prod_{(i,\mathrm{role},j) \in F} \rho_i$);
$D = D_{\mathcal{F}_{12}}$ is a \emph{complete raw domain}
($\rho_{\mathcal{F}_{12}} = \prod_{i=1}^3 \rho_i^4 = 1/B$).

Equip each slice $S$ with $\langle f, g \rangle_S := P_S^{-1} \sum_{c \in S} f(c) g(c)$.
For nonempty $I \subseteq \mathcal{F}_{12}$, fix for each distinct
$(i, \mathrm{role})$ appearing in $I$ a parent $a_{i,\mathrm{role}}$, priority
key $\pi_{i,\mathrm{role}} \in [N]$, and priority $p_{i,\mathrm{role}} \in [U_i]$
(shared when both digits appear), and for each $f = (i, \mathrm{role}, j) \in I$
fix $\sigma_f \in [N]$ and $s_f \in [U_i]$. Let $E := \{e_f : f \in I\}$ with
$e_f = (i, a_{i,\mathrm{role}}, j, \mathrm{role}, \pi_{i,\mathrm{role}}, p_{i,\mathrm{role}}, \sigma_f, s_f)$,
indicators $X_{e_f} \in \{0, 1\}^S$, and means $\rho_{e_f} := \rho_i$. Let
$C = C(E) \subseteq S$ be the intersection of the chosen priority classes, set
$f_C := \prod_{(i,\mathrm{role}) \text{ in } I} U_i^{-1} \ge 1/B$, and define
\begin{equation}\label{eq:ta-psi}
  \psi_E
  := \frac{\ind_C}{\sqrt{f_C}}
     \prod_{e \in E} \frac{X_e - \rho_e}{\sqrt{\rho_e (1 - \rho_e)}}.
\end{equation}

\begin{lemma}[Three-level nested appointment tables and menu width]
\label{lem:tight-nested-tables}
In the setting above, fix constants $\tau, \tau_0 \in (0, 1)$, and let
$\mathcal{H}$ be a finite header alphabet with $|\mathcal{H}| \le \exp(o(P^{0.8}))$
(encoded in binary of length $L_{\mathrm{bit}} = o(P^{0.8})$). For all
sufficiently large $P$ (depending on $\tau, \tau_0$, the fixed exponents, and
the $o(1)$ rates), there exist static stage permutations $(\sigma_k)$, priority
and symbol tables, and directed header code subsets $(H_z)_{z \in \mathcal{H}}$
in $[P]$ such that simultaneously:
\begin{enumerate}
  \item \emph{(Elementary-entry statistics.)} Across all stages, intervals,
    levels $i \in \{1, 2, 3\}$, and parents:
    \begin{enumerate}
      \item[(a)] every elementary entry has at most $2\sqrt{U_i}$ symbols;
      \item[(b)] any two distinct elementary entries sharing stage, interval,
        $i$, parent, and digit share at most
        $r_{\mathrm{int}} = \lfloor J^2 \ln N \rfloor$ symbols;
      \item[(c)] for uniform $\sigma \in [N]$ (fixing all other symbol-key
        indices), any prescribed color passes any prescribed symbol with
        probability at most $2 / \sqrt{U_i}$, and any two distinct prescribed
        colors pass prescribed symbols with probability at most $2 / U_i$;
      \item[(d)] for uniform $\pi \in [N]$ (fixing all other priority-key
        indices), any prescribed color gets any prescribed priority, and any two
        distinct prescribed colors share a priority, each with probability at
        most $2 / U_i$.
    \end{enumerate}
  \item \emph{(Domain sizes and pairwise intersections.)} Across all stages,
    intervals, slices $S$ (after $\sigma_k$), dates, priority keys, and
    symbol-key vectors, there are at most
    $\exp(O(\ln N \sum_{i=1}^3 U_i)) \le \exp(P^{0.002})$ partial or complete
    raw-domain specifications (and ordered pairs thereof). Every partial raw
    domain $D_F$ satisfies $0.99\, P_S \rho_F \le |D_F| \le 1.01\, P_S \rho_F$;
    in particular, every complete raw domain $D$ satisfies
    $0.99\, P_S / B \le |D| \le 1.01\, P_S / B$. For any two complete raw
    domains $D, T$:
    \begin{enumerate}
      \item[(a)] same stage, interval, and slice:
        $|D \cap T| \le 2\, r(D, T)\, |D|$, with $r(D, T)$ as
        in~\eqref{eq:ta-rate-nested} ($r(D, T) = 1$ on equal dates);
      \item[(b)] same stage and slice, different intervals:
        $|D \cap T| \le (2 / B)|D|$ (and $D \cap T = \varnothing$ on distinct
        same-stage slices);
      \item[(c)] different stages: $|D \cap T| \le 2\, \pi_T\, |D|$, where
        $\pi_T := P_{S(T)} / (B P)$ and $S(T)$ is $T$'s slice.
    \end{enumerate}
  \item \emph{(Directed header code.)} For every complete raw domain $D$ and
    distinct $z, z' \in \mathcal{H}$,
    $|(H_{z'} \setminus H_z) \cap D| \ge |D| / 8$.
  \item \emph{(Gram matrix and dense-date bounds.)} In every stage, interval,
    and slice $S$, the empirical Gram matrix
    $G_{E, E'} := \langle \psi_E, \psi_{E'} \rangle_S$ of~\eqref{eq:ta-psi}
    (indexed by distinct descriptor sets $E$) satisfies
    \begin{equation}\label{eq:ta-gram}
      |G_{E, E'} - \delta_{E, E'}| \le P^{-0.02}
      \qquad \text{for all } E, E'.
    \end{equation}
    Consequently, for every $\eta \in (0, 1]$ and $Z \subseteq S$ of density
    $\gamma := |Z| / P_S < \eta / 4$, with absolute implied constants:
    \begin{enumerate}
      \item[(a)] at most $O(\eta^{-2} \gamma B)$ final dates $d$ admit
        \emph{any} complete raw domain $D$ on $S$ (over all key choices) with
        $|Z \cap D| > \eta |D|$;
      \item[(b)] at most $O(\eta^{-2} \gamma B U_1^{-1/2}) = O(\eta^{-2} \gamma B P^{-b_1 / 4})$
        final dates $d$ admit \emph{any} single-role six-field partial domain
        $D_{\mathrm{half}}$ on $S$ (either role, arbitrary key choices) with
        $|Z \cap D_{\mathrm{half}}| > \eta |D_{\mathrm{half}}|$.
    \end{enumerate}
  \item \emph{(Later and initial declarations.)} Fix a stage $k$ and interval.
    \begin{enumerate}
      \item[(a)] \emph{(Later declarations.)} For $i \in \{1, 2, 3\}$, set
        $\tau_i := \tau / (6 A_i)$. If at one level-$i$ parent a site declares
        $Z = \bigsqcup_{S \in \mathcal{S}_k} Z_S$ with
        $\gamma_S := |Z_S| / P_S < \tau_i / 4$ for all $S$, then at most
        \begin{equation}\label{eq:ta-later-omitted}
          O\!\left(\tau^{-2} A_i^2 B \sum_{S \in \mathcal{S}_k} \gamma_S\right)
        \end{equation}
        final dates $d$ admit some $S \in \mathcal{S}_k$ and complete raw domain
        $D$ on $(d, S)$ with $|Z_S \cap D| > \tau_i |D|$. In particular, if
        $|Z| \le P^{1 - e_i}$, then $\gamma_S < \tau_i / 4$ holds for large $P$
        by~\eqref{eq:ta-exp-sep} and~\eqref{eq:ta-later-omitted} is at most
        $O(\tau^{-2} (P / P_{\min}) A_i^2 B P^{-e_i}) = A_i^2 B P^{-e_i + o(1)}$
        ($O(\tau^{-2} J^2 A_i^2 B P^{-e_i})$ if $P_{\min} = \Omega(P / J)$); the
        same $A_i^2 B P^{-e_i + o(1)}$ bound holds if each slice satisfies
        $\gamma_S \le P^{-e_i + o(1)}$. Setting aside these dates at each
        level-$i$ parent (at most one declaration per parent, $i \in \{1, 2, 3\}$),
        on every remaining final date $d$, slice $S$, and complete raw domain
        $D$ on $(d, S)$, all later declarations at that site cover at most a
        $\tau / 2$ fraction of $D$.
      \item[(b)] \emph{(Initial declaration and parameterized symbol-key tail.)}
        For every decision index
        $\iota = (k, \text{interval}, i, a, j, \mathrm{role}, \pi, p)$, every
        $S \in \mathcal{S}_k$, and \emph{every} $Z_S \subseteq S$, at most
        $\lfloor N / (J S_{\mathrm{tot}}) \rfloor$ symbol keys $\sigma \in [N]$
        violate
        \begin{equation}\label{eq:ta-init-row}
          |Z_S \cap W \cap e_{\sigma, s}|
          \le 2 \rho_i |Z_S \cap W| + \tau_0 \rho_i |W|
        \end{equation}
        for some $s \in [U_i]$ and some $W$ of size $|W| \ge P^{0.9}$ obtained
        by intersecting the priority-$p$ class of $(i, a, \mathrm{role}, \pi)$
        in $S$ with any partial assignment of the other eleven fields (including
        an opposite-role half with arbitrary key vectors), where $e_{\sigma, s}$
        is the set of colors passing symbol $s$ under $\sigma$. Thus, for any
        family $(Z_S)_{S \in \mathcal{S}_k}$, at most $N / J$ keys $\sigma$
        violate~\eqref{eq:ta-init-row} in any slice.

        Moreover, if before the interval's first appointments a site declares
        $(Z_S)_{S \in \mathcal{S}_k}$ with $|Z_S| / P_S < \tau_0 / 4$ for all
        $S$ (e.g., $\sum_S |Z_S| \le P / J^4$ with $P_{\min} = \Omega(P / J)$,
        or $|Z_S| \le P_S / \kappa$ with $\kappa > 4 / \tau_0$), sets aside the
        at most $B P^{-b_1 / 5}$ final dates where some slice $S$ and single-role
        six-field domain (either role) has $Z_S$-density exceeding $\tau_0$, and restricts
        every symbol-key choice to keys obeying~\eqref{eq:ta-init-row} in all
        slices (leaving at least $(1 - 1/J) N$ keys), then for every remaining
        date $d$, slice $S$, and complete raw domain $D$ on $(d, S)$ (for all
        key-draw orders, priority keys, and opposite-role symbol keys),
        \begin{equation}\label{eq:ta-init-final}
          |Z_S \cap D| \le (200 \tau_0 + o(1)) |D|.
        \end{equation}
    \end{enumerate}
  \item \emph{(Primary menu width and appointment-decision survival.)} Suppose
    slices have sizes $P_g = \Theta(P / g)$ for dyads $1 \le g \le g_* = o(J)$,
    $m' = J^{O(1)}$, initial declarations remove at most $P / J^4$ colors per
    site (or $P_g / \kappa$ per slice for sufficiently large constant $\kappa$),
    later declarations remove at most $P^{1 - e_i}$ colors per level-$i$ parent,
    per-transition new licensed misses number at most
    $d_{\mathrm{miss}} = P^{o(1)}$ with at most $\varepsilon P$ accumulated
    misses per site, other current exclusions total $o(P / (J B))$, and per
    site, slice $g$, and final date there are at most $\varepsilon P_g / B$
    issues and at most $C a h\, 2^{2g} / B$ receipts (fixed $C$, stage
    parameters $a h = O(P)$). Choosing $\tau, \tau_0$ sufficiently small,
    running Lemma~\ref{lem:tight-date-weight-tests}(1a) at each site and slice
    for issues and receipts (large fixed $C_1$, $C_2 = 2 C_1$) and
    Lemma~\ref{lem:tight-date-weight-tests}(2) at each site ($C_3 = 4 C_1$,
    $\pi_T = P_{g(T)} / (B P)$), and then choosing $\varepsilon > 0$
    sufficiently small and fixed $C' > 0$ sufficiently large (absolute when
    $C a h / P$ is bounded by an absolute constant), we enforce:
    \begin{itemize}
      \item no repeated issues in a color and at most
        \begin{equation}\label{eq:ta-rec-cap}
          L_g := C' g\, 2^{2g}
        \end{equation}
        receipts per color per interval at each actor;
      \item at least $(1 - o(1)) N$ remaining keys at every priority-key
        decision (avoiding at most $\exp(O(J^4))$ forbidden neighborhood keys)
        and symbol-key decision (avoiding keys failing~\eqref{eq:ta-init-row});
      \item on every proposal between endpoints with distinct headers on a date
        not set aside by either endpoint (on every surviving history, for
        arbitrary legal prior declarations), removing from
        $(H_{z'} \setminus H_z) \cap D$ both endpoints' initial and later
        declarations, earlier issues, colors at the receipt
        cap~\eqref{eq:ta-rec-cap}, earlier-stage misses, weight-test vetoes, and
        other current exclusions leaves at least $c P_g / B$ colors for an
        absolute constant $c > 0$ (e.g., $c = 1/20$).
    \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Random construction and counting.}
Draw independent uniform permutations $\sigma_k$ of $[P]$, independent uniform
priorities in $[U_i]$ for every (stage, interval, $i$, parent, role, priority
key, color), and independently $\mathrm{Bern}(\rho_i)$ bits for every (stage,
interval, $i$, parent, digit, role, priority key, priority, symbol key, color,
symbol). We show that for large $P$, parts~(1), (2), (4), and the symbol-key
tail of~(5b) hold simultaneously with probability $1 - o(1)$; fixing such a
table, part~(3) then follows from Lemma~\ref{lem:adv-dircode}(1).

First, there are $O(K_{\mathrm{st}} m' B N^2 U_3 P) = \exp(O(\ln N)) = \exp(P^{o(1)})$
elementary entries (since $\ln N \ge J^{20} \gg \ln P$). Second, specifying a
raw domain fixes a subset of $\mathcal{F}_{12}$, stage, interval, slice, date,
six priority keys, and twelve symbol-key vectors (four of length $U_i$ per $i$),
so the number of partial or complete raw-domain specifications (and ordered pairs
thereof) has natural logarithm at most
\[
  2 \ln(2^{12} K_{\mathrm{st}} m' S_{\mathrm{tot}} B)
  + 2\Bigl(6 + 4 \sum_{i=1}^3 U_i\Bigr) \ln N
  = O\!\Bigl(\ln N \sum_{i=1}^3 U_i\Bigr)
  \le P^{0.002}
\]
for large $P$, since $\sum_{i=1}^3 U_i \le 6 P^{0.0005}$ and $\ln N = P^{o(1)}$.

We repeatedly use standard Chernoff bounds for $X \sim \mathrm{Bin}(n, q)$ with
$\mu = n q$: $\Prb[X \ge t] \le (\mathrm{e} \mu / t)^t$ for $t \ge \mu$,
$\Prb[X > t] \le \mathrm{e}^{-t/6}$ for $t \ge 2\mu$ (as
$\mathrm{e}^\delta / (1 + \delta)^{1+\delta} \le \mathrm{e}^{-(1+\delta)/6}$
for $\delta := t/\mu - 1 \ge 1$), and
$\Prb[|X - \mu| > \eta \mu] \le 2 \exp(-\eta^2 \mu / 3)$ for $\eta \in (0, 1]$.

\textbf{Part~(1).}
For~(1a), each symbol set has size $\mathrm{Bin}(U_i, U_i^{-1/2})$ with mean
$\sqrt{U_i} \ge P^{b_1 / 4}$, exceeding $2\sqrt{U_i}$ with probability at most
$\exp(-P^{b_1 / 4} / 3)$, beating $\exp(O(\ln N)) = \exp(P^{o(1)})$. For~(1b),
two distinct elementary entries sharing stage, interval, $i$, parent, and digit
have independent $\mathrm{Bern}(\rho_i)$ bits per symbol, so their overlap is
$\mathrm{Bin}(U_i, U_i^{-1})$ (mean~$1$); with $r := r_{\mathrm{int}} + 1 > J^2 \ln N$,
it exceeds $r_{\mathrm{int}}$ with probability at most
$(\mathrm{e} / r)^r \le \exp(-J^2 \ln N)$, beating $\exp(O(\ln N))$ pairs.
For~(1c), across $\sigma \in [N]$ the indicators are i.i.d.\
$\mathrm{Bern}(U_i^{-1/2})$ for one color (mean $N / \sqrt{U_i}$) and i.i.d.\
$\mathrm{Bern}(U_i^{-1})$ for two distinct colors (mean $N / U_i$); exceeding
twice the mean has probability at most $\exp(-N / (3 U_i))$, beating
$\exp(O(\ln N))$ since $N \ge \exp(J^{20}) \gg U_i \ln N$. Part~(1d) is
identical, with i.i.d.\ $\mathrm{Bern}(U_i^{-1})$ indicators across $\pi \in [N]$.

\textbf{Part~(2).}
Condition on $(\sigma_k)$ and all priorities. For any fixed $S$,
$F \subseteq \mathcal{F}_{12}$, date $d$, and key vectors, distinct fields have
independent elementary bits, so $|D_F| \sim \mathrm{Bin}(P_S, \rho_F)$ with mean
$P_S \rho_F \ge P_{\min} / B = P^{1 - b_\circ - o(1)}$; deviating by more than
$1\%$ has probability at most $2 \exp(-\Omega(P_{\min} / B))$, beating
$\exp(P^{0.002})$.

For~(2a), when $d = d'$, $|D \cap T| \le |D|$ directly. When $d \neq d'$, let
$T'$ intersect only the fields of $T$ where $d'_{i,j} \neq d_{i,j}$ (two roles
per differing digit). Even when parents and keys match, $d_{i,j} \neq d'_{i,j}$
indexes distinct bits, so $|D \cap T'| \sim \mathrm{Bin}(P_S, r(D, T) / B)$ with
mean $\mu = P_S r(D, T) / B \ge P_{\min} / B^2$, and
$\Prb[|D \cap T'| > 1.5 \mu] \le \exp(-\Omega(P_{\min} / B^2))$. Since
$P_{\min} / B^2 = P^{1 - 2 b_\circ - o(1)} \gg P^{0.002}$, a union bound gives
$|D \cap T| \le |D \cap T'| \le 1.5 P_S r(D, T) / B \le (1.5 / 0.99) r(D, T) |D| < 2 r(D, T) |D|$.

For~(2b), distinct intervals use disjoint tables, so on the same slice
$|D \cap T| \sim \mathrm{Bin}(P_S, 1/B^2)$, giving
$|D \cap T| \le 1.5 P_S / B^2 < (2 / B)|D|$ by the same Chernoff bound; distinct
same-stage slices stay disjoint under $\sigma_k$.

For~(2c), for $S \in \mathcal{S}_k$ and $S' \in \mathcal{S}_{k'}$ ($k \neq k'$),
$|\sigma_k(S) \cap \sigma_{k'}(S')|$ is hypergeometric with mean
$P_S P_{S'} / P \ge P_{\min}^2 / P = P^{1 - o(1)}$, exceeding
$1.1 P_S P_{S'} / P$ with probability at most $\exp(-\Omega(P_{\min}^2 / P))$
(beating $(K_{\mathrm{st}} S_{\mathrm{tot}})^2 = P^{O(1)}$). Conditioning on
this event and on priorities, distinct stages use disjoint tables, so
$|D \cap T| \sim \mathrm{Bin}(|\sigma_k(S) \cap \sigma_{k'}(S')|, 1/B^2)$ is
dominated by $\mathrm{Bin}(\lfloor 1.1 P_S P_{S'} / P \rfloor, 1/B^2)$. It
exceeds $1.65 P_S P_{S'} / (P B^2)$ with probability at most
$\exp(-\Omega(P_{\min}^2 / (P B^2)))$, beating $\exp(P^{0.002})$; combined with
$|D| \ge 0.99 P_S / B$, this yields
$|D \cap T| \le (1.65 / 0.99) \pi_T |D| < 2 \pi_T |D|$.

\textbf{Part~(4).}
Fix stage, interval, slice $S$, and descriptor sets $E, E'$. For $c \in S$,
condition on all priorities: $\ind_{C(E)}(c), \ind_{C(E')}(c)$ are determined,
while $(X_e(c))_{e \in E \cup E'}$ are independent $\mathrm{Bern}(\rho_e)$
variables independent of priorities. If $E \neq E'$, any
$e_0 \in E \triangle E'$ gives a centered factor with conditional mean~$0$, so
$\Exp[\psi_E(c) \psi_{E'}(c)] = 0$. If $E = E'$, each squared factor has
conditional mean~$1$, leaving $\Exp[\ind_{C(E)}(c) / f_C] = 1$ by independence
of priorities across distinct $(i, \mathrm{role})$ pairs. Averaging over
$c \in S$ gives $\Exp[G_{E, E'}] = \delta_{E, E'}$. Since $\rho_e \le 1/2$,
$|X_e(c) - \rho_e| / \sqrt{\rho_e(1 - \rho_e)} \le \rho_e^{-1/2} = U_i^{1/4}$;
with at most four fields per level and $f_C^{-1/2} \le \sqrt{B} = \prod_{i=1}^3 U_i$,
we get $|\psi_E(c)| \le B$, so $\psi_E(c) \psi_{E'}(c) \in [-B^2, B^2]$.
By independence across $c \in S$ and Hoeffding's inequality,
\[
  \Prb\bigl[|G_{E, E'} - \delta_{E, E'}| > P^{-0.02}\bigr]
  \le 2 \exp\!\left(-\frac{P_S}{2 B^4 P^{0.04}}\right)
  = 2 \exp\bigl(-\Omega(P^{0.95})\bigr),
\]
as $P_S = P^{1 - o(1)}$ and $B^4 P^{0.04} = O(P^{0.045})$. Each $E$ specifies at
most six priority keys and twelve single symbol keys, giving $\exp(O(\ln N))$
tuples $(k, \text{interval}, S, E, E')$, so~\eqref{eq:ta-gram} holds with
probability $1 - o(1)$.

For~(4a) and~(4b), let $Z \subseteq S$ have $\gamma = |Z| / P_S < \eta / 4$, and
let $D_F$ ($F \subseteq \mathcal{F}_{12}$ nonempty) satisfy
$|Z \cap D_F| > \eta |D_F|$. By part~(2),
$\langle \ind_Z, \ind_{D_F} / \rho_F \rangle_S = |Z \cap D_F| / (P_S \rho_F) > 0.99 \eta$.
Writing $X_f$ for field $f$'s full-slice row and expanding
$\ind_{D_F} / \rho_F = \prod_{f \in F} (1 + (X_f - \rho_f)/\rho_f) = 1 + \sum_{\varnothing \neq I \subseteq F} \prod_{f \in I} (X_f - \rho_f)/\rho_f$,
the constant term contributes $\gamma < 0.25 \eta$, so among the
$2^{|F|} - 1 < 4096$ nonempty $I \subseteq F$, some $I$ satisfies
$|\langle \ind_Z, \prod_{f \in I} (X_f - \rho_f) / \rho_f \rangle_S| > (0.74 / 4096)\eta > 10^{-4} \eta =: c_\eta$.
Set $d_I := \prod_{f \in I} \rho_f$, partition $S$ into joint priority classes
$C_{\mathbf{p}}$ over priority tuples $\mathbf{p}$ for the distinct
$(i, \mathrm{role})$ pairs in $I$ ($\sum_{\mathbf{p}} f_C = 1$), and let
$E(\mathbf{p})$ be $D_F$'s descriptor set on $C_{\mathbf{p}}$. Using~\eqref{eq:ta-psi}
and $\prod_{f \in I} \sqrt{(1 - \rho_f)/\rho_f} \le d_I^{-1/2}$, we get
$|\sum_{\mathbf{p}} \sqrt{f_C}\, \langle \ind_Z, \psi_{E(\mathbf{p})} \rangle_S| \ge c_\eta \sqrt{d_I}$,
so Cauchy--Schwarz gives
$\sum_{\mathbf{p}} \langle \ind_Z, \psi_{E(\mathbf{p})} \rangle_S^2 \ge c_\eta^2 d_I$.

Fix nonempty $I \subseteq \mathcal{F}_{12}$ and put
$\mathrm{pos}(I) := \{(i, j) : \exists\, \mathrm{role},\, (i, \mathrm{role}, j) \in I\}$.
Let $\mathcal{V}_I$ be all date-compatible digit tuples $s = (s_f)_{f \in I}$
($s_{i,\mathrm{TX},j} = s_{i,\mathrm{RX},j}$ whenever both roles appear)
witnessed by some $D_F$ satisfying this squared-sum bound, and pick one witness
family $\mathcal{E}(s) := \{E_s(\mathbf{p})\}_{\mathbf{p}}$ per
$s \in \mathcal{V}_I$. Since $E_s(\mathbf{p})$ records $(s, \mathbf{p})$, all
sets in $\mathcal{E} := \bigsqcup_{s \in \mathcal{V}_I} \mathcal{E}(s)$ are
distinct, and $|\mathcal{E}| = |\mathcal{V}_I| f_C^{-1} \le B^2$. Writing
$v_E := \langle \ind_Z, \psi_E \rangle_S$ and $G_{\mathcal{E}}$ for $G$
restricted to $\mathcal{E}$,~\eqref{eq:ta-gram} gives
$\|G_{\mathcal{E}}\|_{\mathrm{op}} \le 1 + B^2 P^{-0.02} \le 2$. By
Cauchy--Schwarz,
$\|v\|_2^4 = \langle \ind_Z, \sum_{E \in \mathcal{E}} v_E \psi_E \rangle_S^2 \le \|\ind_Z\|_S^2 (v^\top G_{\mathcal{E}} v) \le \gamma \|G_{\mathcal{E}}\|_{\mathrm{op}} \|v\|_2^2$,
whence (even when $v = 0$, as then $|\mathcal{V}_I| = 0$)
$|\mathcal{V}_I|\, c_\eta^2 d_I \le \|v\|_2^2 \le 2 \gamma$, so
$|\mathcal{V}_I| \le 2 c_\eta^{-2} \gamma / d_I$. Each $s \in \mathcal{V}_I$
matches a fraction $\prod_{(i,j) \in \mathrm{pos}(I)} U_i^{-1}$ of the $B$ final
dates. With $m_{i,j} \in \{1, 2\}$ counting the roles of $I$ at $(i, j)$, we
have $d_I = \prod_{(i,j) \in \mathrm{pos}(I)} U_i^{-m_{i,j}/2}$, so the ratio
$\prod_{(i,j) \in \mathrm{pos}(I)} U_i^{-(1 - m_{i,j}/2)}$ is at most~$1$ in
general (summing over $2^{12} - 1$ nonempty $I$ gives~(4a)), and at most
$\max_i U_i^{-1/2} = U_1^{-1/2} \le P^{-b_1 / 4}$ when $F$ uses a single role
($m_{i,j} = 1$, summing over $2^6 - 1$ nonempty $I$ and both roles gives~(4b)).

\textbf{Part~(5b) (probabilistic tail) and part~(3).}
Fix $\iota = (k, \text{interval}, i, a, j, \mathrm{role}, \pi, p)$,
$S \in \mathcal{S}_k$, and $Z_S \subseteq S$. Condition on all $(\sigma_{k'})$,
all priorities, and all elementary bits outside $\iota$ (which includes digit
$3 - j$ of the same $(i, a, \mathrm{role}, \pi, p)$). This fixes the
priority-$p$ class $C_p \subseteq S$ and all candidate intersections
$W \subseteq C_p$ with $|W| \ge P^{0.9}$ from partial assignments of the other
eleven fields (at most $\exp(P^{0.002})$ sets; none if $|C_p| < P^{0.9}$). For
each $\sigma \in [N]$, candidate $W$, and $s \in [U_i]$,
$|Z_S \cap W \cap e_{\sigma, s}| \sim \mathrm{Bin}(|Z_S \cap W|, \rho_i)$ with
mean $\mu = \rho_i |Z_S \cap W|$; setting $t := 2\mu + \tau_0 \rho_i |W| \ge 2\mu$
gives $\Prb[|Z_S \cap W \cap e_{\sigma, s}| > t] \le \mathrm{e}^{-t/6} \le \exp(-\frac{\tau_0}{6} \rho_i P^{0.9})$.
By a union bound over $s$ and $W$ (using $\rho_i \ge U_3^{-1/2} = \Omega(P^{-0.00025})$),
a single key $\sigma$ fails~\eqref{eq:ta-init-row} with probability at most
\[
  q_{\mathrm{bad}}
  \le U_i \exp\!\left(P^{0.002} - \frac{\tau_0}{6} \rho_i P^{0.9}\right)
  \le \exp\!\left(-\frac{\tau_0}{12} P^{0.89}\right).
\]
By conditional independence across $\sigma \in [N]$, with
$r_{\mathrm{fail}} := \lfloor N / (J S_{\mathrm{tot}}) \rfloor$ and
$r := r_{\mathrm{fail}} + 1 > N / (J S_{\mathrm{tot}})$, more than
$r_{\mathrm{fail}}$ keys fail with probability at most
\[
  \binom{N}{r} q_{\mathrm{bad}}^r
  \le \left(\frac{\mathrm{e} N q_{\mathrm{bad}}}{r}\right)^r
  \le (\mathrm{e} J S_{\mathrm{tot}}\, q_{\mathrm{bad}})^{N / (J S_{\mathrm{tot}})}
  \le \exp\!\left(-\frac{\tau_0}{24} \cdot \frac{N}{J S_{\mathrm{tot}}} P^{0.89}\right).
\]
Since $J = \Theta(\log P)$, $N \ge \exp(J^{20})$, and $J S_{\mathrm{tot}} = P^{o(1)}$,
we have $N / (J S_{\mathrm{tot}}) \ge \exp(\frac{1}{2} J^{20}) \gg P + \ln N$,
beating all $\exp(O(\ln N))$ choices of $(\iota, S)$ and all $2^{P_S} \le 2^P$
choices of $Z_S$.

Fix one realization satisfying~(1), (2), (4), and the tail of~(5b). For~(3),
apply Lemma~\ref{lem:adv-dircode}(1) on $[P]$ to the
$N_{\mathrm{dom}} \le \exp(P^{0.002})$ complete raw domains, each of size at
least $P_{\mathrm{dom}} := \lceil 0.99 P_{\min} / B \rceil = P^{1 - b_\circ - o(1)}$;
this applies since $L_{\mathrm{bit}} + \log_2(2 N_{\mathrm{dom}}) = o(P^{0.8}) \le P_{\mathrm{dom}} / 64$.

\textbf{Deterministic consequences: parts~(5) and~(6).}
For~(5a), summing~(4a) with $\eta = \tau_i = \tau / (6 A_i)$ over
$S \in \mathcal{S}_k$ yields~\eqref{eq:ta-later-omitted}. If
$|Z| \le P^{1 - e_i}$, then
$\gamma_S \le \sum_{S'} \gamma_{S'} \le |Z| / P_{\min} \le (P / P_{\min}) P^{-e_i} = P^{-e_i + o(1)}$,
while $A_i = O(P^{\sum_{k < i} b_k})$ with $\sum_{k < i} b_k \le 10^{-9} e_i$
by~\eqref{eq:ta-exp-sep}, so $\gamma_S = o(1/A_i) < \tau_i / 4$ for large $P$
(and similarly if each $\gamma_S \le P^{-e_i + o(1)}$), giving the stated
simplifications. Outside all set-aside dates at the site, summing $\tau_i$ over
at most $A_i$ parents per level $i$ bounds the covered fraction by
$\sum_{i=1}^3 A_i \tau_i = \tau / 2$.

For the second paragraph of~(5b), summing over $|\mathcal{S}_k| \le S_{\mathrm{tot}}$
slices gives at most $S_{\mathrm{tot}} \lfloor N / (J S_{\mathrm{tot}}) \rfloor \le N / J$
bad keys per index. For each slice $S$, applying~(4b) with $\eta = \tau_0$ to $Z_S$ sets aside
at most $O(\tau_0^{-2} S_{\mathrm{tot}} B P^{-b_1 / 4}) \le B P^{-b_1 / 5}$
dates. On any remaining date $d$, slice $S$, and complete raw domain $D$, list
the site's six fields on $S$ as $f_1, \dots, f_6$ (arbitrary order) with
densities $\rho^{(1)}, \dots, \rho^{(6)} \in \{\rho_1, \rho_2, \rho_3\}$. Let
$D_0$ be the six-field opposite-role half domain on $(d, S)$, and let $D_t$
intersect $D_{t-1}$ with the site's row for $f_t$ ($D_6 = D$). Then
$|Z_S \cap D_0| \le \tau_0 |D_0|$. At step $t$ (level $i_t$), partition
$D_{t-1} = \bigsqcup_{p \in [U_{i_t}]} W_p$ by the site's priority classes for
$f_t$. Applying~\eqref{eq:ta-init-row} when $|W_p| \ge P^{0.9}$ and the crude
bound $|Z_S \cap W_p \cap D_t| \le |W_p| < P^{0.9}$ otherwise, summing over $p$
gives
\[
  |Z_S \cap D_t|
  \le 2 \rho^{(t)} |Z_S \cap D_{t-1}| + \tau_0 \rho^{(t)} |D_{t-1}| + U_{i_t} P^{0.9}.
\]
By part~(2), $\rho^{(t)} |D_{t-1}| \le (1.01 / 0.99) |D_t| < 1.05 |D_t|$ and
$U_{i_t} P^{0.9} / |D_t| \le U_3 P^{0.9} / (0.99 P_{\min} / B) =: \xi = o(1)$.
Hence $\alpha_t := |Z_S \cap D_t| / |D_t|$ satisfies $\alpha_0 \le \tau_0$ and
$\alpha_t \le 2.1 \alpha_{t-1} + 1.05 \tau_0 + \xi$; iterating six times yields
$\alpha_6 \le 200 \tau_0 + 200 \xi$, proving~\eqref{eq:ta-init-final} (for all
key-draw orders, as the site's six fields are placed last regardless of
chronological order).

For~(6), take $\tau := 1/128$, $\tau_0 := 1/51200$ ($200 \tau_0 = 1/256$),
$C_1 := 512$, $C_2 := 2 C_1$, and $C_3 := 4 C_1$. By part~(2), the intersection
bounds hold with $C_{\mathrm{ov}} = 2$, $\ln|\mathcal{T}| \le P^{0.002} = o(P_g / B)$,
and $r_{\max}, \pi_{\max} = o(1)$, so Lemma~\ref{lem:tight-date-weight-tests}
applies. Priority-key and symbol-key decisions retain at least
$N - \exp(O(J^4)) = (1 - o(1)) N$ and $(1 - 1/J) N$ keys, respectively. At any
proposal between $x$ and $y$ with distinct headers on a non-omitted date $d$ and
complete raw domain $D$ in slice $g$, part~(3) gives
$|(H_{z'} \setminus H_z) \cap D| \ge |D| / 8$, while excluded colors in $D$
comprise:
\begin{itemize}
  \item initial declarations of $x, y$: at most
    $2(200 \tau_0 + o(1)) |D| = (\frac{1}{128} + o(1)) |D|$ by~\eqref{eq:ta-init-final};
  \item later declarations of $x, y$: at most $2(\tau / 2)|D| = \frac{1}{128} |D|$
    by~(5a);
  \item within-slot vetoes (transmitter for issues, receiver for receipts) and
    cross-stage frozen vetoes (both ends): at most $(8 / C_1)|D| = \frac{1}{64} |D|$
    (or $(12/C_1)|D| = \frac{3}{128}|D|$ if all tests run at both ends);
  \item earlier same-interval transmitter issues in $D$: by
    Lemma~\ref{lem:tight-date-weight-tests}(1a) ($M_{\mathrm{date}} = \varepsilon P_g / B$),
    at most $O(P^{0.002} + C_2 \varepsilon P_g / B) = (O(\varepsilon) + o(1)) |D|$;
  \item colors in $D$ at receipt cap $L_g = C' g\, 2^{2g}$ at the receiver: by
    Lemma~\ref{lem:tight-date-weight-tests}(1a)
    ($M_{\mathrm{date}} = C a h\, 2^{2g} / B$, $P_g = \Theta(P / g)$), prior
    receipts (with multiplicity) in $D$ total $O(P^{0.002} + C_2 (C a h / P) g\, 2^{2g} P_g / B)$;
    dividing by $L_g$ gives $(O((C a h / P) / C') + o(1)) |D|$ saturated colors;
  \item earlier-stage misses of $x, y$ in $D$: by
    Lemma~\ref{lem:tight-date-weight-tests}(2) ($\pi_D = P_g / (B P)$,
    $\sum_k n_k \le \varepsilon P$), at most
    $2(d_{\mathrm{miss}} P^{0.002} + C_3 \varepsilon P_g / B) = (O(\varepsilon) + o(1)) |D|$
    (since $d_{\mathrm{miss}} = P^{o(1)}$);
  \item other current exclusions: $o(P / (J B)) = o(|D|)$.
\end{itemize}
Taking $\varepsilon$ small (and $\kappa > 4 / \tau_0$ for per-slice initial
declarations) and $C'$ large after $C_2$ and $C a h / P$ (hence absolute when
$C a h / P = O(1)$), total removals are below $|D| / 16$ for large $P$, leaving
at least $|D| / 16 \ge (0.99 / 16) P_g / B > P_g / (20 B)$ colors.
\end{proof}

\begin{remark}[Parameterized multi-slice menus and cross-slot tests]
\label{rem:ta-general-slices}
Lemma~\ref{lem:tight-nested-tables}(1)--(5) handles any fixed slice partition
with $J S_{\mathrm{tot}} = P^{o(1)}$, $P_{\min} = P^{1 - o(1)}$,
$m' = P^{o(1)}$, and $J^{20} \le \ln N = P^{o(1)}$ (e.g., unit slices
$P_S = P_{\mathrm{unit}, r}$ with $S_{\mathrm{tot}} < 12 \gamma_{\max} K_*$,
$\ln N = \Theta(J^{20}(1 + m')^{10})$, and $r_{\mathrm{int}} = \lfloor J^2 \ln N \rfloor$,
where~(5b)'s per-slice tail $\lfloor N / (J S_{\mathrm{tot}}) \rfloor$ caps
total failed keys at $N / J$). Adding the cross-slot rate-$1/B$ test of
Lemma~\ref{lem:tight-date-weight-tests}(1b) per slice (using~(2b)'s overlap
$(2 / B)|D|$) spreads cross-slot issues and receipts (e.g., enforcing $L_g$ over
an entire active period) at veto cost $(2 / C_1)|D|$ per test. Exclusions are
always counted on raw domains before taking the header difference in~(3).
\end{remark}

\subsection{Three entries at one parent}
\label{subsec:ta-three}

Using opposite priority orders for the two digits of a level-$i$ parent, we
detect whenever three distinct actor--color pairs pass a common child date at a
single key decision of a designated actor, leaving only $N U_i^{-1/2 + o(1)}$
permitting keys across a list of $P^{o(1)}$ triples.

\begin{lemma}[Three-entry collision test at one parent]
\label{lem:tight-three-entries}
Fix a stage, interval, level $i \in \{1, 2, 3\}$, and level-$i$ parent $a$ using
the static tables of Lemma~\ref{lem:tight-nested-tables} (cutoff
$r_{\mathrm{int}} = \lfloor J^2 \ln N \rfloor = P^{o(1)}$). Suppose actors run
the $1 + 2 U_i$ rank cuts of Section~\ref{subsec:ta-nested} (priority keys first,
roles ordered deterministically if at the same cut; digit~$1$ for
$p = 1, \dots, U_i$; digit~$2$ for $p = U_i, \dots, 1$), never repeating a
same-role priority key already chosen in their prescribed known neighborhood.

Let $\mathcal{L}$ be a hidden list of $M_{\mathrm{list}} \le P^{o(1)}$ triples
in parent $a$, each consisting of three pairwise distinct actor--color pairs
$(x_1, c_1), (x_2, c_2), (x_3, c_3)$ with arbitrary prescribed roles
$(\mathrm{role}_1, \mathrm{role}_2, \mathrm{role}_3) \in \{\mathrm{TX}, \mathrm{RX}\}^3$
and two designated entries, say $(x_1, c_1)$ and $(x_2, c_2)$. Assume:
\begin{enumerate}
  \item[(i)] $\mathcal{L}$, its roles, and its designations are fixed by the
    hypothetical label and history strictly before the involved actors' relevant
    priority-key choices; and
  \item[(ii)] in every triple, the actors lie in one another's prescribed known
    neighborhoods (so distinct same-role actors get distinct priority keys) and
    obey the cut ordering (every priority-key choice precedes all symbol-key
    choices, and for $p < p'$, digit~$1$ at $p$ strictly precedes digit~$1$ at
    $p'$ while digit~$2$ at $p'$ strictly precedes digit~$2$ at $p$).
\end{enumerate}
Then:
\begin{enumerate}
  \item \emph{(Permitting-key bound.)} If all three entries of some triple in
    $\mathcal{L}$ pass a common child date $(d_{i,1}, d_{i,2}) \in [U_i]^2$,
    then at some key decision of a \emph{designated} actor in that triple, the
    chosen key lies in a set of permitting keys (fixed strictly before that
    decision by the label and prior history, without knowing the child date) of
    size at most $2 r_{\mathrm{int}} N / \sqrt{U_i}$ for that triple, hence---by
    a union over all triples tested at that decision---at most
    \begin{equation}\label{eq:ta-three-entries}
      \frac{2 M_{\mathrm{list}} r_{\mathrm{int}} N}{\sqrt{U_i}}
      = N U_i^{-1/2 + o(1)}.
    \end{equation}
  \item \emph{(Number of tested decisions.)} On any realization, at most
    $O(M_{\mathrm{list}}) = P^{o(1)}$ key decisions in parent $a$ receive any
    test from $\mathcal{L}$ (despite the $O(U_i)$ priority cuts): only
    designated entries' priority-key choices and at most two symbol-key
    decisions at each designated entry's observed priority can be tested.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a triple $((x_1, c_1), (x_2, c_2), (x_3, c_3)) \in \mathcal{L}$ with roles
$(\mathrm{role}_1, \mathrm{role}_2, \mathrm{role}_3)$ and designated entries
$(x_1, c_1), (x_2, c_2)$. Let $\pi_1, \pi_2, \pi_3 \in [N]$ be their chosen
priority keys and $p_1, p_2, p_3 \in [U_i]$ the resulting priorities of
$c_1, c_2, c_3$. Assume all three pass $(d_{i,1}, d_{i,2}) \in [U_i]^2$.

\textbf{Case~1: $p_1 = p_2$.}
If $x_1 = x_2$ and $\mathrm{role}_1 = \mathrm{role}_2$, then $c_1 \neq c_2$
share one priority-key decision at the designated actor $x_1$; by
Lemma~\ref{lem:tight-nested-tables}(1d), at most $2 N / U_i$ priority keys give
$c_1, c_2$ equal priority. Otherwise $(x_1, \mathrm{role}_1)$ and
$(x_2, \mathrm{role}_2)$ make distinct priority-key decisions; by symmetry
assume $x_2$ decides after $x_1$ (by the deterministic role order if $x_1 = x_2$).
Then $p_1$ is already fixed, and by Lemma~\ref{lem:tight-nested-tables}(1d) at
most $2 N / U_i$ keys assign $c_2$ priority $p_1$. Either way, a designated
actor's priority-key decision has at most
$2 N / U_i \le 2 r_{\mathrm{int}} N / \sqrt{U_i}$ permitting keys.

\textbf{Case~2: $p_1 \neq p_2$.}
By symmetry assume $p_1 < p_2$. If $p_3 < p_2$, set $(j^*, k^*) := (1, 2)$, so
$p_2 > \max\{p_1, p_3\}$ comes strictly last in digit~$1$'s increasing order. If
$p_3 \ge p_2$, set $(j^*, k^*) := (2, 1)$, so $p_1 < \min\{p_2, p_3\}$ comes
strictly last in digit~$2$'s decreasing order. Put
$\{k_1, k_2\} := \{1, 2, 3\} \setminus \{k^*\}$. After the three priority-key
choices, $(p_1, p_2, p_3)$ and $(j^*, k^*)$ are fixed by history and label. By~(ii),
the designated actor $x_{k^*}$ makes its digit-$j^*$ symbol-key choice at
$p_{k^*}$ strictly after both $x_{k_1}$ (at $p_{k_1}$) and $x_{k_2}$ (at
$p_{k_2}$).

The digit-$j^*$ elementary entries for $k_1$ and $k_2$ are distinct: if
$\mathrm{role}_{k_1} \neq \mathrm{role}_{k_2}$ or $c_{k_1} \neq c_{k_2}$, they
differ in role or color; otherwise $(x_{k_1}, c_{k_1}) \neq (x_{k_2}, c_{k_2})$
forces $x_{k_1} \neq x_{k_2}$, so the neighborhood exclusion in~(ii) forces
$\pi_{k_1} \neq \pi_{k_2}$. Their symbol sets $A_1, A_2 \subseteq [U_i]$ are
fixed strictly before $x_{k^*}$'s decision and satisfy
$|A_1 \cap A_2| \le r_{\mathrm{int}}$ by Lemma~\ref{lem:tight-nested-tables}(1b).
Since $d_{i, j^*} \in A_1 \cap A_2$, $x_{k^*}$'s symbol key must pass $c_{k^*}$
on some $s \in A_1 \cap A_2$; by Lemma~\ref{lem:tight-nested-tables}(1c), this
leaves at most $2 r_{\mathrm{int}} N / \sqrt{U_i}$ permitting keys without
knowing $d_{i, j^*}$.

Taking the union over all at most $M_{\mathrm{list}}$ triples tested at the same
decision yields~\eqref{eq:ta-three-entries}, since $U_i \ge P^{b_1 / 2}$ with
$b_1 = 10^{-80}$ fixed and $M_{\mathrm{list}} r_{\mathrm{int}} = P^{o(1)}$. For~(2),
each triple tests only the later priority-key decision of its two designated
entries (Case~1) and at most one digit-$j^*$ symbol-key decision at $p_{k^*}$
(Case~2), giving at most $2 M_{\mathrm{list}}$ tested decisions in total.
\end{proof}

\subsection{Assignment on the omitted dates}
\label{subsec:ta-omitted}

Any proposal $\{x, y\}$ on a final date $d$ set aside by at least one endpoint
(in its initial or a later level-$i$ declaration) is diverted from the main
menus to four star palettes plus one matching palette. We parameterize by $m'$,
slice sizes (covering both $P_g = \Theta(P/g)$ and tiled unit slices
$P_{\mathrm{unit}, r}$), $A_i$, and an incidence-slack exponent $11\delta \ge 0$
($\delta = 0$ in the base regime; small fixed $\delta > 0$ in the tiled-clock
regime).

\begin{lemma}[Omitted-date palettes, directed bitmap code, and star excess]
\label{lem:tight-omitted-dates}
Work in the staged setting on the shared physical rank clock
(Section~\ref{sec:adv-closure}) on a multigraph of arboricity at most $a \ge 2$
and maximum physical degree $\Delta_{\max}$ with
$\log(2 + \Delta_{\max}) = O(J)$, where $P \to \infty$, $J = \Theta(\log P)$,
there are at most $K_{\mathrm{st}} \le P^{O(1)}$ disjoint sequential stages
(e.g., one stage parity), and $1 \le m' = P^{o(1)}$ slots per stage. Use the
parameters of Lemma~\ref{lem:tight-nested-tables} with fixed slice sizes
$P_S \ge P_{\min} = P^{1 - o(1)}$ (e.g., $P_g = \Theta(P/g)$ or
$P_{\mathrm{unit}, r}$) and $|\mathcal{S}_k| \le S_{\mathrm{tot}} = P^{o(1)}$.
Index declaration levels by $\ell \in \{0, 1, 2, 3\}$ ($\ell = 0$ initial;
$\ell = i \in \{1, 2, 3\}$ level-$i$ parent), setting
\begin{equation}\label{eq:ta-omit-af}
  (A_0, f_0) := \Bigl(1,\, \frac{b_1}{5}\Bigr),
  \qquad
  (A_i, f_i) := (A_i, e_i) \quad (i \in \{1, 2, 3\}).
\end{equation}
Assume:
\begin{enumerate}
  \item[(i)] every proposal routed here shares stage, slot $\tau \in [m']$, and
    final date $d$ at both endpoints; for every $(\tau, \ell, j)$
    ($j \in [A_\ell]$) whose cut precedes $d$, both $v \in \{x, y\}$ have
    already permanently fixed (never later updated) omitted-date bitmaps
    $\beta_v(\tau, \ell, j) \in \{0, 1\}^B$ ($\beta_v(\tau, \ell, j) := 0^B$ for
    any skipped declaration), each of Hamming weight at most
    $A_\ell^2 B P^{-f_\ell + o(1)}$ (guaranteed by
    Lemma~\ref{lem:tight-nested-tables}(5) under initial per-slice density
    $< \tau_0 / 4$ and later level-$i$ size $\le P^{1 - e_i}$, or per-slice
    density $\le P^{-e_i + o(1)}$);
  \item[(ii)] for a fixed constant $\delta \ge 0$ satisfying
    \begin{equation}\label{eq:ta-omit-delta}
      11\delta < \frac{2}{3} e_1 - 4 \cdot 10^{-9} e_1
    \end{equation}
    (which holds for $\delta = 0$ and implies $11\delta < \frac{2}{15} b_1$ and
    $4 \sum_{k < i} b_k + 11\delta < \frac{2}{3} e_i$ for all
    $i \in \{1, 2, 3\}$), every site has at most
    $P^{1 + 11\delta + o(1)} / B$ incidences per final date; and
  \item[(iii)] in each auxiliary palette below, using the standard
    first-departure freeze and complete-local-tree designation rule, each site
    incurs at most $d_{\mathrm{miss}} \ge 1$ new permanent misses per stage
    (licensed by personal use) with $d_{\mathrm{miss}} J = o(P / (m' A_3))$, at
    most $b_{\mathrm{dep}} = o(P / (m' A_3))$ current-stage
    departure/provisional vetoes, and at most $C_{\mathrm{miss}} P$ accumulated
    permanent misses overall, for a fixed constant $C_{\mathrm{miss}} \ge 1$.
\end{enumerate}
Allocate four separate star palettes $\mathcal{P}_0, \dots, \mathcal{P}_3$, each
of size $P_{\mathrm{omit}} := C_P^{\mathrm{omit}} P$, and one matching palette
$\mathcal{P}_{\mathrm{match}}$ of size
$P_{\mathrm{match}} := C_P^{\mathrm{res}} P$, for fixed constants
$C_P^{\mathrm{omit}}, C_P^{\mathrm{res}} \ge 1$ chosen sufficiently large after
$C_{\mathrm{miss}}$ (and the price constant below), totaling
$(4 C_P^{\mathrm{omit}} + C_P^{\mathrm{res}}) P = O(P)$ colors. Then, for large
$P$, a deterministic online rule handles all proposals $\{x, y\}$ where at least
one endpoint marked $d$ in some applicable declaration index, guaranteeing on
every surviving history (regardless of how the adversary picks the unmarked
endpoint):
\begin{enumerate}
  \item \emph{(Both ends marked: matching.)} Route to the lexicographically
    first applicable index $(\ell, j)$ where $\beta_x(\tau, \ell, j)_d = 1$ or
    $\beta_y(\tau, \ell, j)_d = 1$. Whenever both equal~$1$, color the edge in
    $\mathcal{P}_{\mathrm{match}}$ avoiding colors already incident to $x$ or
    $y$ in $\mathcal{P}_{\mathrm{match}}$ in this stage, prior misses, and
    current departure vetoes. Each stage color class is a matching, every vertex
    has stage degree $o(P)$ in $\mathcal{P}_{\mathrm{match}}$, at least
    $\frac{1}{2} P_{\mathrm{match}}$ legal colors remain per proposal, and at
    every prefix and every vertex set $W$,
    $\excop_{\mathcal{P}_{\mathrm{match}}}(W) \le a |W|$.
  \item \emph{(Exactly one end marked: four star palettes with directed bitmap
    codes.)} Whenever $\beta_x(\tau, \ell, j)_d + \beta_y(\tau, \ell, j)_d = 1$,
    orient the edge from the marking end $u$ to the unmarked end $v$ (not
    necessarily following rank) and color it inside a dedicated part
    $Q_{k, \tau, \ell, j} \subseteq \mathcal{P}_\ell$ of size
    $p_{0,\ell} := \lfloor P_{\mathrm{omit}} / (m' A_\ell) \rfloor = \Theta(C_P^{\mathrm{omit}} P / (m' A_\ell))$
    (disjoint across $(\tau, j) \in [m'] \times [A_\ell]$ in stage $k$, indexed
    by $(\tau, \ell, j)$ even on a strictly later date $d$ in slot $\tau$).
    Restrict to a static directed binary code difference on $\{0, 1\}^B$
    separating $\beta_u(\tau, \ell, j) \neq \beta_v(\tau, \ell, j)$, forbid
    repeated issues at $u$, and apply the frozen cross-stage veto of
    Lemma~\ref{lem:adv-ovl-inventory}(2) and a joint Posterior Star Filter
    (Theorem~\ref{thm:adv-psf}) over all parts of $\mathcal{P}_\ell$ in stage
    $k$ with moment $M_\ell := P^{f_\ell / 3}$. Then:
    \begin{enumerate}
      \item[(a)] every vertex makes at most
        $D_\ell \le A_\ell^3 P^{1 - f_\ell + 11\delta + o(1)}$ issues in
        $\mathcal{P}_\ell$ per stage;
      \item[(b)] before Theorem~\ref{thm:adv-psf}'s $1/8$-filter, every
        proposal keeps an initial menu of size at least
        $p_{\mathrm{part}, \ell} := \lceil p_{0,\ell} / 16 \rceil = \Omega(P / (m' A_\ell))$
        (so at least $\frac{7}{8} p_{\mathrm{part}, \ell} > 0$ colors remain
        afterward), and
        \begin{equation}\label{eq:ta-omit-ratio}
          \frac{D_\ell M_\ell}{p_{\mathrm{part}, \ell}}
          \le A_\ell^4 P^{11\delta - (2/3) f_\ell + o(1)}
          = o(1);
        \end{equation}
      \item[(c)] in each stage and color of $\mathcal{P}_\ell$, no vertex both
        issues and receives, and every component is a single directed star with
        distinct issuers (hence acyclic);
      \item[(d)] simultaneously at every prefix of every stage $k$ and every
        vertex set $W$, including star centers,
        $\excop_{\mathcal{P}_\ell}(W) \le C_{\mathrm{om}} a |W|$, where
        $C_{\mathrm{om}} = O(1 / e_1)$ is \emph{independent} of
        $C_P^{\mathrm{omit}}$, $C_P^{\mathrm{res}}$, $C_{\mathrm{miss}}$, $m'$,
        and $S_{\mathrm{tot}}$.
    \end{enumerate}
\end{enumerate}
Hence choosing $C_P^{\mathrm{omit}}, C_P^{\mathrm{res}}$ sufficiently large
after the combined stage price constant avoids circularity. Keeping $O(1)$
independent copies (e.g., per slot and stage parity) multiplies the palette size
and excess by $O(1)$, and one $\mathcal{P}_{\mathrm{match}}$ may be shared
across $O(1)$ slot parities since its degree stays $o(P)$. (If stages overlap
with a fixed constant bound $h_{\mathrm{ovl}} \ge 1$, the same holds via
Lemma~\ref{lem:adv-ovl-inventory} upon scaling $P_{\mathrm{omit}}$ by
$2(h_{\mathrm{ovl}} + 1)$ and $d_{\mathrm{miss}}$ by $h_{\mathrm{ovl}} + 1$.)
\end{lemma}

\begin{proof}
\textbf{Static placement and directed bitmap codes.}
First note that Lemma~\ref{lem:tight-nested-tables}(5) gives the weight bound
in~(i): $B P^{-b_1 / 5} = A_0^2 B P^{-f_0}$ for $\ell = 0$, and at most
$A_i^2 B P^{-e_i + o(1)}$ by~\eqref{eq:ta-later-omitted} for
$\ell = i \in \{1, 2, 3\}$ (since $P_{\min} = P^{1 - o(1)}$ and
$S_{\mathrm{tot}} = P^{o(1)}$).

For each $\ell \in \{0, 1, 2, 3\}$, form in stage $k$ a collection of
$m' A_\ell$ disjoint parts $Q_{k, \tau, \ell, j} \subseteq \mathcal{P}_\ell$ of
exact size
$p_{0,\ell} = \lfloor P_{\mathrm{omit}} / (m' A_\ell) \rfloor$ (leaving at
most $m' A_\ell - 1$ unused colors). Let $\mathcal{F}_\ell$ collect all parts
across all $K_{\mathrm{st}}$ stages, so
$|\mathcal{F}_\ell| = K_{\mathrm{st}} m' A_\ell \le P^{O(1)} = \exp(O(J))$, and
put $\sigma_\ell := p_{0,\ell} / P_{\mathrm{omit}} \le 1 / (m' A_\ell)$. Since
$C_P^{\mathrm{omit}} \ge 1$, $m' = P^{o(1)}$, and $A_\ell \le B = O(P^{b_\circ})$,
we have $p_{0,\ell} \ge \frac{1}{2} C_P^{\mathrm{omit}} P / (m' A_\ell) \ge P^{0.99}$
and $p_{0,\ell}^2 / P_{\mathrm{omit}} \ge P / (4 (m' B)^2) = P^{1 - 2 b_\circ - o(1)} \ge C_0 J$
for any constant $C_0$. Lemma~\ref{lem:adv-ovl-inventory}(1) on
$\mathcal{P}_\ell$ with $h_{\mathrm{ovl}} = 0$ yields static placements with
pairwise cross-stage overlap at most $C_1 \sigma_\ell p_{0,\ell}$
($C_1 = 8 \mathrm{e}^2$). Next, apply Lemma~\ref{lem:adv-dircode}(1) on
$\mathcal{P}_\ell$ to $\mathcal{F}_\ell$ with $L_{\mathrm{bit}} := B$ and
$P_{\mathrm{dom}} := p_{0,\ell}$; since
$B + \log_2(2 |\mathcal{F}_\ell|) = O(P^{b_\circ}) \le p_{0,\ell} / 64$ for
large $P$, we obtain static subsets $(E_{\ell, \beta})_{\beta \in \{0, 1\}^B}$
of $\mathcal{P}_\ell$ satisfying
$|(E_{\ell, \beta'} \setminus E_{\ell, \beta}) \cap Q| \ge p_{0,\ell} / 8$
for every $Q \in \mathcal{F}_\ell$ and distinct $\beta \neq \beta'$.

\textbf{Routing, incidence counts, and exponent check.}
On a proposal $\{x, y\}$ at $(\tau, d)$ in stage $k$, call $(\ell, j)$
($\ell \in \{0, 1, 2, 3\}$, $j \in [A_\ell]$) \emph{applicable} to $d$ if
$\ell = 0$ or the cut of $(\tau, \ell, j)$ precedes $d$ (so both endpoints'
bitmaps are fixed by~(i)). Both endpoints agree on the lexicographically first
applicable $(\ell, j)$ where at least one marked $d$.

Fix a vertex $w$ and $\ell \in \{0, 1, 2, 3\}$. Across $m'$ slots and $A_\ell$
indices $j$, assumption~(i) bounds the number of pairs $((\tau, \ell, j), d)$
with $\beta_w(\tau, \ell, j)_d = 1$ by
$m' A_\ell \cdot A_\ell^2 B P^{-f_\ell + o(1)} = A_\ell^3 B P^{-f_\ell + o(1)}$.
Multiplying by $P^{1 + 11\delta + o(1)} / B$ incidences per final date from~(ii)
(each proposal goes to at most one index), $w$'s stage-$k$ incidences routed to
level $\ell$ at which $w$ marked $d$ number at most
\[
  D_\ell
  := \bigl(A_\ell^3 B P^{-f_\ell + o(1)}\bigr) \cdot \frac{P^{1 + 11\delta + o(1)}}{B}
  = A_\ell^3 P^{1 - f_\ell + 11\delta + o(1)},
\]
proving~(2a). For the exponent of $A_\ell^4 P^{11\delta - (2/3) f_\ell}$, recall
$A_0 = 1$, $f_0 = b_1 / 5$, $A_i = O(P^{\sum_{r < i} b_r})$ with
$\sum_{r < i} b_r \le 10^{-9} e_i$ by~\eqref{eq:ta-exp-sep}, $e_1 < b_1 / 5$, and
$e_1 < e_2 < e_3$ by~\eqref{eq:ta-exponents}: for $\ell = 0$,
$11\delta - \frac{2}{15} b_1 < 11\delta - \frac{2}{3} e_1 < 0$; for
$\ell = i \in \{1, 2, 3\}$,
$4 \sum_{r < i} b_r + 11\delta - \frac{2}{3} e_i \le 11\delta - (\frac{2}{3} - 4 \cdot 10^{-9}) e_1 < 0$
by~\eqref{eq:ta-omit-delta}. Thus
$A_\ell^4 P^{11\delta - (2/3) f_\ell + o(1)} = o(1)$, and in particular
$A_\ell^4 P^{11\delta - f_\ell + o(1)} = o(1)$ and $D_\ell = o(P)$.

\textbf{Part~(1) (both ends marked).}
Here both endpoints marked $d$, so every vertex has stage degree at most
$\sum_{\ell = 0}^3 D_\ell = o(P)$ in $\mathcal{P}_{\mathrm{match}}$ (even when
shared across $O(1)$ slot parities). With $C_P^{\mathrm{res}} \ge 8 C_{\mathrm{miss}} + 1$,
exclusions at $x, y$ total at most
$2 C_{\mathrm{miss}} P + 2 b_{\mathrm{dep}} + 2 \sum_{\ell = 0}^3 D_\ell \le (\frac{1}{4} + o(1)) P_{\mathrm{match}} \le \frac{1}{2} P_{\mathrm{match}}$,
leaving at least $\frac{1}{2} P_{\mathrm{match}} > 0$ colors (even for parallel
edges). Each stage color class is a matching, so each edge contributes~$1$ to
$\excop_{\mathcal{P}_{\mathrm{match}}}(W)$ if both endpoints lie in $W$ and~$0$
otherwise, so $\excop_{\mathcal{P}_{\mathrm{match}}}(W) \le a |W|$ by arboricity
at most $a$.

\textbf{Part~(2) (one end marked).}
When $\beta_u(\tau, \ell, j)_d = 1$ and $\beta_v(\tau, \ell, j)_d = 0$, we have
$\beta_u(\tau, \ell, j) \neq \beta_v(\tau, \ell, j)$, so
$|(E_{\ell, \beta_v(\tau,\ell,j)} \setminus E_{\ell, \beta_u(\tau,\ell,j)}) \cap Q_{k,\tau,\ell,j}| \ge p_{0,\ell} / 8$.
Remove from this set:
\begin{itemize}
  \item frozen cross-stage vetoes of Lemma~\ref{lem:adv-ovl-inventory}(2) at
    $u, v$ ($C_2 := 128 C_1 = 1024 \mathrm{e}^2$, $D_* = d_{\mathrm{miss}}$):
    at most $2 (C_1 / C_2) p_{0,\ell} = p_{0,\ell} / 64$;
  \item prior-stage misses in $Q_{k,\tau,\ell,j}$ at $u, v$: by
    Lemma~\ref{lem:adv-ovl-inventory}(2) and
    $\sigma_\ell C_{\mathrm{miss}} P = (C_{\mathrm{miss}} / C_P^{\mathrm{omit}}) p_{0,\ell}$,
    at most
    \[
      2\!\left(d_{\mathrm{miss}} \log_2 |\mathcal{F}_\ell|
               + \frac{2 C_2}{\ln 2} \cdot \frac{C_{\mathrm{miss}}}{C_P^{\mathrm{omit}}}\, p_{0,\ell}\right)
      \le \Bigl(\frac{1}{64} + o(1)\Bigr) p_{0,\ell},
    \]
    taking $C_P^{\mathrm{omit}} \ge 256 C_2 C_{\mathrm{miss}} / \ln 2$ and using
    $d_{\mathrm{miss}} J = o(p_{0,\ell})$;
  \item colors already issued by $u$ in $Q_{k,\tau,\ell,j}$ in stage $k$: at
    most $D_\ell = o(p_{0,\ell})$ (since
    $D_\ell / p_{0,\ell} = O(m' A_\ell^4 P^{11\delta - f_\ell + o(1)}) = o(1)$);
  \item current-stage departure/provisional vetoes at $u, v$: at most
    $2 b_{\mathrm{dep}} = o(p_{0,\ell})$.
\end{itemize}
At least $(\frac{1}{8} - \frac{1}{32} - o(1)) p_{0,\ell} \ge p_{\mathrm{part}, \ell} = \lceil p_{0,\ell} / 16 \rceil$
colors remain. Since $p_{0,\ell} \ge P / (2 m' A_\ell)$ (as
$C_P^{\mathrm{omit}} \ge 1$) and $M_\ell = P^{f_\ell / 3}$,
\[
  \frac{D_\ell M_\ell}{p_{\mathrm{part}, \ell}}
  \le \frac{32 m' A_\ell \cdot A_\ell^3 P^{1 - f_\ell + 11\delta + o(1)} \cdot P^{f_\ell / 3}}{P}
  \le A_\ell^4 P^{11\delta - (2/3) f_\ell + o(1)}
  = o(1),
\]
proving~\eqref{eq:ta-omit-ratio} and~(2b).

For~(2c), each color $c \in \mathcal{P}_\ell$ used in stage $k$ lies in a unique
part $Q_{k,\tau,\ell,j}$, so every edge colored $c$ was routed to the single
index $(\tau, \ell, j)$. Since $\beta_w(\tau, \ell, j)$ is permanently fixed at
every vertex $w$, $w$ can only issue $c$ if $c \notin E_{\ell, \beta_w(\tau,\ell,j)}$
and only receive $c$ if $c \in E_{\ell, \beta_w(\tau,\ell,j)}$. As no vertex
issues $c$ twice in stage $k$, every component of color $c$ is a single directed
star with pairwise distinct issuers (even with parallel edges).

For~(2d), run Theorem~\ref{thm:adv-psf} jointly over all $m' A_\ell$ parts of
$\mathcal{P}_\ell$ in stage $k$ with immediate certification, deletion fraction
$1/8$, initial menu width $p_{\mathrm{part}, \ell}$,
$D_{\mathrm{cert}} := D_\ell$, and $M_\ell := P^{f_\ell / 3} \ge 2$. Each spoke
$u \to v$ colored $c$ enters the unique permanent batch $(v, c)$ with distinct
issuers, so each earlier spoke appears in at most one offered option.
Theorem~\ref{thm:adv-psf} leaves at least $\frac{7}{8} p_{\mathrm{part}, \ell} > 0$
colors per proposal and gives, at every prefix and every vertex set $W$,
\[
  Z_{\mathrm{leaf}}^{(\ell)}(W) := \sum_{b=(v,c)} (|A_b \cap W| - 1)_+
  \le C_{\mathrm{psf}} \!\left(a + \frac{a D_\ell M_\ell}{p_{\mathrm{part}, \ell}}
        + \frac{\log(2 + \Delta_{\max})}{\log M_\ell}\right) |W|.
\]
Here $a D_\ell M_\ell / p_{\mathrm{part}, \ell} = o(a)$ by~\eqref{eq:ta-omit-ratio},
and $\log(2 + \Delta_{\max}) / \log M_\ell = O(J / (e_1 \log P)) = O(1 / e_1)$
(since $f_\ell \ge e_1$), independent of $C_P^{\mathrm{omit}}$,
$C_P^{\mathrm{res}}$, $C_{\mathrm{miss}}$, $m'$, and $S_{\mathrm{tot}}$. Each
star $T$ with center $v$ and leaves $A_b$ satisfies
$(|T \cap W| - 1)_+ = (|A_b \cap W| - 1)_+$ unless $v \in W$ and
$|A_b \cap W| \ge 1$, where the left side is larger by~$1$ and $T$ contains an
edge inside $W$. By edge-disjointness of distinct stars and arboricity $\le a$,
at most $a |W|$ stars fall in this case, giving
$\excop_{\mathcal{P}_\ell}(W) \le Z_{\mathrm{leaf}}^{(\ell)}(W) + a |W| \le C_{\mathrm{om}} a |W|$
with $C_{\mathrm{om}} = O(1 / e_1)$ (using $a \ge 2$). The $h_{\mathrm{ovl}} \ge 1$
extension simply replaces $P_{\mathrm{omit}}$ by
$2(h_{\mathrm{ovl}} + 1) P_{\mathrm{omit}}$ and $D_*$ by
$(h_{\mathrm{ovl}} + 1) d_{\mathrm{miss}}$ in Lemma~\ref{lem:adv-ovl-inventory}.
\end{proof}

\section{Chronological tag potentials, restoration crossings, and post-mask gate charging}\label{sec:tight-moving-tools}

This section collects reusable accounting, chronological-realization, and
key-test subroutines for
Sections~\ref{sec:tight-short-grids}--\ref{sec:tight-active-periods}. All
bounds hold deterministically or under arbitrary probability laws on finite
observation trees (assuming no independence among arrivals), parameterized for
general active-interval count $1 \le m' = P^{o(1)}$, arboricity ceiling
$a \ge 1$ (covering $2 \le a \le X^{\delta_1}$, $\delta_1 = 10^{-300}$), and
menu-narrowing factors $B \ge 1$ from Section~\ref{sec:tight-appointments}.

\paragraph{Standing notation and conventions.}
We follow the Part~IV standing conventions (Lemma~\ref{lem:game}
and~\eqref{eq:adv-params}; allowing $a \ge 1$ as above), writing $\log$ for the natural logarithm (base
$\mathrm{e}$), $\log_2$ for the base-$2$ logarithm, and
$(x)_+ := \max\{x, 0\}$. Set
\begin{equation}\label{eq:tmt-divergences}
  \phi(u) := \log u + \frac{1}{u} - 1 \quad (u > 0),
  \qquad
  d(u, b) := u \log\frac{u}{b} - u + b \quad (u, b \ge 0),
\end{equation}
with $d(0, b) := b$, $d(0, 0) := 0$, and $d(u, 0) := +\infty$ for $u > 0$.
Recall that $\phi \ge 0$ has $\phi(1) = 0$ and is strictly decreasing on
$(0, 1]$ and strictly increasing on $[1, \infty)$; $d \ge 0$ is convex in
$(u, b)$ with $d(u, b) = 0$ iff $u = b$; and for $u, b > 0$,
$d(u, b) = u\,\phi(u/b) \ge u(\log(u/b) - 1)$. For discrete probability
distributions $p, q$ with $\mathrm{supp}(p) \subseteq \mathrm{supp}(q)$,
$\mathrm{KL}(p \| q) = \sum_c d(p(c), q(c))$ and
$\Exp_{c \sim p}[\phi(p(c)/q(c))] \le \mathrm{KL}(p \| q)$ (as
$\sum_{c : p(c) > 0} q(c) \le 1$).

Keep $X, J, Y$ from~\eqref{eq:adv-params} on at most $n$ vertex names $V$ in
the shared physical rank process (Lemma~\ref{lem:adv-clock}), with
nondecreasing integer ranks $r_v \in \{0, \dots, r_{\max}\}$ ($r_{\max} < 4X$).
Let $P \ge 2$ satisfy $X^{c_P} \le P \le X^{C_P}$ for fixed constants
$0 < c_P \le C_P$ (so $\log P = \Theta(J)$), and let $P_s \ge 1$ denote a
stage's full primary palette size. A stage stream has $1 \le m' = P^{o(1)}$
increasing active rank intervals $I_j = [s_j, s_j^+)$ ($s_j \le s_j^+$),
separated by inactive strips of width at least $H_{\mathrm{int}} \ge 1$
containing no physical proposals of the stream ($s_j - s_{j-1}^+ \ge H_{\mathrm{int}}$
for $2 \le j \le m'$; when active intervals have width $H_{\mathrm{int}}$,
$s_j^+ = s_j + H_{\mathrm{int}}$).

On a finite rooted observation tree $\mathcal{T}$ with law $\Prb$, let
$\mathcal{F}_{t-1}$ and $\mathcal{F}_t$ denote the histories just before and
after the $t$th observation $c_t$. For leaf-measurable $Z \ge 0$, write
$\mu_Z := \Exp[Z \mid \mathcal{F}_{t-1}]$ (or $Z(t-1)$) and, when $\mu_Z > 0$,
define the $Z$-biased next-observation law by
\begin{equation}\label{eq:tmt-biased-law}
  q_Z(c)
  := \frac{\Exp[Z\,\ind_{\{c_t = c\}} \mid \mathcal{F}_{t-1}]}{\mu_Z}.
\end{equation}
For leaf-measurable $S \subseteq V$ of size $s := |S|$, write
$p_v := \Prb(v \in S \mid \mathcal{F}_{t-1})$ and $q_v := q_{\ind_{\{v \in S\}}}$
(or $q_{w_v \ind_{\{v \in S\}}}$ for explicit weights $w_v$); for an event $E$,
write $p_E := \Prb(E \mid \mathcal{F}_{t-1})$ and $q_E := q_{\ind_E}$; and for
$A \subseteq V$, set
\[
  B_A := \sum_{i \in A} \ind_{\{i \in S\}},
  \qquad
  \beta_A := \Exp[B_A \mid \mathcal{F}_{t-1}] = \sum_{i \in A} p_i,
  \qquad
  q_{\beta_A}(c) := \frac{1}{\beta_A} \sum_{i \in A :\, p_i > 0} p_i\, q_i(c)
  \quad (\beta_A > 0).
\]
Generally, when $M = \Exp[W \mid \mathcal{F}_{t-1}] > 0$ for a terminal weight
$W \ge 0$, we write $q_M$ for $q_W$; by linearity, if $W = \sum_k W_k$
($W_k \ge 0$) and $M = \sum_k M_k > 0$, then
$M q_M(c) = \sum_{k :\, M_k > 0} M_k q_{M_k}(c)$. For an undirected graph $H$,
$B_\rho^H(x)$ is the closed radius-$\rho$ ball around $x$
($B_0^H(x) = \{x\}$), and $H^\rho$ joins distinct vertices at $H$-distance at
most $\rho$.

In order, Sections~\ref{subsec:tmt-concat-lowprob}--\ref{subsec:tmt-near-mask}
develop path concatenation and modular guarded-stream filters
(Lemmas~\ref{lem:tight-path-concat} and~\ref{lem:tight-low-prob-sharp});
chronological tag realization and rootless/anchored KL bounds
(Lemma~\ref{lem:tight-rootless-kl}); moving-potential updates,
filter-composition order, and the marked-block filter
(Lemmas~\ref{lem:tight-pot-step}, \ref{rem:tmt-filter-order},
and~\ref{lem:tight-marked-block}); retrospective posterior-odds crossings and
restoration counting (Lemma~\ref{lem:tight-disjoint-odds}); and near-date key
information, joint $(\text{signal}, \text{key})$ ratio monitors, and post-mask
gate charging (Lemmas~\ref{lem:tight-near-key-info}--\ref{lem:tight-post-mask-gate}).

\subsection{Path concatenation, sharpened low-probability bounds, and modular reduction}\label{subsec:tmt-concat-lowprob}

In a primary palette, vertices start as singleton monochromatic trees in every
color $c$, and each actual primary merger in color $c$ joins two distinct
current color-$c$ trees $T_1, T_2$ into $T_1 \cup T_2$ (no splits or external
additions). At any finite prefix, the primary excess of $S \subseteq V$ is
\[
  \excop_{\mathrm{prim}}(S)
  := \sum_c \sum_{T} \max\bigl\{0,\, |T \cap S| - 1\bigr\},
\]
summed over all primary colors $c$ and current color-$c$ trees $T$.

A \emph{selected family} on $S$ is an undirected multigraph $G$ on $S$ whose
edges (\emph{links}) arise at pairwise distinct actual primary mergers (at most
one per merger), each link $e = uv$ at a color-$c$ merger of $T_1, T_2$
satisfying $u \in T_1 \cap S$ and $v \in T_2 \cap S$, with per-color degree at
most $2$ at every $v \in S$. Given a \emph{specified arm}
$\mathrm{arm}(e) \in \{u, v\}$ for each $e = uv \in E(G)$ (e.g.\ the endpoint
losing its personal vote in color $c$ later, breaking ties deterministically),
$G$ obeys the \emph{single-future-arm property} if, for every prefix strictly
before a primary merger, every color $c$, and every current color-$c$ tree $T$,
at most one remaining (\emph{future}) color-$c$ link $e \in E(G)$ has
$\mathrm{arm}(e) \in T$.

\begin{lemma}[Path concatenation and the single-future-arm property]\label{lem:tight-path-concat}
For any finite prefix and subset $S \subseteq V$ in the primary-merger model:
\begin{enumerate}
  \item \emph{(Exact path certification.)} There is a selected family
    $G_{\mathrm{all}}$ on $S$ with $|E(G_{\mathrm{all}})| = \excop_{\mathrm{prim}}(S)$
    such that at every earlier prefix, for each primary color $c$ and each
    color-$c$ tree $T$ with $T \cap S \neq \emptyset$, the color-$c$ links of
    $G_{\mathrm{all}}$ created so far inside $T \cap S$ form a spanning path on
    $T \cap S$.
  \item \emph{(Two-way split into single-future-arm families.)} For any
    specified-arm assignment $\mathrm{arm}(e) \in \{u, v\}$ on
    $E(G_{\mathrm{all}})$, $E(G_{\mathrm{all}})$ partitions into two selected
    families $G_{\mathrm{all}} = G_{\mathrm{L}} \sqcup G_{\mathrm{R}}$ on $S$,
    each obeying the single-future-arm property.
  \item \emph{(Inheritance and side-status decomposition.)} Every edge-subfamily
    $G' \subseteq G$ and induced restriction $G[S']$ ($S' \subseteq S$) of a
    single-future-arm selected family $G$ on $S$ retains the single-future-arm
    property (under the same specified arms). In particular, given a prescribed
    personal/remote status for each link endpoint at its merger,
    $E(G_{\mathrm{all}})$ splits into the three at-least-one-personal-end
    selected families plus two both-remote selected families
    $G_{\mathrm{rem, L}}, G_{\mathrm{rem, R}}$ on $S$, each obeying the
    single-future-arm property.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).}
Process the prefix's primary mergers chronologically, maintaining independently
for each color $c$ and current color-$c$ tree $T$ with $T \cap S \neq \emptyset$
a linearly ordered sequence $\pi(T) = (v_1, \dots, v_k)$ of the distinct
elements of $T \cap S$. Initially, $\{v\}$ receives $(v)$ if $v \in S$ and the
empty sequence otherwise. When a color-$c$ merger $t$ joins distinct trees
$T_1, T_2$ (ordered arbitrarily): if either avoids $S$, add no link and let
$\pi(T_1 \cup T_2)$ inherit the surviving sequence; if both meet $S$, write
$\pi(T_1) = (u_1, \dots, u_p)$ and $\pi(T_2) = (w_1, \dots, w_q)$, add the
single link $e_t := u_p w_1$, and set
\[
  \pi(T_1 \cup T_2) := (u_1, \dots, u_p, w_1, \dots, w_q),
\]
preserving the internal orders of $\pi(T_1)$ and $\pi(T_2)$.

By induction, at every prefix each nonempty $T \cap S$ is spanned by the path of
$|T \cap S| - 1$ links joining consecutive vertices of $\pi(T)$, and no
color-$c$ link crosses between current color-$c$ trees. Summing over all colors
$c$ and final color-$c$ trees $T_{\mathrm{fin}}$ gives
$|E(G_{\mathrm{all}})| = \excop_{\mathrm{prim}}(S)$. Since the final
color-$c$ trees are disjoint and each $\pi(T_{\mathrm{fin}})$ is a simple path,
$G_{\mathrm{all}}$ has per-color degree at most $2$, hence is a selected family.

\paragraph{Part~(2).}
In each final color-$c$ tree $T_{\mathrm{fin}}$ meeting $S$ with
$\pi(T_{\mathrm{fin}}) = (v_1, \dots, v_L)$, every color-$c$ link of
$G_{\mathrm{all}}$ inside $T_{\mathrm{fin}} \cap S$ is $e = v_i v_{i+1}$ for a
unique $i \in \{1, \dots, L - 1\}$; place $e$ in $G_{\mathrm{L}}$ if
$\mathrm{arm}(e) = v_i$ and in $G_{\mathrm{R}}$ if $\mathrm{arm}(e) = v_{i+1}$.
Fix an earlier prefix, a color $c$, and a current color-$c$ tree $T$ meeting
$S$ (otherwise no color-$c$ link hits $T$). Because concatenation preserves
internal order, $\pi(T) = (v_i, \dots, v_j)$ is a contiguous block of the
unique final path $\pi(T_{\mathrm{fin}}) = (v_1, \dots, v_L)$ containing $T$.
By part~(1), all $j - i$ internal links $v_i v_{i+1}, \dots, v_{j-1} v_j$
already exist, so the only possible future color-$c$ links of $G_{\mathrm{all}}$
incident to $T \cap S$ are $v_j v_{j+1}$ (if $j < L$) and $v_{i-1} v_i$ (if
$i > 1$). Since $v_j$ is the left endpoint of $v_j v_{j+1}$ while
$v_{j+1} \notin T$, at most $v_j v_{j+1}$ belongs to $G_{\mathrm{L}}$ with arm
in $T$; symmetrically, at most $v_{i-1} v_i$ belongs to $G_{\mathrm{R}}$ with
arm in $T$.

\paragraph{Part~(3).}
Deleting links (including passing to $G[S']$, whose surviving links remain in
$S'$ and join distinct old trees at distinct mergers) only lowers the count of
future color-$c$ links with arm in any prefix tree $T$. Partitioning
$E(G_{\mathrm{all}})$ into its four side-status types and applying part~(2) to
the both-remote subfamily yields $G_{\mathrm{rem, L}}, G_{\mathrm{rem, R}}$
(each inheriting per-color degree at most $2$) plus the three personal-end
families.
\end{proof}

Next we prove the actual-time threshold comparison at $P^{-\epsilon}$ under
arbitrary observation-tree laws and deduce five modular guarded-stream filters
without a short-cycle test for general $m' = P^{o(1)}$ and $a \ge 1$.

\begin{lemma}[Sharpened low-probability threshold and modular guarded-stream reduction]\label{lem:tight-low-prob-sharp}
Fix constants $0 < c_P \le C_P$ and $C_{\mathrm{cand}} > 0$, and let $P \ge 2$
and $P_s, D_0 \ge 1$ satisfy $X^{c_P} \le P \le X^{C_P}$ and
$\log(P_s D_0^2) \le C_{\mathrm{cand}} J$. Consider a stage stream on at most
$n$ vertices with primary palette size $P_s$ in which every primary tree has
size at most $D_0$ and at most one eligible owner at any time, and each primary
proposal $t$ (endpoints $x \to y$ under a fixed deterministic side convention,
predictable offered menu $\mathcal{M}_t$) joins, for each $c \in \mathcal{M}_t$,
two distinct old color-$c$ trees with unique eligible owners $x$ and $y$.
Assume along every realized path:
\begin{enumerate}
  \item[\textup{(M1)}] the realized physical edges underlying primary proposals
    admit an offline orientation of outdegree at most $a$ ($a \ge 1$), with at
    most one primary proposal per physical copy; and
  \item[\textup{(M2)}] each $w \in V$ appears as a remote witness (non-owner in
    an old color-$c$ tree at a primary proposal) in at most
    $K_{\mathrm{rem}} \ge 1$ distinct pairs $(u, c)$ across the stage, where
    $u$ is the eligible owner of $w$'s color-$c$ tree (e.g.\
    $K_{\mathrm{rem}} \le m' Q$ when each member has at most $Q$ active remote
    colors per interval and each such tree has at most one owner per interval).
\end{enumerate}
Then for all sufficiently large $X$ (depending on the fixed constants below):
\begin{enumerate}
  \item \emph{(Sharpened actual-time threshold under an arbitrary law.)} Let
    $\mathcal{T}$ be any finite rooted observation tree containing the stream's
    primary proposal draws and arbitrary interleaved auxiliary observations
    (e.g.\ signals, declarations, monitors, keys), with an \emph{arbitrary} law
    $\Prb$. Suppose each leaf specifies a nonempty $S \subseteq V$ ($s := |S|$)
    and a selected family $G$ on $S$ ($b := |E(G)|$, per-color degree at most
    $2$) of one fixed side-status type (personal/remote on $x$ and $y$),
    growing in actual observation time as
    $G_0 \subseteq G_1 \subseteq \dots \subseteq G_T = G$ (auxiliary
    observations add no links). Fix constants $\epsilon \in (0, 1/4]$,
    $\eta_{\mathrm{cut}} \in (0, 1)$, and $\eta_E \in (0, \epsilon / 312]$, any
    real $K \ge 1$, set $d_v := 1 + \degop_G(v)/K$ ($v \in S$), and pick
    weights $w_v \equiv 1$ or $w_v := d_v$. Let $q_v$ be the
    $(w_v \ind_{\{v \in S\}})$-biased law~\eqref{eq:tmt-biased-law}, and let
    $D_{\mathrm{old}}(t)$ be the edge-divergence sum
    of~\eqref{eq:adv-edge-info} at step $t$ with
    $\alpha := (C_{\mathrm{cand}} + 2) J$. On each leaf one can discard a
    subset of \emph{exception} links of $G$ of total expected size at most
    \begin{equation}\label{eq:tmt-sharp-exc}
      \left(\eta_{\mathrm{cut}} + \frac{C_8}{\eta_E K} + \mathrm{e}^{-J}\right)\Exp[b]
      + \Bigl(C_{\mathrm{exc}}(K + a) + a K_{\mathrm{rem}} P^{-\epsilon}\Bigr)\Exp[s],
    \end{equation}
    where $C_8 > 0$ depends only on $c_P, C_{\mathrm{cand}}$ and
    $C_{\mathrm{exc}} > 0$ depends only on
    $c_P, C_P, C_{\mathrm{cand}}, \epsilon, \eta_{\mathrm{cut}}$, such that
    every remaining (\emph{surviving}) link $e = vw \in E(G)$ created at a
    primary draw $t$ in color $c_t$ satisfies
    \begin{equation}\label{eq:tmt-sharp-lb}
      q_v(c_t) \ge P^{-3\epsilon},
      \qquad
      q_w(c_t) \ge P^{-3\epsilon},
      \qquad
      D_{\mathrm{old}}(t) < \eta_E K \log P.
    \end{equation}
    In particular, if $a K_{\mathrm{rem}} = o(P^\epsilon)$, then for every
    fixed $\eta \in (0, 1)$, taking $\eta_{\mathrm{cut}} := \eta / 3$,
    $\eta_E := \epsilon / 312$, and sufficiently large
    $K = K(\eta, \epsilon, c_P, C_{\mathrm{cand}})$ bounds expected exceptions
    by $\eta\,\Exp[b] + O_{\eta, \epsilon}(a + 1)\,\Exp[s]$.

  \item \emph{(Modular guarded-stream filters without a short-cycle test.)}
    Assume further that the stream runs over $1 \le m' = P^{o(1)}$ active
    intervals $I_1, \dots, I_{m'}$ separated by inactive strips of width at
    least $H_{\mathrm{int}}$, every earlier assigned copy carries the permanent
    undirected rank link $|r_u - r_v| \le H_{\mathrm{link}}$ enforced before
    every proposal, every primary tree has physical path diameter at most
    $L_{\mathrm{tree}}$, and at every primary proposal $x \to y$ in $I_j$ and
    $c \in \mathcal{M}_t$, $x$'s old color-$c$ tree was built entirely in
    $I_1, \dots, I_{j-1}$ (with $r_x \ge s_j$). Put $r := \lceil \sqrt{m'} \rceil$
    and assume $|\mathcal{M}_t| \ge c_{\mathrm{men}} p_{\min}$ for fixed
    $c_{\mathrm{men}} \in (0, 1]$ and $p_{\min} \ge P^{1 - \gamma_0}$ (fixed
    $\gamma_0 \in [0, 1/2]$), fixed $\epsilon \in (0, 1/10]$ with
    $a K_{\mathrm{rem}} = o(P^\epsilon)$, and
    \begin{equation}\label{eq:tmt-guard-margin}
      H_{\mathrm{link}}\, L_{\mathrm{tree}}\, (r + 2)\, X^{0.4}
      = o(H_{\mathrm{int}})
    \end{equation}
    (implied by $J m'(\sqrt{m'} + 2) X^{0.4} = o(H_{\mathrm{int}})$ when
    $H_{\mathrm{link}} = O(J)$ and $L_{\mathrm{tree}} = O(m')$). Fix
    $\delta_{\mathrm{fil}} \in (0, 1/5)$. Without any short-cycle test or
    fallback diversion, and issuing empty queries at all auxiliary nodes, there
    exist five independent deterministic online filters---each deleting at most
    $\lfloor \delta_{\mathrm{fil}} |\mathcal{M}_t| \rfloor$ colors from
    $\mathcal{M}_t$ simultaneously against all legal external and auxiliary
    choices---an absolute constant $C_2 := 256$, and constants
    $K_*, C_3, C_4 \ge 1$ (depending only on
    $c_P, C_P, C_{\mathrm{cand}}, \gamma_0, c_{\mathrm{men}}, \delta_{\mathrm{fil}}, \epsilon$)
    such that on every prefix and every nonempty $S \subseteq V$ ($s = |S|$):
    \begin{enumerate}
      \item[\textup{(a)}] every selected family $G$ on $S$ of each of the three
        at-least-one-personal-end types satisfies
        $|E(G)| \le C_3 (a + 1) s$;
      \item[\textup{(b)}] for every both-remote selected family $G$ on $S$
        ($b := |E(G)|$), the reverse-order decomposition of
        Lemma~\ref{lem:tight-stable-blocks} in order $j = m', \dots, 1$ at
        scale $(K_*, C_2)$ gives forward-coarsening partitions
        $\mathcal{P}_0^{\mathrm{int}}, \dots, \mathcal{P}_{m'}^{\mathrm{int}}$
        such that at most $\frac{1}{2} b + C_4 (a + 1) s$ links of $G$ lie
        outside every maximal block $B$ of volume $d(B) < (m')^2$;
      \item[\textup{(c)}] if a further external deterministic small-set filter
        ensures $|E(G')| \le \Phi_{\mathrm{small}} |S'|$ (for some
        $\Phi_{\mathrm{small}} \ge 0$) for every single-future-arm both-remote
        selected family $G'$ on any $S' \subseteq V$ with
        $1 \le |S'| \le (m')^2$, then on every prefix and every $S \subseteq V$,
        \begin{equation}\label{eq:tmt-all-set}
          \excop_{\mathrm{prim}}(S)
          \le \bigl(4 \Phi_{\mathrm{small}} + (3 C_3 + 4 C_4)(a + 1)\bigr)|S|.
        \end{equation}
    \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).}
For every $v \in S$, $1 \le d_v \le 1 + 2 P_s$ (per-color degree $\le 2$,
$K \ge 1$) and $w(S) \le d(S) = s + 2b / K \le s + 2b$. For $w_v = d_v$,
$W_{\max} := 1 + 2 P_s \le 3 P_s D_0^2$, so
$\log W_{\max} \le \log 3 + C_{\mathrm{cand}} J = O(J)$; for $w_v \equiv 1$,
$\log W_{\max} = 0$.

After each primary draw $t$ picking $c_t \in \mathcal{M}_t$, list as candidate
links all pairs $\{v, w\}$ of the prescribed side-status type across the two
old color-$c_t$ trees; auxiliary steps list none. In each color $c$, $v$'s tree
grows strictly toward size at most $D_0$ (at most $D_0 - 1$ mergers) and meets
at most $D_0$ vertices from the other tree, so $v$ sits in at most
$L_{\max} := P_s D_0^2$ candidate-link occurrences. With
$\alpha := (C_{\mathrm{cand}} + 2) J$, we have
$\mathrm{e}^{-\alpha} L_{\max} \le \mathrm{e}^{-2J}$. Applying
Lemma~\ref{lem:adv-edge-info} to $G_0 \subseteq \dots \subseteq G_T = G$ (over
all $T$ steps of $\mathcal{T}$) yields
\begin{equation}\label{eq:tmt-edge-sum}
  \Exp\!\left[\sum_{t=1}^T D_{\mathrm{old}}(t)\right]
  \le 2\alpha\,\Exp[b] + \mathrm{e}^{-2J}\,\Exp[s + 2b]
  \le (2 C_{\mathrm{cand}} + 5) J\,\Exp[b] + \Exp[s],
\end{equation}
and, putting $f_t(v) := \log q_v(c_t)$ on every positive-probability step $t$,
\begin{equation}\label{eq:tmt-energy-lb}
  D_{\mathrm{old}}(t)
  \ge \frac{1}{6} \sum_{uv \in E(G_{t-1})}
      \min\bigl\{|f_t(u) - f_t(v)|,\; (f_t(u) - f_t(v))^2\bigr\}.
\end{equation}

Apply Lemma~\ref{lem:adv-reverse-cut} to $G_0 \subseteq \dots \subseteq G_T$ at
threshold $K$ with weights $d_v$, yielding forward-coarsening cut-stable
partitions $\mathcal{P}_t^{\mathrm{act}}$ and retained subgraphs
$F_t \subseteq G_t$. By Lemma~\ref{lem:adv-reverse-cut}(3)
(\eqref{eq:adv-unretained}, $\varepsilon := \eta_{\mathrm{cut}}$) and~(4), at
most $\eta_{\mathrm{cut}} b + O_{\eta_{\mathrm{cut}}}(Ks)$ links are
unretained and $F_T$ undergoes at most $s - 1$ component mergers. Applying
Lemma~\ref{lem:adv-rooted-comp} to $(F_t)$ with the same $\alpha$ yields rooted
components $A \in \mathcal{R}_{t-1}$ with roots $r(A)$ and
$\Phi_0 \le (\log W_{\max})\,\Exp[s] = O(J)\,\Exp[s]$, satisfying
\begin{equation}\label{eq:tmt-root-sum}
  \Exp\!\left[\sum_{t=1}^T \sum_{A \in \mathcal{R}_{t-1}}
    \phi\!\left(\frac{q_A(c_t)}{q_{r(A)}(c_t)}\right)\right]
  \le O(J)\,\Exp[s] + \mathrm{e}^{-2J}\,\Exp[s + 2b].
\end{equation}

Mark a link $e = vw \in E(G)$ created at primary draw $t$ ($x \to y$) an
exception if it lies in any of four classes:
\begin{enumerate}
  \item \emph{Unretained links and $F$-mergers:} at most
    $\eta_{\mathrm{cut}} b + O_{\eta_{\mathrm{cut}}}(Ks) + s$ deterministically.
  \item \emph{Low-component-probability hits:} retained links inside some
    $A \in \mathcal{R}_{t-1}$ with $q_A(c_t) \le P^{-\epsilon}$. Given
    $\mathcal{F}_{t-1}$ and $\{A \in \mathcal{R}_{t-1}\}$, let $n_A$ count the
    colors $c \in \mathcal{M}_t$ having prescribed-status witnesses in $A$ inside
    both $x$'s and $y$'s old color-$c$ trees; the conditional hit probability is
    at most $\min\{1, P^{-\epsilon} n_A\}$, giving expected total at most
    $\Exp\bigl[\sum_t \sum_{A \in \mathcal{R}_{t-1}} \min\{1, P^{-\epsilon} n_A\}\bigr]$.
    On each leaf, orient primary-proposal physical edges with outdegree at most
    $a$ via~\textup{(M1)}, and let $u \in \{x, y\}$ be $t$'s offline tail. If
    $u$'s side is \emph{personal}, $n_A > 0$ forces $u \in A \subseteq S$,
    giving at most $1$ per outgoing proposal of $u$ and at most $as$ overall.
    If $u$'s side is \emph{remote}, pick for each counted $(A, c)$ a remote
    witness $w \in A$ in $u$'s old color-$c$ tree. Since the components
    $A \in \mathcal{R}_{t-1}$ are disjoint, $w$ identifies $A$, giving distinct
    triples $(w, c, t)$ with $w \in S$ remote in $u$'s color-$c$ tree. By
    \textup{(M1)} and~\textup{(M2)}, each $w \in S$ lies in at most
    $K_{\mathrm{rem}}$ pairs $(u, c)$ and each $u$ is tail of at most $a$
    proposals $t$, so
    $\sum_{t, A} P^{-\epsilon} n_A \le a K_{\mathrm{rem}} P^{-\epsilon} s$.
    Hence class~2 has expectation at most
    $(a + a K_{\mathrm{rem}} P^{-\epsilon})\,\Exp[s]$.
  \item \emph{Component-to-root drops:} retained links inside
    $A \in \mathcal{R}_{t-1}$ with $q_A(c_t) > P^{-\epsilon}$ and
    $q_{r(A)}(c_t) < P^{-2\epsilon}$. Then
    $q_A(c_t)/q_{r(A)}(c_t) > P^\epsilon$, so
    $\phi(q_A(c_t)/q_{r(A)}(c_t)) \ge \epsilon \log P - 1 \ge \frac{1}{2}\epsilon c_P J$
    for large $X$. Since each draw creates at most one link of $G$,
    dividing~\eqref{eq:tmt-root-sum} by $\frac{1}{2}\epsilon c_P J$ gives
    expected count at most
    $O_{c_P, C_P, C_{\mathrm{cand}}, \epsilon}(1)\,\Exp[s] + \mathrm{e}^{-J}\,\Exp[b]$
    for large $X$ (as $4 \mathrm{e}^{-J} \le \epsilon c_P J$).
  \item \emph{High-energy draws:} links at draws $t$ with
    $D_{\mathrm{old}}(t) \ge \eta_E K \log P$. Since $\log P \ge c_P J$ and
    each draw adds at most one link, Markov's inequality
    on~\eqref{eq:tmt-edge-sum} gives expected count at most
    $\frac{2 C_{\mathrm{cand}} + 5}{c_P \eta_E K}\,\Exp[b] + \Exp[s]$ for
    large $X$ (as $c_P \eta_E K J \ge 1$).
\end{enumerate}
Summing yields~\eqref{eq:tmt-sharp-exc} with
$C_8 := (2 C_{\mathrm{cand}} + 5)/c_P$.

For any surviving link $vw$ at draw $t$, $v$ and $w$ lie in the same
$A \in \mathcal{R}_{t-1}$, hence in the same cut-stable block
$C \in \mathcal{P}_{t-1}^{\mathrm{act}}$ containing $r(A)$
(Lemma~\ref{lem:adv-reverse-cut}(2)), with $q_{r(A)}(c_t) \ge P^{-2\epsilon}$
and $E_{G_{t-1}[C]}(f_t) \le 6 D_{\mathrm{old}}(t) < 6 \eta_E K \log P$
by~\eqref{eq:tmt-energy-lb}. By Lemma~\ref{lem:adv-oscillation}, the
oscillation of $f_t$ on $C$ is at most
\[
  26\bigl(6 \eta_E \log P + \sqrt{6 \eta_E \log P}\bigr)
  \le \frac{\epsilon}{2} \log P + 26\sqrt{\frac{6\epsilon}{312}\,\log P}
  \le \epsilon \log P
\]
for $\eta_E \le \epsilon / 312$ and large $X$ ($\log P \ge 1000 / \epsilon$).
Since $f_t(r(A)) \ge -2\epsilon \log P$, every $z \in C$ (including $v, w$)
obeys $f_t(z) \ge -3\epsilon \log P$, proving~\eqref{eq:tmt-sharp-lb}. Setting
$\eta_{\mathrm{cut}} := \eta / 3$, $\eta_E := \epsilon / 312$, and
$K := \max\{1, 3 C_8 / (\eta_E \eta)\}$ gives the final clause.

\paragraph{Part~(2).}
We combine guarded earlier-interval ball disclosure with five independent
posterior filters, using Lemma~\ref{lem:tight-stable-blocks} so the
ball-growing oscillation stays independent of $m' = P^{o(1)}$.

For $j \in \{1, \dots, m'\}$, let $H_j$ place a clique on each primary tree
built in $I_1, \dots, I_{j-1}$ ($H_1$ empty). Then $H_j$ has closed degree at
most $1 + P_s D_0$, and each edge expands to a physical walk of length at most
$L_{\mathrm{tree}}$ in intervals $< j$. Set $C_2 := 256$,
$R := \lfloor X^{0.4} \rfloor$, and
\[
  r_{\mathrm{far}}
  := \max\Bigl\{r,\; \bigl\lceil 3 C_2 \bigl(2 \log_2(2 m') + 2\bigr)^3 \bigr\rceil\Bigr\}
  \le C_{11}(r + 2)
\]
for an absolute constant $C_{11} \ge 1$. At each primary proposal $x \to y$ in
$I_j$, put $C_{\mathrm{near}} := B_1^{H_j}(x)$ and
$C_{\mathrm{far}} := B_{r_{\mathrm{far}} + 2}^{H_j}(x)$---cliques in
$G_{\mathrm{near}} := H_j^2$ and $G_{\mathrm{far}} := H_j^{2 r_{\mathrm{far}} + 4}$
of maximum degrees $D_{\mathrm{near}} \le (1 + P_s D_0)^2$ and
$D_{\mathrm{far}} \le (1 + P_s D_0)^{2 r_{\mathrm{far}} + 4}$, so
$\log D_{\mathrm{near}} = O(J)$ and $\log D_{\mathrm{far}} = O(J r) = X^{o(1)}$
(as $m' = P^{o(1)}$).

To verify the radius-$R$ guard of Lemma~\ref{lem:adv-local-posterior}, every
$G_{\mathrm{far}}$-ball up to radius $R + 1$ around $C_{\mathrm{far}}$ stays
within $H_j$-distance $(2 r_{\mathrm{far}} + 4)(R + 1) + r_{\mathrm{far}} + 2 = O((r + 2) R)$
of $x$, expanding to physical walks of length $O(L_{\mathrm{tree}}(r + 2) R)$
in intervals $< j$. Any first missing edge along such a walk has near endpoint
$u$ with
$|r_u - r_x| \le O(H_{\mathrm{link}} L_{\mathrm{tree}} (r + 2) X^{0.4}) = o(H_{\mathrm{int}})$
by~\eqref{eq:tmt-guard-margin}, forcing $r_u > s_{j-1}^+$ (since
$r_x \ge s_j \ge s_{j-1}^+ + H_{\mathrm{int}}$) for large $X$, contradiction.
Hence all required balls---and likewise all earlier-interval selected links
incident to $B_{r_{\mathrm{far}} + 1}^{H_j}(x)$---are finalized before
$x \to y$. Also every $x$-side witness $v$ lies in $C_{\mathrm{near}}$ since
$x$'s old color-$c$ tree was built in intervals $< j$. Under any law on a
finite observation tree with queries active only at primary proposals in $I_j$
(empty elsewhere and at auxiliary nodes), Lemma~\ref{lem:adv-two-scale}(2) with $k = 3$ (using
$X_{\log}/R^3 = O(X^{-0.2}) = o(1)$ and
$(\log^2 D_{\mathrm{far}})/R^{\eta_{\mathrm{ts}}/2} = X^{o(1) - 0.2 \eta_{\mathrm{ts}}} = o(1)$,
with $\eta_{\mathrm{ts}} > 0$ from Lemma~\ref{lem:adv-two-scale}) gives
\begin{equation}\label{eq:tmt-mod-local}
  \sum_{t \text{ in } I_j} \Exp[I(C_{\mathrm{near}})] = O(J),
  \qquad
  \sum_{t \text{ in } I_j} \Exp[I(C_{\mathrm{far}})] = O(J r).
\end{equation}

Each of the five filters deletes at most
$\lfloor \delta_{\mathrm{fil}} |\mathcal{M}_t| \rfloor$ colors from
$\mathcal{M}_t$ (leaving at least $(1 - 5 \delta_{\mathrm{fil}}) |\mathcal{M}_t| > 0$).
If a filter fails against some legal external/auxiliary choices, finite-game
backward induction gives a finite losing tree $\mathcal{T}$ where every
external/auxiliary node has one deterministic continuation and every primary
proposal $u$ of this stream has a set $\mathcal{C}(u) \subseteq \mathcal{M}_u$
of losing children of size
$|\mathcal{C}(u)| > \delta_{\mathrm{fil}} |\mathcal{M}_u|$, so
$|\mathcal{C}(u)| \ge c_1 p_{\min} \ge c_1 P^{1 - \gamma_0}$ with
$c_1 := \delta_{\mathrm{fil}} c_{\mathrm{men}}$. Since $\gamma_0 \le 1/2$ and
$\epsilon \le 1/10$, we have $1 - \gamma_0 - 4\epsilon \ge 0.1$, hence
$c_1 p_{\min} P^{-4\epsilon} \ge c_1 P^{0.1}$ and
$1 / (c_1 p_{\min}) < P^{-3\epsilon}$ for large $X$. On each leaf $\omega$,
fix a violating pair $(S(\omega), G(\omega))$ deterministically.

\emph{Filters~1--3 (personal-end types; part~\textup{(2a)}).}
On a losing tree for $|E(G)| > C_3 (a + 1) s$, take $w_v \equiv 1$ and apply
Lemma~\ref{lem:adv-reweight} with $X_u := \ind_{\{z_u \in S\}}$ ($z_u \in \{x_u, y_u\}$
the prescribed personal side) to get a law $\Prb$. At every
positive-probability proposal creating a link of $G$, $q_{z_u}$ is uniform on
$\mathcal{C}(u)$, so $q_{z_u}(c_t) \le 1/(c_1 p_{\min}) < P^{-3\epsilon}$,
violating~\eqref{eq:tmt-sharp-lb}. Thus no link survives part~(1); setting
$\eta := 1/2$ gives $\Exp[b] \le \frac{1}{2}\Exp[b] + O_\epsilon(a + 1)\Exp[s]$,
contradicting $b > C_3(a + 1) s$ for large $C_3$.

\emph{Filters~4--5 (both-remote type; part~\textup{(2b)}).}
Given a both-remote selected family $G$ on $S$ ($b = |E(G)|$) and a constant
$K_* \ge 1$ fixed below, decompose $G$ via Lemma~\ref{lem:tight-stable-blocks}
in order $j = m', \dots, 1$ at $(K_*, C_2)$ ($C_2 = 256$), giving
forward-coarsening partitions
$\mathcal{P}_0^{\mathrm{int}}, \dots, \mathcal{P}_{m'}^{\mathrm{int}}$ and
subgraphs $G^{(j)}$ of links from intervals $1, \dots, j$. By
Lemma~\ref{lem:tight-stable-blocks}(3) ($C_2 = 8 / (1/32)$), at most
$\frac{1}{32} b + O(K_* s)$ links are separated. For $v \in S$, set
\[
  j(v) := \min\bigl\{j' \in \{1, \dots, m'\} :
    d(\text{block of } v \text{ in } \mathcal{P}_{j'}^{\mathrm{int}}) \ge (m')^2\bigr\}
\]
(with $\min \emptyset := \infty$).
Every non-separated link $vw$ in $I_j$ ($v$ on $x$'s side) lying outside all
maximal blocks of volume $< (m')^2$ lies in a block
$A^+ \in \mathcal{P}_j^{\mathrm{int}}$ with $d(A^+) \ge (m')^2$, so
$j(v) \le j$: either \emph{Case~1} ($j(v) = j$) or \emph{Case~2} ($j(v) < j$,
requiring $j \ge 2$ and giving $v$'s block $A \in \mathcal{P}_{j-1}^{\mathrm{int}}$
with $d(A) \ge (m')^2$; vacuous if $m' = 1$). Filters~4 and~5 enforce the bound $\frac{1}{8} b + C_4'(K_* + a) s$ on the counts of Case~1 and Case~2
links, respectively.

For Filter~4, take $w_v \equiv 1$ and apply Lemma~\ref{lem:adv-reweight} with
$X_u := \#\{v \in S \cap C_{\mathrm{near}}(u) : j(v) = j\}$ at proposals in
$I_j$, yielding $\Prb$. Let $q_{v, j}$ be the conditional law of $c_t$ given
$\mathcal{F}_{t-1}$, $v \in S$, and $j(v) = j$. Since $j(v)$ takes at most
$m' + 1$ values, the nonnegative potential
$\sum_{j'} p_{v, j'} \log(p_v / p_{v, j'})$ starts at most
$p_v(0) \log(m' + 1)$ and drops in expectation by
$\sum_{j'} p_{v, j'} \mathrm{KL}(q_{v, j'} \| q_v)$ per step, giving
$\Exp[\sum_{t, v \in S} \phi(q_{v, j(v)}(c_t) / q_v(c_t))] \le \log(m' + 1)\,\Exp[s]$.
Any surviving Case~1 hit (from part~(1) at scale $K_*$) with
$q_{v, j}(c_t) < P^{-4\epsilon}$ has $u := q_{v, j}(c_t)/q_v(c_t) < P^{-\epsilon}$,
so $\phi(u) \ge P^\epsilon - \epsilon \log P - 1 \gg \log(m' + 1)$, contributing
$o(\Exp[s])$ in expectation. For each $j$ with
$M_j := \Exp_{\Prb}[\#\{v \in S : j(v) = j\}] > 0$, apply the near bound
of~\eqref{eq:tmt-mod-local} to
$\widetilde{\Prb}_j(\omega, v) := \Prb(\omega)\,\ind_{\{v \in S(\omega),\, j(v) = j\}} / M_j$
(where $\widetilde{q}_{C_{\mathrm{near}}(u)}$ is uniform on $\mathcal{C}(u)$ by
Lemma~\ref{lem:adv-reweight}) and multiply by $M_j$:
\[
  \Exp_{\Prb}\!\left[\sum_{t \text{ in } I_j}
    \sum_{\substack{v \in S \cap C_{\mathrm{near}}(t) \\ j(v) = j}}
    \phi\!\left(\frac{q_{v, j}(c_t)}{\widetilde{q}_{C_{\mathrm{near}}(t)}(c_t)}\right)\right]
  \le O(J)\, M_j.
\]
Each remaining Case~1 hit has $v \in C_{\mathrm{near}}(t)$ and
$q_{v, j}(c_t) / \widetilde{q}_{C_{\mathrm{near}}(t)}(c_t) \ge c_1 p_{\min} P^{-4\epsilon} \ge c_1 P^{0.1}$,
contributing $\phi(\cdot) \ge 0.05 \log P = \Omega(J)$ for large $X$. Summing
over $j$ ($\sum_j M_j \le \Exp[s]$) bounds these hits by $O(\Exp[s])$.

For Filter~5 ($m' \ge 2$), take $w_v := d_v = 1 + \degop_G(v)/K_*$ and apply
Lemma~\ref{lem:adv-reweight} with
$X_u := \sum_{z \in S \cap C_{\mathrm{far}}(u)} d_z$, giving $\Prb$ with
$M_{\mathrm{tot}} := \Exp_{\Prb}[d(S)] \ge 1$. Applying the far bound
of~\eqref{eq:tmt-mod-local} to
$\widetilde{\Prb}(\omega, z) := \Prb(\omega)\,\ind_{\{z \in S(\omega)\}} d_z(\omega) / M_{\mathrm{tot}}$
(where $\widetilde{q}_{C_{\mathrm{far}}(u)}$ is uniform on $\mathcal{C}(u)$
whenever positive), summing over $j = 1, \dots, m'$, and multiplying by
$M_{\mathrm{tot}}$ yields
\begin{equation}\label{eq:tmt-mod-far-sum}
  \Exp_{\Prb}\!\left[\sum_{\text{proposals } t}
    \sum_{z \in S \cap C_{\mathrm{far}}(t)}
    d_z\,\phi\!\left(\frac{q_z(c_t)}{\widetilde{q}_{C_{\mathrm{far}}(t)}(c_t)}\right)\right]
  \le O(m' J r)\,\Exp_{\Prb}[d(S)].
\end{equation}
On a surviving Case~2 hit $vw$ at draw $t$ in $I_j$ ($j \ge 2$), let
$A \in \mathcal{P}_{j-1}^{\mathrm{int}}$ be $v$'s block ($d(A) \ge (m')^2$).
Build $\{v\} = L_0 \subseteq L_1 \subseteq \dots \subseteq L_{i_{\mathrm{stop}}} \subseteq A$,
stopping at the first $i_{\mathrm{stop}}$ with
$d(L_{i_{\mathrm{stop}}}) \ge (m')^2 / 2$, keeping
$L_i \subseteq B_{i+1}^{H_j}(x)$ and
$|f_t(z) - f_t(v)| \le \sum_{l=0}^{i-1} \tau_l$ on $L_i$
($f_t(z) := \log q_z(c_t)$). While $d(L_i) < (m')^2 / 2$, set
$k := \lfloor \log_2 d(L_i) \rfloor \ge 0$, so $2^k \le d(L_i) < \min\{2^{k+1}, d(A)/2\}$
and $\lceil \log_2(2 d(L_i)) \rceil \le k + 2$. By
Lemma~\ref{lem:tight-stable-blocks}(1) (second term
of~\eqref{eq:twp-stable-cut}), at least $K_* d(L_i) / (C_2 (k + 2)^2)$ links of
$G^{(j-1)}$ leave $L_i$ in $A$; assuming inductively $i \le r_{\mathrm{far}}$,
we have $L_i \subseteq B_{r_{\mathrm{far}} + 1}^{H_j}(x)$, so all already lie
in $G_{t-1}$. Put
\[
  \alpha_k := \frac{12 C_2 (k + 2)^2}{2^k}\,\eta_E \log P,
  \qquad
  \tau_i := \alpha_k + \sqrt{\alpha_k}.
\]
Since $\min\{\tau_i, \tau_i^2\} \ge \alpha_k$, fewer than half of these leaving
links obey $|f_t(u) - f_t(z)| > \tau_i$ (else~\eqref{eq:tmt-energy-lb} gives
$D_{\mathrm{old}}(t) > \frac{1}{12} \frac{K_* 2^k}{C_2 (k + 2)^2} \alpha_k = \eta_E K_* \log P$,
contradicting~\eqref{eq:tmt-sharp-lb}). Letting
$\Delta L_i \subseteq A \setminus L_i$ collect the opposite endpoints of the at
least $K_* d(L_i) / (2 C_2 (k + 2)^2)$ remaining links and setting
$L_{i+1} := L_i \cup \Delta L_i$,
\[
  K_* d(\Delta L_i)
  \ge \sum_{z \in \Delta L_i} \degop_G(z)
  \ge \frac{K_* d(L_i)}{2 C_2 (k + 2)^2},
  \qquad\text{so}\qquad
  d(L_{i+1}) \ge \biggl(1 + \frac{1}{2 C_2 (k + 2)^2}\biggr) d(L_i).
\]
Since $1 + \xi \ge \mathrm{e}^{\xi / 2}$ on $[0, 1]$, at most
$\lceil 4 (\log 2) C_2 (k + 2)^2 \rceil \le 3 C_2 (k + 2)^2$ steps lie in shell
$k$ ($4 \log 2 < 2.78$, $0.22 C_2 (k + 2)^2 > 1$). As
$0 \le k \le 2 \log_2(2 m')$, we get
$i_{\mathrm{stop}} \le 3 C_2 (2 \log_2(2 m') + 2)^3 \le r_{\mathrm{far}}$,
closing the induction with $L_{i_{\mathrm{stop}}} \subseteq C_{\mathrm{far}}(t)$
and $d(L_{i_{\mathrm{stop}}}) \ge (m')^2 / 2$. Furthermore,
\[
  \sum_{i=0}^{i_{\mathrm{stop}} - 1} \tau_i
  \le \sum_{k=0}^\infty 3 C_2 (k + 2)^2 \bigl(\alpha_k + \sqrt{\alpha_k}\bigr)
  \le C_{10}\bigl(C_2^2 \eta_E \log P + C_2^{3/2} \sqrt{\eta_E \log P}\bigr)
\]
for an absolute constant $C_{10} > 0$. Taking
$\eta_E := \min\{\epsilon / 312,\, \epsilon / (2 C_{10} C_2^2)\}$ gives
$\sum_{i=0}^{i_{\mathrm{stop}} - 1} \tau_i \le \epsilon \log P$ for large $X$,
so every $z \in L_{i_{\mathrm{stop}}}$ obeys $q_z(c_t) \ge P^{-4\epsilon}$ and
$\phi(q_z(c_t) / \widetilde{q}_{C_{\mathrm{far}}(t)}(c_t)) \ge \phi(c_1 P^{0.1}) \ge 0.05 \log P = \Omega(J)$.
Each surviving Case~2 hit thus contributes at least
$0.05 (\log P)\, d(L_{i_{\mathrm{stop}}}) \ge 0.025 (\log P) (m')^2$
to~\eqref{eq:tmt-mod-far-sum}. Dividing by $0.025 (\log P) (m')^2$ and using
$r / m' \le 1$ ($m' \ge 2$) bounds expected surviving Case~2 hits by
$C_6\,\Exp[s + 2b / K_*]$ with $C_6$ independent of $K_*$.

Fix $\eta_{\mathrm{cut}} := 1/32$, choose $K_* \ge 1$ so
$\frac{1}{32} + \frac{C_8}{\eta_E K_*} + \frac{2 C_6}{K_*} < \frac{1}{16}$, and
then choose $C_4'$ sufficiently large. Adding~\eqref{eq:tmt-sharp-exc} to the
surviving Case~1 and Case~2 bounds contradicts the respective losing-tree
inequalities $\Exp[\text{Case~1}] > \frac{1}{8}\Exp[b] + C_4'(K_* + a)\Exp[s]$
and $\Exp[\text{Case~2}] > \frac{1}{8}\Exp[b] + C_4'(K_* + a)\Exp[s]$ for large
$X$. Summing Case~1, Case~2, and separated links gives
$(\frac{1}{8} + \frac{1}{8} + \frac{1}{32}) b + O(K_* + a) s \le \frac{1}{2} b + C_4(a + 1) s$,
proving~\textup{(2b)}.

\emph{Part~\textup{(2c)}.}
If $S = \emptyset$, both sides of~\eqref{eq:tmt-all-set} are $0$. Otherwise
apply Lemma~\ref{lem:tight-path-concat} to $S$: the three personal-end families
each have size at most $C_3(a + 1)|S|$ by~\textup{(2a)}. For each
$G \in \{G_{\mathrm{rem, L}}, G_{\mathrm{rem, R}}\}$ ($b = |E(G)|$), the
inclusion-maximal blocks $\mathcal{B}_{\max}$ of volume $d(B) < (m')^2$ across
$\mathcal{P}_0^{\mathrm{int}}, \dots, \mathcal{P}_{m'}^{\mathrm{int}}$ are
pairwise disjoint subsets of $S$ (by forward coarsening), each with
$|B| \le d(B) < (m')^2$. By Lemma~\ref{lem:tight-path-concat}(3), each $G[B]$
is a single-future-arm both-remote selected family on $B$, so
$|E(G[B])| \le \Phi_{\mathrm{small}} |B|$. Summing over $\mathcal{B}_{\max}$
and adding~\textup{(2b)} gives
$b \le \frac{1}{2} b + C_4(a + 1)|S| + \Phi_{\mathrm{small}} |S|$, hence
$b \le 2(\Phi_{\mathrm{small}} + C_4(a + 1))|S|$. Summing all five families
gives~\eqref{eq:tmt-all-set}.
\end{proof}

\subsection{Chronological tag realization and rootless/anchored KL bounds}\label{subsec:tmt-chrono-kl}

To track retrospective blocks $A \in \mathcal{P}_{j-1}^{\mathrm{int}}$ in
actual time, we adapt the chronological spanning-forest realization of
Lemma~\ref{lem:tight-root-forest} to the active intervals $I_1, \dots, I_{m'}$,
adding persistent tags, increasing-cutoff cleanup order, and an anchored KL
bound for individual members $v \in A$.

Fix a deterministic total order on $V$. Consider a stage stream over active
intervals $I_1, \dots, I_{m'}$ (with inactive strip width at least
$H_{\mathrm{int}}$) on a finite observation tree $\mathcal{T}$ allowing
arbitrary interleaved auxiliary observations. Adopt the settled-state convention
of Lemma~\ref{lem:tight-root-forest}: during any unfinished rank cleanup,
analytical checkpoints stay frozen at the preceding settled state; upon
completion (before the next observation), if a cleanup jump crosses several
newly due artificial cutoffs, process all of them at that same settled state in
\emph{strictly increasing cutoff order} (breaking ties at the exact same cutoff
in a fixed observed deterministic order), with no intervening observations or
fictitious proposals.

Assume every earlier assigned physical copy carries the permanent undirected
rank link $|r_u - r_v| \le H_{\mathrm{link}}$ enforced before every proposal,
every primary tree has size at most $D_0$ and physical path diameter at most
$L_{\mathrm{tree}}$, every $I_j$-edge occurs only while its endpoints have rank
at most $s_j^+$, and each $v \in V$ belongs to at most $L_{\mathrm{cand}}$
candidate-link occurrences across the stage (e.g.\
$L_{\mathrm{cand}} \le P_s D_0^2$), with
$\log(2 + m' L_{\mathrm{cand}}) \le C_{\mathrm{cand}} J$. Suppose each leaf of
$\mathcal{T}$ picks a nonempty $S \subseteq V$ of size $1 \le s \le M_S$
(canonically $M_S = (m')^2$) and a selected family $G$ on $S$ (per-color degree
at most $2$; at most $Q$ active remote colors per member per interval, so
$\degop_G(v) \le 2 m' Q$). Apply Lemma~\ref{lem:tight-stable-blocks} to $G$ in
order $j = m', \dots, 1$ (for any fixed $K, C_2 \ge 1$), producing
forward-coarsening stable partitions
$\mathcal{P}_0^{\mathrm{int}}, \dots, \mathcal{P}_{m'}^{\mathrm{int}}$ and
subgraphs $G^{(j)}$ of links from intervals $1, \dots, j$. Every block
$A \in \mathcal{P}_{j-1}^{\mathrm{int}}$ has volume
$d(A) \le M_S(1 + 2 m' Q)$ and hence $G^{(j-1)}$-diameter at most
\begin{equation}\label{eq:tmt-dblk}
  D_{\mathrm{blk}}
  := \min\Bigl\{M_S - 1,\;
     \bigl\lceil 2 C_2 \bigl(1 + \log_2(2 M_S(1 + 2 m' Q))\bigr)^3 \bigr\rceil\Bigr\}
\end{equation}
(so $D_{\mathrm{blk}} = O(Y^3)$ when $M_S, m', Q = J^{O(1)}$). Define
\begin{equation}\label{eq:tmt-delta-blk}
  \Delta_{\mathrm{blk}} := H_{\mathrm{link}}\, L_{\mathrm{tree}}\, (M_S + 4),
\end{equation}
and assume $\Delta_{\mathrm{blk}} \le H_{\mathrm{int}} / 16$.

\paragraph{Spanning forest, cutoffs, and persistent tags.}
On each leaf, build a forest spanning every block of
$\mathcal{P}_0^{\mathrm{int}}, \dots, \mathcal{P}_{m'}^{\mathrm{int}}$: for
each $j = 1, \dots, m'$ and new block $A^+ \in \mathcal{P}_j^{\mathrm{int}}$,
pick a spanning tree of edges of $G^{(j)}[A^+]$ connecting the contracted
blocks of $\mathcal{P}_{j-1}^{\mathrm{int}}$ inside $A^+$ (connected by
Lemma~\ref{lem:tight-stable-blocks}(2)), giving those edges \emph{union index}
$j$. For every candidate link $e = \{u, v\}$ created in an interval $\le j$ and
every $j \in \{1, \dots, m'\}$, schedule a tagged copy $(e, j)$ at the
\emph{union cutoff} $s_j^+ + H_{\mathrm{int}}/4$---the first settled state
after $e$'s merger with $\min\{r_u, r_v\} \ge s_j^+ + H_{\mathrm{int}}/4$---and
activate each chosen forest edge at its tagged copy's checkpoint (omitting any
never reached).

For $j \in \{2, \dots, m'\}$, set (adjusting the constant fractions slightly
when extra auxiliary cuts need separation):
\begin{itemize}
  \item the \emph{roster cut} at rank $s_j - H_{\mathrm{int}}/2$ (for each
    actor $x \in V$);
  \item the \emph{tag checkpoint} at rank $s_j - H_{\mathrm{int}}/4$ (for each
    block representative $z = \min A \in V$);
  \item the \emph{window close} at rank $s_j^+ + H_{\mathrm{int}}/8$ (for
    non-persisting blocks $A \in \mathcal{P}_{j-1}^{\mathrm{int}} \setminus \mathcal{P}_j^{\mathrm{int}}$).
\end{itemize}
For $j = 1$, take empty old rosters, singleton blocks $\{v\}$, and initial
registrations at the stage root (before any $I_1$-proposal), closing at
$s_1^+ + H_{\mathrm{int}}/8$ if non-persisting (else at $s_2 - H_{\mathrm{int}}/4$).

When a chronological component $A$ ($z = \min A$) reaches its interval-$j$ tag
checkpoint, refine its tagged component event by a leaf-measurable per-interval
tag $\tau_{A, j}$ (whose alphabet is determined by the observed history at the
checkpoint, e.g.\ encoding a persistence bit $\ind_{\{A \in \mathcal{P}_j^{\mathrm{int}}\}}$
and interval-$j$ decorations) of conditional entropy at most
$B_{\mathrm{tag}}(A, j)$ nats, where $B_{\mathrm{tag}}(A, j) \ge 0$ depends
only on $(j, A)$ and possibly whether
$A \in \mathcal{P}_{j-1}^{\mathrm{int}} \setminus \mathcal{P}_{j-2}^{\mathrm{int}}$
($\mathcal{P}_{-1}^{\mathrm{int}} := \emptyset$). If
$A \in \mathcal{P}_j^{\mathrm{int}}$, retain its existing tags until its
interval-$(j + 1)$ tag checkpoint (without repurchasing them); otherwise erase
them at its window close $s_j^+ + H_{\mathrm{int}}/8$ (or upon uniting at
$s_j^+ + H_{\mathrm{int}}/4$). Skipped cutoffs during a single cleanup are
processed in increasing cutoff order at the same settled state (inactive
traversed intervals need no fresh initialization); an unfinished window at the
end of play simply truncates.

For $j \in \{1, \dots, m'\}$, the \emph{interval-$j$ active window} of a tagged
component $\ell = (j, A, \mathrm{tag})$ consists of all observations after
processing its interval-$j$ tag checkpoint and strictly before processing its
window close $s_j^+ + H_{\mathrm{int}}/8$ (if non-persisting) or its
interval-$(j + 1)$ tag checkpoint $s_{j+1} - H_{\mathrm{int}}/4$ (if persisting;
or the end of play if $j = m'$).

\begin{lemma}[Chronological tag realization and rootless/anchored KL bounds]\label{lem:tight-rootless-kl}
In the setting above, let $\Prb$ be an arbitrary law on $\mathcal{T}$, and let
$H_j$ place a clique on each primary tree built in $I_1, \dots, I_{j-1}$.
\begin{enumerate}
  \item \emph{(Exact realization, window membership, and strict nesting.)}
    On every positive-probability completion with $z \in S$ and
    $A \in \mathcal{P}_{j-1}^{\mathrm{int}}$ ($\min A = z$), at every
    observation in $A$'s interval-$j$ active window (and, for any hypothetical
    tagged component event $\ell$ on $A$ active at that history, on every
    completion satisfying $\ell$):
    \begin{enumerate}
      \item[\textup{(a)}] the chronological forest component of $z$ is
        \emph{exactly} $A$, and every $u \in A$ satisfies
        $|r_u - r_z| \le \Delta_{\mathrm{blk}} \le H_{\mathrm{int}}/16$ (for
        $j \ge 2$, every edge of $G^{(j-1)}[A]$ and all of
        $B_{M_S + 2}^{H_j}(z)$ are already finalized);
      \item[\textup{(b)}] for $j \ge 2$, every actor $x$ holding a remote
        incidence of some $u \in A$ in a primary tree from intervals $< j$
        obeys $|r_x - r_z| \le \Delta_{\mathrm{blk}}$ and is past its
        interval-$j$ roster cut $s_j - H_{\mathrm{int}}/2$; conversely, before
        any interval-$j$ proposal at such an $x$ ($r_x \ge s_j$), $z$'s
        interval-$j$ tag checkpoint is already processed and $A$'s interval-$j$
        active window is open;
      \item[\textup{(c)}] if $A \in \mathcal{P}_j^{\mathrm{int}}$, its
        chronological component stays $A$ from $s_j - H_{\mathrm{int}}/4$ to
        $s_{j+1} - H_{\mathrm{int}}/4$; and
      \item[\textup{(d)}] for any two distinct nested blocks $A \subsetneq A'$
        on a leaf, $A$'s last active window closes at a cutoff strictly smaller
        than $A'$'s first tag checkpoint, so $A'$ is never active before $A$'s
        last window closes (even inside one cleanup jump, by increasing cutoff
        order).
    \end{enumerate}

  \item \emph{(Rootless KL bound.)} Summing over all observations $t$ of
    $\mathcal{T}$ (including auxiliary ones) and all current (active, dormant,
    or partially realized) tagged component events $\ell$ with underlying set
    $A = A(\ell)$ and $p_\ell > 0$,
    \begin{equation}\label{eq:tmt-rootless-kl}
      \Exp\!\left[\sum_{t, \ell} p_\ell\,\mathrm{KL}\bigl(q_\ell \| q_{\beta_A}\bigr)\right]
      \le O(J)\,\Exp[s]
        + \Exp\!\left[\sum_{j=1}^{m'} \sum_{A \in \mathcal{P}_{j-1}^{\mathrm{int}}}
            B_{\mathrm{tag}}(A, j)\right].
    \end{equation}
    In particular, if $B_{\mathrm{tag}}(A, j) \le C_{\mathrm{tag}}(1 + Q|A|)$
    for fixed $C_{\mathrm{tag}}$, this is $O(J + m' Q)\,\Exp[s]$; if a single
    tag of at most $\log(m' + 1)$ nats is assigned once per newly formed block
    ($B_{\mathrm{tag}}(A, j) = 0$ for persisting blocks), it is
    $O(J + \log(m' + 1))\,\Exp[s] = O(J)\,\Exp[s]$.

  \item \emph{(Anchored KL bound and inverse-ratio threshold.)} Let
    $N_{\mathrm{tag}} \ge 1$ bound the number of possible cumulative tag
    histories of any active interval-$j$ block $\ell$, and set
    \begin{equation}\label{eq:tmt-danc}
      D_{\mathrm{anc}}
      := \log\!\Bigl(2 + m'\,(1 + P_s D_0)^{D_{\mathrm{blk}}(M_S + 1)}\, N_{\mathrm{tag}}\Bigr)
      = O\bigl(D_{\mathrm{blk}} M_S \log(2 + P_s D_0) + \log(2 m' N_{\mathrm{tag}})\bigr).
    \end{equation}
    Summing over all observations $t$ and all active interval-$j$ tagged
    component events $\ell \in \mathcal{A}_{t-1}$ with $p_\ell > 0$,
    \begin{equation}\label{eq:tmt-anchored-kl}
      \Exp\!\left[\sum_t \sum_{\ell \in \mathcal{A}_{t-1}} p_\ell
        \sum_{v \in A(\ell)} \mathrm{KL}(q_\ell \| q_v)\right]
      \le (m' D_{\mathrm{anc}} + 1)\,\Exp[s]
    \end{equation}
    (i.e.\ $J^{O(1)}\,\Exp[s]$ when $M_S, m', \log N_{\mathrm{tag}} = J^{O(1)}$
    and $\log(P_s D_0) = O(J)$; $P^{o(1)}\,\Exp[s]$ when
    $M_S, m', \log N_{\mathrm{tag}} = P^{o(1)}$). Consequently, for any fixed
    $\epsilon > 0$ and large $X$, the expected number of links $vw \in E(G)$
    (at draw $t$, outcome $c_t$) for which a specified endpoint $v$ lies in its
    active interval-$j$ tagged block $\ell$ with $q_v(c_t) \ge P^{-3\epsilon}$
    yet $q_\ell(c_t) < P^{-4\epsilon}$ is
    $O\bigl(m' D_{\mathrm{anc}} P^{-\epsilon}\bigr)\,\Exp[s]$, which is
    $o(\Exp[s])$ whenever $m' D_{\mathrm{anc}} = o(P^\epsilon)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).}
Apply Lemma~\ref{lem:tight-cutoff-real} with intervals $I_j = [s_j, s_j^+)$,
partitions $\mathcal{P}_0^{\mathrm{int}}, \dots, \mathcal{P}_{m'}^{\mathrm{int}}$,
supergraphs $H_j$ ($G^{(j-1)} \subseteq H_j$; each edge of $H_j$ expands into
at most $L_{\mathrm{tree}}$ physical edges of permanent lag at most
$H_{\mathrm{link}}$ added while both endpoints have rank at most
$s_{j-1}^+ \le s_j - H_{\mathrm{int}}$), step-lag
$\Delta_e := H_{\mathrm{link}} L_{\mathrm{tree}}$, and hop radius
$R := M_S + 4$ (so $D_{\mathrm{blk}} < R$ and
$R \Delta_e = \Delta_{\mathrm{blk}} \le H_{\mathrm{int}} / 16$). Setting
$z := \min A$:
\begin{itemize}
  \item Items~\textup{(a)} and~\textup{(c)} follow from
    Lemma~\ref{lem:tight-cutoff-real}(2) (since
    $B_{M_S + 2}^{H_j}(z) \subseteq B_R^{H_j}(z)$ and any cleanup jump crossing
    both $s_j - H_{\mathrm{int}}/4$ and $s_j^+ + H_{\mathrm{int}}/8$ closes the
    window strictly before any union cutoff $s_{j'}^+ + H_{\mathrm{int}}/4$
    with $j' \ge j$; the same applies to every positive-probability completion
    of a hypothetical active $\ell$ on $A$).
  \item For~\textup{(b)}, any actor $x$ holding a remote incidence of some
    $u \in A$ from intervals $< j$ satisfies
    $\operatorname{dist}_{H_j}(u, x) \le 1$, so
    $x \in B_{M_S}^{H_j}(z) \subseteq B_R^{H_j}(z)$; apply
    Lemma~\ref{lem:tight-cutoff-real}(2)--(3).
  \item Item~\textup{(d)} is Lemma~\ref{lem:tight-cutoff-real}(4) for
    $z = \min A$ and $z' = \min A'$.
\end{itemize}

\paragraph{Part~(2).}
Apply Lemma~\ref{lem:tight-rootless-pot} to the chronological tagged-component
process starting from untagged singletons $\{v \in S\}$: tag erasures at window
closes (or mergers) are coarsenings~\textup{(i)}; assigning $\tau_{A, j}$ at an
interval-$j$ tag checkpoint is a predictable tag split~\textup{(ii)} with
entropy bound $B_{\mathrm{tag}}(A, j)$ (relevant rosters are finalized by
part~\textup{(1b)}, and membership in
$\mathcal{P}_{j-1}^{\mathrm{int}} \setminus \mathcal{P}_{j-2}^{\mathrm{int}}$
is recorded in $\ell$); and activating a chosen forest edge at $(e, j)$ is a
predictable merger~\textup{(iii)} (optionally followed by coarsening). By
Lemma~\ref{lem:tight-cutoff-real}(1), $E_{\mathrm{merg}} \le s$ and
$M_{\mathrm{cand}} \le m' L_{\mathrm{cand}}$, so taking
$\alpha := \log(2 + m' L_{\mathrm{cand}}) = O(J)$ in~\eqref{eq:twp-rlp}
gives~\eqref{eq:tmt-rootless-kl}. The two specializations follow from
disjointness of $\mathcal{P}_{j-1}^{\mathrm{int}}$
($\sum_A (1 + Q|A|) \le (1 + Q) s$), the fact that a forward-coarsening family
starting from $s$ singletons has at most $2s - 1 < 2s$ distinct blocks, and
$\log(m' + 1) = O(J)$.

\paragraph{Part~(3).}
Whenever $z \in V$ reaches its interval-$j$ tag checkpoint (at the stage root
for $j = 1$), enumerate deterministically all subsets
$A \subseteq B_{D_{\mathrm{blk}}}^{H_j}(z)$ with $1 \le |A| \le M_S$ and
$\min A = z$ (fixed by the checkpoint history $\mathcal{F}_{\mathrm{act}}$ via
part~\textup{(1a)}, as $D_{\mathrm{blk}} \le M_S$) together with all at most
$N_{\mathrm{tag}}$ valid cumulative tag histories on $A$, forming hypothetical
events $E_\ell$ for $\ell = (j, A, \mathrm{tag})$---at most
$(1 + P_s D_0)^{D_{\mathrm{blk}} M_S} N_{\mathrm{tag}}$ pairs at this
$(z, j)$-checkpoint.

For each enumerated $\ell$ with $p_\ell(\mathrm{act}) > 0$ and $v \in A$, we
have $E_\ell \subseteq \{v \in S\}$ and $p_\ell \le p_v$ throughout $\ell$'s
interval-$j$ active window $\mathrm{win}(\ell)$. Since
$p_\ell' / p_v' = (p_\ell / p_v)(q_\ell(c)/q_v(c))$ by Bayes' rule, telescoping
$\log(p_\ell / p_v)$ over $t \in \mathrm{win}(\ell)$ (using
$\log(p_\ell / p_v) \le 0$ at exit/truncation), multiplying by
$p_\ell(\mathrm{act})$, and invoking~\eqref{eq:adv-tlog} gives
\[
  \Exp\!\left[\sum_{t \in \mathrm{win}(\ell)} p_\ell\,\mathrm{KL}(q_\ell \| q_v)
    \;\middle|\; \mathcal{F}_{\mathrm{act}}\right]
  \le p_\ell(\mathrm{act}) \log\frac{p_v(\mathrm{act})}{p_\ell(\mathrm{act})}
  \le D_{\mathrm{anc}}\, p_\ell(\mathrm{act}) + \mathrm{e}^{-D_{\mathrm{anc}}}\, p_v(\mathrm{act}).
\]
By symmetry of $H_j$, $v \in A$ implies $z \in B_{D_{\mathrm{blk}}}^{H_j}(v)$,
so along any path $v$ lies within $H_j$-distance $D_{\mathrm{blk}}$ of at most
$(1 + P_s D_0)^{D_{\mathrm{blk}}}$ vertices $z$, each hitting at most one
checkpoint per $j \in \{1, \dots, m'\}$. Hence $v$ belongs to at most
$m'(1 + P_s D_0)^{D_{\mathrm{blk}}(M_S + 1)} N_{\mathrm{tag}} < \mathrm{e}^{D_{\mathrm{anc}}}$
enumerated pairs $(\ell, v)$ per path. Summing over all $(z, j)$, $\ell$, and
$v \in A(\ell)$ and taking expectations (using $\mathcal{F}_{\mathrm{act}}$-measurability
to replace $p_\ell(\mathrm{act}), p_v(\mathrm{act})$ by $\ind_{E_\ell}, \ind_{\{v \in S\}}$):
each $v \in S$ sits in at most one realized tagged block per interval $j$,
giving~\eqref{eq:tmt-anchored-kl}.

Finally, $\Exp[\phi(q_\ell(c_t)/q_v(c_t)) \mid E_\ell, \mathcal{F}_{t-1}] \le \mathrm{KL}(q_\ell \| q_v)$.
Whenever $q_v(c_t) \ge P^{-3\epsilon}$ and $q_\ell(c_t) < P^{-4\epsilon}$, we
have $q_\ell(c_t)/q_v(c_t) < P^{-\epsilon}$ and
$\phi(q_\ell(c_t)/q_v(c_t)) \ge P^\epsilon - \epsilon \log P - 1 \ge \frac{1}{2} P^\epsilon$
for large $X$; dividing~\eqref{eq:tmt-anchored-kl} by $\frac{1}{2} P^\epsilon$
bounds the expected count by $2(m' D_{\mathrm{anc}} + 1) P^{-\epsilon}\,\Exp[s]$.
\end{proof}

\subsection{Moving actor-list potentials and the marked-block filter}\label{subsec:tmt-moving-pot}

Continue in the setting of Section~\ref{subsec:tmt-chrono-kl}. For each actor
$x \in V$ and $j \in \{1, \dots, m'\}$, let $Z_{x, j} \ge 0$ be the
leaf-measurable \emph{roster count} of active remote incidences $(v, c)$ of
members $v \in S$ held by $x$ at its interval-$j$ roster cut
$s_j - H_{\mathrm{int}}/2$ (one unit per $(v, c)$, including idle roles;
$Z_{x, j} := 0$ if $x$ never reaches the cut, $j = 1$, or $j > m'$). Since each
$v \in S$ has at most $Q$ active remote colors per interval, each held by one
actor, every leaf satisfies
\begin{equation}\label{eq:tmt-roster-sum}
  \sum_{x \in V} Z_{x, j} \le Q s \qquad (1 \le j \le m').
\end{equation}
Write $m_{x, j} := \Exp[Z_{x, j} \mid \mathcal{F}_{t-1}]$. Once $x$ passes its
interval-$j$ roster cut, $Z_{x, j}$ is a fixed linear combination of indicators
$\ind_{\{v \in S\}}$, so $m_{x, j}$ is a fixed sum of posteriors $p_v$; by
contrast, $Z_{x, j+1}$ is always a \emph{terminal} random weight (need not be
known in interval $j$) whose mean $m_{x, j+1}$ updates after every observation.

To each active hypothetical label $\ell$ (nonempty underlying block
$A = A(\ell) \subseteq S$, $|A| \le M_S$), assign a predictable (determined by
$\ell$ and the current history) terminal \emph{denominator weight}
$W_\ell \ge B_A = \sum_{i \in A} \ind_{\{i \in S\}}$, put
$M_\ell := \Exp[W_\ell \mid \mathcal{F}_{t-1}] \ge \beta_A$, and set its
\emph{moving potential} to
\begin{equation}\label{eq:tmt-moving-pot}
  \Psi_\ell := p_\ell \log\frac{M_\ell}{\beta_A} \ge 0
\end{equation}
($\Psi_\ell := 0$ if $p_\ell = 0$; $p_\ell > 0$ implies
$M_\ell \ge \beta_A \ge p_\ell > 0$). Canonically, at registration of $\ell$ in
interval $j$ with distinct tracked actors $T_\ell$, base coefficient
$\Lambda \ge 1$, and predictable multiplier $\lambda_\ell \ge 1$, we set
\begin{equation}\label{eq:tmt-canon-M}
  W_\ell^{\mathrm{base}}
  := \Lambda B_A + \sum_{x \in T_\ell} Z_{x, j},
  \qquad
  B_\ell := \Exp[W_\ell^{\mathrm{base}} \mid \mathcal{F}_{t-1}]
         = \Lambda \beta_A + \sum_{x \in T_\ell} m_{x, j},
  \qquad
  M_\ell := \lambda_\ell B_\ell,
\end{equation}
updating $W_\ell$ thereafter only by adding or discarding nonnegative terminal
weights (never freezing numerical conditional expectations across observations).

Let $R_{v, j}^{\mathrm{end}}$ be the set of actors $x \in V$ whose interval-$j$
roster (at $s_j - H_{\mathrm{int}}/2$, if reached) contains a remote incidence
of $v$, and set $Y_{v, j} := \sum_{x \in R_{v, j}^{\mathrm{end}}} Z_{x, j}$
($Y_{v, 1} := 0$). By Lemma~\ref{lem:tight-rootless-kl}(1b), at any interval-$j$
tag checkpoint of a block $A \ni v$, $R_{v, j}^{\mathrm{end}}$ is already
finalized by the observed history; if each actor's roster holds at most
$P_s D_0$ remote incidences, \eqref{eq:tmt-roster-sum} gives on every leaf
\begin{equation}\label{eq:tmt-entry-mass}
  \sum_{j=1}^{m'} \sum_{v \in V} Y_{v, j}
  \le P_s D_0 \sum_{j=1}^{m'} \sum_{x \in V} Z_{x, j}
  \le m' Q P_s D_0\, s.
\end{equation}

\begin{lemma}[Moving-potential updates: decrease, addition, entry, and transition]\label{lem:tight-pot-step}
In the setting above, let $\Prb$ be an arbitrary law on $\mathcal{T}$.
\begin{enumerate}
  \item \emph{(One-step observation decrease.)} Across any observation $t$
    ($c_t \sim q$) during which $\ell$ ($p_\ell > 0$) and $W_\ell \ge B_A$ stay
    fixed,
    \begin{equation}\label{eq:tmt-one-step}
      \Psi_\ell - \Exp[\Psi_\ell' \mid \mathcal{F}_{t-1}]
      = p_\ell\Bigl(\mathrm{KL}\bigl(q_\ell \| q_{M_\ell}\bigr)
                  - \mathrm{KL}\bigl(q_\ell \| q_{\beta_A}\bigr)\Bigr)
      = p_\ell \sum_c \Bigl(d\bigl(q_\ell(c), q_{M_\ell}(c)\bigr)
                          - d\bigl(q_\ell(c), q_{\beta_A}(c)\bigr)\Bigr).
    \end{equation}

  \item \emph{(Divergence inequality and post-answer addition rule.)} For all
    reals $u, b, r \ge 0$ (with $0 \log(1 + r) := 0$),
    \begin{equation}\label{eq:tmt-div-ineq}
      u \log(1 + r) - d(u, b) \le b r,
    \end{equation}
    with exact slack $d(u, b(1 + r)) \ge 0$. Hence, if immediately after
    observation $t$ yields an outcome $c$ in a predictable subset requesting
    additions for $\ell$, we update
    $W_\ell \mapsto W_\ell + \sum_{k \in \mathcal{K}(\ell, c)} U_k$ for finitely
    many nonnegative predictable terminal weights $U_k$ (with pre-observation
    means $u_k := \Exp[U_k \mid \mathcal{F}_{t-1}]$), then outcome $c$
    contributes to the expected increase of $\Psi_\ell$ the quantity
    \[
      q(c)\, p_\ell' \log\!\left(1 + \frac{\sum_{k \in \mathcal{K}(\ell, c)} u_k'}{M_\ell'}\right)
      = p_\ell\, q_\ell(c) \log\!\left(1 + \frac{\sum_{k \in \mathcal{K}(\ell, c)} u_k q_{u_k}(c)}{M_\ell q_{M_\ell}(c)}\right)
    \]
    if $p_\ell q_\ell(c) > 0$ (and $0$ otherwise), and subtracting the credit
    $p_\ell\, d(q_\ell(c), q_{M_\ell}(c))$ from~\eqref{eq:tmt-one-step} leaves
    net cost at most
    \begin{equation}\label{eq:tmt-add-cost}
      p_\ell \sum_{k \in \mathcal{K}(\ell, c)} \frac{u_k\, q_{u_k}(c)}{M_\ell}
    \end{equation}
    (omitting $u_k = 0$ terms). On outcomes $c$ with
    $\mathcal{K}(\ell, c) = \emptyset$, the credit
    $p_\ell\, d(q_\ell(c), q_{M_\ell}(c))$ stays intact.

  \item \emph{(New-block entry estimate.)} Suppose interval-$j$ labels
    $\ell = (j, A, \mathrm{tag})$ ($A \in \mathcal{P}_{j-1}^{\mathrm{int}}$) are
    initialized at their interval-$j$ tag checkpoints with
    $W_\ell^{\mathrm{base}}$ of~\eqref{eq:tmt-canon-M}
    ($T_\ell \subseteq \bigcup_{v \in A} R_{v, j}^{\mathrm{end}}$,
    $\Lambda \ge 1$, before any multiplier $\lambda_\ell \ge 1$). Assume that on
    every leaf, at most $N_{\mathrm{init}} s$ realized labels are initialized in
    total (each $v \in S$ in at most one initialized block per interval) and
    $\sum_{j=1}^{m'} \sum_{v \in V} Y_{v, j} \le M_{\mathrm{ent}} s$ for some
    $M_{\mathrm{ent}} \ge 1$ (e.g.\ $M_{\mathrm{ent}} = m' Q P_s D_0$
    via~\eqref{eq:tmt-entry-mass}). Then
    \begin{equation}\label{eq:tmt-entry-cost}
      \Exp\!\left[\sum_{\ell \text{ initialized}}
        p_\ell \log\frac{B_\ell}{\beta_{A(\ell)}}\right]
      \le \Bigl(N_{\mathrm{init}} \log(\Lambda + M_{\mathrm{ent}}) + 1\Bigr)\Exp[s].
    \end{equation}
    In particular, initializing newly formed blocks of
    $\mathcal{P}_0^{\mathrm{int}}, \dots, \mathcal{P}_{m' - 1}^{\mathrm{int}}$
    (or marked blocks) satisfies $N_{\mathrm{init}} = 2$, giving $O(J)\,\Exp[s]$
    whenever $\Lambda + M_{\mathrm{ent}} = \exp(O(J))$.

  \item \emph{(Persistence refinement, term deletion, and multiplier change.)}
    Splitting a persisting label $\ell$ (on $A$) into disjoint sub-events
    $\{\ell'\}$ on $A$ with the same $W_\ell$ preserves
    $\sum_{\ell'} \Psi_{\ell'} = \Psi_\ell$. Replacing $W_\ell$ by any
    predictable terminal weight $\widetilde{W}_\ell$ with
    $B_A \le \widetilde{W}_\ell \le W_\ell$ (e.g.\ dropping obsolete terms,
    deduplicating actor terms, or removing gate weights), or discarding a
    finished/non-persisting label, cannot increase $\Psi_\ell$. Scaling
    $W_\ell \mapsto \lambda_\ell W_\ell$ by a predictable $\lambda_\ell \ge 1$
    increases $\Psi_\ell$ by $p_\ell \log \lambda_\ell$.

  \item \emph{(Asynchronous stopping comparison for continuing stationary actors.)}
    For each transition $j \to j + 1$ ($1 \le j \le m' - 1$), suppose persisting
    labels $\ell$ reach their (possibly asynchronous) interval-$(j + 1)$ tag
    checkpoints $\tau_\ell$ and add
    $\sum_{x \in T_\ell^{\mathrm{add}}} Z_{x, j+1}$ to $W_\ell$ for a
    predictable set $T_\ell^{\mathrm{add}}$ of distinct continuing actors $x$.
    Assume that at $\tau_\ell$ the old weight satisfies $W_\ell \ge Z_{x, j}$
    for every $x \in T_\ell^{\mathrm{add}}$, and that on every leaf each
    $x \in V$ belongs to $T_\ell^{\mathrm{add}}$ for at most $Z_{x, j}$ realized
    labels $\ell$ at their interval-$(j + 1)$ checkpoints (so
    $m_{x, j}(\tau_\ell) \ge p_\ell(\tau_\ell) > 0$ when $p_\ell(\tau_\ell) > 0$
    and $x \in T_\ell^{\mathrm{add}}$). Then the total expected potential
    increase across all $j = 1, \dots, m' - 1$ and all $\ell$ is at most
    \begin{equation}\label{eq:tmt-async-trans}
      \sum_{j=1}^{m' - 1} \sum_{x \in V}
        \Bigl(\Exp[Z_{x, j}] + \Exp[Z_{x, j+1}]\Bigr)
      \le 2 m' Q\,\Exp[s]
    \end{equation}
    (multiplying by $C_{\mathrm{rep}}$ if up to $C_{\mathrm{rep}} Z_{x, j}$
    realized labels may include $x$).
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).}
For any outcome $c$ with $q_\ell(c) > 0$, Bayes' rule gives
$p_\ell' = p_\ell q_\ell(c)/q(c)$, $M_\ell' = M_\ell q_{M_\ell}(c)/q(c)$, and
$\beta_A' = \beta_A q_{\beta_A}(c)/q(c)$, while $W_\ell \ge B_A \ge \ind_\ell$
ensures $M_\ell q_{M_\ell}(c) \ge \beta_A q_{\beta_A}(c) \ge p_\ell q_\ell(c) > 0$.
Thus
\[
  q(c)\, p_\ell' \log\frac{M_\ell'}{\beta_A'}
  = p_\ell\, q_\ell(c) \left(\log\frac{M_\ell}{\beta_A}
    - \log\frac{q_\ell(c)}{q_{M_\ell}(c)}
    + \log\frac{q_\ell(c)}{q_{\beta_A}(c)}\right).
\]
Summing over $c$ with $q_\ell(c) > 0$ and subtracting from $\Psi_\ell$
gives~\eqref{eq:tmt-one-step}.

\paragraph{Part~(2).}
For $u, b > 0$ and $r \ge 0$, expanding gives
\begin{align*}
  u \log(1 + r) - d(u, b)
  &= u \log(1 + r) - u \log\frac{u}{b} + u - b \\
  &= -\biggl(u \log\frac{u}{b(1 + r)} - u + b(1 + r)\biggr) + b r
   = b r - d\bigl(u, b(1 + r)\bigr)
   \le b r.
\end{align*}
If $u = 0$, the left-hand side is $-b \le b r$; if $u > 0$ and $b = 0$, it is
$-\infty \le 0$.

When $p_\ell q_\ell(c) > 0$, Bayes' rule gives $q(c) p_\ell' = p_\ell q_\ell(c)$
and $u_k' / M_\ell' = (u_k q_{u_k}(c)) / (M_\ell q_{M_\ell}(c))$ (with
$M_\ell q_{M_\ell}(c) \ge p_\ell q_\ell(c) > 0$, and $u_k q_{u_k}(c) := 0$ when
$u_k = 0$), yielding the displayed increase. Applying~\eqref{eq:tmt-div-ineq}
with $u := q_\ell(c)$, $b := q_{M_\ell}(c)$, and
$r := \bigl(\sum_k u_k q_{u_k}(c)\bigr) / (M_\ell b)$ and multiplying by
$p_\ell$ gives~\eqref{eq:tmt-add-cost}. When $p_\ell q_\ell(c) = 0$ (including
$q_{M_\ell}(c) = 0$), $p_\ell' = 0$, so the addition adds $0$ while
$p_\ell\, d(q_\ell(c), q_{M_\ell}(c)) \ge 0$.

\paragraph{Part~(3).}
At an initialized label $\ell = (j, A, \mathrm{tag})$'s checkpoint $w$ (history
$\mathcal{F}_w$) with $p_\ell(w) > 0$, every $v \in A$ has
$p_v(w) \ge p_\ell(w) > 0$. Since
$T_\ell \subseteq \bigcup_{v \in A} R_{v, j}^{\mathrm{end}}$ and each
$R_{v, j}^{\mathrm{end}}$ is $\mathcal{F}_w$-measurable by
Lemma~\ref{lem:tight-rootless-kl}(1b) (empty for $j = 1$),
$\sum_{x \in T_\ell} m_{x, j}(w) \le \sum_{v \in A} \Exp[Y_{v, j} \mid w]$, so
\[
  \frac{B_\ell(w)}{\beta_A(w)}
  = \Lambda + \frac{\sum_{x \in T_\ell} m_{x, j}(w)}{\sum_{v \in A} p_v(w)}
  \le \Lambda + \max_{v \in A :\, p_v(w) > 0}
      \frac{\Exp[Y_{v, j} \mid w]}{p_v(w)}.
\]
Put $\alpha := \log M_{\mathrm{ent}} \ge 0$. For all $\xi \ge 0$,
$\log(\Lambda + \xi) \le \log(\Lambda + \mathrm{e}^\alpha) + (\log \xi - \alpha)_+$
(by monotonicity for $\xi \le \mathrm{e}^\alpha$, and since
$\Lambda + \xi \le (\Lambda \mathrm{e}^{-\alpha} + 1)\xi$ for
$\xi > \mathrm{e}^\alpha$). Bounding the maximum over $v \in A$ by a sum and
taking the path maximum over $t$ gives, whenever $\ell$ is initialized at $w$,
\[
  \log\frac{B_\ell(w)}{\beta_A(w)}
  \le \log(\Lambda + M_{\mathrm{ent}})
    + \sum_{v \in A} \max_{t :\, p_v(t) > 0}
      \biggl(\log\frac{\Exp[Y_{v, j} \mid \mathcal{F}_t]}{p_v(t)} - \alpha\biggr)_{\!+}.
\]
Multiplying by $p_\ell(w)$, summing over $(w, \ell)$, taking expectations
(replacing $p_\ell(w)$ by $\ind_{\{\ell \text{ init.\ at } w\}}$ by
$\mathcal{F}_w$-measurability, and using that each $v \in S$ sits in at most one
initialized block per interval $j$), and applying
Lemma~\ref{lem:tight-stopping-comp} (\eqref{eq:twp-stop-tail}) with
$Z := \ind_{\{v \in S\}}$ and $Y := Y_{v, j}$ bounds the left-hand side
of~\eqref{eq:tmt-entry-cost} by
\begin{align*}
  \log(\Lambda + M_{\mathrm{ent}})\,\Exp[\#\text{init.\ labels}]
  &+ \sum_{j=1}^{m'} \sum_{v \in V}
    \Exp\!\left[\ind_{\{v \in S\}} \max_{t :\, p_v(t) > 0}
      \biggl(\log\frac{\Exp[Y_{v, j} \mid \mathcal{F}_t]}{p_v(t)} - \alpha\biggr)_{\!+}\right] \\
  &\le N_{\mathrm{init}} \log(\Lambda + M_{\mathrm{ent}})\,\Exp[s]
     + \mathrm{e}^{-\alpha} \sum_{j, v} \Exp[Y_{v, j}],
\end{align*}
yielding~\eqref{eq:tmt-entry-cost} since
$\mathrm{e}^{-\alpha} \sum_{j, v} \Exp[Y_{v, j}] \le \Exp[s]$.

\paragraph{Part~(4).}
Splitting preserves $\Psi_\ell$ since $\sum_{\ell'} p_{\ell'} = p_\ell$ with
shared $\log(M_\ell / \beta_A)$; $\beta_A \le \widetilde{M}_\ell \le M_\ell$
implies $\widetilde{\Psi}_\ell \le \Psi_\ell$; discarding drops a nonnegative
term; and
$p_\ell \log(\lambda_\ell M_\ell / \beta_A) = \Psi_\ell + p_\ell \log \lambda_\ell$.

\paragraph{Part~(5).}
At $\ell$'s interval-$(j + 1)$ tag checkpoint $w = \tau_\ell$ with
$p_\ell(w) > 0$, we have $M_\ell(w) \ge m_{x, j}(w) \ge p_\ell(w) > 0$ for each
$x \in T_\ell^{\mathrm{add}}$ (as $\ind_{\{\ell \text{ at } w\}} \le Z_{x, j}$).
Adding $Z_{x, j+1}$ sequentially (keeping the running denominator at least
$M_\ell(w) \ge m_{x, j}(w)$) and using
$\log(1 + \xi) \le 1 + (\log \xi)_+$ for $\xi \ge 0$ (as $\log 2 < 1$ and
$1 + \xi < 2\xi$ for $\xi > 1$) raises $\Psi_\ell$ by at most
\[
  p_\ell(w) \sum_{x \in T_\ell^{\mathrm{add}}}
    \log\!\left(1 + \frac{m_{x, j+1}(w)}{m_{x, j}(w)}\right)
  \le p_\ell(w) \sum_{x \in T_\ell^{\mathrm{add}}}
    \left(1 + \biggl(\log\frac{m_{x, j+1}(w)}{m_{x, j}(w)}\biggr)_{\!+}\right).
\]
Summing over $(w, \ell)$, taking expectations (replacing $p_\ell(w)$ by
$\ind_{\{\ell \text{ at } w\}}$), dominating by the path maximum over $t$ with
$m_{x, j}(t) > 0$, and applying
$\sum_{\ell :\, x \in T_\ell^{\mathrm{add}}} \ind_{\{\ell \text{ at } \tau_\ell\}} \le Z_{x, j}$
together with Lemma~\ref{lem:tight-stopping-comp} (\eqref{eq:twp-stop-tail};
$Z := Z_{x, j}$, $Y := Z_{x, j+1}$, $\alpha := 0$) gives at most
\[
  \sum_{x \in V} \Exp\!\left[Z_{x, j}\biggl(1
    + \max_{t :\, m_{x, j}(t) > 0}
      \Bigl(\log\frac{m_{x, j+1}(t)}{m_{x, j}(t)}\Bigr)_{\!+}\biggr)\right]
  \le \sum_{x \in V} \bigl(\Exp[Z_{x, j}] + \Exp[Z_{x, j+1}]\bigr).
\]
Summing over $j = 1, \dots, m' - 1$ and using~\eqref{eq:tmt-roster-sum}
gives~\eqref{eq:tmt-async-trans}; a factor $C_{\mathrm{rep}}$ on the
multiplicity scales every term by $C_{\mathrm{rep}}$.
\end{proof}

\begin{lemma}[Filter-composition order and interleaved auxiliary nodes]\label{rem:tmt-filter-order}
Let $\mathcal{F}_1, \dots, \mathcal{F}_k$ ($k = O(1)$) be deterministic online
filters that choose no auxiliary declarations, smooth ratio monitors, or cap
signals (e.g.\ Filters~1--5 of Lemma~\ref{lem:tight-low-prob-sharp}(2) and
Lemma~\ref{lem:tight-marked-block} below), where $\mathcal{F}_i$ deletes at most
a fraction $\delta_i$ of every physical menu $\mathcal{M}_t$ with
$\sum_i \delta_i \le 1 - c$ (fixed $c > 0$), and each $\mathcal{F}_i$'s
guarantee is proved via a losing tree whose auxiliary/key/seed nodes are
adversarial single-child continuations issuing empty queries in physical
local-information bounds. Let the core small-set filter (the unique filter that
actively \emph{chooses} auxiliary declarations, smooth ratio monitors, or cap
signals) have a guarantee proved, in every finite game retaining a fixed positive fraction of
each original physical menu, via a single losing tree with a joint fixed-point
law (Lemmas~\ref{lem:tight-simul-reweight}, \ref{lem:tight-smooth-decl},
\ref{lem:tight-smooth-monitor}, and~\ref{lem:tight-simul-signals}). Imposing
$\mathcal{F}_1, \dots, \mathcal{F}_k$ first and the core filter on the
surviving menus gives one online policy satisfying all $k + 1$ guarantees
simultaneously without consulting retrospective labels during play.
\end{lemma}

\begin{proof}
Impose $\mathcal{F}_1, \dots, \mathcal{F}_k$ \emph{first}. By their losing
trees, their guarantees hold against \emph{every} legal choice of auxiliary
declarations, monitors, signals, and keys, regardless of what the core filter
later chooses. In the restricted finite game (each physical menu retaining at
least a fraction $c$), form one losing tree for the core filter retaining
\emph{every} legal branch at each declaration/monitor/signal node and the
prescribed losing fractions at each key/seed and physical-color node. On each
violating leaf, pick the retrospective witness family, orientation, interval
cut, blocks, and tags deterministically, independent of the auxiliary trial law;
then construct the single joint fixed-point law via
Lemmas~\ref{lem:tight-simul-reweight}, \ref{lem:tight-smooth-decl},
\ref{lem:tight-smooth-monitor}, and~\ref{lem:tight-simul-signals}. Favorable
comparisons are read off only retrospectively, so incompatible signal decisions
are never merged and the online policy never inspects retrospective labels.
\end{proof}

We now build the marked-block filter from a single static earlier-interval ball
query (no current-interval physical additions). In the decomposition of
Lemma~\ref{lem:tight-stable-blocks}, call $A \in \mathcal{P}_{j-1}^{\mathrm{int}}$
\emph{marked} in interval $j$ if it merges with at least one other block of
$\mathcal{P}_{j-1}^{\mathrm{int}}$ by the end of interval $j$ (its
$\mathcal{P}_j^{\mathrm{int}}$-block strictly contains $A$, including dominant
sides), and call a link $e = vw \in E(G)$ created in interval $j$ \emph{marked}
if $v$'s or $w$'s block in $\mathcal{P}_{j-1}^{\mathrm{int}}$ is marked in
interval $j$.

\begin{lemma}[Marked-block filter via static neighborhood queries]\label{lem:tight-marked-block}
Adopt the setting of Lemmas~\ref{lem:tight-low-prob-sharp}
and~\ref{lem:tight-rootless-kl} over $1 \le m' = P^{o(1)}$ active intervals
$I_j = [s_j, s_j^+)$, with fixed constants $K, C_2 \ge 1$,
$c_{\mathrm{men}} \in (0, 1]$, $\gamma_0 \in [0, 1/2)$, and
$\delta_{\mathrm{fil}} \in (0, 1/4)$. Assume:
\begin{enumerate}
  \item[\textup{(B1)}] $M_S, m', Q = P^{o(1)}$ (with $D_{\mathrm{blk}}$
    of~\eqref{eq:tmt-dblk}, so $D_{\mathrm{blk}} \le M_S = P^{o(1)}$, and
    $D_{\mathrm{blk}} = O(Y^3)$ when $M_S, m', Q = J^{O(1)}$), and
    \begin{equation}\label{eq:tmt-mark-margin}
      H_{\mathrm{link}}\, L_{\mathrm{tree}}\, (D_{\mathrm{blk}} + 3)\, X^{0.4}
      = o(H_{\mathrm{int}}),
      \qquad
      \Delta_{\mathrm{blk}} = H_{\mathrm{link}}\, L_{\mathrm{tree}}\, (M_S + 4)
      \le \frac{H_{\mathrm{int}}}{16};
    \end{equation}
  \item[\textup{(B2)}] at every primary proposal $u$ ($x \to y$) in $I_j$
    ($s_j \le r_x, r_y \le s_j^+$), $|\mathcal{M}_u| \ge c_{\mathrm{men}} P / B$
    for a factor $1 \le B \le P^{\gamma_0}$, and for
    $\epsilon := \min\{0.01,\, (1 - \gamma_0)/8\}$ we have
    $a K_{\mathrm{rem}} = o(P^\epsilon)$;
  \item[\textup{(B3)}] \emph{(static-roster matching)} for every both-remote
    selected family $G$ on $S$ ($1 \le |S| \le M_S$) and every link
    $e = vw \in E(G)$ at a proposal $x \to y$ in $I_j$ in color $c$ ($v$ remote
    on $x$, $w$ remote on $y$), $(v, c)$ and $(w, c)$ lie on the interval-$j$
    rosters of $x$ and $y$, already fixed at their roster cuts
    $s_j - H_{\mathrm{int}}/2$ (so $j \ge 2$, and each member's at most $Q$
    interval-$j$ active remote colors are held by unique eligible actors).
\end{enumerate}
Then for every fixed $\eta \in (0, 1)$ and sufficiently large $X$, there is a
deterministic online filter (using no tags beyond marking status, issuing empty
queries at auxiliary nodes, and holding against all legal auxiliary choices as
in Lemma~\ref{rem:tmt-filter-order}) deleting at most
$\lfloor \delta_{\mathrm{fil}} |\mathcal{M}_u| \rfloor$ colors from each
$\mathcal{M}_u$ and guaranteeing on every prefix, for every nonempty
$S \subseteq V$ ($s = |S| \le M_S$) and both-remote selected family $G$ on $S$
(decomposed via Lemma~\ref{lem:tight-stable-blocks} at $(K, C_2)$ in order
$j = m', \dots, 1$), that the number $b_{\mathrm{mark}}$ of marked links obeys
\begin{equation}\label{eq:tmt-marked-bound}
  b_{\mathrm{mark}} \le \eta\, |E(G)| + C_{\mathrm{mark}}(a + 1)\, s,
\end{equation}
where $C_{\mathrm{mark}} > 0$ depends only on
$\eta, \delta_{\mathrm{fil}}, c_{\mathrm{men}}, \gamma_0, C_2, c_P, C_P, C_{\mathrm{cand}}$
(alongside the separated-link bound
$\delta_{\mathrm{sep}} |E(G)| + O_{\delta_{\mathrm{sep}}}(K s)$ when
$C_2 \ge 8 / \delta_{\mathrm{sep}}$, by Lemma~\ref{lem:tight-stable-blocks}(3)).
\end{lemma}

\begin{proof}
\textbf{Losing tree and static ball queries.}
Suppose the filter fails for a constant $C_{\mathrm{mark}}$ chosen below.
Finite-game backward induction yields a finite losing tree $\mathcal{T}$ with
single deterministic continuations at external/auxiliary nodes, losing child
sets $\mathcal{C}(u) \subseteq \mathcal{M}_u$ of size
$|\mathcal{C}(u)| \ge c_1 P / B$ ($c_1 := \delta_{\mathrm{fil}} c_{\mathrm{men}}$)
at each primary proposal $u$, and a deterministic violating pair $(S, G)$
($1 \le s \le M_S$, $b = |E(G)|$) with
$b_{\mathrm{mark}} > \eta b + C_{\mathrm{mark}}(a + 1) s$ on each leaf. Set
$R_F := D_{\mathrm{blk}} + 3$ and
$\gamma := \frac{1}{2}(4\epsilon + 1 - \gamma_0)$, so
$\gamma - 4\epsilon \ge 2\epsilon$ and $1 - \gamma_0 - \gamma \ge 2\epsilon$.

At each primary proposal $u$ ($x \to y$) in $I_j$, put
$F_z := B_{R_F}^{H_j}(z)$ and $Z_{F_z} := \sum_{i \in F_z} \ind_{\{i \in S\}}$
for $z \in \{x, y\}$. Apply Lemma~\ref{lem:tight-simul-reweight}(1) bottom up
(i.e.\ Lemma~\ref{lem:tight-simul-reweight}(2) with $D = 0$) with five rows of
weight $1/5$ at each $u$: $1, Z_{x, j}, Z_{y, j}, Z_{F_x}, Z_{F_y}$, obtaining
a law $\Prb$. By~\eqref{eq:twp-simul-rew}, at every reached $u$ and
$c \in \mathcal{C}(u)$ (whenever the corresponding mean is positive,
$z \in \{x, y\}$),
\begin{equation}\label{eq:tmt-mark-qbound}
  q_{Z_{z, j}}(c) \le \frac{5 B}{c_1 P} \le \frac{5}{c_1}\, P^{-(1 - \gamma_0)},
  \qquad
  q_{F_z}(c) \le \frac{5 B}{c_1 P} \le \frac{5}{c_1}\, P^{-(1 - \gamma_0)}.
\end{equation}

Put $\mathcal{D}_{u, z}(c) := \sum_{i \in F_z :\, p_i > 0} p_i\, d(q_i(c), q_{F_z}(c))$
($0$ if $\Exp[Z_{F_z} \mid \mathcal{F}_{u-1}] = 0$). Each $F_z$ is a clique in
$H_j^{2 R_F}$ of maximum degree $D_{\mathrm{pow}}$ with
$\log D_{\mathrm{pow}} \le 2 R_F \log(1 + P_s D_0) = O(J (D_{\mathrm{blk}} + 3)) = P^{o(1)}$.
As in the guard check of Lemma~\ref{lem:tight-low-prob-sharp}(2), with
$R := \lfloor X^{0.4} \rfloor$, every vertex within $H_j^{2 R_F}$-distance
$R + 1$ of $F_z$ lies within physical rank displacement
$O(H_{\mathrm{link}} L_{\mathrm{tree}} R_F X^{0.4}) = o(H_{\mathrm{int}})$ of
$z$ by~\eqref{eq:tmt-mark-margin}; since
$r_z \ge s_j \ge s_{j-1}^+ + H_{\mathrm{int}}$, the radius-$R$ guard of
Lemma~\ref{lem:adv-local-posterior} holds before $u$ ($H_1$ empty for $j = 1$).
Applying Lemma~\ref{lem:adv-two-scale}(2) ($k = 3$) to
$\widetilde{\Prb}(\omega, i) := \Prb(\omega)\,\ind_{\{i \in S(\omega)\}} / \Exp[s]$
separately per $j \in \{1, \dots, m'\}$ and $z \in \{x, y\}$ (empty queries
outside $I_j$ and at auxiliary nodes), multiplying by $\Exp[s]$, and summing
gives
\begin{equation}\label{eq:tmt-mark-D0}
  \Exp\!\left[\sum_u \sum_{z \in \{x_u, y_u\}} \sum_{c \in \mathcal{C}(u)}
    \mathcal{D}_{u, z}(c)\right]
  \le O\bigl(m' J (D_{\mathrm{blk}} + 3)\bigr)\,\Exp[s].
\end{equation}

\paragraph{Marked-block moving potential with no additions.}
On every leaf, at most $2s$ blocks $(j, A)$ are marked (each merger of $k \ge 2$
blocks drops the partition size by $k - 1 \ge k / 2$, so $\sum k \le 2(s - 1)$;
cf.\ Lemma~\ref{lem:tight-root-forest}(1)), and at most $2s - 1$ distinct blocks
form in total. Run the chronological realization of
Lemma~\ref{lem:tight-rootless-kl} on $(S, G)$ with a single tag: when a newly
formed block $A$ (including singletons $\{v\}$ at $j = 1$) reaches its first tag
checkpoint $j$, split its untagged event by the unique
$j_{\mathrm{mark}}(A) \in \{j, \dots, m', \infty\}$ telling when $A$ next merges
($\infty$ if never), erasing the tag upon uniting. Intermediate intervals
$j < j' \le \min\{m', j_{\mathrm{mark}}(A)\}$ require $B_{\mathrm{tag}}(A, j') = 0$
new nats, so $B_{\mathrm{tag}}(A, j) \le \log(m' + 1)$ only at birth
($N_{\mathrm{tag}} \le m' + 1$), giving rootless KL bound $O(J)\,\Exp[s]$ by
Lemma~\ref{lem:tight-rootless-kl}(2).

At each interval-$j$ tag checkpoint where $A \in \mathcal{P}_{j-1}^{\mathrm{int}}$
has $j_{\mathrm{mark}}(A) = j$ (writing $\ell = (j, A)$; $j \ge 2$
by~\textup{(B3)}), let $T_A$ be the observed set of all actors holding
interval-$j$ remote incidences of $A$ (including idle roles; finalized by
Lemma~\ref{lem:tight-rootless-kl}(1b)), and initialize $\Psi_\ell$ with
\[
  W_\ell := B_A + \sum_{x' \in T_A} Z_{x', j},
  \qquad
  M_\ell := \beta_A + \sum_{x' \in T_A} m_{x', j}
\]
($\Lambda = \lambda_\ell = 1$). Make \emph{no} later additions to $W_\ell$, and
discard $\Psi_\ell$ at $s_j^+ + H_{\mathrm{int}}/8$. Since $N_{\mathrm{init}} = 2$
and $M_{\mathrm{ent}} = m' Q P_s D_0 = \exp(O(J))$ by~\eqref{eq:tmt-entry-mass},
Lemma~\ref{lem:tight-pot-step}(3) bounds expected entry cost by $O(J)\,\Exp[s]$.
Combining Lemma~\ref{lem:tight-pot-step}(1) (no additions), (4) (discarding),
and Lemma~\ref{lem:tight-rootless-kl}(2) yields
\begin{equation}\label{eq:tmt-mark-kl}
  \Exp\!\left[\sum_u \sum_{\ell \text{ marked at } u}
    p_\ell \sum_{c \in \mathcal{C}(u)} d\bigl(q_\ell(c), q_{M_\ell}(c)\bigr)\right]
  \le O(J)\,\Exp[s],
\end{equation}
summed over proposals $u$ (in $I_j$) and active interval-$j$ marked events
$\ell = (j, A)$ with $p_\ell > 0$.

\paragraph{Bounding marked links via four cases.}
For each marked link $e = vw \in E(G)$ at proposal $u$ ($x_u \to y_u$) in $I_j$
($j \ge 2$) with color $c = c_u$, set $(v_*, z) := (v, x_u)$ if $v$'s block in
$\mathcal{P}_{j-1}^{\mathrm{int}}$ is marked, else $(v_*, z) := (w, y_u)$. Let
$A$ be $v_*$'s block and $\ell = (j, A)$. By~\textup{(B3)}, $(v_*, c)$ lies on
$z$'s interval-$j$ roster, so $z \in T_A$ and
$\operatorname{dist}_{H_j}(z, v_*) \le 1$; by
Lemma~\ref{lem:tight-rootless-kl}(1b), $\ell$ is active at $u$. Split marked
links into four cases:
\begin{enumerate}
  \item \emph{Low vertex posterior ($q_{v_*}(c) < P^{-3\epsilon}$):}
    Lemma~\ref{lem:tight-low-prob-sharp}(1) ($w_v \equiv 1$, using
    $a K_{\mathrm{rem}} = o(P^\epsilon)$ from~\textup{(B2)}) bounds expected
    count by $\eta\,\Exp[b] + O_{\eta, \epsilon}(a + 1)\,\Exp[s]$.
  \item \emph{Low block posterior ($q_{v_*}(c) \ge P^{-3\epsilon}$ and
    $q_\ell(c) < P^{-4\epsilon}$):} Since $N_{\mathrm{tag}} \le m' + 1$,
    $m' D_{\mathrm{anc}} = P^{o(1)} = o(P^\epsilon)$ by~\eqref{eq:tmt-danc}
    and~\textup{(B1)}, so Lemma~\ref{lem:tight-rootless-kl}(3) bounds expected
    count by $o(\Exp[s])$.
  \item \emph{High denominator posterior ($q_{M_\ell}(c) > P^{-\gamma}$):}
    For any reached $u$ in $I_j$ ($j \ge 2$), $z \in \{x_u, y_u\}$, and
    $c \in \mathcal{C}(u)$ admitting an active marked $\ell = (j, A)$ with
    $z \in T_A$, $p_\ell q_\ell(c) > 0$, and $q_{M_\ell}(c) > P^{-\gamma}$, fix
    \emph{one} such witness $\ell$. In $H_j$, every $v' \in A$ has distance $\le 1 + D_{\mathrm{blk}}$
    from $z$, each $x' \in T_A$ has distance $\le D_{\mathrm{blk}} + 2$ (and is
    past its roster cut since
    $r_{x'} \ge r_z - o(H_{\mathrm{int}}) > s_j - H_{\mathrm{int}}/2$), and each
    member $i$ on $x'$'s roster lies in $B_{D_{\mathrm{blk}} + 3}^{H_j}(z) = F_z$.
    Because actors in $T_A$ are distinct, by~\textup{(B3)} each $i \in F_z$
    contributes at most $Q$ remote incidences plus $\ind_{\{i \in A\}} \le 1$, so
    \[
      M_\ell = \sum_{i \in F_z} \alpha_{A, i}\, p_i,
      \qquad
      M_\ell q_{M_\ell}(c) = \sum_{i \in F_z :\, p_i > 0} \alpha_{A, i}\, p_i\, q_i(c),
      \qquad
      0 \le \alpha_{A, i} \le 1 + Q,
    \]
    with $\alpha_{A, i}$ fixed by $\mathcal{F}_{u-1}$ (and
    $M_\ell q_{M_\ell}(c) > 0 \Rightarrow q_{F_z}(c) > 0$). By convexity of
    $t \mapsto d(t, q_{F_z}(c))$ on weights $\alpha_{A, i} p_i / M_\ell$ (with
    $d \ge 0$) and~\eqref{eq:tmt-mark-qbound} (giving
    $q_{M_\ell}(c)/q_{F_z}(c) \ge (c_1 / 5) P^{1 - \gamma_0 - \gamma} \ge (c_1 / 5) P^{2\epsilon}$,
    so $\log(q_{M_\ell}(c)/q_{F_z}(c)) - 1 \ge \epsilon \log P$ for large $X$),
    \[
      \mathcal{D}_{u, z}(c)
      \ge \frac{M_\ell}{1 + Q}\, d\bigl(q_{M_\ell}(c), q_{F_z}(c)\bigr)
      \ge \frac{\epsilon\, M_\ell\, P^{-\gamma} \log P}{1 + Q}.
    \]
    Let $E_{u, z}(c)$ be the event that $c_u = c$ and $u$ creates a marked link
    of $G$ with chosen marked endpoint on $z$'s side. By~\textup{(B3)} and at
    most one link per proposal,
    $\ind_{E_{u, z}(c)} \le Z_{z, j}\,\ind_{\{c_u = c\}}$.
    Using~\eqref{eq:tmt-mark-qbound} and $m_{z, j} \le M_\ell$ ($z \in T_A$),
    \[
      \Prb\bigl(E_{u, z}(c) \mid \mathcal{F}_{u-1}\bigr)
      \le m_{z, j}\, q_{Z_{z, j}}(c)
      \le \frac{5 M_\ell}{c_1 P^{1 - \gamma_0}}
      \le \frac{5(1 + Q)}{c_1 \epsilon\, P^{2\epsilon} \log P}\,\mathcal{D}_{u, z}(c).
    \]
    Summing over all witnessed $(u, z, c)$ and applying~\eqref{eq:tmt-mark-D0}
    ($\log P = \Theta(J)$) bounds expected Case~3 links by
    $O_{\epsilon, c_1}\bigl((1 + Q) m' (D_{\mathrm{blk}} + 3) P^{-2\epsilon}\bigr)\,\Exp[s] = o(\Exp[s])$
    by~\textup{(B1)}.
  \item \emph{Remaining marked links ($q_\ell(c) \ge P^{-4\epsilon}$ and
    $q_{M_\ell}(c) \le P^{-\gamma}$):} For large $X$ (as
    $\gamma - 4\epsilon \ge 2\epsilon$),
    \begin{equation}\label{eq:tmt-mark-d-lb}
      d\bigl(q_\ell(c), q_{M_\ell}(c)\bigr)
      \ge q_\ell(c)\bigl((\gamma - 4\epsilon) \log P - 1\bigr)
      \ge \epsilon (\log P)\, q_\ell(c).
    \end{equation}
    The indicator of a Case~4 marked link at $(u, c)$ witnessed by $\ell$ is at
    most $\ind_{\{\ell \text{ and } c_u = c\}}$, so
    dividing~\eqref{eq:tmt-mark-kl} by $\epsilon \log P = \Omega_\epsilon(J)$
    bounds expected Case~4 links by $O_\epsilon(1)\,\Exp[s]$.
\end{enumerate}
Summing the four cases contradicts
$b_{\mathrm{mark}} > \eta b + C_{\mathrm{mark}}(a + 1) s$ for sufficiently large
$C_{\mathrm{mark}}$ (independent of $K$, as $D_{\mathrm{blk}}$
in~\eqref{eq:tmt-dblk} uses the $K$-independent bound $M_S(1 + 2 m' Q)$ and
Case~1 picks its own threshold from $\eta, \epsilon$).
\end{proof}

\subsection{Disjoint posterior-odds crossings and restoration counting}\label{subsec:tmt-restorations}

When a block's membership share drops from above $\theta_{\mathrm{hi}}$ (e.g.\
$1/B$) to at most $\theta_{\mathrm{lo}}$ (e.g.\ $P^{-0.2}$) and is later
restored, both the drop-to-restoration intervals and the witness $v \in A$ are
selected \emph{retrospectively}, not at stopping times. The next lemma bounds
posterior log-odds variation across arbitrary retrospectively chosen
nonoverlapping intervals and counts restorations across block lifetimes.

\begin{lemma}[Disjoint posterior-odds crossings and restoration-drop counting]\label{lem:tight-disjoint-odds}
Let $(\Omega, (\mathcal{F}_t)_{t=0}^{t_{\max}}, \Prb)$ be a finite filtered
probability space.
\begin{enumerate}
  \item \emph{(Retrospective crossing bound.)} Fix
    $t_0 \in \{0, \dots, t_{\max}\}$ and $\mathcal{F}_{t_{\max}}$-measurable
    events $E \subseteq U$ with $p_E(t_0) := \Prb(E \mid \mathcal{F}_{t_0}) > 0$.
    For $t_0 \le t \le t_{\max}$, set $p_U(t) := \Prb(U \mid \mathcal{F}_t)$,
    $p_E(t) := \Prb(E \mid \mathcal{F}_t)$, and
    $Y_t := \log(p_U(t) / p_E(t))$ (finite and nonnegative a.s.\ under
    $\Prb_E(\cdot) := \Prb(\cdot \mid E, \mathcal{F}_{t_0})$). Then
    $X_t := \exp(Y_t)$ is a nonnegative supermartingale under $\Prb_E$, and for
    \emph{every} $\mathcal{F}_{t_{\max}}$-measurable collection $\mathcal{I}$ of
    nonoverlapping integer intervals $[l, r] \subseteq [t_0, t_{\max}]$
    (allowing shared endpoints, $l_1 \le r_1 \le l_2 \le r_2 \le \dots$),
    \begin{equation}\label{eq:tmt-crossing}
      \Exp\!\left[\sum_{[l, r] \in \mathcal{I}} \bigl(|Y_r - Y_l| - 2\bigr)_+
        \;\middle|\; E, \mathcal{F}_{t_0}\right]
      \le 6\,(1 + Y_{t_0}).
    \end{equation}

  \item \emph{(Aggregated bound over selected remote links.)} Suppose each leaf
    of a finite observation tree $\mathcal{T}$ specifies $S \subseteq V$
    ($s := |S|$) and a both-remote selected family $G$ on $S$ ($b := |E(G)|$).
    Right after each primary merger $t$ in its \emph{actual chosen color} $c_t$,
    enumerate all candidate remote pairs $e = \{u, v\}$ with $u, v$ remote in
    the two old color-$c_t$ trees, letting $E_e$ be the event that $e$ enters
    $G$ at $t$ (activated at $t_0(e) := t$). Assume that along every path, each
    $z \in V$ belongs to at most $L_{\mathrm{rem}} \ge 1$ enumerated candidate
    remote pairs (e.g.\ $L_{\mathrm{rem}} \le m' Q D_0$ under at most $Q$ active
    remote colors per interval, at most one merger per old tree per interval,
    and tree size $\le D_0$, giving $m' Q 2^{m'}$ when $D_0 \le 2^{m'}$). For
    realized $e = uv \in E(G)$ and $z \in \{u, v\}$, put
    $Y_{e, z}(t) := \log(p_z(t) / p_{E_e}(t))$ ($t \ge t_0(e)$). For any
    $\mathcal{F}_{t_{\max}}$-measurable assignment of nonoverlapping interval
    collections $\mathcal{I}_{e, z}$ in $[t_0(e), t_{\max}]$ (allowing shared
    endpoints),
    \begin{equation}\label{eq:tmt-crossing-agg}
      \begin{aligned}
        \Exp\!\left[\sum_{e = uv \in E(G)} \sum_{z \in \{u, v\}}
          \sum_{[l, r] \in \mathcal{I}_{e, z}}
            \bigl(|Y_{e, z}(r) - Y_{e, z}(l)| - 2\bigr)_+\right]
        &\le 12\bigl(1 + \log(2 + L_{\mathrm{rem}})\bigr)\,\Exp[b] + 6\,\Exp[s] \\
        &= O\bigl(\log(2 + L_{\mathrm{rem}})\bigr)\,\Exp[b + s].
      \end{aligned}
    \end{equation}
    In particular, if $L_{\mathrm{rem}} \le m' Q 2^{m'}$ with $Q = J^{O(1)}$,
    this is $O(m' + \log(2 J))\,\Exp[b + s]$.

  \item \emph{(Relative-share drops and restoration counting.)} Under the
    hypotheses of Lemma~\ref{lem:tight-rootless-kl} and part~(2), decompose
    $G$ via Lemma~\ref{lem:tight-stable-blocks} into
    $\mathcal{P}_0^{\mathrm{int}}, \dots, \mathcal{P}_{m'}^{\mathrm{int}}$ of
    diameter at most $D_{\mathrm{blk}}$~\eqref{eq:tmt-dblk}, realized
    chronologically in increasing cutoff order.
    \begin{enumerate}
      \item[\textup{(a)}] On any positive-probability leaf, if a block $A$
        ($|A| \ge 1$) is active at times $t < t'$ within its unchanging lifetime
        (from its first interval $j_1$ with
        $A \in \mathcal{P}_{j_1 - 1}^{\mathrm{int}}$ through the close of its
        last interval $j_2$ with $A \in \mathcal{P}_{j_2 - 1}^{\mathrm{int}}$),
        and some $v \in A$ satisfies
        \begin{equation}\label{eq:tmt-share-drop}
          \frac{p_v(t)}{\beta_A(t)} > \theta_{\mathrm{hi}},
          \qquad
          \frac{p_v(t')}{\beta_A(t')} \le \theta_{\mathrm{lo}}
        \end{equation}
        for $0 < \theta_{\mathrm{lo}} < \theta_{\mathrm{hi}}$, then some
        $w \in A$ and simple path $\pi$ of at most $D_{\mathrm{blk}}$ links in
        $G^{(j_1 - 1)}[A]$ (all with $t_0(e) \le t$) from $v$ to $w$ satisfy
        \begin{equation}\label{eq:tmt-path-change}
          \sum_{e = xy \in E(\pi)}
            \Bigl(\bigl(|Y_{e, x}(t') - Y_{e, x}(t)| - 2\bigr)_+
                + \bigl(|Y_{e, y}(t') - Y_{e, y}(t)| - 2\bigr)_+\Bigr)
          \ge \log\frac{\theta_{\mathrm{hi}}}{\theta_{\mathrm{lo}}} - 4 D_{\mathrm{blk}}
        \end{equation}
        (e.g.\ at least $0.18 \log P$ for large $X$ when
        $\theta_{\mathrm{hi}} = 1/B$, $\theta_{\mathrm{lo}} = P^{-0.2}$,
        $B \le P^{0.01}$, and $D_{\mathrm{blk}} = O(Y^3) = o(\log P)$).
      \item[\textup{(b)}] Fix $\theta_{\mathrm{lo}} < \theta_{\mathrm{hi}}$
        with $\Delta_\theta := \log(\theta_{\mathrm{hi}}/\theta_{\mathrm{lo}}) > 4 D_{\mathrm{blk}}$.
        Suppose each leaf holds a finite set of \emph{restoration} and
        \emph{drop} events indexed by distinct unchanging block lifetimes $A$
        (within $A$'s active lifetime), such that consecutive restorations in
        the same $A$ are separated by at least one drop. Pair each restoration
        in $A$ with its first subsequent drop in $A$ (leaving at most one
        unpaired final restoration per lifetime). If every paired interval
        $[t, t']$ either is charged injectively to an external event set of
        size at most $C_* + F_*$, or admits a witness $v \in A$
        satisfying~\eqref{eq:tmt-share-drop}, then the total restoration count
        $R_*$ satisfies
        \begin{equation}\label{eq:tmt-restorations}
          \Exp[R_*]
          \le 2\,\Exp[s] + \Exp[C_* + F_*]
            + \frac{12\bigl(1 + \log(2 + L_{\mathrm{rem}})\bigr)}{\Delta_\theta - 4 D_{\mathrm{blk}}}\,\Exp[b]
            + \frac{6}{\Delta_\theta - 4 D_{\mathrm{blk}}}\,\Exp[s].
        \end{equation}
        In particular, when $\Delta_\theta - 4 D_{\mathrm{blk}} = \Omega(\log P)$
        (e.g.\ $\ge 0.18 \log P$) and $L_{\mathrm{rem}} \le m' Q 2^{m'}$ with
        $Q = J^{O(1)}$,
        \[
          \Exp[R_*]
          \le 2\,\Exp[s] + \Exp[C_* + F_*]
            + O\!\left(\frac{m' + \log(2 J)}{\log P}\right)\Exp[b + s].
        \]
    \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).}
Condition on an atom of $\mathcal{F}_{t_0}$ with $p_E(t_0) > 0$. On every
positive-probability path in $E$, $0 < p_E(t) \le p_U(t)$ for $t \ge t_0$, so
$X_t \in [1, \infty)$ and $Y_t \in [0, \infty)$ $\Prb_E$-a.s. At any
$t \in \{t_0, \dots, t_{\max} - 1\}$ with $p_E(t) > 0$, Bayes' rule
($p_E'(c)/p_E(t) = q_E(c)/q(c)$, $p_U'(c)/p_U(t) = q_U(c)/q(c)$) gives
\[
  \Exp_E[X_{t+1} \mid \mathcal{F}_t]
  = \sum_{c :\, q_E(c) > 0} q_E(c)\,\frac{p_U'(c)}{p_E'(c)}
  = \frac{p_U(t)}{p_E(t)} \sum_{c :\, q_E(c) > 0} q_U(c)
  \le X_t,
\]
so $(X_t)_{t \ge t_0}$ is a nonnegative $\Prb_E$-supermartingale.

Fix an integer $k \ge 0$. Label each $t \in \{t_0, \dots, t_{\max}\}$ by
$\mathrm{L}$ if $Y_t \le k$, $\mathrm{H}$ if $Y_t \ge k + 1$, and leave
$Y_t \in (k, k + 1)$ unlabeled. Compressing maximal consecutive runs of equal
labels leaves $m_k \ge 0$ alternating runs with $N_k := \max\{0, m_k - 1\}$
alternations at the start times $\tau_2 < \dots < \tau_{m_k}$ in
$\{t_0 + 1, \dots, t_{\max}\}$. Any $[l, r] \in \mathcal{I}$ with
$[k, k + 1] \subseteq [\min\{Y_l, Y_r\}, \max\{Y_l, Y_r\}]$ gives opposite
labels to $l$ and $r$ (even on a single-step jump across $[k, k + 1]$), so
$(l, r]$ contains some $\tau_j$. Since the half-open intervals $(l, r]$
($[l, r] \in \mathcal{I}$) are pairwise disjoint (even with shared endpoints
$r_i = l_{i+1}$), at most $N_k$ intervals of $\mathcal{I}$ cross $[k, k + 1]$.
Because $Y_l, Y_r \ge 0$, each interval
$[\min\{Y_l, Y_r\}, \max\{Y_l, Y_r\}]$ contains at least
$\max\{0, \lfloor \max\{Y_l, Y_r\} \rfloor - \lceil \min\{Y_l, Y_r\} \rceil\} \ge (|Y_r - Y_l| - 2)_+$
unit intervals $[k, k + 1]$ with $k \ge 0$; summing over $k \ge 0$ gives deterministically
\[
  \sum_{[l, r] \in \mathcal{I}} \bigl(|Y_r - Y_l| - 2\bigr)_+
  \le \sum_{k=0}^\infty N_k.
\]

Define $(\mathcal{F}_t)$-stopping times
$\sigma_1 := \inf\{t \ge t_0 : Y_t \ge k + 1\}$,
$\rho_i := \inf\{t > \sigma_i : Y_t \le k\}$, and
$\sigma_{i+1} := \inf\{t > \rho_i : Y_t \ge k + 1\}$ ($\inf \emptyset := \infty$).
Since $\sigma_i$ starts the $i$th $\mathrm{H}$-run, $\rho_i$ starts the next
$\mathrm{L}$-run, and $\rho_i > \sigma_i$,
\[
  N_k
  = \ind_{\{\sigma_1 \le t_{\max},\; \exists t \in [t_0, \sigma_1) :\, Y_t \le k\}}
    + \sum_{i=1}^\infty \ind_{\{\rho_i \le t_{\max}\}}
    + \sum_{i=2}^\infty \ind_{\{\sigma_i \le t_{\max}\}}
  \le 2 \sum_{i=1}^\infty \ind_{\{\sigma_i \le t_{\max}\}}.
\]
By optional stopping on $X_t = \mathrm{e}^{Y_t}$:
$\Prb_E(\sigma_1 \le t_{\max}) \le \min\{1, \mathrm{e}^{-k-1} X_{t_0}\} = \min\{1, \mathrm{e}^{Y_{t_0} - k - 1}\}$,
and for each $i \ge 1$, applying optional stopping to
$\rho_i \wedge t_{\max} \le \sigma_{i+1} \wedge t_{\max}$ on
$\{\rho_i \le t_{\max}\}$ (where $X_{\rho_i} \le \mathrm{e}^k$, while
$X_{\sigma_{i+1}} \ge \mathrm{e}^{k+1}$ on $\{\sigma_{i+1} \le t_{\max}\}$) yields
\[
  \mathrm{e}^{k+1}\,\Prb_E(\sigma_{i+1} \le t_{\max} \mid \mathcal{F}_{\rho_i})
  \le \Exp_E[X_{\sigma_{i+1} \wedge t_{\max}} \mid \mathcal{F}_{\rho_i}]
  \le X_{\rho_i}
  \le \mathrm{e}^k.
\]
Taking expectations gives
$\Prb_E(\sigma_{i+1} \le t_{\max}) \le \mathrm{e}^{-1}\,\Prb_E(\rho_i \le t_{\max}) \le \mathrm{e}^{-1}\,\Prb_E(\sigma_i \le t_{\max})$,
so $\Prb_E(\sigma_i \le t_{\max}) \le \mathrm{e}^{-(i-1)}\,\Prb_E(\sigma_1 \le t_{\max})$
and $\Exp_E[N_k] \le \frac{2}{1 - \mathrm{e}^{-1}} \min\{1, \mathrm{e}^{Y_{t_0} - k - 1}\}$.
Setting $k_0 := \lfloor Y_{t_0} \rfloor \ge 0$, splitting into $0 \le k < k_0$
(at most $Y_{t_0}$ terms $\le 1$) and $k = k_0 + j$ ($j \ge 0$,
$\mathrm{e}^{Y_{t_0} - k_0 - 1 - j} < \mathrm{e}^{-j}$), and using
$1 - \mathrm{e}^{-1} > 0.632$ ($2/(1 - \mathrm{e}^{-1}) < 3.17$,
$2/(1 - \mathrm{e}^{-1})^2 < 5.01 < 6$) gives
\[
  \sum_{k=0}^\infty \Exp_E[N_k]
  \le \frac{2}{1 - \mathrm{e}^{-1}}\, Y_{t_0} + \frac{2}{(1 - \mathrm{e}^{-1})^2}
  \le 6\,(1 + Y_{t_0}).
\]

\paragraph{Part~(2).}
For each enumerated pair $e = \{u, v\}$ listed after merger $t_0 = t_0(e)$ and
$z \in \{u, v\}$, we have $E_e \subseteq \{z \in S\}$. Putting
$D := \log(2 + L_{\mathrm{rem}})$, multiplying part~(1) by $p_{E_e}(t_0)$ when
$p_{E_e}(t_0) > 0$, and applying~\eqref{eq:adv-tlog} yields (and directly
$0 \le 6 \mathrm{e}^{-D} p_z(t_0)$ when $p_{E_e}(t_0) = 0$)
\begin{align*}
  \Exp\!\left[\ind_{E_e} \sum_{[l, r] \in \mathcal{I}_{e, z}}
    \bigl(|Y_{e, z}(r) - Y_{e, z}(l)| - 2\bigr)_+ \;\middle|\; \mathcal{F}_{t_0}\right]
  &\le 6\, p_{E_e}(t_0)\biggl(1 + \log\frac{p_z(t_0)}{p_{E_e}(t_0)}\biggr) \\
  &\le 6(1 + D)\, p_{E_e}(t_0) + 6 \mathrm{e}^{-D}\, p_z(t_0).
\end{align*}
Summing over $z \in \{u, v\}$ and all enumerated $e$ and taking total
expectations (using $\mathcal{F}_{t_0(e)}$-measurability of the enumeration to
replace $p_{E_e}(t_0), p_z(t_0)$ by $\ind_{E_e}, \ind_{\{z \in S\}}$, and noting
each $z \in S$ enters at most $L_{\mathrm{rem}} < \mathrm{e}^D$ enumerated
pairs) gives~\eqref{eq:tmt-crossing-agg}.

\paragraph{Part~(3).}
For~\textup{(a)}, every $i \in A$ lies in $S$ on this positive-probability leaf,
so $p_i(t), p_i(t') > 0$. By~\eqref{eq:tmt-share-drop},
\[
  \sum_{i \in A} \frac{p_i(t)}{\beta_A(t)} \cdot \frac{p_i(t')}{p_i(t)}
  = \frac{\beta_A(t')}{\beta_A(t)}
  = \frac{\beta_A(t')}{p_v(t')} \cdot \frac{p_v(t)}{\beta_A(t)} \cdot \frac{p_v(t')}{p_v(t)}
  > \frac{\theta_{\mathrm{hi}}}{\theta_{\mathrm{lo}}} \cdot \frac{p_v(t')}{p_v(t)}.
\]
By averaging over the probability weights $p_i(t)/\beta_A(t)$, some $w \in A$
($w \neq v$) obeys
\begin{equation}\label{eq:tmt-log-gap}
  \log\frac{p_w(t')}{p_w(t)} - \log\frac{p_v(t')}{p_v(t)}
  \ge \log\frac{\theta_{\mathrm{hi}}}{\theta_{\mathrm{lo}}}.
\end{equation}
By Lemma~\ref{lem:tight-stable-blocks}(2), $G^{(j_1 - 1)}[A]$ has a simple
path $\pi$ of length $k \le D_{\mathrm{blk}}$ from $v$ to $w$. By
Lemma~\ref{lem:tight-rootless-kl}(1a), every $e = xy \in E(\pi)$ occurred
before $A$'s interval-$j_1$ tag checkpoint, so $t_0(e) \le t$. On each
$e = xy \in E(\pi)$, $\log(p_{E_e}(t')/p_{E_e}(t))$ cancels:
\begin{align*}
  \left|\log\frac{p_y(t')}{p_y(t)} - \log\frac{p_x(t')}{p_x(t)}\right|
  &= \bigl|\bigl(Y_{e, y}(t') - Y_{e, y}(t)\bigr) - \bigl(Y_{e, x}(t') - Y_{e, x}(t)\bigr)\bigr| \\
  &\le 4 + \bigl(|Y_{e, x}(t') - Y_{e, x}(t)| - 2\bigr)_+
         + \bigl(|Y_{e, y}(t') - Y_{e, y}(t)| - 2\bigr)_+.
\end{align*}
Summing along $\pi$ and combining with~\eqref{eq:tmt-log-gap} and
$4 k \le 4 D_{\mathrm{blk}}$ gives~\eqref{eq:tmt-path-change}.

For~\textup{(b)}, there are at most $2s - 1 < 2s$ distinct block lifetimes
across $\mathcal{P}_0^{\mathrm{int}}, \dots, \mathcal{P}_{m' - 1}^{\mathrm{int}}$,
so unpaired final restorations contribute at most $2s$ and externally charged
pairs at most $C_* + F_*$. For each of the $R_{\mathrm{drop}}$ remaining paired
intervals $[t, t']$ (in lifetime $A$, obeying~\eqref{eq:tmt-share-drop}), pick
a path $\pi$ from~\textup{(a)} and put $[t, t']$ into $\mathcal{I}_{e, x}$ and
$\mathcal{I}_{e, y}$ for each $e = xy \in E(\pi)$. If two distinct pairs
$(A_1, [t_1, t_1'])$ and $(A_2, [t_2, t_2'])$ both assign to $e$:
\begin{itemize}
  \item when $A_1 = A_2$, $[t_1, t_1']$ and $[t_2, t_2']$ are nonoverlapping
    (allowing a shared endpoint) by alternation and first-subsequent-drop pairing;
  \item when $A_1 \neq A_2$, both contain $x$, so forward coarsening gives
    strict nesting, say $A_1 \subsetneq A_2$, and
    Lemma~\ref{lem:tight-rootless-kl}(1d) gives $t_1' \le t_2$ in observation
    indices (even inside a single cleanup jump, by increasing cutoff order).
\end{itemize}
Together with $t_0(e) \le t$ from~\textup{(a)}, every $\mathcal{I}_{e, z}$
obeys part~(2). Summing~\eqref{eq:tmt-path-change} over the $R_{\mathrm{drop}}$
pairs, applying~\eqref{eq:tmt-crossing-agg}, and dividing by
$\Delta_\theta - 4 D_{\mathrm{blk}} > 0$ gives~\eqref{eq:tmt-restorations}.
\end{proof}

\subsection{Near-date key information, simultaneous signals, and post-mask gates}\label{subsec:tmt-near-mask}

We now prove three lemmas governing key/seed (mask) decisions and post-mask
movement gates: near-date key-information bounds, simultaneous ratio-monitor
signals paired with key draws, and post-mask gate activation and charging.

\begin{lemma}[Near-date key-test information bound]\label{lem:tight-near-key-info}
Adopt the setting of Sections~\ref{subsec:tmt-chrono-kl}
and~\ref{subsec:tmt-moving-pot}, with $1 \le s = |S| \le M_S$,
earlier-interval tree-clique graphs $H_j$, and $D_{\mathrm{blk}}$
of~\eqref{eq:tmt-dblk}. Fix a key/seed alphabet size $N \ge 1$ and parameter
$U \ge 2$ (e.g.\ $U = U_i = \Pow(P^{b_i/2})$ at level $i \in \{1, 2, 3\}$ of
Lemmas~\ref{lem:tight-nested-tables} and~\ref{lem:tight-three-entries}, or any
$U \ge P^{\theta_0}$ for fixed $\theta_0 > 0$). Let $\mathcal{U}_{\mathrm{key}}$
be a set of key/seed observation nodes in $\mathcal{T}$ (allowing arbitrary
interleaved auxiliary and physical observations, with outcomes $e_u \in [N]$),
each specifying an actor $z = z(u) \in V$ and interval
$j = j(u) \in \{2, \dots, m'\}$ with
$r_z \in [s_{j-1}^+ + H_{\mathrm{int}}/4,\, s_j)$ (canonically
$[s_j - 3 H_{\mathrm{int}}/16,\, s_j)$). Set $R_F := D_{\mathrm{blk}} + 3$
(canonically $\le 10(m' + 1)^2$) and $F_u := B_{R_F}^{H_j}(z(u))$, and assume
\begin{equation}\label{eq:tmt-key-margin}
  H_{\mathrm{link}}\, L_{\mathrm{tree}}\, R_F\, X^{0.4} = o(H_{\mathrm{int}}),
  \qquad
  \Gamma_F := R_F \log(2 + P_s D_0) = P^{o(1)}
\end{equation}
(so $\Gamma_F = J^{O(1)}$ when $R_F, \log(P_s D_0) = J^{O(1)}$). For each
reached $u \in \mathcal{U}_{\mathrm{key}}$ and $e \in [N]$, put
$D_{F_u}(e) := \sum_{i \in F_u :\, p_i > 0} p_i\, d(q_i(e), q_{F_u}(e))$ ($0$
if $\Exp[Z_{F_u} \mid \mathcal{F}_{u-1}] = 0$). Then for sufficiently large $X$:
\begin{enumerate}
  \item \emph{(Local key-information bound.)} Under \emph{any} law $\Prb$ on
    $\mathcal{T}$,
    \begin{equation}\label{eq:tmt-local-key-info}
      \Exp\!\left[\sum_{u \in \mathcal{U}_{\mathrm{key}}} \sum_{e \in [N]}
        D_{F_u}(e)\right]
      \le O(m' \Gamma_F)\,\Exp[s],
    \end{equation}
    which is $J^{O(1)}\,\Exp[s]$ when $m', R_F, \log(P_s D_0) = J^{O(1)}$ and
    is independent of $N$, $|\mathcal{U}_{\mathrm{key}}|$, and current-interval
    physical proposals.

  \item \emph{(Single-label near-score aggregation.)} Suppose also that at
    every reached $u \in \mathcal{U}_{\mathrm{key}}$ ($z = z(u)$, interval $j$)
    and $e \in [N]$, whenever the corresponding mean is positive, $\Prb$ obeys
    \begin{equation}\label{eq:tmt-key-row-bounds}
      q(e) \le \frac{C_1}{N},
      \qquad
      q_{Z_{z, j}}(e) \le \frac{C_1}{N},
      \qquad
      q_{F_u}(e) \le \frac{C_1}{N}
    \end{equation}
    for a fixed constant $C_1 \ge 1$ (e.g.\
    $C_1 = 1 / (c_{\mathrm{key}} \delta_{\mathrm{row}})$ via
    Lemma~\ref{lem:tight-simul-reweight} on a losing tree keeping $\ge c_{\mathrm{key}} N$
    keys, or Lemma~\ref{lem:tight-simul-signals}(2) below). Let
    $\mathcal{L}_{\mathrm{near}}$ be a designated subcollection of active
    chronological interval-$j$ labels $\ell = (j, A, \mathrm{tag})$
    ($A \in \mathcal{P}_{j-1}^{\mathrm{int}}$, at most one realized label per
    block per interval), each given a set $T_\ell$ of distinct tracked actors
    (each holding an interval-$j$ remote incidence of some member of $A$) and a
    predictable denominator
    \begin{equation}\label{eq:tmt-key-M-base}
      M_\ell := \lambda_\ell \Bigl(\Lambda \beta_A + \sum_{x \in T_\ell} m_{x, j}\Bigr)
      \qquad (\lambda_\ell \ge 1,\; \Lambda \ge 1),
    \end{equation}
    held fixed (with no extra current-interval movement, personal, or gate
    terms) across each tested key observation. Suppose each tested active
    $\ell \in \mathcal{L}_{\mathrm{near}}$ (of interval $j = j(u)$) at
    $u \in \mathcal{U}_{\mathrm{key}}$ has $z(u) \in T_\ell$, every
    $x \in T_\ell$ already past its roster cut $s_j - H_{\mathrm{int}}/2$, and
    a predictable \emph{permitting-key set} $\mathcal{E}(u, \ell) \subseteq [N]$
    (fixed by $\ell$ and $\mathcal{F}_{u-1}$) of size
    $|\mathcal{E}(u, \ell)| \le N M_{\mathrm{perm}} / \sqrt{U}$ (cf.\
    Lemma~\ref{lem:tight-three-entries}(1),
    $M_{\mathrm{perm}} = 2 M_{\mathrm{list}} r_{\mathrm{int}}$). Assume on every
    leaf: (i)~each realized $\ell \in \mathcal{L}_{\mathrm{near}}$ is tested at
    most $T_{\mathrm{test}} \ge 1$ times in $\mathcal{U}_{\mathrm{key}}$
    (including unused tuple options; cf.\ Lemma~\ref{lem:tight-three-entries}(2));
    and (ii)~$b_{\mathrm{near}}$ is a leaf-measurable count assigning \emph{at
    most one} near-score per realized $\ell \in \mathcal{L}_{\mathrm{near}}$,
    each counted $\ell$ obeying $e_u \in \mathcal{E}(u, \ell)$ at some tested
    $u \in \mathcal{U}_{\mathrm{key}}$. Put
    \begin{equation}\label{eq:tmt-I-key}
      \mathcal{I}_{\mathrm{key}}
      := \Exp\!\left[\sum_{u \in \mathcal{U}_{\mathrm{key}}}
        \sum_{\ell \text{ tested at } u}
          p_\ell\,\mathrm{KL}\bigl(q_\ell \| q_{M_\ell}\bigr)\right].
    \end{equation}
    If $U \ge \max\{\mathrm{e}^{10}, (10 C_1)^{10}\}$ (true for large $X$ when
    $U \ge P^{\theta_0}$), then
    \begin{equation}\label{eq:tmt-near-bound}
      (0.1 \log U - 1)\,\Exp[b_{\mathrm{near}}]
      \le \mathcal{I}_{\mathrm{key}}
        + O\!\left(
            \frac{m' T_{\mathrm{test}} M_{\mathrm{perm}} \log U}{U^{0.2}}
            + \frac{C_1 (\Lambda + Q)\, m' \Gamma_F}{U^{0.2}}
          \right)\Exp[s].
    \end{equation}
    In particular, if $m' T_{\mathrm{test}} M_{\mathrm{perm}} \log U = o(U^{0.2})$
    and $(\Lambda + Q)\, m' \Gamma_F = o(U^{0.2})$, the error term is
    $o(\Exp[s])$.

  \item \emph{(Larger coefficient on old membership.)} In part~(2), allow
    instead
    \begin{equation}\label{eq:tmt-key-M-infl}
      M_\ell := \lambda_\ell \Bigl(b_\ell \Lambda \beta_A + \sum_{x \in T_\ell} m_{x, j}\Bigr),
      \qquad 1 \le b_\ell \le B
    \end{equation}
    (or more generally
    $M_\ell := \lambda_\ell \bigl(\Lambda \sum_{i \in A} b_{\ell, i} p_i + \sum_{x \in T_\ell} m_{x, j}\bigr)$
    with predictable $0 \le b_{\ell, i} \le B$,
    $\widetilde{\beta}_A := \sum_{i \in A} b_{\ell, i} p_i$, where
    $b_{\ell, i} \ge 1$ ensures $W_\ell \ge B_A$ for
    Lemma~\ref{lem:tight-pot-step}), with $\lambda_\ell$ and $b_\ell$ (resp.\
    $b_{\ell, i}$) fixed by $\ell$ and $\mathcal{F}_{u-1}$ strictly before
    $e_u$ and held fixed through the draw. Restrict counted tests $(u, \ell)$
    to those where at $\mathcal{F}_{u-1}$ either $b_\ell = 1$ (resp.\ all
    $b_{\ell, i} \le 1$) or the \emph{roster-dominance condition}
    \begin{equation}\label{eq:tmt-roster-dom}
      \sum_{x \in T_\ell} m_{x, j} \ge \frac{1}{2}\, P^{0.1}\, \beta_A
    \end{equation}
    holds. Assume $4 U^{0.1} B \Lambda \le P^{0.06}$ and set
    \[
      \mathcal{I}_{\mathrm{root}}
      := \Exp\!\left[\sum_{u \in \mathcal{U}_{\mathrm{key}}}
        \sum_{\ell \text{ tested at } u}
          p_\ell\,\mathrm{KL}\bigl(q_\ell \| q_{\beta_A}\bigr)\right]
    \]
    (replacing $q_{\beta_A}$ by $q_{\widetilde{\beta}_A}$ in the heterogeneous
    case, omitting $\widetilde{\beta}_A = 0$; by
    Lemma~\ref{lem:tight-rootless-kl}(2),
    $\mathcal{I}_{\mathrm{root}} \le O(J + m' Q)\,\Exp[s]$ in the uniform case
    when $B_{\mathrm{tag}}(A, j) = O(1 + Q|A|)$). Then, for
    $P^{0.04} \ge 2 + 0.08 \log P$ and $U \ge (20 C_1)^{10}$,
    \begin{equation}\label{eq:tmt-near-bound-infl}
      \begin{aligned}
        (0.1 \log U - 1)\,\Exp[b_{\mathrm{near}}]
        &\le \mathcal{I}_{\mathrm{key}}
          + O(P^{-0.04} \log U)\,\mathcal{I}_{\mathrm{root}} \\
        &\quad + O\!\left(
              \frac{m' T_{\mathrm{test}} M_{\mathrm{perm}} \log U}{U^{0.2}}
              + \frac{C_1 \Lambda_{\mathrm{eff}}\, m' \Gamma_F}{U^{0.2}}
            \right)\Exp[s],
      \end{aligned}
    \end{equation}
    where $\Lambda_{\mathrm{eff}} := Q$ if every counted test
    satisfies~\eqref{eq:tmt-roster-dom}, and
    $\Lambda_{\mathrm{eff}} := \Lambda + Q$ if some use $b_\ell = 1$
    without~\eqref{eq:tmt-roster-dom}. In particular, when
    $\mathcal{I}_{\mathrm{root}} \log U = o(P^{0.04})\,\Exp[s]$,
    $m' T_{\mathrm{test}} M_{\mathrm{perm}} \log U = o(U^{0.2})$, and
    $\Lambda_{\mathrm{eff}} m' \Gamma_F = o(U^{0.2})$, we obtain
    $(0.1 \log U - 1)\,\Exp[b_{\mathrm{near}}] \le \mathcal{I}_{\mathrm{key}} + o(\Exp[s])$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).}
Fix $j \in \{2, \dots, m'\}$. Each $F_u = B_{R_F}^{H_j}(z(u))$ ($j(u) = j$) is
a clique in $H_j^{2 R_F}$ of maximum degree $D_{\mathrm{pow}}$ satisfying
$\log D_{\mathrm{pow}} \le 2 R_F \log(1 + P_s D_0) \le 2 \Gamma_F = P^{o(1)}$.
As in Lemma~\ref{lem:tight-low-prob-sharp}(2), with
$R := \lfloor X^{0.4} \rfloor$, every vertex within $H_j^{2 R_F}$-distance
$R + 1$ of $F_u$ lies within physical rank displacement
$O(H_{\mathrm{link}} L_{\mathrm{tree}} R_F X^{0.4}) = o(H_{\mathrm{int}})$ of
$z(u)$ by~\eqref{eq:tmt-key-margin}; since
$r_{z(u)} \ge s_{j-1}^+ + H_{\mathrm{int}}/4$, any missing edge's near endpoint
would lie strictly above $s_{j-1}^+$, so the radius-$R$ guard of
Lemma~\ref{lem:adv-local-posterior} holds before $u$. Apply
Lemma~\ref{lem:adv-two-scale}(2) ($k = 4$, using
$X_{\log}/R^4 = O(X^{-0.6}) = o(1)$ and
$(\log^2 D_{\mathrm{pow}})/R^{\eta_{\mathrm{ts}}/2} = o(1)$) to
$\widetilde{\Prb}(\omega, i) := \Prb(\omega)\,\ind_{\{i \in S(\omega)\}} / \Exp[s]$
with query $F_u$ at $u \in \mathcal{U}_{\mathrm{key}}$ having $j(u) = j$ and
empty queries elsewhere. Since
$\sum_e D_{F_u}(e) = \sum_{i \in F_u :\, p_i > 0} p_i\,\mathrm{KL}(q_i \| q_{F_u})$,
multiplying by $\Exp[s]$ and summing over $j = 2, \dots, m'$
gives~\eqref{eq:tmt-local-key-info}.

\paragraph{Part~(2).}
On each leaf, assign each realized $\ell \in \mathcal{L}_{\mathrm{near}}$
counted in $b_{\mathrm{near}}$ one witnessing tested node
$u \in \mathcal{U}_{\mathrm{key}}$ with $e_u \in \mathcal{E}(u, \ell)$, and
classify it by the $\mathcal{F}_{u-1}$-probabilities at $e = e_u$ (where
$p_\ell q_\ell(e) > 0$):
\begin{enumerate}
  \item \emph{Small label probability ($q_\ell(e) \le U^{0.3}/N$):} For each
    reached $u$ and tested active $\ell$,
    \[
      \sum_{\substack{e \in \mathcal{E}(u, \ell) \\ q_\ell(e) \le U^{0.3}/N}}
        p_\ell\, q_\ell(e)
      \le p_\ell \cdot \frac{N M_{\mathrm{perm}}}{\sqrt{U}} \cdot \frac{U^{0.3}}{N}
      = p_\ell\, \frac{M_{\mathrm{perm}}}{U^{0.2}}.
    \]
    Summing over $(u, \ell)$ and taking expectations (replacing $p_\ell$ by
    $\ind_\ell$ via $\mathcal{F}_{u-1}$-measurability; at most $m' s$ realized
    labels, each tested at most $T_{\mathrm{test}}$ times) bounds expected
    Case~1 hits by $(m' T_{\mathrm{test}} M_{\mathrm{perm}} / U^{0.2})\,\Exp[s]$.

  \item \emph{Moderate denominator probability ($q_\ell(e) > U^{0.3}/N$ and
    $q_{M_\ell}(e) \le U^{0.2}/N$):} Here $q_\ell(e) / q_{M_\ell}(e) > U^{0.1}$,
    so $d(q_\ell(e), q_{M_\ell}(e)) \ge (0.1 \log U - 1)\, q_\ell(e)$ (with
    $0.1 \log U - 1 \ge 0$ since $U \ge \mathrm{e}^{10}$). Each realized $\ell$
    counts at most once in $b_{\mathrm{near}}$, with indicator at most
    $\sum_{u, e \text{ in Case~2}} \ind_{\{\ell \text{ and } e_u = e\}}$.
    Multiplying by $0.1 \log U - 1$, taking expectations, and summing over
    $(u, \ell, e)$ bounds $(0.1 \log U - 1)$ times expected Case~2 hits by
    $\mathcal{I}_{\mathrm{key}}$ (as $d \ge 0$).

  \item \emph{Large denominator probability ($q_\ell(e) > U^{0.3}/N$ and
    $q_{M_\ell}(e) > U^{0.2}/N$):} For each reached $u$ ($z = z(u)$, interval
    $j$) and $e \in [N]$ admitting a tested active $\ell = (j, A, \mathrm{tag})$
    with $p_\ell q_\ell(e) > 0$ and $q_{M_\ell}(e) > U^{0.2}/N$, fix \emph{one}
    such $\ell$. As in Lemma~\ref{lem:tight-marked-block} (Case~3), since
    $z \in T_\ell$ and every $x \in T_\ell$ is past its interval-$j$ roster cut,
    every member $i$ in $A$ or on the interval-$j$ roster of any $x \in T_\ell$
    lies in $B_{D_{\mathrm{blk}} + 3}^{H_j}(z) = F_u$, giving
    \[
      \frac{M_\ell}{\lambda_\ell} = \sum_{i \in F_u} \alpha_{\ell, i}\, p_i,
      \qquad
      \frac{M_\ell}{\lambda_\ell}\, q_{M_\ell}(e)
      = \sum_{i \in F_u :\, p_i > 0} \alpha_{\ell, i}\, p_i\, q_i(e),
      \qquad
      0 \le \alpha_{\ell, i} \le \Lambda + Q,
    \]
    with $\alpha_{\ell, i}$ fixed by $\mathcal{F}_{u-1}$ (and $q_{F_u}(e) > 0$).
    By convexity of $t \mapsto d(t, q_{F_u}(e))$ and~\eqref{eq:tmt-key-row-bounds}
    (since $q_{M_\ell}(e)/q_{F_u}(e) > U^{0.2} / C_1$ and
    $0.2 \log U - \log C_1 - 1 \ge 0.1 \log U$ for
    $U \ge (10 C_1)^{10}$, as $\mathrm{e} < 10$),
    \[
      D_{F_u}(e)
      \ge \frac{M_\ell}{\lambda_\ell (\Lambda + Q)}\,
          d\bigl(q_{M_\ell}(e), q_{F_u}(e)\bigr)
      \ge \frac{M_\ell}{\lambda_\ell (\Lambda + Q)} \cdot \frac{U^{0.2}}{N}
          \cdot 0.1 \log U.
    \]
    Meanwhile, every realized $\ell' \in \mathcal{L}_{\mathrm{near}}$ tested at
    $u$ has $z \in T_{\ell'}$, supplying a remote incidence $(v', c')$ with
    $v' \in A(\ell') \cap S$ on $z$'s roster; disjointness of blocks
    $A(\ell') \in \mathcal{P}_{j-1}^{\mathrm{int}}$ keeps these incidences
    distinct, so at most $Z_{z, j}$ realized labels are tested at $u$.
    By~\eqref{eq:tmt-key-row-bounds} and $m_{z, j} \le M_\ell / \lambda_\ell$,
    the aggregate conditional expectation of all Case~3 counts at $(u, e)$ is
    at most
    \[
      \Exp\bigl[Z_{z, j}\,\ind_{\{e_u = e\}} \mid \mathcal{F}_{u-1}\bigr]
      = m_{z, j}\, q_{Z_{z, j}}(e)
      \le \frac{C_1 M_\ell}{\lambda_\ell N}
      \le \frac{10 C_1 (\Lambda + Q)}{U^{0.2} \log U}\, D_{F_u}(e).
    \]
    Summing once per witnessed $(u, e)$ and invoking~\eqref{eq:tmt-local-key-info}
    bounds expected Case~3 counts by
    $O\bigl(\frac{C_1 (\Lambda + Q)\, m' \Gamma_F}{U^{0.2} \log U}\bigr)\,\Exp[s]$.
\end{enumerate}
Multiplying Cases~1 and~3 by $0.1 \log U - 1 \le 0.1 \log U$ and adding Case~2
gives~\eqref{eq:tmt-near-bound}.

\paragraph{Part~(3).}
Put $\widetilde{\beta}_A := b_\ell \beta_A$ in the uniform case (so
$\widetilde{\beta}_A \le B \beta_A$ in both cases, with
$q_{\widetilde{\beta}_A} = q_{\beta_A}$ when $b_\ell$ is scalar). Counted tests
with $b_\ell = 1$ (resp.\ all $b_{\ell, i} \le 1$)
without~\eqref{eq:tmt-roster-dom} follow part~(2) verbatim (contributing
$\Lambda + Q$ to $\Lambda_{\mathrm{eff}}$). For counted tests $(u, \ell)$
obeying~\eqref{eq:tmt-roster-dom} at $\mathcal{F}_{u-1}$ ($e = e_u$):
\begin{itemize}
  \item If $q_\ell(e) \le U^{0.3}/N$, Case~1 of part~(2) applies verbatim.
  \item If $q_\ell(e) > U^{0.3}/N$ and $q_{M_\ell}(e) \le q_\ell(e) / U^{0.1}$,
    then $d(q_\ell(e), q_{M_\ell}(e)) \ge (0.1 \log U - 1)\, q_\ell(e)$, and
    Case~2 of part~(2) applies verbatim (the two branches partition the tested
    $(u, \ell, e)$, so no term of $\mathcal{I}_{\mathrm{key}}$ is double-counted).
  \item Otherwise $q_\ell(e) > U^{0.3}/N$ and
    $q_{M_\ell}(e) > q_\ell(e) / U^{0.1} > U^{0.2}/N$. Put
    $R_\ell := \sum_{x \in T_\ell} m_{x, j} \ge \frac{1}{2} P^{0.1} \beta_A$, so
    $(M_\ell / \lambda_\ell) q_{M_\ell}(e) = \Lambda \widetilde{\beta}_A q_{\widetilde{\beta}_A}(e) + R_\ell q_{R_\ell}(e)$.
    \begin{enumerate}
      \item[\textup{(a)}] If the old-membership term contributes at least half,
        then by $M_\ell / \lambda_\ell \ge R_\ell \ge \frac{1}{2} P^{0.1} \beta_A$
        and $\widetilde{\beta}_A \le B \beta_A$,
        \[
          \Lambda \widetilde{\beta}_A\, q_{\widetilde{\beta}_A}(e)
          \ge \frac{M_\ell}{2 \lambda_\ell}\, q_{M_\ell}(e)
          > \frac{R_\ell\, q_\ell(e)}{2 U^{0.1}}
          \ge \frac{P^{0.1}}{4 U^{0.1} B}\,\widetilde{\beta}_A\, q_\ell(e).
        \]
        Dividing by $\Lambda \widetilde{\beta}_A q_\ell(e) > 0$ gives
        $q_{\widetilde{\beta}_A}(e) / q_\ell(e) > P^{0.1} / (4 U^{0.1} B \Lambda) \ge P^{0.04}$.
        Since $\xi \mapsto \xi - 1 - \log \xi$ increases on $[1, \infty)$ and
        $P^{0.04} \ge 2 + 0.08 \log P$,
        $d(q_\ell(e), q_{\widetilde{\beta}_A}(e)) \ge q_\ell(e)(P^{0.04} - 1 - 0.04 \log P) \ge \frac{1}{2} P^{0.04}\, q_\ell(e)$.
        Summing over $(u, \ell, e)$ bounds the expected count by
        $2 P^{-0.04}\,\mathcal{I}_{\mathrm{root}}$.
      \item[\textup{(b)}] If instead the roster term contributes at least half,
        then $R_\ell q_{R_\ell}(e) \ge \frac{1}{2} (M_\ell / \lambda_\ell) q_{M_\ell}(e) \ge \frac{1}{2} R_\ell q_{M_\ell}(e)$,
        so $R_\ell > 0$ and $q_{R_\ell}(e) > U^{0.2} / (2 N)$. Expanding
        $R_\ell = \sum_{i \in F_u} \alpha_{\ell, i}' p_i$ yields
        $0 \le \alpha_{\ell, i}' \le Q$. Convexity of $t \mapsto d(t, q_{F_u}(e))$
        and $U \ge (20 C_1)^{10}$ (so $\log(2 C_1) + 1 \le 0.1 \log U$) give
        \[
          D_{F_u}(e)
          \ge \frac{R_\ell}{Q}\, d\bigl(q_{R_\ell}(e), q_{F_u}(e)\bigr)
          \ge \frac{0.05\, R_\ell\, U^{0.2} \log U}{Q N}.
        \]
        Since $m_{z, j} \le R_\ell$, picking one witness $\ell$ per $(u, e)$
        bounds the aggregate conditional expectation at $(u, e)$ by
        $C_1 R_\ell / N \le \frac{20 C_1 Q}{U^{0.2} \log U}\, D_{F_u}(e)$.
        Summing over $(u, e)$ via~\eqref{eq:tmt-local-key-info} gives
        $O\bigl(\frac{C_1 Q\, m' \Gamma_F}{U^{0.2} \log U}\bigr)\,\Exp[s]$.
    \end{enumerate}
\end{itemize}
Multiplying the error counts by $0.1 \log U - 1 \le 0.1 \log U$ and adding
$\mathcal{I}_{\mathrm{key}}$ yields~\eqref{eq:tmt-near-bound-infl}.
\end{proof}

Next we check~\eqref{eq:tmt-roster-dom} at $\mathcal{F}_{u-1}$ \emph{before}
each key draw via simultaneous capped ratio-monitor signals, pairing the signal
vector and key draw into one composite observation so no post-signal posterior
bound is ever inferred from a pre-signal one.

\begin{lemma}[Simultaneous ratio-monitor signals and joint \texorpdfstring{$(\text{signal}, \text{key})$}{(signal, key)} draws]\label{lem:tight-simul-signals}
In the setting of Lemma~\ref{lem:tight-near-key-info}, for each actor
$x \in V$, $j \in \{2, \dots, m'\}$, and $c \in [P_s]$, let $Z_{x, c}$ be the
terminal count of members of $S$ on $x$'s interval-$j$ remote roster in color
$c$ (so $Z_{x, j} = \sum_c Z_{x, c}$), and write
$m_{x, c} := \Exp[Z_{x, c} \mid \mathcal{F}]$ at any history $\mathcal{F}$.
\begin{enumerate}
  \item \emph{(Enforcing~\eqref{eq:tmt-roster-dom} via capped ratio monitors.)}
    Attach to each $\alpha = (x, j)$ a smooth running monitor
    (Lemma~\ref{lem:tight-smooth-monitor}) with weights $(Z_{x, c})_c$,
    threshold $2 P^{-0.3}$, and bar cap $K_{\mathrm{cap}} := \lceil P^{0.5} \rceil$,
    starting at $x$'s roster cut $s_j - H_{\mathrm{int}}/2$ with
    $(B_{x, j}, \mathrm{ov}_{x, j}) := (\emptyset, 0)$ and ending upon exiting
    $x$'s interval-$j$ key/mask window (before any physical proposal at $x$).
    Whenever $c$ enters $B_{x, j}$, bar $c$ permanently for $x$ and disqualify
    any idle remote role of $x$ in color $c$ through the end of the stage. Then:
    \begin{enumerate}
      \item[\textup{(a)}] each $x \in V$ incurs at most
        $m' \lceil P^{0.5} \rceil$ monitor-barred colors across all $m'$
        intervals ($o(P / B)$ when $m' B = o(P^{0.5})$);
      \item[\textup{(b)}] under any fixed-point policy of
        Lemma~\ref{lem:tight-smooth-monitor}, the expected roster mass on
        overflowing monitors satisfies
        \begin{equation}\label{eq:tmt-mon-overflow}
          \sum_{j=2}^{m'} \sum_{x \in V}
            \Exp\bigl[Z_{x, j}\,\ind_{\mathrm{overflow}_{x, j}}\bigr]
          \le P^{-0.2} \sum_{j=2}^{m'} \sum_{x \in V} \Exp[Z_{x, j}]
          \le m' Q P^{-0.2}\,\Exp[s];
        \end{equation}
      \item[\textup{(c)}] if a label $\ell = (j, A, \mathrm{tag})$ has a
        tracked interval-$j$ remote incidence $(v, c)$ ($v \in A$) at an actor
        $x \in T_\ell$ (not necessarily $z(u)$) whose monitor $\alpha = (x, j)$
        is active and tested at $\mathcal{F}_{u-1}$, and if
        $p_v \ge P^{-0.2} \beta_A$ at $\mathcal{F}_{u-1}$ while $c$ is unbarred
        and $\mathrm{ov}_{x, j} = 0$ after that monitor step (on a
        positive-probability branch), then
        $m_{x, c} \le 2 P^{-0.3} m_{x, j}$ and hence~\eqref{eq:tmt-roster-dom}
        hold at $\mathcal{F}_{u-1}$:
        \begin{equation}\label{eq:tmt-roster-dom-check}
          \sum_{x' \in T_\ell} m_{x', j}
          \ge m_{x, j}
          \ge \frac{1}{2}\, P^{0.3}\, m_{x, c}
          \ge \frac{1}{2}\, P^{0.3}\, p_v
          \ge \frac{1}{2}\, P^{0.1}\, \beta_A.
        \end{equation}
    \end{enumerate}

  \item \emph{(Joint $(\text{signal}, \text{key})$ observation, marginal law, and chain rule.)}
    Let $\mathcal{T}$ be a finite losing tree in which, at each composite key
    node $u \in \mathcal{U}_{\mathrm{key}}$ (history $\mathcal{F}_{u-1}$,
    $z = z(u)$, $j = j(u)$), a finite set $\mathcal{M}_u$ of active monitors
    from part~(1) simultaneously emits
    $\sigma_u \in \Sigma_u := \prod_{\alpha \in \mathcal{M}_u} \mathcal{L}_{u, \alpha}^{\mathrm{mon}}$
    (every legal $\sigma \in \Sigma_u$ kept as a child $u_\sigma$), and each
    $u_\sigma$ is a key choice node keeping $\mathcal{C}(u, \sigma) \subseteq [N]$
    of size $|\mathcal{C}(u, \sigma)| \ge c_{\mathrm{key}} N$ losing keys
    (fixed $c_{\mathrm{key}} \in (0, 1]$), alongside any compatible chance,
    declaration, monitor, posterior-promotion, or simultaneous-reweighting nodes
    elsewhere in $\mathcal{T}$ (Lemmas~\ref{lem:tight-smooth-decl}
    and~\ref{lem:tight-smooth-monitor}). Then there is a joint policy $\pi^*$
    on $\mathcal{T}$ (satisfying all guarantees of
    Lemmas~\ref{lem:tight-smooth-decl} and~\ref{lem:tight-smooth-monitor}) such
    that, putting $C_1 := 1 / (c_{\mathrm{key}} \delta_{\mathrm{row}})$ (where
    rows $1, Z_{z(u), j}, Z_{F_u}$ each get weight at least
    $\delta_{\mathrm{row}} > 0$ at every $u_\sigma$, alongside finitely many
    other rows summing to $\le 1$):
    \begin{enumerate}
      \item[\textup{(a)}] at every $u \in \mathcal{U}_{\mathrm{key}}$,
        $\pi^*_{u, \mathrm{sig}}$ is the product of the independent monitor
        update laws of Lemma~\ref{lem:tight-smooth-monitor} all evaluated at
        $\mathcal{F}_{u-1}$ ($\mathrm{ref}_\alpha(u) = u$), while each
        $\pi^*_{u_\sigma}$ satisfies~\eqref{eq:twp-simul-tree} on
        $\mathcal{C}(u, \sigma)$;
      \item[\textup{(b)}] viewing $(\sigma_u, e_u)$ as one composite
        observation at $\mathcal{F}_{u-1}$, for every nonnegative terminal
        weight $W$ with row weight $\ge \delta_{\mathrm{row}}$ at all $u_\sigma$
        (in particular $1, Z_{z(u), j}, Z_{F_u}$) and
        $\mu_W := \Exp_{\pi^*}[W \mid \mathcal{F}_{u-1}] > 0$, the
        \emph{marginal} $W$-biased key law
        $q_W^{\mathrm{marg}}(e) := \Exp_{\pi^*}[W\,\ind_{\{e_u = e\}} \mid \mathcal{F}_{u-1}] / \mu_W$
        satisfies
        \begin{equation}\label{eq:tmt-marg-bound}
          q_W^{\mathrm{marg}}(e) \le \frac{C_1}{N}
          \qquad\text{for all } e \in [N];
        \end{equation}
      \item[\textup{(c)}] for any nonnegative terminal weights $W_1, W_2$ with
        positive means at $\mathcal{F}_{u-1}$ satisfying
        $\mathrm{supp}(q_{W_1}^{\mathrm{joint}}) \subseteq \mathrm{supp}(q_{W_2}^{\mathrm{joint}})$
        ($q_{W_k}^{\mathrm{joint}}$ the conditional law of $(\sigma_u, e_u)$),
        \begin{equation}\label{eq:tmt-chain-dom}
          \begin{aligned}
            \mu_{W_1}\,\mathrm{KL}\bigl(q_{W_1}^{\mathrm{marg}} \| q_{W_2}^{\mathrm{marg}}\bigr)
            &\le \mu_{W_1}\,\mathrm{KL}\bigl(q_{W_1}^{\mathrm{joint}} \| q_{W_2}^{\mathrm{joint}}\bigr) \\
            &= \mu_{W_1}\,\mathrm{KL}\bigl(q_{W_1}^{\mathrm{sig}} \| q_{W_2}^{\mathrm{sig}}\bigr) \\
            &\quad + \sum_{\sigma :\, \pi^*_{u, \mathrm{sig}}(\sigma) > 0}
                 \pi^*_{u, \mathrm{sig}}(\sigma)\,\mu_{W_1}(\sigma)\,
                 \mathrm{KL}\bigl(q_{W_1 \mid \sigma} \| q_{W_2 \mid \sigma}\bigr);
          \end{aligned}
        \end{equation}
      \item[\textup{(d)}] hence, running Lemma~\ref{lem:tight-near-key-info}(2)--(3)
        with $q^{\mathrm{marg}}$ at $\mathcal{F}_{u-1}$, with $\mathcal{E}(u, \ell)$
        computed from the \emph{pre-observation} tuple lists at $\mathcal{F}_{u-1}$
        (keeping tuples even if $\sigma_u$ bars one of their roles, as barring
        creates no new old colors), and with~\eqref{eq:tmt-roster-dom} verified
        at $\mathcal{F}_{u-1}$ via part~\textup{(1c)}, the resulting
        $\mathcal{I}_{\mathrm{key}}^{\mathrm{marg}}$,
        $\mathcal{I}_{\mathrm{root}}^{\mathrm{marg}}$, and
        $\sum_e D_{F_u}^{\mathrm{marg}}(e)$ are bounded above by their two-step
        (and joint-observation) counterparts in $\mathcal{T}$.
    \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).}
Item~\textup{(a)} follows by summing Lemma~\ref{lem:tight-smooth-monitor}(1)
over $j \in \{2, \dots, m'\}$, and~\eqref{eq:tmt-mon-overflow} by
summing~\eqref{eq:ta-overflow} of Lemma~\ref{lem:tight-smooth-monitor}(3) over
all $(x, j)$ and applying~\eqref{eq:tmt-roster-sum}. For~\textup{(c)}, since
$(v, c)$ lies on $x$'s fixed interval-$j$ remote roster,
$\ind_{\{v \in S\}} \le Z_{x, c}$, so $m_{x, c} \ge p_v$ at $\mathcal{F}_{u-1}$.
If $m_{x, j} = 0$, then $0 \le P^{-0.2} \beta_A \le p_v \le m_{x, c} \le m_{x, j} = 0$
(by hypothesis), so $p_v = m_{x, c} = \beta_A = 0$ and the bounds hold immediately
(since $m_{x', j} \ge 0$). Otherwise $m_{x, j} > 0$; since the post-monitor continuation with $c \notin B'$ and $\mathrm{ov}' = 0$
has positive probability, Lemma~\ref{lem:tight-smooth-monitor}(2a) gives
$m_{x, c} \le 2 P^{-0.3} m_{x, j}$ at $\mathrm{ref}_\alpha(u) = u$,
yielding~\eqref{eq:tmt-roster-dom-check}.

\paragraph{Part~(2).}
Each composite node $u$ is a single joint monitor node of
Lemma~\ref{lem:tight-smooth-monitor} (product of smoothed pushforward maps for
$\alpha \in \mathcal{M}_u$ with common reference $\mathrm{ref}_\alpha(u) = u$),
and each $u_\sigma$ is a simultaneous-reweighting node of
Lemma~\ref{lem:tight-smooth-decl}(iv) with
$N_{u_\sigma} = |\mathcal{C}(u, \sigma)| \ge c_{\mathrm{key}} N$. Thus
Lemmas~\ref{lem:tight-smooth-decl} and~\ref{lem:tight-smooth-monitor} (via
Brouwer's fixed-point theorem, Lemma~\ref{rem:tp-brouwer}, and
Lemma~\ref{lem:tight-simul-reweight}(2)) yield $\pi^*$ satisfying~\textup{(a)}
(in the smoothing limit, $\mathrm{ref}_\alpha(u) = u$ is unaffected and the
closed inequalities~\eqref{eq:twp-simul-tree} are preserved).

For~\textup{(b)}, set
$w_\sigma := \pi^*_{u, \mathrm{sig}}(\sigma)\,\Exp_{\pi^*}[W \mid u_\sigma] \ge 0$,
so $\sum_\sigma w_\sigma = \mu_W > 0$. Whenever $w_\sigma > 0$,
\eqref{eq:twp-simul-tree} gives, for every $e \in \mathcal{C}(u, \sigma)$,
\[
  \Exp_{\pi^*}\bigl[W\,\ind_{\{e_u = e\}} \mid u_\sigma\bigr]
  = \pi^*_{u_\sigma, e}\,\Exp_{\pi^*}[W \mid u_\sigma, e_u = e]
  \le \frac{1}{|\mathcal{C}(u, \sigma)|\,\delta_{\mathrm{row}}}\,
      \Exp_{\pi^*}[W \mid u_\sigma]
  \le \frac{C_1}{N}\,\Exp_{\pi^*}[W \mid u_\sigma],
\]
and $0$ for $e \notin \mathcal{C}(u, \sigma)$. Averaging gives
$q_W^{\mathrm{marg}}(e) = \sum_{\sigma :\, w_\sigma > 0} (w_\sigma / \mu_W)\, q_{W \mid \sigma}(e) \le C_1 / N$,
proving~\eqref{eq:tmt-marg-bound}.

For~\textup{(c)}, expanding $\mathrm{KL}(q_{W_1}^{\mathrm{joint}} \| q_{W_2}^{\mathrm{joint}})$
by the chain rule in $(e, \sigma)$ order and dropping the nonnegative
conditional KL gives the inequality in~\eqref{eq:tmt-chain-dom}; expanding in
$(\sigma, e)$ order and using
$\mu_{W_1} q_{W_1}^{\mathrm{sig}}(\sigma) = \pi^*_{u, \mathrm{sig}}(\sigma)\,\mu_{W_1}(\sigma)$
(terms with $\mu_{W_1}(\sigma) = 0$ contribute $0$) gives the equality.

For~\textup{(d)}, collapse each pair $(u, u_\sigma)$ into one composite node
outputting $(\sigma_u, e_u)$ at $\mathcal{F}_{u-1}$. Since $\sigma_u$ changes
no earlier-interval edges, Lemma~\ref{lem:tight-near-key-info}(1) applies to
the collapsed tree. Applying~\eqref{eq:tmt-chain-dom} to
$(\ind_\ell, W_\ell)$, $(\ind_\ell, B_A)$ (or $(\ind_\ell, \widetilde{B}_A)$),
and $(\ind_{\{i \in S\}}, Z_{F_u})$ (summed over $i \in F_u$) dominates
$\mathcal{I}_{\mathrm{key}}^{\mathrm{marg}}$,
$\mathcal{I}_{\mathrm{root}}^{\mathrm{marg}}$, and
$\sum_e D_{F_u}^{\mathrm{marg}}(e)$ by their joint and two-step counterparts.
Moreover, part~\textup{(1c)} checks~\eqref{eq:tmt-roster-dom} predictably at
$\mathcal{F}_{u-1}$, and using the pre-observation tuple list makes
$\mathcal{E}(u, \ell)$ $\mathcal{F}_{u-1}$-measurable while still containing
every permitting key of a surviving tuple (barring creates no new old colors),
with counting event contained in $\{\ell \text{ and } e_u = e\}$ (conditional
probability $p_\ell q_\ell^{\mathrm{marg}}(e)$). Thus the proof of
Lemma~\ref{lem:tight-near-key-info}(2)--(3) runs verbatim on $q^{\mathrm{marg}}$
with~\eqref{eq:tmt-marg-bound} supplying~\eqref{eq:tmt-key-row-bounds}.
\end{proof}

Finally, we record post-mask gate activation installing weight $P_S$ on gated
movement colors \emph{after} interval-$j$ key/mask draws finish (leaving
Lemma~\ref{lem:tight-near-key-info} unaffected), bound its potential jump, and
charge the resulting gate sums at later movement proposals.

\begin{lemma}[Post-mask gate activation, potential jump, and gate-sum charging]\label{lem:tight-post-mask-gate}
Work in an interval $j \in \{2, \dots, m'\}$ on $\mathcal{T}$ (arbitrary law
$\Prb$, settled-state increasing-cutoff-order convention of
Section~\ref{subsec:tmt-chrono-kl}). Let $S_{\mathrm{col}}$ be a prescribed color
domain of size $P_S := |S_{\mathrm{col}}| \ge 1$ (e.g.\ $P_S = P$ for the full
palette, or a slice as in Lemma~\ref{lem:tight-smooth-decl}(1)). For $y \in V$
and $c \in S_{\mathrm{col}}$, let $Z_{y, c}$ be the terminal count of members of
$S$ on $y$'s interval-$j$ remote roster in color $c$, with
$Z_{y, j} \ge \sum_{c \in S_{\mathrm{col}}} Z_{y, c}$ and
$m_{y, j}(t) := \Exp[Z_{y, j} \mid \mathcal{F}_t]$.

Fix cutoffs $r_{\mathrm{act}} < r_{\mathrm{test}} < s_j$ in interval $j$'s
inactive prelude, above all interval-$j$ key/mask cuts by more than
$\Delta_{\mathrm{blk}}$~\eqref{eq:tmt-delta-blk}, with
$r_{\mathrm{test}} - r_{\mathrm{act}} > \Delta_{\mathrm{blk}}$ and
$s_j - r_{\mathrm{test}} > \Delta_{\mathrm{blk}}$. For
$A \in \mathcal{P}_{j-1}^{\mathrm{int}}$ ($z = \min A$), let $\tau = \tau_z$ be
the stopping time when $r_z$ first reaches $r_{\mathrm{act}}$; for $y \in V$,
let $t_y$ be when $r_y$ first reaches $r_{\mathrm{test}}$ ($\infty$ if never
reached). By cut separation and increasing cutoff order, whenever an active
$\ell = (j, A, \mathrm{tag})$ reaches $\tau$ and $y \in T_\ell$, all
interval-$j$ key/mask cuts of $T_\ell$ strictly precede $\tau$, we have
$\tau \le t_y$, and both precede every interval-$j$ physical proposal at $y$.

Fix $\kappa' \ge 1$ (canonically $\kappa' = C B^{0.0001}$ or $\kappa' = 2\theta$
from Lemma~\ref{lem:tight-smooth-decl}(1)--(2)). For each $y$ and
$c \in S_{\mathrm{col}}$, let $D_{y, c}$ be an observed pass event
($D_{y, c} \cap \{t_y = k\} \in \mathcal{F}_k$ for all $k$; $D_{y, c} = \emptyset$
if $t_y = \infty$ or the check is skipped/unfinished) obeying
\begin{equation}\label{eq:tmt-gate-pass}
  P_S\,\Exp[Z_{y, c} \mid \mathcal{F}_{t_y}] \le \kappa'\, m_{y, j}(t_y)
  \qquad\text{on } D_{y, c},
\end{equation}
and set $D_{y, c}^{(\tau)} := D_{y, c} \cap \{\tau \le t_y < \infty\}$. At
$\tau$, suppose an active $\ell = (j, A, \mathrm{tag})$ has
$W_\ell \ge \sum_{y \in T_\ell} Z_{y, j}$ (e.g.\
$M_\ell \ge \lambda_\ell(\Lambda \beta_A + \sum_{y \in T_\ell} m_{y, j})$,
$\lambda_\ell \ge 1$) and a predictable set $\mathcal{R}_\ell$ of at most
$Q |A|$ tracked continuing roles $(y, c)$ with $y \in T_\ell$,
$c \in S_{\mathrm{col}}$ eligible for movement comparisons. Add to $W_\ell$ the
terminal weights $P_S\, Z_{y, c}\,\ind_{D_{y, c}^{(\tau)}}$ for
$(y, c) \in \mathcal{R}_\ell$ (carried forward with updated conditional means,
and discarded via Lemma~\ref{lem:tight-pot-step}(4) at the end of interval $j$
after any transition comparisons). Then:
\begin{enumerate}
  \item \emph{(Stopping-time tower bound.)} For every $(y, c) \in \mathcal{R}_\ell$,
    on $\{\tau < \infty\}$ (conditioning solely on $\mathcal{F}_\tau$, not on
    $\ell$),
    \begin{equation}\label{eq:tmt-gate-tower}
      P_S\,\Exp\bigl[Z_{y, c}\,\ind_{D_{y, c}^{(\tau)}} \mid \mathcal{F}_\tau\bigr]
      \le \kappa'\,\Exp[Z_{y, j} \mid \mathcal{F}_\tau]
      = \kappa'\, m_{y, j}(\tau).
    \end{equation}
    Moreover, at any subsequent $\mathcal{F}_t$ ($t \ge t_y$) where
    $D_{y, c}^{(\tau)}$ holds, this added weight has conditional expectation
    $P_S\,\Exp[Z_{y, c} \mid \mathcal{F}_t]$.

  \item \emph{(Activation potential jump.)} Whenever $p_\ell(\tau) > 0$, the
    increase in $\Psi_\ell$ at $\tau$ is at most
    \begin{equation}\label{eq:tmt-gate-jump}
      p_\ell(\tau) \log\bigl(1 + \kappa' Q |A|\bigr)
    \end{equation}
    (at most $(0.0001 + o(1))\, p_\ell(\tau) \log B$ when
    $\kappa' \le C B^{0.0001}$ and $Q |A| = B^{o(1)}$; the same tower bound with
    $\kappa' = O(1)$ applies before key/mask choices for labels outside
    $\mathcal{L}_{\mathrm{near}}$, provided these $P_S$-weighted terms are
    excluded whenever Lemma~\ref{lem:tight-near-key-info}'s large-query bound is
    invoked).

  \item \emph{(Gate-sum bound and near-score absorption.)} Consider a later
    interval-$j$ physical movement proposal $t$ at $y$ with offered menu
    $D \subseteq S_{\mathrm{col}}$, and let $\mathcal{L}_{\mathrm{act}}(t)$ be
    the active labels $\ell$ that received the gate activation above
    ($\tau_\ell < t$, $t_y \le t - 1$). Put
    \[
      k_{\ell, y}(D)
      := \bigl|\bigl\{c \in D : (y, c) \in \mathcal{R}_\ell
         \text{ and } D_{y, c}^{(\tau_\ell)} \text{ holds}\bigr\}\bigr|.
    \]
    Assume on every leaf and every $c \in D$ that at most $Z_{y, c}$ realized
    labels $\ell \in \mathcal{L}_{\mathrm{act}}(t)$ satisfy
    $(y, c) \in \mathcal{R}_\ell$ (automatic from block disjointness and
    Lemma~\ref{lem:tight-path-concat}). Then (omitting zero-denominator terms,
    which have $p_\ell = 0$)
    \begin{equation}\label{eq:tmt-gate-sum}
      \sum_{\ell \in \mathcal{L}_{\mathrm{act}}(t)}
        \frac{p_\ell\, k_{\ell, y}(D)}{M_\ell}
      \le \frac{|D|}{P_S}
    \end{equation}
    ($O(1/B)$ when $|D| = O(P_S / B)$). In particular, if proposal $t$ pairs
    $y$ with a recipient $x$ and adds $Z_{x, j+1}$ via
    Lemma~\ref{lem:tight-pot-step}(2) whenever $c \in D$ satisfies
    $(y, c) \in \mathcal{R}_\ell$ and $D_{y, c}^{(\tau_\ell)}$, with
    $q_{Z_{x, j+1}}(c) \le C_{\mathrm{rec}} B / P_S$ and
    $|D| \le C_{\mathrm{menu}} P_S / B$, the total net addition
    cost~\eqref{eq:tmt-add-cost} over all $\ell \in \mathcal{L}_{\mathrm{act}}(t)$
    and $c \in D$ is at most $(C_{\mathrm{rec}} C_{\mathrm{menu}} / P_S)\, m_{x, j+1}$
    (summing to $O(m' Q)\,\Exp[s]$ when each recipient $x$ has $O(P_S)$
    proposals per interval). Finally, if only labels counted by
    $b_{\mathrm{near}}$ receive this activation (one registration bit) and
    Lemma~\ref{lem:tight-near-key-info}(2)--(3) holds at $U$ with
    $\mathcal{I}_{\mathrm{key}} \le E_0 + \log(1 + \kappa' Q M_S)\,\Exp[b_{\mathrm{near}}]$,
    then
    \begin{equation}\label{eq:tmt-gate-absorb}
      \bigl(0.1 \log U - 1 - \log(1 + \kappa' Q M_S)\bigr)\,\Exp[b_{\mathrm{near}}]
      \le E_0 + o(\Exp[s]);
    \end{equation}
    when $U = \sqrt{B}$, $\kappa' = C B^{0.0001}$, and $Q M_S = B^{o(1)}$, this
    gives $0.048 (\log B)\,\Exp[b_{\mathrm{near}}] \le E_0 + o(\Exp[s])$ for
    large $X$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).}
Fix any atom $G$ of $\mathcal{F}_\tau$ in $\{\tau < \infty\}$ with
$\Prb(G) > 0$. For every integer $k \ge 0$, both
$G \cap \{\tau \le k\}$ and $D_{y, c} \cap \{t_y = k\}$ lie in $\mathcal{F}_k$,
so $E_k := G \cap \{\tau \le k\} \cap \{t_y = k\} \cap D_{y, c} \in \mathcal{F}_k$.
By disjointness of $\{t_y = k\}$, the tower property on each $E_k$,
\eqref{eq:tmt-gate-pass}, and $Z_{y, j} \ge 0$,
\begin{align*}
  \Exp\bigl[P_S Z_{y, c}\,\ind_{D_{y, c}^{(\tau)}}\,\ind_G\bigr]
  &= \sum_{k=0}^\infty \Exp\bigl[P_S Z_{y, c}\,\ind_{E_k}\bigr]
   \le \sum_{k=0}^\infty \Exp\bigl[\kappa' m_{y, j}(k)\,\ind_{E_k}\bigr] \\
  &\le \kappa' \sum_{k=0}^\infty
       \Exp\bigl[m_{y, j}(k)\,\ind_{G \cap \{\tau \le k\} \cap \{t_y = k\}}\bigr] \\
  &= \kappa' \sum_{k=0}^\infty
       \Exp\bigl[Z_{y, j}\,\ind_{G \cap \{\tau \le k\} \cap \{t_y = k\}}\bigr]
   \le \kappa'\,\Exp[Z_{y, j}\,\ind_G].
\end{align*}
Dividing by $\Prb(G)$ gives~\eqref{eq:tmt-gate-tower}. Requiring $\tau \le t_y$
makes~\eqref{eq:tmt-gate-tower} hold unconditionally on $\ell$ (even on paths
with $t_y < \tau$), while by cut separation and increasing cutoff order, every
path where $\ell$ holds has $\tau \le t_y$ whenever $t_y < \infty$, so
$D_{y, c}^{(\tau)} = D_{y, c}$ there (under Lemma~\ref{lem:tight-smooth-decl},
\eqref{eq:tmt-gate-tower} matches~\eqref{eq:ta-tower} with $\kappa' = 2\theta$).
At any $\mathcal{F}_t$ ($t \ge t_y$) where $D_{y, c}^{(\tau)}$ holds,
$\ind_{D_{y, c}^{(\tau)}}$ is $\mathcal{F}_t$-measurable and equals $1$, giving
the second claim.

\paragraph{Part~(2).}
Let $q_{\ell, y} := |\{c \in S_{\mathrm{col}} : (y, c) \in \mathcal{R}_\ell\}| \le Q |A|$.
By part~(1) and $\sum_{y \in T_\ell} m_{y, j}(\tau) \le M_\ell(\tau)$
($M_\ell(\tau) \ge \beta_A(\tau) \ge p_\ell(\tau) > 0$), the expected weight
added to $M_\ell(\tau)$ is at most
\[
  \sum_{(y, c) \in \mathcal{R}_\ell} \kappa'\, m_{y, j}(\tau)
  = \kappa' \sum_{y \in T_\ell} q_{\ell, y}\, m_{y, j}(\tau)
  \le \kappa' Q |A|\, M_\ell(\tau),
\]
multiplying $M_\ell$ by at most $1 + \kappa' Q |A|$ and giving~\eqref{eq:tmt-gate-jump}
(the parenthetical clauses follow immediately).

\paragraph{Part~(3).}
At proposal $t$ (history $\mathcal{F}_{t-1}$, $t_y \le t - 1$), put
$m_{y, c} := \Exp[Z_{y, c} \mid \mathcal{F}_{t-1}]$. For each
$\ell \in \mathcal{L}_{\mathrm{act}}(t)$ ($p_\ell > 0$) and $c \in D$ with
$(y, c) \in \mathcal{R}_\ell$ and $D_{y, c}^{(\tau_\ell)}$, part~(1) gives
$M_\ell \ge P_S m_{y, c}$, while
$\sum_{\ell' :\, (y, c) \in \mathcal{R}_{\ell'}} \ind_{\ell'} \le Z_{y, c}$
gives $m_{y, c} \ge p_\ell > 0$. Swapping sums (noting $m_{y, c} = 0$ leaves the
inner sum empty),
\[
  \sum_{\ell \in \mathcal{L}_{\mathrm{act}}(t)}
    \frac{p_\ell\, k_{\ell, y}(D)}{M_\ell}
  = \sum_{c \in D}
    \sum_{\substack{\ell \in \mathcal{L}_{\mathrm{act}}(t) \\
                    (y, c) \in \mathcal{R}_\ell,\; D_{y, c}^{(\tau_\ell)},\; p_\ell > 0}}
      \frac{p_\ell}{M_\ell}
  \le \sum_{\substack{c \in D \\ m_{y, c} > 0}}
      \frac{1}{P_S m_{y, c}}
      \sum_{\substack{\ell \in \mathcal{L}_{\mathrm{act}}(t) \\
                      (y, c) \in \mathcal{R}_\ell}} p_\ell
  \le \frac{|D|}{P_S},
\]
proving~\eqref{eq:tmt-gate-sum}. Substituting
$q_{Z_{x, j+1}}(c) \le C_{\mathrm{rec}} B / P_S$ into~\eqref{eq:tmt-add-cost}
and using~\eqref{eq:tmt-gate-sum} bounds the net addition cost by
\[
  \frac{C_{\mathrm{rec}} B}{P_S}\, m_{x, j+1}
    \sum_{\ell \in \mathcal{L}_{\mathrm{act}}(t)}
      \frac{p_\ell\, k_{\ell, y}(D)}{M_\ell}
  \le \frac{C_{\mathrm{rec}} B |D|}{P_S^2}\, m_{x, j+1}
  \le \frac{C_{\mathrm{rec}} C_{\mathrm{menu}}}{P_S}\, m_{x, j+1}.
\]
Summing over interval-$j$ proposals and taking expectations ($O(P_S)$ proposals
per recipient $x$) gives $O(Q)\,\Exp[s]$ per interval
by~\eqref{eq:tmt-roster-sum}, hence $O(m' Q)\,\Exp[s]$ overall. Finally, when
only labels counted by $b_{\mathrm{near}}$ activate, taking expectations
of~\eqref{eq:tmt-gate-jump} ($|A| \le M_S$, replacing $p_\ell(\tau)$ by
$\ind_\ell$ via $\mathcal{F}_\tau$-measurability) bounds total activation cost
by $\log(1 + \kappa' Q M_S)\,\Exp[b_{\mathrm{near}}]$. Combining with
$(0.1 \log U - 1)\,\Exp[b_{\mathrm{near}}] \le \mathcal{I}_{\mathrm{key}} + o(\Exp[s])$
(no physical term consumes $\mathcal{I}_{\mathrm{key}}$ since key draws precede
$\tau$) gives~\eqref{eq:tmt-gate-absorb}; for $U = \sqrt{B}$,
$\kappa' = C B^{0.0001}$, and $Q M_S = B^{o(1)}$, the coefficient is
$(0.05 - 0.0001 - o(1)) \log B \ge 0.048 \log B$ for large $X$.
\end{proof}

\section{Short star grids and observation ordering}
\label{sec:tight-short-grids}

This section builds the shared two-grid architecture and modular all-set excess
closure for all arriving copies of pre-insertion rank gap
$\lambda < g_0 := \lceil J/100 \rceil$ (including ties). Two mechanisms yield
the optimal adaptive bound of Part~IV. First, we decouple the header-and-mask
block width $W_0 = q J_0 / \sigma$ from the subdivision width $D = \pi q$ for a
power-of-two parameter $\sigma \ge 1$ (covering both $\sigma = O(1)$ and slowly
growing $\sigma$), extending the long procedure and upper short pool uniformly
across $2 \le a \le X^{\delta_1}$ ($\delta_1 = 10^{-300}$). Second, we avoid any
deterministic remote-pair short-cycle girth test---whose $O(Y \log_2 a)$
exponent cost cannot be absorbed at $a = X^{\delta_1}$ or $\sigma = O(1)$---and
instead accept any plug-in small-set bound $b \le C_{\mathrm{sm}}(a + 1)s$ on
blocks of size at most $(m')^2$, parameterized by an arbitrary lower-pool slot
count $m'$ (serving both $m' = m$ and $m' = K_* m$ in
Sections~\ref{sec:tight-active-periods}--\ref{sec:tight-main}). Throughout, no
lower-pool dyad schedule is fixed; schedule-dependent bounds enter solely
through the palette size $P$, slice sizes, and tree-size ceiling $D_0$.

\paragraph{Standing parameters and conventions.}
Under the Part~IV standing conventions (Section~\ref{subsec:ov-adaptive}
and~\eqref{eq:adv-params}, supplying $X, J, Y, Z$ with $2^{J-2} < X \le 2^{J-1}$,
so $2^J < 4X$, plus $\Pow$ and $\ln$) and the shared physical rank clock of
Section~\ref{sec:adv-closure} (Algorithm~\ref{alg:adv-clock},
Lemma~\ref{lem:adv-clock}), fix vertex and arboricity ceilings $n \ge 2$ and $a$
satisfying
\begin{equation}\label{eq:tsg-standing}
  2 \le a \le X^{\delta_1},
  \qquad
  \delta_1 := 10^{-300}.
\end{equation}
Write $\Pow_\le(x) := 2^{\lfloor \log_2 x \rfloor}$ for $x \ge 1$; here we round
$q$ upward and set the power-of-two baseline scales
\begin{equation}\label{eq:tsg-scales}
  q := \Pow\!\left(\sqrt{X/J}\right),
  \qquad
  J_0 := \Pow(J),
  \qquad
  T := \Pow\!\left(X^{0.08}\right),
\end{equation}
so $q \in [\sqrt{X/J}, 2\sqrt{X/J})$, $J_0 \in [J, 2J)$, and
$T \in [X^{0.08}, 2X^{0.08})$. Set $g_0 := \lceil J/100 \rceil$,
$\mathcal{G} := \{1, 2, 4, \dots\} \cap [1, g_0)$, and
$g_{\max} := \max \mathcal{G}$ (nonempty for large $X$; since
$g_{\max} \in \Z$ satisfies $g_{\max} < \lceil J/100 \rceil$, we have
$g_{\max} < J/100$ and $2^{g_{\max}} < 2^{J/100} < (4X)^{0.01}$). For a local
color-tree collection $\mathcal{C}$ and $S \subseteq V$, put
$\excop_{\mathcal{C}}(S) := \sum_{c \in \mathcal{C}} \sum_T (|T \cap S| - 1)_+$
(or $\excop(S)$ when $\mathcal{C}$ is clear). All rank grids align at rank~$0$;
a \emph{rank interval} of length $\ell \in \Z_{\ge 1}$ is
$[a_0, a_0 + \ell) \cap \Z$. Every threshold for sufficiently large $X$ depends
only on the explicitly fixed preceding parameters and any specified $o(1)$
rates, never on $n$, $a$, or the input.

\paragraph{Organization.}
Section~\ref{subsec:tsg-long} defines the two stage grids, common headers,
routing cascade, and decoupled long procedure (Lemma~\ref{lem:tight-long-grid}).
Section~\ref{subsec:tsg-upper} splits the dyads at $G$ and handles the upper
short pool (Lemma~\ref{lem:tight-upper-short}). Section~\ref{subsec:tsg-rights}
specifies the lower-pool boundary strips, fine-boundary votes, roster cuts, and
$B^5$-sized personal list (Lemma~\ref{lem:tight-short-rights}).
Section~\ref{subsec:tsg-obs} establishes the observation-cut schedule, cleanup
execution, earlier-ball guard, and slot counts (Lemma~\ref{lem:tight-obs-order}).
Section~\ref{subsec:tsg-closure} proves the five girth-free deterministic
filters, plug-in lower-pool closure, and full small-gap assembly
(Theorem~\ref{thm:tight-short-closure}).

\subsection{Two rank grids, common headers, and the long procedure}
\label{subsec:tsg-long}

\paragraph{Dyad incidences, weighted issues, and permanent links.}
Assign each arriving physical copy $e = xy$ with
$\lambda := |r_x^{\mathrm{pre}} - r_y^{\mathrm{pre}}| < g_0$ to the unique dyad
$g \in \mathcal{G}$ with $g \le \lambda < 2g$ if $\lambda \ge 1$, and $g := 1$
if $\lambda = 0$ (a tie). Orient $e$ as $x \to y$ with
$r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}}$, breaking ties by vertex order
$x < y$; call $x$ the \emph{issuer} (transmitter) and $y$ the \emph{receiver}.
While all arrivals have endpoints strictly below $r_{\mathrm{cap}} := 4X$
(until $r_{\max} = 4X$), three deterministic bounds hold at every vertex $v$:
\begin{enumerate}
  \item \emph{Per-rank dyad incidences:} for each $g \in \mathcal{G}$ and
    integer rank $r < 4X$, at most $64 a \cdot 2^{2g}$ incident dyad-$g$ copies
    arrive with $r_v^{\mathrm{pre}} = r$ by Lemma~\ref{lem:adv-clock}(5), since
    $|r_z^{\mathrm{pre}} - r| < 2g$.
  \item \emph{Weighted interval issues:} on any
    $[a_0, a_0 + \ell) \subseteq [0, 4X)$ ($\ell \in \Z_{\ge 1}$),
    $\sum_e g_e \le 128 a \ell$ over all small-gap copies $e = v \to y$ issued
    by $v$ with $r_v^{\mathrm{pre}}, r_y^{\mathrm{pre}} \in [a_0, a_0 + \ell)$.
    Indeed, each copy with $\lambda \ge 1$ crosses the $g_e$ boundaries
    $r_v^{\mathrm{pre}} + 1, \dots, r_v^{\mathrm{pre}} + g_e \in \{a_0 + 1, \dots, a_0 + \ell - 1\}$,
    each receiving at most $64a$ copies with $r_v < b \le r_y$
    (Lemma~\ref{lem:adv-clock}(2)), contributing at most $64 a (\ell - 1)$. Each
    tie ($\lambda = 0$, $g_e = 1$) at rank $r \in [a_0, a_0 + \ell)$ satisfies
    $r_y \ge r = r_v$ at the last instant before $v$ leaves rank $r$ (rank
    monotonicity), contributing~$1$ to $\Lambda_v / w_v \le 64a$
    (Lemma~\ref{lem:adv-clock}(1)); summing over all $\ell$ ranks adds at most
    $64 a \ell$, totaling at most $128 a \ell$.
  \item \emph{Total small-gap degree and rank links:} by
    Lemma~\ref{lem:adv-clock}(5b) with $H = g_0 < J/100 + 1$, every vertex is
    incident to at most
    $64 a (4X + 1) 2^{g_0} \le 128 X^{\delta_1}(4X + 1)(4X)^{0.01} < X^2$
    small-gap copies (for large $X$). Placing a permanent undirected rank link
    $|r_x - r_y| \le 100J$ on every small-gap copy costs rank volume at most
    $2^{1 - 100J} X^2 F = o(F)$ by Lemma~\ref{lem:adv-clock}(4c).
\end{enumerate}

\paragraph{Grid lengths, stage systems, and routing.}
Let $\sigma \ge 1$ be any power of two with $\sigma \le J_0^9$ (covering fixed
$\sigma = O(1)$ and all polylogarithmic powers of two up to $J_0^9$, including
$\sigma \le \sqrt{J_0 / C_0}$). Set $\pi := J_0^{-8}$ and define the aligned
power-of-two lengths
\begin{equation}\label{eq:tsg-lengths}
  W := q J_0 T,
  \quad
  W_0 := \frac{q J_0}{\sigma},
  \quad
  D := \pi q,
  \quad
  h_g := D\, 2^{-3g},
  \quad
  h'_g := \frac{h_g}{g\, 2^{2g}}
  \quad (g \in \mathcal{G}),
\end{equation}
and $h_{\min} := \min_{g \in \mathcal{G}} h'_g = h'_{g_{\max}}$. Define the
block, position, and subdivision-exposure parameters
\begin{equation}\label{eq:tsg-counts}
  n_B := \frac{W}{W_0} = T \sigma,
  \qquad
  N_B := \frac{W_0}{D} \sum_{g \in \mathcal{G}} 2^{3g},
  \qquad
  s_{\mathrm{pos}} := n_B N_B = \frac{W}{D} \sum_{g \in \mathcal{G}} 2^{3g},
  \qquad
  A := \frac{\pi W}{D} = T J_0.
\end{equation}
Thus each $W_0$-block has $W_0 / D = J_0^9 / \sigma$ subdivisions of width $D$;
$N_B$ and $s_{\mathrm{pos}}$ count the $h_g$-intervals (across $g \in \mathcal{G}$)
in one $W_0$-block and in one $W$-stage, respectively.

Run two concurrent Mode~I stage systems on the shared physical rank clock
(Section~\ref{sec:adv-closure}, Lemmas~\ref{lem:adv-departure}--\ref{lem:adv-volume}),
each with trailing overlap $\ell := 100J$, constant departure prices
($R_\delta = 1$, $\beta_i = 0$), departure-floor demands at nominal stage
bottoms, capacities $M_{\mathrm{st}, i} = \min(n, \lfloor 4n\, 2^{-h_{\mathrm{st}, i}} \rfloor)$
per~\eqref{eq:adv-capacities}, mandatory cap departure at
$h_{\mathrm{st}, i+1} + 100J$, ordinary largest departure maximizers with
first-departure freeze and Hall designations, $16a$ private crossing colors per
lower stage (mandatory departure on the $16a$-th use), and disjoint real-color
inventories for even and odd stage parities:
\begin{itemize}
  \item \emph{Long-stage system:} spacing $W$, count $k_L := \lceil 4X / W \rceil$,
    per-parity excess target $L := \lceil C_L a T \rceil$, and departure price
    $\delta_L := C_{\delta, L} L$ (fixed $C_L \ge 1$, $C_{\delta, L} := 8$;
    $t_0 := \lceil L / J^5 \rceil$, $b_{\mathrm{om}} := \lceil L / J^3 \rceil$).
  \item \emph{Short-stage system:} spacing $W_0$, count $k_s := \lceil 4X / W_0 \rceil$,
    and departure price $\delta_s := C_{\delta, s} a$ (fixed $C_{\delta, s} \ge 1$,
    chosen in Theorem~\ref{thm:tight-short-closure} after all short-stage excess
    constants).
\end{itemize}
Partition each long stage into $n_B = T \sigma$ aligned $W_0$-blocks (even once
$T \ge 2$), assigning even and odd block parities disjoint long-stage
inventories so each parity has $n_B / 2$ active $W_0$-blocks separated by full
inactive $W_0$-blocks.

\paragraph{Common \texorpdfstring{$W_0$}{W0}-block headers.}
Set $D_{\mathrm{hdr}} := \lceil 500 J s_{\mathrm{pos}} \rceil$ and give each
vertex $v$ a \emph{single} permanent header $\mathrm{hdr}_b(v)$ per $W_0$-block
$b$, shared by the long procedure and both short-procedure pools. When $v$ first
becomes eligible for block $b$---after cleanup settles once $v$ reaches
$\mathrm{bot}(b)$ and finishes admission into the enclosing long and short
stages (waiting if a prior short departure forced the next floor or if admission
lies in the initial $100J$ overlap)---set $\mathrm{hdr}_b(v)$ to the least
positive integer absent among block-$b$ headers already assigned to vertices
within $D_{\mathrm{hdr}}$ physical edges of $v$ in the earlier
parity-$(b \bmod 2)$ long-stage main graph of that long stage (breaking
simultaneous assignments in fixed deterministic vertex order). Skipping past
block $b$ during cleanup licenses no proposal in $b$. Since small-gap degree is
at most $X^2$, every header has binary length
\begin{equation}\label{eq:tsg-hdrbits}
  L_{\mathrm{bit}}
  := \Bigl\lceil \log_2\bigl(2 + (X^2 + 1)^{D_{\mathrm{hdr}}}\bigr) \Bigr\rceil
  = O\bigl(J^2 s_{\mathrm{pos}}\bigr).
\end{equation}

Algorithm~\ref{alg:tsg-cascade} dispatches each small-gap copy $e = x \to y$
(dyad $g$). Because $h_{\min} \mid h'_g \mid h_g \mid D \mid W_0 \mid W$, every
nominal stage boundary lies in $h_{\min}\Z$, so Line~\ref{line:tsg-strip} strips
all $100J$ overlaps. Every copy reaching Line~\ref{line:tsg-dispatch} thus has
both endpoints strictly inside the nominal range of a common long stage,
$W_0$-block $b$, $D$-subdivision, $h_g$-interval, and $h'_g$-interval, both
admitted with finalized headers $\mathrm{hdr}_b(x), \mathrm{hdr}_b(y)$.

\begin{algbox}{alg:tsg-cascade}{Per-arrival dispatch for small-gap copies ($\lambda < g_0$)}
\AlgInput{Arriving copy $e = xy$ with $\lambda = |r_x^{\mathrm{pre}} - r_y^{\mathrm{pre}}| < g_0$, oriented $x \to y$ ($r_x^{\mathrm{pre}} < r_y^{\mathrm{pre}}$, or $x < y$ if $\lambda = 0$) in dyad $g \in \mathcal{G}$.}
\AlgState{Long- and short-stage memberships (spacings $W, W_0$, overlap $100J$); finalized $W_0$-block headers $\mathrm{hdr}_b(\cdot)$; private crossing palettes ($16a$ per lower stage); strip-boundary matching reserve; long- and short-stage main inventories.}
\AlgRuleSep
\AlgLine{\kw{if} $x$ and $y$ lie in different long stages \kw{then} assign the first unused private crossing color of the lower long stage (mandatory departure on the $16a$-th use)\label{line:tsg-xlong}}
\AlgLine{\kw{else if} $x$ and $y$ lie in different short stages \kw{then} assign the first unused private crossing color of the lower short stage (mandatory departure on the $16a$-th use)\label{line:tsg-xshort}}
\AlgLine{\kw{else if} $\min\bigl\{\operatorname{dist}(r_x^{\mathrm{pre}}, h_{\min}\Z),\, \operatorname{dist}(r_y^{\mathrm{pre}}, h_{\min}\Z)\bigr\} \le 200J$ \kw{then} assign $e$ to the short-stage strip-boundary matching reserve\label{line:tsg-strip}}
\AlgLine{\kw{else} \AlgComment{common long stage, $W_0$-block $b$, $D$-subdivision, $h_g$- and $h'_g$-intervals}\label{line:tsg-dispatch}}
\begin{algblock}
  \AlgLine{\kw{if} $\mathrm{hdr}_b(x) = \mathrm{hdr}_b(y)$ \kw{then} route $e$ to the decoupled long procedure (parity $b \bmod 2$)\label{line:tsg-tolong}}
  \AlgLine{\kw{else} \kw{if} $g > G$ \kw{then} route $e$ to the upper short pool (Lemma~\ref{lem:tight-upper-short})\label{line:tsg-toup}}
  \AlgLine{\kw{else} check lower-pool microinterval/fine strips (Lemma~\ref{lem:tight-short-rights}) and route $e$ to the lower short pool\label{line:tsg-tolo}}
\end{algblock}
\AlgLine{insert $e$ and permanent link $|r_x - r_y| \le 100J$ into the physical rank process; execute cleanup, vote resolutions, rank cuts, departure updates, header assignments, and observation cutoffs\label{line:tsg-cleanup}}
\end{algbox}

\paragraph{The decoupled long procedure.}
Fix one long-stage parity and one $W_0$-block parity with real-color inventory
$[P_L]$, $P_L := \lceil C_P^{\mathrm{long}} a q \rceil$ ($4 P_L$ colors across
all four parity pairs; $C_P^{\mathrm{long}} \ge 1$ chosen last). We run a
matching, voting, and reverse-addressed queue mechanism decoupling the
$W_0$-block (mask, header, rank-cut record) from the $D$-subdivision (issues,
cooldowns, returns):
\begin{enumerate}
  \item \emph{Block masks:} each active $W_0$-block $b$ carries one static mask
    $A_b \subseteq [P_L]$ of density $\pi = J_0^{-8}$, shared across all
    $W_0 / D = J_0^9 / \sigma$ subdivisions and all $g \in \mathcal{G}$ in $b$,
    placed into $[P_L]$ via Lemma~\ref{lem:adv-ovl-inventory} across the
    pairwise disjoint stages of this stage parity.
  \item \emph{Matching, cross-dyad freeze, and $D$-subdivision cooldown:}
    on an equal-header copy $x \to y$ of dyad $g$ in $h_g$-interval $I$ inside
    $D$-subdivision $U \subseteq b$, color $c \in A_b$ may be offered only if
    $x, y$ are distinct unbarred, unfrozen eligible owners of distinct local
    color-$c$ trees with no prior participation in $c$ during $I$. Selecting $c$
    merges the trees and freezes the merged tree across \emph{all} dyads until
    the first of $x, y$ crosses $\mathrm{top}(I)$ in the unit-step rank order of
    Algorithm~\ref{alg:adv-clock}; that first crosser remains sole owner, the
    loser is permanently barred from $c$ for the long stage, and if $x$ wins,
    $x$ is barred from both issuing and receiving $c$ through the end of $U$.
  \item \emph{Inactive-block rank cuts and frozen future-mask vetoes:} before
    each active $W_0$-block $b$ after the first, place a permanent rank cut
    $\gamma_b$ at a dedicated integer level in
    $[\mathrm{bot}(b) - \frac{5}{8} W_0, \mathrm{bot}(b) - \frac{3}{8} W_0]$
    disjoint from all other cuts, applying Lemma~\ref{lem:adv-rankcut} ($t = 1$,
    $\Delta_\gamma = 0$) to the parity's true color trees at threshold $L$ and
    fixed multiplier $C_{\mathrm{cut}} > 0$. Permanently bar each $v$ from its
    earlier-peer set $P_b(v)$, forbid earlier-block proposals on trees already
    meeting $\gamma_b$, and update retained losses from $S_1(v) := \varnothing$
    by
    \begin{equation}\label{eq:tsg-long-rec}
      S_{b'}(v) := \bigl(S_b(v) \cup F_b(v)\bigr) \cap P_{b'}(v),
    \end{equation}
    where $F_b(v)$ is the set of colors in which $v$ suffers a permanent vote
    loss in block $b$. At the start of active block $b$, freeze for all of $b$
    the veto excluding at $v$ every color in any later active mask $A_{b'}$
    ($b' > b$) with $|S_b(v) \cap A_{b'}| \ge t_0$, plus the cross-stage veto of
    Lemma~\ref{lem:adv-ovl-inventory}(2) (splitting each $A_b$ into at most four
    pieces of size in $[p_0, 2p_0]$, $p_0 := \lfloor \pi P_L / 2 \rfloor$).
  \item \emph{Subdivision-indexed queue and stop:} run the discounted transfer
    queue of Lemma~\ref{lem:adv-queues} (emitting $g$ unit letters $c$ to every
    member of $x$'s old color-$c$ tree on an issue $x \to y$ of dyad $g$, and
    zero on a free return $y \to x$ when $x$ wins) with $\phi \equiv 1$,
    $h_z \equiv h_0$, and
    \begin{equation}\label{eq:tsg-long-qparams}
      \begin{gathered}
        M_{\mathrm{core}} := \lceil X^2 \rceil, \quad
        s_{\mathrm{core}} := \lceil X^2 \rceil, \quad
        h_0 := \lceil C_h A \rceil, \quad
        B_q := 64 h_0, \\
        A_q := \lceil C_A g_{\max} \rceil, \quad
        D_q := \bigl\lceil C_D g_{\max}\bigl(A + (b_{\mathrm{om}} + 1)J\bigr)\bigr\rceil,
      \end{gathered}
    \end{equation}
    terminal tag $(x, c, \iota)$ where
    $\iota \in \{1, \dots, 2 s_{\mathrm{pos}} + 1\}$ counts chronological
    visits of a member's holder to $x$ in color $c$,
    $H_w := 2 g_{\max} s_{\mathrm{pos}}$,
    $U_{\mathrm{serv}} := 2 s_{\mathrm{pos}} P_L$, and paid-list cap
    $N_{\mathrm{paid}} := (1 + \lfloor \log_2 H_w \rfloor)\, M_{\mathrm{core}} (2 s_{\mathrm{core}} U_{\mathrm{serv}} + 1)^{b_{\mathrm{om}} + 1}$.
    Stop the parity trial immediately upon any first violation of
    $\excop_{\mathrm{par}}(S) \le L |S|$ or paid-list overflow past
    $N_{\mathrm{paid}}$; otherwise choose uniformly at random from the surviving
    options in $A_b$.
\end{enumerate}

\begin{lemma}[Two grids, strip degree, and decoupled long-stage bound]
\label{lem:tight-long-grid}
Assume~\eqref{eq:tsg-standing} on the shared physical rank process, fix any
rank-volume share $\gamma_{\mathrm{sg}} \in (0, 1/8]$, and let $\sigma \ge 1$ be
any power of two with $\sigma \le J_0^9$ (including $\sigma = O(1)$,
$\Pow(\sqrt{Y})$, or $\Pow(\sqrt{Z})$). Fix absolute constants in the
non-circular order: $C_h := 2$, $C_A, C_D \ge 1$ sufficiently large,
$C_{\mathrm{cut}} := \lceil 16 / \gamma_{\mathrm{sg}} \rceil$,
$C_{\mathrm{hm}} \ge 1$ sufficiently large (after $C_{\mathrm{cut}}$),
$C_L \ge 1$ sufficiently large (independent of $C_{\delta, L}, C_P^{\mathrm{long}}$),
$C_{\delta, L} := 8$, and $C_P^{\mathrm{long}} \ge 1$ sufficiently large (after
$C_L$). Then, for all sufficiently large $X$ (uniformly in $a, \sigma$):
\begin{enumerate}
  \item \emph{(Grid divisibility, counts, and strip reserve degree.)}
    We have $h_{\min} \mid h'_g \mid h_g \mid D \mid W_0 \mid W$,
    $h_{\min} \ge X^{0.43} \gg 200J$, $D \ge X^{0.48}$, $k_L = O(q / T)$,
    $k_s = O(q \sigma)$, $N_B \le X^{0.032}$, $s_{\mathrm{pos}} \le X^{0.12}$,
    $A = T J_0$, $a N_B = o(t_0)$, and $L_{\mathrm{bit}} = O(J^2 X^{0.12})$.
    In every short stage, each vertex has at most
    $O(a J^{10} g_{\max} 2^{7 g_{\max}}) = o(aq)$ incident copies diverted at
    Line~\ref{line:tsg-strip} of Algorithm~\ref{alg:tsg-cascade}, and all $100J$
    overlap strips are removed.
  \item \emph{(Static block masks and per-subdivision menus.)}
    There exist deterministic static masks $\{A_b\}$ in $[P_L]$ such that:
    \textup{(a)}~$\frac{1}{2}\pi P_L \le |A_b| \le 2\pi P_L$ and
    $|A_b \cap A_{b'}| \le 2\pi^2 P_L$ for $b \neq b'$;
    \textup{(b)}~each $c \in [P_L]$ belongs to at most $\pi n_B \le 2\pi n_B$
    active $W_0$-blocks of a parity, hence at most $2A$ permitted
    $D$-subdivisions; and \textup{(c)}~every $S \subseteq [P_L]$ with
    $|S| \le B_{\mathrm{rec}} := (C_{\mathrm{cut}} + 3)L$ satisfies
    $|S \cap A_b| \ge t_0$ for at most
    $K_{\mathrm{hm}} := \lceil C_{\mathrm{hm}} J^6 / \ln J \rceil$ active
    blocks $b$. Before a stop, every equal-header proposal in block $b$ retains
    a menu of size at least
    $p_* := \frac{1}{4}\pi P_L = \Omega(C_P^{\mathrm{long}} a \pi q)$, and under
    uniform choice the cumulative weighted issuing probability at any site $x$,
    color $c$, and single $D$-subdivision $U$ obeys
    \begin{equation}\label{eq:tsg-long-wsum}
      \sum_{\text{issues } e \text{ at } x \text{ in } U} g_e\, p_{e, c}
      \le \frac{1}{64}.
    \end{equation}
  \item \emph{(Long all-set excess, legality, budget, and rank volume.)}
    Against every deterministic adaptive adversary and every concurrent
    rank-compatible collection of procedures maintaining $r_{\max} < 4X$, every
    long-stage parity trial obeys $\excop_{\mathrm{par}}(S) \le L |S|$ for all
    $S \subseteq V$ and all prefixes (so
    $\excop_{\mathrm{long}}(S) \le 2 L |S| = \frac{1}{4}\delta_L |S|$ across
    both block parities), and suffers no paid-list or excess stop across all
    $2 k_L$ parity instances except with probability at most $2^{-\Omega(X)}$.
    Every long-stage color (including all $16a k_L$ private crossing colors)
    remains a global forest; the total long-stage palette has size
    $4 P_L + 16 a k_L = O(aq)$; each vertex loses at most $\delta_L = O(aT)$
    long-stage designations per transition ($O(aq)$ overall); and all permanent
    small-gap rank links, long-stage block rank cuts, and long-stage departure
    floors incur combined non-physical rank volume at most
    $\frac{1}{2}\gamma_{\mathrm{sg}} F$ at every frozen-completed state.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1): Grid scales, counts, and strip reserve.}
All factors in~\eqref{eq:tsg-lengths} are powers of two. Since
$2^{5 g_{\max}} < (4X)^{0.05}$, $g_{\max} < J/100$, and $J_0^{-8} \ge (2J)^{-8}$,
\[
  h_{\min}
  = \frac{q J_0^{-8}}{g_{\max} 2^{5 g_{\max}}}
  \ge \frac{\sqrt{X/J}}{(2J)^8 \cdot J \cdot (4X)^{0.05}}
  = X^{0.45 - o(1)}
  \ge X^{0.43} \gg 200J,
\]
and $D = q J_0^{-8} \ge X^{0.48}$ for large $X$. Since
$1 \le \sigma \le J_0^9$ and $T \ge 2$, both $W_0 / D = J_0^9 / \sigma$ and
$n_B = W / W_0 = T \sigma$ (even) are integer powers of two, so
$h_{\min} \mid h'_g \mid h_g \mid D \mid W_0 \mid W$. Also
$q J_0 \ge \sqrt{XJ} \ge X/q$, giving $k_L \le 5 q / T = O(q / T)$ and
$k_s \le 5 q \sigma = O(q \sigma)$. Using
$\sum_{g \in \mathcal{G}} 2^{3g} < 2 \cdot 2^{3 g_{\max}} < 2 (4X)^{0.03}$ and
$\sigma \ge 1$,
\[
  N_B \le J_0^9 \sum_{g \in \mathcal{G}} 2^{3g}
  \le 2 (2J)^9 (4X)^{0.03} \le X^{0.032},
  \qquad
  s_{\mathrm{pos}} = T \sigma N_B
  \le 4 X^{0.08} (2J)^9 (4X)^{0.03} \le X^{0.12}
\]
uniformly in $\sigma \in [1, J_0^9]$. Hence $A = \pi n_B (W_0 / D) = T J_0$,
$a N_B \le a X^{0.032} = o(a X^{0.08} / J^5) = o(t_0)$, and
$L_{\mathrm{bit}} = O(J^2 X^{0.12})$ by~\eqref{eq:tsg-hdrbits}.

For any copy $e = xy$ diverted at Line~\ref{line:tsg-strip}, since
$\lambda < g_0 < 2J$, both endpoints lie within $202J$ of some
$b_0 \in h_{\min}\Z$ ($\le 405J$ ranks per boundary). Each short stage
$[i W_0, (i+1) W_0 + 100J)$ contains at most $2 + W_0 / h_{\min}$ multiples of
$h_{\min}$ within distance $202J$, with
$W_0 / h_{\min} = (J_0^9 / \sigma) g_{\max} 2^{5 g_{\max}} \le (2J)^9 g_{\max} 2^{5 g_{\max}}$.
By Lemma~\ref{lem:adv-clock}(5) ($H = g_0 \le 2 g_{\max}$), each rank contributes
at most $64 a \cdot 2^{2 g_{\max}}$ incident small-gap copies at $v$, giving
strip-reserve degree
$O(a J^{10} g_{\max} 2^{7 g_{\max}}) = a \cdot O(X^{0.07 + o(1)}) = o(aq)$.
Since $i W, i W_0 \in h_{\min}\Z$, all $100J$ overlaps are diverted.

\paragraph{Part~(2): Static masks, earlier-peer records, and menus.}
We have $P_L = \lceil C_P^{\mathrm{long}} a q \rceil \le X^{0.51} \le X$,
$\pi P_L \ge C_P^{\mathrm{long}} a D \ge X^{0.48}$, $\pi^2 P_L \ge X^{0.46}$,
and $n_B = T \sigma \le T J_0^9 \le X^{0.09} \le X$. Including each $(b, c)$
independently with probability $\pi = J_0^{-8}$ over the $n_B / 2$ active
$W_0$-blocks gives $\pi (n_B / 2) = \frac{1}{2} T \sigma J_0^{-8} \ge \frac{1}{2} X^{0.08} (2J)^{-8} \gg J$.
By Chernoff bounds (Section~\ref{sec:adv-masks-queues}), (a) fails with
probability $o(1)$, and each $c \in [P_L]$ lies in at most $\pi n_B \le 2\pi n_B$
active blocks---hence at most $\pi n_B (W_0 / D) = A \le 2A$ permitted
$D$-subdivisions---with failure probability $P_L \exp(-\pi n_B / 6) = o(1)$,
proving~(b). For~(c), put $C_3^{\mathrm{rec}} := C_{\mathrm{cut}} + 3$; for any
$S \subseteq [P_L]$ with $|S| \le B_{\mathrm{rec}} = C_3^{\mathrm{rec}} L$ and
active block $b$, $|S \cap A_b|$ is dominated by $\mathrm{Bin}(B_{\mathrm{rec}}, \pi)$
of mean $\mu \le C_3^{\mathrm{rec}} L / J^8$. Since
$t_0 / \mu \ge J^3 / C_3^{\mathrm{rec}}$,
$\Prb[|S \cap A_b| \ge t_0] \le (\mathrm{e}\mu / t_0)^{t_0} \le \exp(-2 t_0 \ln J)$.
By independence across $k := K_{\mathrm{hm}}$ blocks and
$(P_L + 1)^{B_{\mathrm{rec}}} n_B^k \le \exp(C_3^{\mathrm{rec}} L J + k J)$,
setting $C_{\mathrm{hm}} := C_3^{\mathrm{rec}} + 1$ gives
$2 k t_0 \ln J \ge 2 C_{\mathrm{hm}} L J > C_3^{\mathrm{rec}} L J + k J$, so
a union bound yields failure probability $o(1)$ and a deterministic $\{A_b\}$.
Moreover, $P_L \le X$ meets Lemma~\ref{lem:adv-ovl-inventory}(1) across the
$k_L / 2$ disjoint stages of one parity: $p_0 = \lfloor \pi P_L / 2 \rfloor$,
$|\mathcal{F}| \le 4 k_L n_B \le X^2$, and
$p_0^2 / P_L = \Omega(\pi^2 P_L) \ge X^{0.45} \gg J$.

Before an excess stop, each active block $b$ has $N_B$ interval tops
$\mathrm{top}(I)$, each causing at most $64a$ permanent vote losses at $v$
(Lemma~\ref{lem:adv-clock}(2)), so $|F_b(v)| \le 64 a N_B$. By
Lemma~\ref{lem:adv-rankcut}(2a) ($t = 1$, $\Delta_\gamma = 0$),
$|S_b(v)| \le |P_b(v)| \le (C_{\mathrm{cut}} + 2)L + 1 \le B_{\mathrm{rec}}$.
Induction on $b$ via~\eqref{eq:tsg-long-rec} gives
$|S_b(v) \cap A_{b^*}| \le t_0 + 64 a N_B = O(L / J^5)$ for every active
$b^* \ge b$: if $|S_b(v) \cap A_{b^*}| \ge t_0$, the frozen veto forces
$F_b(v) \cap A_{b^*} = \varnothing$; otherwise $F_b(v)$ adds at most $64 a N_B$,
and intersecting with $P_{b'}(v)$ only shrinks the set. Next, if at its first
participation in active block $b$, vertex $v$ is represented in $c \in A_b$ by
an initial actor $x \neq v$, then $c \in F_{b_0}(v)$ for some earlier active
block $b_0 < b$. Each resolved vote pushes the active owner strictly past
$\mathrm{top}(I)$, so $v$'s color-$c$ trace visits each $(g, I)$ at most once
with at most one issue and one free return ($\le s_{\mathrm{pos}} \le 2 s_{\mathrm{pos}}$
physical steps). Thus $|r_v - r_x| \le 200 J s_{\mathrm{pos}} \le 200 J X^{0.12} \ll W_0$,
so $v$ has already crossed every intervening cut $\gamma_{b_1}$
($b_0 < b_1 \le b$). At each $\gamma_{b_1}$, the surviving actor ($\neq v$)
already lay in $v$'s $c$-tree when $v$ crossed $\gamma_{b_1}$ (no earlier-block
merger uses a tree meeting $\gamma_{b_1}$, and pending votes elect existing
contenders), so $c \in P_{b_1}(v)$ and hence $c \in S_b(v)$
by~\eqref{eq:tsg-long-rec}.

Now bound exclusions from $A_b$ ($|A_b| \ge \frac{1}{2}\pi P_L$) at an
equal-header proposal $x \to y$ in $D$-subdivision $U \subseteq b$ ($x, y$ in
the same $h_{\min}$-cell):
\begin{itemize}
  \item \emph{Cross-stage veto and prior misses:}
    Lemma~\ref{lem:adv-ovl-inventory}(2) ($h_{\mathrm{ovl}} = 0$,
    $D_* = \delta_L = O(C_L a T)$, $M_* \le k_L \delta_L = O(C_L a q)$,
    $C_2 := 100 C_1$) vetoes $\le \frac{1}{100}|A_b|$ per endpoint and bounds
    prior misses per piece by
    $D_* \log_2 |\mathcal{F}| + \frac{2 C_2}{\ln 2}(p_0 / P_L) M_* = O(C_L a T J) + O(C_2 C_L / C_P^{\mathrm{long}}) p_0 \le \frac{1}{100} p_0$
    for $C_P^{\mathrm{long}}$ large after $C_L$ (as $a T J = o(a \pi q) = o(p_0)$),
    totaling $\le \frac{4}{100}|A_b|$.
  \item \emph{Frozen future-mask veto:} $\le 2 K_{\mathrm{hm}} \cdot 2\pi^2 P_L = O((J^6 / \ln J) J^{-8}) \pi P_L = o(\pi P_L)$
    across both endpoints by~(a) and~(c).
  \item \emph{Permanent stage bars and departure veto:} vote losses,
    earlier-peer bars, and the singleton departure veto
    (Lemma~\ref{lem:adv-departure}(1)) total at most
    $2(64 a s_{\mathrm{pos}} + n_B B_{\mathrm{rec}} + \delta_L) = O(a J^9 X^{0.16}) = o(\pi P_L)$.
  \item \emph{Temporary issuer-winner bars:} every active cooldown at $x$ or $y$
    came from an issue by that vertex in $U$, giving $\le 128 a D$ per endpoint
    by the weighted issue bound ($g \ge 1$).
  \item \emph{Current matching and pending pairs:} for each $g' \in \mathcal{G}$,
    let $I_{g'} \subseteq U$ be the $h_{g'}$-interval containing $x, y$. Any
    matched or pending dyad-$g'$ color at $x$ comes from a dyad-$g'$ copy
    incident to $x$ in $I_{g'}$ (earlier pending pairs resolved once $x$ reached
    $\mathrm{bot}(I_{g'})$), removing at most
    $\sum_{g' \in \mathcal{G}} 64 a h_{g'} 2^{2 g'} = 64 a D \sum_{g' \in \mathcal{G}} 2^{-g'} < 64 a D$
    colors per endpoint.
\end{itemize}
Taking $C_P^{\mathrm{long}} \ge 2^{16}$ (and large after $C_L$) bounds all
$O(a D)$ terms by $\frac{1}{100}\pi P_L$ (as $\pi P_L \ge C_P^{\mathrm{long}} a D$),
leaving at least $p_* = \frac{1}{4}\pi P_L$ colors. Under uniform choice,
$p_{e, c} \le 1 / p_*$ on every issue $e$ of $x$ in $U$, so
$\sum_e g_e p_{e, c} \le 128 a D / p_* \le 512 / C_P^{\mathrm{long}} \le 1/64$,
proving~\eqref{eq:tsg-long-wsum}.

\paragraph{Part~(3a): \texorpdfstring{$W_0$}{W0}-block-batched small-set excess.}
Before an excess stop, we show that every $S$ with $|S| \le \lceil X^3 \rceil$
satisfies $\excop_{\mathrm{par}}(S) = O(a + J(t_0 + a N_B))|S| = O(L / J^4)|S|$.
Concatenating paths on $T \cap S$ across mergers in each color yields
$\excop_{\mathrm{par}}(S)$ joining edges of per-color degree $\le 2$, batched by
active $W_0$-block $b$; let $G_-$ be the edges from strictly earlier active
blocks, and set $R_* := \lceil 16 \log_2(2 \lceil X^3 \rceil + 2) \rceil \le 50 J$.
Because ranks are monotone and trees meeting $\gamma_b$ are barred from earlier
blocks, no acting tree returns to a lower $W_0$-block. For a block-$b$ joining
edge $vw$ in color $c$, define $v$'s \emph{initial actor} as the actor of $v$'s
earlier-block color-$c$ tree at its first participation in block $b$.

If $v_1, v_2 \in S$ satisfy $\operatorname{dist}_{G_-}(v_1, v_2) \le 2 R_*$ and
their block-$b$ initial actors $x_1, x_2$ (in any colors $c_1, c_2$) share
$\mathrm{hdr}_b(x_1) = \mathrm{hdr}_b(x_2)$, then $x_1 = x_2$. Indeed, each
$G_-$-edge expands into $\le 4 s_{\mathrm{pos}} + 1$ earlier-block physical
edges (two traces plus the merging edge), and each path $v_i \to x_i$ uses
$\le 2 s_{\mathrm{pos}}$, giving a walk from $x_1$ to $x_2$ of at most
$2 R_*(4 s_{\mathrm{pos}} + 1) + 4 s_{\mathrm{pos}} \le 500 J s_{\mathrm{pos}} = D_{\mathrm{hdr}}$
earlier-block physical edges. Assume without loss of generality that $x_2$
chose $\mathrm{hdr}_b(x_2)$ no earlier than $x_1$ (at a settled cleanup with
$r_{x_2} \ge \mathrm{bot}(b)$). Every edge of this walk was already present:
otherwise the near endpoint $u$ of the first missing edge from $x_2$ would obey
$|r_u - r_{x_2}| \le 100 J D_{\mathrm{hdr}} = O(J^2 s_{\mathrm{pos}}) = o(W_0)$,
placing $u$ past the preceding inactive block and above all earlier active
blocks (and for the first active block, $G_-$ is empty). Thus the header rule
forbids $x_1 \neq x_2$. Since every block-$b$ merger requires equal headers and
each actor keeps one header throughout block $b$, transitivity implies equal
headers for any two initial parts uniting in color $c$ during block $b$. Hence:
\textup{(i)}~every block-$b$ joining edge $vw$ has
$\operatorname{dist}_{G_-}(v, w) > 2 R_*$; and \textup{(ii)}~for any $w$ equal
to its own initial actor and any $z \in S$, all $v \in B_{R_*}^{G_-}(z)$ joined
to $w$ in block $b$ share one initial actor $x$.

Call an endpoint $v$ of a block-$b$ joining edge in color $c$ \emph{light} if
its initial actor differs from $v$ (so $c \in S_b(v) \cap A_b$, $\le t_0 + 64 a N_B$
colors by Part~(2)) or $c \in F_b(v)$ ($\le 64 a N_B$ colors), giving at most
$2(t_0 + 128 a N_B)$ light incidences at $v$ in block $b$. If an initial actor
$u$ has $c \notin F_b(u)$, then $u$ stays sole eligible owner of its color-$c$
tree throughout block $b$: pending mergers freeze the tree across all dyads
until $u$ wins, and later $D$-subdivision reuses never replace $u$. Hence any
block-$b$ merger of distinct earlier-block color-$c$ trees with initial actors
$x \neq w$ and $c \notin F_b(x) \cup F_b(w)$ is triggered by a direct physical
copy between $x$ and $w$. Thus edges with neither endpoint light number at most
$a |S|$ (by arboricity). Applying Lemma~\ref{lem:adv-reference} at radius $R_*$
to the $W_0$-block-batched graph retains each remaining edge
($\mathrm{ref}(v) = \mathrm{ref}(w)$ after block $b$) with probability
$\ge 1/2$, and by~\textup{(i)} at least one endpoint gains a new reference in
block $b$. A light endpoint's new reference receives $\le 2(t_0 + 128 a N_B)$
edges. If only nonlight $w$ gains new reference $z$ while light $v$ already
held $z$, all such $v$ lie in $B_{R_*}^{G_-}(z)$ and share one initial actor
$x \neq w$ by~\textup{(ii)}; each color $c$ uniting $x$'s part with $w$ has
either $c \in F_b(x)$ ($\le 64 a N_B$) or a direct $xw$ copy ($\le a$),
charging $\le 2(a + 64 a N_B)$ edges to $(w, z)$. Because each vertex acquires
at most $1 + \ln |S| = O(J)$ references in expectation
(Lemma~\ref{lem:adv-reference}(2)), doubling gives
$\excop_{\mathrm{par}}(S) \le a |S| + O(J(t_0 + a N_B))|S| = O(L / J^4)|S|$.
In particular, no $M_{\mathrm{core}} = \lceil X^2 \rceil$ distinct vertices can
share trees in $b_{\mathrm{om}} + 1$ colors before an excess stop, else this set
$S$ has $|S| = M_{\mathrm{core}} \le \lceil X^3 \rceil$ and
$\excop_{\mathrm{par}}(S) \ge (b_{\mathrm{om}} + 1)(|S| - 1) > O(L / J^4)|S|$.

\paragraph{Part~(3b): Subdivision-indexed queues and paid-list tail.}
By Part~(2b), each $c \in [P_L]$ has at most $2A$ permitted $D$-subdivisions in
the parity. Within each, the post-win cooldown bars a winning issuer on both
roles for the rest of that subdivision, so each issuer issues $c$ at most once
and each trace makes at most one free return (its last step) there. Encoding a
color-$c$ trace segment of charged weight $\le d$ chronologically across the
$\le 2A$ permitted subdivisions---one $1$-bit free-return flag per subdivision,
then per charged issue a $1$-bit prefix, $g$ in unary ($g + 1$ bits), and its
$3g$-bit $h_g$-interval index ($D / h_g = 2^{3g}$; $4g + 2 \le 6g$ bits), plus
a $0$-bit terminator---gives a prefix-free reverse code of length $\le 4A + 6d$
that uniquely recovers the starting holder from the ending holder at any prefix
(including during a pending vote), reversing through active subdivisions via the
unique flagged return per subdivision and unique issuer per $h_g$-matching.

All parameters in~\eqref{eq:tsg-long-qparams} are at most $X$ for large $X$
(with $P_L \le X$, $H_w \le 2 J X^{0.12} \le X^{0.13}$, $L = O(a T) \le X^{0.09}$,
$U_{\mathrm{serv}} = 2 s_{\mathrm{pos}} P_L \le X^{0.64} \le X^2$), so
$\log_2(2 s_{\mathrm{core}} U_{\mathrm{serv}} + 1) \le 5 J$ and
$\log_2(2 + N_{\mathrm{paid}}) \le 6(b_{\mathrm{om}} + 1)J$, independently of
$C_L, C_P^{\mathrm{long}}$. Each member registers at most once per terminal tag
$(x, c, \iota)$, and Lemma~\ref{lem:adv-queues}(1) at cutoff $2 B_q$ bounds the
invisible colors ($q_c \ge 2 B_q$) per vertex by
\[
  b_{\mathrm{inv}}
  = O\bigl((b_{\mathrm{om}} + 1)J + A_q J + D_q / B_q\bigr)
  = O\!\left(g_{\max} J + \frac{g_{\max}(A + (b_{\mathrm{om}} + 1)J)}{A}
             + (b_{\mathrm{om}} + 1)J\right)
  = o(L).
\]

On a first paid-list overflow at $(x, c, \iota)$ before or tied with an excess
stop, pigeonholing into a dyadic range $[d_0, 2 d_0)$ ($d_0 = 2^j B_q$) and
applying Lemma~\ref{lem:adv-queues}(2) with the $(M_{\mathrm{core}}, b_{\mathrm{om}})$
bound of Part~(3a) gives $s_{\mathrm{core}} = \lceil X^2 \rceil$ paid
registrations $\mathcal{S}$ and a deleted color set $F_{\mathrm{del}}$
($|F_{\mathrm{del}}| \le b_{\mathrm{om}}$) with pairwise disjoint remaining
donor service draws across $\rho \in \mathcal{S}$. By the reverse code, each
registration's chronological ordinal takes $O(d_0 + A + (b_{\mathrm{om}} + 1)J)$
bits and predictably identifies its member $v_\rho$. For each
$\rho \in \mathcal{S}$, choose integers $t_{\rho, d} \in [1, n_{\rho, d} - h_0]$
($d \notin F_{\mathrm{del}} \cup \{c\}$) summing to $A_q d_0 + D_q$
via~\eqref{eq:queue-pay}, and set
$q'_{\rho, d} := t_{\rho, d} + h_0 - g_{\max} \ge t_{\rho, d} + \frac{1}{2} h_0$
(starting strictly after $\rho$'s registration draw, accounting for any partial
boundary draw of weight $< g_{\max}$). Track each donor trajectory $(\rho, d)$
until it collects at least $q'_{\rho, d}$ unit letters in color $d$, setting
$Y_t := (g_t / g_{\max})\ind_{\{\text{draw } t \text{ advances some active } (\rho, d)\}} \in [0, 1]$.
By disjointness, $\sum_t Y_t \ge g_{\max}^{-1} \sum_{\rho, d} q'_{\rho, d}$.
Before reaching $q'_{\rho, d}$, $(\rho, d)$ makes $\le q'_{\rho, d} - 1$
charged issues, enters $\le 2A$ permitted $D$-subdivisions, and makes $\le 2A$
free returns---at most $q'_{\rho, d} + g_{\max} + 4A + 1$ distinct
(holder, subdivision) pairs (including a final partial-unit draw of weight
$\le g_{\max}$). Since $h_0 \ge 2A$, $q'_{\rho, d} \ge 1.9 A \gg g_{\max}$, so
$q'_{\rho, d} + g_{\max} + 4A + 1 \le 4 q'_{\rho, d}$.
Summing~\eqref{eq:tsg-long-wsum} bounds the predictable exposure of $(\rho, d)$
by $(q'_{\rho, d} + g_{\max} + 4A + 1)/(64 g_{\max}) \le q'_{\rho, d}/(16 g_{\max})$.
Notice mask independence across subdivisions inside a $W_0$-block is never used:
Lemma~\ref{lem:adv-moment}(2) at $\theta = 2$ gives witness probability at most
\[
  \exp\!\left(\frac{1}{16 g_{\max}} \sum_{\rho, d} q'_{\rho, d}\right)
  2^{-\frac{1}{g_{\max}} \sum_{\rho, d} q'_{\rho, d}}
  \le 2^{-\frac{h_0}{4 g_{\max}} K_{\mathrm{traj}}
         - \frac{A_q d_0 + D_q}{2 g_{\max}} s_{\mathrm{core}}},
\]
for $K_{\mathrm{traj}}$ donor trajectories. Since $h_0 / g_{\max} \ge 200 T \gg J$
covers the $O(J)$ bits per $(d, t_{\rho, d})$, taking $C_A, C_D$ large pays the
$O(s_{\mathrm{core}}(d_0 + A + (b_{\mathrm{om}} + 1)J))$ ordinal-list bits and
the $O(X)$ bits specifying $(x, c, \iota, d_0)$, giving overflow probability
$2^{-\Omega(s_{\mathrm{core}} A)} \le 2^{-\Omega(X)}$. Before overflow, every
vertex's permanent visible list has length $N_0$ with
$\log_2(2 N_0) = O(A + (b_{\mathrm{om}} + 1)J) = O(TJ + L / J^2)$, independently
of $C_L, C_P^{\mathrm{long}}$.

\paragraph{Part~(3c): Higher-moment discovery for \texorpdfstring{$2 \le a \le X^{\delta_1}$}{2 <= a <= X^{delta_1}} and closure.}
By~\eqref{eq:adv-descriptions}, there are at most $2^{B_0 l + B_1 s'}$
discovery descriptions $(l, u)$ ($s' := l + u$) with $B_0 := X$ and
$B_1 := C_{\mathrm{list}}(A + (b_{\mathrm{om}} + 1)J)$ ($C_{\mathrm{list}}$
independent of $C_L, C_P^{\mathrm{long}}$). For a fixed description, an offline
outdegree-$a$ orientation gives at most $a s'$ direct draws (tail already
discovered). A remaining draw (tail $z$ undiscovered) hits in color $c$ only if
some already-discovered $v \neq z$ lies in $z$'s old color-$c$ tree ($v$ lost a
vote in $c$); summing over $\le s'$ discovered vertices, $\le 64 a s_{\mathrm{pos}}$
vote losses each, $\le 2 s_{\mathrm{pos}} + 1$ successive holders $z$, and
$\le a$ outgoing draws per $z$ (each picking $c$ with probability $\le 1 / p_*$)
gives
\[
  \sum_{t \text{ rem.}} f_t
  \le O\!\left(\frac{a^2 s_{\mathrm{pos}}^2}{p_*}\right) s'
  = O\!\left(\frac{a s_{\mathrm{pos}}^2}{\pi q}\right) s'
  \le O\!\left(X^{\delta_1 + 0.24 - 0.5} J^{8.5}\right) s'
  \le X^{-0.2} s'.
\]
Apply the general bound~\eqref{eq:adv-higher-hit} of
Lemma~\ref{lem:adv-higher-hit} with $\beta := X^{-0.2}$, $\tau := X^{-0.1}$,
and $M := X^{0.05}$. Then $\beta / \tau = X^{-0.1} = o(1)$,
$(M - 1)(a \tau + \beta) \le X^{-0.05 + \delta_1} + X^{-0.15} = o(1)$ uniformly
for $2 \le a \le X^{\delta_1}$, and $\ln M = 0.05 \ln X = \Theta(J)$, so every
description $(l, u)$ up to the stop records at most $A_0 l + A_1 u$ hits except
with probability $\le 2^{-3X}$, where
$A_0 = C_{\mathrm{hit}}(X / J + a + B_1 / J)$,
$A_1 = C_{\mathrm{hit}}(a + B_1 / J)$, and
$B_1 / J = O(T + b_{\mathrm{om}} + 1) = O(T + L / J^3)$ ($C_{\mathrm{hit}}$
absolute). On this good event, Lemma~\ref{lem:adv-discovery} at
$t = \lceil X^3 \rceil$ (with $D_s = O(L / J^4)$, $b_{\mathrm{inv}} = o(L)$,
plus $\le 1 \le |W|$ for the triggering merger) gives
\[
  \excop_{\mathrm{par}}(W)
  \le \left(b_{\mathrm{inv}} + D_s + 2
            + \frac{A_0 / \lceil X^3 \rceil + A_1}{1 - 2/\mathrm{e}}\right)|W|
  \le \bigl(C_{\mathrm{abs}}(a + T) + o(L)\bigr)|W|
  \le L |W|
\]
for $C_L \ge 2 C_{\mathrm{abs}} + 1$ ($C_{\mathrm{abs}}$ independent of
$C_L, C_{\delta, L}, C_P^{\mathrm{long}}$), ruling out a first excess stop.

A union bound over Parts~(3b) and~(3c) and all $2 k_L = O(q / T) \le X$ parity
instances gives failure probability $2^{-\Omega(X)}$. Global forest legality
follows from Lemma~\ref{lem:adv-departure}(3)--(4). Total colors are
$4 P_L + 16 a k_L = O(aq)$, and each vertex loses $\le \delta_L = O(aT)$
designations per long transition (Lemma~\ref{lem:adv-departure}(2)), totaling
$\le k_L \delta_L = O(aq)$. Finally, non-physical rank-volume charges are at
most $2^{1 - 100J} X^2 F = o(F)$ from small-gap rank links,
$(4 / C_{\mathrm{cut}}) F \le \frac{1}{4}\gamma_{\mathrm{sg}} F$ from block
rank cuts (Lemma~\ref{lem:adv-rankcut}(1), $m_{\mathrm{cut}} = 1$ since
adjacent stages overlap only on $100J \ll W_0 / 2$ and parities have disjoint
inactive blocks), and $4 \cdot 2^{-100J} F = o(F)$ from departure floors
(Lemma~\ref{lem:adv-volume}(1a)), totaling $\le \frac{1}{2}\gamma_{\mathrm{sg}} F$.
\end{proof}

\subsection{Upper--lower dyad split and the upper short pool}
\label{subsec:tsg-upper}

Fix a power-of-two constant $C_0 \ge 1$ and a power of two $\sigma \ge 1$ with
$C_0 \sigma^2 \le J_0$, and define
\begin{equation}\label{eq:tsg-split}
  \delta := \frac{1}{C_0 \sigma^2},
  \qquad
  G := \Pow_\le\!\left(\frac{J_0}{C_0 \sigma^2}\right) = \Pow_\le(\delta J_0),
\end{equation}
so $G = J_0 / (C_0 \sigma^2) \in [\delta J, 2\delta J)$, and $G < 2\delta J < J/100 \le g_0$
whenever $\delta < 1/200$. Partition $\mathcal{G}$ into the \emph{lower dyads}
$\mathcal{G}_{\mathrm{lo}} := \{g \in \mathcal{G} : g \le G\}$ (including
$g = 1$ and $g = G$) and \emph{upper dyads}
$\mathcal{G}_{\mathrm{hi}} := \{g \in \mathcal{G} : G < g < g_0\}$. The two
pools use disjoint real-color inventories inside each short stage of width
$W_0 = q J_0 / \sigma$, each duplicated across even and odd short-stage parities
(so stages sharing an inventory are disjoint, $h_{\mathrm{ovl}} = 0$).

For $\mathcal{G}_{\mathrm{hi}}$ and a power-of-two multiplier
$C_P^{\mathrm{up}} \ge 1$, allocate to each $g \in \mathcal{G}_{\mathrm{hi}}$
and each of the $W_0 / h_g$ aligned $h_g$-offsets of a short stage a disjoint
offset part $D_{\mathrm{off}}$ of size
\begin{equation}\label{eq:tsg-up-sizes}
  p_g^{\mathrm{up}} := C_P^{\mathrm{up}}\, \frac{a h_g}{g},
  \qquad
  P_g^{\mathrm{up}} := \frac{W_0}{h_g}\, p_g^{\mathrm{up}}
                     = C_P^{\mathrm{up}}\, \frac{a W_0}{g},
  \qquad
  P^{\mathrm{up}} := \sum_{g \in \mathcal{G}_{\mathrm{hi}}} P_g^{\mathrm{up}}
\end{equation}
(setting $P^{\mathrm{up}} := 0$ if $\mathcal{G}_{\mathrm{hi}} = \varnothing$).
When $\mathcal{G}_{\mathrm{hi}} \neq \varnothing$, put
$p_{\min}^{\mathrm{up}} := \min_{g \in \mathcal{G}_{\mathrm{hi}}} p_g^{\mathrm{up}} = p_{g_{\max}}^{\mathrm{up}}$.
Equip $[P^{\mathrm{up}}]$ with a static directed binary code
$\{A_z\}_{z \in \{0,1\}^{L_{\mathrm{bit}}}}$ (Lemma~\ref{lem:adv-dircode}(1))
and, across each short-stage parity, the static placement and frozen cross-stage
veto of Lemma~\ref{lem:adv-ovl-inventory} obtained by subdividing every
$D_{\mathrm{off}}$ into $p_g^{\mathrm{up}} / p_{\min}^{\mathrm{up}}$ pieces of
exact size $p_{\min}^{\mathrm{up}}$. On each unequal-header proposal $x \to y$
($z_x := \mathrm{hdr}_b(x) \neq \mathrm{hdr}_b(y) =: z_y$) of dyad
$g \in \mathcal{G}_{\mathrm{hi}}$ at Line~\ref{line:tsg-toup} of
Algorithm~\ref{alg:tsg-cascade} (in $h_g$-interval $I$ and inner
$h'_g$-interval $I'$), restrict to
$(A_{z_y} \setminus A_{z_x}) \cap D_{\mathrm{off}}$ (for $(g, I)$'s part
$D_{\mathrm{off}}$), forbid repeated issues by $x$ in the same color, maintain
an inner-$h'_g$-interval matching in $I'$ with permanent first-crosser voting at
$\mathrm{top}(I')$ (first of $x, y$ crossing $\mathrm{top}(I')$ remains sole
owner; the other is permanently barred from that color for the short stage),
delete cross-stage vetoes, prior misses, local departure vetoes, and prior vote
losses, and run a single joint Posterior Star Filter (Theorem~\ref{thm:adv-psf})
with $M := X^{0.05}$ across all offset parts of the short stage.

\begin{lemma}[Upper short-pool menus, budget, and all-set excess]
\label{lem:tight-upper-short}
In the setup of Lemma~\ref{lem:tight-long-grid}, fix any power-of-two constant
$C_0 \ge 1$ and any constant $C_{\delta, s} \ge 1$ ($\delta_s = C_{\delta, s} a$),
let $\sigma \ge 1$ be a power of two with $C_0 \sigma^2 \le J_0$, and choose a power-of-two constant
$C_P^{\mathrm{up}} \ge 1$ sufficiently large after $C_{\delta, s}$
(independently of $C_0, \sigma$). For all sufficiently large $X$ (assuming
$\mathcal{G}_{\mathrm{hi}} \neq \varnothing$; otherwise the upper pool is empty
and uses $0$ colors):
\begin{enumerate}
  \item \emph{(Exact divisibility and palette size.)} Every
    $p_g^{\mathrm{up}}$ is a positive integer multiple of $p_{\min}^{\mathrm{up}}$,
    the two-parity upper palette has size
    \begin{equation}\label{eq:tsg-up-budget}
      2 P^{\mathrm{up}}
      = \Theta\bigl(C_P^{\mathrm{up}} C_0 a q \sigma\bigr)
      = O\bigl(C_P^{\mathrm{up}} C_0 a q \sigma\bigr),
    \end{equation}
    $p_{\min}^{\mathrm{up}} \gg X^{0.46}$, and
    $(p_{\min}^{\mathrm{up}})^2 / P^{\mathrm{up}} \gg J$.
  \item \emph{(Inner-top losses and surviving menus.)} In each short stage,
    every vertex suffers at most
    $O(a J^{10} g_{\max} 2^{5 g_{\max}}) \le X^{0.06}$ permanent inner-top vote
    losses across $\mathcal{G}_{\mathrm{hi}}$ (uniformly in $a, \sigma$). Every
    upper-pool dyad-$g$ proposal retains at least $p_g^{\mathrm{up}} / 16$ legal
    options in $D_{\mathrm{off}}$ before Theorem~\ref{thm:adv-psf}'s filter, and
    at least $\frac{7}{128} p_g^{\mathrm{up}} > 0$ afterward.
  \item \emph{(Star structure and all-set excess.)} Deterministically against
    arbitrary interleaved external play maintaining $r_{\max} < 4X$, within each
    short stage every upper-pool color class is a vertex-disjoint union of
    directed stars (hence acyclic), and on every prefix and every
    $S \subseteq V$,
    \begin{equation}\label{eq:tsg-up-excess}
      \excop_{\mathrm{up}}(S) \le C_{\mathrm{up}}\, a |S|,
    \end{equation}
    for an absolute constant $C_{\mathrm{up}} > 0$ independent of
    $C_0, \sigma, C_{\delta, s}, C_P^{\mathrm{up}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).}
By Lemma~\ref{lem:tight-long-grid}(1), $h_g / g \ge h_{\min} \ge X^{0.43}$ and
$W_0 / h_g$ are powers of two for all $g \in \mathcal{G}_{\mathrm{hi}}$, and
$p_g^{\mathrm{up}} / p_{\min}^{\mathrm{up}} = (g_{\max} / g) 2^{3(g_{\max} - g)} \in \Z_{\ge 1}$
is a power of two. Since $\min \mathcal{G}_{\mathrm{hi}} = 2G = 2 J_0 / (C_0 \sigma^2)$,
the geometric sum gives
\[
  \frac{C_0 \sigma^2}{2 J_0}
  = \frac{1}{2G}
  \le \sum_{g \in \mathcal{G}_{\mathrm{hi}}} \frac{1}{g}
  < \frac{1}{G}
  = \frac{C_0 \sigma^2}{J_0}.
\]
Multiplying by $C_P^{\mathrm{up}} a W_0 = C_P^{\mathrm{up}} a q J_0 / \sigma$
gives $\frac{1}{2} C_P^{\mathrm{up}} C_0 a q \sigma \le P^{\mathrm{up}} \le C_P^{\mathrm{up}} C_0 a q \sigma$, proving~\eqref{eq:tsg-up-budget}. Using $2^{3 g_{\max}} < (4X)^{0.03}$,
$g_{\max} < J$, $C_0 \sigma \le J_0$, and $a \ge 2$,
\begin{align*}
  p_{\min}^{\mathrm{up}}
  &= C_P^{\mathrm{up}} \frac{a q J_0^{-8}}{g_{\max} 2^{3 g_{\max}}}
   \ge X^{0.5 - 0.03 - o(1)} \gg X^{0.46}, \\
  \frac{(p_{\min}^{\mathrm{up}})^2}{P^{\mathrm{up}}}
  &\ge \frac{C_P^{\mathrm{up}} a q}{C_0 \sigma J_0^{16} g_{\max}^2 2^{6 g_{\max}}}
   \ge X^{0.43} \gg J.
\end{align*}

\paragraph{Part~(2).}
Each short stage has
$N_{\mathrm{dom}} = \sum_{g \in \mathcal{G}_{\mathrm{hi}}} W_0 / h_g \le N_B \le X^{0.032}$
offset parts. Since
$L_{\mathrm{bit}} + \log_2(2 N_{\mathrm{dom}}) = O(J^2 X^{0.12}) \le p_{\min}^{\mathrm{up}} / 64$
(Lemma~\ref{lem:tight-long-grid}(1)), Lemma~\ref{lem:adv-dircode}(1) gives
$|(A_{z_y} \setminus A_{z_x}) \cap D_{\mathrm{off}}| \ge p_g^{\mathrm{up}} / 8$
for $z_x \neq z_y$. Across one short-stage parity ($h_{\mathrm{ovl}} = 0$), the
piece family $\mathcal{F}$ of size $p_0 := p_{\min}^{\mathrm{up}}$ obeys
$|\mathcal{F}| \le k_s (P^{\mathrm{up}} / p_0) \le X^2$ and
$p_0^2 / P^{\mathrm{up}} \gg J$. Lemma~\ref{lem:adv-ovl-inventory}(2) with
$\Delta_* = D_* = \delta_s = C_{\delta, s} a$,
$M_* \le k_s \delta_s = O(C_{\delta, s} a q \sigma)$
(Lemma~\ref{lem:adv-departure}(2)), and $C_2 := 100 C_1$ vetoes
$\le \frac{1}{100}|D_{\mathrm{off}}|$ per endpoint and bounds prior misses per
piece by
\[
  D_* \log_2 |\mathcal{F}| + \frac{2 C_2}{\ln 2}\,\frac{p_0}{P^{\mathrm{up}}}\, M_*
  = O(C_{\delta, s} a J)
    + O\!\left(\frac{C_2 C_{\delta, s}}{C_P^{\mathrm{up}} C_0}\right) p_0
  \le \frac{p_0}{100}
\]
for $C_P^{\mathrm{up}}$ large after $C_2, C_{\delta, s}$ (independently of
$C_0 \ge 1, \sigma$, as $a J = o(p_0)$), totaling $\le \frac{4}{100} p_g^{\mathrm{up}}$.

The inner $h'_{g'}$-tops across $\mathcal{G}_{\mathrm{hi}}$ in one short stage
count to
\[
  n'_{\mathrm{up}}
  := \sum_{g' \in \mathcal{G}_{\mathrm{hi}}} \frac{W_0}{h'_{g'}}
   = \frac{J_0^9}{\sigma} \sum_{g' \in \mathcal{G}_{\mathrm{hi}}} g'\, 2^{5 g'}
   = O\bigl(J^{10} g_{\max} 2^{5 g_{\max}}\bigr)
   \le X^{0.055},
\]
so Lemma~\ref{lem:adv-clock}(2) gives at most
$64 a n'_{\mathrm{up}} = O(a J^{10} g_{\max} 2^{5 g_{\max}}) \le 64 X^{0.055 + \delta_1} \le X^{0.06}$
inner-top losses per vertex. At a dyad-$g$ proposal $x \to y$ in $I$ and inner
$I'$, remaining exclusions from $D_{\mathrm{off}}$ are: local departure vetoes
($\le 2 \delta_s = O(a)$), prior inner-top losses ($\le 2 X^{0.06}$), earlier
dyad-$g$ issues by $x$ in $I$ ($\le 128 a h_g / g$), and current dyad-$g$
incidences at $x, y$ in $I'$, including pending votes in $D_{\mathrm{off}}$
($\le 2 \cdot 64 a h'_g 2^{2g} = 128 a h_g / g$). For
$C_P^{\mathrm{up}} \ge 25600$, $256 a h_g / g \le \frac{1}{100} p_g^{\mathrm{up}}$;
since $2 \delta_s + 2 X^{0.06} = o(p_g^{\mathrm{up}})$, at least
$(\frac{1}{8} - \frac{5}{100} - o(1)) p_g^{\mathrm{up}} \ge p_g^{\mathrm{up}} / 16$
options survive before the Posterior Star Filter, and deleting at most $1/8$
leaves $\ge \frac{7}{128} p_g^{\mathrm{up}} > 0$.

\paragraph{Part~(3).}
Because each vertex keeps one header $\mathrm{hdr}_b(v)$ per short stage,
$(A_{z_y} \setminus A_{z_x})$ fixes each vertex's role in every color; offset
parts are disjoint across $(g, I)$, and no issuer reuses a color. Hence each
color class is a vertex-disjoint union of directed stars (batches $(c, y)$ with
distinct issuers), thus acyclic. Whenever $c$ is offered at $x \to y$, center
$y$ is unbarred and not pending in $c$, so every earlier spoke $x' \to y$ in
batch $(c, y)$ is permanently certified by $x'$ losing its inner-top vote to
$y$. Each issuer has at most $D_{\mathrm{cert}} := 64 a n'_{\mathrm{up}} \le X^{0.06}$
certified spokes (each in $\le 1$ offered option), and $\Delta_{\max} \le X^2$.
Theorem~\ref{thm:adv-psf} applied jointly with
$p \ge p_{\min}^{\mathrm{up}} / 16 \ge X^{0.46} / 16$ and $M := X^{0.05} \ge 2$
deletes at most $1/8$ of each menu and guarantees, on every prefix and
$S \subseteq V$,
\[
  Z_{\mathrm{leaf}}(S)
  \le C_{\mathrm{psf}}\!\left(
        a + \frac{16 a X^{0.06} X^{0.05}}{X^{0.46}}
          + \frac{\ln(2 + X^2)}{0.05 \ln X}
      \right)|S|
  = O(a)|S|.
\]
Adding at most $a |S|$ for star centers in $S$ (by arboricity)
gives~\eqref{eq:tsg-up-excess}.
\end{proof}

\subsection{Lower-pool strips, fine-boundary votes, and roster rights}
\label{subsec:tsg-rights}

Inside a single short stage $[s_{\mathrm{st}}, s_{\mathrm{st}} + W_0 + 100J)$
($s_{\mathrm{st}} = i W_0$), we define the lower-pool geometry, pair votes,
roster cuts, and short personal list. Parameterizing by slot width
$h_{\mathrm{slot}}$ and slot-count bound $m'$ covers both the unaccelerated grid
($m' = m$, $h_{\mathrm{slot}} = h$) and the accelerated or tiled grids
($m' = K_* m$, $h_{\mathrm{slot}} = h / K_*$) of
Sections~\ref{sec:tight-active-periods}--\ref{sec:tight-main}.

\paragraph{Lower-pool parameters.}
Retain~\eqref{eq:tsg-standing}, a fixed power-of-two $C_0 \ge 1$, and a power of
two $\sigma \ge 1$ with $C_0 \sigma^2 \le J_0$, assuming~\eqref{eq:tsg-split}
satisfies
\begin{equation}\label{eq:tsg-delta}
  \delta = \frac{1}{C_0 \sigma^2} \le 10^{-4},
  \qquad
  G = \Pow_\le(\delta J_0) \in [\delta J, 2\delta J).
\end{equation}
Let $\mathcal{G}_{\mathrm{sub}} \subseteq \mathcal{G}_{\mathrm{lo}}$ be any
nonempty subset with $g_* := \max \mathcal{G}_{\mathrm{sub}} \le G$ (canonically
$\mathcal{G}_{\mathrm{sub}} = \mathcal{G}_{\mathrm{lo}}$, $g_* = G$). Let
$h_{\mathrm{slot}} \ge 1$ be a power of two with $2 h_{\mathrm{slot}} \mid W_0$,
and let $m' \in \Z_{\ge 1}$ satisfy $W_0 / (2 h_{\mathrm{slot}}) \le m'$ and
$m' = X^{o(1)}$. Split $[s_{\mathrm{st}}, s_{\mathrm{st}} + W_0)$ into
$2 m_{\mathrm{par}} := W_0 / h_{\mathrm{slot}} \le 2 m'$ aligned \emph{slots} of
length $h_{\mathrm{slot}}$, giving even and odd slot parities disjoint
real-color pools (also duplicated across even and odd short-stage parities).
Each slot parity has $m_{\mathrm{par}} \le m'$ active slots indexed
$\tau = 0, \dots, m_{\mathrm{par}} - 1$ with lower ranks
$s_\tau = s_{\mathrm{st}} + 2\tau h_{\mathrm{slot}}$ (even) or
$s_\tau = s_{\mathrm{st}} + (2\tau + 1) h_{\mathrm{slot}}$ (odd); for
$\tau \ge 1$, the preceding inactive slot $[s_\tau - h_{\mathrm{slot}}, s_\tau)$
has full width $h_{\mathrm{slot}}$ inside
$[s_{\mathrm{st}} + h_{\mathrm{slot}}, s_{\mathrm{st}} + W_0)$.

Give each (stage parity, slot parity) a main palette $[P]$ of size
$P \in \Z_{\ge 2}$ satisfying
\begin{equation}\label{eq:tsg-P-range}
  \max\!\left\{a h_{\mathrm{slot}},\, \frac{a q}{\sigma}\right\}
  \le P
  \le a q\, X^{o(1)}.
\end{equation}
Since $\sigma \le J_0^{1/2}$ and $2 \le a \le X^{\delta_1}$, large $X$ yields
\begin{equation}\label{eq:tsg-P-scale}
  X^{1/2 - o(1)} \le P \le X^{1/2 + \delta_1 + o(1)} \le X,
  \qquad
  \log_2 P \ge \frac{4}{9} J,
  \qquad
  a \le X^{\delta_1} \le P^{3\delta_1}.
\end{equation}
Using the three-level nested appointment parameters
of~\eqref{eq:ta-exponents} and~\eqref{eq:ta-date-counts}
(Section~\ref{sec:tight-appointments}), where
$B = \prod_{i=1}^3 U_i^2 \in [P^{b_\circ}, 64 P^{b_\circ})$ and
$b_\circ = b_1 + b_2 + b_3 \in (10^{-3}, 1.001 \times 10^{-3})$, define the
power-of-two \emph{microinterval count} $K_0$ (per final date) and
\emph{fine spacing} $D_f$ by
\begin{equation}\label{eq:tsg-K0-Df}
  K_0 := \Pow\!\left(J^4 g_*\, 2^{2 g_*}\right),
  \qquad
  D_f := \Pow\!\left(P^{0.003}\right),
\end{equation}
and put $h_{\mathrm{date}} := h_{\mathrm{slot}} / B$ and
$h_{\mathrm{mic}} := h_{\mathrm{slot}} / (B K_0)$. Since $g_* < 2\delta J$
and $\log_2 P \ge \frac{4}{9} J$, we have $2^{g_*} \le P^{5\delta}$,
$2^{2 g_*} \le P^{10\delta}$, and $K_0 = P^{10\delta + o(1)}$ (so
$K_0 \le P^{11\delta}$ for $\delta = \Omega(1)$, and $K_0 = P^{o(1)}$ for
$\sigma \to \infty$), as well as
$2^{2 g_*} < (4X)^{4\delta} = X^{4\delta + o(1)}$ and $K_0 = X^{4\delta + o(1)}$.

\paragraph{Lower-pool boundary strips.}
Set
\begin{equation}\label{eq:tsg-strips}
  s_{\mathrm{mic}} := \bigl\lceil X^{0.44} \bigr\rceil,
  \qquad
  s_{\mathrm{fine}} := 10^4 J^4 (1 + m')^3.
\end{equation}
At Line~\ref{line:tsg-tolo} of Algorithm~\ref{alg:tsg-cascade}---\emph{only} for
$g \in \mathcal{G}_{\mathrm{sub}}$---divert a copy to the short-stage
strip-boundary matching reserve if either endpoint lies within $s_{\mathrm{mic}}$
of $h_{\mathrm{mic}}\Z$ or within $s_{\mathrm{fine}}$ of $D_f\Z$. Because
$h_{\mathrm{mic}} \mid h_{\mathrm{slot}} \mid W_0$, this covers every slot entry
(including $\tau = 0$) without diverting an entire first slot (which would risk
degree $O(a h_{\mathrm{slot}} 2^{2 g_*})$). Every surviving proposal has both
endpoints strictly inside one fine cell, hence one microinterval, final date,
slot, and slot parity.

\paragraph{Rights, direct physical-pair votes, and inactive roster cuts.}
Fix one slot parity of one short stage with a static directed $W_0$-header
difference code $\{H_z\}$ on $[P]$ (Lemma~\ref{lem:tight-nested-tables}(3)).
Since each vertex keeps one $W_0$-header per short stage, its role ($\mathrm{TX}$
if $c \notin H_z$, $\mathrm{RX}$ if $c \in H_z$) in each $c \in [P]$ is fixed
for the stage. Primary color choices follow three rules:
\begin{enumerate}
  \item \emph{Roles, locks, and caps:} an eligible actor represents its entire
    old local color-$c$ tree (initially all vertices are sole eligible owners of
    singleton trees). On an unequal-header proposal $x \to y$ ($z_x \neq z_y$)
    in slot $\tau$, final date $d$, and microinterval $\nu$, color $c \in [P]$
    may be offered only if $c \in H_{z_y} \setminus H_{z_x}$, both $x$ and $y$
    are active, unbarred, unfrozen eligible owners of distinct local color-$c$
    trees, $x$ has not yet issued $c$ in slot $\tau$ (external clock rules in
    Sections~\ref{sec:tight-active-periods}--\ref{sec:tight-main} may add locks
    across incompatible slots), $y$ has not yet received $c$ in microinterval
    $\nu$, and $y$ is below its prescribed receipt cap $L_g$ (for dyad $g$ in
    slot $\tau$ or the enclosing active period) from the appointment test.
  \item \emph{Direct physical-pair fine-boundary votes:} when $x \to y$ picks
    $c \in [P]$ inside a common fine cell of microinterval $\nu$, freeze the
    merged color-$c$ tree (both actors) until $b_{\mathrm{top}}(\nu)$. Let
    $b_1 < b_2 < \dots < b_k = b_{\mathrm{top}}(\nu)$ be the multiples of $D_f$
    strictly above that fine cell through $b_{\mathrm{top}}(\nu)$ (valid since
    $D_f \mid h_{\mathrm{mic}}$). At $b_1$, keep only the first of $\{x, y\}$ to
    cross $b_1$ in the unit-step rank order of Algorithm~\ref{alg:adv-clock},
    permanently barring the other from $c$ for the stage. At \emph{every}
    subsequent $b_2, \dots, b_k = b_{\mathrm{top}}(\nu)$, require that same
    actor to cross before the other member of $\{x, y\}$ in unit-step rank
    order; any reversal at $b_j$ ($2 \le j \le k$), or earlier disqualification
    or stage departure, permanently kills the remaining continuing right in $c$
    for the stage (no revival or replacement). These tests compare solely
    $\{x, y\}$, so eligibility of the winner suffices at its crossing while the
    other lies below $b_j$, and all vote histories are retained. At
    $b_{\mathrm{top}}(\nu)$, a surviving receiver $y$ may resume receiving in
    strictly later microintervals of slot $\tau$, while a surviving transmitter
    $x$ has used its single issue for slot $\tau$ (and cannot receive $c$) and
    waits for the next roster cut.
  \item \emph{Inactive roster cuts:} given a provisional per-parity excess price
    $L_s \ge 1$ and fixed $C_{\mathrm{cut}}^{\mathrm{ro}} > 0$, set
    \begin{equation}\label{eq:tsg-Q}
      C_q := C_{\mathrm{cut}}^{\mathrm{ro}} + 4,
      \qquad
      Q := \lceil C_q L_s \rceil.
    \end{equation}
    For each active slot $\tau \ge 1$, place a permanent rank cut $\gamma_\tau$
    at a dedicated integer level in
    $[s_\tau - \frac{5}{8} h_{\mathrm{slot}}, s_\tau - \frac{3}{8} h_{\mathrm{slot}}]$
    (avoiding all other cuts). Test the \emph{entire} true color partition of
    this parity through slot $\tau - 1$, including idle parts (forbidding
    earlier-slot proposals on trees already meeting $\gamma_\tau$), imposing the
    permanent earlier-peer pressure of Lemma~\ref{lem:adv-rankcut} ($t = 1$,
    $\Delta_\gamma = 0$) at threshold $L_s$ and multiplier
    $C_{\mathrm{cut}}^{\mathrm{ro}}$ while preserving all earlier witnesses. In
    each color $c$ and true tree $T$ through slot $\tau - 1$, \emph{only} a
    previously eligible actor of $T$ that is also the first vertex of $T$ to
    cross $\gamma_\tau$ (in the multi-round Markov-peeling order of
    Lemma~\ref{lem:adv-rankcut}(2)) continues as $T$'s eligible actor for slot
    $\tau$ onward; every other vertex of $T$ (including a previously eligible
    actor preceded across $\gamma_\tau$ by another member of $T$) is permanently
    barred from $c$ for the stage. Let $R_\tau(v)$ (\emph{$v$'s entry roster for
    slot $\tau$}) be the set of colors $c \in [P]$ in which a distinct earlier
    crosser of $\gamma_\tau$ lies in $v$'s true color-$c$ tree through slot
    $\tau - 1$ (fixed immutably once $v$ crosses $\gamma_\tau$;
    $R_0(v) := \varnothing$).
\end{enumerate}

At a proposal $x \to y$ in color $c$, a member $v$ of $x$'s old color-$c$ tree
is \emph{personal} if $v = x$ and \emph{remote} if $v \neq x$ (similarly for
$y$). Vertex $v$'s \emph{personal loss proposal} in color $c$ is the unique
primary proposal where $v$ acted personally in $c$ and permanently lost its
continuing right to the opposite actor.

\begin{lemma}[Lower-pool strips, pair votes, roster cuts, and short personal list]
\label{lem:tight-short-rights}
Assume~\eqref{eq:tsg-standing}, \eqref{eq:tsg-delta}, and~\eqref{eq:tsg-P-range},
with power-of-two $h_{\mathrm{slot}} \ge 1$, $2 h_{\mathrm{slot}} \mid W_0$,
$W_0 / (2 h_{\mathrm{slot}}) \le m'$, and $m' = X^{o(1)}$. Fix constants
$C_s, C_{\mathrm{cut}}^{\mathrm{ro}} \ge 1$, set $L_s := C_s a$ and
$Q := \lceil C_q L_s \rceil$ via~\eqref{eq:tsg-Q}, and run the lower-pool rules
above on the shared physical rank process maintaining $r_{\max} < 4X$. For all
sufficiently large $X$ (after $C_0, C_s, C_{\mathrm{cut}}^{\mathrm{ro}}$ and the
$o(1)$ rates in $m'$ and $P / (aq)$):
\begin{enumerate}
  \item \emph{(Divisibility, microinterval width, and strip-reserve degree.)}
    We have $B K_0 D_f \mid h_{\mathrm{slot}}$ (so
    $D_f \mid h_{\mathrm{mic}} \mid h_{\mathrm{date}} \mid h_{\mathrm{slot}}$),
    $h_{\mathrm{mic}} \ge X^{0.49} \gg s_{\mathrm{mic}}$, and
    $D_f \ge P^{0.003} \gg s_{\mathrm{fine}} + 2 g_* + 1$. Across a short stage,
    diverted $\mathcal{G}_{\mathrm{sub}}$-copies have degree at every vertex at
    most
    \begin{equation}\label{eq:tsg-strip-deg}
      O\!\left(a\, 2^{2 g_*} \Bigl(
        X^{0.44}(1 + m' B K_0)
        + J^4 (1 + m')^3 (1 + W_0 / D_f)
      \Bigr)\right)
      = o(aq)
    \end{equation}
    (and $o(P)$), and every remaining $\mathcal{G}_{\mathrm{sub}}$-proposal has
    both endpoints strictly inside a common fine cell.
  \item \emph{(Star histories, physical diameter, and actor changes.)}
    Entering each active slot $\tau$, every true color-$c$ tree has at most one
    eligible actor. Within slot $\tau$, contracting the trees entering slot
    $\tau$ turns every active color-$c$ component into a directed star centered
    at its $\mathrm{RX}$ actor, with distinct receipts in distinct
    microintervals and at most $L_g$ receipts of dyad $g$; at every proposal
    $x \to y$ in $c$, $x$'s old color-$c$ tree was built entirely in slots
    $< \tau$, while $y$'s old tree may include children from earlier
    microintervals of slot $\tau$. After slot $\tau$, every member lies within
    $\le 2(\tau + 1) \le 2 m'$ physical edges of its tree's eligible actor (or
    either pending contender), so every true tree has physical diameter
    $\le 4 m'$. Within one slot $\tau$ and color $c$, any member $v$ is
    represented by at most three distinct successive actors (including $v$ and
    earlier issuing children).
  \item \emph{(Permanent fine losses and lost personal actors per slot.)}
    Across a short stage, every vertex suffers at most
    \begin{equation}\label{eq:tsg-fine-loss}
      64 a\bigl(1 + W_0 / D_f\bigr)
      = O\bigl(a(1 + W_0 / D_f)\bigr)
    \end{equation}
    permanent fine-boundary losses (including reversals and unfinished
    comparisons), which is $o(P_{\min} / B)$ for every $P_{\min} = P^{1 - o(1)}$
    (in particular $o(P / (J B))$). In each single slot $\tau$, every vertex $v$
    belongs to at most $64 a B K_0$ primary colors in which $v$ acted personally
    in some microinterval $\nu$ of slot $\tau$ and lost to an opposite physical
    actor surviving through $b_{\mathrm{top}}(\nu)$ (covering both lost personal
    $\mathrm{TX}$ children with a surviving center and lost personal
    $\mathrm{RX}$ centers that lost to a surviving last $\mathrm{TX}$ child).
  \item \emph{(Inactive roster cuts.)}
    Before any violation of $\excop_{\mathrm{par}}(S) \le L_s |S|$, for every
    active slot $\tau$ and vertex $v$: $|R_\tau(v)| \le Q$, and $R_\tau(v)$
    contains every color where $v$ is a remote member of a tree retaining an
    eligible actor $x \neq v$ across $\gamma_\tau$ (whether or not $x$ acts in
    slot $\tau$); whenever $v$ lies strictly below $\gamma_\tau$ at a stable
    state, at most $C_{\mathrm{cut}}^{\mathrm{ro}} L_s < Q$ colors have an
    earlier crosser in $v$'s color-$c$ tree through slot $\tau - 1$. Any acting
    role beyond $\gamma_\tau$ requires winning all earlier votes (at most one
    per tree), and no actor of a tree advanced to a higher slot can act in a
    lower slot again. Each vertex suffers at most $m' Q$ roster-cut losses per
    short stage, and knows all prior roster and fine-boundary losses upon
    entering slot $\tau$. Across all short stages and both slot parities, roster
    cuts cost combined rank volume at most $(4 / C_{\mathrm{cut}}^{\mathrm{ro}}) F$
    at every frozen-completed state.
  \item \emph{(Short personal list.)}
    At any stable state just before a personal primary proposal of $v$ in slot
    $\tau$ and microinterval $\nu$, let $A \subseteq V$ contain $v$, have size
    $|A| \le (m')^2$, and be connected in the graph placing a clique on every
    true color tree from slots $< \tau$ (plus optionally completed primary
    spokes of slot $\tau$ strictly before $\nu$). Using \emph{only} $A$ and the
    observed history strictly before $v$'s proposal, one deterministically
    builds $\mathcal{L}_{\mathrm{pers}}(v, A) \subseteq [P]$ of size
    \begin{equation}\label{eq:tsg-pers-list}
      \bigl|\mathcal{L}_{\mathrm{pers}}(v, A)\bigr|
      = O\!\left((m')^2 \bigl(Q + a B K_0 + a D_f 2^{2 g_*}\bigr)\right)
      \le B^5
    \end{equation}
    containing every $c \in [P]$ in which some $w \in A \setminus \{v\}$ had its
    personal loss proposal strictly before the current instant and $w$'s
    color-$c$ tree retains an eligible continuing actor through
    $b_{\mathrm{top}}(\nu)$ (in particular, every color where $w$'s and $v$'s
    roles survive to a common later slot).
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).}
Each of $B, K_0, D_f, h_{\mathrm{slot}}$ is a power of two. By
$B < 64 P^{b_\circ}$, $K_0 = X^{4\delta + o(1)}$, $D_f < 2 P^{0.003}$,
\eqref{eq:tsg-delta}, and~\eqref{eq:tsg-P-scale},
\[
  B K_0 D_f
  \le X^{(b_\circ + 0.003)(1/2 + \delta_1) + 4\delta + o(1)}
  \le X^{0.00201 + 4\delta + o(1)}
  \le X^{0.003},
\]
while $h_{\mathrm{slot}} \ge W_0 / (2 m') = q J_0 / (2 \sigma m') = X^{0.5 - o(1)}$.
Thus $B K_0 D_f \mid h_{\mathrm{slot}}$ for large $X$,
$h_{\mathrm{mic}} = h_{\mathrm{slot}} / (B K_0) \ge X^{0.5 - b_\circ(1/2 + \delta_1) - 4\delta - o(1)} \ge X^{0.49} \gg s_{\mathrm{mic}}$,
and $D_f \ge P^{0.003} \ge X^{0.0015 - o(1)} \gg s_{\mathrm{fine}} + 2 g_* + 1 = X^{o(1)}$.

Every $\mathcal{G}_{\mathrm{sub}}$-copy has gap $\lambda < 2 g_*$, so if either
endpoint lies within $s$ of a boundary $b$, both lie within $s + 2 g_*$ of $b$
($\le 2(s + 2 g_* + 1) = O(s)$ ranks for $s \in \{s_{\mathrm{mic}}, s_{\mathrm{fine}}\}$).
Since $[s_{\mathrm{st}}, s_{\mathrm{st}} + W_0]$ contains at most
$1 + W_0 / h_{\mathrm{mic}} \le 1 + 2 m' B K_0$ multiples of $h_{\mathrm{mic}}$
and $1 + W_0 / D_f$ multiples of $D_f$, summing the per-rank bound
$64 a \cdot 2^{2 g_*}$ (Lemma~\ref{lem:adv-clock}(5)) gives the left side
of~\eqref{eq:tsg-strip-deg}. For $\delta \le 10^{-4}$,
\begin{align*}
  2^{2 g_*} X^{0.44} (1 + m' B K_0)
  &\le X^{0.44 + b_\circ(1/2 + \delta_1) + 8\delta + o(1)}
   \le X^{0.442} = o(q), \\
  2^{2 g_*} J^4 (1 + m')^3 (1 + W_0 / D_f)
  &\le q \cdot X^{4\delta - 0.0015 + o(1)}
   \le q \cdot X^{-0.001} = o(q).
\end{align*}
Multiplying by $a$ yields $o(aq)$ and, since
$a q / P \le \sigma \le J_0^{1/2} = X^{o(1)}$ by~\eqref{eq:tsg-P-range}, $o(P)$.
Since $D_f \mid h_{\mathrm{mic}}$, every surviving copy lies strictly inside one
fine cell.

\paragraph{Part~(2).}
By induction on $\tau$, at most one eligible actor survives each $\gamma_\tau$
per tree and each $b_{\mathrm{top}}(\nu)$ (no revival or replacement). Inside
slot $\tau$, roles in $c$ are fixed; each $\mathrm{TX}$ actor issues $c$ at most
once and never receives $c$, so on any proposal $x \to y$, $x$'s tree contains
no edges of slot $\tau$. Each $\mathrm{RX}$ actor $y$ accepts at most one
receipt per microinterval (freezing until $b_{\mathrm{top}}(\nu)$) and $\le L_g$
of dyad $g$; if a child $x_k$ beats $y$ and survives, $y$ is barred and $x_k$
cannot act further in slot $\tau$. Contracting entering trees therefore produces
a directed star centered at $y$.

Let $d_\tau$ be the maximum physical-edge distance from any tree member to its
eligible actor (or either pending contender) after slot $\tau$, with
$d_{-1} = 0$. If an entering center tree $T_0$ (actor $y$) absorbs entering
transmitter trees $T_1, \dots, T_k$ via spokes $x_i \to y$, every member lies
within distance $d_{\tau - 1} + 1$ of $y$ and $d_{\tau - 1} + 2$ of $x_k$
($\le d_{\tau - 1}$ for $T_k$). Hence $d_\tau \le d_{\tau - 1} + 2$, giving
$d_\tau \le 2(\tau + 1) \le 2 m'$ and diameter $\le 2 d_\tau \le 4 m'$. For
successive actors of $v$ in color $c$ during slot $\tau$: if $v$ enters at an
$\mathrm{RX}$ actor $u_0$, the actor moves at most once (to a winning child
$u_1$, who stops: $\le 2$ actors); if $v$ enters at a $\mathrm{TX}$ actor $u_0$
(including $u_0 = v$), $u_0$ issues at most once to an $\mathrm{RX}$ actor
$u_1$, after which either $u_0$ wins and stops ($\{u_0, u_1\}$) or $u_1$ wins
and may later lose at most once to a child $u_2$ who stops ($\{u_0, u_1, u_2\}$:
$\le 3$ actors).

\paragraph{Part~(3).}
Whenever $v$ suffers a permanent fine-boundary loss in color $c$ at some
$b_j \in D_f \Z$ (at $b_1$, by reversal at $b_j \ge b_2$, or via an unfinished
comparison), the opposite physical endpoint $z$ of that proposal $vz$ crossed
$b_j$ while $r_v < b_j \le r_z$. By Lemma~\ref{lem:adv-clock}(2), at most $64 a$
incident copies at $v$ do so per $b_j$ (one color per copy). Summing over the
$1 + W_0 / D_f$ boundaries in $[s_{\mathrm{st}}, s_{\mathrm{st}} + W_0]$
gives~\eqref{eq:tsg-fine-loss}. By~\eqref{eq:tsg-P-range},
$D_f \ge P^{0.003}$, and $B < 64 P^{0.001001}$,
$a(1 + W_0 / D_f) = O(a q J_0 / (\sigma D_f)) = O(P J_0 / P^{0.003}) = P^{0.997 + o(1)} = o(P_{\min} / B)$
for any $P_{\min} = P^{1 - o(1)}$. Restricting the same bound to the $B K_0$
microinterval tops $b_{\mathrm{top}}(\nu)$ of slot $\tau$: if $v$ acted
personally in $vz$ during $\nu$ and $z$ survived through $b_{\mathrm{top}}(\nu)$,
the no-reversal rule forced $z$ across $b_{\mathrm{top}}(\nu)$ strictly before
$v$ (even if $v$ first lost at $b_1 < b_{\mathrm{top}}(\nu)$), yielding
$r_v < b_{\mathrm{top}}(\nu) \le r_z$ and thus at most $64 a B K_0$ such colors
per slot.

\paragraph{Part~(4).}
For $\tau = 0$, $R_0(v) = \varnothing$. For $\tau \ge 1$,
$\excop_{\mathrm{par}}(S) \le L_s |S|$ holds on the true color partition through
slot $\tau - 1$. Lemma~\ref{lem:adv-rankcut}(2a) ($t = 1$, $\Delta_\gamma = 0$)
gives $|R_\tau(v)| \le C_{\mathrm{cut}}^{\mathrm{ro}} L_s + 1 + 2 L_s \le Q$
by~\eqref{eq:tsg-Q} once $v$ crosses $\gamma_\tau$ (unchanged thereafter, as no
earlier-slot merger uses a tree meeting $\gamma_\tau$), while
Lemma~\ref{lem:adv-rankcut}(2c) keeps the count of earlier-crosser colors at
most $C_{\mathrm{cut}}^{\mathrm{ro}} L_s < Q$ at every stable state with
$r_v < \gamma_\tau$. Since $\gamma_\tau$ only removes rights and lets at most
the first crosser of a tree continue, any continuing actor $x \neq v$ of $v$'s
tree won all earlier votes and crossed $\gamma_\tau$ before $v$, so
$c \in R_\tau(v)$ whether or not $x$ acts in slot $\tau$. Rank monotonicity and
barring earlier-slot use of trees meeting $\gamma_\tau$ prevent any actor of an
advanced tree from acting in a lower slot. Across the $\le m'$ roster cuts, $v$
loses eligibility only in colors of $R_\tau(v)$ ($\le m' Q$ losses), and observes
all prior roster and fine losses before entering slot $\tau$ (as
$\gamma_\tau < s_\tau$ and all earlier microinterval tops are $\le s_\tau$).
Since adjacent short stages overlap only on $100J \ll h_{\mathrm{slot}} / 2$ and
the two slot parities have disjoint inactive slots, all roster cuts lie on
distinct integer levels ($m_{\mathrm{cut}} = 1$), so
Lemma~\ref{lem:adv-rankcut}(1) bounds their total rank-volume cost by
$(4 / C_{\mathrm{cut}}^{\mathrm{ro}}) F$.

\paragraph{Part~(5).}
Suppose $v$ lies in fine cell $C_{\mathrm{fine}} = [b_*, b_* + D_f)$ of
microinterval $\nu$ in slot $\tau$ just before a personal primary proposal. By
the strip test, $r_v > \mathrm{bot}(\nu) + s_{\mathrm{mic}}$ and
$r_v > b_* + s_{\mathrm{fine}}$, so $b_* > r_v - D_f > \mathrm{bot}(\nu)$ (as
$s_{\mathrm{mic}} \gg D_f$). For each $w \in A$, a path from $v$ to $w$ in $A$
has $< (m')^2$ edges, each expanding to $\le 4 m'$ physical edges by Part~(2)
(or $1$ for a completed current-slot spoke), totaling $\le 4 (m' + 1)^3$
physical edges. Even for a hypothetical positive old block $A$ on a legal
completion, a first-missing-edge check shows all these edges are already present
(using $r_v > \mathrm{bot}(\nu) + s_{\mathrm{mic}}$ and $s_{\mathrm{fine}} \ll s_{\mathrm{mic}}$).
At this stable state every such edge obeys $|r_u - r_{u'}| \le 100J$, so
\[
  |r_w - r_v| \le 400 J (m' + 1)^3 < 10^4 J^4 (1 + m')^3 = s_{\mathrm{fine}}.
\]
Thus $b_* < r_w < b_* + 2 D_f$ for every $w \in A$; in particular,
$r_w > \mathrm{bot}(\nu) > \gamma_\tau$ (for $\tau \ge 1$) and
$r_w > b_{\mathrm{top}}(\nu')$ for all earlier $\nu' < \nu$ in slot $\tau$.

Define $\mathcal{L}_{\mathrm{pers}}(v, A)$ as the union over
$w \in A \setminus \{v\}$ of four wholly historical sets (observed strictly before
$v$'s proposal since $r_w > b_* > \mathrm{bot}(\nu)$):
\textup{(a)}~$R_\tau(w)$ (size $\le Q$ by Part~(4));
\textup{(b)}~colors in which a physical partner $u$ of a personal proposal $wu$
in some earlier microinterval $\nu' < \nu$ of slot $\tau$ crossed
$b_{\mathrm{top}}(\nu')$ strictly before $w$ (size $\le 64 a B K_0$ by Part~(3));
\textup{(c)}~colors in which a physical partner $u$ of a personal proposal $wu$
in microinterval $\nu$ below $b_*$ crossed $b_*$ strictly before $w$ (size
$\le 64 a$ by Lemma~\ref{lem:adv-clock}(2)); and
\textup{(d)}~colors of personal primary proposals of $w$ strictly before the
current instant with $r_w^{\mathrm{pre}} \in [b_*, r_w]$ (size
$\le 2 D_f \cdot 64 a \cdot 2^{2 g_*} = 128 a D_f 2^{2 g_*}$, since
$r_w < b_* + 2 D_f$).

For coverage, let $p_w$ be the personal loss proposal of $w \in A \setminus \{v\}$
in color $c$ strictly before $v$'s proposal, and suppose $w$'s color-$c$ tree
retains an eligible actor through $b_{\mathrm{top}}(\nu)$ (if $w$ was an
$\mathrm{RX}$ center with multiple receipts, only its last receipt can be
$p_w$). If $p_w$ occurred in a slot $< \tau$, then $w$'s tree crossed
$\gamma_\tau$ with an eligible actor $x \neq w$, so $c \in R_\tau(w)$ (set~(a)).
If $p_w$ occurred in $\nu' < \nu$ of slot $\tau$, the opposite physical actor
$u$ had to survive through $b_{\mathrm{top}}(\nu')$---a later owner change
cannot undo $u$'s earlier pair-order win---so $c$ lies in~(b). If $p_w$ occurred
in $\nu$ below $b_*$, then $b_* \in D_f \Z$ lies between $p_w$'s cell and
$b_{\mathrm{top}}(\nu)$, forcing $u$ across $b_*$ before $w$, so $c$ lies
in~(c). Otherwise $p_w$ occurred in $\nu$ with
$b_* \le r_w^{\mathrm{pre}}(p_w) \le r_w$, placing $c$ in~(d). Summing over
$|A| \le (m')^2$ gives
\[
  \bigl|\mathcal{L}_{\mathrm{pers}}(v, A)\bigr|
  \le (m')^2 \bigl(Q + 64 a B K_0 + 64 a + 128 a D_f 2^{2 g_*}\bigr)
  = O\!\left((m')^2 \bigl(Q + a B K_0 + a D_f 2^{2 g_*}\bigr)\right).
\]
By~\eqref{eq:tsg-delta}, \eqref{eq:tsg-P-scale}, $m' = P^{o(1)}$,
$Q = O(a) \le P^{3\delta_1 + o(1)}$, $B < 64 P^{b_\circ}$,
$K_0 = P^{10\delta + o(1)}$, $D_f < 2 P^{0.003}$, and
$2^{2 g_*} \le P^{10\delta}$, this is at most
$P^{0.003 + 3\delta_1 + 10\delta + o(1)} \le P^{0.0041} \le P^{5 b_\circ} \le B^5$
(as $3\delta_1 + 10\delta \le 0.001001 < 0.002 \le 5 b_\circ - 0.003$),
proving~\eqref{eq:tsg-pers-list}.
\end{proof}

\subsection{Order of observations, cut schedule, and earlier-ball guard}
\label{subsec:tsg-obs}

Retaining the setting of Lemma~\ref{lem:tight-short-rights}, we place all
joins, roster cuts, tag checkpoints, appointment key draws, declarations, and
post-appointment tests on strictly separated rank levels, and verify that
earlier graph balls are finalized before any query.

\paragraph{Cleanup order and separated cut levels.}
After each physical insertion (Line~\ref{line:tsg-cleanup} of
Algorithm~\ref{alg:tsg-cascade}), record physical first-crosser votes at unit
increments (fine boundaries, microinterval tops, upper-pool $h'_g$-tops, and
long-stage $h_g$-tops). Stabilize all active physical, link, departure-floor,
and rank-cut demands via the multi-round election cleanup of
Lemma~\ref{lem:adv-rankcut}(2), alternating full demand stabilization with
processing nonempty crosser batches at permanent rank cuts (long-stage block
cuts and lower-pool roster cuts) in strictly increasing cut-level order, adding
only permanent rank demands and no color assignments or mergers.

All remaining cuts below are \emph{observation-only}: they impose no pressure,
create no rank demands, and incur zero rank-volume cost. Once cleanup
stabilizes, execute all newly crossed observation-only cutoffs across all
crossing vertices in \emph{strictly increasing cut-level order} (breaking
same-level ties by fixed deterministic order of roles and vertices), with no
intervening physical proposals. Set
\begin{equation}\label{eq:tsg-deltacut}
  \Delta_{\mathrm{cut}} := \bigl\lceil X^{0.42} \bigr\rceil.
\end{equation}
For each active slot $\tau \in \{0, \dots, m_{\mathrm{par}} - 1\}$ (lower rank
$s_\tau$), place the cutoffs as below (taking interval length $h_{\mathrm{slot}}$
in Lemma~\ref{lem:tight-rootless-kl}):
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}l >{\raggedright\arraybackslash}X l@{}}
\toprule
Cutoff / event & Rank level (relative to active slot $\tau$) & Type \\
\midrule
Chronological join (index $\tau - 1$) &
  $s_{\tau - 1} + \frac{5}{4} h_{\mathrm{slot}} = s_\tau - \frac{3}{4} h_{\mathrm{slot}}$ ($\tau \ge 1$) &
  Observation (both ends) \\
Inactive roster cut $\gamma_\tau$ &
  near $s_\tau - \frac{1}{2} h_{\mathrm{slot}}$ ($\tau \ge 1$; dedicated residue) &
  Permanent pressure cut \\
Block tag checkpoint ($z = \min A$) &
  near $s_\tau - \frac{1}{4} h_{\mathrm{slot}}$ ($\tau \ge 1$) &
  Observation (rep.) \\
Parent-start cuts (date $d$, base $b_d$) &
  $\Delta_{\mathrm{cut}}$-spaced in $[b_d + \Delta_{\mathrm{cut}},\, b_d + s_{\mathrm{mic}} - \Delta_{\mathrm{cut}}]$ &
  Observation (3-step) \\
Active tag window end &
  $s_\tau + \frac{9}{8} h_{\mathrm{slot}}$ ($\tau \le m_{\mathrm{par}} - 2$) &
  Observation (window end) \\
\bottomrule
\end{tabularx}
\end{center}
In detail:
\begin{itemize}
  \item \emph{Inactive-slot cutoffs and first slot:} activate a chronological
    join of union index $\tau - 1$ (Lemma~\ref{lem:tight-rootless-kl}) only once
    both endpoints reach $s_{\tau - 1} + \frac{5}{4} h_{\mathrm{slot}}$ and the
    actual joining record has occurred (all multiples of
    $\frac{1}{8} h_{\mathrm{slot}}$ are integers for $h_{\mathrm{slot}} \ge 8$;
    omit joins for $\tau = m_{\mathrm{par}} - 1$). On a vertex's first active
    slot with no prior active slot of this parity ($\tau = 0$ or initial
    admission), old rosters are empty, blocks are singletons, and initial
    registrations run at admission (using the initial $s_{\mathrm{mic}}$ strip
    before the first $\Delta_{\mathrm{cut}}$-spaced cut if needed). A site
    departing early cannot act again in this stage.
  \item \emph{Three-step parent-start order:} at the start $b_d$ of any final
    date $d$ of slot $\tau$, process all parent intervals starting at $b_d$ in
    \emph{increasing level order} ($i = 1, 2, 3$). Assign each level-$i$ parent
    distinct integer cut levels spaced by $\Delta_{\mathrm{cut}}$ (starting at
    least $\Delta_{\mathrm{cut}}$ above $b_d$) for three ordered phases:
    \begin{enumerate}
      \item \emph{Initial actor test / reset block cut:} at the start of the
        slot (level~$1$, first date), place the initial actor test
        (Lemma~\ref{lem:tight-smooth-decl}) strictly after block registration.
        At any parent where a label resets its comparison, take the block cut
        removing earlier gates.
      \item \emph{Priority and digit-symbol keys:} choose priority keys at the
        actors (avoiding same-role keys already chosen in the prescribed known
        neighborhood). Then draw first-digit symbol keys in \emph{increasing}
        priority order ($p = 1, \dots, U_i$) and second-digit symbol keys in
        \emph{decreasing} priority order ($p = U_i, \dots, 1$), using a separate
        $\Delta_{\mathrm{cut}}$-spaced level per priority and digit
        ($1 + 2 U_i$ levels). At each level, process roles
        ($\mathrm{TX}, \mathrm{RX}$) in fixed order and sites in actual
        chronological decision order.
      \item \emph{New block registrations, post-appointment tests, and monitor:}
        run new block registrations at representatives, then post-appointment
        tests at actors (including any level-$i$ later declaration and its
        permanently fixed omitted-date bitmap, listing whole omitted dates only
        from this parent onward, while earlier declarations stay in effect).
        Maintain the smooth running ratio monitor
        (Lemma~\ref{lem:tight-smooth-monitor}) on every site from before the
        relevant priority choices through the corresponding last key at nearby
        actors.
    \end{enumerate}
  \item \emph{Cleanup-passed cutoffs:} if an admitted vertex $v$ crosses
    multiple observation-only cutoffs in one cleanup (before any departure at a
    strictly higher level $L_{\mathrm{dep}}$), execute them in strictly
    increasing level order with no intervening proposals, retaining votes,
    headers, earlier statuses, and executed declarations with omitted-date
    bitmaps for remaining dates of the slot. Departing strictly below a cutoff
    skips it cleanly; a skipped record never authorizes a proposal.
\end{itemize}

\paragraph{Earlier-interval and earlier-microinterval graphs.}
For each active slot $\tau \in \{0, \dots, m_{\mathrm{par}} - 1\}$, let $H_\tau$
be the simple graph on $V$ placing a clique on every true lower-pool color tree
of this parity from slots $< \tau$ ($H_0$ empty). For any microinterval $\nu$ of
slot $\tau$, obtain $H_{\tau, <\nu}$ by adding to $H_\tau$ all ordinary physical
spokes (primary lower-pool mergers of this parity) placed in slot $\tau$
strictly before $\nu$; for a level-$i$ parent $a$ starting at the first
microinterval $\nu_a$ of its first date, write $H_{\tau, <a} := H_{\tau, <\nu_a}$.

\begin{lemma}[Observation ordering, cleanup jumps, earlier-ball guard, and slot counts]
\label{lem:tight-obs-order}
In the setting of Lemma~\ref{lem:tight-short-rights}, suppose every true
lower-pool color tree of this parity has size at most $D_0$ with
$\ln D_0 \le C_{\mathrm{tree}} J$ for an absolute constant
$C_{\mathrm{tree}} \ge 1$ (independent of $C_s, C_q, C_0, \sigma, P$). For all
sufficiently large $X$:
\begin{enumerate}
  \item \emph{(Strip fit and bit settlement.)} All simultaneous parent-start
    cuts at any final date $d$ (up to three levels combined) fit strictly inside
    $[b_d + \Delta_{\mathrm{cut}},\, b_d + s_{\mathrm{mic}} - \Delta_{\mathrm{cut}}]$
    with spacing $\Delta_{\mathrm{cut}} = \lceil X^{0.42} \rceil$. Hence
    $[b_d, b_d + s_{\mathrm{mic}}]$ contains no $\mathcal{G}_{\mathrm{sub}}$-proposals,
    and at every surviving proposal $x \to y$ on date $d$, every appointment
    key, header, declaration, and omitted-date bit used is already permanently
    settled at both $x$ and $y$ (with whole omitted dates of a later level-$i$
    declaration listed only from that parent onward).
  \item \emph{(Cleanup-passed cutoffs and separation.)} Every multi-round
    cleanup restores all permanent rank links $|r_u - r_z| \le 100J$ before
    firing observation-only cutoffs, and executes newly crossed cutoffs in
    strictly increasing level order with no intervening proposals and zero
    rank-volume cost.
  \item \emph{(Earlier-ball disclosure guard and displacement.)} Both $H_\tau$
    and $H_{\tau, <\nu}$ have closed neighborhood size at most
    $1 + P D_0 + X^2 = \exp(O(J))$, and each edge expands into $\le 4 m'$
    physical edges inserted strictly below $b$ ($b := s_\tau - h_{\mathrm{slot}}$
    for $H_\tau$ with $\tau \ge 1$; $H_0$ empty; $b := \mathrm{bot}(\nu)$ for
    $H_{\tau, <\nu}$). For any fixed $C_{\mathrm{rad}} \ge 1$, any integer
    $1 \le k_{\mathrm{pow}} \le C_{\mathrm{rad}}(m' + 1)^2$, and
    $R := \lfloor X^{0.4} \rfloor$, the displacement bound
    \begin{equation}\label{eq:tsg-guard}
      J (m' + 1)^3 X^{0.4} = o\bigl(X^{0.42}\bigr)
    \end{equation}
    implies that at every stable-state query (cutoff or proposal) by an actor
    $x$ with $r_x \ge b + \Delta_{\mathrm{cut}}$, the entire final radius-$(R + 1)$
    ball in $H^{k_{\mathrm{pow}}}$ around any
    $C \subseteq B_{k_{\mathrm{pow}}}^H(x)$
    ($H \in \{H_\tau, H_{\tau, <a}, H_{\tau, <\nu}\}$) is already finalized and
    identical on every legal future completion. In particular:
    \begin{enumerate}
      \item[\textup{(a)}] for any observation-tree law whose nonempty queries
        $C_t$ (restricted to one slot, parent, or microinterval;
        $C_t = \varnothing$ elsewhere) are cliques in $H^{k_{\mathrm{pow}}}$
        inside $B_{k_{\mathrm{pow}}}^H(x_t)$, Lemma~\ref{lem:adv-two-scale}(2)
        gives $\sum_t \Exp[I(C_t)] = O(k_{\mathrm{pow}} J)$;
      \item[\textup{(b)}] every priority-key exclusion neighborhood of radius
        $O((m' + 1)^2)$ in $H$ has size $\exp(O(J (m' + 1)^2))$ ($\exp(O(J^3))$
        when $m' = O(J)$);
      \item[\textup{(c)}] the cut ordering holds simultaneously for every actual
        or positive hypothetical old block $A$ with $|A| \le (m')^2$ (and its
        entry actors and earlier moves), with pairwise rank displacement
        $O(J (m' + 1)^3) \ll \Delta_{\mathrm{cut}}$; thus $A$'s chronological
        component (Lemma~\ref{lem:tight-rootless-kl}) equals $A$ throughout
        $[s_\tau - \frac{1}{4} h_{\mathrm{slot}}, s_\tau + \frac{9}{8} h_{\mathrm{slot}}]$
        at $z = \min A$, and $z$'s tag checkpoint strictly precedes the
        slot-$\tau$ initial actor test of every member and entry actor of $A$;
      \item[\textup{(d)}] every earlier proposal from $\nu' < \nu$ along a chain
        of $O((m' + 1)^2)$ steps in $H_{\tau, <\nu}$ lies strictly below
        $\mathrm{bot}(\nu)$ with its vote resolved; in particular, two earlier
        consecutive changes of one arm cannot both lie in $\nu$; and
      \item[\textup{(e)}] upper-graph estimates never disclose any future
        physical edge of $\nu$, and terminal weights indexed by future
        occurrences enter a query solely through their prescribed names.
    \end{enumerate}
  \item \emph{(Slot, date, microinterval, and unlicensed-exclusion counts.)}
    For every site $v$, slot $\tau$, final date $d$, microinterval $\nu$, and
    $g \in \mathcal{G}_{\mathrm{sub}}$: $v$ issues $\le 128 a h_{\mathrm{slot}} / (g B)$
    and is incident to $\le 64 a h_{\mathrm{slot}} 2^{2g} / B$ copies of dyad
    $g$ in $d$. Within $\nu$, $v$'s earlier uses total
    $O(a h_{\mathrm{slot}} 2^{2g} / (B K_0))$ in dyad $g$, and
    $O(a h_{\mathrm{slot}} 2^{2 g_*} / (B K_0)) = O(a h_{\mathrm{slot}} / (J^4 g_* B)) = o(P / (J B))$
    over all $g \in \mathcal{G}_{\mathrm{sub}}$. Together, permanent
    fine-boundary losses, $\le m' Q$ roster losses,
    $\le m' S_{\mathrm{tot}} \lceil P^{0.5} \rceil$ smooth running-monitor bars
    (for $S_{\mathrm{tot}} = P^{o(1)}$ monitors per slot), and the current
    departure veto ($< \delta_s = O(a)$) sum to
    $P^{1 - 0.003 + o(1)} = o(P_{\min} / B)$ for every $P_{\min} = P^{1 - o(1)}$
    (needing no within-stage spreading license). All resulting eligibility,
    key-survival, and menu-width bounds (Lemma~\ref{lem:tight-nested-tables}(6),
    Remark~\ref{rem:ta-general-slices}) hold deterministically through any
    proposed first shortage, regardless of the posterior comparison law.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Parts~(1)--(2).}
Each level $i \in \{1, 2, 3\}$ uses $\le 2$ cut levels in phase~1, $1 + 2 U_i$
in phase~2, and $\le 2$ in phase~3, totaling $\le 15 + 2 \sum_{i=1}^3 U_i$.
By~\eqref{eq:ta-date-counts} and~\eqref{eq:tsg-P-scale},
$\sum_{i=1}^3 U_i \le 6 P^{b_3 / 2} = 6 P^{0.0005} \le 6 X^{0.0003}$, so
$(17 + 2 \sum_{i=1}^3 U_i) \Delta_{\mathrm{cut}} = O(X^{0.4203}) = o(X^{0.44})$,
leaving $\ge \Delta_{\mathrm{cut}}$ clearance above $b_d$ and below
$b_d + s_{\mathrm{mic}}$. At $\tau = 0$ (even parity),
$b_d + \Delta_{\mathrm{cut}} \ge s_{\mathrm{st}} + \Delta_{\mathrm{cut}} \gg s_{\mathrm{st}} + 100J$
lies strictly past the preceding stage's mandatory cap departure, so vertices
admitted beforehand are already registered as singletons; for $\tau \ge 1$, the
inactive-slot events at
$s_\tau - \frac{7}{8} h_{\mathrm{slot}}, s_\tau - \frac{3}{4} h_{\mathrm{slot}}, s_\tau - \frac{1}{2} h_{\mathrm{slot}}, s_\tau - \frac{1}{4} h_{\mathrm{slot}}, s_\tau$
are spaced by $\ge \frac{1}{8} h_{\mathrm{slot}} \gg \Delta_{\mathrm{cut}}$.
Since $b_d \in h_{\mathrm{mic}}\Z$ and surviving $\mathcal{G}_{\mathrm{sub}}$-proposals
lie strictly above $b_d + s_{\mathrm{mic}}$, all keys, declarations, and
omitted-date bitmaps of parents containing $d$ are settled at both endpoints
before any proposal on $d$. Part~(2) follows directly from the cleanup rule: all
physical, link, departure-floor, and rank-cut demands stabilize first
(Lemma~\ref{lem:adv-rankcut}), after which newly crossed observation-only
cutoffs run in strictly increasing level order with no new rank demands or
intervening proposals.

\paragraph{Part~(3).}
Each vertex lies in $\le P$ trees of size $\le D_0$ in $H_\tau$, plus $\le X^2$
small-gap spokes in $H_{\tau, <\nu}$, giving closed neighborhood size
$\le 1 + P D_0 + X^2 = \exp(O(J))$. By Lemma~\ref{lem:tight-short-rights}(2),
each edge of $H_\tau$ expands to $\le 4 m'$ physical edges with pre-insertion
endpoints $< s_\tau - h_{\mathrm{slot}}$; each added spoke of $H_{\tau, <\nu}$
is one physical edge with pre-insertion endpoints $< \mathrm{bot}(\nu)$.

Fix a stable-state query at $x$ with $r_x \ge b + \Delta_{\mathrm{cut}}$ and any
$u$ within $H^{k_{\mathrm{pow}}}$-distance $R + 1$ of
$C \subseteq B_{k_{\mathrm{pow}}}^H(x)$ on some legal completion. Then
$\operatorname{dist}_H(x, u) \le (R + 2) k_{\mathrm{pow}}$, expanding to a
physical walk from $x$ to $u$ of $\le 4 m' (R + 2) k_{\mathrm{pow}} = O((m' + 1)^3 X^{0.4})$
edges, each with pre-insertion endpoints $< b$. If any edge were absent, let
$u_1 u_2$ be the first from $x$. Every prefix edge obeys
$|r_{v'} - r_{v''}| \le 100J$, so~\eqref{eq:tsg-guard} gives
$|r_{u_1} - r_x| \le O(J (m' + 1)^3 X^{0.4}) = o(X^{0.42}) < \Delta_{\mathrm{cut}}$,
whence $r_{u_1} > b$, contradicting $r_{u_1}^{\mathrm{pre}} < b$ (rank
monotonicity). Thus the entire final radius-$(R + 1)$ ball around $C$ in
$H^{k_{\mathrm{pow}}}$ is already present and identical on every legal
completion (including earlier-slot tree mergers for $H_\tau$).

Now deduce the five items:
\begin{itemize}
  \item[\textup{(a)}] The graph $G_{\mathrm{q}} := H^{k_{\mathrm{pow}}}$ has
    closed neighborhood size $D_{\mathrm{q}} \le (1 + P D_0 + X^2)^{k_{\mathrm{pow}}}$,
    so $\ln D_{\mathrm{q}} = O(k_{\mathrm{pow}} J) = O(J (m' + 1)^2) = X^{o(1)}$.
    Disclosing each dyadic ball $B_{3^j}^{G_{\mathrm{q}}}(i)$ when it first
    enters a nonempty query's guard chain (where it equals its final ball)
    satisfies Lemma~\ref{lem:adv-local-posterior} at $R = \lfloor X^{0.4} \rfloor$.
    Lemma~\ref{lem:adv-two-scale}(2) with $k = 3$ ($X_{\log} / R^3 = O(X^{-0.2}) = o(1)$,
    $(\ln D_{\mathrm{q}})^2 / R^{\eta / 2} = X^{-\Omega(1)} = o(1)$) gives
    $\sum_t \Exp[I(C_t)] = O(\ln D_{\mathrm{q}}) = O(k_{\mathrm{pow}} J)$.
  \item[\textup{(b)}] Direct from $(1 + P D_0 + X^2)^{O((m' + 1)^2)} = \exp(O(J (m' + 1)^2))$.
  \item[\textup{(c)}] For any actual or positive hypothetical old block $A$ with
    $|A| \le (m')^2$, all spanning-tree paths and edges to entry actors and
    earlier moves (within $H$-distance $O((m' + 1)^2)$) are already present by
    the same first-missing-edge check, expanding to $O((m' + 1)^3)$ physical
    edges and rank displacement $O(J (m' + 1)^3) \ll \Delta_{\mathrm{cut}} \ll h_{\mathrm{slot}}$.
    Between consecutive cut levels (spaced by $\ge \Delta_{\mathrm{cut}}$, or
    $\ge \frac{1}{8} h_{\mathrm{slot}}$ in the inactive slot), all members and
    entry actors cross the lower level before any crosses the higher (and if one
    cleanup crosses both, increasing-level execution still fires all lower
    cutoffs first). Hence while
    $r_z \in [s_\tau - \frac{1}{4} h_{\mathrm{slot}}, s_\tau + \frac{9}{8} h_{\mathrm{slot}}]$
    ($z = \min A$), every member of $A$ lies strictly above
    $s_{\tau - 1} + \frac{5}{4} h_{\mathrm{slot}}$ and $\gamma_\tau$ and strictly below
    $s_\tau + \frac{5}{4} h_{\mathrm{slot}}$, matching
    Lemma~\ref{lem:tight-rootless-kl}; and at any entry actor's initial test
    ($\ge s_\tau + \Delta_{\mathrm{cut}}$), $z$ is past
    $s_\tau - \frac{1}{4} h_{\mathrm{slot}}$.
  \item[\textup{(d)}] For any proposal from $\nu' < \nu$ along $O((m' + 1)^2)$
    steps in $H_{\tau, <\nu}$, the same displacement places both endpoints
    strictly past $b_{\mathrm{top}}(\nu')$ once the queried vertex reaches
    $\mathrm{bot}(\nu) + \Delta_{\mathrm{cut}}$, resolving its vote. Since every
    primary merger freezes both actors until its microinterval ends, two earlier
    consecutive actor changes of one arm cannot both lie strictly before a score
    in $\nu$.
  \item[\textup{(e)}] Every edge of $H_\tau$ or $H_{\tau, <\nu}$ lies strictly
    below $\mathrm{bot}(\nu)$, and terminal weights indexed by future
    occurrences enter a query solely via their prescribed vertex names.
\end{itemize}

\paragraph{Part~(4).}
Every surviving $\mathcal{G}_{\mathrm{sub}}$-proposal lies wholly inside one
microinterval of length $h_{\mathrm{mic}} = h_{\mathrm{slot}} / (B K_0)$ and one
final date $d$ of length $h_{\mathrm{date}} = h_{\mathrm{slot}} / B$. The
weighted issue bound of Section~\ref{subsec:tsg-long} gives $\le 128 a h_{\mathrm{slot}} / B$
weighted issues in $d$, hence $\le 128 a h_{\mathrm{slot}} / (g B)$ of dyad $g$.
The per-rank bound gives $\le 64 a h_{\mathrm{slot}} 2^{2g} / B$ dyad-$g$
incidences in $d$ and $\le 64 a h_{\mathrm{slot}} 2^{2g} / (B K_0)$ in $\nu$;
summing over $g \in \mathcal{G}_{\mathrm{sub}}$ and using
$K_0 \ge J^4 g_* 2^{2 g_*}$ and $a h_{\mathrm{slot}} \le P$ by~\eqref{eq:tsg-P-range}
yields $O(a h_{\mathrm{slot}} 2^{2 g_*} / (B K_0)) = O(a h_{\mathrm{slot}} / (J^4 g_* B)) = o(P / (J B))$.
The four unlicensed exclusions are: fine-boundary losses $P^{0.997 + o(1)}$
(Lemma~\ref{lem:tight-short-rights}(3)), roster losses $\le m' Q = P^{3\delta_1 + o(1)}$
(Lemma~\ref{lem:tight-short-rights}(4)), monitor bars
$\le m' S_{\mathrm{tot}} \lceil P^{0.5} \rceil = P^{0.5 + o(1)}$
(Lemma~\ref{lem:tight-smooth-monitor}), and the current departure veto
$< \delta_s = O(a) = P^{3\delta_1 + o(1)}$ (Lemma~\ref{lem:adv-departure}(1)),
totaling $P^{0.997 + o(1)} = o(P_{\min} / B)$ (as $B < 64 P^{0.001001}$). All
underlying incidence, vote, roster, and declaration-size bounds are
deterministic functions of observed history and legal declared sets, so the
resulting eligibility, key-survival, and menu-width bounds hold through any
proposed first shortage irrespective of the posterior comparison law
(Lemma~\ref{lem:tight-smooth-decl}(3)).
\end{proof}

\subsection{All-set excess and rank-volume closure without a girth test}
\label{subsec:tsg-closure}

We close the lower-pool all-set excess without a girth test, combining five
filters (as in Lemma~\ref{lem:tight-low-prob-sharp}(2)) with a plug-in small-set
bound on blocks of size $\le (m')^2$, and assemble the full small-gap policy.

\paragraph{Single-slice and weighted multi-slice menu interface.}
Fix one lower-pool slot parity (under Lemmas~\ref{lem:tight-short-rights}
and~\ref{lem:tight-obs-order}) whose palette $[P]$ splits into fixed pairwise
disjoint slices $S$ of sizes $P_S = |S| \ge P_{\min}$, with
$P_{\min} = P^{1 - o(1)}$, and set
\begin{equation}\label{eq:tsg-pmin}
  p_{\min} := \frac{P_{\min}}{B} = P^{1 - b_\circ - o(1)} \ge X^{0.45}
\end{equation}
(so $\ln p_{\min} \ge 0.45 \ln X = \Theta(J)$). Fix constants
$c_{\mathrm{init}} \in (0, 1]$ and $\rho_0 \in (0, 1/8]$. At each non-omitted
primary lower-pool proposal $t$ ($x_t \to y_t$), suppose that before the
all-set filters the proposal receives a predictable surviving menu
$\Omega_t = \bigsqcup_{S \in \mathcal{S}_t} C_{t, S} \subseteq [P]$ (all colors
obeying the rules of Lemma~\ref{lem:tight-short-rights}) with predictable
distribution $\mu_t(c) := \tilde{p}_{t, S} / |C_{t, S}|$ for $c \in C_{t, S}$
($\tilde{p}_{t, S} > 0$, $\sum_{S \in \mathcal{S}_t} \tilde{p}_{t, S} = 1$),
satisfying
\begin{equation}\label{eq:tsg-menu-lb}
  |C_{t, S}| \ge c_{\mathrm{init}}\, \frac{P_S}{B}
  \qquad \text{for every } S \in \mathcal{S}_t.
\end{equation}
This covers both a single-slice uniform menu ($|\mathcal{S}_t| = 1$,
$|B_j(t)| \le \rho_0 |C_{t, S}|$) and the weighted multi-slice interface of
Section~\ref{sec:tight-main} ($|\mathcal{S}_t| \ge 2$).

\paragraph{Selected families and the plug-in small-set hypothesis.}
For $S \subseteq V$ ($s = |S| \ge 1$) and one of the four side-status types
(personal/remote for $x_t$ and $y_t$), a \emph{selected family} $G'$ on $S$ is a
retrospective multigraph choosing at most one witness link $vw$ (matching the
prescribed statuses in the old color-$c_t$ trees just before draw $t$) per
actual primary proposal $t$, with per-color degree $\le 2$ at every $v \in S$.
For a both-remote selected family $G'$, call the endpoint whose personal loss
proposal occurred strictly later its \emph{specified arm} (distinct, since the
ends lie in distinct old trees); $G'$ has the \emph{one-future-arm property} if,
in every prefix and every old primary color-$c$ tree, at most one future link of
$G'$ in color $c$ has its specified arm in that tree. For $K \ge 1$, put
$d_v := 1 + \degop_{G'}(v) / K$ ($v \in S$) and $d(U) := \sum_{v \in U} d_v$,
and let $\mathcal{P}_0^{\mathrm{int}}, \dots, \mathcal{P}_{m_{\mathrm{par}}}^{\mathrm{int}}$
be the forward-coarsening stable partitions from Lemma~\ref{lem:adv-reverse-cut}
applied to $G'$ in active-slot order $\tau = 0, \dots, m_{\mathrm{par}} - 1$
(threshold $K$, weights $d_v$).

\begin{theorem}[Modular short-grid all-set excess and small-gap closure]
\label{thm:tight-short-closure}
Assume Lemmas~\ref{lem:tight-short-rights} and~\ref{lem:tight-obs-order},
\eqref{eq:tsg-pmin} and~\eqref{eq:tsg-menu-lb} (fixed
$c_{\mathrm{init}} \in (0, 1]$, $\rho_0 \in (0, 1/8]$), and that the slot-count
bound $m' \in \Z_{\ge 1}$ satisfies
\begin{equation}\label{eq:tsg-mprime-rate}
  \ln(2 m') = o\bigl(\sqrt{J}\bigr)
\end{equation}
(holding e.g.\ for $m' = J^{O(1)}$ and $m' = 2^{O(YZ)}$, and implying
$m' = X^{o(1)} = P^{o(1)}$). There exist constants $K \ge 1$ and
$C_{\mathrm{gm}} \ge 1$, depending \emph{only} on $C_{\mathrm{tree}}$ in
$\ln D_0 \le C_{\mathrm{tree}} J$ (independent of
$C_s, C_q, C_0, \sigma, C_P, c_{\mathrm{init}}, \rho_0, m'$, and $C_{\mathrm{sm}}$
below), such that for all sufficiently large $X$ (after the fixed constants and
$o(1)$ rates):
\begin{enumerate}
  \item \emph{(Five standalone deterministic filters without a girth test.)}
    For any fixed $C_s \ge 1$ ($L_s = C_s a$, $Q = \lceil C_q L_s \rceil$),
    there exist five independent deterministic online filters $F_1, \dots, F_5$
    (three for the personal-end types, two for the both-remote large-volume
    classes at threshold $(m')^2$ with $r := \lceil \sqrt{m'} \rceil$), each
    deleting $B_j(t) \subseteq \Omega_t$ with $\mu_t(B_j(t)) \le \rho_0$ at
    every non-omitted primary proposal $t$, imposing \emph{no} restriction on
    auxiliary cuts (declarations, monitors, keys, or signals) and using no girth
    test, such that whenever each $c_t$ avoids $\bigcup_{j=1}^5 B_j(t)$ (against
    arbitrary legal auxiliary-cut decisions and external play), on every prefix
    strictly before any putative first violation of
    $\excop_{\mathrm{par}}(S) \le L_s |S|$ and every nonempty $S \subseteq V$
    ($s = |S|$):
    \begin{enumerate}
      \item[\textup{(a)}] every personal-end selected family $G'$ on $S$ obeys
        $|E(G')| \le C_{\mathrm{gm}}\, a s$;
      \item[\textup{(b)}] every both-remote selected family $G'$ on $S$ has at
        most $\frac{1}{4}|E(G')| + C_{\mathrm{gm}}\, a s$ links retained in
        blocks of $\mathcal{P}_{\tau + 1}^{\mathrm{int}}$ of volume $\ge (m')^2$,
        and at most $\frac{1}{32}|E(G')| + C_{\mathrm{gm}}\, a s$ unretained
        links in the slot-ordered decomposition at threshold $K$.
    \end{enumerate}
  \item \emph{(Plug-in small-set closure.)}
    Suppose further that, for fixed $C_{\mathrm{sm}} \ge 1$ and
    $\rho_{\mathrm{sm}} \in [0, 1 - 5\rho_0)$, a deterministic online small-set
    filter (running alongside $F_1, \dots, F_5$, e.g.\ applying fresh, marked,
    and earlier filters before a final signal-requiring filter selecting legal
    declarations, monitors, and keys at Lemma~\ref{lem:tight-obs-order}'s
    auxiliary cuts, and discarding $\mu_t$-mass $\le \rho_{\mathrm{sm}}$ per
    proposal $t$) enforces, along every surviving prefix strictly before any
    putative first violation of $\excop_{\mathrm{par}}(S) \le L_s |S|$,
    \begin{equation}\label{eq:tsg-plugin}
      b \le C_{\mathrm{sm}}(a + 1)\, s
    \end{equation}
    on every both-remote selected family of size $b$ on $s \le (m')^2$ vertices
    with the one-future-arm property. Setting
    \begin{equation}\label{eq:tsg-Cs}
      C_s \ge 20\bigl(C_{\mathrm{gm}} + C_{\mathrm{sm}} + 1\bigr)
    \end{equation}
    (provided $C_{\mathrm{sm}}$ does not grow with $C_s$, and picking any color
    surviving $F_1, \dots, F_5$ and the plug-in filter, leaving $\mu_t$-mass
    $\ge 1 - 5\rho_0 - \rho_{\mathrm{sm}} > 0$), no first violation ever occurs:
    deterministically on every prefix and every $S \subseteq V$,
    \begin{equation}\label{eq:tsg-par-bound}
      \excop_{\mathrm{par}}(S) \le L_s |S| = C_s\, a |S|.
    \end{equation}
  \item \emph{(Full small-gap assembly, rank-volume closure, and derandomization.)}
    Fix any $\gamma_{\mathrm{sg}} \in (0, 1/8]$, set
    $C_{\mathrm{cut}}^{\mathrm{ro}} := \lceil 16 / \gamma_{\mathrm{sg}} \rceil$,
    and partition $\mathcal{G}_{\mathrm{lo}}$ into a fixed number
    $t_{\mathrm{lo}} = O(1)$ of lower-pool systems (canonically
    $t_{\mathrm{lo}} = 1$, $\mathcal{G}_{\mathrm{sub}} = \mathcal{G}_{\mathrm{lo}}$),
    each having two slot parities satisfying Part~(2), with its omitted-date
    palettes (Lemma~\ref{lem:tight-omitted-dates}), the upper short pool
    (Lemma~\ref{lem:tight-upper-short}), a short-stage strip-boundary matching
    reserve of size $\lceil C_P^{\mathrm{res}} a q \sigma \rceil$ per stage
    parity, and the decoupled long procedure (Lemma~\ref{lem:tight-long-grid}),
    dispatched by Algorithm~\ref{alg:tsg-cascade}. Fix $C_{\delta, s} \ge 1$
    large after $t_{\mathrm{lo}}, C_s, C_{\mathrm{up}}$, and the omitted-date
    constant $C_{\mathrm{om}} = O(1/e_1)$ so that
    $\excop_{\mathrm{short}}(S) \le \frac{1}{4}\delta_s |S|$
    ($\delta_s := C_{\delta, s} a$), and choose all palette multipliers
    ($C_P^{\mathrm{long}}, C_P^{\mathrm{up}}, C_P^{\mathrm{res}}, C_P^{\mathrm{omit}}$,
    and the lower-pool multiplier ensuring~\eqref{eq:tsg-menu-lb}) sufficiently
    large \emph{last}. Then:
    \begin{enumerate}
      \item[\textup{(a)}] \emph{(Inter-stage misses.)} Every vertex loses at
        most $\delta_s = O(C_{\delta, s} a)$ short-stage designations per
        transition ($O(C_{\delta, s} a q \sigma)$ overall) and at most
        $\delta_L = O(aT)$ long-stage designations per transition ($O(aq)$
        overall). Every new miss on an eligible color requires an actual
        personal use in that stage (isolated singletons retain eligibility, so
        extra idle bars add no new inter-stage misses).
      \item[\textup{(b)}] \emph{(Legality and color budget.)} Every short-stage
        assignment (including the strip reserve) succeeds deterministically, and
        every real color (main and private crossing) remains a global forest.
        With $P_{\mathrm{lo}}^{\mathrm{tot}}$ denoting the combined size of the
        lower-pool main and omitted-date palettes across both stage parities,
        the total small-gap color count is
        \[
          O\!\left(aq + C_P^{\mathrm{up}} C_0 a q \sigma
                   + (C_P^{\mathrm{res}} + 1) a q \sigma\right)
          + P_{\mathrm{lo}}^{\mathrm{tot}}.
        \]
      \item[\textup{(c)}] \emph{(Rank volume, frozen completion, and
        deterministic policy.)} The combined non-physical rank-volume charge of
        the small-gap procedure is at most $\gamma_{\mathrm{sg}} F$ at every
        frozen-completed state (fine, microinterval, and observation-only cuts
        add zero rank demands). Against any deterministic adaptive adversary and
        rank-compatible concurrent procedure for $\lambda \ge g_0$, the stopped
        randomized trial fails with probability $\le 2^{-\Omega(X)}$ (solely
        from the $2 k_L$ long-stage parity instances). Combined with any
        $\lambda \ge g_0$ procedure so total non-physical rank volume is
        $\gamma_{\mathrm{tot}} F + \eta_{\mathrm{tot}} n$ with
        $2\gamma_{\mathrm{tot}} + \eta_{\mathrm{tot}} \le 1/2$ and total failure
        probability $< 1$ (in particular, run alone on $\lambda < g_0$), frozen
        completion prevents capacity overflow, unfinished cleanup, or rank
        reaching $X$ (keeping $F \le 2n$, $r_{\max} < X$), and finite-game
        backward induction (Lemma~\ref{lem:adv-standard-closure} and
        Proposition~\ref{prop:toolkit-minimax}) yields a deterministic online policy with the same
        color budget.
    \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{remark}[Sharp low-probability exponent and modular reuse]
\label{rem:tsg-sharp-eps}
The remote-tail bound $O(p_{\min}^{-\epsilon} a m' (Q + a B K_0)) s$ in Part~(1)
below vanishes for every fixed $\epsilon \in [0.01, 1/2]$, since
$p_{\min}^{-0.01} \le P^{-0.0099}$ while
$a m' (Q + a B K_0) \le P^{6\delta_1 + b_\circ + 10\delta + o(1)} \le P^{0.0022}$
for $\delta \le 10^{-4}$ and $\delta_1 = 10^{-300}$ (matching
$6\delta_1 + b_\circ + 11\delta < 0.01$). With
Lemma~\ref{lem:tight-low-prob-sharp} and the single-slice pruning step below,
this gives $q_v(c_t) \ge p_{\min}^{-3\epsilon}$ (and $P^{-3\epsilon}$ at
$\epsilon = 0.01$) in any single-slice or weighted multi-slice losing tree.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:tight-short-closure}]
\textbf{Part~(1): Losing-tree pruning and actual-time comparison.}
Fix $j \in \{1, \dots, 5\}$, ending the test game as a non-loss if
$\excop_{\mathrm{par}}(S) > L_s |S|$ ever occurs; a leaf loses only when $F_j$'s
inequality fails along a prefix where $\excop_{\mathrm{par}}(S) \le L_s |S|$
holds throughout (so $|R_\tau(v)| \le Q$ at every roster cut by
Lemma~\ref{lem:tight-short-rights}(4)). Suppose for contradiction no
deterministic filter $F_j$ with $\mu_t(B_j(t)) \le \rho_0$ prevents loss. By
backward induction on this finite game tree ($\le a(n - 1)$ arrivals and
finitely many auxiliary decisions; Part~IV standing conventions), extract a
finite losing tree $\mathcal{T}$ where every non-proposal node has a single
deterministic continuation, every non-omitted primary proposal node $u$ of this
parity ($x_u \to y_u$) has a losing set $L_j(u) \subseteq \Omega_u$ with
$\mu_u(L_j(u)) > \rho_0$, and every leaf $\omega$ carries a nonempty witness
$(S(\omega), G'(\omega))$ ($s = |S| \ge 1$, $b' = |E(G')|$) violating $F_j$.

Apply \emph{single-slice pruning} at each proposal node $u$: since
$\sum_{S \in \mathcal{S}_u} \tilde{p}_{u, S}\, |L_j(u) \cap C_{u, S}| / |C_{u, S}| = \mu_u(L_j(u)) > \rho_0$
and $\sum_{S \in \mathcal{S}_u} \tilde{p}_{u, S} = 1$, some slice satisfies
$|L_j(u) \cap C_{u, S}| > \rho_0 |C_{u, S}|$. Fix the lexicographically least
such $S^*(u)$ and retain only $\mathcal{C}(u) := L_j(u) \cap C_{u, S^*(u)}$.
By~\eqref{eq:tsg-pmin} and~\eqref{eq:tsg-menu-lb}, with
$c_1 := \rho_0 c_{\mathrm{init}} \in (0, 1)$, every proposal node $u$ of the
pruned tree $\mathcal{T}'$ is a single-slice choice node satisfying
\begin{equation}\label{eq:tsg-child-lb}
  |\mathcal{C}(u)|
  \ge \rho_0 c_{\mathrm{init}}\, \frac{P_{S^*(u)}}{B}
  \ge c_1 p_{\min}.
\end{equation}

Let $\Prb$ be any law on the leaves of $\mathcal{T}'$ (from
Lemma~\ref{lem:adv-reweight} below), let
$G'_0 \subseteq \dots \subseteq G'_{\mathrm{end}} = G'$ be the actual-time
growth of $G'$ on $S$, put $d_v := 1 + \degop_{G'}(v) / K$ ($d(S) = s + 2 b' / K$),
and take $w_v \in \{1, d_v\}$ ($1 \le w_v \le 1 + 2 P \le 3 X$). After each
primary draw $t$ of color $c_t$, list all candidate witness pairs $\{v, w\}$ of
the prescribed type across the two old color-$c_t$ trees. Since each tree has
size $\le D_0$ and each merger adds at least one vertex and $\le D_0$ pairs
incident to $v$, every vertex lies in at most $L_{\max} := P D_0^2$ candidate
links, with $\ln L_{\max} \le (2 C_{\mathrm{tree}} + 1) J$. Applying
Lemma~\ref{lem:adv-edge-info} ($\alpha := (2 C_{\mathrm{tree}} + 2) J$, so
$\mathrm{e}^{-\alpha} L_{\max} \le \mathrm{e}^{-J}$),
Lemma~\ref{lem:adv-reverse-cut} in actual time (threshold $K$, weights $d_v$,
$\varepsilon \in (0, 1)$, giving $\mathcal{P}_t^{\mathrm{act}}$ and $F_t$), and
Lemma~\ref{lem:adv-rooted-comp} ($\Phi_0 \le (\ln(3X))\,\Exp[s] = O(J)\Exp[s]$,
giving rooted components $A \in \mathcal{R}_{t-1}$) yields
\begin{equation}\label{eq:tsg-edge-root}
  \Exp\!\left[\sum_t D_{\mathrm{old}}(t)\right] \le C_7 J\,\Exp[b' + s],
  \qquad
  \Exp\!\left[\sum_t \sum_{A \in \mathcal{R}_{t-1}}
    \phi\!\left(\frac{q_A(c_t)}{q_{r(A)}(c_t)}\right)\right]
  \le O(J)\,\Exp[s] + o\bigl(\Exp[b' + s]\bigr),
\end{equation}
where $C_7$ depends only on $C_{\mathrm{tree}}$, and
$D_{\mathrm{old}}(t) \ge \frac{1}{6} \sum_{uv \in E(G'_{t-1})} \min\{|f_t(u) - f_t(v)|, (f_t(u) - f_t(v))^2\}$
for $f_t(v) := \ln q_v(c_t)$ by~\eqref{eq:adv-edge-energy}.

Partition exception links into four classes:
\begin{enumerate}
  \item \emph{Unretained links and $F$-mergers:} at most
    $\varepsilon b' + O_\varepsilon(K s) + s$ deterministically
    (Lemma~\ref{lem:adv-reverse-cut}(3)--(4)).
  \item \emph{Low-component-probability hits ($q_A(c_t) \le p_{\min}^{-1/2}$):}
    letting $n_A$ count options $c \in \mathcal{C}(t)$ joining two prescribed
    witnesses inside $A \in \mathcal{R}_{t-1}$, the expected count is at most
    \[
      \Exp\!\Bigl[\sum_t \sum_{A \in \mathcal{R}_{t-1}} \min(1, p_{\min}^{-1/2} n_A)\Bigr].
    \]
    On each leaf, take an offline outdegree-$a$ orientation and inspect the tail
    $u \in \{x_t, y_t\}$ of proposal $t$. If $u$'s side is \emph{personal}, only
    $u$'s unique component $A \ni u$ has $n_A > 0$, adding $\le 1$ per outgoing
    edge of $u \in S$ ($\le a s$ total). If $u$'s side is \emph{remote}, pick
    one witness $w \in A$ per option $c$ counting toward $n_A$; as components
    $A \in \mathcal{R}_{t-1}$ are disjoint, each $(w, c, u)$ arises $\le a$
    times. Fix $w \in S$ and an active slot $\tau$ ($\le m'$). For $w$ to be a
    remote member of an active, unfrozen color-$c$ tree owned by $u \neq w$ in
    slot $\tau$ and microinterval $\nu$, either $c \in R_\tau(w)$ (or, if
    $r_w < \gamma_\tau$, $c$ is among the $< Q$ earlier-crosser colors of $w$)---$\le Q$
    colors by Lemma~\ref{lem:tight-short-rights}(4)---or $w$ became newly remote
    via a personal loss in some $\nu' < \nu$ of slot $\tau$ whose opposite
    physical actor survived through $b_{\mathrm{top}}(\nu')$ (since the tree
    freezes until $b_{\mathrm{top}}(\nu')$)---$\le 64 a B K_0$ colors by
    Lemma~\ref{lem:tight-short-rights}(3). Per $(w, \tau, c)$, at most $3$
    distinct successive actors $u$ represent $w$ in slot $\tau$
    (Lemma~\ref{lem:tight-short-rights}(2)). Hence the remote-side sum is at most
    \[
      3 p_{\min}^{-1/2} a m' (Q + 64 a B K_0)\, s
      \le O\!\bigl(X^{-0.225 + 2\delta_1 + 0.002 + o(1)}\bigr) s
      = o(s)
    \]
    (using $p_{\min} \ge X^{0.45}$, $Q = O(a) \le X^{\delta_1 + o(1)}$,
    $m' = X^{o(1)}$, and $B K_0 \le X^{0.002}$ for $\delta \le 10^{-4}$),
    giving total expectation $\le (a + o(1))\,\Exp[s]$.
  \item \emph{Component-to-root drops} ($q_A(c_t) > p_{\min}^{-1/2}$,
    $q_{r(A)}(c_t) < p_{\min}^{-5/8}$): expected count
    $O(\Exp[s]) + o(\Exp[b' + s])$ by~\eqref{eq:tsg-edge-root}, as
    $\phi(p_{\min}^{1/8}) \ge \frac{1}{8}\ln p_{\min} - 1 = \Omega(J)$.
  \item \emph{High-energy draws} ($D_{\mathrm{old}}(t) \ge \eta K \ln p_{\min}$):
    expected count $\le \frac{C_8}{\eta K}\Exp[b' + s]$ by Markov
    on~\eqref{eq:tsg-edge-root} ($C_8$ depending only on $C_{\mathrm{tree}}$, as
    $\ln p_{\min} \ge 0.3 J$).
\end{enumerate}
For any fixed $\eta \in (0, 10^{-4}]$ and large $X$, Lemma~\ref{lem:adv-oscillation}
ensures every surviving (non-exception) link $vw$ at draw $t$ satisfies
\begin{equation}\label{eq:tsg-prob-lb}
  q_v(c_t) \ge p_{\min}^{-3/4},
  \qquad
  q_w(c_t) \ge p_{\min}^{-3/4},
  \qquad
  D_{\mathrm{old}}(t) < \eta K \ln p_{\min},
\end{equation}
while expected exception links total at most
$(\varepsilon + C_8 / (\eta K) + o(1))\Exp[b'] + O_{\varepsilon, \eta}(K + a)\Exp[s]$.

\paragraph{Part~(1): Ruling out the five losing trees.}
For \emph{Filters~$F_1, F_2, F_3$} (personal-end types), require
$b' \le C_3(K + a) s$. Set $w_v \equiv 1$ and apply Lemma~\ref{lem:adv-reweight}
to $\mathcal{T}'$ with $X_u := \ind_{\{z_u \in S\}}$ ($z_u \in \{x_u, y_u\}$ a
prescribed personal side). At every positive-probability proposal node $u$ with
a selected link, $q_{z_u}$ is uniform on $\mathcal{C}(u)$, so
$q_{z_u}(c_t) \le 1 / (c_1 p_{\min}) < p_{\min}^{-3/4}$ by~\eqref{eq:tsg-child-lb},
contradicting~\eqref{eq:tsg-prob-lb}, so no link survives. Taking $\varepsilon = 1/8$,
$\eta = 10^{-4}$, and $K \ge 16 C_8 / \eta$ yields
$\Exp[b'] \le \frac{1}{4}\Exp[b'] + O(K + a)\Exp[s]$, contradicting
$b' > C_3(K + a) s$ for large $C_3$.

For \emph{Filters~$F_4, F_5$} (both-remote type), apply
Lemma~\ref{lem:adv-reverse-cut} again in active-slot order
$\tau = 0, \dots, m_{\mathrm{par}} - 1$ (weights $d_v$, threshold $K$,
$\varepsilon := 1/32$), giving $\mathcal{P}_0^{\mathrm{int}}, \dots, \mathcal{P}_{m_{\mathrm{par}}}^{\mathrm{int}}$,
subgraphs $G'^{(\tau)}$ (links from slots $\le \tau$; $G'^{(-1)}$ empty), and
$\le \frac{1}{32} b' + O(K s)$ unretained links. Set
$r := \lceil \sqrt{m'} \rceil$ and, for $v \in S$,
$j(v) := \min\{\tau \in \{0, \dots, m_{\mathrm{par}} - 1\} : d(\text{block of } v \text{ in } \mathcal{P}_{\tau + 1}^{\mathrm{int}}) \ge (m')^2\}$
(or $\infty$). Every retained link $vw$ in slot $\tau$ ($v$ on issuing side
$x_t$) inside a block of volume $\ge (m')^2$ falls into \emph{Case~1}
($j(v) = \tau$) or \emph{Case~2} ($j(v) < \tau$, so $\tau \ge 1$ and $v$'s block
$A \in \mathcal{P}_\tau^{\mathrm{int}}$ has $d(A) \ge (m')^2$). By
Lemma~\ref{lem:tight-short-rights}(2), $x_t$'s old color-$c_t$ tree was built
entirely in slots $< \tau$, so $v \in C_{\mathrm{near}}(t) := B_1^{H_\tau}(x_t)$
always (even if $y_t$ already received children earlier in slot $\tau$). Set
$C_{\mathrm{far}}(t) := B_{r + 2}^{H_\tau}(x_t)$, issuing empty queries at all
non-proposal nodes (including auxiliary cuts). Because $C_{\mathrm{near}}(t)$
and $C_{\mathrm{far}}(t)$ are cliques in $H_\tau^2$ and $H_\tau^{2 r + 4}$
($2 r + 4 = O((m' + 1)^2)$), and every slot-$\tau$ proposal ($\tau \ge 1$) has
$r_{x_t} \ge s_\tau \ge (s_\tau - h_{\mathrm{slot}}) + \Delta_{\mathrm{cut}}$
(for $\tau = 0$, $H_0$ is empty so $I(\{x_t\}) = 0$),
Lemma~\ref{lem:tight-obs-order}(3a) gives, for any observation-tree law,
\begin{equation}\label{eq:tsg-local-info}
  \sum_{t \text{ in slot } \tau} \Exp\bigl[I(C_{\mathrm{near}}(t))\bigr] = O(J),
  \qquad
  \sum_{t \text{ in slot } \tau} \Exp\bigl[I(C_{\mathrm{far}}(t))\bigr] = O(J r).
\end{equation}
Require $F_4$ and $F_5$ to bound Case~1 and Case~2 links each by
$\frac{1}{8} b' + C_4(K + a) s$:
\begin{itemize}
  \item \emph{Filter~$F_4$ (Case~1: $j(v) = \tau$).} Set $w_v \equiv 1$ and
    apply Lemma~\ref{lem:adv-reweight} with
    $X_u := \#\{v \in S \cap C_{\mathrm{near}}(u) : j(v) = \tau\}$ in slot
    $\tau$. Since
    $j(v)$ takes $\le m' + 1$ values, telescoping KL gives
    $\Exp[\sum_{t, v \in S} \phi(q_{v, j(v)}(c_t) / q_v(c_t))] \le \ln(m' + 1)\,\Exp[s]$.
    As $\ln(m' + 1) = o(J) \ll p_{\min}^{1/8} - \frac{1}{8}\ln p_{\min} - 1 \le \phi(p_{\min}^{-1/8})$,
    surviving Case~1 hits with $q_{v, \tau}(c_t) < p_{\min}^{-7/8}$ have
    expectation $o(\Exp[s])$. For each $\tau$ with
    $M_\tau := \Exp_{\Prb}[\#\{v \in S : j(v) = \tau\}] > 0$, tilting by
    $\widetilde{\Prb}_\tau(\omega, v) := \Prb(\omega)\ind_{\{v \in S(\omega),\, j(v) = \tau\}} / M_\tau$
    and applying~\eqref{eq:tsg-local-info} bounds the expected sum of
    $\phi(q_{v, \tau}(c_t) / \widetilde{q}_{C_{\mathrm{near}}(t)}(c_t))$ by
    $O(J) M_\tau$. Each remaining Case~1 hit has $v \in C_{\mathrm{near}}(t)$
    and $q_{v, \tau}(c_t) / \widetilde{q}_{C_{\mathrm{near}}(t)}(c_t) \ge c_1 p_{\min}^{1/8}$,
    contributing $\phi(\cdot) \ge \frac{1}{16}\ln p_{\min} = \Omega(J)$. Summing
    over $\tau$ ($\sum_\tau M_\tau \le \Exp[s]$) leaves $O(\Exp[s])$ hits,
    contradicting $\frac{1}{8} b' + C_4(K + a) s$ for large $K, C_4$.
  \item \emph{Filter~$F_5$ (Case~2: $j(v) < \tau$).} Set $w_v = d_v$ and apply
    Lemma~\ref{lem:adv-reweight} with
    $X_u := \sum_{z \in S \cap C_{\mathrm{far}}(u)} d_z$. Tilting by
    $d_z / \Exp_{\Prb}[d(S)]$ and summing~\eqref{eq:tsg-local-info} over the
    $\le m'$ active slots gives
    \begin{equation}\label{eq:tsg-far-total}
      \Exp_{\Prb}\!\left[\sum_{t} \sum_{z \in S \cap C_{\mathrm{far}}(t)}
        d_z\, \phi\!\left(\frac{q_z(c_t)}{\widetilde{q}_{C_{\mathrm{far}}(t)}(c_t)}\right)\right]
      \le O(m' J r)\,\Exp_{\Prb}[d(S)].
    \end{equation}
    On a surviving Case~2 hit $vw$ at draw $t$ in slot $\tau \ge 1$, let
    $A \in \mathcal{P}_\tau^{\mathrm{int}}$ be $v$'s block ($d(A) \ge (m')^2$).
    Put $c_2 := 14^{-3}$, $C_5 := 12 \cdot 14^2 = 2352$, and
    $\tau_l := C_5(\eta \ln p_{\min} / (l + 1)^2 + \sqrt{\eta \ln p_{\min}} / (l + 1))$.
    Build $L_0 := \{v\} \subseteq L_1 \subseteq \dots \subseteq L_{\mathrm{stop}} \subseteq A$
    for $0 \le i < r$ (halting early if $d(L_i) \ge d(A) / 2$), maintaining
    $L_i \subseteq B_{i + 1}^{H_\tau}(x_t)$, $d(L_i) \ge c_2(i + 1)^3$, and
    $|f_t(z) - f_t(v)| \le \sum_{l=0}^{i-1} \tau_l$ on $L_i$: at step $i < r$
    with $d(L_i) < d(A) / 2$, all $\ge K d(L_i)^{2/3}$ links of $G'^{(\tau - 1)}$
    leaving $L_i$ in $A$ already lie in $G'_{t - 1}$ by
    Lemma~\ref{lem:tight-obs-order}(3) (as $L_i \subseteq B_r^{H_\tau}(x_t)$),
    and at most half satisfy $|f_t(u) - f_t(z)| > \tau_i$
    (else~\eqref{eq:adv-edge-energy} gives
    $D_{\mathrm{old}}(t) > \frac{1}{12} K c_2^{2/3} C_5 \eta \ln p_{\min} = \eta K \ln p_{\min}$,
    contradicting~\eqref{eq:tsg-prob-lb}); adding the opposite endpoints
    $\Delta L_i$ gives
    $d(\Delta L_i) \ge \frac{1}{2} c_2^{2/3}(i + 1)^2 = 7 c_2(i + 1)^2 \ge c_2((i + 2)^3 - (i + 1)^3)$.
    Since $r \le 2\sqrt{m'}$ gives $c_2 r^3 \le 8 c_2 (m')^{3/2} < \frac{1}{2}(m')^2$, upon halting
    $d(L_{\mathrm{stop}}) \ge \min((m')^2 / 2, c_2(r + 1)^3) \ge c_2 r^3$ and
    $L_{\mathrm{stop}} \subseteq C_{\mathrm{far}}(t)$. Fixing
    $\eta := \min\{10^{-4}, 1 / (32 C_5)\}$ and using~\eqref{eq:tsg-mprime-rate}
    ($\ln r = o(\sqrt{J})$, $\sqrt{\ln p_{\min}} = \Theta(\sqrt{J})$),
    \[
      \sum_{l=0}^{r-1} \tau_l
      \le 2 C_5 \eta \ln p_{\min}
          + C_5 \sqrt{\eta \ln p_{\min}}\,(1 + \ln r)
      < \frac{1}{8}\ln p_{\min}
    \]
    for large $X$. Hence every $z \in L_{\mathrm{stop}}$ satisfies
    $q_z(c_t) \ge p_{\min}^{-7/8}$, so
    $\phi(q_z(c_t) / \widetilde{q}_{C_{\mathrm{far}}(t)}(c_t)) = \Omega(J)$,
    contributing $\Omega(J r^3)$ to~\eqref{eq:tsg-far-total}. Dividing by
    $\Omega(J r^3)$ and using $m' / r^2 \le 1$ bounds expected surviving Case~2
    hits by $C_6 \Exp_{\Prb}[s + 2 b' / K]$ ($C_6$ independent of $K$). Picking
    $K$ large so $\varepsilon + C_8 / (\eta K) + 2 C_6 / K < 1/16$
    ($\varepsilon = 1/32$) and then $C_4$ large contradicts
    $\frac{1}{8} b' + C_4(K + a) s$.
\end{itemize}
Since $a \ge 2$ and $K, C_3, C_4$ depend only on $C_{\mathrm{tree}}$, setting
$C_{\mathrm{gm}} := \max\{C_3(K + 1),\, 2 C_4(K + 1),\, 10^5 K\}$ (absorbing the
$(5 + \frac{2000 \cdot 1024}{27}) K s \le 10^5 K s$ term of
Lemma~\ref{lem:adv-reverse-cut}(3) at $\varepsilon = 1/32$) proves~(1a) and~(1b).

\paragraph{Part~(2): Plug-in closure.}
Run $F_1, \dots, F_5$ alongside the plug-in small-set filter (valid since
$F_1, \dots, F_5$ accept arbitrary legal decisions at all auxiliary cuts). At
each non-omitted primary proposal $t$, deleted sets have total $\mu_t$-mass
$\le 5\rho_0 + \rho_{\mathrm{sm}} < 1$; pick the lexicographically first
surviving color.

Suppose for contradiction~\eqref{eq:tsg-par-bound} first fails immediately after
some proposal $t^*$ (checking excess \emph{before} applying earlier-peer
pressure to newly formed trees at any subsequent roster cut). Just before $t^*$,
Part~(1) and the plug-in bound apply, and $|R_\tau(v)| \le Q$ held at every
prior roster cut. Fix nonempty $S \subseteq V$ ($s = |S|$) and concatenate paths
on $T \cap S$ at each primary merger in each color before $t^*$, preserving
internal order and orienting each final path as in
Lemma~\ref{lem:tight-path-concat}. The resulting $\excop_{\mathrm{par}}^{\mathrm{pre}}(S)$
links have per-color degree $\le 2$ and split into the three personal-end
families ($\le 3 C_{\mathrm{gm}} a s$ total by Part~(1a)) and the both-remote
family $G_{\mathrm{rem}}$. By Lemma~\ref{lem:tight-path-concat}, each earlier
tree is contiguous along its final oriented path, so splitting
$G_{\mathrm{rem}} = G_{\mathrm{L}} \sqcup G_{\mathrm{R}}$ by whether a link's
specified arm is its left or right endpoint gives two both-remote selected
families with the one-future-arm property. This property is hereditary for any
restriction $G'[U]$ ($U \subseteq S$), including when two links share a
receiving center in the same slot, as dropping links cannot create a second
future specified arm in any old tree.

For each $G' \in \{G_{\mathrm{L}}, G_{\mathrm{R}}\}$ ($b' = |E(G')|$), form its
slot-ordered partitions $\mathcal{P}_0^{\mathrm{int}}, \dots, \mathcal{P}_{m_{\mathrm{par}}}^{\mathrm{int}}$
at threshold $K$. By Part~(1b), unretained links plus links retained in blocks
of volume $\ge (m')^2$ total $\le \frac{9}{32} b' + 2 C_{\mathrm{gm}} a s$.
The inclusion-maximal blocks $U$ of volume $d(U) < (m')^2$ across these
forward-coarsening partitions are pairwise disjoint with $|U| \le d(U) < (m')^2$
and contain all remaining retained links; applying~\eqref{eq:tsg-plugin} to each
$G'[U]$ bounds them by $\sum_U C_{\mathrm{sm}}(a + 1)|U| \le C_{\mathrm{sm}}(a + 1) s$.
Since $a \ge 2$, $\frac{23}{32} b' \le (2 C_{\mathrm{gm}} + \frac{3}{2} C_{\mathrm{sm}}) a s$,
so $|E(G_{\mathrm{L}})| + |E(G_{\mathrm{R}})| \le \frac{64}{23}(2 C_{\mathrm{gm}} + \frac{3}{2} C_{\mathrm{sm}}) a s \le (6 C_{\mathrm{gm}} + 5 C_{\mathrm{sm}}) a s$.
Adding $3 C_{\mathrm{gm}} a s$ and $\le 1 \le a s$ for the single merger $t^*$
(Lemma~\ref{lem:adv-departure}(1)) yields
\[
  \excop_{\mathrm{par}}(S)
  \le \bigl(9 C_{\mathrm{gm}} + 5 C_{\mathrm{sm}} + 1\bigr) a s
  < C_s a s = L_s |S|
\]
by~\eqref{eq:tsg-Cs}, contradicting a first violation at $t^*$ and
proving~\eqref{eq:tsg-par-bound}.

\paragraph{Part~(3): Assembly, rank volume, and derandomization.}
In one short stage, all-set excess sums to at most $2 t_{\mathrm{lo}} C_s a |S|$
from the lower pools (Part~(2)), $C_{\mathrm{up}} a |S|$ from the upper pool
(Lemma~\ref{lem:tight-upper-short}(3)),
$8 t_{\mathrm{lo}} C_{\mathrm{om}} a |S| + t_{\mathrm{lo}} a |S|$ from the
omitted-date palettes (Lemma~\ref{lem:tight-omitted-dates}), and $a |S|$ from
the strip reserve (arboricity). Taking $C_{\delta, s}$ above $4$ times the sum
of these coefficients gives $\excop_{\mathrm{short}}(S) \le \frac{1}{4}\delta_s |S|$
deterministically; no circularity arises since all palette multipliers are
chosen \emph{last}, after $C_{\delta, s}$.

For~(a), Lemma~\ref{lem:adv-departure}(2) bounds new missed designations by
$\delta_s = O(C_{\delta, s} a)$ per short transition
($\le k_s \delta_s = O(C_{\delta, s} a q \sigma)$ overall) and
$\delta_L = O(aT)$ per long transition ($O(aq)$ overall,
Lemma~\ref{lem:tight-long-grid}(3)). Because eligible isolated singletons retain
eligibility upon departure, a new miss requires belonging to a nontrivial
color-$c$ tree ($|T| \ge 2$), hence an actual personal use in that stage; extra idle bars (monitor bars, declarations, or idle
roster losses) create no new misses.

For~(b), by Lemmas~\ref{lem:tight-long-grid}(1)
and~\ref{lem:tight-short-rights}(1), every vertex has stage degree $o(aq)$ in
the strip reserve (across Line~\ref{line:tsg-strip} and all
$t_{\mathrm{lo}} = O(1)$ lower-pool systems). Taking $C_P^{\mathrm{res}}$ large
after $C_{\delta, s}$ makes $\lceil C_P^{\mathrm{res}} a q \sigma \rceil$ absorb
both endpoints' prior misses ($\le 2 k_s \delta_s = O(C_{\delta, s} a q \sigma)$),
local departure vetoes ($\le 2 \delta_s$), and current-stage reserve incidences
($o(aq)$), so greedy matching succeeds with excess $\le a |S|$. All other
short-stage assignments also succeed deterministically on disjoint even/odd
stage inventories. By Lemma~\ref{lem:adv-departure}(3), first-departure freeze
and Hall designations keep every main color a global forest; by
Lemma~\ref{lem:adv-departure}(4), every unequal-stage private crossing color
(Lines~\ref{line:tsg-xlong} and~\ref{line:tsg-xshort} of
Algorithm~\ref{alg:tsg-cascade}; $16 a k_s = O(a q \sigma)$ short,
$16 a k_L = O(a q / T)$ long) forms a global forest since each edge goes from a
lower to a strictly higher stage with outdegree $\le 1$ per color. Summing the
long ($O(aq)$), upper ($O(C_P^{\mathrm{up}} C_0 a q \sigma)$), reserve
($O(C_P^{\mathrm{res}} a q \sigma)$), crossing ($O(a q \sigma)$), and lower
($P_{\mathrm{lo}}^{\mathrm{tot}}$) palettes yields the stated budget.

For~(c), assign disjoint nearby integer levels to permanent cuts of all
$t_{\mathrm{lo}} = O(1)$ lower-pool systems, long-stage block cuts, and any
concurrent $\lambda \ge g_0$ procedure so $m_{\mathrm{cut}} = 1$ (valid since
$h_{\mathrm{slot}} \gg t_{\mathrm{lo}}$). At every frozen-completed state,
non-physical rank-volume charges are at most $\frac{1}{2}\gamma_{\mathrm{sg}} F$
from small-gap links, long block cuts, and long departure floors
(Lemma~\ref{lem:tight-long-grid}(3));
$(4 / C_{\mathrm{cut}}^{\mathrm{ro}}) F \le \frac{1}{4}\gamma_{\mathrm{sg}} F$
from lower-pool roster cuts (Lemma~\ref{lem:adv-rankcut}(1), $m_{\mathrm{cut}} = 1$,
$C_{\mathrm{cut}}^{\mathrm{ro}} = \lceil 16 / \gamma_{\mathrm{sg}} \rceil$);
$4 \cdot 2^{-100J} F = o(F)$ from short departure floors
(Lemma~\ref{lem:adv-volume}(1a), $\ell = 100J$, $R_\delta = 1$, $\beta_i = 0$);
and $0$ from fine, microinterval, and observation-only cuts
(Lemma~\ref{lem:tight-obs-order}(2))---totaling $\le \gamma_{\mathrm{sg}} F$.
Only the $2 k_L$ long-stage parity instances use randomness, failing with total
probability $2^{-\Omega(X)}$ (Lemma~\ref{lem:tight-long-grid}(3)). Applying
Lemma~\ref{lem:adv-volume}(2) (frozen completion) and
Lemma~\ref{lem:adv-standard-closure} (via Proposition~\ref{prop:toolkit-minimax})
excludes capacity overflow, unfinished cleanup, or rank reaching $X$
($F \le 2n$, $r_{\max} < X$) and produces a deterministic online policy.
\end{proof}

\section{Moving stars and accelerated active periods}
\label{sec:tight-active-periods}

Section~\ref{sec:tight-short-grids} (Theorem~\ref{thm:tight-short-closure}(1))
reduces the lower-pool all-set excess bound of the short star grid---without
any short-cycle girth test---to controlling selected families of
\emph{both-remote} primary links on small vertex sets. Unlike the matching
setting, where a tracked color changes actor at most once per interval, a
transmitting issuer may join a receiving star whose center later yields the
color to a subsequent transmitting child. Thus a scoring proposal between two
remote members can involve a former child of the center, leaving the physical
center unknown at the earliest appointment decisions. In the three-level nested
appointment tables of Lemma~\ref{lem:tight-nested-tables}, at most two earlier
spokes (one of a moving arm and one of the scoring proposal) are needed to
identify the actors; at one of the three levels, neither falls inside the common
parent on a \emph{different} child date, yielding a bounded-depth single-star
collision test (Lemma~\ref{lem:tight-three-entries}).

We execute this argument directly on the accelerated lower-pool architecture,
which adds two modular upgrades to Section~\ref{sec:tight-short-grids}. First,
all lower dyads share a fixed partition of $[P]$ into pairwise disjoint,
varying-width slices $S$ of sizes $P_S = P^{1 - o(1)}$, with stage-wide
permanent per-color directions and the pre-issue clock reuse rule
$T_S(\tau) - T_S(\tau') \ge g$. A receiving center may accept up to
$L_g = C_1^{\mathrm{rec}} g 2^{2g}$ issues of dyad $g$ per color per active
period, without agreement between a receiver and different transmitters' dyad
assignments. To avoid spending $\Theta(g)$ bits per change encoding a winning
receipt's ordinal, we drop receipt ordinals: a continuing arm at a receiving
center requests a speculative addition on \emph{every} candidate receipt in its
color while held there, financed by asymmetric slice-scaled gates
$F_g P_S R_{x, c}\,\ind_{\mathrm{pass}}$ on flagged transmitting transfers and
$P_S R_{y, c}\,\ind_{\mathrm{pass}}$ on receiving holds
($F_g = 2^{C_F(g + 1)}$). Even when a second-leg addition at a center mixes
labels gated at the center with labels retaining an earlier transmitting child's
gate of arbitrary dyad $f$, the normalized mass per candidate answer stays at
most $(1 + \sum_f L_f / F_f) / P_S = O(1 / P_S)$.

Second, we refine each coarse unit interval of width $h$ into $K_*$ fine
observation slots of width $h_{\mathrm{slot}} = h / K_*$ (at most
$m' = K_* m$ active fine slots per parity) while keeping $O(m + G)$ active
periods and $O(m + G)$ total clock advance per slice. Because paying per slot
would give $O(m' Q)$---too large when $K_*$ is super-polynomial in $J$---we
replace per-slot roster counts by \emph{terminal period weights} $R_{x, c, D}$
counting only selected retained arms, replace per-slot tags by sparse
chronological descriptions attached at block formation and tracking start
(giving~\eqref{eq:tight-ap-tags}), and recover the near-singleton membership
boost via refined terminal tracking events, per-(slot, slice) smooth ratio
monitors, and $(S, D)$-indexed neighborhood queries. We parameterize the whole
theorem by an abstract clocked slice schedule with deterministic per-slice
TX/RX hit caps plus an explicit movement-tag and initial-gate interface,
instantiated in Section~\ref{sec:tight-main} via
Theorem~\ref{thm:tight-tiled-sched} and Lemma~\ref{lem:tight-mw-filter};
Remark~\ref{rem:tap-unaccel} records the coarse-slot case $K_* = 1$.

\paragraph{Organization.}
Section~\ref{subsec:tap-setup} fixes slot scales and defines clocked slice
schedules (Remark~\ref{rem:tap-tiled-inst} checks compatibility with
Theorem~\ref{thm:tight-tiled-sched} and Lemma~\ref{lem:tight-mw-filter}).
Section~\ref{subsec:tap-menus} establishes shared-slice menus, cross-slot
spreading, the receipt cap, and tree sizes
(Lemma~\ref{lem:tight-visiting-menus}).
Sections~\ref{subsec:tms-setting}--\ref{subsec:tms-rest} then develop the
small-set analysis (including asymmetric slice-scaled gates in
Section~\ref{subsec:tap-gates}, Lemma~\ref{lem:tight-visiting-gates}): layered
filters and losing trees (Lemma~\ref{lem:tap-losing-tree}), terminal reductions
(Lemma~\ref{lem:tap-reductions}), accounts and queries
(Lemmas~\ref{lem:tap-accounts} and~\ref{lem:tap-query}), the fresh family
(Lemma~\ref{lem:tap-fresh}), period weights and sparse tags
(Lemma~\ref{lem:tap-tag-cost}), score types and three-entry tests
(Lemma~\ref{lem:tight-visiting-scores}), denominators, declarations, and
monitors (Lemma~\ref{lem:tap-monitors}), movement and birth payments
(Lemma~\ref{lem:tap-moves}), physical and near scores
(Lemmas~\ref{lem:tap-phys} and~\ref{lem:tap-near}), and restorations with the
two-account solve (Lemmas~\ref{lem:tap-rest} and~\ref{lem:tap-solve}).
Section~\ref{subsec:tap-accel} deduces the accelerated active-period theorem and
small-gap closure (Theorem~\ref{thm:tight-accel-periods}).

\subsection{Clocked slice schedules, permanent directions, and slot scales}
\label{subsec:tap-setup}

Following the Part~IV standing conventions and
Section~\ref{sec:tight-short-grids} (\eqref{eq:tsg-standing},
\eqref{eq:tsg-scales}, \eqref{eq:tsg-lengths}, \eqref{eq:tsg-counts},
and~\eqref{eq:tsg-split}), we
take $2 \le a \le X^{\delta_1}$ ($\delta_1 := 10^{-300}$),
$q := \Pow(\sqrt{X / J})$, $J_0 := \Pow(J)$, $T := \Pow(X^{0.08})$,
$g_0 := \lceil J / 100 \rceil$, and
$\mathcal{G} := \{1, 2, 4, \dots\} \cap [1, g_0)$ (using $\ln$ for natural
logarithms and KL divergences, $\log_2$ for bits). To avoid collisions with
color slices $S \in \mathcal{S}$, the arboricity ceiling $a$, and slice periods
$D$, we write $V_* \subseteq V$ ($s := |V_*|$) for a terminal vertex subset,
$\mathfrak{a} \in \prod_{k < i} [U_k]^2$ for a level-$i$ appointment parent
index, and $D_{\mathrm{sub}} := \pi q$ ($\pi = J_0^{-8}$) for the long-grid
subdivision width of~\eqref{eq:tsg-lengths}.

\paragraph{Coarse and fine slot scales.}
Fix a power-of-two constant $C_0 \ge 2^{14}$ (enlarged below independently of
$C_s, C_q, \sigma, C_P$) and a power-of-two parameter $\sigma \ge 1$ with
$C_0 \sigma^2 \le J_0$ (allowing either fixed $\sigma$ or $\sigma \to \infty$).
Recall $W_0 = q J_0 / \sigma$ and the dyad split~\eqref{eq:tsg-split}:
\[
  \delta := \frac{1}{C_0 \sigma^2} \le 10^{-4},
  \qquad
  G := \Pow_\le(\delta J_0) = \frac{J_0}{C_0 \sigma^2} \in [\delta J, 2\delta J),
\]
partitioning $\mathcal{G}$ into $\mathcal{G}_{\mathrm{lo}} = \{g \in \mathcal{G} : g \le G\}$
and $\mathcal{G}_{\mathrm{hi}} = \{g \in \mathcal{G} : G < g < g_0\}$. Fix any
nonempty lower-dyad subset $\mathcal{G}_{\mathrm{sub}} \subseteq \mathcal{G}_{\mathrm{lo}}$
with $g_* := \max \mathcal{G}_{\mathrm{sub}} \le G$ (canonically
$\mathcal{G}_{\mathrm{sub}} = \mathcal{G}_{\mathrm{lo}}$ and $g_* = G$).

Define the coarse unit-interval width $h$, coarse interval count $m$, and
unit-time weighted-issue budget $p$ by
\begin{equation}\label{eq:tap-coarse}
  h := \frac{C_0 q}{\sigma},
  \qquad
  m := \frac{W_0}{h} = \frac{J_0}{C_0},
  \qquad
  p := 128\, a h = \frac{128\, C_0 a q}{\sigma}.
\end{equation}
For sufficiently large $X$ (so that $J_0 \ge 2 C_0$ and $\sigma \le q$), both
$h$ and $m$ are positive-integer powers of two satisfying
\begin{equation}\label{eq:tap-mG}
  \frac{J}{C_0} \le m < \frac{2 J}{C_0},
  \qquad
  G = \frac{m}{\sigma^2} \le m,
  \qquad
  m + G \le 2 m < \frac{4 J}{C_0}.
\end{equation}
Let $K_* \ge 1$ be a power-of-two refinement factor and define the fine slot
width, count ceiling $m'$, and per-parity slot count $m_{\mathrm{par}}$ by
\begin{equation}\label{eq:tap-fine}
  h_{\mathrm{slot}} := \frac{h}{K_*},
  \qquad
  m' := K_* m = \frac{W_0}{h_{\mathrm{slot}}},
  \qquad
  m_{\mathrm{par}} := \frac{W_0}{2 h_{\mathrm{slot}}} = \frac{m'}{2} \le m',
\end{equation}
assuming the growth rate
\begin{equation}\label{eq:tap-mprime}
  \ln(2 m') = o\bigl(J^{1/3}\bigr)
\end{equation}
(implying~\eqref{eq:tsg-mprime-rate}, $K_* \le m' = X^{o(1)}$, and that
$h_{\mathrm{slot}} = C_0 q / (\sigma K_*) = X^{1/2 - o(1)} \ge 1$ is a power of
two with $2 h_{\mathrm{slot}} \mid W_0$ for large $X$; this holds both for
$K_* = 1$ and $K_* = 2^{O(Y Z)}$).

Inside each short stage $[s_{\mathrm{st}}, s_{\mathrm{st}} + W_0 + 100J)$,
split the $m' = W_0 / h_{\mathrm{slot}}$ aligned intervals of width
$h_{\mathrm{slot}}$ into even and odd slot parities, giving each
(stage parity, slot parity) its own disjoint lower-pool palette $[P]$ and
omitted-date palettes. Fixing one (stage parity, slot parity), its
$m_{\mathrm{par}} = m' / 2$ active fine slots $\tau = 0, \dots, m_{\mathrm{par}} - 1$
have lower ranks $s_\tau = s_{\mathrm{st}} + 2\tau h_{\mathrm{slot}}$ (even) or
$s_\tau = s_{\mathrm{st}} + (2\tau + 1) h_{\mathrm{slot}}$ (odd), separated by
inactive slots $[s_\tau - h_{\mathrm{slot}}, s_\tau)$. Treating trailing indices
$m_{\mathrm{par}} \le \tau < m'$ as vacuously inactive, we write slot ranges as
$\{0, \dots, m' - 1\}$; one \emph{unit of time} equals $K_*$ active fine slots.

By Section~\ref{subsec:tsg-long} and Lemma~\ref{lem:tight-obs-order}(4), while
$r_{\max} < 4X$, in every fine slot $\tau$ and final date $d$ of $\tau$:
\begin{itemize}
  \item each vertex issues small-gap copies of total weight at most
    $128 a h_{\mathrm{slot}} = p / K_*$ in $\tau$ (so $a h_{\mathrm{slot}} = p / (128 K_*)$);
  \item for each $g \in \mathcal{G}_{\mathrm{sub}}$, each vertex issues at most
    $p / (K_* B g)$ copies of dyad $g$ in $d$, and is incident to at most
    $64 a h_{\mathrm{slot}} 2^{2g} / B \le C_{\mathrm{rx}}\, p 2^{2g} / (K_* B)$
    copies of dyad $g$ in $d$, with $C_{\mathrm{rx}} := 1$.
\end{itemize}
Assume $P \in \Z_{\ge 2}$ satisfies~\eqref{eq:tsg-P-range}
($\max\{a h_{\mathrm{slot}}, a q / \sigma\} \le P \le a q X^{o(1)}$); then~\eqref{eq:tsg-P-scale}
gives $X^{1/2 - o(1)} \le P \le X^{1/2 + \delta_1 + o(1)} \le X$,
$\log_2 P \ge \frac{4}{9} J$, $a \le X^{\delta_1} \le P^{3\delta_1}$,
$2^{2 g_*} \le 2^{2G} \le 2^{4\delta J} \le P^{10\delta}$, and
$K_0 = \Pow(J^4 g_* 2^{2 g_*}) \le 2 J^4 g_* P^{10\delta} = P^{10\delta + o(1)}$
(hence $K_0 = P^{o(1)}$ if $\sigma \to \infty$, and $K_0 \le P^{11\delta}$ for
fixed $\sigma$ and large $X$).

\paragraph{Clocked slice schedules.}
For this slot parity and palette $[P]$ serving $\mathcal{G}_{\mathrm{sub}}$, a
\emph{clocked slice schedule} with constants
$C_T \ge 1$ and $C_{\mathrm{tx, per}}, C_{\mathrm{rx, date}}, C_{\mathrm{rx, per}} > 0$
(bounded above by fixed constants independent of $C_0, \sigma, C_s, C_q, C_P$)
and load parameters $\varepsilon_{\mathrm{tx, date}}, \varepsilon_{\mathrm{win}} > 0$
specifies the following across all stages of the parity (with isomorphic
per-stage slices after the static permutations of
Lemma~\ref{lem:tight-nested-tables}):
\begin{enumerate}
  \item[\textup{(S1)}] \emph{Fixed slice partition and sizes.} A fixed partition
    of (a subset of) $[P]$ into a finite nonempty collection $\mathcal{S}$ of
    pairwise disjoint slices $S$ of sizes $P_S := |S| \ge P_{\min}$, with
    $S_{\mathrm{tot}} := |\mathcal{S}|$ and $P_{\min} := \min_{S \in \mathcal{S}} P_S$
    satisfying
    \begin{equation}\label{eq:tap-sched-sizes}
      J \cdot S_{\mathrm{tot}} = P^{o(1)},
      \qquad
      P_{\min} = P^{1 - o(1)},
      \qquad
      \frac{p}{K_* J^4} = o(P_{\min}).
    \end{equation}
  \item[\textup{(S2)}] \emph{Active periods and pre-issue clocks.} For each
    slice $S \in \mathcal{S}$, a fixed subset of \emph{active slots} inside
    $\{0, 1, \dots, m' - 1\}$ partitioned into pairwise disjoint contiguous
    blocks of fine slots called \emph{active periods}, together with a fixed
    nondecreasing real-valued clock
    $T_S : \{0, 1, \dots, m' - 1\} \to \R$ that is constant on each active
    period of $S$ (and on each maximal run of inactive slots), such that $S$ has
    at most $C_T(m + G)$ active periods in the stage and satisfies
    \begin{equation}\label{eq:tap-clock-adv}
      T_S(m' - 1) - T_S(0) \le C_T(m + G).
    \end{equation}
    A primary proposal $e = (x \to y)$ of dyad $g \in \mathcal{G}_{\mathrm{sub}}$
    in slot $\tau$ may be assigned a color $c \in S$ only if $\tau$ is an active
    slot of $S$ and, whenever $x$ previously issued an \emph{actual} color-$c$
    proposal in a slot $\tau' \le \tau$ of this stage (whether or not that
    earlier issue affected any tracked member), the pre-issue clock gap satisfies
    \begin{equation}\label{eq:tap-clock-rule}
      T_S(\tau) - T_S(\tau') \ge g.
    \end{equation}
    In particular, since $g \ge 1$ and $T_S$ is constant on each active period,
    a transmitter issues any $c \in S$ at most once per active period of $S$
    (even if it wins the vote) and never in an inactive slot of $S$.
  \item[\textup{(S3)}] \emph{Candidate weighted slice offers.} At every
    non-omitted primary proposal $e = (x \to y)$ of dyad
    $g \in \mathcal{G}_{\mathrm{sub}}$ in slot $\tau$ (with distinct
    $W_0$-headers $z_x \neq z_y$), the schedule deterministically and predictably
    (from history strictly before choosing $e$'s color, independent of future
    labels and any trial posterior) supplies a nonempty subset
    $\mathcal{S}_e \subseteq \{S \in \mathcal{S} : \tau \text{ is active for } S\}$
    and positive predictable probabilities $\{\tilde{p}_{e, S}\}_{S \in \mathcal{S}_e}$
    summing to $1$, with both endpoints observing $\mathcal{S}_e$ and testing
    each $c \in S$ against the same absolute slice $S$.
  \item[\textup{(S4)}] \emph{Deterministic per-slice TX/RX actual-use caps.}
    A history is \emph{schedule-compliant} if every non-omitted primary proposal
    $e$ picks a color $c_e \in S_e$ for some $S_e \in \mathcal{S}_e$ (with
    $\mathcal{S}_e$ updated on each prior chosen slice $S_{e'}$). On every
    schedule-compliant history, for all $v \in V$, $S \in \mathcal{S}$, active
    periods $I$ of $S$, slots $\tau \in I$, final dates $d$ of $\tau$, and
    $g \in \mathcal{G}_{\mathrm{sub}}$, let $N_{\mathrm{tx, date}}(v, S, \tau, d)$,
    $N_{\mathrm{tx, slot}}(v, S, \tau)$, and $N_{\mathrm{tx, per}}(v, S, I)$
    count actual non-omitted primary proposals \emph{issued} by $v$ (all dyads
    combined) with chosen slice $S$ in $(S, \tau, d)$, $(S, \tau)$, and $(S, I)$,
    and let $N_{\mathrm{rx, date}}(v, S, \tau, d, g)$ and
    $N_{\mathrm{rx, per}}(v, S, I, g)$ count actual non-omitted primary proposals
    of dyad $g$ \emph{received} by $v$ with chosen slice $S$ in $(S, \tau, d)$
    and $(S, I)$. Then
    \begin{align}
      N_{\mathrm{tx, date}}(v, S, \tau, d)
        &\le \varepsilon_{\mathrm{tx, date}}\, \frac{P_S}{B},
      &
      \sum_{\substack{\tau' < \tau \\ T_S(\tau) - T_S(\tau') < g}}
        N_{\mathrm{tx, slot}}(v, S, \tau')
        &\le \varepsilon_{\mathrm{win}}\, P_S,
      \label{eq:tap-hit-tx} \\
      N_{\mathrm{tx, per}}(v, S, I)
        &\le C_{\mathrm{tx, per}}\, P_S,
      &
      N_{\mathrm{rx, date}}(v, S, \tau, d, g)
        &\le C_{\mathrm{rx, date}}\, g\, 2^{2g}\, \frac{P_S}{B},
      \label{eq:tap-hit-mid} \\
      &&
      N_{\mathrm{rx, per}}(v, S, I, g)
        &\le C_{\mathrm{rx, per}}\, g\, 2^{2g}\, P_S.
      \label{eq:tap-hit-rx}
    \end{align}
    (The second inequality in~\eqref{eq:tap-hit-tx} is required only when
    $S \in \mathcal{S}_e$ for some dyad-$g$ proposal $e$ issued by $v$ in slot
    $\tau$.)
\end{enumerate}
Neither~\textup{(S3)} nor~\textup{(S4)} imposes extra rank demands or requires
local-counter agreement across vertices.

\paragraph{Permanent directions, votes, and the receipt cap.}
As in Section~\ref{subsec:tsg-rights}, equip each short stage with a static
directed binary code $(H_z)$ on $[P]$ (Lemma~\ref{lem:tight-nested-tables}(3))
indexed by each vertex's stage-wide $W_0$-header $z$, so each vertex's role
($\mathrm{TX}$ if $c \notin H_z$, $\mathrm{RX}$ if $c \in H_z$) is \emph{fixed
throughout the stage}. Retain the physical-pair fine-boundary votes and
whole-tree inactive roster cuts of Lemma~\ref{lem:tight-short-rights}, plus at
most one receipt per microinterval per color $c$ at a receiving center. For a
constant $C_1^{\mathrm{rec}} \ge 1$ chosen in
Lemma~\ref{lem:tight-visiting-menus}, also impose the deterministic per-period
receipt cap
\begin{equation}\label{eq:tap-rec-cap}
  L_g := C_1^{\mathrm{rec}}\, g\, 2^{2g}
\end{equation}
at every receiving center $y$, $c \in S$, active period $I$ of $S$, and
$g \in \mathcal{G}_{\mathrm{sub}}$, where $g$ is the actual dyad of the original
physical issue (no transmitter-receiver weight agreement is needed). Setting
\begin{equation}\label{eq:tap-Crev}
  C_{\mathrm{rev}} := 3 + \bigl\lceil \log_2 C_1^{\mathrm{rec}} \bigr\rceil,
\end{equation}
gives $g 2^{2g} \le L_g \le 2^{C_{\mathrm{rev}} g}$ (as $g \le 2^g$) and
\begin{equation}\label{eq:tap-Lsum}
  \sum_{g \in \mathcal{G}_{\mathrm{sub}}} L_g
  \le 2 C_1^{\mathrm{rec}}\, G\, 2^{2G}
  = P^{10\delta + o(1)},
  \qquad
  \ln\!\Bigl(1 + \sum_{g \in \mathcal{G}_{\mathrm{sub}}} L_g\Bigr)
  = O(G) = O(m)
\end{equation}
(with $\sum_{g \le G} L_g = P^{o(1)}$ if $\sigma \to \infty$, and $G \le m$
by~\eqref{eq:tap-mG}).

\begin{remark}[Compatibility with tiled fractional clocks and slice filters]
\label{rem:tap-tiled-inst}
Section~\ref{sec:tight-main} instantiates~\textup{(S1)}--\textup{(S4)} on
$\mathcal{G}_{\mathrm{sub}} = \mathcal{G}_{\mathrm{lo}}$ (with $G = 2^E \ge 256$,
horizon $M := m / 2$ giving $m_{\mathrm{par}} = K_* M$, and multiplier
$C_P \ge 2$) by running Theorem~\ref{thm:tight-tiled-sched} at each issuer on
its upper dyad stream (weight $\le p / K_*$ per fine slot, including copies
later diverted on omitted dates, per Remark~\ref{rem:tcm-stream-mono}) over
$P \in [120 C_P p,\, 120 C_P p + 12 \gamma_{\max} K_*]$ partitioned into
$S_{\mathrm{tot}} < 12 \gamma_{\max} K_*$ slices $S_{i, c, \ell}$ of size
$P_{\mathrm{unit}, i} = \lceil 20 C_P p / (R \gamma_{\max} k_i) \rceil$
($0 \le i < R$, $k_i = (2G)^i \le K_* = (2G)^{R - 1}$). By
Lemma~\ref{lem:tight-band-part}(4), $\gamma_{\max} \le 4 E^2 = O(Y^2)$ and
$R = O(Z)$, giving $K_* = 2^{O(Y Z)}$, $\ln(2 m') = O(Y Z) = o(J^{1/3})$,
\eqref{eq:tap-sched-sizes}, and~\textup{(S2)} with $C_T := 4$
(Theorem~\ref{thm:tight-tiled-sched}(1)). Passing $\{p_S(e)\}_S$ at each
non-omitted $e = (x \to y)$ through at most five instances of
Lemma~\ref{lem:tight-mw-filter} with $C_{\mathrm{filt}} := 64$---at $x$ on
$(S, \tau, d)$, incompatible windows $(S, I, g)$ with
$0 \le T_S(I) - T_S(\tau') < g$, and $(S, I)$, and at $y$ on $(S, \tau, d, g)$
and $(S, I, g)$, leaving $\mathcal{S}_e$ of $p_S(e)$-mass $> 59/64$
(Remark~\ref{rem:tcm-six-filters}), renormalized to $\tilde{p}_{e, S}$---yields~\eqref{eq:tap-hit-tx}--\eqref{eq:tap-hit-rx}
for large $X$ (by~\eqref{eq:tcm-prob-cap}, \eqref{eq:tcm-block-mass}, \eqref{eq:tcm-win-mass},
Theorem~\ref{thm:tight-tiled-sched}(2), and $\ln |\mathcal{U}| = O(\ln P) = o(P_{\min} / B)$)
with $\varepsilon_{\mathrm{tx, date}}, \varepsilon_{\mathrm{win}}, C_{\mathrm{tx, per}} = O(1 / C_P)$
and $C_{\mathrm{rx, date}}, C_{\mathrm{rx, per}} = O(C_{\mathrm{rx}} / C_P)$,
all independent of $C_0, \sigma, C_s, C_q$.
\end{remark}

\subsection{Shared-slice menus, cross-slot spreading, and tree sizes}
\label{subsec:tap-menus}

We next show that the three-level nested appointment tables of
Lemma~\ref{lem:tight-nested-tables}, augmented with cross-slot TX/RX weight
tests and varying-density cross-stage frozen tests, retain a constant fraction
of each candidate slice's raw domain on every schedule-compliant history, while
keeping every true color tree of size $2^{O(m + G)}$ and member-to-actor
distance $O(m + G)$.

\begin{lemma}[Shared-slice menus, cross-slot spreading, and tree sizes]
\label{lem:tight-visiting-menus}
Work in the lower-pool slot parity of Section~\ref{subsec:tap-setup}
(under~\eqref{eq:tsg-standing}, \eqref{eq:tsg-delta}, \eqref{eq:tsg-P-range},
and~\eqref{eq:tap-coarse}--\eqref{eq:tap-mprime}) with a clocked slice schedule
satisfying~\textup{(S1)}--\textup{(S4)}. Keep the three-level exponents~\eqref{eq:ta-exponents}
($(b_1, b_2, b_3) = (10^{-80}, 10^{-30}, 10^{-3})$,
$(e_1, e_2, e_3) = (10^{-180}, 10^{-70}, 10^{-20})$, $b_\circ = \sum_i b_i$),
$U_i, B_i, A_i, B = \prod_{i=1}^3 U_i^2 \in [P^{b_\circ}, 64 P^{b_\circ})$
of~\eqref{eq:ta-date-counts}, $K_0 = \Pow(J^4 g_* 2^{2 g_*})$ and
$D_f = \Pow(P^{0.003})$ of~\eqref{eq:tsg-K0-Df}, and strip widths
$s_{\mathrm{mic}} = \lceil X^{0.44} \rceil$,
$s_{\mathrm{fine}} = 10^4 J^4 (1 + m')^3$ of~\eqref{eq:tsg-strips}. Set
\begin{equation}\label{eq:tap-key-N}
  N := \Bigl\lceil \exp\!\bigl(J^{20} (1 + m')^{10}\bigr) \Bigr\rceil,
  \qquad
  r_{\mathrm{int}} := \bigl\lfloor J^2 \ln N \bigr\rfloor,
\end{equation}
so $\ln N = \Theta(J^{20}(1 + m')^{10}) = P^{o(1)}$ and
$r_{\mathrm{int}} = P^{o(1)}$. Fix $\tau := 10^{-2}$, $\tau_0 := 1 / 40{,}000$,
any constant $\kappa > 4 / \tau_0$ (say $\kappa := 2 \times 10^5$),
$C_1^{\mathrm{wt}} := 1200$, $C_2^{\mathrm{wt}} := 2400$,
$C_3^{\mathrm{wt}} := 4800$, and any fixed constant $C_1^{\mathrm{rec}} \ge 1$
satisfying $C_1^{\mathrm{rec}} \ge 10^5\, C_2^{\mathrm{wt}} (C_{\mathrm{rx, date}} + C_{\mathrm{rx, per}})$
(either chosen large after fixed $C_{\mathrm{rx, date}}, C_{\mathrm{rx, per}}$,
or fixed at $100$ once a large $C_P$ makes them small; always independent of
$C_0, \sigma, C_s, C_q$). Choose $\varepsilon_0 > 0$ sufficiently small depending
only on $C_2^{\mathrm{wt}}, C_3^{\mathrm{wt}}$. Suppose:
\begin{enumerate}
  \item[\textup{(M1)}] $\varepsilon_{\mathrm{tx, date}} \le \varepsilon_0$ and
    $\varepsilon_{\mathrm{win}} \le \varepsilon_0$;
  \item[\textup{(M2)}] in each stage and slot $\tau$, every site's initial
    declaration (including any cumulative union through $\tau$) removes
    $Z_{v, S, \tau}^{\mathrm{init}} \subseteq S$ with
    $|Z_{v, S, \tau}^{\mathrm{init}}| \le P_S / \kappa$ in \emph{each}
    $S \in \mathcal{S}$, and every later level-$i$ parent declaration
    ($i \in \{1, 2, 3\}$) removes $Z_{v, S} \subseteq S$ with
    $|Z_{v, S}| \le P^{1 - e_i}$ in each $S \in \mathcal{S}$
    (or $\sum_{S \in \mathcal{S}} |Z_{v, S}| \le P^{1 - e_i}$);
  \item[\textup{(M3)}] across the $K_{\mathrm{st}} = O(q \sigma)$ stages of the
    parity, each vertex incurs at most $d_{\mathrm{miss}} = O(a)$ new permanent
    misses per transition (each licensed by a personal use in that stage), at
    most $\varepsilon_0 P$ accumulated permanent misses overall, at most
    $m' S_{\mathrm{tot}} \lceil P^{0.5} \rceil$ smooth running ratio-monitor
    bars per stage (at most one monitor of cap $\lceil P^{0.5} \rceil$ per slot
    and slice), and a current departure veto of size $O(a)$.
\end{enumerate}
Then, for all sufficiently large $X$ (after the fixed constants, $C_0$, $C_s$,
and the $o(1)$ rates in~\eqref{eq:tap-mprime} and~\eqref{eq:tap-sched-sizes}),
along every schedule-compliant history through any putative first violation of
an earlier price (for arbitrary legal declarations, independent of any trial
posterior or cross-site counter agreement):
\begin{enumerate}
  \item \emph{(Strip counts, displacements, raw domains, and omitted dates.)}
    Divisibility $B K_0 D_f \mid h_{\mathrm{slot}}$ holds, the strip-boundary
    matching reserve has degree $o(a q)$ at every vertex, the short personal
    list~\eqref{eq:tsg-pers-list} on any connected block of size at most
    $(m')^2$ has size at most $B^5$, every path of at most $10(m' + 1)^2$
    earlier-graph steps has rank displacement strictly below $s_{\mathrm{fine}}$,
    and the radius-$\lfloor X^{0.4} \rfloor$ disclosure guard and
    cutoff-ordering guarantees of Lemma~\ref{lem:tight-obs-order}(1)--(3) hold.
    The static tables of Lemma~\ref{lem:tight-nested-tables} exist with the
    total number of partial or complete raw-domain specifications (across all
    stages, slots, slices, dates, and key vectors) bounded by
    $\exp(P^{0.002})$, every complete raw domain $D_{\mathrm{raw}}$ on slice $S$
    obeying $0.99\, P_S / B \le |D_{\mathrm{raw}}| \le 1.01\, P_S / B$. Each
    site sets aside at most $B P^{-b_1 / 5}$ omitted final dates per slot from
    its initial declaration and at most $A_i^2 B P^{-e_i + o(1)}$ omitted final
    dates per level-$i$ parent from each later declaration; once
    $11\delta < \frac{2}{3} e_1 - 4 \cdot 10^{-9} e_1$
    (cf.~\eqref{eq:ta-omit-delta}), Lemma~\ref{lem:tight-omitted-dates} routes
    all omitted-date proposals into $O(P)$ auxiliary colors (using dedicated
    parts of size $\lfloor P_{\mathrm{omit}} / (m' A_\ell) \rfloor = \Theta(P / (m' A_\ell))$)
    with $O(a)$ all-set excess.
  \item \emph{(Cross-slot spreading, key survival, and menu width.)} Run at each
    site $v$:
    \begin{itemize}
      \item one within-slot nested-date weight test
        (Lemma~\ref{lem:tight-date-weight-tests}(1a)) per $(S, \tau)$ for TX
        issues and one separate copy per $(S, \tau, g)$ for RX receipts;
      \item one cross-slot rate-$1/B$ weight test
        (Lemma~\ref{lem:tight-date-weight-tests}(1b)) per $(S, \tau)$ for TX
        issues, targeting all complete raw domains of strictly later slots
        $\tau'' > \tau$ of the stage on slice $S$ (so if $v$ places $n$ actual
        issues in slice $S$ during slot $\tau$, at most
        \begin{equation}\label{eq:tap-cross-slot}
          O\!\left(P^{0.002} + \frac{n}{B}\right)
        \end{equation}
        of them land in any single later raw domain on $S$);
      \item one cross-slot rate-$1/B$ weight test
        (Lemma~\ref{lem:tight-date-weight-tests}(1b)) per $(S, I, g)$ for RX
        receipts, targeting all complete raw domains of strictly later slots
        $\tau'' \in I$ on slice $S$; and
      \item one cross-stage frozen-weight test
        (Lemma~\ref{lem:tight-date-weight-tests}(2)) with target densities
        $\pi_T := P_{S(T)} / (B P)$.
    \end{itemize}
    Each test updates only on actual color choices in its own slice and role
    (and actual dyad for RX tests). Then at least $(1 - o(1)) N$ priority keys
    and $(1 - 1/J) N$ symbol keys survive at every key decision. Moreover, on
    every non-omitted unequal-header primary proposal $e = (x \to y)$ of dyad
    $g \in \mathcal{G}_{\mathrm{sub}}$ (in slot $\tau$, final date $d$,
    microinterval $\nu$) and every $S \in \mathcal{S}_e$ (with complete raw
    domain $D_{\mathrm{raw}} \subseteq S$ on $(d, S)$), after removing all
    declaration exclusions, all six active weight-test vetoes, colors locked
    by~\eqref{eq:tap-clock-rule} or the same-microinterval receipt rule, colors
    reaching the receipt cap $L_g$ at $y$ in $S$'s enclosing active period $I$,
    earlier-stage permanent misses, and fine-boundary, roster-cut, monitor, and
    departure bars, the surviving legal subset
    $C_{e, S} \subseteq (H_{z_y} \setminus H_{z_x}) \cap D_{\mathrm{raw}}$ obeys
    \begin{equation}\label{eq:tap-menu-lb}
      |C_{e, S}| \ge c_{\mathrm{init}}\, \frac{P_S}{B},
      \qquad
      c_{\mathrm{init}} := \frac{1}{25}
    \end{equation}
    (and $|C_{e, S}| \le 1.01\, P_S / B$).
  \item \emph{(Active-period stars, charged-issue path weights, and reverse addresses.)}
    For every slice $S \in \mathcal{S}$, every color $c \in S$, and every
    prefix of the stage: inside each active period $I$ of $S$, contracting the
    true color-$c$ trees entering $I$ turns every active color-$c$ component
    into a directed star centered at an $\mathrm{RX}$ actor (every $\mathrm{TX}$
    actor issues at most once in $I$ and cannot receive; a center may accept
    receipts across successive slots of $I$, up to $L_g$ per dyad $g$, and
    giving way to a winning transmitter ends activity for the rest of $I$; any
    intermediate roster cut or fine-boundary reversal only removes rights). For
    every site $v \in V$, summing the dyads $g$ of all outgoing (charged) issues
    of $v$ in color $c$ through the prefix---including any final unresolved
    issue---yields
    \begin{equation}\label{eq:tap-path-sum}
      \sum_{\text{outgoing issues of } v \text{ in } c} g
      \le G + C_T(m + G).
    \end{equation}
    Given the color-$c$ history through the prefix and a component's current
    eligible representative (or the two contenders of its unresolved vote),
    every member $v$ admits a prefix-free reverse address (encoded by active
    period) of at most $C_{\mathrm{rev}}'(m + G)$ bits, where
    $C_{\mathrm{rev}}' := 1 + (C_{\mathrm{rev}} + 4)(C_T + 1) = O(C_T C_{\mathrm{rev}})$;
    for a stopped or disabled part, anchoring at either contender of its last
    merger preserves a valid reverse address through that merger at an extra
    $O(1 + G)$ bits. Consequently, every true color-$c$ tree has size at most
    \begin{equation}\label{eq:tap-D0}
      D_0 := 2^{C_{\mathrm{rev}}'(m + G)},
    \end{equation}
    satisfying $\ln D_0 = O(m + G) \le C_{\mathrm{tree}} J$ for an absolute
    constant $C_{\mathrm{tree}}$ independent of $C_0, \sigma, C_s, C_q, C_P$,
    and every member lies within at most $2 C_T(m + G) + 1 = O(m + G)$ physical
    edges of its current representative (and at most $2m$ when $K_* = 1$).
\end{enumerate}
\end{lemma}

\begin{proof}
We prove Part~(3) first, since Lemma~\ref{lem:tight-obs-order} needs
$\ln D_0 \le C_{\mathrm{tree}} J$ and Part~(3) uses only~\textup{(S2)},
permanent directions, vote/roster rules, and~\eqref{eq:tap-rec-cap}.

\paragraph{Part~(3): Active-period stars and reverse addresses.}
Fix $S \in \mathcal{S}$ and $c \in S$. By~\textup{(S2)}, let $I_1, \dots, I_r$
($r \le C_T(m + G)$) be the chronological active periods of $S$, and set
$T_c(j)$ to the constant value of $T_S$ on $I_j$ with $T_c(0) := T_S(0)$; then
$T_c(0) \le \dots \le T_c(r)$ and $T_c(r) - T_c(0) \le C_T(m + G)$
by~\eqref{eq:tap-clock-adv}. Every vertex has a permanent $\mathrm{TX}$ or
$\mathrm{RX}$ role in $c$, and within $I_j$ no transmitter issues $c$ twice
by~\eqref{eq:tap-clock-rule} (as $g \ge 1$). A center $y$ may accept multiple
issues in distinct microintervals of $I_j$, each freezing the merged tree until
its top $b_{\mathrm{top}}(\nu)$ for a permanent physical-pair vote; if $y$ loses
to a transmitting child $x$, then $x$ has spent its unique issue in $I_j$ and
cannot receive, ending component activity in $I_j$. Roster cuts and
fine-boundary reversals only permanently bar losing vertices. Thus, contracting
the true color-$c$ trees entering $I_j$, every active component forms a directed
star centered at its $\mathrm{RX}$ actor $y$, accepting at most
$L_g \le 2^{C_{\mathrm{rev}} g}$ dyad-$g$ issues across $I_j$
(by~\eqref{eq:tap-rec-cap} and~\eqref{eq:tap-Crev}).

Hence Lemma~\ref{lem:tight-path-weight} applies (killed rights only suppress
later issues, and a member entering a winning transmitter $x$ from $y$ still
respects~\eqref{eq:tap-clock-rule} before $x$'s next issue).
Lemma~\ref{lem:tight-path-weight}(1) gives
$\sum g \le G + T_c(r) - T_c(0) \le G + C_T(m + G)$, proving~\eqref{eq:tap-path-sum}
(including any final unresolved issue). Lemma~\ref{lem:tight-path-weight}(2)
with $C := C_{\mathrm{rev}}$ ($2$ bits per active period, $0$ dyad bits stepping
from winning issuer to center, $g + \lceil C_{\mathrm{rev}} g \rceil$ bits per
issuer-loss step) yields a prefix-free reverse address of at most
\[
  1 + 2 r + (C_{\mathrm{rev}} + 2)\bigl(G + C_T(m + G)\bigr)
  \le \bigl(1 + 2 C_T + (C_{\mathrm{rev}} + 2)(C_T + 1)\bigr)(m + G)
  \le C_{\mathrm{rev}}'(m + G)
\]
bits (as $m + G \ge 1$), giving~\eqref{eq:tap-D0}. By~\eqref{eq:tap-mG},
$\ln D_0 = C_{\mathrm{rev}}'(m + G) \ln 2 \le (4 C_{\mathrm{rev}}' \ln 2) J / C_0 \le C_{\mathrm{tree}} J$.
Each $I_j$ causes at most two settled representative transitions (issuer loss
and center takeover), plus at most one pending merger, giving distance at most
$2 C_T(m + G) + 1$ (and at most $2m$ when $K_* = 1$ by
Lemma~\ref{lem:tight-short-rights}(2)). For a stopped or disabled part whose
last merger joined $(x^*, y^*)$, anchoring at $x^*$ or $y^*$ costs either $1$
bit (if both contenders are given) or at most
$g + \lceil C_{\mathrm{rev}} g \rceil = O(1 + G)$ bits (to recover $x^*$ from
$y^*$).

\paragraph{Part~(1): Geometry, tables, and omitted dates.}
By~\eqref{eq:tap-fine} and~\eqref{eq:tap-mprime}, $2 h_{\mathrm{slot}} \mid W_0$,
$m_{\mathrm{par}} \le m'$, and $m' = X^{o(1)}$. Hence
Lemma~\ref{lem:tight-short-rights}(1) and~(5) yield $B K_0 D_f \mid h_{\mathrm{slot}}$,
strip-boundary reserve degree
$O(a 2^{2 g_*}(X^{0.44}(1 + m' B K_0) + J^4 (1 + m')^3(1 + W_0 / D_f))) = o(a q)$,
and personal-list size at most $B^5$ on every connected block of size at most
$(m')^2$. With $\ln D_0 \le C_{\mathrm{tree}} J$,
Lemma~\ref{lem:tight-obs-order}(1)--(3) applies: any walk of at most
$10(m' + 1)^2$ earlier-graph edges expands to at most $40 m' (m' + 1)^2$
physical edges of lag $\le 100 J$, so displacement is at most
$4000 J m' (m' + 1)^2 < s_{\mathrm{fine}}$, and the radius-$\lfloor X^{0.4} \rfloor$
guard~\eqref{eq:tsg-guard} holds since
$J (m' + 1)^3 X^{0.4} = o(X^{0.42}) = o(\Delta_{\mathrm{cut}})$.

By~\eqref{eq:tap-sched-sizes}, \eqref{eq:tap-mprime}, and~\eqref{eq:tap-key-N},
Lemma~\ref{lem:tight-nested-tables}(1)--(5) and
Remark~\ref{rem:ta-general-slices} apply (header length
$L_{\mathrm{bit}} = O(J^2 X^{0.12}) = o(P^{0.8})$ by
Lemma~\ref{lem:tight-long-grid}(1)): since $\sum_{i=1}^3 U_i \le 6 P^{0.0005}$
and $\ln N = P^{o(1)}$, at most
$\exp(O(\ln N \sum_{i=1}^3 U_i)) \le \exp(P^{0.002})$ partial or complete
raw-domain specifications exist, and every complete $D_{\mathrm{raw}} \subseteq S$
satisfies $0.99\, P_S / B \le |D_{\mathrm{raw}}| \le 1.01\, P_S / B$.

By~\textup{(M2)}, $|Z_{v, S, \tau}^{\mathrm{init}}| / P_S \le 1 / \kappa < \tau_0 / 4$,
so Lemma~\ref{lem:tight-nested-tables}(5b) omits at most $B P^{-b_1 / 5}$ final
dates per slot per site (absorbing $S_{\mathrm{tot}} = P^{o(1)}$ into
$P^{-b_1 / 4}$). Each later level-$i$ parent declaration satisfies
$|Z_{v, S}| / P_S \le P^{1 - e_i} / P_{\min} = P^{-e_i + o(1)} < \tau_i / 4$
(since $A_i \le P^{10^{-9} e_i + o(1)}$ by~\eqref{eq:ta-exp-sep}),
so~\eqref{eq:ta-later-omitted} omits at most $A_i^2 B P^{-e_i + o(1)}$ final
dates per level-$i$ parent. Under~\eqref{eq:ta-omit-delta}, each site has at
most $\sum_{g \le G} p 2^{2g} / (K_* B) \le P^{1 + 10\delta + o(1)} / B$
incidences per final date, and~\textup{(M3)} gives
$d_{\mathrm{miss}} J, b_{\mathrm{dep}} = O(a J) = o(P / (m' A_3))$ and at most
$\varepsilon_0 P \le P$ accumulated misses; Lemma~\ref{lem:tight-omitted-dates}
routes all omitted-date proposals into $O(P)$ auxiliary colors (four star
palettes plus one matching palette, dedicated parts of size
$\lfloor P_{\mathrm{omit}} / (m' A_\ell) \rfloor$) with $O(a)$ all-set excess.

\paragraph{Part~(2): Weight tests, key survival, and menu width.}
Let $\mathcal{T}$ be the family of all complete raw domains; $\ln |\mathcal{T}| \le P^{0.002}$
by Part~(1). Lemma~\ref{lem:tight-nested-tables}(2a)--(2c) gives overlap
constant $C_{\mathrm{ov}} := 2$ with rate $r(d, d')$ within a slot and slice,
$1 / B$ across distinct slots of a stage and slice, and
$\pi_T = P_{S(T)} / (B P)$ across stages (with $C_3^{\mathrm{wt}} / B \le 1$
for large $P$; fresh row indices preserve the $1 / B$ overlap across new parent
appointments and slices). Since $C_2^{\mathrm{wt}} = 2 C_1^{\mathrm{wt}}$ and
$C_3^{\mathrm{wt}} = 4 C_1^{\mathrm{wt}}$,
Lemma~\ref{lem:tight-date-weight-tests} applies to every test listed:
\begin{itemize}
  \item For the TX cross-slot test of $(v, S, \tau)$ with
    $n = N_{\mathrm{tx, slot}}(v, S, \tau)$,
    Lemma~\ref{lem:tight-date-weight-tests}(1b) bounds hits in any target $T$ of
    slot $\tau'' > \tau$ on $S$ by
    $\frac{1}{\ln 2}(P^{0.002} + C_2^{\mathrm{wt}} n / B)$,
    giving~\eqref{eq:tap-cross-slot}.
  \item At each priority-key decision, the actor avoids prior same-role priority
    keys within radius $O((m' + 1)^2)$ in the known earlier graph---at most
    $\exp(O(J (m' + 1)^2)) = o(N)$ vertices by
    Lemma~\ref{lem:tight-obs-order}(3b) and~\eqref{eq:tap-key-N}. At each
    symbol-key decision, enforcing~\eqref{eq:ta-init-row} on all
    $S \in \mathcal{S}$ excludes at most $N / J$ keys by
    Lemma~\ref{lem:tight-nested-tables}(5b).
\end{itemize}

Fix a non-omitted unequal-header primary proposal $e = (x \to y)$ of dyad
$g \in \mathcal{G}_{\mathrm{sub}}$ in slot $\tau$, final date $d$, microinterval
$\nu$, and $S \in \mathcal{S}_e$ with enclosing active period $I \ni \tau$ and
complete raw domain $D_{\mathrm{raw}} \subseteq S$ (note
$m' P^{0.002} = o(P_{\min} / B)$ as $b_\circ < 0.00101$). By
Lemma~\ref{lem:tight-nested-tables}(3),
$|(H_{z_y} \setminus H_{z_x}) \cap D_{\mathrm{raw}}| \ge 0.125\, |D_{\mathrm{raw}}|$.
We bound each exclusion category inside $D_{\mathrm{raw}}$ (for small
$\varepsilon_0$ and large $X$):
\begin{enumerate}
  \item \emph{Initial declarations:} by~\textup{(M2)} and~\eqref{eq:ta-init-final},
    each of $x, y$ removes at most $(200 \tau_0 + o(1)) |D_{\mathrm{raw}}|$,
    totaling at most $0.011\, |D_{\mathrm{raw}}|$.
  \item \emph{Later declarations:} by~\textup{(M2)} and
    Lemma~\ref{lem:tight-nested-tables}(5a), each removes at most
    $(\tau / 2) |D_{\mathrm{raw}}|$, totaling at most $0.01\, |D_{\mathrm{raw}}|$.
  \item \emph{Active weight-test vetoes:} $e$ consults exactly six tests on $S$
    (within-slot and cross-slot TX of $(x, S, \tau)$, within-slot RX of
    $(y, S, \tau, g)$, cross-slot RX of $(y, S, I, g)$, and cross-stage frozen
    tests of $x, y$; no sum over dyads since $y$ tests only $g$), each vetoing
    at most $(2 / C_1^{\mathrm{wt}}) |D_{\mathrm{raw}}|$, totaling
    $(12 / 1200) |D_{\mathrm{raw}}| = 0.01\, |D_{\mathrm{raw}}|$.
  \item \emph{Same-slot prior TX issues at $x$:}
    Lemma~\ref{lem:tight-date-weight-tests}(1a), \eqref{eq:tap-hit-tx},
    and~\textup{(M1)} give at most
    \[
      \frac{P^{0.002}}{\ln 2}
      + \left(\frac{64 C_2^{\mathrm{wt}}}{\ln 2} + 1\right)
        \varepsilon_{\mathrm{tx, date}}\, \frac{P_S}{B}
      \le 0.01\, |D_{\mathrm{raw}}|.
    \]
  \item \emph{Incompatible earlier-slot TX issues at $x$:}
    summing~\eqref{eq:tap-cross-slot} over the at most $m'$ slots $\tau' < \tau$
    with $T_S(\tau) - T_S(\tau') < g$ and applying~\eqref{eq:tap-hit-tx}
    and~\textup{(M1)} gives at most
    \[
      \frac{m' P^{0.002}}{\ln 2}
      + \frac{C_2^{\mathrm{wt}} \varepsilon_{\mathrm{win}}}{\ln 2}\,
        \frac{P_S}{B}
      \le 0.01\, |D_{\mathrm{raw}}|.
    \]
  \item \emph{Colors reaching receipt cap $L_g$ at $y$ in $I$:}
    Lemma~\ref{lem:tight-date-weight-tests}(1a) (slot $\tau$, dates $\le d$)
    and~(1b) (slots $\tau' \in I$, $\tau' < \tau$), with~\eqref{eq:tap-hit-mid}
    and~\eqref{eq:tap-hit-rx}, bound the total multiplicity of prior dyad-$g$
    receipts at $y$ in $I$ landing in $D_{\mathrm{raw}}$ by
    \begin{align*}
      \frac{2 P^{0.002}}{\ln 2}
      &+ \left(\frac{64 C_2^{\mathrm{wt}}}{\ln 2} + 1\right)
        C_{\mathrm{rx, date}}\, g 2^{2g}\, \frac{P_S}{B}
      + \frac{C_2^{\mathrm{wt}}}{\ln 2}\,
        C_{\mathrm{rx, per}}\, g 2^{2g}\, \frac{P_S}{B} \\
      &\le 100\, C_2^{\mathrm{wt}} (C_{\mathrm{rx, date}} + C_{\mathrm{rx, per}})\,
          g 2^{2g}\, \frac{P_S}{B}
    \end{align*}
    (since $64 / \ln 2 + 1 < 94$). Dividing by $L_g = C_1^{\mathrm{rec}} g 2^{2g}$
    yields at most $0.01\, |D_{\mathrm{raw}}|$ capped colors since
    $C_1^{\mathrm{rec}} \ge 10^5\, C_2^{\mathrm{wt}}(C_{\mathrm{rx, date}} + C_{\mathrm{rx, per}})$.
  \item \emph{Same-microinterval prior receipts at $y$:} across all dyads and
    slices, Lemma~\ref{lem:tight-obs-order}(4) and~\eqref{eq:tap-sched-sizes}
    give at most
    $O(a h_{\mathrm{slot}} 2^{2 g_*} / (B K_0)) = O(p / (K_* B J^4 g_*)) = o(P_{\min} / B) \le 0.005\, |D_{\mathrm{raw}}|$.
  \item \emph{Earlier-stage permanent misses at $x$ and $y$:}
    by~\eqref{eq:ta-frozen-hits} with $\pi_{D_{\mathrm{raw}}} = P_S / (B P)$
    and~\textup{(M3)}, each endpoint has at most
    $d_{\mathrm{miss}} P^{0.002} + C_3^{\mathrm{wt}} \varepsilon_0 P_S / B$
    hits in $D_{\mathrm{raw}}$ (and $d_{\mathrm{miss}} P^{0.002} = O(a P^{0.002}) = o(P_{\min} / B)$),
    totaling at most $0.01\, |D_{\mathrm{raw}}|$. (Isolated singletons generate
    zero misses, keeping frozen weights valid on sparsely active slices.)
  \item \emph{Unlicensed within-stage exclusions:}
    Lemmas~\ref{lem:tight-short-rights}(3)--(4) and~\ref{lem:tight-obs-order}(4),
    together with~\textup{(M3)}, bound fine-boundary losses, roster-cut losses ($\le m' Q$),
    ratio-monitor bars ($\le m' S_{\mathrm{tot}} \lceil P^{0.5} \rceil$), and
    the departure veto ($O(a)$) together by
    $P^{1 - 0.003 + o(1)} = o(P_{\min} / B) \le 0.005\, |D_{\mathrm{raw}}|$.
\end{enumerate}
Every remaining color in $(H_{z_y} \setminus H_{z_x}) \cap D_{\mathrm{raw}}$ is
eligible, unbarred, and unfrozen at both $x$ and $y$ (pending votes in $\nu$
were excluded in items~4 and~7; lost/remote colors in item~9), and $x, y$ lie in
disjoint trees since they hold opposite permanent roles. Subtracting the nine
bounds leaves $(0.125 - 0.081)\, |D_{\mathrm{raw}}| = 0.044\, |D_{\mathrm{raw}}| \ge 0.04356\, P_S / B \ge P_S / (25 B)$,
proving~\eqref{eq:tap-menu-lb}. None of these bounds depends on the trial
posterior or cross-site counter agreement.
\end{proof}
\subsection{Small-set families, layered filters, and losing trees}
\label{subsec:tms-setting}

Throughout Sections~\ref{subsec:tms-setting}--\ref{subsec:tap-accel}, fix one
short stage and one (stage parity, slot parity) of the lower pool of
Section~\ref{subsec:tap-setup}, with a clocked slice schedule
satisfying~\textup{(S1)}--\textup{(S4)} on $\mathcal{G}_{\mathrm{sub}}$, the
tables, parameters ($b_i, e_i, b_\circ, U_i, B_i, A_i, B$ with
$A_1 = 1$, $b_\circ \in (10^{-3}, 1.1 \times 10^{-3})$), and menus of
Lemma~\ref{lem:tight-visiting-menus} (under~\textup{(M1)}--\textup{(M3)}), and a
gate exponent $C_F$ obeying~\eqref{eq:tap-CF} and~\eqref{eq:tap-delta-CF}. Let
$Q = \lceil C_q C_s a \rceil$ be the per-member immutable entry-roster cap of
Theorem~\ref{thm:tight-short-closure}(1), so $Q \le P^{3\delta_1 + o(1)}$ and
$\ln(2 Q) \le \delta_1 J + O(\ln(2 C_s))$.

\paragraph{Single-period star-vote semantics.}
By Lemmas~\ref{lem:tight-short-rights} and~\ref{lem:tight-visiting-menus}(3), at
entry to each active slot $\tau$ every lower-pool monochromatic tree has at most
one eligible actor, and each vertex keeps a fixed $\mathrm{TX}$ or $\mathrm{RX}$
role per color throughout the stage. Within an active period of $S$, each
transmitter issues $c \in S$ at most once~\eqref{eq:tap-clock-rule}, and each
receiver takes at most $L_g$ dyad-$g$ receipts in $c$~\eqref{eq:tap-rec-cap},
in strictly distinct microintervals. At the top of each receipt's microinterval,
a vote either lets the receiver continue or permanently disables it for the
stage, leaving \emph{only} the last transmitting child able to continue (if any
actor can); lost owners never regain acting rights in the stage, so each arm has
at most two actor changes per active period. Thus every primary merger in $c$
joins two \emph{old sides}: an unacted transmitting side and a receiving side
that may contain children attached in earlier microintervals of the same active
period.

A vertex $v$ in an acting tree at a proposal is \emph{personal} if $v$ is that
side's actor and \emph{remote} otherwise; its \emph{personal loss proposal} in
$c$ is the unique proposal on which $v$ acted personally and lost control of $c$.
Each $v$ has at most $Q$ remote acting colors in its immutable slot-$\tau$ entry
roster $R_\tau(v)$ (including unused rights;
Lemma~\ref{lem:tight-short-rights}(4)), and during slot $\tau$ a color can also
become newly remote at $v$ via a personal proposal by $v$ in $\tau$.

\paragraph{Standing grid facts.}
We record four deterministic bounds:
\begin{enumerate}
  \item[\textup{(F1)}] \emph{(Proposal rate, menus, and fresh remote roles.)}
    Every non-omitted unequal-header primary proposal $e$ and
    $S \in \mathcal{S}_e$ has legal menu $C_{e, S}$ obeying~\eqref{eq:tap-menu-lb}.
    Each site is incident to $O(m a h 2^{2G}) = P^{1 + 10\delta + o(1)}$
    non-omitted primary proposals per stage, each slot has
    $B K_0 = P^{b_\circ + 10\delta + o(1)}$ microintervals, and at most
    $64 a B K_0 = P^{b_\circ + 10\delta + 3\delta_1 + o(1)}$ colors at any $v$
    can supply new remote roles used later in the same slot
    (Lemma~\ref{lem:tight-short-rights}(3); via microinterval-top votes at $v$).
  \item[\textup{(F2)}] \emph{(Pre-proposal personal list.)} Before any personal
    proposal of $v$ in slot $\tau$, given any candidate old block $A \ni v$ of
    size $|A| \le (m')^2$, the algorithm deterministically lists (from strictly
    prior observed history and $A$) at most $B^5$ colors
    ($\mathcal{L}_{\mathrm{pers}}$ of~\eqref{eq:tsg-pers-list}) containing every
    color $c$ in which some other member of $A$ already made its personal loss
    and both roles survive to a common later slot
    (Lemma~\ref{lem:tight-visiting-menus}(1)).
  \item[\textup{(F3)}] \emph{(Cut separation and neighborhood graphs.)} At slot,
    level-$i$ parent, and microinterval entries, the graphs $H_\tau$,
    $H_{\tau, <\mathfrak{a}}$, and $H_{\tau, <\nu}$ of
    Lemma~\ref{lem:tight-obs-order} (earlier monochromatic trees and completed
    intervening spokes) are observed, with all intervening microinterval votes
    resolved. Rank strips, stops, and inactive gaps preserve the cut ordering of
    Lemmas~\ref{lem:tight-obs-order}(1)--(3) and~\ref{lem:tight-rootless-kl},
    including declaration cuts, $1 + 2 U_i$ key cuts per level-$i$ parent, and
    guard radius $\lfloor X^{0.4} \rfloor$ for walks of at most $10(m' + 1)^2$
    earlier-graph steps (Lemma~\ref{lem:tight-visiting-menus}(1)).
  \item[\textup{(F4)}] \emph{(Tree sizes.)} Every true color tree has size at
    most $D_0$ of~\eqref{eq:tap-D0}, so $\ln D_0 = O(m + G) \le C_{\mathrm{tree}} J$
    and $\ln(P D_0^2) \le \ln P + 2 C_{\mathrm{rev}}'(m + G) \ln 2 = O(J)$, with
    constants independent of $C_0, \sigma, C_s, C_q, C_P$
    (Lemma~\ref{lem:tight-visiting-menus}(3)).
\end{enumerate}

\paragraph{Selected remote families and path convention.}
For nonempty $V_* \subseteq V$ of size $s := |V_*| \le (m')^2$, a collection
$G'$ of links on $V_*$ is a \emph{valid both-remote family} if: (i)~each link
connects two remote witnesses $u, v \in V_*$ on opposite sides of a distinct
actual lower-pool primary merger, and (ii)~$G'$ obeys the concatenated-path
convention of Lemma~\ref{lem:tight-path-concat} (every $v \in V_*$ has degree
$\le 2$ in $G'$ per color $c$, and under each orientation every link designates
its \emph{later personal-loss} endpoint, giving the \emph{one-future-arm
property}: at most one future designated arm per monochromatic part at every
prefix). Opposite-side old remote members in $c$ had \emph{distinct}
personal-loss proposals, as each tree enters with at most one eligible actor and
lost owners never return. Write $b := |E(G')|$.

\begin{algbox}{alg:tms-filters}{Layered deterministic small-set filters in a short stage}
\AlgInput{Weighted non-omitted primary-proposal menus $(\Omega_e, \mu_e)$ with $\Omega_e = \bigsqcup_{S \in \mathcal{S}_e} C_{e, S}$ and $\mu_e(c) = \tilde{p}_{e, S} / |C_{e, S}|$ for $c \in C_{e, S}$; deletion budgets $\rho_0 \in (0, 1/8]$ for $F_1, \dots, F_5$ and $\rho_{\mathrm{sm}} \in (0, 1 - 5\rho_0)$, split as $\rho_{\mathrm{mark}} = \rho_{\mathrm{fresh}} = \rho_{\mathrm{old}} = \rho_{\mathrm{sm}} / 3$; target bound $C_{\mathrm{sm}}(a + 1) s$ of~\eqref{eq:tap-small-bound}.}
\AlgState{Observed history of the finite short-stage game (including all physical proposals, settled votes, entry rosters, declarations, monitors, and chosen keys so far).}
\AlgOutput{Deleted subsets $B_{\mathrm{mk}}(e), B_{\mathrm{fr}}(e), B_{\mathrm{old}}(e) \subseteq \Omega_e$ of $\mu_e$-mass at most $\rho_{\mathrm{sm}} / 3$ each, plus legal declarations, per-(slot, slice) smooth ratio-monitor signals, and appointment keys at auxiliary cuts.}
\AlgRuleSep
\AlgLine{\label{line:tms-mk}\textbf{Marked-block filter (Proposition~\ref{prop:toolkit-minimax}):} after $F_1, \dots, F_5$ of Theorem~\ref{thm:tight-short-closure}(1), run backward induction on the finite game to output $B_{\mathrm{mk}}(e)$ eliminating every leaf violating the marked-block hit cap of Lemma~\ref{lem:tap-reductions}(4), against arbitrary legal auxiliary choices and external play. \AlgComment{Lemma~\ref{lem:tight-marked-block}}}
\AlgLine{\label{line:tms-fr}\textbf{Fresh-family filter:} on the remaining menus, run backward induction to output $B_{\mathrm{fr}}(e)$ eliminating every leaf violating the fresh-family bound, against arbitrary legal auxiliary choices and external play. \AlgComment{Lemma~\ref{lem:tap-fresh}}}
\AlgLine{\label{line:tms-old}\textbf{Remote-at-entry filter:} on the menus surviving Lines~\ref{line:tms-mk}--\ref{line:tms-fr} (together with $F_1, \dots, F_5$), run backward induction allowing the player to choose any legal declarations, monitor signals, and appointment keys at auxiliary cuts, outputting $B_{\mathrm{old}}(e)$ that eliminates every leaf violating the remote-at-entry bound. \AlgComment{Lemmas~\ref{lem:tap-monitors}--\ref{lem:tap-solve}}}
\AlgLine{\label{line:tms-out}Pick any color $c_e \in \Omega_e \setminus (B_{\mathrm{mk}}(e) \cup B_{\mathrm{fr}}(e) \cup B_{\mathrm{old}}(e))$ (and avoiding the other concurrent filters), and execute the legal declaration/signal/key move chosen by Line~\ref{line:tms-old}.}
\end{algbox}

\begin{lemma}[Losing trees, single-slice pruning, and row bounds]
\label{lem:tap-losing-tree}
In the setting above, fix $\rho_0 \in (0, 1/8]$ and
$\rho_{\mathrm{sm}} \in (0, 1 - 5\rho_0)$.
\begin{enumerate}
  \item \emph{(Losing-tree criterion and filter order.)} Run
    Filters~$F_1, \dots, F_5$ of Theorem~\ref{thm:tight-short-closure}(1)
    (each deleting $\mu_e$-mass at most $\rho_0$), then
    Lines~\ref{line:tms-mk}--\ref{line:tms-old} of
    Algorithm~\ref{alg:tms-filters}. The first seven filters hold against
    arbitrary legal choices at every auxiliary declaration, monitor, signal, and
    key cut (issuing empty queries there), so they commute with
    Line~\ref{line:tms-old} in the order of Lemma~\ref{rem:tmt-filter-order}; in
    the restricted game every $e$ retains $\Omega_e' := \Omega_e \setminus B_{\mathrm{prev}}(e)$
    of $\mu_e$-mass at least $1 - 5\rho_0 - \frac{2}{3}\rho_{\mathrm{sm}} > \rho_{\mathrm{old}}$,
    and if all three small-set filters succeed the surviving menu has
    $\mu_e$-mass at least $1 - 5\rho_0 - \rho_{\mathrm{sm}} > 0$. By
    Lemma~\ref{lem:game} and Proposition~\ref{prop:toolkit-minimax}, each of the
    three filters exists with budget $\rho_{\mathrm{sm}} / 3$ provided there is
    no finite losing decision tree $\mathcal{T}$ (stopped upon the first
    putative violation strictly before any violation of
    $\excop_{\mathrm{par}}(V_*) \le L_s |V_*|$) in which every leaf
    deterministically selects a violating pair $(V_*, G')$ with
    $1 \le s \le (m')^2$; every primary node $e$ retains losing children
    $\mathcal{C}(e) \subseteq \Omega_e$ with $\mu_e(\mathcal{C}(e)) > \rho_{\mathrm{sm}} / 3$;
    and, for Line~\ref{line:tms-old}, every legal branch at every auxiliary
    declaration, monitor, and signal node is kept, while every key node retains
    at least $c_{\mathrm{key}} N = (1 - o(1)) N$ keys
    (Lemma~\ref{lem:tight-visiting-menus}(2)). To refute $\mathcal{T}$, it
    suffices to construct a single law $\Prb$ on $\mathcal{T}$ under which
    $\Exp[b]$ obeys the target.
  \item \emph{(Single-slice pruning.)} In every such $\mathcal{T}$, one can
    deterministically pick at each primary node $e$ a single slice
    $S^*(e) \in \mathcal{S}_e$ and prune all children outside
    $\mathcal{C}_e := \mathcal{C}(e) \cap C_{e, S^*(e)}$, leaving
    \begin{equation}\label{eq:tap-pruned-menu}
      c'\, \frac{P_{S^*(e)}}{B}
      \le |\mathcal{C}_e|
      \le 1.01\, \frac{P_{S^*(e)}}{B},
      \qquad
      c' := \frac{\rho_{\mathrm{sm}}\, c_{\mathrm{init}}}{3}
          = \frac{\rho_{\mathrm{sm}}}{75},
    \end{equation}
    pruning only at primary nodes, so every remaining leaf is still violating
    and every root-to-leaf path remains schedule-compliant
    (obeying~\eqref{eq:tap-hit-tx}--\eqref{eq:tap-hit-rx}). Moreover,
    $|\mathcal{C}_e| \ge c' P / B_{\mathrm{eff}}$ with
    $B_{\mathrm{eff}} := B (P / P_{\min}) = P^{b_\circ + o(1)}$, and $c'$ is
    independent of $C_0, \sigma, C_s, C_q, C_P$.
  \item \emph{(Row bounds.)} Constructing $\Prb$ on the pruned tree via
    Lemma~\ref{lem:tight-simul-reweight}(2) (with
    Lemma~\ref{lem:tight-simul-signals} for the smooth declarations and
    running-monitor signals of Line~\ref{line:tms-old}) using $O(1)$ rows of
    weight at least a constant $\delta_{\mathrm{row}} > 0$ at every physical and
    key node, each included positive terminal weight $Z$ satisfies
    \begin{equation}\label{eq:tms-row-prob}
      q_Z(c) \le \frac{B}{\delta_{\mathrm{row}} c' P_{S^*(e)}}
             \le P^{-1 + b_\circ + o(1)}
      \quad \text{(physical answer } c\text{)},
      \qquad
      q_Z(\sigma) \le O\!\left(\frac{1}{N}\right)
      \quad \text{(key } \sigma\text{)}.
    \end{equation}
    The menu sizes are guaranteed independently of the law $\Prb$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows by finite-game backward induction on each filter in turn:
failing with budget $\rho$ yields a finite losing tree of the stated form.
Lines~\ref{line:tms-mk} and~\ref{line:tms-fr} are proved for \emph{arbitrary}
adversary-controlled choices at all auxiliary cuts (Lemmas~\ref{lem:tap-reductions}(4)
and~\ref{lem:tap-fresh} below), so they commute with Line~\ref{line:tms-old} and
$F_1, \dots, F_5$ (Lemma~\ref{rem:tmt-filter-order}); the mass bounds follow from
$5\rho_0 + \rho_{\mathrm{sm}} < 1$, and key retention from
Lemma~\ref{lem:tight-visiting-menus}(2).

For Part~(2), since $\sum_{S \in \mathcal{S}_e} \tilde{p}_{e, S} = 1$,
\[
  \frac{\rho_{\mathrm{sm}}}{3}
  < \mu_e\bigl(\mathcal{C}(e)\bigr)
  = \sum_{S \in \mathcal{S}_e} \tilde{p}_{e, S}\,
      \frac{|\mathcal{C}(e) \cap C_{e, S}|}{|C_{e, S}|}
  \le \max_{S \in \mathcal{S}_e}
      \frac{|\mathcal{C}(e) \cap C_{e, S}|}{|C_{e, S}|}.
\]
Choosing $S^*(e)$ attaining the maximum gives~\eqref{eq:tap-pruned-menu}
via~\eqref{eq:tap-menu-lb} and $|C_{e, S}| \le 1.01\, P_S / B$. Pruning keeps all
auxiliary branches, preserves violating leaves, stays schedule-compliant (as
$S^*(e) \in \mathcal{S}_e$), and gives
$|\mathcal{C}_e| \ge c' P_{\min} / B = c' P / B_{\mathrm{eff}}$ with
$B_{\mathrm{eff}} = P^{b_\circ + o(1)}$ by~\eqref{eq:tap-sched-sizes}.

For Part~(3), Lemma~\ref{lem:tight-simul-reweight}(2) gives
$q_Z(c) \le 1 / (\delta_{\mathrm{row}} |\mathcal{C}_e|) \le B / (\delta_{\mathrm{row}} c' P_{S^*(e)}) \le P^{-1 + b_\circ + o(1)}$
by~\eqref{eq:tap-pruned-menu}, and $(1 - o(1)) N$ surviving keys give
$q_Z(\sigma) = O(1 / N)$.
\end{proof}

\subsection{Reductions in the losing tree}
\label{subsec:tms-reductions}

Fix a pruned finite losing tree $\mathcal{T}$ as in
Lemma~\ref{lem:tap-losing-tree}(2), with leaf pair $(V_*(\omega), G'(\omega))$
of sizes $s = |V_*(\omega)| \le (m')^2$ and $b = |E(G'(\omega))|$, and an
arbitrarily small constant $\eta > 0$ (chosen after $b_1, b_2, b_3$,
independently of $C_0, \sigma, C_s, C_q$, and palette multipliers). A link of
$G'$ created in slot $\tau$ is \emph{fresh} if its receiving-side witness
$w \in V_*$ was a transmitting child in slot $\tau$ that personally issued that
color $c$ to the receiving center $y$ in an earlier microinterval of $\tau$; all
other links are \emph{remote at entry}.

\begin{lemma}[Terminal reductions]
\label{lem:tap-reductions}
On every leaf of $\mathcal{T}$ the following terminal operations are defined
(before choosing any law $\Prb$), and under any law $\Prb$ constructed as in
Lemma~\ref{lem:tap-losing-tree}(3):
\begin{enumerate}
  \item \emph{(Fresh and remote-at-entry links.)} For every remote-at-entry
    link both witnesses $u, v \in V_*$ were already remote in color $c$ at
    entry to slot $\tau$. Splitting a valid family into its fresh and
    remote-at-entry subfamilies preserves the path convention of
    Lemma~\ref{lem:tight-path-concat}.
  \item \emph{(Low-probability trimming.)} With cutting constant $K = C_\eta a$
    ($C_\eta$ sufficiently large), all links with small witness conditional
    probability contribute at most $\eta\,\Exp[b] + O_\eta(a + 1)\,\Exp[s]$ in
    expectation, and every surviving selected link on answer $c$ satisfies
    \begin{equation}\label{eq:tms-qv-lb}
      q_v(c) \ge P^{-0.03}
      \qquad \text{at \emph{both} remote witnesses } v \in V_*,
    \end{equation}
    where $q_v$ denotes the law of the answer biased by $\ind_{v \in V_*}$.
  \item \emph{(Spatial decomposition.)} Decomposing either subfamily in reverse
    slot order by Lemma~\ref{lem:tight-stable-blocks} with cutting constant
    $K := C_K a \ge a$ (and $C_2$ large after the desired separated-link
    fraction) loses at most $\eta b + O_\eta(a) s$ links on every leaf and
    produces forward-coarsening partitions
    $\mathcal{P}_0^{\mathrm{int}}, \dots, \mathcal{P}_{m'}^{\mathrm{int}}$
    with at most $2s - 1$ distinct block lifetimes. For the remote-at-entry
    subfamily every stable block $A$ has $|A| \le s$, volume at most
    \begin{equation}\label{eq:tap-blk-vol}
      d(A)
      \le (m')^2 \Bigl(1 + \frac{2 m' Q}{a}\Bigr)
      = O\!\left(C_s (m')^3\right),
    \end{equation}
    and induced diameter at most
    \begin{equation}\label{eq:tap-Dblk}
      D_{\mathrm{blk}}
      := \Bigl\lceil 2 C_2 \bigl(1 + \log_2\bigl(2 (m')^2 (1 + 2 m' Q / a)\bigr)\bigr)^3 \Bigr\rceil
      = O\bigl((1 + \ln m')^3\bigr)
      = o(J);
    \end{equation}
    for the fresh subfamily, the path-length bound $|A| \le s \le (m')^2$ on
    the diameter suffices. On each leaf and at entry to slot $\tau$, the
    \emph{old blocks} are the blocks of $\mathcal{P}_{\tau - 1}^{\mathrm{int}}$,
    formed strictly by retained links from preceding slots.
  \item \emph{(Marked blocks.)} Mark an old block $A$ at entry to slot $\tau$
    if $A$ merges with another old block by the end of slot $\tau$. The
    static-query marked-block filter of Lemma~\ref{lem:tight-marked-block}
    (Line~\ref{line:tms-mk}), run on the pruned single-slice tree with
    $M_S = (m')^2$, $B_{\mathrm{eff}} = P^{b_\circ + o(1)}$, and
    $D_{\mathrm{blk}} = o(J)$ satisfying~\eqref{eq:tmt-mark-margin}, bounds the
    expected number of retained links not internal to unchanged old blocks by
    $O_\eta(a + 1)\,\Exp[s] + \eta\,\Exp[b]$, unconditionally under any
    interleaving of auxiliary registrations, declarations, monitors, and keys.
  \item \emph{(Scores and terminal restrictions.)} Call the remaining retained
    links (those internal to an unchanged old block $A$ in slot $\tau$)
    \emph{scores}. The microinterval cut, the orientation and birth/score cut,
    and the terminal conflict cut below retain a fixed constant fraction
    $c_{\mathrm{cut}} > 0$ of the scores of each subfamily, and after them
    \emph{no retained scoring proposal can move a retained arm for any later
    retained score}. Losing only a fixed constant factor overall, it suffices
    to prove that the expected number of surviving scores is at most
    $\eta'\,\Exp[b] + O_{\eta'}(a + 1)\,\Exp[s]$ for a sufficiently small fixed
    constant $\eta' > 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).} The transmitting side has not acted in the current active
period, while on the receiving side any earlier child attached in slot $\tau$
either is the witness (fresh) or had its witness already remote before that
spoke (children from earlier slots lost before $\tau$). Splitting only deletes
links, preserving the path convention. Line~\ref{line:tms-fr} leaves all
auxiliary signals and keys untouched, reserving them for Line~\ref{line:tms-old}.

\textbf{Part~(2).} Apply Lemma~\ref{lem:tight-low-prob-sharp} with unit weights
under $\Prb$ (each physical row has mass $\le P^{-1 + b_\circ + o(1)}$ per color
by~\eqref{eq:tms-row-prob}). By~\textup{(F4)}, the log candidate count per merger
is $O(J)$ (with constant $C_{\mathrm{cand}}$ independent of
$C_0, \sigma, C_s, C_q, C_P$). Each $w \in V_*$ has at most $m' Q$ entry-roster
$(u, c)$ pairs across the $m'$ slots, each with at most three successive actors
per slot (entry actor, receiving center joined if TX, and a later winning child;
Lemma~\ref{lem:tight-short-rights}(2)), plus at most $64 a B K_0$ newly lost
personal colors per slot for the fresh family~\textup{(F1)}. Using an offline
outdegree-$a$ orientation~\eqref{eq:arboricity} gives at most
$O(a m' (Q + a B K_0)) s \le P^{b_\circ + 10\delta + 6\delta_1 + o(1)} s \le P^{0.002} s$
remote-tail test opportunities. Running Lemma~\ref{lem:tight-low-prob-sharp}(1)
at $\epsilon = 0.01$ (Remark~\ref{rem:tsg-sharp-eps}) from threshold
$p_{\min}^{-0.01}$ ($p_{\min} := P_{\min} / B = P^{1 - b_\circ - o(1)}$) with
$K = C_\eta a$, we have $p_{\min}^{-0.01} P^{0.002} \le P^{-0.007} = o(1)$,
giving the bound and~\eqref{eq:tms-qv-lb}.

\textbf{Part~(3).} Lemma~\ref{lem:tight-stable-blocks}(3) loses at most
$\delta_{\mathrm{sep}} b + O_{\delta_{\mathrm{sep}}}(a s) \le \eta b + O_\eta(a) s$
links for large $C_2$. For the remote-at-entry subfamily (decomposed alone so
degrees stay bounded by $2 m' Q$), each $v \in V_*$ has per-color degree $\le 2$
on its $\le m' Q$ entry-roster $(\tau, c)$ pairs, so $\degop_{G'}(v) \le 2 m' Q$
($b \le 2 m' Q s$) and $d(v) = 1 + \degop_{G'}(v) / K \le 1 + 2 m' Q / a$,
giving~\eqref{eq:tap-blk-vol} (since $Q = \lceil C_q C_s a \rceil$, removing $a$).
Lemma~\ref{lem:tight-stable-blocks}(2) and~\eqref{eq:tap-mprime} yield the
diameter bound~\eqref{eq:tap-Dblk} (for large $X$, after $C_s, C_2$). Laminarity
on $s$ vertices gives at most $2s - 1$ distinct block lifetimes.

\textbf{Part~(4).} Every retained link in slot $\tau$ not internal to one
unchanged old block has its transmitting-side witness in a marked old block
(both witnesses' old blocks belong to the same block by slot end). Even for fresh
links, the transmitting side has not acted in the current active period, so its
witness lies in the transmitter's immutable entry roster; this verifies
\textup{(B3)} of Lemma~\ref{lem:tight-marked-block}, and \textup{(B1)}
and~\textup{(B2)} hold with the stated parameters (requiring no current-slot
spokes). Fewer than $2s$ marked-block events occur across the stage. At each
block $A$'s formation, recording its last slot of unchanged membership plus a
$1$-bit merger flag (identifying its first marked slot, with a sentinel if none)
takes $\lceil \log_2(2 m' + 2) \rceil$ bits per block, totaling
$O(s \ln(2 m')) = o(J) s$ nats (Lemma~\ref{lem:tight-rootless-kl}(2)). Combined
with~\textup{(F4)}, entry rosters, and~\eqref{eq:tms-row-prob} (extra
$P^{10\delta + 6\delta_1 + o(1)}$ factors enter only negligible query terms),
Lemma~\ref{lem:tight-marked-block} yields the bound unconditionally against
auxiliary choices.

\textbf{Part~(5).} On each finite leaf (before choosing $\Prb$), take a
maximum-cardinality surviving subfamily in each step (keeping the unrestricted
family for the decompositions and entry-roster bounds above):
\begin{enumerate}
  \item[(a)] \emph{(Microinterval cut.)} Independently assign each microinterval
    of each slot $\tau$ with probability $1/2$ to \emph{early} or \emph{score}.
    Require fresh scores to put their earlier personal issue $w \to y$ on early
    and the score on score; require remote-at-entry scores to lie on score, and
    any ending move (earlier spoke of slot $\tau$ bringing the designated arm to
    the receiving center) to lie on early. Since distinct receipts at a center
    occupy strictly distinct microintervals, every score survives with
    probability $\ge 1/4$, so some cut retains at least a quarter.
  \item[(b)] \emph{(Orientation, birth/score cut, and terminal conflict cut.)}
    For remote-at-entry scores, first pick the larger of the two path
    orientations of Lemma~\ref{lem:tight-path-concat} (factor $1/2$), designating
    the later personal-loss witness. Second, assign each slot independently with
    probability $1/2$ to \emph{birth} or \emph{score}, keeping scores whose
    designated personal-loss slot is birth and scoring slot is score (distinct
    slots since both witnesses are remote at entry; factor $1/4$). Third, for
    each retained score $e$, forbid also retaining a later score $e'$ whose
    designated arm lies in the merged tree right after $e$; by the
    one-future-arm property, each $e$ conflicts with at most one such $e'$,
    yielding a $1/2$-independent subfamily along each chain.
\end{enumerate}
These rules are purely terminal on the leaves before choosing $\Prb$, ensure no
retained scoring proposal moves a retained arm for any later retained score, and
combine with Parts~(2)--(4) to complete the proof.
\end{proof}

\subsection{Accounts on an old block}
\label{subsec:tms-accounts}

Maintain the chronological tag forest of Lemma~\ref{lem:tight-rootless-kl}. A
\emph{label} $\ell$ specifies an old block $A \subseteq V$ and its terminal tags
over the current lifetime of unchanged membership (registered in
increasing-cutoff order at $z = \min A$ in the inactive gap before the active
slot; Lemma~\ref{lem:tight-obs-order}). Write
$p_\ell := \Prb[\ell \mid \mathcal{F}_t]$,
$B_A := \sum_{v \in A} \ind_{\{v \in V_*\}}$, and
\[
  p_v := \Prb[v \in V_* \mid \mathcal{F}_t],
  \qquad
  \beta_A := \Exp[B_A \mid \mathcal{F}_t] = \sum_{v \in A} p_v.
\]
For any nonnegative terminal random variable $W$, write $W$, $W(t)$, or $\mu_W$
for $\Exp[W \mid \mathcal{F}_t]$, and $q_W$ for the $W$-biased conditional law
of the next outcome ($q_W(c) = \Exp[W \ind_{\text{outcome}=c} \mid \mathcal{F}_t] / W(t)$
when $W(t) > 0$; $q_\ell = q_{\ind_\ell}$). Each label $\ell$ carries a terminal
denominator $W_\ell$ (a sum of nonnegative terminal weights always containing a
positive multiple of $B_A$) with mean $M_\ell := \Exp[W_\ell \mid \mathcal{F}_t]$
and moving potential $\Psi_\ell := p_\ell \ln(M_\ell / \beta_A)$
of~\eqref{eq:tmt-moving-pot}; between explicit updates every summand keeps its
fixed terminal definition. All posteriors are taken under the single law $\Prb$
of Lemma~\ref{lem:tap-losing-tree}(3) on $\mathcal{T}$ (including untested
observations).

\begin{lemma}[Account rules]
\label{lem:tap-accounts}
Under $\Prb$:
\begin{enumerate}
  \item \emph{(First component account and inverse-ratio floor.)}
    Summing $p_\ell\,\mathrm{KL}(q_\ell \| q_{\beta_A})$ in expectation over
    all observation nodes and active labels costs at most $O(J)\,\Exp[s]$ plus
    the expected total tag length in nats. If moreover the anchored description
    count of Lemma~\ref{lem:tight-rootless-kl}(3) for the family under
    consideration satisfies $m' D_{\mathrm{anc}} = o(P^{0.01})$, then apart
    from the low-probability exceptions of~\eqref{eq:tms-qv-lb} and an additive
    $o(\Exp[s])$, every selected score on answer $c$ satisfies
    \begin{equation}\label{eq:tms-ql-lb}
      q_\ell(c) \ge P^{-0.04}.
    \end{equation}
  \item \emph{(One-step potential decrease and additions.)} Across an
    observation node with outcome $c$, let $d(u, v) := u \ln(u / v) - u + v \ge 0$
    denote the nonnegative scalar Bregman (KL) divergence. Suppose that
    whenever answer $c$ occurs, label $\ell$ requests adding a nonnegative
    terminal weight $V$ (determined before the answer for this alternative $c$)
    to $W_\ell$. Expending the single term $p_\ell\, d(q_\ell(c), q_{M_\ell}(c))$
    pays for this addition up to an expected excess of at most
    \begin{equation}\label{eq:tms-add}
      \frac{p_\ell\, V\, q_V(c)}{M_\ell},
    \end{equation}
    where $M_\ell$ and $V$ denote the pre-answer conditional means. Every
    answer $c$ on which $\ell$ makes \emph{no} addition is \emph{free} for
    $\ell$ and retains its entire charge $p_\ell\, d(q_\ell(c), q_{M_\ell}(c))$.
    Consequently, the total expected free charge across all labels and nodes is
    bounded above by the first component account, the initialization/entry
    costs, the logarithmic costs of explicit coefficient or gate increases, and
    the sum of~\eqref{eq:tms-add}. Deleting summands from $W_\ell$ (while
    keeping the membership summand) or dropping a scalar multiplier is free.
  \item \emph{(New-block initialization and tag refinement.)} Suppose that for
    each member $v \in V$ and slot $\tau$ a nonnegative terminal variable
    $Y_{v, \tau}$, determined by $v$'s slot-$\tau$ entry roster (observed by
    the block's tag checkpoint) and vanishing unless $v \in V_*$ and slot
    $\tau$ is reached, dominates the actor weights that a new label on a block
    containing $v$ installs for $v$'s tracked entries, and that
    $\sum_{\tau, v} Y_{v, \tau} \le \exp(O(J))\, s$ on every path. Then, as
    each $v \in V_*$ lies in at most $N_{\mathrm{init}} = 2$ realized
    initialized block lifetimes per slot range (by nesting; fewer than $2s$
    new unchanged blocks form over the stage), initializing $W_\ell$ with
    $D_A B_A$ ($1 \le D_A \le B^{12}$) together with these actor weights costs
    $O(J)\,\Exp[s]$ in total via the entry stopping comparison of
    Lemma~\ref{lem:tight-pot-step}(3) (\eqref{eq:tmt-entry-cost}). When a block
    persists unchanged across a slot boundary, refining its tag splits $p_\ell$
    into sub-labels sharing the same pre-refinement denominator ratio before
    charging any newly added terms (Jensen's inequality,
    Lemma~\ref{lem:tight-pot-step}).
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) is Lemma~\ref{lem:tight-rootless-kl}(2) (by~\textup{(F4)} the number
of candidate joins per member has logarithm $O(J)$) together with the anchored
estimate of Lemma~\ref{lem:tight-rootless-kl}(3): comparing $q_\ell$ against
$q_v$ for each $v \in A$, the $P^{0.01}$ inverse-ratio test of
Lemma~\ref{lem:tight-low-prob-sharp} absorbs the anchored count via the
$P^{-0.01}$ factor, so apart from the exceptions of~\eqref{eq:tms-qv-lb} and an
additive $o(\Exp[s])$ every selected score satisfies~\eqref{eq:tms-ql-lb}.
Part~(2) is Lemma~\ref{lem:tight-pot-step}(2) (\eqref{eq:tmt-add-cost}) and~(4).
For Part~(3), dividing the conditional sum of $Y_{v, \tau}$ by $p_v$ and
maximizing over $v \in A$ via the stopping comparison of
Lemma~\ref{lem:tight-pot-step}(3), with $D_A \le B^{12} = \exp(O(J))$ and the
path bound $\exp(O(J))\, s$, pays $O(J)\,\Exp[s]$ in total (the log tail
outside a sufficiently large multiple of $J$ being absorbed in the same bound).
The refinement claim is Jensen's inequality.
\end{proof}

\subsection{Query estimates at physical scores}
\label{subsec:tms-queries}

We record a local-information tool ruling out large denominator probabilities
$q_M(c)$ at physical scores (and, with key rows, at key decisions). For a slot
$\tau$, consider balls of radius $R_F \le 10(m' + 1)^2$ around either physical
endpoint of a proposal in one of the observed graphs of~\textup{(F3)}: the
\emph{entry graph} $H_\tau$ (cliques on monochromatic trees ending slot
$\tau - 1$), the \emph{microinterval graph} $H_{\tau, <\nu}$ (adding slot-$\tau$
spokes strictly before $\nu$), or the \emph{parent graph} $H_{\tau, <\mathfrak{a}}$
(adding slot-$\tau$ spokes completed strictly before parent $\mathfrak{a}$).

\begin{lemma}[Neighborhood queries]
\label{lem:tap-query}
Let $\mathcal{I}_{\mathrm{sec}}$ be a fixed static index set with
$\ln |\mathcal{I}_{\mathrm{sec}}| = O(\ln P)$, and let
$\{Z_{v, \iota}\}_{v \in V, \iota \in \mathcal{I}_{\mathrm{sec}}}$ be
nonnegative terminal weights whose total on every path satisfies
$\sum_{v, \iota} Z_{v, \iota} \le D s$. At a proposal (or key decision) with
active query ball $F$ in one of the graphs above, include a
simultaneous-reweighting row for the ball sum
$\sum_{w \in F, \iota} Z_{w, \iota}$ (every query includes \emph{all}
secondary indices of every $w \in F$), and define at an outcome $c$
\[
  \mathcal{D}(c) := \sum_{v \in F, \iota} Z_{v, \iota}\,
    d\!\left(q_{Z_{v, \iota}}(c),\; q_{\sum_{w \in F, \iota'} Z_{w, \iota'}}(c)\right).
\]
\begin{enumerate}
  \item \emph{(Total divergence.)} The expected sum of $\mathcal{D}(c)$ over
    all answers and all proposals in one fixed slot and one fixed graph is at
    most $P^{o(1)} D\,\Exp[s]$. The weights may be terminal (accumulating events
    from copies arriving after the present node); only the membership of $F$
    must be observed at the proposal. Summing over the $B K_0$ microinterval
    graphs of a slot multiplies the bound by $B K_0$, and summing over the
    $m' = P^{o(1)}$ slots is absorbed into $P^{o(1)}$.
  \item \emph{(High-denominator mass.)} Suppose at a physical scoring proposal
    with answer $c$ and designated scoring endpoint $z$, the occurrence of a
    score contributes a distinct unit to a terminal weight $Z_z$ (included as a
    row with $q_{Z_z}(c) \le P^{-1 + b_\circ + o(1)}$), and $M_\ell$ contains
    $\lambda Z_z$ ($\lambda \ge 1$) for every hypothetical label $\ell$
    counting that score. Then the sum of joint score masses $p_\ell q_\ell(c)$
    over all such labels is at most $Z_z q_{Z_z}(c)$. If the score falls in the
    high-denominator regime $q_{M_\ell}(c) > P^{-0.25}$ for some applicable
    $\ell$, and a group of summands of $M_\ell$ contributing a constant
    fraction of $M_\ell P^{-0.25}$ to $M_\ell q_{M_\ell}(c)$ lies in a single
    query ball $F$, each with total coefficient (including multiplicities) at
    most $H$, then
    \begin{equation}\label{eq:tms-query}
      \mathcal{D}(c) \ge \Omega\!\left(\frac{M_\ell P^{-0.25} \ln P}{H}\right),
    \end{equation}
    and the total joint score mass at answer $c$ covered by this query type is
    at most
    \begin{equation}\label{eq:tms-query-mass}
      P^{-1 + b_\circ + o(1)} Z_z
      \le P^{-1 + b_\circ + o(1)} \frac{M_\ell}{\lambda}
      \le P^{-0.75 + b_\circ + o(1)} \frac{H}{\lambda}\, \mathcal{D}(c).
    \end{equation}
  \item \emph{(Free low-denominator scores.)} Every score on a free answer $c$
    with $q_{M_\ell}(c) \le P^{-0.25}$ and $q_\ell(c) \ge P^{-0.04}$
    contributes at least $(0.21 \ln P - 1)$ in expectation to the total free
    charge.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).} Replace each $x \in V$ by a clique
$\{x\} \times \mathcal{I}_{\mathrm{sec}}$. This preserves inter-fiber distances
and the radius-$\lfloor X^{0.4} \rfloor$ guard of
Lemma~\ref{lem:tight-obs-order}(3) (each queried ball of radius
$R_F \le 10(m' + 1)^2$ is observed beforehand by~\textup{(F3)}), adds
$\ln |\mathcal{I}_{\mathrm{sec}}| = O(\ln P)$ to the $O(J)$ log closed degree
(\textup{(F1)}, \textup{(F4)}), and keeps
$X_{\log} = \ln(|V|\, |\mathcal{I}_{\mathrm{sec}}| + 1) = O(X)$. Normalizing by
$\Exp[\sum_{v, \iota} Z_{v, \iota}] \le D\,\Exp[s]$ and applying~\eqref{eq:adv-two-scale-2}
(with $k = 4$, as in Lemma~\ref{lem:tight-near-key-info}(1)) yields
$O(\Gamma_Q) D\,\Exp[s]$ with $\Gamma_Q = O(R_F J + \ln P) = P^{o(1)}$.

\textbf{Part~(2).} Disjointness of distinct labels counting a score on each leaf
gives $\sum_\ell p_\ell q_\ell(c) \le Z_z q_{Z_z}(c)$. In the high-denominator
regime, the distinguished group's normalized mixture assigns $c$ probability
$\Omega(P^{-0.25})$, while the query-ball sum assigns $c$ probability at most
$P^{-1 + b_\circ + o(1)}$ by~\eqref{eq:tms-row-prob}; convexity of
$(u, v) \mapsto d(u, v)$ yields~\eqref{eq:tms-query}. Picking \emph{one}
applicable $\ell$ per query type at $c$ with $M_\ell \ge \lambda Z_z$ and
combining with~\eqref{eq:tms-query} gives~\eqref{eq:tms-query-mass}.

\textbf{Part~(3).} Since
$d(q_\ell(c), q_{M_\ell}(c)) = q_\ell(c) \ln(q_\ell(c) / q_{M_\ell}(c)) - q_\ell(c) + q_{M_\ell}(c) \ge q_\ell(c)(0.21 \ln P - 1)$,
multiplying by $p_\ell$ and summing over disjoint labels recovers at least the
score's full probability times $(0.21 \ln P - 1)$.
\end{proof}

\subsection{The fresh family}
\label{subsec:tms-fresh}

\begin{lemma}[Fresh family]
\label{lem:tap-fresh}
On the pruned losing tree of Line~\ref{line:tms-fr}, against arbitrary legal
choices at all auxiliary declaration, monitor, signal, and key cuts, the
expected number of retained fresh links obeys
$\Exp[b_{\mathrm{fr}}] \le \eta_{\mathrm{mf}}\,\Exp[b] + O(a + 1)\,\Exp[s]$ for
any prescribed small constant $\eta_{\mathrm{mf}} > 0$ (together with the
marked-block and trimming reductions of Lemma~\ref{lem:tap-reductions}). In
particular Line~\ref{line:tms-fr} of Algorithm~\ref{alg:tms-filters} exists.
\end{lemma}

\begin{proof}
\textbf{Tags.} At each block's formation, record the sparse list of slots
holding a retained fresh score and their multiplicities (slot indices in
$\lceil \log_2 m' \rceil$ bits per score, multiplicities/terminators in unary,
$O(1)$ linear overhead per block). At each listed score slot $\tau$, on each
unchanged old block $A$, list for each retained fresh score: (i)~its
transmitting-side witness $u \in A$, (ii)~the color $c$ by its index in $u$'s
immutable entry roster ($\le Q$ choices), and (iii)~the receiving-side personal
witness $w \in A$ (which issued $c$ to the receiving center $y$ earlier in
$\tau$). Empty slots are omitted. This costs $O(\ln(2 s Q m')) = O(\delta_1 J) + o(J)$
nats per fresh score and $O(s \ln(2 m')) = o(J)\, s$ nats total per-block
overhead.

\textbf{Fresh weights.} For each $y \in V$ and slot $\tau$, let
$V_y = V_{y, \tau}$ be the terminal count of distinct pairs $(w, c)$ with
$w \in V_*$ and $c \in [P]$ such that $w$ personally issues $c$ to $y$ in slot
$\tau$ and loses the microinterval-top vote while $y$ survives as receiver.
By~\textup{(F1)}, each $w \in V_*$ contributes at most
$P^{b_\circ + 10\delta + 3\delta_1 + o(1)}$ colors per slot, so on every path,
\begin{equation}\label{eq:tms-Vy}
  \sum_{y \in V} V_{y, \tau} \le P^{b_\circ + 10\delta + 6\delta_1 + o(1)}\, s.
\end{equation}

\textbf{Denominator and additions.} Initialize each new block $A$ with
$W_\ell = B^{12} B_A$ (cost $O(J)\,\Exp[s]$ by Lemma~\ref{lem:tap-accounts}(3),
no actor weights). Whenever $w \in A$ proposes to $y$ in slot $\tau$ and an
available color $c$ appears in a listed triple $(u, c, w)$ of $\ell$, request
adding $V_y$ to $W_\ell$ on answer $c$; delete all added $V_y$ terms for free at
slot end.
\begin{itemize}
  \item \emph{Addition cost.} Labels $\ell$ with $w \in A_\ell$ are pairwise
    disjoint and satisfy $M_\ell \ge B^{12} \beta_{A_\ell} \ge B^{12} p_w$, so
    $\sum_{\ell :\, w \in A_\ell} p_\ell / M_\ell \le B^{-12}$. With a row for
    $V_y$ ($q_{V_y}(c) \le P^{-1 + b_\circ + o(1)}$ by~\eqref{eq:tms-row-prob}),
    summing~\eqref{eq:tms-add} over the $\le s Q = P^{3\delta_1 + o(1)}$ listed
    colors per label costs at most $P^{-1 + b_\circ + 3\delta_1 + o(1)} B^{-12} V_y$
    per proposal $w \to y$. Summing over the $P^{1 + 10\delta + o(1)}$ proposals
    received by each $y$~\textup{(F1)}, the $m'$ slots, and using~\eqref{eq:tms-Vy}
    gives total expected cost
    $P^{2 b_\circ - 12 b_\circ + 20\delta + 9\delta_1 + o(1)}\,\Exp[s] = o(\Exp[s])$.
  \item \emph{Freeness and high-$q_M$ score query.} By
    Lemma~\ref{lem:tap-reductions}(5a), every fresh score is in a score-side
    microinterval while its earlier personal issue $w \to y$ is in an early-side
    microinterval, so every fresh score is free. At a retained fresh score on
    answer $c$ with center $z = y$, $M_\ell$ already contains $V_y$ ($\lambda = 1$)
    and the score supplies a unit of $V_y$. Querying $H_{\tau, <\nu}$ at radius
    $10(m' + 1)^2$ around the scoring \emph{transmitter} captures both $A$ (via
    its old remote witness $u \in A$, diameter $\le (m')^2$ in $H_\tau$) and
    every added recipient $y'$ (reached from some $w' \in A$ on a strictly
    earlier spoke). Each $y'$ is added at most $s Q$ times (at most once per
    $(w', c)$, totaling $\le s P^{b_\circ + 10\delta + 3\delta_1 + o(1)}$ per
    label). Applying~\eqref{eq:tms-query-mass} to $\{\ind_{v \in V_*}\}$
    ($D = 1$, $H = B^{12}$) and $\{V_{y'}\}$
    ($D = P^{b_\circ + 10\delta + 6\delta_1 + o(1)}$,
    $H \le B^{12} P^{10\delta + 6\delta_1 + o(1)}$) with $\lambda = 1$ and the
    $B K_0$ microinterval-graph factor (Lemma~\ref{lem:tap-query}(1)) bounds
    expected fresh scores with $q_{M_\ell}(c) > P^{-0.25}$ by
    $P^{-0.75 + 15 b_\circ + O(\delta + \delta_1) + o(1)}\,\Exp[s] = o(\Exp[s])$
    (as $b_\circ < 0.0011$ and $\delta, \delta_1 < 10^{-180}$).
\end{itemize}

\textbf{Conclusion.} The log count of component labels and tags per member is
$P^{b_\circ + 10\delta + 6\delta_1 + o(1)} \le P^{0.002} = o(P^{0.01})$, so
Lemma~\ref{lem:tap-accounts}(1) gives~\eqref{eq:tms-ql-lb}. No declarations,
monitors, or keys are needed. Combining the tag cost $O(\delta_1 J) + o(J)$ per
fresh score (plus $o(J)\, s$), the $O(J)\,\Exp[s]$ entry cost, and the
$(0.21 \ln P - 1)$ free-charge gain per remaining score
(Lemma~\ref{lem:tap-query}(3)), together with Lemma~\ref{lem:tap-reductions},
completes the proof.
\end{proof}

\subsection{Asymmetric slice-scaled gates and speculative receipt payments}
\label{subsec:tap-gates}

Because dropping the receipt ordinal prevents a label tracking an arm at a
receiving center $y$ from anticipating which incoming receipt $x \to y$ will
carry a winning transmitter, the label requests a speculative addition on
\emph{every} candidate receipt in its color while held at $y$ (even if $y$
retains control), stopping once an actual winning child takes over (when $y$ is
permanently barred). Speculative additions do \emph{not} enter actual-visit
weights and are discarded at transition at zero cost
(Lemma~\ref{lem:tight-pot-step}(4)). To cover both legs of a move on a shared
slice $S$ without paying $\sum_g L_g$, we place an asymmetric bonus
$F_g = 2^{C_F(g + 1)}$ on transmitting-actor gates.

To unify the unaccelerated all-visit weights of Remark~\ref{rem:tap-unaccel}
($K_* = 1$: $Z_{x, c} = R_{x, c}$, $Z_{x, S} = R_x = \sum_{c' \in [P]} R_{x, c'}$,
and $U_{x, S} = U_x$ summing the present and next slot's $R_x$) with the
accelerated period weights of Section~\ref{subsec:tap-tags}
($Z_{x, c} = R_{x, c, D}$, $Z_{x, S} = R_{x, S, D}$, $U_{x, S} = U_{x, S, D}$),
we state Lemma~\ref{lem:tight-visiting-gates} for arbitrary nonnegative integer
leaf-measurable actual-visit weights $(Z_{x, c}, Z_{x, S}, U_{x, S})$ associated
with a slice $S$ and active period $I$ (or slot $\tau$) satisfying
\begin{equation}\label{eq:tap-Z-sum}
  \sum_{c \in S} Z_{x, c} \le Z_{x, S}
  \qquad \text{for every } x \in V \text{ and every leaf.}
\end{equation}
These weights are fixed on the leaves before choosing the trial law and never
enter observed eligibility tests by their realized values; we keep the notation
$\mu_W, p_\ell, M_\ell, \Psi_\ell$ of Section~\ref{subsec:tms-accounts}.

\begin{lemma}[Asymmetric gates, mixed-origin second-leg sum, and scalar payments]
\label{lem:tight-visiting-gates}
In the setting of Lemma~\ref{lem:tight-visiting-menus}, fix any absolute
exponent constant $C_F$ obeying
\begin{equation}\label{eq:tap-CF}
  C_F \ge \max\!\Bigl\{10,\ 4 + \bigl\lceil \log_2(2 C_1^{\mathrm{rec}}) \bigr\rceil\Bigr\}
      = \max\bigl\{10,\ C_{\mathrm{rev}} + 2\bigr\},
  \qquad
  F_g := 2^{C_F(g + 1)} \quad (g \in \mathcal{G}_{\mathrm{sub}}),
\end{equation}
with $C_{\mathrm{rev}}$ from~\eqref{eq:tap-Crev} (so $C_F$ depends only on
$C_1^{\mathrm{rec}}$, never on $C_0, \sigma, C_s, C_q, C_P$).
Assume that $C_0$ is large enough that
\begin{equation}\label{eq:tap-delta-CF}
  \delta = \frac{1}{C_0 \sigma^2} \le \frac{e_1}{100\, C_F}
\end{equation}
(note that $e_1 = 10^{-180}$ and $\delta_1 = 10^{-300}$, so
$5 C_F \delta + 3\delta_1 \le 0.05 e_1 + 3\delta_1 < 0.051 e_1$ and
$11\delta < 0.11 e_1$, verifying~\eqref{eq:ta-omit-delta}). Then, for any family
of leaf-measurable actual-visit weights obeying~\eqref{eq:tap-Z-sum}, all of the
following hold for sufficiently large $X$:
\begin{enumerate}
  \item \emph{(Smooth declarations and asymmetric gate activation.)}
    Applying Lemma~\ref{lem:tight-smooth-decl}(1) on each $S \in \mathcal{S}$
    with threshold $\theta \ge \kappa$ (giving $|R| < P_S / \theta \le P_S / \kappa$)
    and weights $(Z_{x, c})_{c \in S}$ normalized by $Z_{x, S}$ ensures
    $P_S \mu_{Z_{x, c}} \le 2\theta\, \mu_{Z_{x, S}}$ for every passing $c \in S$.
    For a later level-$i$ parent declaration ($i \in \{1, 2, 3\}$), applying
    Lemma~\ref{lem:tight-smooth-decl}(1) either per slice on $S_u = S$ with
    $\kappa_u := P^{e_i} (P_S / P)$ ($|R| < P^{1 - e_i}$ per slice) or globally
    on $[P]$ with $\kappa_u := P^{e_i}$ (when $Z_{x, S} = \sum_{c' \in [P]} Z_{x, c'}$,
    $\sum_S |R_S| < P^{1 - e_i}$) ensures $P \mu_{Z_{x, c}} \le 2 P^{e_i} \mu_{Z_{x, S}}$
    (hence $P_S \mu_{Z_{x, c}} \le 2 P^{e_i} \mu_{Z_{x, S}}$) on every passing
    $c \in S$. Both satisfy~\textup{(M2)}.

    For each multiplier-$1$ label $\ell$ whose denominator at an activation cut
    $\tau_{\mathrm{act}}$ strictly preceding the declaration cuts already
    contains $Z_{x, S}$ for every involved $(x, S)$, install the asymmetric gates
    \begin{equation}\label{eq:tap-gates}
      \begin{cases}
        F_g P_S Z_{x, c}\, \ind_{\mathrm{pass}}
          & \text{at a TX actor } x \text{ flagged to change on dyad } g, \\
        P_S Z_{y, c}\, \ind_{\mathrm{pass}}
          & \text{at an RX actor } y \text{ of a flagged continuing arm,}
      \end{cases}
    \end{equation}
    where the second form covers every prospective receipt in color $c$ while
    $y$ holds that arm (even if $y$ retains control). Then:
    \begin{enumerate}
      \item[\textup{(a)}] \emph{Initial registration:} adding $n_R$ receiver
        gates and $k_{\mathrm{tx}}$ transmitter gates of dyads
        $g_1, \dots, g_{k_{\mathrm{tx}}}$ (all at threshold $\theta \ge \kappa$)
        increases $\Psi_\ell$ at $\tau_{\mathrm{act}}$ by $0$ if
        $n_R = k_{\mathrm{tx}} = 0$, and otherwise by at most
        \begin{equation}\label{eq:tap-init-jump}
          p_\ell(\tau_{\mathrm{act}})
          \ln\!\left(1 + 2\theta\Bigl(n_R + \sum_{r=1}^{k_{\mathrm{tx}}} F_{g_r}\Bigr)\right)
          \le p_\ell(\tau_{\mathrm{act}})
          \left(\ln(1 + 2\theta) + n_R + (2 C_F + 1) \ln 2 \sum_{r=1}^{k_{\mathrm{tx}}} g_r\right)
        \end{equation}
        nats. (When $\theta = \kappa$ and $n_R + k_{\mathrm{tx}} \ge 1$, this is
        at most $O(n_R + C_F \sum_r g_r)\, p_\ell(\tau_{\mathrm{act}})$.)
      \item[\textup{(b)}] \emph{Parent-level reset for near singletons:} for a
        near singleton at level $i \in \{1, 2, 3\}$ and parent $\mathfrak{a}$,
        clearing all initial gates strictly before $\mathfrak{a}$'s key cuts
        does not increase $\Psi_\ell$; before this reset, an arm arriving at a
        center $y$ via an earlier issue $z \to y$ retains its original TX gate
        $F_f P_S Z_{z, c}\,\ind_{\mathrm{pass}}$. Strictly after
        $\mathfrak{a}$'s key cuts, reinstalling~\eqref{eq:tap-gates} on at most
        $n_R + k_{\mathrm{tx}} \le 2 m' s Q$ gates ($s \le (m')^2$) at the
        \emph{present} known actors (using $P_S Z_{y, c}\,\ind_{\mathrm{pass}}$
        if now at a center $y$ reached on a settled earlier vote, and installing
        no new gate if the last winner is a transmitter with no further flagged
        issue), conditioned on passage of $\mathfrak{a}$'s post-appointment
        declaration, increases $\Psi_\ell$ by at most
        \begin{equation}\label{eq:tap-later-jump}
        \begin{aligned}
          p_\ell(\tau_{\mathrm{act}})
          \ln\!\left(1 + 2 P^{e_i}\Bigl(n_R + \sum_{r=1}^{k_{\mathrm{tx}}} F_{g_r}\Bigr)\right)
          &\le \bigl(e_i + 5 C_F \delta + 3\delta_1 + o(1)\bigr)\,
              p_\ell(\tau_{\mathrm{act}}) \ln P \\
          &\le 1.06\, e_i\, p_\ell(\tau_{\mathrm{act}}) \ln P
        \end{aligned}
        \end{equation}
        nats (which is $(e_i + o(1))\, p_\ell(\tau_{\mathrm{act}}) \ln P$
        whenever $\sigma \to \infty$ and $\ln a = o(J)$).
    \end{enumerate}

  \item \emph{(First-leg and mixed-origin second-leg payments.)}
    Fix a single-slice primary proposal node $e = (x \to y)$ of dyad
    $g \in \mathcal{G}_{\mathrm{sub}}$ in slice $S \in \mathcal{S}_e$ (active
    period $I$, slot $\tau$, microinterval $\nu$) in a finite observation tree,
    with surviving color set $\mathcal{C}_e \subseteq C_{e, S}$ obeying
    $c' P_S / B \le |\mathcal{C}_e| \le 1.01\, P_S / B$ for a fixed constant
    $c' \in (0, 1)$. Assign fixed positive row weights (each at least a constant
    $\delta_{\mathrm{row}} > 0$) to $U_{x, S}$ and $U_{y, S}$ in the
    simultaneous-reweighting law of Lemma~\ref{lem:tight-simul-reweight}(2) on
    $\mathcal{C}_e$, so $q_{U_{x, S}}(c), q_{U_{y, S}}(c) \le B / (\delta_{\mathrm{row}} c' P_S)$
    for all $c \in \mathcal{C}_e$ (whenever the corresponding mean is positive).
    Suppose that for every candidate $c \in \mathcal{C}_e$:
    \begin{itemize}
      \item every active multiplier-$1$ label $\ell$ requesting a first-leg
        addition $U_{y, S}$ on $(e, c)$ (only indicated actual moves) holds a
        passed gate $F_g P_S Z_{x, c}$ in its denominator $W_\ell$, and at most
        $Z_{x, c}$ realized such labels exist on every leaf;
      \item every active multiplier-$1$ label $\ell$ requesting a second-leg
        addition $U_{x, S}$ on $(e, c)$ (at any candidate receipt while $y$ holds
        a flagged continuing arm, whether or not $e$ chooses $c$ or $x$ wins)
        holds a passed gate in $W_\ell$ equal either to $P_S Z_{y, c}$ (origin
        $o = y$) or to $F_f P_S Z_{z, c}$ for some strictly earlier observed
        actual issue $z \to y$ of dyad $f \in \mathcal{G}_{\mathrm{sub}}$ in
        color $c$ during active period $I$ (origin $o = z$), and for each fixed
        origin $o$ at most $Z_{o, c}$ realized labels using origin $o$ request
        $U_{x, S}$ on $(e, c)$ on every leaf.
    \end{itemize}
    Then, omitting zero-denominator terms (which satisfy $p_\ell = 0$):
    \begin{enumerate}
      \item[\textup{(a)}] For every $c \in \mathcal{C}_e$,
        $\sum_{\ell \text{ requesting } U_{y, S} \text{ on } c} p_\ell / M_\ell \le 1 / (F_g P_S)$,
        and after spending the outcome-$c$ divergence credit via
        Lemma~\ref{lem:tight-pot-step}(2), the total net first-leg charge across
        all $c \in \mathcal{C}_e$ is at most
        \begin{equation}\label{eq:tap-first-leg}
          \frac{1.01}{\delta_{\mathrm{row}} c'}\,
          \frac{\Exp[U_{y, S} \mid \mathcal{F}_{e-1}]}{F_g P_S}.
        \end{equation}
      \item[\textup{(b)}] For every $c \in \mathcal{C}_e$,
        \begin{equation}\label{eq:tap-second-leg}
          \sum_{\ell \text{ requesting } U_{x, S} \text{ on } c}
            \frac{p_\ell}{M_\ell}
          \le \frac{1 + \sum_{f \in \mathcal{G}_{\mathrm{sub}}} L_f / F_f}{P_S}
          \le \frac{2}{P_S},
        \end{equation}
        and the total net second-leg charge across all $c \in \mathcal{C}_e$ is
        at most
        \begin{equation}\label{eq:tap-second-cost}
          \frac{2.02}{\delta_{\mathrm{row}} c'}\,
          \frac{\Exp[U_{x, S} \mid \mathcal{F}_{e-1}]}{P_S}.
        \end{equation}
      \item[\textup{(c)}] Moreover, on any schedule-compliant losing tree in
        which every proposal node $e$ picks its color from a single predictable
        slice $S^*(e) \in \mathcal{S}_e$, summing~\eqref{eq:tap-first-leg} over
        all dyad-$g$ proposals received by $y$ in $(S, I)$ (and all
        $g \in \mathcal{G}_{\mathrm{sub}}$) gives total expected first-leg
        charge at most $\frac{1.01\, C_{\mathrm{rx, per}}}{\delta_{\mathrm{row}} c'}\, \Exp[U_{y, S}]$,
        and summing~\eqref{eq:tap-second-cost} over all proposals issued by $x$
        in $(S, I)$ gives total expected second-leg charge at most
        $\frac{2.02\, C_{\mathrm{tx, per}}}{\delta_{\mathrm{row}} c'}\, \Exp[U_{x, S}]$.
    \end{enumerate}

  \item \emph{(Scalar payments, speculative terms, and personal/fresh terms.)}
    For a multiple block or a far singleton (using the scalar payment of
    Section~\ref{subsec:tms-twice}), on every indicated \emph{continuing}
    TX-to-RX change $x \to y$ on slice $S$ add $B^2 U_{y, S}$ to $W_\ell$
    (whether or not a second change occurs), and on every tested receipt
    $x \to y$ at a center $y$ on slice $S$ add $U_{x, S}$ to $W_\ell$. Suppose
    that on first changes (including the $P^{0.29}$ ending factor on a multiple
    block) the ratio of the requested coefficient to the covering coefficient on
    $Z_{x, S}$ is at most $B^{-2}$, and that on second legs every requesting
    label carries a covering term at least $B^2 Z_{y, S}$ (either from the
    earlier $B^2 U_{y, S}$ addition or from its initial term if already at $y$).
    Then at every single-slice proposal $e = (x \to y)$ on slice $S$ with
    $q_U(c) \le B / (\delta_{\mathrm{row}} c' P_S)$, the net first-leg and
    second-leg scalar charges are at most
    $O(B^{-1} / P_S)\, \Exp[U_{y, S} \mid \mathcal{F}_{e-1}]$ and
    $O(B^{-1} / P_S)\, \Exp[U_{x, S} \mid \mathcal{F}_{e-1}]$, respectively;
    summing over all proposals in $(S, I)$ yields at most
    $O(B^{-1} P^{10\delta + o(1)})\, \Exp[U_{y, S}] = o(\Exp[U_{y, S}])$ and
    $O(B^{-1})\, \Exp[U_{x, S}] = o(\Exp[U_{x, S}])$, respectively (and even
    summing with the slice-blind point bound $P^{-1 + b_\circ + o(1)}$ over all
    $P^{1 + 10\delta + o(1)}$ proposals per site yields $o(\Exp[U])$). Any
    continuing tracked actor replaced by a newly transmitting winner is replaced
    at one of the prospective receipts charged above; unsuccessful speculative
    terms are discarded at transition without increasing $\Psi_\ell$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1): Declarations and asymmetric gate activation.}
For the initial declaration at $x$ on $S$, Lemma~\ref{lem:tight-smooth-decl}(1)
with $S_u := S$, $\kappa_u := \theta \ge \kappa$, and $(Z_{x, c})_{c \in S}$
gives $|R| < P_S / \theta \le P_S / \kappa$ and, on passing $c \in S$,
$P_S \mu_{Z_{x, c}} \le 2\theta \sum_{c' \in S} \mu_{Z_{x, c'}} \le 2\theta\, \mu_{Z_{x, S}}$
by~\eqref{eq:tap-Z-sum} (likewise when declaring on $\mathcal{L}_u = \{R \subseteq S : |R| < P_S / \theta\}$
directly against global $Z_{x, S} = \sum_{c' \in [P]} Z_{x, c'}$). For a later
level-$i$ parent declaration, setting $S_u := S$ and $\kappa_u := P^{e_i} (P_S / P)$
gives $P_u / \kappa_u = P^{1 - e_i}$ and $P \mu_{Z_{x, c}} \le 2 P^{e_i} \mu_{Z_{x, S}}$;
the global variant $S_u = [P]$, $\kappa_u = P^{e_i}$ gives $|R| < P^{1 - e_i}$
and the same bound. Since $P_S \le P$, both imply
$P_S \mu_{Z_{x, c}} \le 2 P^{e_i} \mu_{Z_{x, S}}$ and satisfy~\textup{(M2)}.

At $\tau_{\mathrm{act}}$, since $M_\ell^{\mathrm{old}}(\tau_{\mathrm{act}}) \ge \Exp[Z_{x, S} \mid \mathcal{F}_{\tau_{\mathrm{act}}}]$
for every gated $(x, S)$, Lemma~\ref{lem:tight-post-mask-gate}(1) with
$\kappa' = 2\theta$ bounds each receiver gate's conditional mean by
$2\theta\, M_\ell^{\mathrm{old}}(\tau_{\mathrm{act}})$ and each dyad-$g_r$
transmitter gate's by $2\theta F_{g_r}\, M_\ell^{\mathrm{old}}(\tau_{\mathrm{act}})$
(using $P_S \le P$ in the proportional case, simultaneously across distinct
slices $S$). Summing over all $n_R + k_{\mathrm{tx}}$ gates gives
\[
  \frac{M_\ell^{\mathrm{new}}(\tau_{\mathrm{act}})}{M_\ell^{\mathrm{old}}(\tau_{\mathrm{act}})}
  \le 1 + 2\theta\Bigl(n_R + \sum_{r=1}^{k_{\mathrm{tx}}} F_{g_r}\Bigr).
\]
Taking logs and multiplying by $p_\ell(\tau_{\mathrm{act}})$ yields the left-hand
side of~\eqref{eq:tap-init-jump} ($0$ if $n_R = k_{\mathrm{tx}} = 0$). Using
$1 + 2\theta u \le (1 + 2\theta)(1 + u)$, $1 + \sum a_i \le \prod (1 + a_i)$
($a_i \ge 0$), $\ln(1 + n_R) \le n_R$, and
$1 + F_g \le 2^{C_F(g + 1) + 1} \le 2^{(2 C_F + 1) g}$ ($g \ge 1$)
proves~\eqref{eq:tap-init-jump}.

For~(1b), clearing initial gates keeps $W_\ell \ge B_A$ and is free
(Lemma~\ref{lem:tight-pot-step}(4)). At the post-key activation cut of parent
$\mathfrak{a}$, every relevant vote strictly before $\mathfrak{a}$ has settled
(Lemma~\ref{lem:tight-obs-order}(1) and~(3d)), so each tracked arm's current
actor is fixed by $\ell$ and the observed history, with its $Z_{y, S}$ already
in $W_\ell$. Repeating the bound above with $\kappa' = 2 P^{e_i}$ gives the
first inequality of~\eqref{eq:tap-later-jump}. Since
$n_R + k_{\mathrm{tx}} \le 2 (m')^3 Q = P^{3\delta_1 + o(1)}$ and
$\max_{g \le G} F_g \le 2^{C_F} \cdot 2^{2 C_F \delta J} \le 2^{C_F} P^{5 C_F \delta}$
(as $G < 2\delta J$ and $\log_2 P \ge \frac{4}{9} J$),
\[
  1 + 2 P^{e_i}\Bigl(n_R + \sum_{r=1}^{k_{\mathrm{tx}}} F_{g_r}\Bigr)
  \le 1 + 4 m' s Q\, 2^{C_F} P^{e_i + 5 C_F \delta}
  = P^{e_i + 5 C_F \delta + 3\delta_1 + o(1)},
\]
and~\eqref{eq:tap-delta-CF} ($5 C_F \delta + 3\delta_1 < 0.051 e_1 \le 0.051 e_i$)
yields~\eqref{eq:tap-later-jump} (collapsing to $e_i + o(1)$ when
$\sigma \to \infty$ and $\ln a = o(J)$).

\paragraph{Part~(2): First-leg and mixed-origin second-leg payments.}
Since $|\mathcal{C}_e| \ge c' P_S / B$, Lemma~\ref{lem:tight-simul-reweight}(2)
gives $q_{U_{x, S}}(c), q_{U_{y, S}}(c) \le B / (\delta_{\mathrm{row}} c' P_S)$
on $\mathcal{C}_e$ whenever the respective mean is positive.

For~(2a), let $\mathcal{L}_1(c)$ be the active multiplier-$1$ labels requesting
$U_{y, S}$ on $(e, c)$. Each has $x$'s pass in $\mathcal{F}_{e-1}$, so
$M_\ell \ge F_g P_S\, \Exp[Z_{x, c} \mid \mathcal{F}_{e-1}]$. Pathwise
$\sum_{\ell \in \mathcal{L}_1(c)} \ind_\ell \le Z_{x, c}$ gives
$\sum_{\ell \in \mathcal{L}_1(c)} p_\ell \le \Exp[Z_{x, c} \mid \mathcal{F}_{e-1}]$,
hence $\sum_{\ell \in \mathcal{L}_1(c)} p_\ell / M_\ell \le 1 / (F_g P_S)$
(if the mean vanishes, every $p_\ell = 0$). By Lemma~\ref{lem:tight-pot-step}(2)
and $|\mathcal{C}_e| \le 1.01\, P_S / B$,
\[
  \sum_{c \in \mathcal{C}_e} \sum_{\ell \in \mathcal{L}_1(c)}
    \frac{p_\ell\, \Exp[U_{y, S} \mid \mathcal{F}_{e-1}]\, q_{U_{y, S}}(c)}{M_\ell}
  \le |\mathcal{C}_e| \cdot \frac{1}{F_g P_S}
      \cdot \frac{B}{\delta_{\mathrm{row}} c' P_S}\,
      \Exp[U_{y, S} \mid \mathcal{F}_{e-1}]
  \le \frac{1.01}{\delta_{\mathrm{row}} c'}\,
      \frac{\Exp[U_{y, S} \mid \mathcal{F}_{e-1}]}{F_g P_S},
\]
proving~\eqref{eq:tap-first-leg}.

For~(2b), let $\mathcal{L}_2(c)$ be the active multiplier-$1$ labels requesting
$U_{x, S}$ on $(e, c)$, and let $\mathcal{Z}_I(y, c)$ be the transmitters $z$
that issued a strictly earlier actual color-$c$ proposal $z \to y$ in $I$, with
dyad $f(z)$ (both $\mathcal{F}_{e-1}$-measurable, as those votes are recorded).
Partition $\mathcal{L}_2(c)$ into $\mathcal{L}_2^{(y)}(c)$ (using $y$'s gate
$P_S Z_{y, c}$) and $\mathcal{L}_2^{(z)}(c)$ for $z \in \mathcal{Z}_I(y, c)$
(using $F_{f(z)} P_S Z_{z, c}$, picking one if both are present). Pathwise
disjointness per origin (valid even when $e$ does not pick $c$) gives
$\sum_{\ell \in \mathcal{L}_2^{(y)}(c)} p_\ell / M_\ell \le 1 / P_S$ and
$\sum_{\ell \in \mathcal{L}_2^{(z)}(c)} p_\ell / M_\ell \le 1 / (F_{f(z)} P_S)$.
By~\eqref{eq:tap-rec-cap}, at most $L_f$ elements $z \in \mathcal{Z}_I(y, c)$
have $f(z) = f$ (regardless of unrelated dyads across transmitters), while
$L_f \le 2^{C_{\mathrm{rev}} f}$ and $F_f \ge 2^{(C_{\mathrm{rev}} + 2) f + C_F}$
by~\eqref{eq:tap-Crev} and~\eqref{eq:tap-CF}, so
\begin{equation}\label{eq:tap-LF-sum}
  \sum_{f \in \mathcal{G}_{\mathrm{sub}}} \frac{L_f}{F_f}
  \le \sum_{f=1}^{\infty} 2^{-2f - C_F}
  < 1,
\end{equation}
giving~\eqref{eq:tap-second-leg}. Summing over $c \in \mathcal{C}_e$ via
Lemma~\ref{lem:tight-pot-step}(2) proves~\eqref{eq:tap-second-cost}.

For~(2c), $\{S^*(e) = S,\, y_e = y,\, g_e = g\}$ is $\mathcal{F}_{e-1}$-measurable
and forces $e$'s color into $S$. By the tower property and~\eqref{eq:tap-hit-rx},
\[
  \Exp\!\left[
    \sum_{e \in I}
      \ind_{\{S^*(e) = S,\, y_e = y,\, g_e = g\}}\,
      \frac{\Exp[U_{y, S} \mid \mathcal{F}_{e-1}]}{F_g P_S}
  \right]
  = \Exp\!\left[
      \frac{U_{y, S}}{F_g P_S}\, N_{\mathrm{rx, per}}(y, S, I, g)
    \right]
  \le \frac{C_{\mathrm{rx, per}}\, g 2^{2g}}{F_g}\, \Exp[U_{y, S}].
\]
Summing over $g \in \mathcal{G}_{\mathrm{sub}}$ via $g 2^{2g} \le L_g$
and~\eqref{eq:tap-LF-sum} yields the first-leg bound. Symmetrically, applying
the tower property and~\eqref{eq:tap-hit-mid} to $\{S^*(e) = S,\, x_e = x\}$
gives $\Exp[(U_{x, S} / P_S) N_{\mathrm{tx, per}}(x, S, I)] \le C_{\mathrm{tx, per}}\, \Exp[U_{x, S}]$,
yielding the second-leg bound.

\paragraph{Part~(3): Scalar payments and speculative terms.}
At a single-slice proposal $e = (x \to y)$ on $S$, on a first change each label
$\ell$ requesting $\alpha_\ell U_{y, S}$ on $c \in \mathcal{C}_e$ satisfies
$M_\ell \ge B^2 \alpha_\ell\, \Exp[Z_{x, S} \mid \mathcal{F}_{e-1}]$ (including
the $B^2$ continuing or $P^{0.29}$ ending factor). Pathwise disjointness at $x$
and~\eqref{eq:tap-Z-sum} give
$\sum_{c \in \mathcal{C}_e} \sum_{\ell \text{ req.\ } c} p_\ell \alpha_\ell / M_\ell \le B^{-2}$,
so $q_{U_{y, S}}(c) \le B / (\delta_{\mathrm{row}} c' P_S)$ yields net charge
$O(B^{-1} / P_S)\, \Exp[U_{y, S} \mid \mathcal{F}_{e-1}]$. Summing over the at
most $\sum_{g \le G} C_{\mathrm{rx, per}} g 2^{2g} P_S = P_S P^{10\delta + o(1)}$
proposals received by $y$ in $(S, I)$ (\eqref{eq:tap-hit-rx}, \eqref{eq:tap-Lsum})
gives $O(B^{-1} P^{10\delta + o(1)})\, \Exp[U_{y, S}] = o(\Exp[U_{y, S}])$ as
$10\delta < 0.1 e_1 \ll b_\circ$~\eqref{eq:tap-delta-CF}.

On a tested receipt $x \to y$ at $y$ (adding $U_{x, S}$), each requesting scalar
label has its tracked member at $y$ and denominator at least
$B^2 \Exp[Z_{y, S} \mid \mathcal{F}_{e-1}]$, so~\eqref{eq:tap-Z-sum} again gives
$\sum_{c \in \mathcal{C}_e} \sum_\ell p_\ell / M_\ell \le B^{-2}$, net charge
$O(B^{-1} / P_S)\, \Exp[U_{x, S} \mid \mathcal{F}_{e-1}]$, and total
$O(B^{-1} C_{\mathrm{tx, per}})\, \Exp[U_{x, S}] = o(\Exp[U_{x, S}])$ over
$(S, I)$ by~\eqref{eq:tap-hit-mid}. (Even summing the slice-blind bound
$P^{-1 + b_\circ + o(1)}$ over all $O(a h 2^{2G}) = P^{1 + 10\delta + o(1)}$
proposals gives $P^{-b_\circ + 10\delta + o(1)} = o(1)$.) Any replacement of $y$
by a winning $x$ occurs at a charged receipt; discarding unsuccessful
speculative terms at transition keeps $W_\ell \ge B_A$ and is free
(Lemma~\ref{lem:tight-pot-step}(4)).
\end{proof}
\subsection{Period weights and sparse chronological tags}
\label{subsec:tap-tags}

From now on we treat the remote-at-entry subfamily (Line~\ref{line:tms-old}),
still writing $b$ for its retained score count after
Lemma~\ref{lem:tap-reductions}(5). Each surviving score designates its later
personal-loss witness $v \in A$, with the one-future-arm property holding at
every prefix. An arm is \emph{tracked} from the first slot strictly after both
personal losses of its link through its score; it is \emph{ending} if its score
lies in the current slot, and \emph{continuing} otherwise. The unique possible
earlier change of an ending arm in its scoring slot (from an earlier
transmitting child to the receiving center) is its \emph{ending move}.

\paragraph{Period partition and terminal period weights.}
For each $S \in \mathcal{S}$, partition $\{0, \dots, m' - 1\}$ into
\emph{periods} $D$ by attaching to each active period of $S$ the immediately
preceding maximal run of inactive slots of $S$ (if any), and placing any
trailing inactive suffix into a single final empty period (if $S$ has no active
periods, $\{0, \dots, m' - 1\}$ is one empty period). Thus each $D$ contains at
most one active period of $S$, $S$ has at most $C_T(m + G) + 1$ periods
by~\textup{(S2)}, and every slot $\tau$ lies in a unique deterministically fixed
period $D_S(\tau)$ of $S$ (containing $\tau$'s active period whenever $\tau$ is
active for $S$).

In the actual policy we keep the full observed entry rosters $R_\tau(v)$, while
in the trial analysis we restrict visit counts to the $b$ selected arms of $G'$.
For each $S \in \mathcal{S}$, $c \in S$, $x \in V$, and period $D$ of $S$, let
$R_{x, c, D}$ count the specified arms $\alpha$ of $G'$ that are tracked in $c$
at actor $x$ at some instant during $D$, counting each arm \emph{at most once}
per $(x, c, D)$ (including entry into $D$ or first post-birth tracking start,
any settled change in $D$, the score itself if in $D$, and attached idle slots,
strictly during the arm's tracked portion). Set
\begin{equation}\label{eq:tap-period-def}
  R_{x, S, D} := \sum_{c \in S} R_{x, c, D},
  \qquad
  U_{x, S, D} := R_{x, S, D} + R_{x, S, D^+},
\end{equation}
where $D^+$ is the next period of $S$ ($R_{x, S, D^+} := 0$ if $D$ is last).
These nonnegative integer weights are fixed on the leaves before choosing $\Prb$
and satisfy~\eqref{eq:tap-Z-sum} with equality. Because no $S$-proposal occurs
in idle slots and inside $D$'s single active period every arm evolves in a
single directed star (Lemma~\ref{lem:tight-visiting-menus}(3)), each arm visits
at most \emph{three} distinct actors per period $D$. Since each of the $b$ arms
belongs to one slice $S$ with at most $C_T(m + G) + 1$ periods, on every leaf
\begin{equation}\label{eq:tap-period-wt}
  \sum_{x, S, D} R_{x, S, D}
  \le 3\bigl(C_T(m + G) + 1\bigr) b
  = O\bigl((m + G) b\bigr),
  \qquad
  \sum_{x, S, D} U_{x, S, D}
  \le 2 \sum_{x, S, D} R_{x, S, D}
  = O\bigl((m + G) b\bigr).
\end{equation}

\paragraph{Sparse chronological tags (Steps~1--2) and parameterized Step~3.}
For a stable old block $A$ ($|A| \le s \le (m')^2$) in
$\mathcal{P}_0^{\mathrm{int}}, \dots, \mathcal{P}_{m'}^{\mathrm{int}}$,
describe only the specified arms of retained scores inside $A$'s unchanging
lifetime in three steps on the chronological components of
Lemma~\ref{lem:tight-rootless-kl} (excluding level-$i$ parent indices, handled
separately in the key estimates):
\begin{enumerate}
  \item \emph{Block formation (Step~1):} When $A$ forms, specify its last slot
    of unchanged membership and a merger flag (first marked slot, or sentinel if
    none), its singleton/multiple flag, and its near-level indicator (none, or
    $i \in \{1, 2, 3\}$). List all retained scores in $A$'s lifetime (count in
    unary) with permanent ordinals, giving each score's slot in
    $\{0, \dots, m' - 1\}$ and designated arm's member $v \in A$ (by ordinal in
    $A$). If a birth is needed during this lifetime before tracking starts, give
    its birth slot and member; otherwise $1$ bit for active entry at formation.
    Step~1 names no physical opponent or absolute color index.
  \item \emph{Tracking start (Step~2):} For each listed arm $\alpha$ (member
    $v \in A$), at the first entry roster $R_\tau(v)$ where tracking begins,
    specify $\alpha$'s color $c$ by its ordinal in $R_\tau(v)$ ($\le Q$ choices;
    paid \emph{once} per arm). At a birth, the algorithm still makes speculative
    additions from all of $\mathcal{L}_{\mathrm{pers}}$ of~\eqref{eq:tsg-pers-list},
    with no retrospective filtering of personal issues.
  \item \emph{Movement-tag and initial-gate interface (Step~3):} To decouple
    Theorem~\ref{thm:tight-accel-periods} from a specific within-period
    change-slot encoding (allowing Section~\ref{sec:tight-main} to use a
    slot-offset-free per-period transition code $k_D(\alpha)$ plus unary dyads),
    assume a causal leaf-measurable refinement at the chronological tag
    checkpoints, of total length at most $B_{\mathrm{step3}}$ nats across all
    realized blocks and slots on every leaf, paired with an initial smooth
    declaration and gate-activation schedule on multiplier-$1$ labels, obeying:
    \begin{enumerate}
      \item[\textup{(T1)}] \emph{Causal movement flagging:} For every active
        label $\ell$ and currently tracked specified arm $\alpha$ ($c \in S$,
        $D = D_S(\tau)$): whenever $\alpha$ transfers out of a transmitter $x$
        on a primary issue $x \to y$ of dyad $g$ in slot $\tau$ (including an
        ending arm's earlier issue to its scoring center), Step~3 predictably
        flags that transfer and its exact dyad $g \in \mathcal{G}_{\mathrm{sub}}$
        before the corresponding gate activation (so $\ell$ requests $U_{y, S, D}$
        on $(x \to y, c)$); and whenever a continuing arm $\alpha$ at a center
        $y$ transfers to a winning transmitter $x$ on a receipt $x \to y$ in
        slot $\tau$, Step~3 predictably flags $\alpha$ for speculative
        center-exit additions while held at $y$ (with no receipt ordinal, so
        $\ell$ requests $U_{x, S, D}$ on every candidate receipt $x \to y$ in
        $c$ while $y$ holds $\alpha$, including on a second leg after an earlier
        settled issue $z \to y$ of dyad $f$ in $D$, stopping once $y$ loses).
        Erasing level-$i'$ parent indices ($i' \neq i$) in the level-$i$
        first-account copy of~\eqref{eq:tight-ms-accounts} leaves these flags
        intact. The tags encode no unobserved physical opponent or absolute
        color index, and incur no repeated cost across idle/empty slots of a
        persisting block.
      \item[\textup{(T2)}] \emph{Tag-length and alphabet bounds:} For an
        absolute constant $c_7 \ge 1$ (fixed in Lemma~\ref{lem:tap-tag-cost}
        from Steps~1--2 and~\eqref{eq:tap-path-sum}, independent of
        $C_0, \sigma, C_s, C_q, C_P$), the combined tag entropy
        $B_{\mathrm{tag}}(A, \tau)$ (excluding parent indices) obeys, on every
        leaf,
        \begin{equation}\label{eq:tight-ap-tags}
          \sum_{\tau = 0}^{m' - 1} \sum_{A \in \mathcal{P}_{\tau - 1}^{\mathrm{int}}}
            B_{\mathrm{tag}}(A, \tau)
          \le c_7 \Bigl(s \ln(2 m') + b \ln(2 s Q m') + b(m + G)\Bigr)
              + B_{\mathrm{step3}},
        \end{equation}
        with $B_{\mathrm{step3}} \le C_3^{\mathrm{tag}}(m + G) b + o(J)\, b$
        for an absolute constant $C_3^{\mathrm{tag}} \ge 1$ (independent of
        $C_0, \sigma, C_s, C_q, C_P$), and the count $N_{\mathrm{tag}}$ of
        distinct cumulative tag histories on any active block $A$ (including
        Steps~1--3 and parent indices) obeys
        $\ln N_{\mathrm{tag}} \le P^{3\delta_1 + o(1)}$.
      \item[\textup{(G1)}] \emph{Initial declarations and gate coverage:}
        Before the first appointments of each slot $\tau$, each actor $x$ runs a
        smooth initial declaration on each $S \in \mathcal{S}$ with weight
        $R_{x, S, D}$ ($D = D_S(\tau)$) and threshold $\theta_{S, \tau} \ge \kappa$
        (Lemma~\ref{lem:tight-visiting-gates}(1)) whose declared set for slot
        $\tau$ (including any cumulative union within $D$) has size at most
        $P_S / \kappa$, enforcing
        $P_S \mu_{R_{x, c, D}} \le 2\theta_{S, \tau}\, \mu_{R_{x, S, D}}$ on
        passing $c \in S$ (repeated tests on the same $D$ are allowed, with no
        extra rank demand). At designated activation cuts (strictly outside any
        tested near-singleton key window), multiplier-$1$ labels install the
        initial gates~\eqref{eq:tap-gates} ($Z_{x, c} = R_{x, c, D}$,
        $Z_{x, S} = R_{x, S, D}$), keeping each across slots of $D$ (including
        carrying an original TX gate $F_f P_S R_{z, c, D}\,\ind_{\mathrm{pass}}$
        onto a second leg at a center $y$ reached via an earlier settled issue
        $z \to y$ of dyad $f$ in $D$) until label expiry, leaving $D$, or a
        near-singleton parent reset. Together with~\textup{(G3)} below, at every
        non-omitted primary proposal $e = (x \to y)$ of dyad $g$ in slot $\tau$,
        slice $S \in \mathcal{S}_e$ ($D = D_S(\tau)$), and $c \in C_{e, S}$,
        every multiplier-$1$ label requesting $U_{y, S, D}$ (first leg) holds a
        passed gate $F_g P_S R_{x, c, D}$, and every one requesting $U_{x, S, D}$
        (second leg) holds a passed gate equal either to $P_S R_{y, c, D}$ or to
        $F_f P_S R_{z, c, D}$ for an earlier settled actual issue $z \to y$ of
        dyad $f$ in $c$ during $D$.
      \item[\textup{(G2)}] \emph{Initial-gate activation budget:} Summing the
        jumps~\eqref{eq:tap-init-jump} over all realized initial-gate
        activations (period-start, mid-period block-formation/arm-birth, and
        post-reset re-activations in later slots of the same $D$) yields total
        expectation at most
        \begin{equation}\label{eq:tap-gate-budget}
          B_{\mathrm{gate}}^{\mathrm{init}}
          \le C_{\mathrm{gate}}\bigl(J\,\Exp[s] + (m + G)\,\Exp[b]\bigr)
              + o(J)\,\Exp[b]
        \end{equation}
        for an absolute constant $C_{\mathrm{gate}} \ge 1$ (independent of
        $C_0, \sigma, C_s, C_q, C_P$).
    \end{enumerate}
\end{enumerate}
The lists of Steps~1--3 determine all birth marks, movement indications,
endings, and persistence across empty slots; no label of a member or color is
repeated inside a list, and if a registration does not occur on a stopped play,
it incurs zero cost and none of its subsequent tests is invoked.

\paragraph{Canonical later-declaration parent reset~\textup{(G3)}.}
For every level-$i$ near singleton ($i \in \{1, 2, 3\}$) and parent
$\mathfrak{a}$ in slot $\tau$, clear all initial gates on $\ell$ strictly before
$\mathfrak{a}$'s key cuts, and strictly after those key cuts run the per-slice
proportional later declaration $P \mu_{R_{x, c, D}} \le 2 P^{e_i} \mu_{R_{x, S, D}}$
with veto size $< P^{1 - e_i}$ \emph{per slice}
(Lemma~\ref{lem:tight-visiting-gates}(1)), reinstalling~\eqref{eq:tap-gates} at
the present known actors for all still-needed flagged changes of $\ell$ (using
$P_S R_{y, c, D}\,\ind_{\mathrm{pass}}$ at a center $y$ whose earlier incoming
vote settled, and no new gate at a winning transmitter with no further flagged
issue in $D$) conditioned on passage of $\mathfrak{a}$'s declaration. (Labels not
reset at level $i$ in the level-$i$ first-account copy retain their initial gates.)

\begin{lemma}[Sparse tag lengths and the first component account]
\label{lem:tap-tag-cost}
In the remote-at-entry family, the Step-1 and Step-2 descriptions cost at most
$c_7 (s \ln(2 m') + b \ln(2 s Q m'))$ nats on every leaf for an explicit
absolute constant $c_7 \ge 1$ (independent of $C_0, \sigma, C_s, C_q, C_P$), so
that under~\textup{(T2)} the bound~\eqref{eq:tight-ap-tags} holds and
\begin{equation}\label{eq:tap-rootless}
  \begin{aligned}
    \Exp\!\left[\sum_{t, \ell} p_\ell\, \mathrm{KL}\bigl(q_\ell \| q_{\beta_A}\bigr)\right]
    &\le O(J)\,\Exp[s]
         + c_7 \ln(2 m')\,\Exp[s] \\
    &\quad + \Bigl((c_7 + C_3^{\mathrm{tag}})(m + G)
                 + c_7 \ln(2 (m')^2 Q m') + o(J)\Bigr)\Exp[b] \\
    &\le O(J)\,\Exp[s]
         + \Bigl((c_7 + C_3^{\mathrm{tag}})(m + G)
                 + c_7 \delta_1 J + o(J)\Bigr)\Exp[b].
  \end{aligned}
\end{equation}
Moreover $\mathcal{I}_{\mathrm{root}} \le P^{3\delta_1 + o(1)}\,\Exp[s]$ for
the left-hand side $\mathcal{I}_{\mathrm{root}}$ of~\eqref{eq:tap-rootless},
and the anchored count satisfies $m' D_{\mathrm{anc}} \le P^{3\delta_1 + o(1)} = o(P^{0.01})$,
so~\eqref{eq:tms-ql-lb} holds for the remote-at-entry family.
\end{lemma}

\begin{proof}
In Step~1, each of the $< 2s$ block lifetimes (Lemma~\ref{lem:tap-reductions}(3))
pays $\lceil \log_2(2 m' + 2) \rceil + O(1)$ bits for its last unchanged slot,
merger flag, singleton/multiple bit, near-level indicator in $\{0, 1, 2, 3\}$,
and empty-list sentinel, totaling $O(s \ln(2 m'))$ nats. Each of the $b$
retained scores lies in a unique lifetime and pays $1$ unary bit,
$\lceil \log_2 m' \rceil$ bits (score slot), $\lceil \log_2 s \rceil + 1$ bits
(arm member in $A$), $1$ bit (active entry vs.\ birth), and if a birth at most
$\lceil \log_2 m' \rceil + \lceil \log_2 s \rceil + 1$ bits (birth slot and
member), totaling $O(b \ln(2 s m'))$ nats. In Step~2, each arm pays
$\lceil \log_2 Q \rceil$ bits \emph{once} at its first tracking-start roster
$R_\tau(v)$ ($|R_\tau(v)| \le Q$), totaling $O(b \ln(2 Q))$ nats. Adding the
slack $c_7 b(m + G)$ and Step~3's $B_{\mathrm{step3}}$ yields~\eqref{eq:tight-ap-tags}.
Applying Lemma~\ref{lem:tap-accounts}(1) with $s \le (m')^2$,
$\ln(2 m') = o(J)$, and $\ln(2 Q) \le \delta_1 J + o(J)$ gives~\eqref{eq:tap-rootless};
since $b \le 2 m' Q s \le 2 (m')^3 Q \le P^{3\delta_1 + o(1)}$,
$\mathcal{I}_{\mathrm{root}} \le P^{3\delta_1 + o(1)}\,\Exp[s]$.

By~\textup{(T2)}, $\ln N_{\mathrm{tag}} \le P^{3\delta_1 + o(1)}$, and
$D_{\mathrm{blk}} M_S \ln(2 + P D_0) = O((1 + \ln m')^3 (m')^2 J) = P^{o(1)}$,
so~\eqref{eq:tmt-danc} gives $m' D_{\mathrm{anc}} \le P^{3\delta_1 + o(1)} = o(P^{0.01})$,
yielding~\eqref{eq:tms-ql-lb} via Lemma~\ref{lem:tap-accounts}(1). Unreached
registrations on stopped plays incur zero cost.
\end{proof}

\subsection{Types of scores and three-level parent resolution}
\label{subsec:tms-scores}

For each persisting unmarked old block $A$ in slot $\tau$, the Step-1 flag
records whether $A$ has \emph{zero}, \emph{one} (a \emph{singleton}), or
\emph{at least two} (a \emph{multiple} block) retained remote-at-entry scores in
slot $\tau$; birth slots have zero. Call a singleton block (whose sole score in
$\tau$ falls on final date $d$) \emph{near} if some continuing arm of $A$
\emph{requested an addition} strictly before that score on the same final date
$d$, including on a speculative receipt while a center stayed in control
(whether or not the candidate transmitter won); otherwise call it \emph{far}.
Step~1 records this bit together with the level chosen below.

\paragraph{Three-level parent resolution.}
Let a near singleton score at $e_2 = (x_2 \to y_2)$ in color $c_2$ on final date
$d = ((d_{i,1}, d_{i,2}))_{i=1}^3$, and fix an earlier proposal $e_1$ on $d$
where a continuing arm $\alpha_1$ of $A$ requested an addition. By
Lemma~\ref{lem:tight-visiting-scores}(2a) below, besides $e_1$ and $e_2$, at
most two earlier spokes $e_1', e_2'$ of slot $\tau$ (one for $\alpha_1$ and one
for the score's specified arm $\alpha_2$) can affect the involved actors'
identities. For each existing $e_r'$ with final date $d^{(r)} < d$, let
$i_r \in \{1, 2, 3\}$ be the unique first level where $d^{(r)}$ differs from $d$:
for $i > i_r$, $e_r'$ finishes strictly before $d$'s level-$i$ parent; for
$i < i_r$, $e_r'$ shares both $d$'s level-$i$ parent and child date (if
$d^{(r)} = d$ or $e_r'$ is absent, this holds at all three levels). With at most
two forbidden levels $\{i_1, i_2\}$, some level $i \in \{1, 2, 3\}$ leaves each
extra spoke either completed before $d$'s level-$i$ parent $\mathfrak{a}$ or
sharing $(d_{i,1}, d_{i,2})$ inside $\mathfrak{a}$. Record $(i, \mathfrak{a})$
in the block's tag at cost
\begin{equation}\label{eq:tms-parent-tag}
  \ln A_i + O(1)
  = \Bigl(\sum_{k < i} b_k + o(1)\Bigr) \ln P
\end{equation}
nats per near singleton, without recording $(d_{i,1}, d_{i,2})$, $e_1$, or the
score's fine time.

\begin{lemma}[Scoring answers and three-entry tests]
\label{lem:tight-visiting-scores}
Work in the setting of Lemmas~\ref{lem:tight-visiting-menus}
and~\ref{lem:tight-visiting-gates} (including~\eqref{eq:tap-delta-CF} and
$s \le (m')^2$), applying the terminal conflict cut of
Lemma~\ref{lem:tap-reductions}(5) before classifying scores and making
speculative additions on every candidate receipt at a receiving center holding
a flagged continuing arm. Then, for all sufficiently large $X$:
\begin{enumerate}
  \item \emph{(Free scoring answers.)} At every retained physical score
    (produced by a primary merger $e_2 = (x_2 \to y_2)$ in color $c_2$, whether
    its specified arm entered as a continuing or terminating arm in slot
    $\tau$), no arm of the same block requests an addition on the scoring answer
    $c_2$ at $e_2$. Consequently, all scoring answers retain their full
    divergence credit $p_\ell\, d(q_\ell(c_2), q_{M_\ell}(c_2))$ in
    Lemma~\ref{lem:tap-accounts}(2).
  \item \emph{(Near-singleton three-entry test and key-query multiplicity.)}
    For any near singleton as above:
    \begin{enumerate}
      \item[\textup{(a)}] At the level $i$ and parent $\mathfrak{a}$ chosen
        above, locating the source of the request at $e_1$ and the score's
        specified arm at $e_2$ uses at most one additional earlier transmitting
        spoke of slot $\tau$ for each (at most two extra spokes in total; any
        move in a strictly earlier slot of the same active period is already
        recorded in slot $\tau$'s entry roster). Each of the resulting three
        entries---the two designated tracked actor--color pairs for $\alpha_1$
        and for $\alpha_2$, plus the opposite score entry---is fixed strictly
        before parent $\mathfrak{a}$'s key cuts (either already the current
        actor at parent $\mathfrak{a}$'s entry, or the transmitter of the
        necessary earlier spoke sharing the child date $(d_{i,1}, d_{i,2})$),
        all three pass $(d_{i,1}, d_{i,2})$ in their respective roles, and all
        three actor--color pairs are pairwise distinct. Both designated entries
        are actual tracked actors whose visit-weight terms are present in
        $W_\ell$ at parent $\mathfrak{a}$'s key test.
      \item[\textup{(b)}] Every earlier addition accumulated in $W_\ell$ prior
        to parent $\mathfrak{a}$'s key window uses an actual earlier physical
        spoke (even when speculative, requiring no successful change of actor)
        and therefore lies in $H_{\tau, <\mathfrak{a}}$, within distance
        $D_{\mathrm{blk}} + 5 \le 10(m' + 1)^2$ of the tested actor. The total
        number of such extra terms on a single label (even counting
        repetitions) is at most
        \begin{equation}\label{eq:tap-key-mult}
          C_{\mathrm{mult}}
          := O\!\left(s Q \Bigl(1 + \sum_{g \in \mathcal{G}_{\mathrm{sub}}} L_g\Bigr)\right)
          = P^{10\delta + 3\delta_1 + o(1)}
        \end{equation}
        (which is $P^{o(1)}$ whenever $\sigma \to \infty$ and $\ln a = o(J)$).
        Applying Lemma~\ref{lem:tight-three-entries} individually to each
        triple in the hidden list of size
        $M_{\mathrm{list}} = O(s^2 Q^2 (1 + \sum_g L_g)^2) = P^{20\delta + 6\delta_1 + o(1)}$
        yields at most $2 M_{\mathrm{list}} r_{\mathrm{int}} N / \sqrt{U_i}$
        permitting keys and at most $T_{\mathrm{test}} = O(M_{\mathrm{list}})$
        tested decisions per parent, obeying
        $m' T_{\mathrm{test}} M_{\mathrm{list}} r_{\mathrm{int}} \ln U_i = o(U_i^{0.2})$
        for all $i \in \{1, 2, 3\}$ by~\eqref{eq:tap-delta-CF}.
    \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).} If a continuing arm $\alpha$ of $A$ (member $v \in A$,
strictly later retained score) requested an addition on $(e_2, c_2)$---either as
a TX transfer out of $x_2$ or a (possibly speculative) RX receipt at $y_2$---then
$\alpha$ would be tracked in $c_2$ inside one of $e_2$'s two old trees, putting
$v$ in $e_2$'s merged tree and contradicting the terminal conflict cut. A
terminating arm $\alpha_2$ of $A$ requests only on an earlier TX-to-RX issue
$z_2 \to y_2$ to its scoring center (in a strictly earlier microinterval than
$e_2$, as $z_2 \to y_2$ freezes $y_2$'s tree), never on $e_2$ itself; no other
terminating arm of $A$ requests on $(e_2, c_2)$ by the microinterval and
conflict cuts, and ended arms stop moving. Thus $\mathcal{K}(\ell, c_2) = \emptyset$
at $e_2$, and Lemma~\ref{lem:tight-pot-step}(2) keeps
$p_\ell\, d(q_\ell(c_2), q_{M_\ell}(c_2))$ intact.

\textbf{Part~(2a).} Let $x_1$ be the tracked actor of $\alpha_1$ (member
$v_1 \in A$, color $c_1$) at $e_1$. Because slot $\tau$ lies in one active
period and roles are permanent, either $x_1$ already held $\alpha_1$ upon
entering $\tau$ (fixed by $R_\tau(v_1)$, even after moves in earlier slots of
the same active period), or $\alpha_1$ entered $\tau$ at a transmitter $z_1$ and
reached center $x_1$ via $z_1$'s unique settled color-$c_1$ issue $z_1 \to x_1$
in a strictly earlier microinterval of $\tau$ (after any second takeover from
$x_1$ to a transmitter, that transmitter cannot act again in $\tau$). Likewise,
$\alpha_2$'s actor (and the opposite side of $e_2$) at $e_2$ either equals its
slot-$\tau$ entry actor or was reached via at most one earlier settled spoke
$z_2 \to y_2$ in $c_2$ during $\tau$ (its ending move, if any).

At the chosen level $i$, each of these at most two spokes is either completed
strictly before parent $\mathfrak{a}$ (so the resulting center is known in
$H_{\tau, <\mathfrak{a}}$ at entry to $\mathfrak{a}$; take that actor) or shares
child date $(d_{i,1}, d_{i,2})$ inside $\mathfrak{a}$ (so its transmitter $z_r$
is known at entry to $\mathfrak{a}$ and passes $(d_{i,1}, d_{i,2})$; take $z_r$).
Hence all three entries pass $(d_{i,1}, d_{i,2})$ and are fixed strictly before
$\mathfrak{a}$'s key cuts; both designated entries $(x_1', c_1)$ and $(x_2', c_2)$
are actual tracked actors of $A$, so their visit-weight terms lie in $W_\ell$.

For pairwise distinctness (with opposite score entry $(x_3', c_2)$):
$x_2' \neq x_3'$ because $e_2$'s two witnesses lie in distinct color-$c_2$ trees
at entry to $\mathfrak{a}$, each with at most one eligible actor, and $e_2$'s
endpoints have opposite roles ($z_2 \neq x_2$ since $z_2$ is locked after
$z_2 \to y_2$). If $c_1 \neq c_2$, distinctness is immediate; if $c_1 = c_2$
and $(x_1', c_1)$ matched $(x_2', c_2)$ or $(x_3', c_2)$, then since components
never split, $\alpha_1$ would lie in $e_2$'s merged color-$c_2$ tree,
contradicting the conflict cut. All three actors lie within $O(D_{\mathrm{blk}} + 5) = O((m' + 1)^2)$
steps in $H_{\tau, <\mathfrak{a}}$, and the cut order holds by
Lemma~\ref{lem:tight-obs-order}(1)--(3).

\textbf{Part~(2b).} Every earlier addition in $W_\ell$ at $\mathfrak{a}$'s key
window arose in a strictly earlier parent $\mathfrak{a}' < \mathfrak{a}$ (hence
strictly earlier microinterval), so its physical spoke (even for a speculative
receipt) lies in $H_{\tau, <\mathfrak{a}}$. From a tested designated actor
$z(u)$, traversing at most $1$ spoke to $A$, $D_{\mathrm{blk}}$ links in $A$ to
some $v \in A$, $1$ entry edge to $v$'s slot-$\tau$ actor, and $2$ spokes
(first-leg and speculative second-leg) reaches every added actor within distance
$D_{\mathrm{blk}} + 5 \le 10(m' + 1)^2$ in $H_{\tau, <\mathfrak{a}}$. Since $A$
has at most $s Q$ tracked arms in $\tau$, each making at most $1$ outgoing issue
plus $\sum_{g \in \mathcal{G}_{\mathrm{sub}}} L_g$ incoming receipt requests
by~\eqref{eq:tap-rec-cap}, $s \le (m')^2$, $Q \le P^{3\delta_1 + o(1)}$,
and~\eqref{eq:tap-Lsum} give~\eqref{eq:tap-key-mult}. Enumerating triples
(earlier continuing arm and candidate actor, score arm, opposite entry) yields a
list $\mathcal{L}$ of size $M_{\mathrm{list}} = O(s^2 Q^2 (1 + \sum_g L_g)^2) = P^{20\delta + 6\delta_1 + o(1)}$
(fixed strictly before $\mathfrak{a}$'s priority-key cuts). Applying
Lemma~\ref{lem:tight-three-entries}(1)--(2) to each $T \in \mathcal{L}$ and
taking a union gives at most $2 M_{\mathrm{list}} r_{\mathrm{int}} N / \sqrt{U_i}$
permitting keys and $T_{\mathrm{test}} = 2 M_{\mathrm{list}}$ tested decisions.
By~\eqref{eq:tap-delta-CF}, $e_1 = 10^{-180}$, $\delta_1 = 10^{-300}$,
$b_1 = 10^{-80}$, and $m', r_{\mathrm{int}} = P^{o(1)}$,
\[
  \frac{m' T_{\mathrm{test}} M_{\mathrm{list}} r_{\mathrm{int}} \ln U_i}{U_i^{0.2}}
  \le \frac{P^{40\delta + 12\delta_1 + o(1)}}{P^{0.1 b_1}}
  \le P^{0.4 e_1 + 12\delta_1 - 0.1 b_1 + o(1)}
  = o(1)
\]
for all $i \in \{1, 2, 3\}$ and large $X$, with no retrospective classification.
\end{proof}

\subsection{Denominators, declarations, monitors, and gates}
\label{subsec:tms-denoms}

On the remote-at-entry labels and the single law $\Prb$, maintain \emph{two}
parallel accounts for each label $\ell$. At the start of slot $\tau$ (block
$A$), the base denominator in either account includes one term $R_{x, S, D}$
for every distinct triple $(x, S, D)$ currently required by a tracked entry of
$\ell$ (with $D = D_S(\tau)$; the set of these triples is $T_\ell$):
\begin{equation}\label{eq:tap-denom}
  W_\ell^{\mathrm{base}}
  := D_A B_A + \sum_{(x, S, D) \in T_\ell} R_{x, S, D},
  \qquad
  B_\ell := \Exp\bigl[W_\ell^{\mathrm{base}} \mid \mathcal{F}\bigr]
          = D_A \beta_A + \sum_{(x, S, D) \in T_\ell} \mu_{R_{x, S, D}},
\end{equation}
and $M_\ell = \lambda_\ell B_\ell$ plus any active gate or movement terms, where
\[
  \lambda_\ell :=
  \begin{cases}
    P^{0.30} & \text{if } \ell \text{ is a multiple block in slot } \tau,\\
    B^5      & \text{if } \ell \text{ is a far singleton in slot } \tau,\\
    1        & \text{otherwise (zero scores or near singleton)}.
  \end{cases}
\]
\begin{itemize}
  \item \emph{First account:} keeps $D_A := B^{12}$ permanently throughout the
    entire unchanged lifetime of block $A$.
  \item \emph{Second account:} starts at $D_A := B^{12}$ upon block formation,
    and updates $D_A$ as follows:
    \begin{enumerate}
      \item[(a)] \emph{(Drop.)} Whenever $\ell$ is a near singleton in its
        chosen level-$i$ parent $\mathfrak{a}$, immediately before the answer of
        each key test of $\mathfrak{a}$, if every currently tracked member $v$
        of $\ell$ satisfies $p_v \le P^{-0.2} \beta_A$, drop $D_A$ from
        $B^{12}$ to $1$ (free, since $M_\ell$ decreases; if already $1$, keep
        $1$).
      \item[(b)] \emph{(Restoration.)} Restore $D_A$ from $1$ back to $B^{12}$
        \emph{only} inside birth slots, immediately before a personal proposal
        by the member $v \in A$ whose birth in this slot is specified by the
        Step-1 list and satisfying $p_v > \beta_A / B^{12}$ (recording the first
        such member $v$ as the \emph{restoration witness}). Each restoration
        multiplies $M_\ell$ by at most $B^{12}$, paying at most $12 \ln B$ in
        $\ln(M_\ell / \beta_A)$ (and after a drop to $1$, no extra factor
        remains on $\beta_A$), even with persisted gates present.
    \end{enumerate}
\end{itemize}

\begin{lemma}[Entry costs, declarations, gates, and monitors]
\label{lem:tap-monitors}
For the remote-at-entry family:
\begin{enumerate}
  \item \emph{(Initial entry.)} The initial stopping comparison at the
    formation of each new block (Lemma~\ref{lem:tap-accounts}(3)) holds with
    the actor weights of~\eqref{eq:tap-denom}, costing $O(J)\,\Exp[s]$ in
    total.
  \item \emph{(Declarations and gates.)} The initial declarations
    follow~\textup{(G1)} (with total gate-activation
    jump~\eqref{eq:tap-gate-budget} by~\textup{(G2)}), and the later level-$i$
    parent declarations for near singletons follow~\textup{(G3)}, using the
    per-slice proportional test $P \mu_{R_{x, c, D}} \le 2 P^{e_i} \mu_{R_{x, S, D}}$
    with post-veto size strictly below $P^{1 - e_i}$ per slice; both
    obey~\textup{(M2)} of Lemma~\ref{lem:tight-visiting-menus}, no gate term is
    present during the tested keys of a near singleton's chosen parent, and the
    post-key re-activation costs at most $1.06\, e_i \ln P$ per tested level-$i$
    near singleton by~\eqref{eq:tap-later-jump}.
  \item \emph{(Monitors.)} Attach to every triple $(x, \tau, S)$ (actor
    $x \in V$, slot $\tau \in \{1, \dots, m' - 1\}$, slice $S \in \mathcal{S}$)
    a smooth running ratio monitor via Lemma~\ref{lem:tight-smooth-monitor} on
    domain $S$ with terminal weights $(R_{x, c, D})_{c \in S}$
    ($D := D_S(\tau)$, sum $R_{x, S, D}$), threshold $2 P^{-0.3}$, and bar cap
    $K_{\mathrm{cap}} := \lceil P^{0.5} \rceil$, entering at $x$'s slot-$\tau$
    roster cut $\gamma_\tau$ and running through slot $\tau$; whenever a color
    $c \in S$ enters $B_{x, \tau, S}$, permanently bar $c$ for $x$ (and
    disqualify any idle remote role of $x$ in $c$ for the rest of the stage).
    Then every site accumulates at most $m' S_{\mathrm{tot}} \lceil P^{0.5} \rceil$
    monitor bars per stage (verifying~\textup{(M3)}), the expected number of
    overflow-affected blocks is $o(\Exp[s])$, and outside overflow, at every
    composite key node $u$ every actual tracked role $(x, c)$ at the test obeys
    $\mu_{R_{x, c, D}} \le 2 P^{-0.3}\, \mu_{R_{x, S, D}}$ at $\mathcal{F}_{u-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1).} At most $N_{\mathrm{init}} = 2$ realized block lifetimes per
member of $V_*$ are initialized across all $m'$ slots (by nesting). For each
$v \in V$ and slot $\tau$, let $R_{v, \tau}^{\mathrm{end}}$ be the triples
$(x, S, D_S(\tau))$ such that $x$'s slot-$\tau$ roster contains a remote
incidence of $v$ in some $c \in S$ (finalized before $A$'s slot-$\tau$ tag
checkpoint by Lemma~\ref{lem:tight-rootless-kl}(1b)), and set
$Y_{v, \tau} := \sum_{(x, S, D) \in R_{v, \tau}^{\mathrm{end}}} R_{x, S, D}$.
For fixed $(\tau, x, S, D)$ with $D = D_S(\tau)$, at most $P_S D_0 \le P D_0$
vertices $v$ lie in $x$'s old color-$c$ trees across $c \in S$.
By~\eqref{eq:tap-period-wt} and $b \le 2 m' Q s$, on every leaf
\[
  \sum_{\tau = 0}^{m' - 1} \sum_{v \in V} Y_{v, \tau}
  \le m' P D_0 \sum_{x, S, D} R_{x, S, D}
  \le 3 m' P D_0 \bigl(C_T(m + G) + 1\bigr) \cdot 2 m' Q s
  = \exp(O(J))\, s,
\]
so Lemma~\ref{lem:tap-accounts}(3) applies.

\textbf{Part~(2).} Apply Lemma~\ref{lem:tight-visiting-gates}(1) with
$Z_{x, c} = R_{x, c, D}$ and $Z_{x, S} = R_{x, S, D}$, together with~\textup{(G3)}.
At any actual indicated change on an available non-omitted color $c$,
$\ind_{\mathrm{pass}} = 1$ is permanently realized; this remains valid on a
second leg at a center $y$ when the gate was registered at an earlier
first-leg transmitter (unless a reset intervened, installing a fresh gate at $y$).

\textbf{Part~(3).} The bar count follows from one cap-$\lceil P^{0.5} \rceil$
monitor per slot and slice. By Lemma~\ref{lem:tight-smooth-monitor}(3)
(\eqref{eq:ta-overflow})---even with up to $m'$ monitors sharing one period
$D$---summing over $(x, \tau, S)$ via~\eqref{eq:tap-period-wt} and
$b \le 2 m' Q s$ bounds total expected overflowing mass by
\begin{align*}
  \sum_{x, \tau, S}
    \Exp\bigl[R_{x, S, D_S(\tau)}\, \ind_{\mathrm{overflow}_{x, \tau, S}}\bigr]
  &\le P^{-0.2}\, m' \sum_{x, S, D} \Exp[R_{x, S, D}] \\
  &= O\!\left(P^{-0.2}\, (m')^2 Q (m + G)\right)\Exp[s]
  = o(\Exp[s]),
\end{align*}
bounding expected overflow-affected blocks since at most $R_{x, S, D_S(\tau)}$
distinct retained arms (hence blocks) are counted in it. At each composite key
node $u$, test $\mu_{R_{x, c, D}} / \mu_{R_{x, S, D}}$ at $\mathcal{F}_{u-1}$
with the simultaneous signal $\sigma_u$ via
Lemma~\ref{lem:tight-simul-signals}(2) (constructing the joint fixed-point law
with all declarations and reweighting nodes, using~\eqref{eq:tmt-chain-dom}).
Since a barred acting role has no replacement during a parent window and every
actual tracked role at the test must remain unbarred, on any
positive-probability continuation outside overflow
Lemma~\ref{lem:tight-smooth-monitor}(2a) gives
$\mu_{R_{x, c, D}} \le 2 P^{-0.3}\, \mu_{R_{x, S, D}}$ at $\mathcal{F}_{u-1}$.
\end{proof}

\subsection{Moving twice, new personal losses, and slot transitions}
\label{subsec:tms-twice}

At a pruned single-slice primary proposal $e = (x \to y)$ of dyad $g$ in slot
$\tau$, slice $S := S^*(e)$, period $D := D_S(\tau)$, and enclosing active
period $I \ni \tau$, assign row weights $\ge \delta_{\mathrm{row}}$ in
Lemma~\ref{lem:tight-simul-reweight}(2) on $\mathcal{C}_e$ to the all-ones row,
the two actor rows $U_{x, S, D}, U_{y, S, D}$ (only for $S = S^*(e)$), and the
$O(1)$ query and $V$-rows of Lemmas~\ref{lem:tap-query} and~\ref{lem:tap-fresh},
giving $q_{U_{x, S, D}}(c), q_{U_{y, S, D}}(c) \le B / (\delta_{\mathrm{row}} c' P_S)$
for all $c \in \mathcal{C}_e$ by~\eqref{eq:tap-pruned-menu}.

\paragraph{Movement additions.}
On an available $c \in \mathcal{C}_e$ in label $\ell$'s window, \textup{(T1)}
requests the following additions to $W_\ell$ (in both accounts):
\begin{itemize}
  \item \emph{First leg.} If a tracked arm is flagged to leave transmitter $x$
    on $x \to y$ (dyad $g$; including an ending arm's earlier issue to its
    scoring center), request $U_{y, S, D}$ if $\lambda_\ell = 1$; if
    $\lambda_\ell > 1$, request $B^2 U_{y, S, D}$ for a continuing arm, and for
    an ending move request $P^{0.29} U_{y, S, D}$ on a multiple block and
    $U_{y, S, D}$ on a far singleton.
  \item \emph{Second leg.} If a continuing tracked arm at center $y$ is flagged
    for center exit, request $U_{x, S, D}$ on \emph{every} candidate receipt
    $x \to y$ in $c$ while $y$ holds the arm (whether or not $e$ chooses $c$ or
    $x$ wins, stopping once $y$ loses), for all $\lambda_\ell$.
\end{itemize}
Speculative additions do \emph{not} enter period weights, and no addition is
ever requested on a score for its own arm.

\begin{lemma}[Movement, birth, and transition payments]
\label{lem:tap-moves}
For the remote-at-entry family:
\begin{enumerate}
  \item \emph{(Free scores.)} Every actual retained score is free
    (Lemma~\ref{lem:tight-visiting-scores}(1)).
  \item \emph{(Multiplier-$1$ movement.)} The combined expected first- and
    second-leg payment on multiplier-$1$ labels is at most
    \begin{equation}\label{eq:tap-move-cost}
      \sum_{x, S, D}
        \frac{1.01\, C_{\mathrm{rx, per}} + 2.02\, C_{\mathrm{tx, per}}}{\delta_{\mathrm{row}} c'}\,
        \Exp[U_{x, S, D}]
      = O\bigl((m + G)\,\Exp[b]\bigr),
    \end{equation}
    where the implied constant depends only on $C_T$,
    $C_{\mathrm{rx, per}}$, $C_{\mathrm{tx, per}}$, $\delta_{\mathrm{row}}$,
    and $c'$ (never on $C_0, \sigma, C_s, C_q, C_P$).
  \item \emph{(Scalar movement.)} On multiple blocks and far singletons, the
    total expected movement payment is
    $O(B^{-1} P^{10\delta + o(1)}) \sum_{x, S, D} \Exp[U_{x, S, D}] = o(\Exp[b])$.
  \item \emph{(Births.)} The speculative birth additions below cost
    $o(\Exp[s + b])$ in total, and every birth-slot personal loss is covered
    without tagging its time or color.
  \item \emph{(Slot transitions.)} Carrying labels from slot $\tau - 1$ to slot
    $\tau$ costs at most
    \begin{equation}\label{eq:tap-period-trans}
      \sum_{x, S, D} \bigl(\Exp[R_{x, S, D}] + \Exp[R_{x, S, D^+}]\bigr)
      \le 2 \sum_{x, S, D} \Exp[R_{x, S, D}]
      = O\bigl((m + G)\,\Exp[b]\bigr)
    \end{equation}
    in total for stationary arms, plus the scalar re-multiplication cost
    $\ln \lambda_\tau$ per label (at most $0.30 \ln P$ on a multiple block,
    $5 \ln B = (5 b_\circ + o(1)) \ln P$ on a far singleton, and $0$ otherwise).
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(1)} is Lemma~\ref{lem:tight-visiting-scores}(1).

\textbf{Part~(2).} We verify pathwise disjointness for $R_{o, c, D}$ at every
$c \in \mathcal{C}_e$. On the first leg ($x \to y$), every active
multiplier-$1$ label $\ell$ requesting $U_{y, S, D}$ on $c$ has $x$ as an
actual tracked actor of its specified arm $\alpha(\ell)$ in $c$ during $D$
\emph{already} before $e$ is resolved (whether or not $e$ picks $c$). Distinct
realized labels come from disjoint blocks $A \in \mathcal{P}_{\tau - 1}^{\mathrm{int}}$,
and by the one-future-arm property each label has at most one tracked arm in $c$
inside $x$'s old tree; hence $\sum_\ell \ind_\ell \le R_{x, c, D}$ on every leaf.
Identically, on the second leg, for every origin
$o \in \{y\} \cup \mathcal{Z}_I(y, c)$ ($y$ or an earlier observed transmitter
$z$ issuing $z \to y$ of dyad $f$ in $c$ during $D$), every realized label
invoking $o$'s gate on $(e, c)$ carries a distinct specified arm tracked at $o$
in $c$ during $D$ (even if $e$ does not pick $c$), giving
$\sum_\ell \ind_\ell \le R_{o, c, D}$ (retaining the first-origin gate is
essential here). Together with~\textup{(G1)} and~\eqref{eq:tap-rec-cap},
Lemma~\ref{lem:tight-visiting-gates}(2a)--(2c) (with $Z_{x, c} = R_{x, c, D}$,
$Z_{x, S} = R_{x, S, D}$, $U_{x, S} = U_{x, S, D}$) and~\eqref{eq:tap-period-wt}
yield~\eqref{eq:tap-move-cost}.

\textbf{Part~(3).} On a first change leaving $x$, letting $k_{\ell, x}$ count
$\ell$'s tracked colors requesting a move from $x$, pathwise disjointness gives
$\sum_\ell p_\ell k_{\ell, x} \le \mu_{R_{x, S, D}}$, while
$M_\ell \ge \lambda_\ell \mu_{R_{x, S, D}}$. The requested-to-$\lambda_\ell$
ratio is at most $B^{-3} \le B^{-2}$ on a far singleton ($\lambda = B^5$,
coefficients $1, B^2$) and at most $P^{-0.01} \ll B^{-2}$ on a multiple block
($\lambda = P^{0.30}$, coefficients $1, B^2, P^{0.29}$, as $2 b_\circ < 0.0022$).
On a second leg at $y$, each requesting scalar label holds at least
$B^2 \mu_{R_{y, S, D}}$ (from its earlier continuing TX-to-RX addition or its
initial $\lambda_\ell R_{y, S, D}$ term), and every tracked entry visits $y$
during $D$ beforehand. Lemma~\ref{lem:tight-visiting-gates}(3)
and~\eqref{eq:tap-period-wt} (with $10\delta \ll b_\circ$) yield the claim.

\textbf{Part~(4).} Speculative birth additions occur \emph{only} in birth slots
(which carry no scores). When a Step-1 listed birth member $v \in A$ makes a
physical proposal $e$ in slot $\tau$ to opponent $y$, consult the deterministic
list of size $\le B^5$ from~\textup{(F2)} (from $A$ and strictly prior history).
For every available $c \in \mathcal{C}_e$ on that list, request adding
$U_{y, S, D}$, and if $v$ is \emph{transmitting} to $y$, also request
$B^2 V_y$ (using~\eqref{eq:tms-Vy}) before the microinterval vote is decided.
Just before $e$, \emph{both} accounts satisfy $M_\ell \ge B^{12} p_v$ (always
$D_A = B^{12}$ in the first; in the second, restoration~(b) sets $D_A = B^{12}$
when $p_v > \beta_A / B^{12}$, and otherwise $M_\ell \ge \beta_A \ge B^{12} p_v$
with $D_A = 1$). By disjointness of labels containing $v$,
$\sum_{\ell :\, v \in A_\ell} p_\ell / M_\ell \le B^{-12}$. Summing over the
$\le B^5$ listed colors with
$q_{U_{y, S, D}}(c), q_{V_y}(c) \le P^{-1 + b_\circ + o(1)}$ costs at most
\begin{equation}\label{eq:tms-birth-cost}
  P^{-1 + b_\circ + o(1)} B^{-7}\bigl(U_{y, S, D} + B^2 V_y\bigr)
\end{equation}
per proposal; summing over the $P^{1 + 10\delta + o(1)}$ proposals per
site~\textup{(F1)} via~\eqref{eq:tms-Vy} and~\eqref{eq:tap-period-wt} gives
$P^{-6 b_\circ + 10\delta + o(1)}\, O((m + G)\,\Exp[b]) + P^{-3 b_\circ + O(\delta + \delta_1) + o(1)}\,\Exp[s] = o(\Exp[s + b])$.

Furthermore, if $v \in A$ made an actual earlier listed issue $v \to y$ in $c$
during $\tau$ and lost the vote while $y$ survived, then on every \emph{later}
proposal $z \to y$ in $\tau$ where $c$ is available, request adding $U_{z, S, D}$
on answer $c$ (covering any second-leg transfer $y \to z$). Writing $V_{y, c}$
for the number of distinct $v \in V_*$ that personally lost to $y$ in $c$ during
$\tau$ with $y$ surviving ($\sum_c V_{y, c} = V_y$), $M_\ell$ already contains
$B^2 V_y$, and disjointness of unchanged blocks (with multiplicity over distinct
$v \in A_\ell$ losing to $y$ in $c$) gives
$\sum_{\ell \text{ req.\ } c} p_\ell \le V_{y, c}$. Thus
$\sum_c \sum_{\ell \text{ req.\ } c} p_\ell / M_\ell \le (\sum_c V_{y, c}) / (B^2 V_y) = B^{-2}$
(with $0/0 := 0$), so~\eqref{eq:tms-add} costs at most
$P^{-1 + b_\circ + o(1)} B^{-2} U_{z, S, D}$ per $z \to y$, totaling
$P^{-b_\circ + 10\delta + o(1)}\, O((m + G)\,\Exp[b]) = o(\Exp[b])$
by~\textup{(F1)} and~\eqref{eq:tap-period-wt}. A personal loss by $v$ as a
\emph{receiver} to an issuer $z$ stops at $z$ for the rest of the active period.
Hence every birth-slot personal loss is covered.

\textbf{Part~(5).} From slot $\tau - 1$ to slot $\tau$, for any tracked arm in
$c \in S$ with actor $x$ at $\tau$:
\begin{itemize}
  \item \emph{Newly born or moved arm:} the speculative birth additions (if born
    in $\tau - 1$) or last actual move (if moved in $\tau - 1$) placed
    $U_{x, S, D} = R_{x, S, D} + R_{x, S, D^+}$ into $W_\ell$ for
    $D = D_S(\tau - 1)$, covering $\tau$ whether $D_S(\tau) = D$ or $D^+$.
  \item \emph{Stationary arm inside the same period:} if
    $D_S(\tau) = D_S(\tau - 1) = D$, then $R_{x, S, D}$ is already in $W_\ell$
    (zero cost).
  \item \emph{Stationary arm crossing a period boundary:} if
    $D_S(\tau - 1) = D$ and $D_S(\tau) = D^+$ ($\tau$ is the unique first slot
    of $D^+$), add $R_{x, S, D^+}$ to $W_\ell$ at $\ell$'s (possibly
    asynchronous) slot-$\tau$ tag checkpoint (scaled by $\lambda_\ell$ on scalar
    labels, cancelling in the log-ratio; skipped if already present). Here
    $W_\ell$ holds $\lambda_\ell R_{x, S, D}$, and on every leaf at most
    $R_{x, S, D}$ realized labels (from distinct blocks of
    $\mathcal{P}_{\tau - 2}^{\mathrm{int}}$, each carrying a distinct arm
    tracked in some $c \in S$ at $x$ in slot $\tau - 1 \in D$) request
    $R_{x, S, D^+}$ at this transition. Applying
    Lemma~\ref{lem:tight-pot-step}(5) (\eqref{eq:tmt-async-trans}) and summing
    via~\eqref{eq:tap-period-wt} yields~\eqref{eq:tap-period-trans}.
\end{itemize}
Finished-period and unsuccessful speculative terms are discarded for free
(Lemma~\ref{lem:tight-pot-step}(4)). Keep $D_A$ and multiply by $\lambda_\tau$
at cost $\le \ln \lambda_\tau$. When $A$ merges, the new block initializes via
Lemmas~\ref{lem:tap-accounts}(3) and~\ref{lem:tap-monitors}(1).
\end{proof}

\subsection{Physical scores: multiple blocks and far singletons}
\label{subsec:tms-phys}

Call the retained remote-at-entry scores occurring in multiple blocks and far
singletons \emph{physical scores}. In both cases, every earlier denominator
addition of $\ell$ in slot $\tau$ came from an actual physical spoke (an
indicated actor move or a speculative receipt request); there are no
speculative birth terms (birth slots carry no scores) and no gates.

\begin{lemma}[Physical-score query]
\label{lem:tap-phys}
Outside an expected $o(\Exp[s])$ query exception and the low-probability
trimming, every retained physical score contributes $(0.21 - o(1)) \ln P$ in
free-charge gain in \emph{both} accounts. Meanwhile the slot-entry scalar
multiplier $\ln \lambda_\ell$ averages at most $0.15 \ln P$ per physical score,
leaving a net gain of at least $(0.06 - o(1)) \ln P \ge 0.05 \ln P$ per
physical score.
\end{lemma}

\begin{proof}
At a physical score on answer $c$, let $z$ be the current actor of its
designated arm (either endpoint of the scoring proposal), and include a row for
$R_{z, S, D}$ (one query type with $z$ as transmitter, one as receiver). The
score takes a unit of $R_{z, S, D}$, and $M_\ell$ holds at least
$\lambda_{\mathrm{sc}} R_{z, S, D}$ with $\lambda_{\mathrm{sc}} = 1$ (far
singleton) or $\lambda_{\mathrm{sc}} = P^{0.29}$ (multiple block, including
after an ending move via Section~\ref{subsec:tms-twice}). The score is free
(Lemma~\ref{lem:tight-visiting-scores}(1)) and obeys~\eqref{eq:tms-ql-lb}
(Lemma~\ref{lem:tap-tag-cost}). For $q_{M_\ell}(c) > P^{-0.25}$,
apply~\eqref{eq:tms-query-mass} across three groups covering $M_\ell$, using
Lemma~\ref{lem:tap-query} with
$\mathcal{I}_{\mathrm{sec}} := \{\iota_{\mathrm{mem}}\} \cup \{(S, D)\}$ (size
$1 + S_{\mathrm{tot}}(C_T(m + G) + 1) = P^{o(1)}$), weights $\ind_{\{x \in V_*\}}$
at $\iota_{\mathrm{mem}}$ and $R_{x, S, D}$ at $(S, D)$ (plus the incident
occurrence ordinal, $\le X^2 \le P^{O(1)}$ per vertex, in~(3)).
By~\eqref{eq:tap-period-wt} and $b \le 2 m' Q s \le P^{3\delta_1 + o(1)} s$, the
total mass per leaf is at most $s + O((m + G) b) \le P^{3\delta_1 + o(1)} s$,
and with the occurrence index at most
$O((m + G) m' Q \cdot m a h 2^{2G}) s \le P^{1 + 10\delta + 3\delta_1 + o(1)} s$.
\begin{enumerate}
  \item \emph{(Entry terms.)} Query $H_\tau$ (radius $10(m' + 1)^2$) around the
    scoring \emph{transmitter}, with $D = P^{3\delta_1 + o(1)}$. Because the
    transmitter holds an old remote witness in $A$ (diameter $D_{\mathrm{blk}}$)
    and every actor in $T_\ell$ sits at distance $1$ from $A$ in $H_\tau$, the
    ball covers $\lambda_\ell B_\ell$ with $H \le P^{0.30} B^{12}$.
    By~\eqref{eq:tms-query-mass} ($\lambda_{\mathrm{sc}} \ge 1$), the expected
    cost is at most
    $P^{-0.75 + 13 b_\circ + 0.30 + 3\delta_1 + o(1)}\,\Exp[s] = o(\Exp[s])$.
  \item \emph{(Earlier-microinterval additions.)} For additions $U_{x', S, D}$
    (or $B^2 U_{x', S, D}$, $P^{0.29} U_{x', S, D}$) in strictly earlier
    microintervals of slot $\tau$, query $H_{\tau, <\nu}$ around the scoring
    transmitter with the same weights. At most two spokes reach any added $x'$
    from $T_\ell$ (first-leg and speculative second-leg), so radius
    $10(m' + 1)^2$ covers all $x'$. By~\eqref{eq:tap-key-mult},
    $H \le C_{\mathrm{mult}} P^{0.29}$; multiplying by $B K_0$ gives expected
    cost at most
    $P^{-0.75 + 2 b_\circ + 0.29 + O(\delta + \delta_1) + o(1)}\,\Exp[s] = o(\Exp[s])$.
  \item \emph{(Same-microinterval additions.)} At a \emph{far singleton}, none
    exist: no continuing arm requested earlier on final date $d$, so prior
    additions lie in strictly earlier microintervals, and any ending move was
    placed earlier by the microinterval cut. At a \emph{multiple block}
    ($\lambda_{\mathrm{sc}} = P^{0.29}$), add a query in $H_{\tau, <\nu}$ around
    the scoring transmitter: for each directed occurrence $t \to x'$ of slot
    $\tau$ (both directions), assign terminal weight $U_{x', S, D}$ to $t$
    indexed by its occurrence ordinal ($D = P^{1 + 10\delta + 3\delta_1 + o(1)}$).
    Every earlier continuing request in $\nu$ has its source in this ball: in
    $T_\ell$ for a first change, and at the center $y$ for a speculative
    receipt---where $y$ is either in $H_\tau$ (entry actor) or reached via a
    TX-to-RX issue $z \to y$ in a strictly earlier microinterval $\nu' < \nu$
    (since $y$ takes at most one receipt per microinterval per color;
    Lemma~\ref{lem:tight-obs-order}(3d)). No ending term occurs in $\nu$, so
    every such addition has coefficient $\le B^2$ and multiplicity
    $\le C_{\mathrm{mult}}$ (by the one-future-arm property each directed
    occurrence contributes at most once per label, so $H \le B^2 C_{\mathrm{mult}}$).
    Future receipts enter only as terminal weights with the tested ball
    finalized beforehand (Lemma~\ref{lem:tight-obs-order}(3e)). Plugging
    $\lambda_{\mathrm{sc}} = P^{0.29}$, $H \le B^2 C_{\mathrm{mult}}$, $D$, and
    $B K_0$ into~\eqref{eq:tms-query-mass} yields
    \begin{equation}\label{eq:tight-ms-phys}
      P^{-0.75 + b_\circ - 0.29 + o(1)} \cdot B^2 C_{\mathrm{mult}} \cdot B K_0 \cdot P^{1 + 10\delta + 3\delta_1}\,\Exp[s]
      = P^{-0.04 + 4 b_\circ + O(\delta + \delta_1) + o(1)}\,\Exp[s]
      = o(\Exp[s]),
    \end{equation}
    with exponent below $-0.03$ (as $4 b_\circ < 0.0044$ and
    $\delta, \delta_1 < 10^{-180}$).
\end{enumerate}
All three queries use $O(1)$ rows of $\Prb$, so Lemma~\ref{lem:tap-query}(3)
gives $(0.21 - o(1)) \ln P$ per remaining score in both accounts. Since
$\ln \lambda_\ell$ is $0.30 \ln P$ for $\ge 2$ scores (multiple block) and
$5 \ln B = (5 b_\circ + o(1)) \ln P \ll 0.15 \ln P$ for $1$ score (far
singleton), it averages at most $0.15 \ln P$ per physical score.
\end{proof}

\subsection{Near scores and key-test queries}
\label{subsec:tms-near}

Consider a level-$i$ near singleton ($i \in \{1, 2, 3\}$) with chosen level-$i$
parent $\mathfrak{a}$. Because the three entries of
Lemma~\ref{lem:tight-visiting-scores}(2a) share the common child date
$(d_{i,1}, d_{i,2})$, Lemma~\ref{lem:tight-three-entries}(1) supplies a
witnessing key decision $u$ (priority key or symbol key) at an acting site
$z = z(u)$ belonging to one of the two \emph{designated} (tracked) entries,
whose chosen key falls in a permitting set $\Pi_\ell \subseteq [N]$
(determined strictly before the key decision from $\ell$ and prior history,
without knowing the child date) of size at most
$2 M_{\mathrm{list}} r_{\mathrm{int}} N / \sqrt{U_i}$
(Lemma~\ref{lem:tight-visiting-scores}(2b) and~\eqref{eq:ta-three-entries}),
with at most $T_{\mathrm{test}}$ tested key decisions per label inside
$\mathfrak{a}$; no denominator addition takes place at a key decision, so every
key decision is free.

\begin{lemma}[Near-score key tests]
\label{lem:tap-near}
Outside expected $o(\Exp[s] + \Exp[b])$ exceptions, every \emph{favorable}
level-$i$ near score (one whose witnessing key decision has at least one
tracked member $v$ with $p_v > P^{-0.2} \beta_A$) earns at least
$0.04 b_i \ln P$ in the first account, while \emph{every} level-$i$ near score
earns at least $0.04 b_i \ln P$ in the second account.
\end{lemma}

\begin{proof}
\textbf{Key rows and queries.} At every composite key decision $u$ (at actor $z$
in slot $\tau$, level $i$, parent $\mathfrak{a}$, joint $(\sigma_u, e_u)$ draw
of Lemma~\ref{lem:tight-simul-signals}(2)), assign fixed positive row weights to
the all-ones row, the neighborhood-query row $Q_u$ (giving
$q^{\mathrm{marg}}(e), q_{Q_u}^{\mathrm{marg}}(e) \le C_0' / N$ for a constant
$C_0'$), and total weight $\delta_{\mathrm{act}} > 0$ split \emph{equally} among
the $S_{\mathrm{tot}}$ actor rows $\{R_{z, S, D_S(\tau)}\}_{S \in \mathcal{S}}$.
By Lemmas~\ref{lem:tight-simul-reweight}(2) and~\ref{lem:tight-simul-signals}(2b),
\begin{equation}\label{eq:tap-key-slice-row}
  q_{R_{z, S, D_S(\tau)}}^{\mathrm{marg}}(e)
  \le \frac{S_{\mathrm{tot}}}{c_{\mathrm{key}} \delta_{\mathrm{act}} N}
  =: \frac{C_{\mathrm{key}}}{N}
  = \frac{P^{o(1)}}{N}
  \qquad \text{for all } S \in \mathcal{S},\ e \in [N]
\end{equation}
(whenever $\mu_{R_{z, S, D_S(\tau)}} > 0$). At the witnessing key decision,
$z$'s period weight is in $M_\ell$ with $\lambda_\ell = 1$, and all initial
gates were cleared before $\mathfrak{a}$'s key window
(Lemma~\ref{lem:tap-monitors}(2)), so $M_\ell$ consists solely of $D_A \beta_A$
plus actor weights and additions of scalar coefficient $1$ and multiplicity
$\le C_{\mathrm{mult}}$~\eqref{eq:tap-key-mult}, all inside the
radius-$10(m' + 1)^2$ ball around $z$ in $H_{\tau, <\mathfrak{a}}$
(Lemma~\ref{lem:tight-visiting-scores}(2b)). Take $Q_u$ to be the ball sum of
Lemma~\ref{lem:tap-query} with $\mathcal{I}_{\mathrm{sec}}$ from
Lemma~\ref{lem:tap-phys} (mass $P^{3\delta_1 + o(1)} s$);
Lemmas~\ref{lem:tap-query}(1) and~\ref{lem:tight-near-key-info} give total
level-$i$ query divergence
$\sum_{\tau, \mathfrak{a}} \Exp[\sum_{u, e} D_{Q_u}(e)] \le O(A_i)\, P^{3\delta_1 + o(1)}\,\Exp[s]$.
Testing \emph{separately} per designated slice $S$, all realized labels tested
at $u$ whose designated entry at $z$ has color $c \in S$ satisfy
$\sum_\ell \ind_\ell \le R_{z, S, D_S(\tau)}$ pathwise, bounding their aggregate
mass at $(u, S, e)$ by $(C_{\mathrm{key}} / N)\, \mu_{R_{z, S, D_S(\tau)}}$.

Split each tested outcome $e \in \Pi_\ell$ into three cases:
\begin{enumerate}
  \item \emph{(Low $q_\ell$: $q_\ell(e) \le U_i^{0.3} / N$.)} Summing over
    $e \in \Pi_\ell$ gives conditional probability
    $\le 2 M_{\mathrm{list}} r_{\mathrm{int}} U_i^{-0.2}$ per decision. With at
    most $T_{\mathrm{test}}$ decisions per label and disjoint realizing labels
    ($\le b$ per leaf), Lemma~\ref{lem:tight-visiting-scores}(2b) gives
    expected count $o(\Exp[b])$.
  \item \emph{(Good margin: $q_\ell(e) > U_i^{0.3} / N$ and
    $q_{M_\ell}(e) \le q_\ell(e) / U_i^{0.1}$.)} Here we obtain
    $d(q_\ell(e), q_{M_\ell}(e)) \ge q_\ell(e)(0.1 \ln U_i - 1)$, earning at
    least $0.1 \ln U_i - 1 = (0.05 b_i - o(1)) \ln P \ge 0.04 b_i \ln P$ per
    score (as $U_i = P^{b_i/2 + o(1)}$).
  \item \emph{(High $q_M$: $q_\ell(e) > U_i^{0.3} / N$ and
    $q_{M_\ell}(e) > q_\ell(e) / U_i^{0.1} > U_i^{0.2} / N$.)}
    \begin{itemize}
      \item If $D_A = 1$, all groups have coefficient $\le C_{\mathrm{mult}}$;
        if $D_A = B^{12}$ and actor weights plus additions (coefficient $1$)
        supply at least half of $M_\ell q_{M_\ell}(e)$, restrict to those. By
        Lemma~\ref{lem:tight-near-key-info}, some group contributes
        $\Omega(M_\ell U_i^{0.2} / N)$ while its query-ball row has probability
        $O(1 / N)$, so convexity gives divergence
        $\Omega(M_\ell U_i^{0.2} \ln U_i / (N C_{\mathrm{mult}}))$. Picking one
        applicable label per $(u, S, e)$ (using $\mu_{R_{z, S, D_S(\tau)}} \le M_\ell$)
        and summing over $S \in \mathcal{S}$, all key decisions, and all $A_i$
        parents (key entropy is \emph{not} multiplied by the triple count)
        bounds the expected count by
        \[
          O\!\left(
            \frac{C_{\mathrm{key}} S_{\mathrm{tot}} C_{\mathrm{mult}}\, A_i\, P^{3\delta_1 + o(1)}}{U_i^{0.2}}
          \right)\Exp[s]
          \le O\!\left(
            P^{\sum_{k < i} b_k + 10\delta + 6\delta_1 - 0.1 b_i + o(1)}
          \right)\Exp[s]
          = o(\Exp[s]),
        \]
        since $\sum_{k < i} b_k \le 10^{-9} e_i$~\eqref{eq:ta-exp-sep},
        $U_i^{0.2} \ge P^{0.1 b_i}$, and $10\delta + 6\delta_1 + 10^{-9} e_i \ll 0.1 b_i$
        (with $U_i \ge (20 C_0')^{10}$ for large $X$).
      \item Otherwise $D_A = B^{12}$ and $D_A \beta_A$ supplies at least half of
        $M_\ell q_{M_\ell}(e)$; take a favorable near score with tracked member
        $v$ in $c$ at actor $x$ and $p_v > P^{-0.2} \beta_A$. To bridge
        $p_v$ and $\mu_{R_{x, c, D}}$ (since $R_{x, c, D}$ counts only selected
        arms), whenever $v$ crosses the slot-$\tau$ roster cut $\gamma_\tau$ (at
        stopping time $\tau_{\mathrm{reg}}$) revealing $R_\tau(v)$, register for
        every $c \in R_\tau(v)$, $i$, and
        $\mathfrak{a} \in \prod_{k < i} [U_k]^2$ the terminal event
        $E = E(v, \tau, c, i, \mathfrak{a}) \subseteq \{v \in V_*\}$ that $G'$
        has a retained specified arm at $v$ in $c$ tracked in slot $\tau$ and
        \emph{remaining tracked} upon entering $\mathfrak{a}$. Since all ballots
        on $v$'s color-$c$ part through $\mathfrak{a}$'s entry are settled in
        $\mathcal{F}_{u-1}$ (Lemma~\ref{lem:tight-obs-order}(1) and~(3d)),
        $\ind_E \le R_{x, c, D}$ on every legal continuation ($S \ni c$,
        $D = D_S(\tau)$), giving $p_E := \Prb(E \mid \mathcal{F}_{u-1}) \le \mu_{R_{x, c, D}}$
        (no later actor name is needed at registration). Let
        $\tau_{\mathrm{stop}}(E)$ be the first observed key-window comparison
        strictly after $\tau_{\mathrm{reg}}$ (prior to $\mathfrak{a}$'s keys)
        with $p_E(\tau_{\mathrm{stop}}) < P^{-0.01}\, p_v(\tau_{\mathrm{stop}})$
        ($:= \infty$ if none). Conditioning at $\tau_{\mathrm{stop}}(E)$ gives
        $\Exp[\ind_E\, \ind_{\{\tau_{\mathrm{stop}}(E) < \infty\}}] \le P^{-0.01}\, \Exp[\ind_{\{v \in V_*\}}\, \ind_{\{\tau_{\mathrm{reg}} < \infty\}}]$.
        Summing over $v$, $\tau$, $c \in R_\tau(v)$ ($\le Q$), and
        $(i, \mathfrak{a})$ ($\le \sum_i A_i = O(P^{b_1 + b_2})$) bounds the
        expected number of exceptional near-singleton blocks by
        \begin{equation}\label{eq:tap-refined-E}
          O\!\left(P^{-0.01}\, m' Q \sum_{i=1}^3 A_i\right)\Exp[s]
          = O\!\left(P^{-0.01 + 3\delta_1 + b_1 + b_2 + o(1)}\right)\Exp[s]
          = o(\Exp[s]),
        \end{equation}
        adding no policy action. Outside this exception and monitor overflow,
        Lemma~\ref{lem:tap-monitors}(3) gives
        $\mu_{R_{x, c, D}} \le 2 P^{-0.3} \mu_{R_{x, S, D}}$, so
        \begin{equation}\label{eq:tap-mon-boost}
          \mu_{R_{x, S, D}}
          \ge \frac{1}{2}\, P^{0.3}\, \mu_{R_{x, c, D}}
          \ge \frac{1}{2}\, P^{0.3}\, p_E
          \ge \frac{1}{2}\, P^{0.29}\, p_v
          > \frac{1}{2}\, P^{0.09}\, \beta_A.
        \end{equation}
        Since $4 U_i^{0.1} B^{12} \le 8 \cdot 64^{12} P^{0.012062} < P^{0.02}$
        for large $P$ ($U_i \le 2 P^{0.0005}$, $B \le 64 P^{0.001001}$), writing
        $R_\ell \ge \mu_{R_{x, S, D}}$ for the actor part of $M_\ell$,
        \begin{align*}
          D_A \beta_A\, q_{\beta_A}^{\mathrm{marg}}(e)
          &\ge \frac{M_\ell}{2 \lambda_\ell}\, q_{M_\ell}^{\mathrm{marg}}(e)
          > \frac{R_\ell\, q_\ell^{\mathrm{marg}}(e)}{2 U_i^{0.1}} \\
          &> \frac{P^{0.09}}{4 U_i^{0.1} B^{12}}\, D_A \beta_A\, q_\ell^{\mathrm{marg}}(e)
          > P^{0.07}\, D_A \beta_A\, q_\ell^{\mathrm{marg}}(e),
        \end{align*}
        so $d(q_\ell^{\mathrm{marg}}(e), q_{\beta_A}^{\mathrm{marg}}(e)) \ge \frac{1}{2} P^{0.07}\, q_\ell^{\mathrm{marg}}(e)$.
        Thus the first component account bounds this subcase's expected count by
        $2 P^{-0.07} \mathcal{I}_{\mathrm{root}} \le P^{-0.07 + 3\delta_1 + o(1)}\,\Exp[s] = o(\Exp[s])$
        (Lemma~\ref{lem:tap-tag-cost}).
    \end{itemize}
\end{enumerate}
Hence every favorable near score earns $\ge 0.04 b_i \ln P$ in the first
account, and in the second account any unfavorable near score triggers Drop~(a)
of Section~\ref{subsec:tms-denoms} ($D_A = 1$), so the first subcase of~(3) applies and \emph{every} near score
earns $\ge 0.04 b_i \ln P$ (outside exceptions). Tag statuses are fixed on the
leaves before choosing $\Prb$, favorability is evaluated afterwards, and
Lemma~\ref{lem:tight-simul-signals} covers all joint $(\text{signal}, \text{key})$
draws.
\end{proof}

\subsection{Restorations and the two-account solve}
\label{subsec:tms-rest}

For the retained remote-at-entry scores, let $C$ denote the number of physical
scores (multiple blocks and far singletons), $N_i$ the number of level-$i$ near
scores ($i \in \{1, 2, 3\}$), $F_i \le N_i$ the number of favorable level-$i$
near scores, and $T$ the number of restorations ($D_A : 1 \to B^{12}$) in the
second account across the stage.

\begin{lemma}[Restoration count]
\label{lem:tap-rest}
There is a constant $c_{12} \ge 1$, depending only on $C_T$, $C_{\mathrm{rev}}$,
and the absolute constants of Lemma~\ref{lem:tight-disjoint-odds}
(independent of $C_0, \sigma, C_s, C_q$, and the palette multipliers), such that
\begin{equation}\label{eq:tight-ms-rest}
  \Exp[T] \le 2\,\Exp[s]
    + \Exp\!\left[C + \sum_{i=1}^3 F_i\right]
    + c_{12}\Bigl(\frac{m + G}{J} + \delta_1 + o(1)\Bigr)\,\Exp[b + s].
\end{equation}
\end{lemma}

\begin{proof}
Pair each restoration in the second account on an unchanged block $A$ with the
\emph{next} drop ($D_A : B^{12} \to 1$) on the same unchanged lifetime of $A$,
if any. Since there are fewer than $2s$ unchanged block lifetimes, at most one
unpaired restoration per lifetime contributes at most $2\,\Exp[s]$.

For a paired restoration (witness $v \in A$, the listed birth member, with
$p_v > \beta_A / B^{12}$ at time $t_1$) and its next drop at $t_2 > t_1$ (at a
level-$i$ near-singleton key test where every tracked member satisfies
$p_u \le P^{-0.2} \beta_A$), let $e_v$ be the future retained score whose
designated personal loss $v$ makes in the restoration's birth slot (before $A$
next changes membership).
\begin{itemize}
  \item \emph{$e_v$ occurs strictly before the drop's slot.} Either $e_v$ is a
    physical score (counted in $C$) or a near score strictly between $t_1$ and
    $t_2$, where no drop occurred, so some tracked member had
    $p_u > P^{-0.2} \beta_A$ and $e_v$ is \emph{favorable} (counted in
    $\sum_i F_i$). Disjoint open intervals $(t_1, t_2)$ on unchanged lifetimes
    ensure distinct paired restorations charge distinct scores, contributing at
    most $\Exp[C + \sum_i F_i]$.
  \item \emph{$e_v$ occurs in or after the drop's slot.} Then $v$ is still
    tracked in $A$ at $t_2$, so $p_v / \beta_A$ drops from strictly above
    $\theta_{\mathrm{hi}} := B^{-12} = P^{-12 b_\circ - o(1)}$ to at most
    $\theta_{\mathrm{lo}} := P^{-0.20}$ between $t_1$ and $t_2$. Since
    $\beta_A = \sum_{u \in A} p_u$, some $w \in A$ has $\Delta \ln(p_w / p_v) \ge (0.20 - 12 b_\circ - o(1)) \ln P \ge 0.18 \ln P$.
    Connect $v$ to $w$ in $A$ (at formation) by a path of at most
    $D_{\mathrm{blk}} = o(J)$~\eqref{eq:tap-Dblk} retained earlier links;
    cancelling the common earlier-edge posterior on each link and subtracting
    $\le 2$ per endpoint leaves net disjoint log-odds variation at least
    $\Delta_\theta - 4 D_{\mathrm{blk}} \ge 0.17 \ln P$. For any fixed $v$,
    count candidate remote pairs $\{v, u\}$ across actual primary mergers of the
    stage where $v$ lies remotely in an old tree and belongs to the
    remote-at-entry family (so $c \in R_\tau(v)$): across $m'$ slots and
    $\le Q$ colors per slot, $v$'s old tree lies in at most one directed star in
    $\tau$ (Lemma~\ref{lem:tight-short-rights}(2)), joining at most $1$ merger
    as a transmitter and thereafter at most
    $\sum_{g \in \mathcal{G}_{\mathrm{sub}}} L_g$ incoming mergers at that
    center~\eqref{eq:tap-rec-cap}, each contributing $\le D_0$ partner vertices
    (Lemma~\ref{lem:tight-visiting-menus}(3)). Thus
    $L_{\mathrm{rem}} \le m' Q (1 + \sum_g L_g) D_0$ obeys
    \begin{equation}\label{eq:tap-disjoint-log}
      \ln(2 + L_{\mathrm{rem}})
      = O\!\left(
          m + G + \ln(2 m' Q) + \ln\!\Bigl(1 + \sum_{g \in \mathcal{G}_{\mathrm{sub}}} L_g\Bigr)
        \right)
      = O(m + G + \delta_1 J) + o(J)
    \end{equation}
    by~\eqref{eq:tap-Lsum}, \eqref{eq:tap-D0}, $\ln(2 m') = o(J)$, and
    $\ln(2 Q) \le \delta_1 J + o(J)$ (reducing to $O(m) + o(J)$ when
    $\ln a = o(J)$). By nesting and ordered registration windows, the intervals
    $[t_1, t_2]$ charged to each earlier link are pairwise disjoint.
    Lemma~\ref{lem:tight-disjoint-odds}(3b) (with
    $\Delta_\theta - 4 D_{\mathrm{blk}} = \Omega(J)$ and $\ln P = \Theta(J)$)
    bounds the expected count by
    $c_{12}((m + G) / J + \delta_1 + o(1))\,\Exp[b + s]$. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Two-account solve via level coarsening]
\label{lem:tap-solve}
Let $E_{\mathrm{aux}} \ge 0$ be any bound on the total expected cost of the
remote-at-entry accounts \emph{except} the parent-index tags, the post-key
later gate registrations, the physical-score scalar multipliers, and the
restorations (that is, on the first component account, tags, entry, gate, and
movement payments, transitions, and all exceptions). Then, writing
$W_i := F_i$ and $\ind_{\mathrm{second}} := 0$ in the first account and
$W_i := N_i$ and $\ind_{\mathrm{second}} := 1$ in the second account,
\begin{equation}\label{eq:tight-ms-accounts}
  0.05\,\Exp[C] + 0.04 \sum_{i=1}^3 b_i\,\Exp[W_i]
  \le \frac{E_{\mathrm{aux}}}{\ln P}
    + \sum_{i=1}^3 \bigl(2 e_i + o(1)\bigr)\,\Exp[N_i]
    + \ind_{\mathrm{second}}\bigl(12 b_\circ + o(1)\bigr)\,\Exp[T],
\end{equation}
for each $i \in \{1, 2, 3\}$
\begin{equation}\label{eq:tight-ms-coarse}
  0.05\,\Exp[C] + 0.04\, b_i\,\Exp[F_i]
  \le \frac{E_{\mathrm{aux}}}{\ln P}
    + \bigl(2 e_i + o(1)\bigr)\,\Exp[N_i],
\end{equation}
and, with $\varepsilon_{\mathrm{rest}} := c_{12}((m + G) / J + \delta_1 + o(1))$,
\begin{equation}\label{eq:tms-amplified}
  \Exp\!\left[C + \sum_{i=1}^3 N_i\right]
  \le \frac{8000\, b_\circ}{b_1^2}\!\left(
        \frac{E_{\mathrm{aux}}}{\ln P}
        + 2\,\Exp[s]
        + \varepsilon_{\mathrm{rest}}\,\Exp[b + s]
      \right).
\end{equation}
\end{lemma}

\begin{proof}
For each level-$i$ near singleton, the parent-index tag~\eqref{eq:tms-parent-tag}
and post-key gate re-activation ($\le 1.06\, e_i \ln P$,
Lemma~\ref{lem:tap-monitors}(2)) together cost at most
$(\sum_{k < i} b_k + 1.06\, e_i + o(1)) \ln P \le (2 e_i + o(1)) \ln P$
(as $\sum_{k < i} b_k \le 10^{-9} e_i$ by~\eqref{eq:ta-exp-sep}). Each
restoration pays at most $12 \ln B = (12 b_\circ + o(1)) \ln P$. Balancing the
gains of Lemmas~\ref{lem:tap-phys} and~\ref{lem:tap-near} against these costs
via Lemma~\ref{lem:tap-accounts}(2) and dividing by $\ln P$
gives~\eqref{eq:tight-ms-accounts} ($0.05 < 0.06$ and $0.04 < 0.05$ absorb the
$-1$ terms and $o(1)$ exception terms; the $o(1)$ on $N_i$ vanishes as
$P \to \infty$, independent of $b_i$).

To avoid dividing $2 e_3$ by $b_1$, for each fixed $i \in \{1, 2, 3\}$ run a
\emph{level-$i$ coarsened copy} of the first account: keep the identical law
$\Prb$, tracking/movement rules, selected scores, monitors, and terminal weights
(preserving favorability with no extra policy decision), but \emph{omit} parent
indices on all near singletons of levels $i' \neq i$ (including past tags) and
do \emph{not} clear or re-register their gates. By~\textup{(T1)} and~\textup{(G1)},
their Step-3 movement flags and initial gates remain intact and valid throughout
the period (Lemma~\ref{lem:tight-visiting-gates}(2); persisting a fixed-weight
gate costs $0$, reusing spends only $d(q_\ell(c), q_{M_\ell}(c))$, deleting is
free; no key gain is extracted for $i' \neq i$). Only level $i$'s parent-index
and later-gate cost remains, yielding~\eqref{eq:tight-ms-coarse}.

From~\eqref{eq:tight-ms-coarse} at $i = 1$,
$\Exp[C] \le 20 (E_{\mathrm{aux}} / \ln P) + (40 e_1 + o(1))\,\Exp[N_1]$, and
for each $i$,
$\Exp[F_i] \le (25 / b_i)(E_{\mathrm{aux}} / \ln P) + (50 e_i / b_i + o(1))\,\Exp[N_i]$.
Substituting into~\eqref{eq:tight-ms-rest} and then~\eqref{eq:tight-ms-accounts}
($W_i = N_i$, $\ind_{\mathrm{second}} = 1$), the coefficient of $\Exp[N_i]$ on
the right is at most
\[
  2 e_i + o(1) + \bigl(12 b_\circ + o(1)\bigr)\!\left(\frac{50 e_i}{b_i} + 40 e_1 \ind_{i = 1} + o(1)\right)
  \le 2 e_i + \frac{2000 b_\circ e_i}{b_i} + o(1)
  < 0.001\, b_i
\]
for large $P$ by~\eqref{eq:ta-exp-sep} ($b_\circ e_i < 10^{-10} b_i^2$).
Subtracting $0.001 \sum_i b_i\,\Exp[N_i]$ leaves at least
$0.039\, b_1\,\Exp[C + \sum_i N_i]$ on the left; dividing the right-hand
$E_{\mathrm{aux}} / \ln P$ coefficient
$1 + (12 b_\circ + o(1))(20 + \sum_{i=1}^3 25 / b_i)$ by $0.039\, b_1$ gives at
most $8000\, b_\circ / b_1^2$ (since $12 \cdot 25 / 0.039 < 7693$ and
$b_1 \ll b_2 \ll b_3 \ll 1$), proving~\eqref{eq:tms-amplified}.
\end{proof}

\subsection{Accelerated active periods and small-gap closure}
\label{subsec:tap-accel}

We now combine these lemmas into the main theorem for general $K_* \ge 1$
($m' = K_* m$ obeying~\eqref{eq:tap-mprime}), obtaining
$b \le C_{\mathrm{sm}}(a + 1) s$ on sets of size $s \le (m')^2$ with \emph{no}
$m Q$ or $m' Q$ loss, so $C_s$ and $Q$ are chosen non-circularly after
$C_{\mathrm{sm}}$.

\begin{theorem}[Accelerated active periods and small-gap closure]
\label{thm:tight-accel-periods}
Under the Part~IV standing conventions with $2 \le a \le X^{\delta_1}$
($\delta_1 = 10^{-300}$) and $q := \Pow(\sqrt{X / J})$, fix
$\gamma_{\mathrm{sg}} \in (0, 1/8]$, and set
$C_{\mathrm{cut}}^{\mathrm{ro}} := \lceil 16 / \gamma_{\mathrm{sg}} \rceil$ and
$C_q := C_{\mathrm{cut}}^{\mathrm{ro}} + 4$. Consider the lower-pool slot parity
of Section~\ref{subsec:tap-setup} (with $h, m, p$ as in~\eqref{eq:tap-coarse},
power-of-two $K_* \ge 1$, $h_{\mathrm{slot}} = h / K_*$, $m' = K_* m$
obeying~\eqref{eq:tap-mprime}, and $P$ obeying~\eqref{eq:tsg-P-range}) equipped
with:
\begin{itemize}
  \item a clocked slice schedule satisfying~\textup{(S1)}--\textup{(S4)} on a
    nonempty subset $\mathcal{G}_{\mathrm{sub}} \subseteq \mathcal{G}_{\mathrm{lo}}$
    (with structural constants $C_T \ge 1$ and $C_{\mathrm{tx, per}}, C_{\mathrm{rx, date}}, C_{\mathrm{rx, per}} > 0$
    bounded above by a fixed constant,
    and $\varepsilon_{\mathrm{tx, date}}, \varepsilon_{\mathrm{win}} \le \varepsilon_0$),
    yielding the shared-slice menus $C_{e, S}$ of Lemma~\ref{lem:tight-visiting-menus}
    (with $|C_{e, S}| \ge c_{\mathrm{init}} P_S / B$, $c_{\mathrm{init}} = 1/25$,
    and combined weighted menu $\Omega_e := \bigsqcup_{S \in \mathcal{S}_e} C_{e, S}$,
    $\mu_e(c) := \tilde{p}_{e, S} / |C_{e, S}|$ for $c \in C_{e, S}$); and
  \item a movement-tag and initial-gate interface
    satisfying~\textup{(T1)}--\textup{(T2)} and~\textup{(G1)}--\textup{(G2)}
    (with constants $c_7, C_3^{\mathrm{tag}}, C_{\mathrm{gate}} \ge 1$, together
    with the canonical later-declaration reset~\textup{(G3)}).
\end{itemize}
Fix constants in the following strictly non-circular order:
\begin{enumerate}
  \item[(i)] $\tau, \tau_0, \kappa, C_1^{\mathrm{wt}}, C_2^{\mathrm{wt}}, C_3^{\mathrm{wt}}, C_1^{\mathrm{rec}}, \varepsilon_0$
    from Lemma~\ref{lem:tight-visiting-menus} and $C_F$ from~\eqref{eq:tap-CF};
    the constants $K_{\mathrm{gm}}, C_{\mathrm{gm}}$ of
    Theorem~\ref{thm:tight-short-closure}(1) (here writing $K_{\mathrm{gm}}$ for
    $K$ there) and fixed deletion allowances $\rho_0 \in (0, 1/8]$,
    $\rho_{\mathrm{sm}} \in (0, 1 - 5\rho_0)$;
  \item[(ii)] the small constants of the three key levels and the account
    tolerance $\eta > 0$ in~\eqref{eq:tight-ms-coarse} (and the restoration
    constant $c_{12}$ of~\eqref{eq:tight-ms-rest});
  \item[(iii)] a sufficiently large power-of-two constant $C_0 \ge 2^{14}$
    (depending on the constants in~\textup{(i)}--\textup{(ii)} and
    $C_T, C_{\mathrm{tx, per}}, C_{\mathrm{rx, per}}, C_3^{\mathrm{tag}}, C_{\mathrm{gate}}, c_7$,
    and independent of $C_s, C_q, \sigma, C_P$) so
    that~\eqref{eq:tap-delta-CF} holds (in particular
    $1 / C_0 \le e_1 / (100 C_F)$) and $(m + G) / J < 4 / C_0$ makes the
    $(m + G)\,\Exp[b]$ terms below strictly smaller than the required small
    fraction of $J\,\Exp[b]$ in~\eqref{eq:tight-ms-coarse}; and let
    $\sigma \ge 1$ be \emph{any} power of two with $C_0 \sigma^2 \le J_0$
    (since $C_{\mathrm{sm}}$ in~\textup{(iv)} does not depend on $C_0, C_s, C_q$,
    one may equally choose $C_0$ and a constant power of two $\sigma$, such as
    $C_0 = \sigma = 2^{k_0}$, after $C_s$);
  \item[(iv)] a sufficiently large constant $C_{\mathrm{sm}} \ge 1$ (depending
    on~\textup{(i)}--\textup{(ii)}, independent of $C_s, C_q, \sigma, C_P, m'$),
    followed by
    \begin{equation}\label{eq:tap-Cs-Q}
      C_s := \bigl\lceil 20(C_{\mathrm{gm}} + C_{\mathrm{sm}} + 1) \bigr\rceil,
      \qquad
      L_s := C_s a,
      \qquad
      Q := \lceil C_q L_s \rceil = \lceil C_q C_s a \rceil,
    \end{equation}
    and the common short departure-price constant $C_{\delta, s} \ge 1$
    (in Part~(3), large after $C_s, C_{\mathrm{up}}, C_{\mathrm{om}}$);
  \item[(v)] all palette multipliers last (in particular so
    $\varepsilon_{\mathrm{tx, date}}, \varepsilon_{\mathrm{win}} \le \varepsilon_0$
    and accumulated misses satisfy~\textup{(M3)}).
\end{enumerate}
Then, for all sufficiently large $X$ (after the fixed constants
in~\textup{(i)}--\textup{(v)} and the $o(1)$ rates in~\eqref{eq:tap-mprime},
\eqref{eq:tap-sched-sizes}, and~\textup{(T2)}/\textup{(G2)}):
\begin{enumerate}
  \item \emph{(Small-set bound without $m' Q$ loss.)} There exists a
    deterministic online small-set filtering procedure---running alongside
    Filters~$F_1, \dots, F_5$ of Theorem~\ref{thm:tight-short-closure}(1) in the
    composition order of Lemma~\ref{rem:tmt-filter-order}, deleting total
    $\mu_e$-mass at most $\rho_{\mathrm{sm}}$ at every non-omitted primary
    proposal $e$, and selecting legal smooth declarations, per-(slot, slice)
    smooth ratio monitors, and appointment keys at the auxiliary cuts of
    Lemma~\ref{lem:tight-obs-order}---such that, along every surviving
    schedule-compliant history and every prefix strictly preceding any putative
    first violation of $\excop_{\mathrm{par}}(V_*) \le L_s |V_*|$, every
    nonempty subset $V_* \subseteq V$ of size $s = |V_*| \le (m')^2$ and every
    both-remote selected family $G'$ on $V_*$ of size $b = |E(G')|$ obeying the
    one-future-arm property satisfies
    \begin{equation}\label{eq:tap-small-bound}
      b \le C_{\mathrm{sm}}(a + 1)\, s,
    \end{equation}
    with the remote-at-entry tag budget (besides parent indices) obeying~\eqref{eq:tight-ap-tags}
    and the combined first- and second-leg movement payment obeying
    $O((m + G)\,\Exp[b])$ plus negligible terms.
  \item \emph{(Per-parity all-set excess.)} Combining Part~(1) with the five
    standalone filters of Theorem~\ref{thm:tight-short-closure}(1) (at block
    threshold $(m')^2$ with expanded-query parameter $r := \lceil \sqrt{m'} \rceil$
    via~\eqref{eq:adv-two-scale-2} and Lemma~\ref{lem:tight-low-prob-sharp}(2))
    enforces $\excop_{\mathrm{par}}(V_*) \le C_s a |V_*|$ deterministically on
    every prefix and every $V_* \subseteq V$.
  \item \emph{(Full small-gap closure.)} Suppose $\mathcal{G}_{\mathrm{sub}} = \mathcal{G}_{\mathrm{lo}}$
    and the lower-pool palette size satisfies $P \ge C_P a q \sigma$ for a
    multiplier $C_P$ chosen sufficiently large in step~\textup{(v)} (so
    $O(C_{\delta, s} a q \sigma) \le \varepsilon_0 P$). Equipping both
    short-stage parities and both fine-slot parities with this lower-pool
    procedure and its omitted-date palettes from
    Lemma~\ref{lem:tight-omitted-dates}, together with the upper short pool of
    Lemma~\ref{lem:tight-upper-short}, the short-stage strip-boundary matching
    reserve, and the decoupled long procedure of Lemma~\ref{lem:tight-long-grid},
    yields a globally acyclic procedure coloring every arriving copy of
    pre-insertion rank gap $\lambda < g_0 = \lceil J / 100 \rceil$ with total
    color budget
    \begin{equation}\label{eq:tap-total-colors}
      O\bigl(C_0 a q \sigma + P\bigr)
    \end{equation}
    (where the implied constant depends on the fixed palette multipliers, not on
    $C_0, \sigma, a, q$), non-physical rank-volume charge at most
    $\gamma_{\mathrm{sg}} F$ at every frozen-completed state (with separated
    roster-cut residues in inactive slots and zero extra rank demand from
    varying comparison weights), and failure probability at most $2^{-\Omega(X)}$
    (coming solely from the $2 k_L$ long-stage parity instances) against every
    deterministic adaptive adversary and every rank-compatible concurrent
    $\lambda \ge g_0$ procedure. Whenever composed with a concurrent
    $\lambda \ge g_0$ procedure so that the combined non-physical rank-volume
    cost is $\gamma_{\mathrm{tot}} F + \eta_{\mathrm{tot}} n$ with
    $2\gamma_{\mathrm{tot}} + \eta_{\mathrm{tot}} \le 1/2$ and total failure
    probability is strictly below~$1$, frozen completion and backward induction
    produce a deterministic online policy with the same color budget.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part~(1).} Run Filters~$F_1, \dots, F_5$ and then
Algorithm~\ref{alg:tms-filters} with budgets $\rho_{\mathrm{sm}} / 3$ each
(total small-set deleted $\mu_e$-mass $\le \rho_{\mathrm{sm}}$). By
Lemma~\ref{lem:tap-losing-tree}(1)--(2), it suffices to refute a pruned
single-slice finite losing tree $\mathcal{T}$ for each filter with target
$b > C_{\mathrm{sm}}(a + 1) s$. Every selection and terminal tag (fresh vs.\
remote-at-entry split, spatial decomposition, marked blocks, cuts of
Lemma~\ref{lem:tap-reductions}(5), score types, Step-1 lists, and parent
resolution) is fixed on the leaves before choosing $\Prb$; favorability and
posterior-ratio thresholds enter only the expectation analysis.

Lines~\ref{line:tms-mk} and~\ref{line:tms-fr} are ruled out by
Lemma~\ref{lem:tap-reductions}(4) and Lemma~\ref{lem:tap-fresh} (with
Lemma~\ref{lem:tap-reductions}(1)--(3)), leaving at most
$\eta_{\mathrm{mf}} b + O(a + 1) s$ marked or fresh links in expectation against
arbitrary legal auxiliary choices.

For Line~\ref{line:tms-old}, equip a putative pruned losing tree $\mathcal{T}$
with the single joint law $\Prb$ of Lemma~\ref{lem:tap-losing-tree}(3) using the
$O(1)$ physical and key rows of Lemmas~\ref{lem:tap-query}, \ref{lem:tap-fresh},
\ref{lem:tap-moves}, \ref{lem:tap-phys}, and~\ref{lem:tap-near}, plus the smooth
declarations and monitors of Lemma~\ref{lem:tap-monitors}.
Combining~\eqref{eq:tap-rootless} (Lemma~\ref{lem:tap-tag-cost}), the
$O(J)\,\Exp[s]$ entry cost (Lemma~\ref{lem:tap-monitors}(1)),
\eqref{eq:tap-period-trans}, \eqref{eq:tap-gate-budget},
\eqref{eq:tap-move-cost}, and the $o(\Exp[s + b])$ scalar, birth, overflow,
refined-event, query, and key errors (Lemmas~\ref{lem:tap-moves}(3)--(4),
\ref{lem:tap-monitors}(3), \ref{lem:tap-phys}, and~\ref{lem:tap-near}),
Lemma~\ref{lem:tap-solve} applies with
\begin{equation}\label{eq:tap-price-E}
  E_{\mathrm{aux}} = C_\eta (a + 1) J\,\Exp[s]
      + \bigl(\eta J + O(m + G + \delta_1 J) + o(J)\bigr)\,\Exp[b],
\end{equation}
where the $O(m + G)$ constant depends only on
$C_T, C_{\mathrm{rx, per}}, C_{\mathrm{tx, per}}, \delta_{\mathrm{row}}, c', c_7, C_3^{\mathrm{tag}}, C_{\mathrm{gate}}, c_{12}$
(not $C_0, \sigma, C_s, C_q, C_P$), and $C_\eta$ depends on $\eta$
and~\textup{(i)}--\textup{(ii)} (the trimming, spatial-cut, and marked-block
losses add $\eta\,\Exp[b] + O_\eta(a + 1)\,\Exp[s]$; since
$\delta_1 = 10^{-300} \ll e_1 \ll b_1^2 = 10^{-160}$, $O(\delta_1 J)\,\Exp[b]$
stays negligible after $O(b_\circ / b_1^2)$ amplification, and is
$o(J)\,\Exp[b]$ if $\ln a = o(J)$). By~\eqref{eq:tms-amplified} (with
$\ln P \ge \frac{4}{9} J \ln 2$) and Lemma~\ref{lem:tap-reductions}(5),
\[
  \Exp[b] \le c_{\mathrm{cut}}^{-1}\, \Exp\Bigl[C + \sum_{i=1}^3 N_i\Bigr]
    + 3\eta\,\Exp[b] + O_\eta(a + 1)\,\Exp[s].
\]
Choosing the key-level constants, small $\eta$, and then large $C_0$ in
step~\textup{(iii)} (giving~\eqref{eq:tap-delta-CF} and
$(m + G) / J < 4 / C_0$ by~\eqref{eq:tap-mG}) makes the total right-hand
$\Exp[b]$ coefficient (after $c_{\mathrm{cut}}^{-1} \cdot 8000\, b_\circ / b_1^2$)
at most $1/4$, yielding $\Exp[b_{\mathrm{old}}] \le C_{\mathrm{old}}(a + 1)\,\Exp[s]$
for large $X$. Combining with the marked, separated, and fresh bounds
contradicts $b > C_{\mathrm{sm}}(a + 1) s$ once $C_{\mathrm{sm}}$ is chosen
large in~\textup{(iv)} (independent of $C_s, Q$, with no $m Q$ or $m' Q$ term).
The tag and movement bounds follow from Lemmas~\ref{lem:tap-tag-cost}
and~\ref{lem:tap-moves}, and all filters compose in the order of
Lemma~\ref{rem:tmt-filter-order}.

\paragraph{Part~(2): Large-set adaptation and per-parity excess.}
Since $\ln(2 m') = o(J^{1/3}) = o(\sqrt{J})$~\eqref{eq:tap-mprime},
$\ln D_0 \le C_{\mathrm{tree}} J$ (Lemma~\ref{lem:tight-visiting-menus}(3)), and
every non-omitted primary proposal has weighted menu
$\Omega_e = \bigsqcup_{S \in \mathcal{S}_e} C_{e, S}$
obeying~\eqref{eq:tsg-menu-lb} ($c_{\mathrm{init}} = 1/25$),
Theorem~\ref{thm:tight-short-closure}(1) applies with $m'$ in place of $m$.
In Filters~$F_4, F_5$:
\begin{itemize}
  \item Tagging each $v \in V_*$ with the first slot
    $j(v) \in \{0, \dots, m' - 1\} \cup \{\infty\}$ where its block in
    $\mathcal{P}_{\tau + 1}^{\mathrm{int}}$ reaches volume $\ge (m')^2$ costs
    $\ln(m' + 1) = o(J)$ nats per member.
  \item For $j(v) < \tau$, taking $r := \lceil \sqrt{m'} \rceil$ and querying
    $B_{r + 2}^{H_\tau}(x_e)$ (a clique in $H_\tau^{2(r + 2)}$) gives
    $\ln D_{\mathrm{pow}} = O(J r) = X^{o(1)}$. With guard radius
    $R := \lfloor X^{0.4} \rfloor$ (valid by Lemma~\ref{lem:tight-obs-order}(3)),
    \eqref{eq:adv-two-scale-2} with $k = 3$ yields
    \[
      \sum_t \Exp[I(C_t)]
      \le O\!\left(\ln D_{\mathrm{pow}}
                   + \frac{\ln^2 D_{\mathrm{pow}}}{R^{\eta_{\mathrm{ts}} / 2}}
                   + \frac{X}{R^3}\right)
      = O(J r)
    \]
    (since $X / R^3 = O(X^{-0.2})$). Since $\ln r = o(J^{1/3})$ and
    $(m')^2 / 2 = \Theta(r^4) \gg r^3$ (bounded $m'$ absorbed into the constant),
    the argument of Theorem~\ref{thm:tight-short-closure}(1) preserves the
    $O(m' / r^2) = O(1)$ bound on already-large old blocks.
\end{itemize}
Combining $F_1, F_2, F_3$, unretained edges
($\le \frac{1}{32}|E(G')| + C_{\mathrm{gm}} a s$), and Part~(1) on blocks of
size $\le (m')^2$, choosing $C_s, Q$ as in~\eqref{eq:tap-Cs-Q} (non-circularly,
as $Q$ enters Part~(1) only via $\ln(2 Q)$ and power-saving terms) and applying
Theorem~\ref{thm:tight-short-closure}(2) gives
$\excop_{\mathrm{par}}(V_*) \le C_s a |V_*|$ deterministically.

\paragraph{Part~(3): Closing the grids.}
With $\mathcal{G}_{\mathrm{sub}} = \mathcal{G}_{\mathrm{lo}}$ ($t_{\mathrm{lo}} = 1$,
four (stage parity, slot parity) copies), we verify
Theorem~\ref{thm:tight-short-closure}(3):
\begin{itemize}
  \item \emph{Long procedure (Lemma~\ref{lem:tight-long-grid}):} With
    $W_0 = q J_0 / \sigma$ and $D_{\mathrm{sub}} = \pi q$ ($\pi = J_0^{-8}$),
    we have $W_0 / D_{\mathrm{sub}} = J_0^9 / \sigma$, $n_B = W / W_0 = T \sigma$,
    at most $2 A = 2 T J_0$ permitted subdivisions per color,
    $N_B \le X^{0.032}$, $s_{\mathrm{pos}} \le X^{0.12}$, and unchanged header
    length $L_{\mathrm{bit}} = O(J^2 X^{0.12})$. All bounds of
    Lemma~\ref{lem:tight-long-grid} persist, with palette $O(a q)$ and failure
    probability $\le 2^{-\Omega(X)}$ across the $2 k_L$ instances.
  \item \emph{Upper short pool (Lemma~\ref{lem:tight-upper-short}):} Uses two
    parities of total palette
    $2 P^{\mathrm{up}} = \Theta(C_P^{\mathrm{up}} C_0 a W_0 \sigma^2 / J_0) = O(C_0 a q \sigma)$
    (using $C_0 \sigma^2 \le J_0$) and deterministic excess
    $\excop_{\mathrm{up}}(V_*) \le C_{\mathrm{up}} a |V_*|$.
  \item \emph{Lower pool, omitted dates, strips, and crossings:} The four
    lower-pool copies and omitted-date palettes
    (Lemma~\ref{lem:tight-omitted-dates}, valid by~\eqref{eq:tap-delta-CF},
    parts of size $\lfloor P_{\mathrm{omit}} / (m' A_\ell) \rfloor$) use
    $P_{\mathrm{lo}}^{\mathrm{tot}} = O(P)$ colors; strip-boundary reserves have
    degree $o(a q)$ and palette $O(a q \sigma)$; crossings and inter-stage
    misses across $k_s = \lceil 4 X / W_0 \rceil$ stages cost
    $O(a(1 + X / W_0)) = O(a q \sigma)$ (as $X / W_0 \le \sigma q$). Summing
    gives~\eqref{eq:tap-total-colors}.
  \item \emph{Departures, rank cuts, and multipliers:} Keep the whole-stage
    departure maximizer, first-departure freeze, Hall designations, and
    $\delta_s = C_{\delta, s} a$ ($C_{\delta, s}$ large after
    $C_s, C_{\mathrm{up}}, C_{\mathrm{om}}$ so
    $\excop_{\mathrm{short}}(V_*) \le \frac{1}{4} \delta_s |V_*|$). Choosing all
    palette multipliers large \emph{last} in~\textup{(v)} with
    $P \ge C_P a q \sigma$ gives accumulated misses
    $O(C_{\delta, s} a q \sigma) \le \varepsilon_0 P$, verifying~\textup{(M3)}
    and Lemma~\ref{lem:tight-omitted-dates}(iii). Roster cuts
    (Lemma~\ref{lem:tight-short-rights}(4)) lie in separated integer residues
    inside inactive slots $[s_\tau - h_{\mathrm{slot}}, s_\tau)$, disjoint from
    long-stage and concurrent cuts, and observation-only cutoffs and varying
    comparison weights add zero rank demand.
\end{itemize}
Theorem~\ref{thm:tight-short-closure}(3) (with frozen completion and backward
induction, per the Part~IV standing conventions) completes the proof.
\end{proof}

\begin{remark}[Instantiating the Step-3 tag and initial-gate interface]
\label{rem:tap-slot-free}
Because Theorem~\ref{thm:tight-accel-periods} relies only
on~\textup{(T1)}, \textup{(T2)}, \textup{(G1)}, and~\textup{(G2)}, all lower
dyads $g \in \{1, 2, 4, \dots, G\}$ share a single pool with no small-dyad split.
When $K_* = 1$, flagging each arm's slot transition in $O(1)$ bits plus unary
dyad $g$ (with $\theta_{S, \tau} = \kappa$) yields $B_{\mathrm{step3}} = O((m + G) b)$
and $B_{\mathrm{gate}}^{\mathrm{init}} = O(C_F(m + G) b)$
by~\eqref{eq:tap-path-sum} and~\eqref{eq:tap-init-jump}. For general $K_* > 1$
(e.g., Remark~\ref{rem:tap-tiled-inst}), Section~\ref{sec:tight-main} achieves
$B_{\mathrm{step3}} = O((m + G) b)$ by encoding once per active period $D$ a
slot-offset-free transition pattern $k_D(\alpha)$ ($O(1)$ bits) plus unary dyad
$g$ on transmitting transfers (summing to $\le G + C_T(m + G)$), paired with
period-start declarations ($\theta = O(\kappa)$) and cumulative mid-period
declarations ($\theta = O(\kappa L_D)$ on a period of $L_D \le K_*$ slots,
paying $\ln(1 + O(\kappa K_*)) = O(\ln(2 m')) = o(J)$ only at block formation,
arm birth, or post-reset continuation).
\end{remark}

\begin{remark}[Unaccelerated coarse-slot specialization ($K_* = 1$)]
\label{rem:tap-unaccel}
When $K_* = 1$ ($m' = m$, $h_{\mathrm{slot}} = h$), one may alternatively use
all-visit weights: $Z_{x, c} = R_{x, c}$ counting each entry-roster pair
$(v, c)$ ($v \in V_*$) once per visited actor $x$ in the slot (at most $3$ times
per pair), $Z_{x, S} = R_x = \sum_{c' \in [P]} R_{x, c'}$, and $U_{x, S} = U_x$
summing the present and next slot's $R_x$ ($\sum_x R_x \le 3 Q s$ and
$\sum_x U_x \le 6 Q s$ per slot; \eqref{eq:tap-Z-sum} holds). Here every observed roster
incidence satisfies $p_v \le R_{x, c}$ directly (omitting the refined events of
Lemma~\ref{lem:tap-near}), and Lemma~\ref{lem:tight-visiting-gates} with
one-bit-per-incidence movement indicators and $O(1 + g)$ unary dyad bits costs
$O(m Q s + (m + G) b)$, yielding lower-pool price $O(a + 1 + m Q / J)$ per
member via~\eqref{eq:tight-ms-accounts} and~\eqref{eq:tight-ms-coarse}. When
$K_* \gg 1$, however, $m' Q\,\Exp[s]$ is unaffordable, motivating the terminal
period weights and sparse tags of Theorem~\ref{thm:tight-accel-periods}.
\end{remark}

\section{Tiled multi-band thin-tier issue clocks and deterministic slice filters}\label{sec:tight-clocks-mw}

To color short-gap requests of dyadic weights $g \in \{1, 2, 4, \dots, G\}$ at a
single transmitting site within $O(p)$ colors---without paying $\Theta(p)$
per dyad, tier, or band---we split one $O(p)$-color palette into
$R = O(\log\log G)$ thin rotating speed tiers of $O(p/R)$ colors each, tile
compressed multi-tier blocks for all dyadic bands onto that shared bank, and
combine the resulting fractional slice distributions with local deterministic
multiplicative-weights filters. Adopting the Part~IV standing conventions (for
$\Pow$, $\log_2$, and $\ln$), the section is otherwise self-contained:
Subsection~\ref{subsec:tcm-pot-clock} introduces the dyadic density potential
$\phi_R$ and pre-issue clock path-weight bounds
(Lemmas~\ref{lem:tight-phi-pot} and~\ref{lem:tight-path-weight});
Subsection~\ref{subsec:tcm-band-part} builds the bottom-up dyadic band
partition (Lemma~\ref{lem:tight-band-part});
Subsection~\ref{subsec:tcm-tiled-sched} presents the tiled fractional scheduler
(Algorithm~\ref{alg:tight-tiled-sched}, Theorem~\ref{thm:tight-tiled-sched});
and Subsection~\ref{subsec:tcm-mw-filter} analyzes the deterministic
multiplicative-weights slice filter (Algorithm~\ref{alg:tight-mw-filter},
Lemma~\ref{lem:tight-mw-filter}) and its six-filter intersection.

\subsection{Dyadic density potential and pre-issue clocks}\label{subsec:tcm-pot-clock}

Across $R$ nested timescales, the scheduler must emit $O(1/R)$ total mass per
dyad inside each active tier period (matching slices of width $\Theta(p/R)$),
while keeping raw weights summing to at least~$1$ across all $R$ tiers on every
arrival even under abrupt density drops. The potential $\phi_R$ achieves both.

\begin{lemma}[Dyadic density potential]\label{lem:tight-phi-pot}
For each integer $R \ge 2$, define $\phi_R : (0, \infty) \to [0, 1]$ by
\begin{equation}\label{eq:tcm-phi-def}
  \phi_R(x) := \begin{cases}
    \min\!\left(1,\ \dfrac{4}{R}\right)
      & \text{if } 1 \le x \le 4, \\[8pt]
    \min\!\left(1,\ \dfrac{2(2 + c)}{R}\right)
      & \text{if } 2^{-c} \le x < 2^{-(c-1)} \text{ for } c \in \Z_{\ge 1}, \\[8pt]
    0
      & \text{if } x > 4.
  \end{cases}
\end{equation}
Then:
\begin{enumerate}
  \item \emph{Monotonicity and slab-sum bound.} $\phi_R$ is well-defined and
    nonincreasing on $(0, \infty)$, and for all real $\eta > 0$ and integers
    $K \ge 1$,
    \begin{equation}\label{eq:tcm-phi-slab}
      \eta \sum_{a=1}^{K} \phi_R(a\eta) \le \frac{20}{R}.
    \end{equation}
  \item \emph{Generalized telescoping covering bound.} Suppose $R = 2 h_R$ for
    an integer $h_R \ge \max(1, s)$ with $s \in \R$. If
    $\tilde{d}_{-1} \ge 2^{-s}$,
    $\tilde{d}_0, \dots, \tilde{d}_{R-1} \in (0, 1]$, and
    $\widehat{D}_0, \dots, \widehat{D}_{R-1} > 0$ satisfy
    $\widehat{D}_u \ge \frac{1}{2}\tilde{d}_{u-1}$ for all
    $0 \le u \le R - 1$, then
    \begin{equation}\label{eq:tcm-phi-cover}
      \sum_{u=0}^{R-1} \phi_R\!\left(\frac{\tilde{d}_u}{\widehat{D}_u}\right)
      \ge 1.
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The intervals $[2^{-c}, 2^{-(c-1)})$ ($c \in \Z_{\ge 1}$), $[1, 4]$, and
$(4, \infty)$ partition $(0, \infty)$, and~\eqref{eq:tcm-phi-def} rises from
$0$ on $(4, \infty)$ to $\min(1, 4/R)$ on $[1, 4]$ and $\min(1, 2(2+c)/R)$ on
$[2^{-c}, 2^{-(c-1)})$ as $c$ increases, so $\phi_R$ is well-defined,
$[0, 1]$-valued, and nonincreasing.

\paragraph{Part~1.}
For every $x > 0$, only finitely many terms below are nonzero and
\begin{equation}\label{eq:tcm-phi-ind}
  \phi_R(x)
  \le \frac{2}{R}\left(2\,\ind_{x \le 4} + \sum_{c=0}^{\infty} \ind_{x \le 2^{-c}}\right).
\end{equation}
Indeed, both sides vanish for $x > 4$; for $1 \le x \le 4$, $\ind_{x \le 4} = 1$
gives right-hand side $\ge 4/R \ge \phi_R(x)$; and for
$2^{-c} \le x < 2^{-(c-1)}$ ($c \in \Z_{\ge 1}$), we have $x \le 4$ and
$x < 2^{-k}$ for all $k \in \{0, \dots, c - 1\}$, giving right-hand side
$\ge 2(2+c)/R \ge \phi_R(x)$.

Fix $\eta > 0$, $K \ge 1$, and $N \in \Z_{\ge 0}$ with $2^{-N} < \eta$, so
$\ind_{a\eta \le 2^{-c}} = 0$ for all $a \ge 1$ and $c \ge N$. Since at most
$\lfloor T/\eta \rfloor \le T/\eta$ positive integers $a$ satisfy
$a\eta \le T$ ($T > 0$), summing~\eqref{eq:tcm-phi-ind} over $a = 1, \dots, K$
and exchanging the finite sums gives
\[
  \eta \sum_{a=1}^{K} \phi_R(a\eta)
  \le \frac{2}{R}\left(2\eta\lfloor 4/\eta \rfloor
      + \sum_{c=0}^{N} \eta\lfloor 2^{-c}/\eta \rfloor\right)
  \le \frac{2}{R}\left(8 + \sum_{c=0}^{N} 2^{-c}\right)
  < \frac{20}{R}.
\]

\paragraph{Part~2.}
Set $\ell_u := \log_2 \tilde{d}_u$ ($-1 \le u \le R - 1$) and
$\Delta_u := \ell_u - \ell_{u-1}$ ($0 \le u \le R - 1$). Since
$\ell_{-1} \ge -s$ and $\ell_{R-1} \le 0$,
$\sum_{u=0}^{R-1} \Delta_u = \ell_{R-1} - \ell_{-1} \le s \le h_R$.
Put $x_u := \tilde{d}_u / \widehat{D}_u \in (0, 2^{\Delta_u + 1}]$ (as
$\widehat{D}_u \ge \frac{1}{2}\tilde{d}_{u-1}$), and split $\{0, \dots, R - 1\}$
into $Q := \{u : \Delta_u \le 1\}$ and $Q' := \{u : \Delta_u > 1\}$. For
$u \in Q$, we have $x_u \le 4$ and
\begin{equation}\label{eq:tcm-phi-lb}
  \phi_R(x_u) \ge \min\!\left(1,\ \frac{2}{R}(1 - \Delta_u)\right),
\end{equation}
because $1 \le x_u \le 4$ forces $1 \le 2^{\Delta_u + 1}$ (so
$1 - \Delta_u \le 2$), while $2^{-c} \le x_u < 2^{-(c-1)}$ ($c \in \Z_{\ge 1}$)
forces $2^{-c} \le 2^{\Delta_u + 1}$ (so $1 - \Delta_u \le 2 + c$); in either
case~\eqref{eq:tcm-phi-def} gives~\eqref{eq:tcm-phi-lb}. If
$\frac{2}{R}(1 - \Delta_u) \ge 1$ for some $u \in Q$, then $\phi_R(x_u) \ge 1$
and~\eqref{eq:tcm-phi-cover} holds as $\phi_R \ge 0$. Otherwise,
$\phi_R(x_u) \ge \frac{2}{R}(1 - \Delta_u)$ on $Q$ by~\eqref{eq:tcm-phi-lb}; using $\phi_R \ge 0$ and
$\Delta_u > 1$ on $Q'$ together with $|Q| + |Q'| = R = 2 h_R$,
\begin{align*}
  \sum_{u=0}^{R-1} \phi_R(x_u)
  &\ge \frac{2}{R} \sum_{u \in Q} (1 - \Delta_u)
   = \frac{2}{R}\left(|Q| + \sum_{u \in Q'} \Delta_u
       - \sum_{u=0}^{R-1} \Delta_u\right) \\
  &\ge \frac{2}{R}\bigl(|Q| + |Q'| - h_R\bigr)
   = \frac{2(R - h_R)}{R}
   = 1. \qedhere
\end{align*}
\end{proof}

Next, we establish how a \emph{pre-issue} clock gap measured against the
\emph{new} dyad~$g$ governs reuse in a single color~$c$ over a stage of $m \ge 1$
consecutive intervals $1, \dots, m$, with largest dyad $G \in \Z_{\ge 1}$. Each
site holds a permanent role in~$c$---either \emph{transmitting} (transmitter) or
\emph{receiving} (center)---and starts before interval~$1$ as a singleton
component representing itself. In each interval $j \in \{1, \dots, m\}$, each
transmitter~$x$ issues at most once in~$c$, directing an issue of dyad
$g \in \{1, \dots, G\}$ from itself (required to represent its component) to a
center~$y$; a center may accept multiple issues of arbitrary dyads in~$j$. Each
issue merges the components of $x$ and~$y$ and opens a pairwise vote: while
unresolved, the merged component is frozen with contenders $x, y$; once
resolved, only the winner remains sole representative. Thus any change of
representative from a center~$y$ to a transmitter~$x$ in interval~$j$ occurs
along $x$'s unique issue in~$j$. An issue $e = (x \to y)$ is an \emph{outgoing
issue} of a site~$v$ whenever $v$ lies in $x$'s component when $e$ is issued
(even if $x$ wins); a reverse takeover $y \to x$ when $v$ lies in $y$'s
component is \emph{not} counted as a fresh outgoing issue.

\begin{lemma}[Outgoing-issue path weights and reverse addresses]\label{lem:tight-path-weight}
In the single-color $m$-interval model above, let
$T_c(0) \le T_c(1) \le \dots \le T_c(m)$ be real numbers. Suppose that whenever a transmitter makes a non-first issue in color~$c$, of
dyad $g \in \{1, \dots, G\}$ in interval $j \in \{1, \dots, m\}$, its
immediately preceding issue in color~$c$ occurred in an interval $i < j$
satisfying
\begin{equation}\label{eq:tcm-clock-reuse}
  T_c(j) - T_c(i) \ge g.
\end{equation} Then, at the end of the stage and on every prefix:
\begin{enumerate}
  \item \emph{Outgoing-issue path-weight bound.} For every site~$v$, the dyads
    of all outgoing issues of~$v$ (in particular, those along the path from~$v$
    to its current representative) sum to at most
    \begin{equation}\label{eq:tcm-path-weight}
      G + T_c(m) - T_c(0).
    \end{equation}
  \item \emph{Reverse-address bit count.} Suppose further that for some
    $C \ge 0$, every center accepts at most $2^{C g}$ issues of dyad~$g$ in
    color~$c$ per interval. Given the history of~$c$ through the prefix and a
    component's current representative (or the two contenders of its current
    unresolved vote), every member~$v$ of that component has a prefix-free
    reverse address of at most
    \begin{equation}\label{eq:tcm-rev-addr}
      1 + 2m + (C + 2)\bigl(G + T_c(m) - T_c(0)\bigr)
      = O_C\!\bigl(m + G + T_c(m) - T_c(0)\bigr)
    \end{equation}
    bits; hence every component has at most
    $2^{1 + 2m + (C + 2)(G + T_c(m) - T_c(0))}$ members.
\end{enumerate}
\end{lemma}

\begin{proof}
We telescope consecutive outgoing issues against $T_c$, then encode a
prefix-free walk backward from the current representative or contenders.

\paragraph{Part~1.}
List the outgoing issues of a fixed site~$v$ up to the prefix chronologically
as $e_1, \dots, e_q$, with issuers $x_a$, centers $y_a$, intervals
$1 \le j_1 \le \dots \le j_q \le m$, and dyads $g_a$. If $q = 0$, the sum is
$0 \le G + T_c(m) - T_c(0)$. For $q \ge 1$ and $a \in \{1, \dots, q - 1\}$, the
vote on $e_a$ must settle before $e_{a+1}$:
\begin{itemize}
  \item If $x_a$ wins, it remains representative and, being a permanent
    transmitter, cannot receive; hence its own next issue is $e_{a+1}$, so
    $x_{a+1} = x_a$ had the earlier issue $e_a$ in interval $j_a$.
  \item If $y_a$ wins, being a permanent receiver, it can never issue; thus it
    must first lose a settled vote to some winning transmitter~$x'$ along $x'$'s
    issue in some interval $k \in \{j_a, \dots, j_{a+1}\}$. Then $x'$ cannot
    receive and stays representative until issuing $e_{a+1}$, so $x_{a+1} = x'$
    had an earlier issue in interval $k \ge j_a$.
\end{itemize}
Thus $x_{a+1}$'s immediately preceding issue before $e_{a+1}$ lies in an
interval $i_a$ with $j_a \le i_a < j_{a+1}$ (at most one issue per interval).
By~\eqref{eq:tcm-clock-reuse} and monotonicity of $T_c$,
$g_{a+1} \le T_c(j_{a+1}) - T_c(i_a) \le T_c(j_{a+1}) - T_c(j_a)$. Since $g_1 \le G$ and $T_c(0) \le T_c(j_1) \le T_c(j_q) \le T_c(m)$, summing
over $a = 1, \dots, q - 1$ yields
\[
  \sum_{a=1}^{q} g_a
  \le G + \sum_{a=1}^{q-1} \bigl(T_c(j_{a+1}) - T_c(j_a)\bigr)
  = G + T_c(j_q) - T_c(j_1)
  \le G + T_c(m) - T_c(0).
\]

\paragraph{Part~2.}
Fix a component at a prefix. If no issues have occurred, it is a singleton with
the empty address; otherwise the prefix lies in some interval
$j^* \in \{1, \dots, m\}$. For a member~$v$, if the component is frozen on an
unresolved vote between $x^*$ and~$y^*$, emit $1$ leading bit specifying which
side contained~$v$ just before that issue and set $r_{j^*}$ to that contender;
if settled, emit no leading bit and set $r_{j^*}$ to its unique representative.

Within any interval $j \in \{1, \dots, j^*\}$ (counting only settled votes up
to the prefix in $j^*$), permanent roles and the one-issue-per-interval limit
allow at most two representative changes for~$v$: first an optional issuer loss
$x_1 \to y_1$ (a transmitter $x_1$ issues and loses to a center $y_1$), then an
optional center takeover $y_1 \to x_2$ (a center $y_1$ loses to a winning
transmitter $x_2$); no third can
occur since $x_2$ has spent its unique issue in~$j$, and wins by the current
representative leave it unchanged. Record which subset occurred in a $2$-bit flag
$f_j \in \{0, 1, 2, 3\}$.

Scanning $j = j^*, j^* - 1, \dots, 1$ and maintaining $v$'s end-of-interval-$j$
representative $r$ (starting at $r = r_{j^*}$):
\begin{enumerate}
  \item Append the $2$-bit flag $f_j$.
  \item If $f_j$ records a center takeover $y_1 \to x_2$, then $r = x_2$, whose
    unique issue in interval~$j$ identifies $y_1$ from the history ($0$ extra
    bits); set $r \gets y_1$.
  \item If $f_j$ records an issuer loss $x_1 \to y_1$ on an outgoing issue~$e$
    of dyad~$g$, then $r = y_1$; append $1^{g-1}0$ ($g$ bits) and the
    $\lceil C g \rceil$-bit index of~$e$ among $y_1$'s at most $2^{C g}$
    accepted dyad-$g$ issues in interval~$j$ (under a canonical ordering) to
    recover $x_1$, and set $r \gets x_1$.
\end{enumerate} After $j = 1$, we
recover $r = v$. Each field is self-delimiting given the history, so the code
is prefix-free across the component. Since $j^* \le m$, each issuer loss uses
$g + \lceil C g \rceil \le (C + 2)g$ bits ($g \ge 1$), and issuer losses are a
subset of $v$'s outgoing issues, Part~1 yields~\eqref{eq:tcm-rev-addr}; Kraft's
inequality gives the component-size bound.
\end{proof}

A \emph{post-issue} lock (waiting for advance $g_1$ after emitting $g_1$) would
not give~\eqref{eq:tcm-path-weight}: if $x_1$ loses a small dyad~$g_1$ to~$y_1$
and $x_2$ takes over $y_1$ and emits $g_2 \gg g_1$, only $g_1$ is paid, whereas
the pre-issue rule~\eqref{eq:tcm-clock-reuse} makes $x_2$'s wait since its
takeover pay the full~$g_2$.

\subsection{Bottom-up dyadic band partition}\label{subsec:tcm-band-part}

Note that $\Pow(x) := 2^{\lceil \log_2 x \rceil}$ satisfies
$x \le \Pow(x) < 2x$ ($x > 0$) and $\Pow(2^a) = 2^a$ ($a \in \Z$). Set
$\log^* x := 0$ for $x \le 1$, $\log^* x := 1 + \log^*(\log_2 x)$ for $x > 1$,
and $\Lambda(x) := \max(1, \log^* x)$.

Clamping all $|E_0| = E + 1$ dyads at a uniform floor $1/|E_0|$ would penalize
$g = 1$ by $|E_0|$ in the per-slice probability cap. Instead, we partition $E_0$
bottom-up into doubly-exponentially growing bands $\mathcal{C}_k$, each with
its own floor $1/\gamma_k$ and compressed width $R_k$ satisfying
$R_k \gamma_k \le 2^{14} g$ ($g \in \mathcal{C}_k$) and
$\sum_k |\mathcal{C}_k|/\gamma_k < 1/2$.

\begin{lemma}[Bottom-up dyadic band partition]\label{lem:tight-band-part}
Let $G = 2^E$ for an integer $E \ge 8$, and put $E_0 := \{1, 2, 4, \dots, G\}$.
Define integer exponent sequences bottom-up by $e_0 := 0$,
$u_0 := \min(E, 64)$, and recursively while $u_{k-1} < E$,
\[
  e_k := u_{k-1} + 1, \qquad
  u_k := \min\!\left(E,\ 2^{\lfloor e_k / 4 \rfloor}\right),
\]
stopping at the first index $t \ge 0$ with $u_t = E$. For each
$k \in \{0, \dots, t\}$, set
$\mathcal{C}_k := \{2^{e_k}, 2^{e_k + 1}, \dots, 2^{u_k}\}$,
$b_k := |\mathcal{C}_k| = u_k - e_k + 1$, and
\begin{equation}\label{eq:tcm-band-params}
  \gamma_k := \Pow\!\bigl(2^{k+2} b_k\bigr), \quad
  s_k := \log_2 \gamma_k, \quad
  R_k := \Pow(2 s_k), \quad
  \gamma_{\max} := \max_{0 \le k \le t} \gamma_k, \quad
  R := \max_{0 \le k \le t} R_k.
\end{equation}
Then:
\begin{enumerate}
  \item The recursion stops at a finite index $t \ge 0$, and
    $\mathcal{C}_0, \dots, \mathcal{C}_t$ partition $E_0$ into nonempty
    contiguous sets of powers of two. For every $k \in \{0, \dots, t\}$,
    $s_k \in \Z_{\ge 2}$, $R_k \ge 4$ is an even power of two with
    $R_k \ge 2 s_k$, $\gamma_k \mid \gamma_{\max}$, and $R_k \mid R$.
  \item For $k = 0$, $R_0 \gamma_0 \le 2^{14}$. For every
    $k \in \{1, \dots, t\}$, $e_k \ge 8k + 57$, $2^{k+2} \le e_k \le E$,
    $b_k \le 2^{\lfloor e_k / 4 \rfloor}$, and $R_k \gamma_k < 2^{e_k}$.
    Consequently, for every $k \in \{0, \dots, t\}$ and every
    $g \in \mathcal{C}_k$,
    \begin{equation}\label{eq:tcm-band-ratio}
      R_k \gamma_k \le 2^{14} g.
    \end{equation}
  \item $\sum_{k=0}^{t} b_k / \gamma_k \le \sum_{k=0}^{t} 2^{-(k+2)} < 1/2$.
  \item $\gamma_{\max} \le \min(4 E^2, 2^{E+1})$ and
    $R \le 8 + 8\lceil \log_2 E \rceil$.
  \item $t \le 2\Lambda(G) + 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
First observe that every integer $e \ge 65$ satisfies
$2^{\lfloor e/4 \rfloor} > 2e$ and $2^{\lfloor e/2 \rfloor} > 4e$: writing
$q := \lfloor e/4 \rfloor \ge 16$, we have $2e \le 8q + 6 < 2^q$ by induction
($134 < 2^{16}$, and $2^{q+1} > 16q + 12 > 8(q+1) + 6$), and
$\lfloor e/2 \rfloor \ge 2q \ge q + 1$ gives
$2^{\lfloor e/2 \rfloor} \ge 2^{q+1} > 4e$.

\paragraph{Part~1 and exponent bounds.}
For $k = 0$, $E \ge 8$ gives $0 = e_0 < u_0 = \min(E, 64) \le E$. If $u_0 < E$,
then $e_1 = 65$; by induction, whenever $u_{k-1} < E$ ($k \ge 1$), we have
$e_k \ge 65$, $e_k \le E$, and $2^{\lfloor e_k/4 \rfloor} > 2e_k > e_k$, so
$u_{k-1} < e_k \le u_k \le E$. Thus each $\mathcal{C}_k$ is nonempty, $e_k$ and
$u_k$ strictly increase, and the recursion ends at a finite $t \ge 0$ with
$u_t = E$. For $1 \le k \le t - 1$, $u_k < E$ gives
$e_{k+1} = 2^{\lfloor e_k/4 \rfloor} + 1 > 2e_k + 1$, so induction on
$k \in \{1, \dots, t\}$ yields $e_k \ge 8k + 57$ (base $65$; step
$e_{k+1} > 2e_k + 1 > e_k + 8$) and $2^{k+2} \le e_k \le E$ (base $8 \le 65$;
step $2^{k+3} \le 2e_k < e_{k+1}$). Also
$b_k = u_k - e_k + 1 \le u_k \le 2^{\lfloor e_k/4 \rfloor}$ for $k \ge 1$. For
all $k \in \{0, \dots, t\}$, $2^{k+2} b_k \ge 4$ implies that $\gamma_k \ge 4$
and $R_k = \Pow(2 s_k) \ge 4$ are powers of two with $s_k \in \Z_{\ge 2}$,
$R_k \ge 2 s_k$, $\gamma_k \mid \gamma_{\max}$, and $R_k \mid R$.

\paragraph{Part~2.}
For $k = 0$, $b_0 \le 65$ gives $4 b_0 \le 260 \le 2^9$, so $\gamma_0 \le 2^9$,
$s_0 \le 9$, $R_0 \le \Pow(18) = 2^5$, and $R_0 \gamma_0 \le 2^{14}$. For
$k \ge 1$, $e_k \ge 8k + 57 > 8(k+2)$ gives $k + 2 \le \lfloor e_k/8 \rfloor$,
and $1 + \lfloor e_k/8 \rfloor + \lfloor e_k/4 \rfloor \le 1 + \frac{3}{8} e_k < \frac{1}{2} e_k$
(as $e_k \ge 65$) gives
$1 + \lfloor e_k/8 \rfloor + \lfloor e_k/4 \rfloor \le \lfloor e_k/2 \rfloor$
by integrality. Hence
\[
  \gamma_k
  < 2 \cdot 2^{k+2} b_k
  \le 2^{1 + \lfloor e_k/8 \rfloor + \lfloor e_k/4 \rfloor}
  \le 2^{\lfloor e_k/2 \rfloor},
\]
so $s_k \le \lfloor e_k/2 \rfloor \le e_k$ and
$R_k < 4 s_k \le 4 e_k < 2^{\lfloor e_k/2 \rfloor}$. Thus
$R_k \gamma_k < 2^{2\lfloor e_k/2 \rfloor} \le 2^{e_k}$. Since $g \ge 2^{e_k}$
for all $g \in \mathcal{C}_k$, \eqref{eq:tcm-band-ratio} follows.

\paragraph{Part~3.}
By~\eqref{eq:tcm-band-params},
$\sum_{k=0}^{t} b_k / \gamma_k \le \sum_{k=0}^{t} 2^{-(k+2)} = \frac{1}{2}(1 - 2^{-(t+1)}) < 1/2$.

\paragraph{Part~4.}
Every $k$ has $1 \le b_k \le E + 1$. Since $E \ge 8$,
$\gamma_0 < 8(E + 1) < 4 E^2$ and $4 b_0 \le 4(E + 1) \le 2^{E+1}$ (by
induction: $36 \le 2^9$ and $4(E+2) < 8(E+1)$), so $\gamma_0 \le 2^{E+1}$. For
$k \ge 1$, $2^{k+2} \le e_k \le E$ gives
$\gamma_k < 2 E(E + 1) \le 4 E^2$, while Part~2 gives
$\gamma_k < 2^{\lfloor e_k/2 \rfloor} \le 2^{E+1}$. Thus
$\gamma_{\max} \le \min(4 E^2, 2^{E+1})$. Since
$4 E^2 \le 2^{2 + 2\lceil \log_2 E \rceil}$, we have
$s_k \le 2 + 2\lceil \log_2 E \rceil$ and
$R_k < 4 s_k \le 8 + 8\lceil \log_2 E \rceil$.

\paragraph{Part~5.}
The case $t = 0$ is immediate. Suppose $t \ge 1$. For any $k \ge 1$ with
$k + 2 \le t$, put $q := \lfloor e_k/4 \rfloor \ge 16$, so $e_k \le 4q + 3$ and
$e_{k+1} = 2^q + 1$. Then
$\lfloor e_{k+1}/4 \rfloor = 2^{q-2} \ge 4q + 3 \ge e_k$ (by induction:
$2^{14} > 67$ and $2^{q-1} \ge 8q + 6 > 4(q+1) + 3$), whence
$e_{k+2} = 2^{\lfloor e_{k+1}/4 \rfloor} + 1 > 2^{e_k}$. Define
$\mathrm{tow}(0) := 1$ and $\mathrm{tow}(r + 1) := 2^{\mathrm{tow}(r)}$;
induction on~$r$ shows $x > \mathrm{tow}(r) \Rightarrow \log^* x \ge r + 1$.
Put $\ell := \lfloor (t - 1)/2 \rfloor \ge 0$, so $1 + 2\ell \le t \le 2\ell + 2$.
Since $e_1 = 65 > 16 = \mathrm{tow}(3)$, induction gives
$e_{1 + 2j} > \mathrm{tow}(j + 3)$ for $0 \le j \le \ell$. Thus
$E \ge e_{1 + 2\ell} > \mathrm{tow}(\ell + 3)$ and
$G = 2^E > \mathrm{tow}(\ell + 4)$, so $\log^* G \ge \ell + 5$ and
$t \le 2\ell + 2 < 2\Lambda(G) + 2$.
\end{proof}

\subsection{Tiled multi-band fractional schedule}\label{subsec:tcm-tiled-sched}

We now combine Lemmas~\ref{lem:tight-phi-pot} and~\ref{lem:tight-band-part}
into an online fractional scheduler for all dyads $g \in E_0 = \{1, 2, 4, \dots, G\}$
on one shared palette, writing $t_{\max}$ for the largest band index of
Lemma~\ref{lem:tight-band-part} so $t$ indexes fine slots.

For $G = 2^E$ ($E \ge 8$) with band parameters
$(\mathcal{C}_k, b_k, \gamma_k, s_k, R_k)_{k=0}^{t_{\max}}$, $\gamma_{\max}$,
and $R$ from Lemma~\ref{lem:tight-band-part}, set
\begin{equation}\label{eq:tcm-tier-speeds}
  V := 2G = 2^{E+1}, \qquad
  k_i := V^i, \qquad
  w_i := \frac{1}{k_i} \quad (0 \le i \le R - 1), \qquad
  K_* := V^{R-1}.
\end{equation}
Given an integer horizon $M \ge 1$, divide $[0, M)$ into $K_* M$ fine slots
$t \in \{0, \dots, K_* M - 1\}$ representing $[t/K_*, (t+1)/K_*)$. For tier
$i \in \{0, \dots, R - 1\}$, the aligned active periods are
$I_{i, r} := [r w_i, (r + 1)w_i)$ ($0 \le r < k_i M$), each spanning
$w_i K_* = K_* / k_i = V^{R - 1 - i} \in \Z_{\ge 1}$ fine slots; we write
$t \in I_{i, r}$ (and $e \in I_{i, r}$ for $e = (t, g)$) for
$\lfloor t / (w_i K_*) \rfloor = r$. For $i \ge 1$, the aligned parent blocks
are $B_{i, q} := I_{i-1, q} = [q w_{i-1}, (q + 1)w_{i-1})$
($0 \le q < k_{i-1} M$), each of length $w_{i-1} = V w_i = 2G / k_i$ and
partitioned into $V = 2G$ periods $I_{i, qV}, \dots, I_{i, (q+1)V - 1}$.

A single issuer receives an online stream of distinct requests $e = (t, g)$
($t \in \{0, \dots, K_* M - 1\}$, $g \in E_0$) in nondecreasing order of~$t$
(arbitrary tie-breaking within a fine slot; repeated dyads in the same slot are
allowed).

\begin{theorem}[Tiled multi-band shared-tier fractional thin-tier schedule]\label{thm:tight-tiled-sched}
Let $G = 2^E$ ($E \in \Z_{\ge 8}$), with band parameters
$(\mathcal{C}_k, b_k, \gamma_k, s_k, R_k)_{k=0}^{t_{\max}}$, $\gamma_{\max}$,
$R$ from Lemma~\ref{lem:tight-band-part} and $V, k_i, w_i, K_*$
from~\eqref{eq:tcm-tier-speeds}. Let $M \ge 1$ be an integer, $p \ge 1$ be real
such that each fine slot $t \in \{0, \dots, K_* M - 1\}$ receives requests of
weights in $E_0$ summing to at most $p / K_*$, and $C_P \ge 2$ be real.

There is a fixed partition of a palette of size
\begin{equation}\label{eq:tcm-palette}
  P := \sum_{i=0}^{R-1} 6\,\gamma_{\max} k_i P_{\mathrm{unit}, i}
  \le 120\,C_P p + 12\,\gamma_{\max} K_*,
  \qquad
  P_{\mathrm{unit}, i} := \left\lceil \frac{20\,C_P p}{R\,\gamma_{\max} k_i} \right\rceil,
\end{equation}
into strictly fewer than $12\,\gamma_{\max} K_*$ pairwise-disjoint fixed
\emph{unit slices} $S$, each with a prescribed nondecreasing integer clock
$T_S : \{0, \dots, K_* M - 1\} \to \Z_{\ge 0}$, such that
Algorithm~\ref{alg:tight-tiled-sched} deterministically and online assigns each
arrival $e = (t, g)$ a probability distribution $\{p_S(e)\}_S$ supported on
unit slices active at~$t$, using \emph{only} the issuer's own arrival sequence
through~$e$ (independent of colors, downstream filters, and other sites),
satisfying:
\begin{enumerate}
  \item \emph{Active periods and clocks.} Tier~$0$ has one copy ($c = 0$),
    active on $[0, M)$, split into $6\,\gamma_{\max}$ unit slices
    $S_{0, 0, \ell}$ ($0 \le \ell < 6\,\gamma_{\max}$) of size
    $P_{\mathrm{unit}, 0}$ with $T_{0, 0, \ell}(t) := \lfloor t / K_* \rfloor$.
    Each tier $i \in \{1, \dots, R - 1\}$ has $k_i$ rotating copies
    $c \in \{0, \dots, k_i - 1\}$, each split into $6\,\gamma_{\max}$ unit
    slices $S_{i, c, \ell}$ ($0 \le \ell < 6\,\gamma_{\max}$) of size
    $P_{\mathrm{unit}, i}$; on $B_{i, q}$, only copy $c = q \bmod k_i$ is
    active. For $i \ge 1$ and $t \in I_{i, r} \subseteq B_{i, q}$: if
    $q = a k_i + c$ ($a \in \Z_{\ge 0}$), put
    $u := r - qV \in \{0, \dots, 2G - 1\}$ and
    \begin{equation}\label{eq:tcm-clock-def}
      T_{i, c, \ell}(t) := 4Ga + 2G + u;
    \end{equation}
    otherwise set $T_{i, c, \ell}(t) := 0$ if $q < c$, and
    $T_{i, c, \ell}(t) := 4G\lfloor (q - c)/k_i \rfloor + 4G - 1$ if $q > c$.
    On every unit slice~$S$, $T_S$ is constant on each active period, increases
    by~$1$ across consecutive active periods of the same parent block (or of
    $[0, M)$ for $i = 0$), jumps by $2G + 1 > G$ across consecutive active
    parent blocks of the same copy, has at most $M + 2G$ active periods, and
    satisfies $T_S(K_* M - 1) - T_S(0) < 2M + 4G$.
  \item \emph{Single-dyad locking.} Each tier-$0$ unit slice~$S$ carries
    $p_S(e) > 0$ for at most one dyad $g \in E_0$ over $[0, M)$; for
    $i \in \{1, \dots, R - 1\}$, within each active parent block $B_{i, q}$,
    each unit slice~$S$ of the active copy carries $p_S(e) > 0$ for at most one
    dyad $g \in E_0$ from this issuer (locking is independent across issuers
    and resets across active parent blocks).
  \item \emph{Per-slice probability cap.} For every request $e = (t, g)$ with
    $g \in \mathcal{C}_k$ and every unit slice~$S$,
    \begin{equation}\label{eq:tcm-prob-cap}
      p_S(e) \le \frac{R_k \gamma_k}{R\,\gamma_{\max}}
             \le \frac{2^{14} g}{R\,\gamma_{\max}}.
    \end{equation}
  \item \emph{Block and incompatible-window TX mass.} For every tier-$i$ unit
    slice~$S$, aligned active period $I_{i, r}$, and dyad $g \in E_0$,
    \begin{equation}\label{eq:tcm-block-mass}
      \sum_{e' = (t', g) \in I_{i, r}} p_S(e')
      \le \frac{20\,p}{R\,\gamma_{\max} k_i g}.
    \end{equation}
    Hence, for every request $e = (t, g)$ and tier-$i$ unit slice~$S$ with
    $p_S(e) > 0$, summing over all arrivals $e' = (t', g')$ in the stream (or
    any subset thereof) with $0 \le T_S(t) - T_S(t') < g$ gives
    \begin{equation}\label{eq:tcm-win-mass}
      \sum_{e' = (t', g') :\, 0 \le T_S(t) - T_S(t') < g} p_S(e')
      \le \frac{20\,p}{R\,\gamma_{\max} k_i}
      \le \frac{P_{\mathrm{unit}, i}}{C_P}.
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{algbox}{alg:tight-tiled-sched}{Tiled multi-band shared-tier fractional thin-tier scheduler}
\AlgInput{Parameters $G = 2^E$ ($E \ge 8$), band partition $(\mathcal{C}_k, b_k, \gamma_k, s_k, R_k)_{k=0}^{t_{\max}}$, $\gamma_{\max}$, $R$ from Lemma~\ref{lem:tight-band-part}; $V, k_i, w_i, K_*$ from~\eqref{eq:tcm-tier-speeds}; horizon $M \ge 1$; budget $p \ge 1$; fixed unit slices $S_{i, c, \ell}$ ($0 \le i < R$, $0 \le c < k_i$, $0 \le \ell < 6\,\gamma_{\max}$); online stream of requests $e = (t, g)$ ($0 \le t < K_* M$, $g \in E_0$) in nondecreasing order of~$t$, total weight $\le p/K_*$ per fine slot.}
\AlgState{Cumulative dyad weights $W_i(g, r) \in \R_{\ge 0}$ ($0 \le i < R$, $g \in E_0$, $0 \le r < k_i M$); next-free-slice counters $\mathrm{next}_{0, 0}$ and $\mathrm{next}_{i, q}$ ($1 \le i < R$, $0 \le q < k_{i-1} M$); reservation map $\mathrm{Res}(i, q, g, j)$ (for $g \in \mathcal{C}_k$ and $0 \le j \le s_k$).}
\AlgOutput{Upon each arrival $e = (t, g)$, a probability distribution $\{p_S(e)\}_S$ supported on unit slices active at~$t$.}
\AlgRuleSep
\AlgLine{\label{line:tcm-init}\kw{initialize} all $W_i(g, r) \gets 0$, all $\mathrm{next}_{i, q} \gets 0$, and all $\mathrm{Res}(i, q, g, j) \gets \bot$}
\AlgLine{\label{line:tcm-tiles}\kw{for} $k = 0, \dots, t_{\max}$ \kw{do} $\nu_k \gets R / R_k$; set $\mathcal{T}_{k, a} := \{a R_k, a R_k + 1, \dots, (a+1)R_k - 1\}$ for $0 \le a < \nu_k$}
\AlgRuleSep
\AlgLine{\label{line:tcm-arr}\kw{on arrival of} $e = (t, g)$ \kw{do} \AlgComment{break same-slot ties in arrival order}}
\begin{algblock}
  \AlgLine{\label{line:tcm-band}let $k \in \{0, \dots, t_{\max}\}$ be the unique index with $g \in \mathcal{C}_k$; set $p_S(e) \gets 0$ for all slices $S$}
  \AlgLine{\label{line:tcm-s1-loop}\kw{for} $i = 0, \dots, R - 1$ \kw{do} \AlgComment{Step~1: density snapshots}}
  \begin{algblock}
    \AlgLine{\label{line:tcm-idx}$r_i \gets \lfloor t / (w_i K_*) \rfloor$; \kw{if} $i = 0$ \kw{then} $q_0 \gets 0$ \kw{else} $q_i \gets \lfloor r_i / V \rfloor$}
    \AlgLine{\label{line:tcm-wt}$W_i(g, r_i) \gets W_i(g, r_i) + g$; $d_i \gets W_i(g, r_i) / (p w_i)$; $\tilde{d}_i \gets \max(1/\gamma_k, d_i)$}
  \end{algblock}
  \AlgLine{\label{line:tcm-snap-loop}\kw{for} $a = 0, \dots, \nu_k - 1$ \kw{and} $u = 0, \dots, R_k - 1$ \kw{do} \AlgComment{write $i := a R_k + u$}}
  \begin{algblock}
    \AlgLine{\label{line:tcm-snap-0}\kw{if} $u = 0$ \kw{then} $D_{i, k} \gets 1/\gamma_k$; $j_{i, k} \gets 0$; $\widehat{D}_{i, k} \gets 1/\gamma_k$}
    \AlgLine{\kw{else} \AlgComment{$u \ge 1$, so $i \ge 1$}}
    \begin{algblock}
      \AlgLine{\label{line:tcm-snap-pos}$W_{i-1}^{\mathrm{pre}}(g) \gets \sum_{r' = q_i V}^{r_i - 1} W_i(g, r')$; $D_{i, k} \gets \max\bigl(1/\gamma_k,\ W_{i-1}^{\mathrm{pre}}(g)/(p w_{i-1})\bigr)$ \AlgComment{empty sum $= 0$}}
      \AlgLine{\label{line:tcm-j}let $j_{i, k} \in \{0, \dots, s_k\}$ be least with $2^{j_{i, k}}/\gamma_k \ge D_{i, k}$; $\widehat{D}_{i, k} \gets 2^{j_{i, k}}/\gamma_k$}
    \end{algblock}
  \end{algblock}
  \AlgLine{\label{line:tcm-s2-loop}\kw{for} $a = 0, \dots, \nu_k - 1$ \kw{do} \AlgComment{Step~2: tiled tier shares}}
  \begin{algblock}
    \AlgLine{\label{line:tcm-fi}\kw{for each} $i \in \mathcal{T}_{k, a}$ \kw{do} $f_i \gets \phi_{R_k}(\tilde{d}_i / \widehat{D}_{i, k})$}
    \AlgLine{\label{line:tcm-pi}$S_{\mathrm{tot}}^{(k, a)} \gets \sum_{i \in \mathcal{T}_{k, a}} f_i$; \kw{for each} $i \in \mathcal{T}_{k, a}$ \kw{do} $p_i(e) \gets (R_k / R) \cdot \bigl(f_i / S_{\mathrm{tot}}^{(k, a)}\bigr)$}
  \end{algblock}
  \AlgLine{\label{line:tcm-s3-loop}\kw{for each} $i \in \{0, \dots, R - 1\}$ \kw{with} $p_i(e) > 0$ \kw{do} \AlgComment{Step~3: reservation and split}}
  \begin{algblock}
    \AlgLine{\label{line:tcm-copy}$q \gets q_i$; \kw{if} $i = 0$ \kw{then} $c \gets 0$ \kw{else} $c \gets q \bmod k_i$; $j \gets j_{i, k}$; $N_{k, j} \gets 2^j (\gamma_{\max} / \gamma_k)$}
    \AlgLine{\kw{if} $\mathrm{Res}(i, q, g, j) = \bot$ \kw{then}}
    \begin{algblock}
      \AlgLine{\label{line:tcm-res}$\mathrm{Res}(i, q, g, j) \gets \{S_{i, c, \mathrm{next}_{i, q} + h} : 0 \le h < N_{k, j}\}$; $\mathrm{next}_{i, q} \gets \mathrm{next}_{i, q} + N_{k, j}$}
    \end{algblock}
    \AlgLine{\label{line:tcm-split}\kw{for each} $S \in \mathrm{Res}(i, q, g, j)$ \kw{do} $p_S(e) \gets p_i(e) / N_{k, j}$}
  \end{algblock}
  \AlgLine{\label{line:tcm-ret}\kw{output} $\{p_S(e)\}_S$}
\end{algblock}
\end{algbox}

\begin{proof}[Proof of Theorem~\ref{thm:tight-tiled-sched}]
We verify Part~1 first, then well-definedness of
Algorithm~\ref{alg:tight-tiled-sched}, the slice budget and Part~2, and finally
Parts~3 and~4.

\paragraph{Step~1: Palette size, slice count, and clocks (Part~1).}
Since $V = 2^{E+1} \ge 512 > 2$,
\[
  \sum_{i=0}^{R-1} k_i
  = \sum_{i=0}^{R-1} V^i
  = \frac{V^R - 1}{V - 1}
  < \frac{V^R}{V/2}
  = 2 K_*.
\]
Thus there
are $6\,\gamma_{\max} \sum_{i=0}^{R-1} k_i < 12\,\gamma_{\max} K_*$ unit slices,
and applying $\lceil x \rceil \le x + 1$ in~\eqref{eq:tcm-palette} gives
\[
  P \le \sum_{i=0}^{R-1} 6\,\gamma_{\max} k_i
        \left(\frac{20\,C_P p}{R\,\gamma_{\max} k_i} + 1\right)
    = 120\,C_P p + 6\,\gamma_{\max} \sum_{i=0}^{R-1} V^i
    < 120\,C_P p + 12\,\gamma_{\max} K_*.
\]
The slice partition and clocks $T_S$ are fixed in advance, and
Algorithm~\ref{alg:tight-tiled-sched} reads only the issuer's own arrivals
through~$e$.

For tier~$0$, $T_{0, 0, \ell}(t) = \lfloor t / K_* \rfloor \in \{0, \dots, M - 1\}$
is nondecreasing, constant on each of the $M < M + 2G$ periods $I_{0, r}$,
increases by~$1$ per period, and has total advance $M - 1 < 2M + 4G$.

For tier $i \ge 1$, fix copy $c \in \{0, \dots, k_i - 1\}$ and
$S = S_{i, c, \ell}$. On an active parent block $B_{i, q}$ with $q = a k_i + c$
($a \in \Z_{\ge 0}$), \eqref{eq:tcm-clock-def} assigns the $2G$ periods
$I_{i, qV + u}$ ($0 \le u \le 2G - 1$) the consecutive integers
$4Ga + 2G, \dots, 4Ga + 4G - 1$. For $q < c$, $T_S = 0 < 2G$; for
$a k_i + c < q' < (a + 1)k_i + c$, $\lfloor (q' - c)/k_i \rfloor = a$ holds
$T_S$ constant at $4Ga + 4G - 1$. Hence $T_S$ is nondecreasing and jumps by
$(4G(a + 1) + 2G) - (4Ga + 4G - 1) = 2G + 1 > G$ across consecutive active
parent blocks. If $c \ge k_{i-1} M$, then $S$ has $0$ active periods and
$T_S \equiv 0$. Otherwise, every active $B_{i, a k_i + c}$ in $[0, M)$ has
$a k_i < k_{i-1} M$, so $0 \le a \le \lfloor M / (2G) \rfloor$ (as
$k_i / k_{i-1} = 2G$). Thus $S$ has at most
$(\lfloor M / (2G) \rfloor + 1) \cdot 2G \le M + 2G$ active periods, and since
$T_S(0) \ge 0$,
\[
  T_S(K_* M - 1) - T_S(0)
  \le 4G\left\lfloor \frac{M}{2G} \right\rfloor + 4G - 1
  \le 2M + 4G - 1
  < 2M + 4G.
\]

\paragraph{Step~2: Well-definedness of Algorithm~\ref{alg:tight-tiled-sched}.}
By Lemma~\ref{lem:tight-band-part}(1), $\nu_k = R / R_k \in \Z_{\ge 1}$ in
Line~\ref{line:tcm-tiles} (so
$\mathcal{T}_{k, 0}, \dots, \mathcal{T}_{k, \nu_k - 1}$ partition
$\{0, \dots, R - 1\}$) and
$N_{k, j} = 2^j (\gamma_{\max}/\gamma_k) \in \Z_{\ge 1}$ in
Line~\ref{line:tcm-copy}.

On arrival $e = (t, g)$ with $g \in \mathcal{C}_k$, after Line~\ref{line:tcm-wt},
$W_i(g, r_i)$ is the cumulative weight of dyad-$g$ arrivals in $I_{i, r_i}$
through~$e$. Since $g \ge 1$ and $I_{i, r_i}$ has $w_i K_*$ fine slots each of
weight at most $p / K_*$ (equally if a last block were truncated),
$0 < W_i(g, r_i) \le p w_i$, so $d_i \in (0, 1]$ and
$\tilde{d}_i \in [1/\gamma_k, 1]$. For $i \ge 1$, $w_{i-1} K_* = V w_i K_*$
gives $q_i = \lfloor r_i / V \rfloor = r_{i-1}$, so
$I_{i, r_i} \subseteq B_{i, q_i} = I_{i-1, q_i}$. Because $t$ is nondecreasing,
$W_{i-1}^{\mathrm{pre}}(g)$ in Line~\ref{line:tcm-snap-pos} is the exact total
weight of dyad-$g$ arrivals in $B_{i, q_i}$ strictly before $I_{i, r_i}$, so
$0 \le W_{i-1}^{\mathrm{pre}}(g) \le p w_{i-1}$ and
$D_{i, k} \in [1/\gamma_k, 1]$. As $2^{s_k}/\gamma_k = 1 \ge D_{i, k}$, the
index $j_{i, k} \in \{0, \dots, s_k\}$ in Line~\ref{line:tcm-j} exists with
$\widehat{D}_{i, k} \in [D_{i, k}, 2 D_{i, k})$. For fixed $i$ and
$g \in \mathcal{C}_k$, $(D_{i, k}, j_{i, k}, \widehat{D}_{i, k})$ in
Lines~\ref{line:tcm-snap-0}--\ref{line:tcm-j} is constant
on $I_{i, r_i}$ and nondecreasing in $r_i$ across $B_{i, q_i}$.

Fix any tile $a \in \{0, \dots, \nu_k - 1\}$ and set
$\tilde{d}'_{-1} := 1/\gamma_k = 2^{-s_k}$,
$\tilde{d}'_u := \tilde{d}_{a R_k + u} \in (0, 1]$, and
$\widehat{D}'_u := \widehat{D}_{a R_k + u, k} > 0$ ($0 \le u \le R_k - 1$).
For $u = 0$, $\widehat{D}'_0 = 1/\gamma_k \ge \frac{1}{2}\tilde{d}'_{-1}$. For
$u \ge 1$, putting $i := a R_k + u \ge 1$, splitting dyad-$g$ arrivals in
$B_{i, q_i} = I_{i-1, r_{i-1}}$ through~$e$ into those before and inside
$I_{i, r_i}$ gives $W_{i-1}(g, r_{i-1}) \le W_{i-1}^{\mathrm{pre}}(g) + p w_i$.
Using $w_i / w_{i-1} = 1/V$ and $V = 2^{E+1} \ge \gamma_{\max} \ge \gamma_k$
(Lemma~\ref{lem:tight-band-part}(4)),
\[
  d_{i-1}
  = \frac{W_{i-1}(g, r_{i-1})}{p w_{i-1}}
  \le \frac{W_{i-1}^{\mathrm{pre}}(g)}{p w_{i-1}} + \frac{1}{V}
  \le D_{i, k} + \frac{1}{\gamma_k}
  \le 2 D_{i, k}.
\]
Since also $1/\gamma_k < 2 D_{i, k}$, we get
$\tilde{d}'_{u-1} = \tilde{d}_{i-1} \le 2 D_{i, k} \le 2\widehat{D}'_u$. As
$R_k$ is even with $R_k / 2 \ge s_k \ge 2$ (Lemma~\ref{lem:tight-band-part}(1)),
Lemma~\ref{lem:tight-phi-pot}(2) gives $S_{\mathrm{tot}}^{(k, a)} \ge 1$. Hence Line~\ref{line:tcm-pi} is well-defined with $p_i(e) \ge 0$ and
\[
  \sum_{i=0}^{R-1} p_i(e)
  = \sum_{a=0}^{\nu_k - 1} \frac{R_k}{R} \cdot
    \frac{\sum_{i \in \mathcal{T}_{k, a}} f_i}{S_{\mathrm{tot}}^{(k, a)}}
  = \nu_k \cdot \frac{R_k}{R}
  = 1.
\]

\paragraph{Step~3: Unit-slice budget and single-dyad locking (Part~2).}
Fix $(i, q)$ ($q = 0$ if $i = 0$; $0 \le q < k_{i-1} M$ if $i \ge 1$) and its
active copy~$c$. For $g \in E_0$, set $d_{i-1}^{\mathrm{fin}}(g) := 0$ if
$i = 0$, and otherwise let $d_{i-1}^{\mathrm{fin}}(g)$ be the stream-wide total
weight of dyad-$g$ arrivals in $B_{i, q}$ divided by $p w_{i-1}$, so
$\sum_{g \in E_0} d_{i-1}^{\mathrm{fin}}(g) \le 1$.

For $k \in \{0, \dots, t_{\max}\}$ and $g \in \mathcal{C}_k$, let
$J_{i, q}(g) \subseteq \{0, \dots, s_k\}$ be the levels~$j$ assigned in
Line~\ref{line:tcm-res}. If $J_{i, q}(g) = \varnothing$, $g$ reserves $0$
slices. Otherwise, setting $j_{\max} := \max J_{i, q}(g)$, $g$ reserves at most
$\sum_{j=0}^{j_{\max}} N_{k, j} = (2^{j_{\max} + 1} - 1)(\gamma_{\max}/\gamma_k)$
slices. For $j_{\max} = 0$ this is $\gamma_{\max}/\gamma_k$. For
$j_{\max} \ge 1$, some dyad-$g$ arrival in $(i, q)$ had $j_{i, k} = j_{\max}$
(forcing $i \bmod R_k \ge 1$, hence $i \ge 1$); by minimality of $j_{i, k}$,
\[
  \frac{1}{\gamma_k} \le \frac{2^{j_{\max} - 1}}{\gamma_k}
  < D_{i, k}
  = \frac{W_{i-1}^{\mathrm{pre}}(g)}{p w_{i-1}}
  \le d_{i-1}^{\mathrm{fin}}(g),
\]
so $(2^{j_{\max} + 1} - 1)(\gamma_{\max}/\gamma_k) < 4\,\gamma_{\max} d_{i-1}^{\mathrm{fin}}(g)$.
In all cases $g$ reserves at most
$\gamma_{\max}/\gamma_k + 4\,\gamma_{\max} d_{i-1}^{\mathrm{fin}}(g)$ slices.
Summing over $k$ and $g \in \mathcal{C}_k$ via Lemma~\ref{lem:tight-band-part}(3),
\begin{equation}\label{eq:tcm-slice-budget}
  \mathrm{next}_{i, q}
  \le \gamma_{\max} \sum_{k=0}^{t_{\max}} \frac{b_k}{\gamma_k}
      + 4\,\gamma_{\max} \sum_{g \in E_0} d_{i-1}^{\mathrm{fin}}(g)
  < \frac{1}{2}\gamma_{\max} + 4\,\gamma_{\max}
  = \frac{9}{2}\gamma_{\max}
  < 6\,\gamma_{\max}.
\end{equation}
Thus copy~$c$'s $6\,\gamma_{\max}$ slices never run out. Since distinct pairs
$(g, j)$ in $(i, q)$ receive disjoint slice sets and slices are disjoint across
tiers, belonging to the unique copy~$c$ active at~$t$, Line~\ref{line:tcm-split}
gives a valid distribution $\sum_S p_S(e) = 1$ supported on active slices, and
Part~2 follows because issuers run independently and each $q$ ($i \ge 1$) has
its own $\mathrm{next}_{i, q}$ and $\mathrm{Res}(i, q, \cdot, \cdot)$.

\paragraph{Step~4: Probability cap and TX mass bounds (Parts~3 and~4).}
For Part~3, let $e = (t, g)$ ($g \in \mathcal{C}_k$) and take $S$ with
$p_S(e) > 0$ (the case $p_S(e) = 0$ is immediate). Then $S$ lies in a unique
tier $i \in \mathcal{T}_{k, a}$ ($0 \le a < \nu_k$) and
$S \in \mathrm{Res}(i, q_i, g, j_{i, k})$. Since
$f_i \le S_{\mathrm{tot}}^{(k, a)}$ and $2^{j_{i, k}} \ge 1$,
Lemma~\ref{lem:tight-band-part}(2) yields
\[
  p_S(e)
  = \frac{(R_k / R)\bigl(f_i / S_{\mathrm{tot}}^{(k, a)}\bigr)}
         {2^{j_{i, k}}(\gamma_{\max}/\gamma_k)}
  \le \frac{R_k \gamma_k}{R\,\gamma_{\max}}
  \le \frac{2^{14} g}{R\,\gamma_{\max}}.
\]

For~\eqref{eq:tcm-block-mass}, fix a tier-$i$ slice~$S$, period $I_{i, r}$, and
$g \in \mathcal{C}_k$, assuming at least one dyad-$g$ arrival in $I_{i, r}$ puts
positive mass on~$S$ (else the sum is~$0$). Put $q := 0$ if $i = 0$ and
$q := \lfloor r / V \rfloor$ if $i \ge 1$. Disjointness of
$\mathrm{Res}(i, q, g, j')$ across $j'$ picks out a unique
$j \in \{0, \dots, s_k\}$ with $S \in \mathrm{Res}(i, q, g, j)$, and constancy
of $(j_{i, k}, \widehat{D}_{i, k})$ across $I_{i, r}$ gives $j_{i, k} = j$ and
$\widehat{D}_{i, k} = 2^j / \gamma_k$ for all $K \ge 1$ dyad-$g$ arrivals
$e'_1, \dots, e'_K$ in $I_{i, r}$ (in arrival order). Let
$a := \lfloor i / R_k \rfloor$. On $e'_m$ ($1 \le m \le K$), $W_i(g, r) = m g$,
so $\tilde{d}_i / \widehat{D}_{i, k} \ge m\eta$ where
$\eta := g / (p w_i \widehat{D}_{i, k}) = g \gamma_k / (2^j p w_i) > 0$. By
$S_{\mathrm{tot}}^{(k, a)} \ge 1$ in Lines~\ref{line:tcm-fi}
and~\ref{line:tcm-pi}, monotonicity of $\phi_{R_k}$, and
Lemma~\ref{lem:tight-phi-pot}(1),
\[
  \sum_{e' = (t', g) \in I_{i, r}} p_S(e')
  \le \frac{1}{N_{k, j}} \cdot \frac{R_k}{R}
      \sum_{m=1}^{K} \phi_{R_k}(m\eta)
  \le \frac{\gamma_k}{2^j \gamma_{\max}} \cdot \frac{R_k}{R}
      \cdot \frac{20}{R_k \eta}
  = \frac{20\,p w_i}{R\,\gamma_{\max} g}
  = \frac{20\,p}{R\,\gamma_{\max} k_i g}.
\]

For~\eqref{eq:tcm-win-mass}, fix $e = (t, g)$ and a tier-$i$ slice~$S$ with
$p_S(e) > 0$; let $r := \lfloor t / (w_i K_*) \rfloor$, and for $i \ge 1$ let
$q := \lfloor r / V \rfloor$ (so $S$ is active on $B_{i, q}$). Take any arrival
$e' = (t', g')$ with $p_S(e') > 0$ and $0 \le T_S(t) - T_S(t') < g$, and put
$r' := \lfloor t' / (w_i K_*) \rfloor$. Then $S$ is active at $t'$. If
$i \ge 1$, putting $q' := \lfloor r' / V \rfloor$, Part~1 forces $q' = q$
(since $q' < q \Rightarrow T_S(t) - T_S(t') \ge 2G + 1 > g$ and
$q' > q \Rightarrow T_S(t) - T_S(t') \le -(2G + 1) < 0$). Part~2 then forces
$g' = g$. Because $T_S(t) - T_S(t') = r - r'$ within $B_{i, q}$ (or $[0, M)$
for $i = 0$), we get $r' \in \{r - g + 1, \dots, r\}$ (with $r' \ge qV$ for
$i \ge 1$, $r' \ge 0$ for $i = 0$)---at most $g$ periods $I_{i, r'}$.
Summing~\eqref{eq:tcm-block-mass} over them yields
\[
  \sum_{e' = (t', g') :\, 0 \le T_S(t) - T_S(t') < g} p_S(e')
  \le g \cdot \frac{20\,p}{R\,\gamma_{\max} k_i g}
  = \frac{20\,p}{R\,\gamma_{\max} k_i}
  \le \frac{P_{\mathrm{unit}, i}}{C_P}
\]
by~\eqref{eq:tcm-palette}, which also holds on any subset of arrivals since
$p_S(e') \ge 0$.
\end{proof}

\begin{remark}[Upper-stream monotonicity and omitted-date diversion]\label{rem:tcm-stream-mono}
Running a full step of Algorithm~\ref{alg:tight-tiled-sched}---including
Lines~\ref{line:tcm-wt} and~\ref{line:tcm-res}---\emph{before} checking
downstream diversion (e.g., on omitted dates) keeps the scheduler dependent
solely on the issuer's own upper stream~$\mathcal{E}$. The budget
$\mathrm{next}_{i, q} < \frac{9}{2}\gamma_{\max} < 6\,\gamma_{\max}$
in~\eqref{eq:tcm-slice-budget} covers all of~$\mathcal{E}$, and dropping any
subset $\mathcal{E} \setminus \mathcal{E}'$ afterward only lowers the
nonnegative sums in~\eqref{eq:tcm-block-mass} and~\eqref{eq:tcm-win-mass} on
$\mathcal{E}'$ while preserving~\eqref{eq:tcm-prob-cap} and single-dyad
locking. Alternatively, feeding a substream $\mathcal{E}' \subseteq \mathcal{E}$
directly into Algorithm~\ref{alg:tight-tiled-sched} keeps per-slot weight at
most $p / K_*$, so Theorem~\ref{thm:tight-tiled-sched} applies verbatim to
$\mathcal{E}'$.
\end{remark}

\begin{remark}[Avoiding the $\Omega(\log^* G)$ barrier via thin subdivided tiers]\label{rem:tcm-lower-bounds}
In models with unsubdivided slots $K_* = 1$ (at most one issue per color per unit slot)
and arbitrary clocks, or where every receiver win permanently kills the losing
transmitter's color, pre-issue reuse forces an $\Omega(\log^* G)$ palette
overhead over~$p$; similarly, forcing $\Omega(p)$-wide tiers or barring dyad~$g$
from tiers thinner than $2^{-cg}$ blocks small dyads from spreading across all
$R$ tiers. Theorem~\ref{thm:tight-tiled-sched} avoids these barriers by
subdividing slots into $K_* = (2G)^{R-1}$ fine slots (allowing up to $k_i$
issues per tier-$i$ slice per unit interval), reusing colors once
$T_S(t) - T_S(t') \ge g$, and tiling $R / R_k$ clamped $R_k$-tier blocks to
spread every dyad (including $g = 1$) across $R = O(\log E)$ tiers of width
$\Theta(p / R)$, leaving rounding to the filters below.
\end{remark}

\subsection{Deterministic multiplicative-weights slice filter}\label{subsec:tcm-mw-filter}

Rather than rounding $\{p_S(e)\}_S$ to one slice before color-level filtering,
each site filters the fractional distribution directly via
Algorithm~\ref{alg:tight-mw-filter}. Crucially, the analysis holds for
\emph{all} rates $p_{s, T} \in [0, 1]$ and updates on \emph{any} surviving
option $\omega_s^* \in \mathcal{O}_s \setminus E_s$, so independent filters and
downstream color choices intersect freely.

\begin{algbox}{alg:tight-mw-filter}{Deterministic multiplicative-weights slice filter}
\AlgInput{Finite target set $\mathcal{U}$ of size $N := |\mathcal{U}| \ge 1$; multiplier $C_{\mathrm{filt}} \ge 1$; online sequence of steps $s = 1, 2, \dots$, each providing a finite option set $\mathcal{O}_s$, a probability distribution $p_s : \mathcal{O}_s \to [0, 1]$ ($\sum_{\omega \in \mathcal{O}_s} p_s(\omega) = 1$), and hit subsets $H_{s, T} \subseteq \mathcal{O}_s$ ($T \in \mathcal{U}$), followed by an externally supplied surviving option $\omega_s^* \in \mathcal{O}_s \setminus E_s$.}
\AlgState{Positive weights $w_T^{(s)}$ and integer hit counts $K_T$ for all $T \in \mathcal{U}$; step size $\varepsilon := 1 / (2 C_{\mathrm{filt}})$.}
\AlgOutput{At each step $s$, an excluded subset $E_s \subseteq \mathcal{O}_s$ and updated weights and hit counts.}
\AlgRuleSep
\AlgLine{\label{line:tcm-mw-init}\kw{initialize} $\varepsilon \gets 1 / (2 C_{\mathrm{filt}})$; \kw{for each} $T \in \mathcal{U}$ \kw{do} $w_T^{(0)} \gets 1$; $K_T \gets 0$}
\AlgRuleSep
\AlgLine{\label{line:tcm-mw-step}\kw{at step} $s = 1, 2, \dots$ \kw{on input} $(\mathcal{O}_s, p_s, \{H_{s, T}\}_{T \in \mathcal{U}})$ \kw{do}}
\begin{algblock}
  \AlgLine{\label{line:tcm-mw-rate}\kw{for each} $T \in \mathcal{U}$ \kw{do} $p_{s, T} \gets \sum_{\omega \in H_{s, T}} p_s(\omega)$ \AlgComment{always in $[0, 1]$}}
  \AlgLine{\label{line:tcm-mw-avg}$\mathrm{avg}_s \gets \sum_{T \in \mathcal{U}} p_{s, T} w_T^{(s-1)}$}
  \AlgLine{\label{line:tcm-mw-excl}$E_s \gets \bigl\{\omega \in \mathcal{O}_s : \sum_{T \in \mathcal{U} :\, \omega \in H_{s, T}} w_T^{(s-1)} > C_{\mathrm{filt}}\,\mathrm{avg}_s\bigr\}$; \kw{output} $E_s$}
  \AlgLine{\label{line:tcm-mw-recv}\kw{receive} any surviving option $\omega_s^* \in \mathcal{O}_s \setminus E_s$ \AlgComment{arbitrary or externally chosen}}
  \AlgLine{\label{line:tcm-mw-upd}\kw{for each} $T \in \mathcal{U}$ \kw{do} $w_T^{(s)} \gets \bigl(1 + \varepsilon\,\ind_{\omega_s^* \in H_{s, T}}\bigr)\,e^{-p_{s, T}}\,w_T^{(s-1)}$; $K_T \gets K_T + \ind_{\omega_s^* \in H_{s, T}}$}
\end{algblock}
\end{algbox}

\begin{lemma}[General deterministic multiplicative-weights slice filter]\label{lem:tight-mw-filter}
Let $\mathcal{U}$ be finite of size $N := |\mathcal{U}| \ge 1$, fix
$C_{\mathrm{filt}} \ge 1$, and put $\varepsilon := 1/(2 C_{\mathrm{filt}})$.
Run Algorithm~\ref{alg:tight-mw-filter} on any adaptive sequence
$(\mathcal{O}_s, p_s, \{H_{s, T}\}_{T \in \mathcal{U}})$ ($s \ge 1$) with
$p_{s, T} := \sum_{\omega \in H_{s, T}} p_s(\omega) \in [0, 1]$, forming
\begin{equation}\label{eq:tcm-mw-excl}
  E_s := \left\{\omega \in \mathcal{O}_s :
    \sum_{T \in \mathcal{U} :\, \omega \in H_{s, T}} w_T^{(s-1)}
    > C_{\mathrm{filt}} \sum_{T \in \mathcal{U}} p_{s, T} w_T^{(s-1)}
  \right\}
\end{equation}
and updating on an \emph{arbitrary} $\omega_s^* \in \mathcal{O}_s \setminus E_s$
via
\begin{equation}\label{eq:tcm-mw-upd}
  w_T^{(s)} := \bigl(1 + \varepsilon\,\ind_{\omega_s^* \in H_{s, T}}\bigr)\,
               e^{-p_{s, T}}\,w_T^{(s-1)},
  \qquad
  K_T \gets K_T + \ind_{\omega_s^* \in H_{s, T}}.
\end{equation}
Then at every step $s \ge 1$:
\begin{enumerate}
  \item \emph{Markov exclusion.}
    $\sum_{\omega \in E_s} p_s(\omega) < 1 / C_{\mathrm{filt}}$ (in particular,
    $\mathcal{O}_s \setminus E_s \neq \varnothing$).
  \item \emph{Nonincreasing potential.} $w_T^{(s)} > 0$ for all
    $T \in \mathcal{U}$, and
    $\sum_{T \in \mathcal{U}} w_T^{(s)} \le \sum_{T \in \mathcal{U}} w_T^{(s-1)}$.
  \item \emph{Deterministic hit-count bound.} For every $T \in \mathcal{U}$,
    with $\mu_T := \sum_{r=1}^{s} p_{r, T}$,
    \begin{equation}\label{eq:tcm-mw-hits}
      K_T \le 3\,C_{\mathrm{filt}}\,(\ln N + \mu_T).
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
By induction, $w_T^{(r)} > 0$ for all $r \ge 0$ and $T \in \mathcal{U}$, since
$w_T^{(0)} = 1$ and each update factor in~\eqref{eq:tcm-mw-upd} is at least
$e^{-1} > 0$.

\paragraph{Claim~1.}
Exchanging the finite sums in Lines~\ref{line:tcm-mw-rate}
and~\ref{line:tcm-mw-avg} gives
\[
  \mathrm{avg}_s
  = \sum_{T \in \mathcal{U}} p_{s, T} w_T^{(s-1)}
  = \sum_{\omega \in \mathcal{O}_s} p_s(\omega)
    \sum_{T \in \mathcal{U} :\, \omega \in H_{s, T}} w_T^{(s-1)}
  \ge 0.
\]
If $\sum_{\omega \in E_s} p_s(\omega) = 0$, the claim holds since
$1 / C_{\mathrm{filt}} > 0$. Otherwise, some $\omega \in E_s$ has
$p_s(\omega) > 0$, so summing~\eqref{eq:tcm-mw-excl} over $\omega \in E_s$
gives
\[
  0 \le C_{\mathrm{filt}}\,\mathrm{avg}_s \sum_{\omega \in E_s} p_s(\omega)
  < \sum_{\omega \in E_s} p_s(\omega)
    \sum_{T \in \mathcal{U} :\, \omega \in H_{s, T}} w_T^{(s-1)}
  \le \mathrm{avg}_s.
\]
Hence $\mathrm{avg}_s > 0$, and dividing by $C_{\mathrm{filt}}\,\mathrm{avg}_s$
gives $\sum_{\omega \in E_s} p_s(\omega) < 1 / C_{\mathrm{filt}} \le 1$, so
$\mathcal{O}_s \setminus E_s \neq \varnothing$.

\paragraph{Claim~2.}
For every $x \in [0, 1]$, since $1 - x/2 > 0$ and $e^x \ge 1 + x + x^2/2$,
\[
  \left(1 - \frac{x}{2}\right) e^x
  \ge \left(1 - \frac{x}{2}\right)\left(1 + x + \frac{x^2}{2}\right)
  = 1 + \frac{x(2 - x^2)}{4}
  \ge 1,
\]
so $e^{-x} \le 1 - x/2$ (and $e^{-x} \le 1$). Applying both bounds at
$x = p_{s, T} \in [0, 1]$ in~\eqref{eq:tcm-mw-upd} yields
$w_T^{(s)} \le (1 - p_{s, T}/2 + \varepsilon\,\ind_{\omega_s^* \in H_{s, T}}) w_T^{(s-1)}$.
Since $\omega_s^* \in \mathcal{O}_s \setminus E_s$ (Line~\ref{line:tcm-mw-recv}),
$\sum_{T \in \mathcal{U} :\, \omega_s^* \in H_{s, T}} w_T^{(s-1)} \le C_{\mathrm{filt}}\,\mathrm{avg}_s$.
Summing over $T \in \mathcal{U}$ and using $\varepsilon C_{\mathrm{filt}} = 1/2$
gives
\[
  \sum_{T \in \mathcal{U}} w_T^{(s)}
  \le \sum_{T \in \mathcal{U}} w_T^{(s-1)}
      - \frac{1}{2}\,\mathrm{avg}_s
      + \varepsilon C_{\mathrm{filt}}\,\mathrm{avg}_s
  = \sum_{T \in \mathcal{U}} w_T^{(s-1)}.
\]

\paragraph{Claim~3.}
Since $1 + \varepsilon\,\ind_A = (1 + \varepsilon)^{\ind_A}$, iterating~\eqref{eq:tcm-mw-upd}
from $w_T^{(0)} = 1$ (Line~\ref{line:tcm-mw-init}) and applying Claim~2 gives
\[
  (1 + \varepsilon)^{K_T} e^{-\mu_T}
  = w_T^{(s)}
  \le \sum_{T' \in \mathcal{U}} w_{T'}^{(s)}
  \le \sum_{T' \in \mathcal{U}} w_{T'}^{(0)}
  = N,
\]
so $K_T \ln(1 + \varepsilon) \le \ln N + \mu_T$. Since
$\ln(1 + \varepsilon) \ge 1 - (1 + \varepsilon)^{-1}$ and
$C_{\mathrm{filt}} \ge 1$,
\[
  \ln(1 + \varepsilon)
  \ge \frac{\varepsilon}{1 + \varepsilon}
  = \frac{1}{2 C_{\mathrm{filt}} + 1}
  \ge \frac{1}{3 C_{\mathrm{filt}}}
  > 0,
\]
and dividing yields~\eqref{eq:tcm-mw-hits}.
\end{proof}

\begin{remark}[Six-filter intersection at $C_{\mathrm{filt}} = 64$]\label{rem:tcm-six-filters}
If six independent instances of Algorithm~\ref{alg:tight-mw-filter} with
$C_{\mathrm{filt}} = 64$ (e.g., three local to a request's transmitter and
three local to its receiver, each advancing only on its owning site's requests)
receive the same finite $(\mathcal{O}, \pi)$ and return excluded sets
$E^{(1)}, \dots, E^{(6)}$, Lemma~\ref{lem:tight-mw-filter}(1) and a union bound
imply that
$\mathcal{O}_{\mathrm{ok}} := \mathcal{O} \setminus \bigcup_{b=1}^{6} E^{(b)}$
retains $\pi$-mass strictly above $1 - 6/64 = 58/64 = 29/32 > 7/8$. Feeding
\emph{any} common $\omega^* \in \mathcal{O}_{\mathrm{ok}}$ (even chosen
adversarially or after downstream color filtering) into~\eqref{eq:tcm-mw-upd}
for all six instances simultaneously preserves~\eqref{eq:tcm-mw-hits} with
$3 C_{\mathrm{filt}} = 192$ in each instance, with each $\ln |\mathcal{U}_b|$
governed solely by the owning site's local target set.
\end{remark}

\section{The tight adaptive competitive ratio \texorpdfstring{$\Theta(\sqrt{\log n / \log\log n})$}{Theta(sqrt(log n / log log n))}}
\label{sec:tight-main}

We now prove the optimal-order adaptive competitive ratio
$\Theta(\sqrt{\log n / \log\log n})$: first for small arboricity
$2 \le \alpha \le A(J)$ via constant~$\sigma$ and tiled thin-tier issue clocks
(Theorem~\ref{thm:tight-small-arb}), then uniformly for all $\alpha \ge 2$ by
lifting the cutoff to $a \le X^{\delta_1}$ (fixed $\delta_1 \in (0, 10^{-300}]$) and
combining with Theorem~\ref{thm:adv-subpower} (Theorem~\ref{thm:tight-uniform}).
We adopt the Part~IV standing conventions (with $X, J, Y, Z$
and~\eqref{eq:adv-params}), and set $J_0 := \Pow(J) \in [J, 2J)$ and the
rounded ratio $q := \Pow(\sqrt{X/J}) \in [\sqrt{X/J}, 2\sqrt{X/J})$.

\subsection{Optimal order for fixed and small arboricity}
\label{subsec:tm-small}

\begin{theorem}[Fixed-ceiling optimal order for small arboricity]\label{thm:tight-small-arb}
Define the nondecreasing envelope
\begin{equation}\label{eq:tm-AJ}
  A(J) := 2^{\max_{1 \le u \le J} \lceil u / \lceil\log_2(2u)\rceil \rceil},
\end{equation}
so $\log_2 A(J) = o(J)$ and $A(J) \ge 2^{J/Y}$. There is an absolute constant
$X_0$ such that for all supplied integer ceilings $n \ge 2$ with $X \ge X_0$
and $2 \le a \le A(J)$, some deterministic online forest-partitioning algorithm
(with arbitrary computation) uses $O(a q) = O(a\sqrt{\log n / \log\log n})$
colors on every adaptive loopless multigraph stream on at most $n$ vertices of
arboricity at most~$a$, with an absolute implied constant.
\end{theorem}

Algorithm~\ref{alg:tight-short-policy} summarizes the lower-pool rule for each
non-crossing, non-strip, unequal-header copy of dyad
$g \in E_0 = \{1, 2, 4, \dots, G\}$ in a short stage of a fixed (stage parity,
slot parity) pair; the proof below integrates and analyzes it in eight steps.

\begin{algbox}{alg:tight-short-policy}{Tiled lower-pool proposal rule inside a short stage}
\AlgInput{Proposal $e = (x, y)$ of dyad $g \in E_0 = \{1, 2, 4, \dots, G\}$ in fine slot $\tau$, final date $d$, microinterval $\nu$ (non-crossing and non-strip, with distinct $W_0$-block headers $\mathrm{hdr}_b(x) \neq \mathrm{hdr}_b(y)$, oriented by the stage-wide direction convention with name order on ties $g = 1$).}
\AlgState{Per-issuer scheduler state of Algorithm~\ref{alg:tight-tiled-sched}; per-vertex omitted-date bitmaps (fixed before date $d$); per-vertex local MW filters $F_1(x), F_2(x), F_3(x)$ and $F_4(y), F_5(y), F_6(y)$ (Algorithm~\ref{alg:tight-mw-filter}, $C_{\mathrm{filt}} = 64$); per-slice within-slot and cross-slot issue/receipt date weight tests; cumulative initial declarations $Z_{v, S, \tau}^{\mathrm{cum}}$ and later parent declarations; $K_f \le 16$ downstream deterministic all-set filters.}
\AlgOutput{Either a valid color in an omitted-date palette, or a valid color $c \in \bigsqcup_{S \in \mathcal{S}_{\mathrm{ok}}(e)} C_S$ in the main lower pool.}
\AlgRuleSep
\AlgLine{\label{line:tm-sched}At transmitter $x$, run Algorithm~\ref{alg:tight-tiled-sched} on $(\tau, g)$ to update $W_i(g, \tau)$ and obtain $\{p_S(e)\}_S$ and $\mathcal{O}_e := \{S : p_S(e) > 0\}$. \AlgComment{Steps~1--3 of Thm.~\ref{thm:tight-tiled-sched}; budget $< \frac{9}{2}\gamma_{\max}$}}
\AlgLine{\label{line:tm-omit}\kw{if} $d$ is marked omitted by $x$ or by $y$ \kw{then}}
\begin{algblock}
  \AlgLine{\label{line:tm-omit-route}route $e$ to the omitted-date star/matching palettes (Lemma~\ref{lem:tight-omitted-dates}) \kw{and return} \AlgComment{do not enter MW filters}}
\end{algblock}
\AlgLine{\label{line:tm-mw-excl}Query $F_1(x), F_2(x), F_3(x), F_4(y), F_5(y), F_6(y)$ on $(\mathcal{O}_e, p(e))$ via~\eqref{eq:tcm-mw-excl}; let $\mathcal{S}_{\mathrm{ok}}(e) \subseteq \mathcal{O}_e$ be the slices surviving all six filters. \AlgComment{$\sum_{S \in \mathcal{S}_{\mathrm{ok}}(e)} p_S(e) > 58/64$}}
\AlgLine{\label{line:tm-menu}\kw{for each} $S \in \mathcal{S}_{\mathrm{ok}}(e)$ \kw{do}}
\begin{algblock}
  \AlgLine{\label{line:tm-menu-build}form $C_S$ from $D_{\mathrm{raw}}(S, \tau, d)$ intersected with the directed $W_0$-header difference by deleting items~(i)--(vi) of Step~4 (incl.\ cross-slot receipt vetoes for $S$). \AlgComment{$|C_S| \ge \frac{1}{25} P_{\mathrm{unit}, i}/B$}}
\end{algblock}
\AlgLine{\label{line:tm-meas}Set $\tilde{p}_S(e) := p_S(e) / \sum_{S' \in \mathcal{S}_{\mathrm{ok}}(e)} p_{S'}(e)$, $\Omega(e) := \bigsqcup_{S \in \mathcal{S}_{\mathrm{ok}}(e)} C_S$, and $\mu_e(c) := \tilde{p}_S(e)/|C_S|$ for $c \in C_S$.}
\AlgLine{\label{line:tm-down}Let $B_j(e) \subseteq \Omega(e)$ be the deletions of downstream filter $j \in \{1, \dots, K_f\}$ ($\mu_e(B_j(e)) \le \frac{1}{16 K_f}$); pick any $c \in \bigcap_{j=1}^{K_f} (\Omega(e) \setminus B_j(e))$ and let $S^* := S(c)$. \AlgComment{$\mu_e$-mass $\ge 15/16$}}
\AlgLine{\label{line:tm-upd}Update all six MW filters $F_1(x), \dots, F_6(y)$ on $S^*$ via~\eqref{eq:tcm-mw-upd}, and update the within-slot and cross-slot weight tests of slice $S^*$ only; \kw{output} $c$.}
\end{algbox}

\begin{proof}[Proof of Theorem~\ref{thm:tight-small-arb}]
Fix supplied integer ceilings $n$ and $2 \le a \le A(J)$ (so $\log_2 a = o(J)$)
with $X \ge X_0$. On one shared physical rank clock (Lemma~\ref{lem:adv-clock}),
keep Theorem~\ref{thm:tight-large-gap} for $\lambda \ge g_0 = \lceil J/100\rceil$
($O(aq)$ colors), the two grids of Section~\ref{sec:tight-short-grids} (full
$W_0$-header, permanent stage directions, $100J$ overlap), and the decoupled
long procedure of Lemma~\ref{lem:tight-long-grid} ($O(aq)$ colors). We handle
$\lambda < g_0$ by embedding Section~\ref{sec:tight-clocks-mw} into
Sections~\ref{sec:tight-appointments}--\ref{sec:tight-active-periods} in eight
steps.

\paragraph{Step~1: Shared single-pool parameters and quantifier order.}
With fixed power-of-two constants $C_0, \sigma \ge 1$ chosen below, set
\begin{equation}\label{eq:tm-params}
  W_0 := \frac{q J_0}{\sigma},\quad
  h := \frac{C_0 q}{\sigma},\quad
  m := \frac{W_0}{h} = \frac{J_0}{C_0} \le \frac{2J}{C_0},\quad
  p := 128\,a h = \frac{128\,C_0 a q}{\sigma},\quad
  \delta := \frac{1}{C_0 \sigma^2},
\end{equation}
and let $G := \Pow_\le(\delta J_0) = 2^E$ be the largest power of two at most
$\delta J_0$, so $G \le \delta J_0 < 2\delta J$ and $E \ge 8$ once
$J \ge 256 C_0 \sigma^2$. The upper short pool (Lemma~\ref{lem:tight-upper-short})
serves $G < g < g_0$, while one lower pool serves all
$g \in E_0 = \{1, 2, 4, \dots, G\}$ (including ties, $g = 1$) via
Lemma~\ref{lem:tight-band-part} and Theorem~\ref{thm:tight-tiled-sched}.

Fix all constants in strict non-circular order:
\begin{enumerate}
  \item $(b_1, b_2, b_3) = (10^{-80}, 10^{-30}, 10^{-3})$,
    $b_\circ := b_1 + b_2 + b_3$, and
    $(e_1, e_2, e_3) = (10^{-180}, 10^{-70}, 10^{-20})$ from
    Lemma~\ref{lem:tight-nested-tables}.
  \item Base band cap $2^{64}$ (giving $2^{14}$ in~\eqref{eq:tcm-band-ratio}),
    clock constant $C_T \le 5$ (Theorem~\ref{thm:tight-tiled-sched}(1)),
    $C_{\mathrm{filt}} := 64$, downstream filter count $K_f \le 16$, receiver
    proposal-rate constant $C_{\mathrm{rx}}$ from
    Theorem~\ref{thm:tight-accel-periods} ($O(p 2^{2g}/(K_* B))$ per date), and
    menu constants in order: $C_1$ large, $C_2 > 2 C_1$, $C_3 > 4 C_1$, $\tau$
    small, $\tau_0$ small after $\tau$, $\kappa$ with $1/\kappa < \tau_0/4$,
    and $\varepsilon$ small after $C_3$ (Lemmas~\ref{lem:tight-date-weight-tests}
    and~\ref{lem:tight-visiting-menus}).
  \item Receipt-cap multiplier $C_1^{\mathrm{rec}}$ (e.g., $100$), independent
    of $C_0, \sigma, C_P$ once $C_P$ is chosen in item~8.
  \item $C_F := \max\bigl(10,\ 4 + \lceil\log_2(2 C_1^{\mathrm{rec}})\rceil\bigr)$
    ($C_F = 12$ for $C_1^{\mathrm{rec}} = 100$). With
    $F_g := 2^{C_F(g+1)}$ and $L_g := C_1^{\mathrm{rec}} g 2^{2g}$, each
    $g = 2^e$ ($e \ge 0$) satisfies
    $L_g / F_g = C_1^{\mathrm{rec}} g\,2^{-(C_F - 2)g - C_F}$, so
    $\sum_{g \in E_0} L_g / F_g \le 1$ (below $10^{-3}$ for
    $C_1^{\mathrm{rec}} = 100, C_F = 12$, splitting off twelve terms and a
    geometric tail of ratio $< 1/2$) and $\sum_{g \in E_0} g 2^{2g} / F_g \le 1$.
  \item $\eta > 0$ small enough after $b_i$ to absorb
    $(8000 b_\circ / b_1^2)\eta$ in~\eqref{eq:tight-ms-accounts}
    and~\eqref{eq:tight-ms-coarse}.
  \item Provisional all-set price constant $C_s$ (after items~1--5, including
    $O(1/e_1)$ from the omitted-date star palettes in the common short
    departure price) and peeling multiplier $C_q$ ($Q := \lceil C_q C_s a\rceil$).
  \item Fixed powers of two $C_0, \sigma$ large enough after items~1--6 that
    $6 C_F \delta < e_1/100$, $11\delta < \frac{2}{3} e_1$,
    $\delta \le 10^{-3000}$, and
    $8000(b_\circ / b_1^2)\bigl((C_F + \log\kappa + C_{\mathrm{rx}})C_T(1/C_0 + \delta) + 12 C_F \delta\bigr)$
    is sufficiently small relative to Step~8's target margin~$\eta'$ (absorbing the first-leg payment via
    $C_{\mathrm{rx}}/C_P \le C_{\mathrm{rx}}$ for $C_P \ge 2^{30}$ and the
    disjoint-variation coefficient); setting $C_0 = \sigma = 2^{k_0}$ makes
    $1/C_0$ and $\delta = 2^{-3 k_0}$ arbitrarily small with $p = 128 a q$.
  \item Power-of-two palette multipliers
    $C_P, C_P^{\mathrm{up}}, C_P^{\mathrm{omit}}, C_P^{\mathrm{res}}$
    \emph{last} after items~1--7, with
    \begin{equation}\label{eq:tm-CP}
      C_P \ge \max\!\left(2^{30},\ 2^{30} C_{\mathrm{rx}} C_1 C_2,\
        \frac{C' C_s \sigma^2}{\varepsilon C_0},\ \frac{\sigma}{C_0}\right),
    \end{equation}
    where $C'$ absorbs the short-transition count so missed designations fit in
    $\varepsilon P$ (and $C_P p \ge 128 a q$).
  \item Threshold $X_0$ sufficiently large after items~1--8.
\end{enumerate}

Since $X > 2^{J-2}$, $\log_2 P \ge \log_2 q \ge \frac{4}{9} J$, and
$G < 2\delta J$, Lemma~\ref{lem:tight-band-part} gives for $X \ge X_0$:
\begin{equation}\label{eq:tm-base-o1}
  E \le Y,\quad
  \gamma_{\max} \le 4 Y^2,\quad
  R \le 8 + 8 Z,\quad
  K_* = (2G)^{R-1} = 2^{O(YZ)} = P^{o(1)},\quad
  m' := K_* m = P^{o(1)},
\end{equation}
so $\ln(2m') = O(YZ) = o(J^{1/3})$ (meeting Theorems~\ref{thm:tight-short-closure}
and~\ref{thm:tight-accel-periods}), and
\begin{equation}\label{eq:tm-base-delta}
  2^G \le P^{5\delta},\qquad
  2^{2G} \le P^{10\delta},\qquad
  K_0 := \Pow(J^4 G 2^{2G}) \le P^{11\delta},\qquad
  L_g \le P^{11\delta},\qquad
  F_g \le P^{6 C_F \delta}.
\end{equation}
Every unit slice has
$P_{\mathrm{unit}, i} \ge 20 C_P p / (R \gamma_{\max} K_*) = P^{1 - o(1)}$, so
$P / P_{\mathrm{unit}, i} = P^{o(1)}$ and
$\#\{\text{slices}\} < 12\,\gamma_{\max} K_* = P^{o(1)}$.

\paragraph{Step~2: Palette allocation, single grid, and inter-stage misses.}
Use one global fine-slot grid of rank length $h_{\mathrm{slot}} := h / K_*$
(divisible by $B K_0 D_f$ for $X \ge X_0$, where
$B = \prod_{i=1}^3 U_i^2 = P^{b_\circ + o(1)}$ and $D_f := \Pow(P^{0.003})$),
split into two parities ($\le m' = K_* m$ slots per parity per short stage).

Each of the four (stage, slot) parity pairs receives one main lower palette of
size $P := 121\,C_P p = O(aq)$ (independently uniformly permuted across
non-overlapping same-parity stages), partitioned into
Theorem~\ref{thm:tight-tiled-sched}'s unit slices at horizon~$m$ (padding
unused colors as dummies; valid by~\eqref{eq:tcm-palette} since
$12\,\gamma_{\max} K_* \le C_P p$). Also allocate:
\begin{itemize}
  \item the upper short pool ($G < g < g_0$, Lemma~\ref{lem:tight-upper-short})
    of size $\Theta(C_P^{\mathrm{up}} C_0 a q \sigma) = O(aq)$;
  \item four omitted-date star palettes per slot parity (eight per stage
    parity: initial declaration plus three levels,
    Lemma~\ref{lem:tight-omitted-dates}) of size
    $P_{\mathrm{omit}} := C_P^{\mathrm{omit}} P = O(aq)$
    ($C_P^{\mathrm{omit}} \ge 1$), split into parts of size
    $\Theta(P_{\mathrm{omit}} / (m' A_i))$ ($A_0 := 1$);
  \item per stage parity, two matchings of size
    $C_P^{\mathrm{res}} P = O(aq)$ ($C_P^{\mathrm{res}} \ge 1$): one shared
    strip matching (microinterval strips of width $\lceil X^{0.44}\rceil$ and
    fine strips of width $10^4 J^4 (1 + m')^3$, expanded by $2G + 1$ at both
    ends) and one shared both-ends-marked omitted-date matching.
\end{itemize}
Because there are only two lower-pool parities (one reserved pair of roster-cut
residues), the combined short-stage all-set price across these palettes is
$L_s^{\mathrm{tot}} = O(C_s a)$, with departure price
$b_{\mathrm{dep}} := 4 L_s^{\mathrm{tot}} = O(C_s a)$. Across
$O(X / W_0) = O(q\sigma)$ short transitions, each vertex accrues
$O(C_s a q \sigma)$ missed designations (Lemma~\ref{lem:adv-departure}(2));
by~\eqref{eq:tm-CP} (and the analogous choices of
$C_P^{\mathrm{up}}, C_P^{\mathrm{omit}}, C_P^{\mathrm{res}}$),
$\varepsilon P \ge \varepsilon (128 C_P C_0 a q / \sigma) \ge 128 C' C_s a q \sigma$,
keeping misses within $\varepsilon$ of each palette. Private crossing palettes
($16a$ per short stage) add $O(aq\sigma) = O(aq)$ colors.

\paragraph{Step~3: Six local multiplicative-weights slice filters.}
On each input proposal $e = (x, y)$ of dyad $g \in E_0$ in $(\tau, d, \nu)$ to
Algorithm~\ref{alg:tight-short-policy}, Line~\ref{line:tm-sched} runs
Algorithm~\ref{alg:tight-tiled-sched} at~$x$. Each fine slot has weighted issue
budget $\le 128 a h_{\mathrm{slot}} = p / K_*$, and reserving slices before
omitted-date diversion is valid since Theorem~\ref{thm:tight-tiled-sched}'s
$< \frac{9}{2}\gamma_{\max} < 6\gamma_{\max}$ budget~\eqref{eq:tcm-slice-budget} covers all
arrivals. Lines~\ref{line:tm-omit} and~\ref{line:tm-omit-route} check omitted
dates (local lists of whole dates, independent of~$S$, fixed before any
proposal in~$d$), diverting marked proposals away from the MW filters; by
Remark~\ref{rem:tcm-stream-mono}, \eqref{eq:tcm-block-mass}
and~\eqref{eq:tcm-win-mass} hold on the retained subsequence.

Otherwise, Line~\ref{line:tm-mw-excl} queries six instances of
Lemma~\ref{lem:tight-mw-filter} ($C_{\mathrm{filt}} = 64$) on
$(\mathcal{O}_e, p(e))$---$F_1(x)$, $F_2(x)$, $F_3(x)$ local to~$x$ and
$F_4(y), F_5(y), F_6(y)$ local to~$y$ (keeping $\ln N_j = O(J)$, not
$\ln n \approx X$)---corresponding to the six rows of
Table~\ref{tab:tight-mw-filters}: $F_1(x)$ on $(S, I_{i, r})$, $F_2(x)$ on
$(S, \tau', d')$, $F_3(x)$ on $(S, \tau', d', \nu')$, $F_4(y)$ on
$(S, g', I_{i, r})$, $F_5(y)$ on $(S, g', \tau', d')$, and $F_6(y)$ on
$(S, \tau', d', \nu')$ (pooled over $g \in E_0$), where $S$ is a tier-$i$
slice, $I_{i, r}$ is an active period of~$S$, and $g' \in E_0$; each sets
$H_{e, T} = \{S\}$ iff every present primed coordinate equals its unprimed
counterpart in $(g, \tau, d, \nu)$ and (for period targets) $\tau \in I_{i, r}$
(else $\varnothing$). By Lemma~\ref{lem:tight-mw-filter}(1)
(Remark~\ref{rem:tcm-six-filters}),
$\sum_{S \in \mathcal{S}_{\mathrm{ok}}(e)} p_S(e) > 58/64 > 7/8$. For any
selected $S^* \in \mathcal{S}_{\mathrm{ok}}(e)$ (in actual play or a losing
tree), Line~\ref{line:tm-upd} updates all six filters on $S^*$. Each local
universe has $N_j \le \#\{\text{slices}\} \cdot m' \cdot |E_0| \cdot B \cdot K_0 \le P$,
so $\ln N_j \le \ln P = O(J)$ and
$192\,G \ln N_j = O(J^2) \ll P_{\mathrm{unit}, i} / (C_P J^4 B)$. Applying
Lemma~\ref{lem:tight-mw-filter}(3) ($3 C_{\mathrm{filt}} = 192$) with
$192 \cdot 2^{14}/20 < 2^{18}$ and
$20 C_P p / (R \gamma_{\max} k_i) \le P_{\mathrm{unit}, i}$
from~\eqref{eq:tcm-palette} gives Table~\ref{tab:tight-mw-filters} on every
surviving history (for $X \ge X_0$ and any tier-$i$ slice~$S$).

\begin{table}[htbp]
\centering
\caption{Cumulative rates and deterministic hit bounds from
Lemma~\ref{lem:tight-mw-filter}(3) for the six local MW slice filters
($C_{\mathrm{filt}} = 64$, $X \ge X_0$, tier-$i$ unit slice $S$, using
$k_i \le K_*$ and~\eqref{eq:tm-base-delta}).}\label{tab:tight-mw-filters}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}l >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X@{}}
\toprule
Filter & Cumulative rate $\mu_T$ & Deterministic hit bound $K_T$ \\
\midrule
1.\ TX-block $(S, I_{i, r})$ &
  $\le \dfrac{20 p}{R \gamma_{\max} k_i g}$ by~\eqref{eq:tcm-block-mass} &
  $\le 192\ln N_1 + \dfrac{192}{C_P g} P_{\mathrm{unit}, i}$; summed over $\le g$ periods with $0 \le T_S(t) - T_S(t') < g$: $\le \dfrac{193}{C_P} P_{\mathrm{unit}, i}$ \\
\addlinespace[4pt]
2.\ TX-date $(S, \tau, d)$ &
  $\le \dfrac{2^{14}}{R \gamma_{\max}}\sum g(e) \le \dfrac{2^{14} p}{R \gamma_{\max} K_* B}$ &
  $\le \dfrac{2^{18}}{C_P}\dfrac{P_{\mathrm{unit}, i}}{B}$ \\
\addlinespace[4pt]
3.\ TX-micro $(S, \tau, d, \nu)$ &
  $O\!\left(\dfrac{2^{14} p}{R \gamma_{\max} K_* B K_0}\right)$ &
  $O\!\left(\dfrac{1}{C_P K_0}\right)\dfrac{P_{\mathrm{unit}, i}}{B} + O(J) = o\!\left(\dfrac{P_{\mathrm{unit}, i}}{J^2 B}\right)$ \\
\addlinespace[4pt]
4.\ RX-period $(S, g', I_{i, r})$ &
  $\le \dfrac{C_{\mathrm{rx}} p 2^{2g'}}{k_i}\cdot \dfrac{2^{14} g'}{R \gamma_{\max}}$ &
  $\le \dfrac{2^{18} C_{\mathrm{rx}}}{C_P} g' 2^{2g'} P_{\mathrm{unit}, i}$ \\
\addlinespace[4pt]
5.\ RX-date $(S, g', \tau, d)$ &
  $\le \dfrac{C_{\mathrm{rx}} p 2^{2g'}}{K_* B}\cdot \dfrac{2^{14} g'}{R \gamma_{\max}}$ &
  $\le \dfrac{2^{18} C_{\mathrm{rx}}}{C_P} g' 2^{2g'} \dfrac{P_{\mathrm{unit}, i}}{B}$ \\
\addlinespace[4pt]
6.\ RX-micro $(S, \tau, d, \nu)$ &
  $O\!\left(\dfrac{p 2^{2G}}{K_* B K_0}\cdot \dfrac{2^{14} G}{R \gamma_{\max}}\right)$ &
  $O\!\left(\dfrac{G 2^{2G}}{C_P K_0}\right)\dfrac{P_{\mathrm{unit}, i}}{B} + O(J) = o\!\left(\dfrac{P_{\mathrm{unit}, i}}{J^2 B}\right)$ \\
\bottomrule
\end{tabularx}
\end{table}

Here Filter~4 sums over $K_*/k_i$ fine slots with at most
$C_{\mathrm{rx}} p 2^{2g'}/K_*$ dyad-$g'$ proposals each at~$y$; Filters~2
and~5 use~\eqref{eq:tcm-prob-cap} and $k_i \le K_*$; Filter~6 uses
$K_0 = \Pow(J^4 G 2^{2G})$ to cancel $G 2^{2G}$; and Filter~1 also gives
$K_{(S, I_{i, r})} \le (193/C_P) P_{\mathrm{unit}, i}$.

\paragraph{Step~4: Per-slice menus, cross-slot receipt test, and losing-tree pruning.}
Keep the nested appointment tables of Lemma~\ref{lem:tight-nested-tables} with
$\ln N = \Theta(J^{20}(1 + m')^{10}) = P^{o(1)}$ and cutoff
$J^2 \ln N = P^{o(1)}$ (Theorem~\ref{thm:tight-accel-periods}), applied across
all $S_{\mathrm{tot}} := \#\{\text{slices}\} < 12\gamma_{\max} K_* = 2^{O(YZ)}$
fixed unit slices~$S$ with $\lfloor N / (J S_{\mathrm{tot}})\rfloor$ failed
symbol keys per slice ($\le N/J$ in total; raw-vector log count
$< P^{0.002} \ll P_{\mathrm{unit}, i}/B^2$). Each slice~$S$ maintains
independent within-slot issue/receipt date weight tests (rate $r(D, T)$) and
cross-slot issue weight tests (rate $1/B$; Lemmas~\ref{lem:tight-date-weight-tests}
and~\ref{lem:tight-visiting-menus}), updated \emph{only} when a color $c \in S$
is chosen.

To enforce the receipt cap $L_g = C_1^{\mathrm{rec}} g 2^{2g}$ \emph{per active
period~$D$} at each receiver~$y$ without losing a factor of~$B$, maintain for
each $(y, S, g, D)$ one \emph{cross-slot receipt weight test} over all raw
domains $T$ of~$S$ in strictly later active slots $\tau \in D$ at rate $1/B$
(as $|D_{\mathrm{raw}} \cap T| \le (2/B)|D_{\mathrm{raw}}|$ across distinct
slots). Before coloring $e = (x, y)$ of dyad~$g$ in $\tau' \in D$, exclude from
$C_S$ ($S \in \mathcal{S}_{\mathrm{ok}}(e)$) all colors with
$\sum_{T \ni c} w_T > C_1 \sum_T (1/B) w_T$ ($\le (2/C_1)|D_{\mathrm{raw}}|$
colors); once $c$ is chosen, update $w_T \gets (1 + \ind_{c \in T}) e^{-C_2/B} w_T$
\emph{only} for $S = S(c)$, and expire slot-$\tau$ targets upon entering~$\tau$
(Lemma~\ref{lem:tight-date-weight-tests}). By Filter~4, at most
$n_{\mathrm{rx}} \le (2^{18} C_{\mathrm{rx}}/C_P) g 2^{2g} P_{\mathrm{unit}, i}$
dyad-$g$ receipts (with multiplicity) hit $(y, S)$ in~$D$, so prior-slot
receipts in any raw domain $D_{\mathrm{raw}}$ of $\tau \in D$ number at most
\[
  O\!\left(P^{0.002} + \frac{n_{\mathrm{rx}}}{B}\right)
  \le O(P^{0.002}) + O\!\left(\frac{C_{\mathrm{rx}}}{C_P} g 2^{2g} \frac{P_{\mathrm{unit}, i}}{B}\right).
\]
In slot~$\tau$ itself, Filter~5 and the within-slot receipt date weight test
(rate sum $\le 2^6$, adding the whole current date) yield the same bound.
Dividing by $L_g = C_1^{\mathrm{rec}} g 2^{2g}$, at most
$O(C_{\mathrm{rx}}/(C_P C_1^{\mathrm{rec}}))|D_{\mathrm{raw}}| + o(|D_{\mathrm{raw}}|)$
colors in $D_{\mathrm{raw}}$ reach $L_g$ dyad-$g$ receipts across~$D$; veto all
of them (keeping $1$ receipt per microinterval across all dyads).

In Line~\ref{line:tm-menu-build}, form $C_S$ ($S \in \mathcal{S}_{\mathrm{ok}}(e)$)
from $D_{\mathrm{raw}}(S, \tau, d)$ intersected with the directed $W_0$-header
difference (size $\ge \frac{1}{10} P_{\mathrm{unit}, i}/B$) by deleting:
(i)~cumulative initial declarations
$Z_{x, S, \tau}^{\mathrm{cum}} \cup Z_{y, S, \tau}^{\mathrm{cum}}$ (Step~6) and
later parent declarations of $x, y$ in~$\tau$;
(ii)~earlier incompatible TX issues of $x$ in~$S$
($O(m' P^{0.002} + (2^{24} C_2 / C_P)|D_{\mathrm{raw}}|)$ via Filters~1 and~2
and the issue weight tests, including the $2^6 C_2$ same-slot factor);
(iii)~colors reaching $L_g$ dyad-$g$ receipts at $y$ in~$S$ across~$D$;
(iv)~colors already used by $x$ or $y$ in $(\tau, d, \nu)$ on~$S$
($o(|D_{\mathrm{raw}}|/J^2)$ by Filters~3 and~6);
(v)~same-slot/cross-slot weight-test vetoes at $x, y$
($\le (8/C_1)|D_{\mathrm{raw}}|$) and the frozen earlier-stage miss veto and
misses ($\le (4/C_1)|D_{\mathrm{raw}}| + O(d_{\mathrm{miss}} P^{0.002} + C_3 \varepsilon |D_{\mathrm{raw}}|)$,
where $d_{\mathrm{miss}} = O(C_s a)$ is the per-transition miss cap); and
(vi)~fine-boundary bars ($O(a(1 + W_0/D_f)) = P^{1 - 0.003 + o(1)}$), roster
bars ($O(m' Q)$), monitor bars
($O(m' \cdot \#\{\text{slices}\} \cdot P^{0.5}) = P^{0.5 + o(1)}$, one monitor
cap per slot and slice), and the current departure veto ($O(C_s a)$). For $C_1$
large, $\tau, \tau_0, \varepsilon$ small, and~\eqref{eq:tm-CP},
\begin{equation}\label{eq:tm-CS}
  |C_S| \ge \frac{1}{25}\,\frac{P_{\mathrm{unit}, i}}{B}
  \qquad \text{for every } S \in \mathcal{S}_{\mathrm{ok}}(e).
\end{equation}

In Lines~\ref{line:tm-meas} and~\ref{line:tm-down}, apply the $K_f \le 16$
downstream deterministic all-set filters of Theorem~\ref{thm:tight-short-closure}
and Algorithm~\ref{alg:tms-filters} (three personal, large-set at
$r = \lceil\sqrt{m'}\rceil$, marked-block, fresh-family, and final
remote-at-entry old-family controlling smooth declarations and keys), giving
each filter~$j$ weighted deletion allowance $\frac{1}{16 K_f}$ under $\mu_e$
(plus its usual key-deletion allowance at key nodes). If all succeed,
$\bigcap_j (\Omega(e) \setminus B_j(e))$ retains $\mu_e$-mass $\ge 15/16 > 0$.

If filter~$j$ fails, finite-game backward induction yields a finite losing tree
$\mathcal{T}$ whose leaves all violate filter~$j$'s inequality and whose every
proposal node~$u$ (on~$e$) has losing child set $L_j(u) \subseteq \Omega(e)$
with $\mu_e(L_j(u)) > \frac{1}{16 K_f}$. Since
$\sum_{S \in \mathcal{S}_{\mathrm{ok}}(e)} \tilde{p}_S(e) |L_j(u) \cap C_S|/|C_S| > \frac{1}{16 K_f}$,
let $S^*(u) \in \mathcal{S}_{\mathrm{ok}}(e)$ be least with
$|L_j(u) \cap C_S| > \frac{1}{16 K_f}|C_S|$, and prune $\mathcal{T}$ at~$u$ to
$L_j(u) \cap C_{S^*(u)}$ (size
$\ge \frac{1}{400 K_f} P_{S^*(u)}/B = \Theta(P_{S^*(u)}/B)$
by~\eqref{eq:tm-CS}). In the pruned tree $\mathcal{T}'$:
\begin{itemize}
  \item Each proposal node~$u$ is a single-slice choice on $S^*(u)$, determined
    by the history at~$u$ and~$\mathcal{T}$ (hence $\mathcal{F}_u$-measurable),
    so Lemmas~\ref{lem:tight-simul-reweight}(2) and~\ref{lem:adv-reweight}
    apply verbatim with
    $q_V(c) = O(K_f B / (\delta_h P_{S^*(u)})) = O(B / P_{S^*(u)})$
    ($K_f \le 16$).
  \item Every leaf of $\mathcal{T}'$ is a leaf of $\mathcal{T}$ and obeys
    Table~\ref{tab:tight-mw-filters}, single-dyad locking
    (Theorem~\ref{thm:tight-tiled-sched}(2)), and all pathwise per-slice color,
    receipt, and declaration invariants.
  \item \emph{Movement payments} (Lemma~\ref{lem:tight-visiting-gates},
    Theorem~\ref{thm:tight-accel-periods}): on a dyad-$g$ proposal
    $e = (x, y)$ assigned to $S = S^*(u)$, the first-leg payment is
    $O(U_{y, S, D}/(F_g P_S))$ ($\sum_c q_U(c) = 1$ avoids any $K_f/\delta_h$
    factor); by Filter~4, at most
    $(2^{18} C_{\mathrm{rx}}/C_P) g 2^{2g} P_S$ such proposals hit
    $(y, S, g, D)$ per leaf, totaling
    $O((C_{\mathrm{rx}}/C_P)\sum_{g \in E_0} g 2^{2g}/F_g) U_{y, S, D} = O((C_{\mathrm{rx}}/C_P) U_{y, S, D})$
    per $(y, S, D)$. The second-leg payment on $x' \to y$ is
    $O(U_{x', S, D}/P_S)$ (via the per-period cap $L_f$ across earlier
    transmitting children of $y$ in~$c$ during~$D$, giving
    $\sum_\ell p_\ell/M_\ell \le (1 + \sum_f L_f/F_f)/P_S = O(1/P_S)$); by
    Filter~1, at most $(193/C_P) P_S$ proposals hit $(x', S, D)$, totaling
    $O(U_{x', S, D}/C_P)$.
  \item \emph{Ties ($g = 1$)} behave identically: $T_S$ advances by $1 \ge g$
    per period, a transmitter acts at most once per period, $L_1 = 4 C_1^{\mathrm{rec}}$
    with receiver count $O(p 2^2/(K_* B))$, and name order selects the
    transmitter while the directed $W_0$-header difference restricts $c$ to
    colors assigning it `TX' and the opponent `RX'.
\end{itemize}

\paragraph{Step~5: Slot-offset-free sparse arm lists.}
As in Theorem~\ref{thm:tight-accel-periods}, partition $\{0, \dots, m' - 1\}$
for each slice~$S$ into periods~$D$ by attaching each maximal idle run to the
\emph{following} active period, plus a final empty period for any trailing idle
suffix. Let $\tau_{\mathrm{start}}(D) \le \tau_{\mathrm{end}}(D)$ be the first
and last active slots of a nonempty period~$D$, with active length
$L_D := \tau_{\mathrm{end}}(D) - \tau_{\mathrm{start}}(D) + 1 \le K_*/k_i$
(allowing a truncated last period), and let $D^+$ be the next period of~$S$.
Since $L_g = C_1^{\mathrm{rec}} g 2^{2g}$ holds \emph{per active period},
Lemmas~\ref{lem:tight-path-weight} and~\ref{lem:tight-visiting-menus} give
reverse-address log tree size $D_0 \le 2^{O(C_T(m + G))}$ (absolute constant,
no $\log K_*$ factor) and $O(C_T(m + G))$ physical steps per member-to-actor
path.

In~\eqref{eq:tight-ap-tags}, keep steps~1 and~2, setting each arm~$\alpha$'s
tracking start slot to
\[
  \tau_{\mathrm{reg}}(\alpha) :=
  \begin{cases}
    \tau_{\mathrm{form}} & \text{if $\alpha$ is active at block formation $\tau_{\mathrm{form}}$,}\\
    \tau_{\mathrm{birth}}(\alpha) + 1 & \text{if $\alpha$ is born in this lifetime at $\tau_{\mathrm{birth}}(\alpha) \ge \tau_{\mathrm{form}}$}
  \end{cases}
\]
(during $\tau_{\mathrm{birth}}$, $\alpha$ is covered by the speculative
personal list and $B^2 V_y$, entering the observed roster at
$\tau_{\mathrm{birth}} + 1$). At $\tau_{\mathrm{reg}}(\alpha)$'s tag
checkpoint, decoding $c(\alpha)$ from the $\le Q$ observed roster colors fixes
$S = S(c(\alpha))$ and its periods. Let $D_{\mathrm{first}}(\alpha)$ and
$D_{\mathrm{last}}(\alpha)$ be the periods of~$S$ containing
$\tau_{\mathrm{reg}}(\alpha)$ and $\tau_{\mathrm{score}}(\alpha)$. In step~3,
omit \emph{all} fine-slot change indices inside periods:
\begin{itemize}
  \item For each nonempty $D$ from $D_{\mathrm{first}}(\alpha)$ to
    $D_{\mathrm{last}}(\alpha)$, record only the count
    $k_D(\alpha) \in \{0, 1, 2\}$ of actual actor changes of~$\alpha$ in~$D$
    ($2$ bits/period): in $D_{\mathrm{first}}(\alpha)$, count changes at slots
    $\ge \tau_{\mathrm{reg}}(\alpha)$; in $D_{\mathrm{last}}(\alpha)$, count
    changes strictly before $\alpha$'s scoring proposal (so
    $k_{D_{\mathrm{last}}}(\alpha) \in \{0, 1\}$, and $= 0$ if $\alpha$ enters
    at a receiver, since after $y_0 \to x_1$ the winner $x_1$ has spent its
    unique issue in $D_{\mathrm{last}}$); if
    $D_{\mathrm{first}}(\alpha) = D_{\mathrm{last}}(\alpha)$, record the single
    count $k_D(\alpha) \in \{0, 1\}$ on slots $\ge \tau_{\mathrm{reg}}(\alpha)$
    strictly before the score; the final empty period has $k_D(\alpha) = 0$
    implicitly.
  \item For each counted transmitting change (direction follows $\alpha$'s
    entry role since roles alternate $\mathrm{TX} \to \mathrm{RX} \to \mathrm{TX}$),
    record its observed dyad $g \in E_0$ in unary ($g$ bits).
  \item Keep the singleton/multiple, near/far (defined in Step~7), and
    near-level/parent tags as before.
\end{itemize}
With at most $m + 2G + 1$ active periods per slice and transmitted dyads along
an arm summing to $O(C_T(m + G))$ (Lemma~\ref{lem:tight-path-weight}), the tag
length excluding parent indices is
\begin{equation}\label{eq:tm-tags}
  O\bigl(s\log(2m') + b\log(2 s Q m') + b\,C_T(m + G)\bigr)
\end{equation}
nats (leading constant $c_7$ from~\eqref{eq:tight-ap-tags}), removing the
$b((m + G)/L)\log(2m')$ factor entirely.

\paragraph{Step~6: Cumulative initial declarations and cleanup-skipped cuts.}
For each vertex~$v$, slice~$S$, and active slot
$\tau \in [\tau_{\mathrm{start}}(D), \tau_{\mathrm{end}}(D)]$ of a nonempty
period~$D$ ($R_{v, c, D}, R_{v, S, D}, U_{v, S, D}$ as in
Theorem~\ref{thm:tight-accel-periods}), run the smooth posterior declaration
map $[(P_S h_c - \theta_\tau h)/(\theta_\tau(h + \varepsilon_{\mathrm{sm}}))]_0^1$
of Lemma~\ref{lem:tight-smooth-decl}
($h_c = \Exp[R_{v, c, D} \mid \mathcal{F}_{t_v(\tau)}]$,
$h = \Exp[R_{v, S, D} \mid \mathcal{F}_{t_v(\tau)}]$) at $v$'s
initial-declaration cut $t_v(\tau)$ with $\theta_\tau := 2\kappa$ for
$\tau = \tau_{\mathrm{start}}(D)$ and $\theta_\tau := 2\kappa L_D$ for
$\tau \in D \setminus \{\tau_{\mathrm{start}}(D)\}$, yielding
$Z_{v, S, \tau} \subseteq S$ and
$\mathrm{pass}_{v, S, c}(\tau) := \{c \notin Z_{v, S, \tau}\}$. Positive
omission probability requires $P_S h_c > \theta_\tau h$, so
$|Z_{v, S, \tau}| < P_S/\theta_\tau$; as $\varepsilon_{\mathrm{sm}} \downarrow 0$,
every $c$ with $P_S h_c > 2\theta_\tau h$ is omitted with certainty (so
$P_S h_c \le 4\kappa h$ on $\mathrm{pass}_v(\tau_{\mathrm{start}}(D))$,
$P_S h_c \le 4\kappa L_D h$ on $\mathrm{pass}_v(\tau)$ for internal
$\tau \in D$, and $h = 0$ forces $R_{v, c, D} = 0$ on all positive
continuations). Feed slot~$\tau$'s appointment test the \emph{cumulative
initial declaration}
\begin{equation}\label{eq:tm-Zcum}
  Z_{v, S, \tau}^{\mathrm{cum}} := \bigcup_{\tau' = \tau_{\mathrm{start}}(D)}^{\tau} Z_{v, S, \tau'}.
\end{equation}
This set is fixed before slot~$\tau$'s appointment keys and has size
\[
  \bigl|Z_{v, S, \tau}^{\mathrm{cum}}\bigr|
  \le \frac{P_S}{2\kappa} + (L_D - 1)\frac{P_S}{2\kappa L_D}
  = \frac{P_S}{\kappa} - \frac{P_S}{2\kappa L_D}
  < \frac{P_S}{\kappa},
\]
giving density $< 1/\kappa < \tau_0/4$ (Lemma~\ref{lem:tight-visiting-menus})
and resetting at $D^+$. Thus any $c$ offered at~$v$ in~$S$ during $\tau \in D$
satisfies $c \notin Z_{v, S, \tau'}$ for all
$\tau' \in [\tau_{\mathrm{start}}(D), \tau]$.

To prevent cleanup jumps from leaving persisted gates unchecked, whenever an
already-admitted actor~$v$ crosses $t_v(\tau')$ for an active slot $\tau' \in D$
during a cleanup, $v$ still executes $Z_{v, S, \tau'}$ at $t_v(\tau')$ in
increasing cutoff order after restoring displacement
(Lemma~\ref{lem:tight-obs-order}), retains it in $Z_{v, S, \tau}^{\mathrm{cum}}$
for later $\tau \in D$, and retains the omitted-date bitmap of
$Z_{v, S, \tau'}^{\mathrm{cum}}$ for~$\tau'$ (so if the cleanup halts
inside~$\tau'$, remaining proposals of~$v$ in~$\tau'$ still divert densely hit
opposite half-domains; if it ends strictly past~$\tau'$, the bitmap goes
unused). Likewise, if an admitted~$v$ crosses a level-$i$ parent~$P$'s
later-declaration cutoff, $v$ executes $P$'s later-declaration set and retains
its omitted-date bitmap for the rest of that slot. In a multi-round cleanup,
emitting $Z_{v, S, \tau'}$ before departure at $L_{\mathrm{dep}} > t_v(\tau')$
is harmless ($v$ never acts again in this stage), while departing at
$L_{\mathrm{dep}} < t_v(\tau')$ skips execution with
$\ind_{\mathrm{pass}_v(\tau')} = 0$. Any $v$ not admitted before~$\tau'$ is
absent from $\tau'$'s entry roster, so no positive label registers
$\mathrm{pass}_v(\tau')$. Restored displacement preserves
$|\operatorname{rank}(\min A) - \operatorname{rank}(v)| = O(J(m'+1)^3) \ll X^{0.42}$,
so the tag checkpoint precedes $t_v(\tau')$.

\paragraph{Step~7: Gate lifecycle, $R_{v, S, D}$ transitions, and score rules.}
Before each decision, each tracked arm~$\alpha$ of label~$\ell$ has a known
remaining-change count $r_D(\alpha) \in \{0, 1, 2\}$, equal to $k_D(\alpha)$
minus the number of observed changes of~$\alpha$ in~$D$ so far.
A gate registered for~$\alpha$ at actor~$v$ and slot $\tau_0 \in D$ (slice~$S$,
color~$c$) is $F_g P_S R_{v, c, D} \ind_{\mathrm{pass}_v(\tau_0)}$ if $v$ is a
transmitter ($g$ being $\alpha$'s tagged transmitting dyad in~$D$) and
$P_S R_{v, c, D} \ind_{\mathrm{pass}_v(\tau_0)}$ if $v$ is a receiver; for a
post-parent gate at parent~$P$ of a near singleton in~$\tau$,
$\mathrm{pass}_v(\tau, P)$ denotes the level-$i$ later test
$P R_{v, c, D} \le 2 P^{e_i} R_{v, S, D}$ (Theorem~\ref{thm:tight-accel-periods}).
Table~\ref{tab:tight-gate-lifecycle} specifies the protocol at
$\tau_{\mathrm{form}}$ and each boundary $\tau \to \tau + 1$ in the block's
unchanged lifetime (birth and score slots are separated, whereas
$\tau_{\mathrm{form}} = \tau_{\mathrm{score}}$,
$\tau_{\mathrm{birth}} + 1 = \tau_{\mathrm{score}}$, and
$\tau_{\mathrm{score}} + 1 = \tau_{\mathrm{score}}'$ are allowed).

\begin{table}[htbp]
\centering
\caption{Slot-boundary and post-parent gate-lifecycle protocol for a block
$\ell$ and tracked arm~$\alpha$ in period~$D$ of slice~$S$. Rows are applied in
order at each transition $\tau \to \tau + 1$ (and at $\tau_{\mathrm{form}}$).}
\label{tab:tight-gate-lifecycle}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\linewidth}{@{}r >{\raggedright\arraybackslash\hsize=0.72\hsize}X >{\raggedright\arraybackslash\hsize=1.08\hsize}X >{\raggedright\arraybackslash\hsize=1.20\hsize}X@{}}
\toprule
\# & Event & Multiplier $\lambda$ and $R_{v, S, D}$ update & Gate update for $\alpha$ \\
\midrule
1 & Start of boundary (always) &
  Drop $\lambda_\tau$ (if $> 1$) to $1$ first. Drop any post-parent gate $\mathrm{pass}_v(\tau, P)$ from $\tau$. &
  Drop $\alpha$'s gate if $r_D(\alpha) = 0$ or $\alpha$ ended at $\tau$. \\
\addlinespace[3pt]
2 & Same period ($\tau, \tau+1 \in D$): idle $\to$ idle or idle $\to \tau_{\mathrm{start}}(D)$ &
  Keep $R_{v, S, D}$. &
  No gate while $\tau + 1$ is idle; proceed to active rule if $\tau + 1 = \tau_{\mathrm{start}}(D)$. \\
\addlinespace[3pt]
3 & Same period, internal active ($\tau_{\mathrm{start}}(D) \le \tau < \tau_{\mathrm{end}}(D)$) &
  Drop unneeded speculative $U_{x', S, D}$; drop $R_{v_{\mathrm{new}}, S, D^+}$ (keeping $R_{v_{\mathrm{new}}, S, D}$; if $\tau = \tau_{\mathrm{birth}}(\alpha)$, retain $R_{v_{\mathrm{new}}, S, D}$ from slot-$\tau$ birth addition $U_{v_{\mathrm{new}}, S, D}$); drop $R_{v_{\mathrm{old}}, S, D}$ if $v_{\mathrm{new}} \ne v_{\mathrm{old}}$ (unless needed by another arm). &
  If $x_0 \to y_0$ occurred since the last gate registration \emph{for $\alpha$} and $r_D(\alpha) = 1$, \emph{keep} $x_0$'s separate gate $F_g P_S R_{x_0, c, D} \ind_{\mathrm{pass}_{x_0}(\tau_0)}$ (even after dropping $R_{x_0, S, D}$) until the next reset or $r_D(\alpha) = 0$. \\
\addlinespace[3pt]
4 & End of period ($\tau = \tau_{\mathrm{end}}(D)$, entering $D^+$) &
  Drop speculative $U_{x', S, D}$. If $\alpha$ moved or was newly born in $\tau$, keep $R_{v_{\mathrm{new}}, S, D^+}$ from its slot-$\tau$ addition $U_{v_{\mathrm{new}}, S, D}$ and drop $R_{v_{\mathrm{new}}, S, D}$. If already tracked and stationary in $\tau$, run the asynchronous stopping comparison $R_{v, S, D} \to R_{v, S, D^+}$ and drop $R_{v, S, D}$. &
  Drop all gates for $D$. \\
\addlinespace[3pt]
5 & $\tau + 1$ is a far-singleton or multiple-score slot ($\lambda_{\tau+1} > 1$) &
  Multiply $M_\ell$ by $\lambda_{\tau+1}$ (after the $R$ update above). &
  Drop \emph{all} gates (incl.\ persisted gates); defer gate registration to the first $\lambda = 1$ slot after the $\lambda > 1$ run. \\
\addlinespace[3pt]
6 & $\lambda_{\tau+1} = 1$ and $\tau + 1 \in \{\tau_{\mathrm{form}}, \tau_{\mathrm{score}} + 1\}$ &
  Already updated above. &
  Drop remaining old gates; for every active tracked arm $\alpha$ with $r_D(\alpha) \ge 1$ ($S$ active at $\tau+1$), register $\mathrm{pass}_v(\tau+1)$ at its current actor $v$ (threshold $4\kappa$ if $\tau+1 = \tau_{\mathrm{start}}(D)$, else $4\kappa L_D$). \\
\addlinespace[3pt]
7 & $\lambda_{\tau+1} = 1$, $\tau + 1 \notin \{\tau_{\mathrm{form}}, \tau_{\mathrm{score}} + 1\}$ &
  Already updated above. &
  If $\tau+1 = \tau_{\mathrm{start}}(D)$ and $k_D(\alpha) \ge 1$, register $\mathrm{pass}_v(\tau+1)$ ($4\kappa$). If $\tau+1 = \tau_{\mathrm{birth}}(\alpha)+1$, $S$ active, and $r_D(\alpha) \ge 1$, register $\mathrm{pass}_v(\tau+1)$ ($4\kappa$ if $\tau+1 = \tau_{\mathrm{start}}(D)$, else $4\kappa L_D$). Leave all other active arms' gates untouched (cost~$0$). \\
\addlinespace[3pt]
8 & Inside a near-singleton slot $\tau$ at designated parent $P$ (level~$i$) &
  --- &
  Drop all gates before $P$'s keys; after $P$'s keys, for every active tracked arm $\alpha$ ($S$ active) with $r_D(\alpha) \ge 1$, register $\mathrm{pass}_v(\tau, P)$ at its current actor $v$. (If $P$ starts immediately at $s_\tau$ with no prior proposals, skip registering at $s_\tau$ and drop before $P$'s keys.) \\
\bottomrule
\end{tabularx}
\end{table}

We check the five proposal-level and coarsening invariants alongside
Table~\ref{tab:tight-gate-lifecycle}:
\begin{itemize}
  \item \emph{Dyad matching and `tx'/`rx' wins.} At transmitter $x_0$ with
    $r_D(\alpha) \ge 1$ and tagged dyad~$g$, $\ell$ requests an addition on
    $x_0 \to y_0$ on answer~$c$ \emph{only} if the observed dyad equals~$g$
    (else $p_\ell = 0$ on~$c$, as $x_0$ issues~$c$ at most once in~$D$). Request
    $U_{y_0, S, D}$ before the microinterval vote resolves; if
    $r_D(\alpha) = 2$, request $U_{x', S, D}$ on later receipts $x' \to y_0$
    only \emph{after} $y_0$ wins (`rx' win), stopping once some $x_1$ wins
    (`tx' win) or if $x_0 \to y_0$ was a `tx' win ($p_\ell = 0$). Once
    $x_0 \to y_0$ occurs, $\mathrm{pass}_{x_0}(\tau_0) = 1$ is permanent and
    $R_{x_0, c, D}$ covers all of~$D$, so $x_0$'s persisted gate stays valid
    across internal boundaries of~$D$ for later $x' \to y_0$ until a reset
    (which registers $\mathrm{pass}_{y_0}$). Conversely, if $y_0$ puts
    $c \in Z_{y_0, S, \tau'}$ at a reset, then
    $c \in Z_{y_0, S, \tau''}^{\mathrm{cum}}$ for all remaining $\tau'' \in D$,
    so $y_0$ cannot receive~$c$ again and $p_\ell = 0$.
  \item \emph{Near vs.\ far singletons.} As in
    Lemma~\ref{lem:tight-visiting-scores}, a singleton-score slot
    $\tau_{\mathrm{score}}$ is \emph{near} iff some continuing tracked arm
    \emph{requested an addition} on an actual proposal strictly before the score
    in the score's final date~$d$---including a speculative receipt $x' \to y_0$
    while $y_0$ remains in control and its actual move $y_0 \to x_1$ lies in a
    later slot $\tau_2 > \tau_{\mathrm{score}}$ of~$D$. This depends only on the
    realized leaf and $k_D(\alpha)$, and the terminal conflict cut preserves
    freeness and $3$-entry distinctness.
  \item \emph{Multipliers in $\lambda > 1$ slots.} On an ending arm
    ($\tau_{\mathrm{score}}(\alpha) = \tau$) at $x_0$ with $r_D(\alpha) = 1$,
    add $P^{0.29} U_{y_0, S, D}$ (multiple-score) or $U_{y_0, S, D}$ (far
    singleton). On a continuing arm ($\tau_{\mathrm{score}}(\alpha) > \tau$) at
    $x_0$, add $B^2 U_{y_0, S, D}$ if $r_D(\alpha) = 2$ (even if $y_0 \to x_1$
    is in a later slot of~$D$), and $U_{y_0, S, D}$ (not $P^{0.29} U_{y_0, S, D}$,
    preserving~\eqref{eq:tight-ms-phys}) if $r_D(\alpha) = 1$---including when
    $D = D_{\mathrm{last}}(\alpha)$ with $\tau_{\mathrm{score}}(\alpha) > \tau$.
    On a continuing arm at $y_0$ with $r_D(\alpha) = 1$, add $U_{x', S, D}$ on
    each receipt $x' \to y_0$ (covered by $B^2 R_{y_0, S, D}$ or
    $\lambda R_{y_0, S, D}$).
  \item \emph{Mixed gate origins.} On $x' \to y_0$ in $\tau \in D$ with
    $\lambda = 1$, partition requesting labels by gate origin ($y_0$, or an
    earlier actual transmitting child~$z$ of $y_0$ in~$c$ during~$D$ of observed
    dyad~$f$, possibly from $\tau' < \tau$, even when labels use distinct
    origins). Pathwise disjointness gives $\sum p_\ell \le R_{\mathrm{origin}, c, D}$
    per origin, and at most $L_f$ such~$z$ occur in~$D$, yielding
    $\sum_\ell p_\ell / M_\ell \le (1 + \sum_f L_f / F_f)/P_S = O(1/P_S)$.
  \item \emph{First-account coarsening~\eqref{eq:tight-ms-coarse}.} Between
    updates, each gate is a fixed nonnegative terminal random variable:
    persisting and deleting it cost~$0$, reusing it spends only
    $d(q_\ell(c), q_{M_\ell}(c))$ per proposal without consuming it, and
    restoring $D_A$ from $1$ to $B^{12}$ increases $M_\ell$ by at most a factor
    $B^{12}$ even with persisted gates present. In the level-$i$ copy
    of~\eqref{eq:tight-ms-coarse}, omit parent indices on near singletons of
    levels $j \ne i$ and do not drop or reset gates at~$P$ or
    $\tau_{\mathrm{score}} + 1$ for them; in particular, if $\tau$ is a near
    singleton of level $j \ne i$ whose designated parent~$P$ starts immediately
    at $s_\tau$ (including $j = 1$ or the first parent of level $2$ or $3$), the
    level-$i$ copy omits~$P$ and runs Rows~6 and~7 of
    Table~\ref{tab:tight-gate-lifecycle} at $s_\tau$ normally (covering
    $\tau_{\mathrm{form}}, \tau_{\mathrm{score}}' + 1, \tau_{\mathrm{start}}(D), \tau_{\mathrm{birth}}(\alpha) + 1$).
    Existing $\mathrm{pass}_v(\tau_0)$ gates stay valid via
    $Z_{v, S, \tau}^{\mathrm{cum}}$, and extra later-parent vetoes only shrink
    menus.
\end{itemize}

Charge gate registrations via Lemma~\ref{lem:tight-post-mask-gate}. Each label
tracks at most $b \le 2 m' Q s$ arms ($s \le (m')^2 = P^{o(1)}$,
$L_D \le K_* = P^{o(1)}$) with $R_{v, S, D} \le M_\ell$ for every tracked entry,
and for $M_0 > 0$, $a_\alpha \ge 0$, $0 \le R_\alpha \le M_0$,
\begin{equation}\label{eq:tm-wratio}
  \ln\frac{M_0 + \sum_\alpha a_\alpha R_\alpha}{M_0}
  \le \ln\Bigl(1 + \sum_\alpha a_\alpha\Bigr)
  \le \sum_\alpha \ln(1 + a_\alpha).
\end{equation}
Thus: at $\tau_{\mathrm{form}}$ ($\le 2s$ blocks), each pays
$\ln(1 + 4\kappa K_* \cdot 2 m' Q s F_G) = O(J)$, totaling $O(J)s$; at
$\tau_{\mathrm{birth}} + 1$ and $\tau_{\mathrm{score}} + 1$ ($\le 2b$ slots
total), each pays $\ln(1 + 8\kappa K_* m' Q s F_G) \le (6 C_F \delta + o(1))\ln P$,
totaling $(12 C_F \delta + o(1))(\ln P) b$; at non-event $\tau_{\mathrm{start}}(D)$
slots (only arms with $k_D(\alpha) \ge 1$), \eqref{eq:tm-wratio} with
$a_\alpha = 4\kappa F_{g_\alpha}$ (or $4\kappa$ for receivers) gives
$\sum_\alpha O(\log\kappa + C_F(1 + g_\alpha))$ (even when arms share~$v$; if
$\tau + 1$ is both $\tau_{\mathrm{birth}}(\alpha_2) + 1$ and
$\tau_{\mathrm{start}}(D)$ for $\alpha_1$, use
$(M_0 + A + B)/M_0 \le (1 + A/M_0)(1 + B/M_0)$), totaling
$O((C_F + \log\kappa) C_T (m + G)) b$; and at level-$i$ post-key registration
$\mathrm{pass}_v(\tau, P)$, since $P_S \le P$,
$\ln(1 + 4 m' Q s F_G P^{e_i}) \le (e_i + 6 C_F \delta + o(1))\ln P \le 2 e_i \ln P$.

\paragraph{Step~8: Constant-$\sigma$ exponent audit and closing the grids.}
Table~\ref{tab:tight-const-sigma} audits every estimate in
Sections~\ref{sec:tight-appointments}--\ref{sec:tight-active-periods} involving
$2^{O(G)}, K_0, L_g, F_g$ via~\eqref{eq:tm-base-delta} and Step~1
($K_*, m', \#\{\text{slices}\}, P/P_{\mathrm{unit}, i} = P^{o(1)}$). Covering
all $1 \le g \le G$ in one tiled pool avoids any $mQ/J$ sub-pool term.

\begin{table}[htbp]
\centering
\caption{Constant-$\sigma$ exponent audit for Theorem~\ref{thm:tight-small-arb}
under~\eqref{eq:tm-base-delta} and Step~1 (all satisfied for
$C_F = 12$ and $\delta \le 10^{-3000}$, with $b_\circ = b_1 + b_2 + b_3$ and
$e_1 = 10^{-180}$).}\label{tab:tight-const-sigma}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\linewidth}{@{} >{\raggedright\arraybackslash\hsize=0.80\hsize}X >{\raggedright\arraybackslash\hsize=1.35\hsize}X >{\raggedright\arraybackslash\hsize=0.85\hsize}X @{}}
\toprule
Component & Bound under constant $C_0, \sigma$ & Required margin \\
\midrule
Long procedure (Lem.~\ref{lem:tight-long-grid}) &
  $W_0/D = J_0^9/\sigma = O(J^9)$, $N_B \le X^{0.032}$, $\pi n_B = T\sigma J_0^{-8} \gg J$, $n_B L = O(a\sigma X^{0.16}) = o(a\pi q)$, $J^2 s_* = o(W_0)$ &
  Absorbed by $X_0$ \\
\addlinespace[3pt]
Upper short pool (Lem.~\ref{lem:tight-upper-short}) &
  $G < 2\delta J < g_0$; budget $O(C_P^{\mathrm{up}} C_0 a q \sigma) = O(aq)$; $p_{\min} \gg X^{0.46}$, $an' \le X^{0.06}$, $M = X^{0.05}$ &
  $\delta < 1/200$ \\
\addlinespace[3pt]
Microinterval \& strips (Lem.~\ref{lem:tight-short-rights}) &
  Length $h/(K_* B K_0) \ge X^{0.5 - b_\circ/2 - 5\delta - o(1)} \gg X^{0.44}$; micro strip $a X^{0.44 + b_\circ/2 + 10\delta + o(1)} = o(aq)$; fine strip $a X^{0.5 - 0.0015 + 5\delta + o(1)} = o(aq)$ &
  $10\delta < 0.059$, $5\delta < 0.0015$ \\
\addlinespace[3pt]
Personal list (Lem.~\ref{lem:tight-short-rights}) &
  $O(m'^2(Q + a B K_0 + a D_f 2^{2G})) \le P^{0.003 + 11\delta + o(1)} \le B^5$ &
  $11\delta < 5 b_\circ - 0.003$ \\
\addlinespace[3pt]
Birth additions (Sec.~\ref{subsec:tms-twice}) &
  $P^{1 + 11\delta}$ receiver proposals and $\sum V_y \le P^{b_\circ + 11\delta} s$ give $P^{-6 b_\circ + 11\delta}$, $P^{-3 b_\circ + 22\delta}$, $P^{-b_\circ + 11\delta}$ &
  $11\delta < b_\circ$ \\
\addlinespace[3pt]
Low-prob \& fresh family (Secs.~\ref{subsec:tms-queries}--\ref{subsec:tms-fresh}) &
  $P^{b_\circ + 11\delta - 0.01 + o(1)} = o(1)$; fresh $V_y$: $P^{-10 b_\circ + 22\delta + o(1)} = o(1)$; query: $P^{-0.75 + 16 b_\circ + 33\delta + o(1)} = o(1)$ (incl.\ extra $B$ factor in Sec.~\ref{subsec:tms-queries}) &
  $11\delta < 0.01 - b_\circ$, $16 b_\circ + 33\delta < 0.75$ \\
\addlinespace[3pt]
Scalar \& physical queries~\eqref{eq:tight-ms-phys} &
  Scalar: $P^{-b_\circ + 11\delta + o(1)} = o(1)$; same-microinterval~\eqref{eq:tight-ms-phys}: $P^{-0.04 + 4 b_\circ + 33\delta + o(1)} = o(1)$ &
  $33\delta < 0.04 - 4 b_\circ$ \\
\addlinespace[3pt]
Near-singleton key query (Sec.~\ref{subsec:tms-near}) &
  $1 + \sum_{g \le G} L_g \le P^{11\delta}$ gives $A_i P^{11\delta - b_i/10 + o(1)}\Exp[s]$ and triple fraction $P^{11\delta} U_i^{-0.2} \to 0$ &
  $11\delta < b_1/10 = 10^{-81}$ \\
\addlinespace[3pt]
Near-singleton later gate (Sec.~\ref{subsec:tms-denoms}) &
  $\sum_{k < i} b_k + e_i + 6 C_F \delta + o(1) < 2 e_i$ ($i = 1, 2, 3$) &
  $6 C_F \delta < e_1/100$ (tightest) \\
\addlinespace[3pt]
Omitted-date palettes (Lem.~\ref{lem:tight-omitted-dates}) &
  Incidences/date $\le P^{1 + 11\delta}/B$; $D M / p_{\mathrm{part}} \le A^4 P^{11\delta - \frac{2}{3} f + o(1)}$ for $f \in \{b_1/5, e_1, e_2, e_3\}$ &
  $11\delta < \frac{2}{3} e_1 - 4\cdot 10^{-9} e_1$, $11\delta < \frac{2}{15} b_1$ \\
\addlinespace[3pt]
Accounts~\eqref{eq:tight-ms-rest}--\eqref{eq:tight-ms-coarse} &
  \eqref{eq:tight-ms-rest} log count $O(C_T(m+G)) + o(J)$; \eqref{eq:tight-ms-accounts}--\eqref{eq:tight-ms-coarse} give $E_{\mathrm{aux}}/\ln P \le C_\eta(a+1)\Exp[s] + [\eta + O(A_{\mathrm{acc}}(1/C_0 + \delta) + 12 C_F \delta) + o(1)]\Exp[b]$, amplified by $\le 8000 b_\circ / b_1^2$ &
  $8000(b_\circ/b_1^2)(A_{\mathrm{acc}}(1/C_0+\delta) + 12 C_F \delta) < \eta'$ \\
\bottomrule
\end{tabularx}
\end{table}

Above, $A_{\mathrm{acc}} := (C_F + \log\kappa + C_{\mathrm{rx}})C_T$ and solving
\eqref{eq:tight-ms-accounts} and~\eqref{eq:tight-ms-coarse} amplifies by at most
$(1 + (12 b_\circ + o(1))(20 + \sum_{i=1}^3 25/b_i)) / (0.039 b_1) \le 8000 b_\circ / b_1^2$.
For any $C_F \ge 1$, $A_{\mathrm{acc}} \ge 0$, and $\eta' > 0$, choosing
$C_0 = \sigma = 2^{k_0}$ sufficiently large per Step~1(7) ensures
$\delta = 2^{-3 k_0} \le 10^{-3000}$, $6 C_F \delta < e_1/100$, and the
last-row margin~$< \eta'$; since $10^{-3} < b_\circ < 1.1 \times 10^{-3}$ and
$e_1 = 10^{-180} \ll b_1^2$, every margin in Table~\ref{tab:tight-const-sigma}
(plus Lemma~\ref{lem:tight-nested-tables}'s three separation bounds) holds
strictly.
Theorems~\ref{thm:tight-accel-periods} and~\ref{thm:tight-short-closure} (for
$s \le (m')^2$ and $s > (m')^2$ with $r = \lceil\sqrt{m'}\rceil$,
$t_{\mathrm{lo}} = 1$, $\gamma_{\mathrm{sg}} := 1/16$,
$C_{\mathrm{cut}}^{\mathrm{ro}} = 256$) and Algorithm~\ref{alg:tsg-cascade} then
yield a small-gap procedure $\mathcal{A}_{\mathrm{in}}$ with
$L_s^{\mathrm{tot}} = O(C_s a)$ and palette $C_{\mathrm{in}} = O(aq)$ across
$\lambda < g_0$. We check~\textup{(S1)--(S4)} of
Theorem~\ref{thm:tight-large-gap} with $\gamma_{\mathrm{out}} := 1/16$,
$M_0 := 2$, and $R_{\mathrm{out}} = 1 + 2\Z$:~\textup{(S1)} $\mathcal{A}_{\mathrm{in}}$
colors every copy with $0 \le \lambda < g_0$ on disjoint palettes preserving
global forests on non-failing runs;~\textup{(S2)} the $t_{\mathrm{lo}} = 1$
lower-pool roster cuts (two slot parities) and long-stage block cuts lie on
pairwise disjoint even ranks in $2\Z = \Z \setminus R_{\mathrm{out}}$
($m_{\mathrm{cut}} = 1$), using no unrevealed outer-gap labels and preserving
cleanup termination (Theorem~\ref{thm:tight-short-closure}(3),
Lemma~\ref{lem:tight-obs-order});~\textup{(S3)}
$\gamma_{\mathrm{in}} = \gamma_{\mathrm{sg}} = 1/16$ and $\eta_{\mathrm{in}} = 0$
give $2(\gamma_{\mathrm{out}} + \gamma_{\mathrm{in}}) + \eta_{\mathrm{in}} = 1/4 < 1/2$;
and~\textup{(S4)} every short-stage filter (including the final filter selecting
smooth declarations, monitors, and keys) is deterministic online against
arbitrary external play, while the $2 k_L$ long-stage parity instances use fixed
chance nodes failing with total probability
$p_{\mathrm{fail}}^{\mathrm{in}} = 2^{-\Omega(X)} < 3/4$ (so any joint fixed
point of Lemma~\ref{lem:tight-simul-reweight}(2) preserves all
$\mathcal{A}_{\mathrm{in}}$ guarantees). Theorem~\ref{thm:tight-large-gap}(4)
completes the proof.
\end{proof}

\subsection{Uniform optimal order across all arboricities}
\label{subsec:tm-uniform}

\begin{theorem}[Uniform tight adaptive competitive ratio]\label{thm:tight-uniform}
There is an advice-free deterministic online forest-partitioning algorithm (with
arbitrary computation, using one color on every nonempty forest) that uses
\begin{equation}\label{eq:tm-uniform}
  O(\alpha q) = O\!\left(\alpha\sqrt{\frac{\log n}{\log\log n}}\right)
\end{equation}
colors on every nonempty adaptive loopless multigraph stream on $n \ge 2$
vertices with arboricity $\alpha \ge 2$, with an absolute implied constant.
\end{theorem}

\begin{proof}
Replace $2 \le a \le A(J)$ in Theorem~\ref{thm:tight-small-arb} by
$2 \le a \le X^{\delta_1}$ for a fixed $\delta_1 = 10^{-m_1}$ ($m_1 \ge 300$,
chosen below to absorb $c_7, c_{12}$); note that our lower pool uses
Theorem~\ref{thm:tight-short-closure} with no short-cycle girth test (which
would need $Y \log_2 a = o(J)$). Since $J - 2 < \log_2 X \le J - 1$ and
$\log_2 P \ge \frac{4}{9} J$, we have
$X^{1/2 - o(1)} \le P \le X^{1/2 + \delta_1 + o(1)} \le X$,
$\log_2 P = \Theta(J)$, and $a \le X^{\delta_1} \le P^{3\delta_1}$; also
$Q = \lceil C_q C_s a\rceil \le P^{3\delta_1}$ for $X \ge X_0$ without
circularity, as $\log_2 Q = \log_2 a + O_{C_q, C_s}(1)$ is absorbed once
$\frac{9}{4} < 3$. Meanwhile
$K_*, m', \#\{\text{slices}\}, P/P_{\mathrm{unit}, i}, G, m, \ln N$ do not
depend on~$a$ and stay $P^{o(1)}$ (or obey~\eqref{eq:tm-base-delta}).

For the outer-gap exponents of
Sections~\ref{sec:tight-subdiv}--\ref{sec:tight-large-gap}, set
$\tau_{\mathrm{sub}} := 2\times 10^{-9}$,
$\beta_{\mathrm{sub}} := 2\times 10^{-12}$,
$\zeta_{\mathrm{sub}} := 10^{-13}$, $\xi := 2\times 10^{-14}$,
$u_{\mathrm{sub}} := 10^{-13}$, and $\nu := 10^{-7}$. Recall $\eta_{\mathrm{ts}} > 0$
defined by $3^{4 + 2\eta_{\mathrm{ts}}} = 163/2$ in Lemma~\ref{lem:adv-two-scale}.
The six-term Taylor lower bound $e^{11/10} \ge \sum_{k=0}^{5} (11/10)^k / k! = 36015101/12000000 > 3$ gives
$\ln 3 < 11/10$, and $1 - y^{-1} \le \ln y$ at $y = 163/162$ gives
$\ln(163/162) \ge 1/163$,
\[
  \eta_{\mathrm{ts}}
  = \frac{\ln(163/2)/\ln 3 - 4}{2}
  > \frac{5}{1793}
  > \frac{1}{360},
  \qquad
  \tau_{\mathrm{sub}} = 2\times 10^{-9}
  < \frac{9\times 10^{-5}\,\eta_{\mathrm{ts}}}{100}.
\]
Also $\beta_{\mathrm{sub}} = \tau_{\mathrm{sub}}/1000$,
$5 u_{\mathrm{sub}} < \beta_{\mathrm{sub}}/2$,
$\zeta_{\mathrm{sub}} < \beta_{\mathrm{sub}}/10$, and
$\xi < \min(\zeta_{\mathrm{sub}}/4, 10^{-4})$.

Fix $\delta_1 = 10^{-m_1}$ ($m_1 \ge 300$) after $b_i, e_i, \eta$ and the
absolute constants $c_7$ in~\eqref{eq:tm-tags} and $c_{12}$
in~\eqref{eq:tight-ms-rest} (independent of $C_s, C_q, C_0, \sigma, C_P$) so
that $8000(b_\circ / b_1^2)(3 c_7 + c_{12} + 6)\delta_1 < \eta'/2$, and
increase $k_0$ ($C_0 = \sigma = 2^{k_0}$) so the constant-$\sigma$ account term
is also $< \eta'/2$ and $6 C_F \delta < e_1/200$ (giving
$3\delta_1 + 6 C_F \delta < e_1/100$ and total amplified account term
$< \eta'$). Table~\ref{tab:tight-uniform-margins} checks every point where
$\log_2 a = o(J)$ entered Theorems~\ref{thm:tight-large-gap}
and~\ref{thm:tight-small-arb}; all hold strictly for $\delta_1 \le 10^{-300}$
and $\delta \le 10^{-3000}$.

\begin{table}[htbp]
\centering
\caption{Joint $(\delta, \delta_1)$ exponent audit for
Theorem~\ref{thm:tight-uniform} ($2 \le a \le X^{\delta_1}$,
$\delta_1 \le 10^{-300}$, $\delta \le 10^{-3000}$).}\label{tab:tight-uniform-margins}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\linewidth}{@{} >{\raggedright\arraybackslash\hsize=1.05\hsize}X >{\raggedright\arraybackslash\hsize=0.80\hsize}X >{\raggedright\arraybackslash\hsize=1.15\hsize}X @{}}
\toprule
Constraint & Source & Required bound \\
\midrule
Level-1 later gate $(e_1 + 3\delta_1 + 6 C_F \delta)\ln P < 2 e_1 \ln P$ &
  Thm.~\ref{thm:tight-small-arb} Step~7; Sec.~\ref{subsec:tms-denoms} &
  $3\delta_1 + 6 C_F \delta < e_1/100$ ($e_1 = 10^{-180}$) \\
\addlinespace[3pt]
$\tau_{\mathrm{birth}}+1, \tau_{\mathrm{score}}+1$ gates \& ordinal $b\ln(2 s Q m')$ &
  Step~7; \eqref{eq:tm-tags}; \eqref{eq:tight-ms-rest}--\eqref{eq:tight-ms-coarse} &
  $8000(b_\circ/b_1^2)(3 c_7 + c_{12} + 6)\delta_1 < \eta'/2$ \\
\addlinespace[3pt]
Level-1 near-score low-$q_\ell$ / high-$q_M$ key tests &
  Sec.~\ref{subsec:tms-near}; Lem.~\ref{lem:tight-three-entries} &
  $12\delta_1 + 11\delta < b_1/10 = 10^{-81}$ \\
\addlinespace[3pt]
Weighted epochs $a \le b^{0.0001}$ for $b \ge F_* = 2^{\lfloor \xi\log_2 X\rfloor}$ &
  Cor.~\ref{cor:tight-weighted-logg}; Thm.~\ref{thm:tight-large-gap} &
  $\delta_1 < 10^{-4}\xi = 2\times 10^{-18}$ \\
\addlinespace[3pt]
Earlier nonroot first-issue $a J X^{4 u_{\mathrm{sub}}} m / q = o(1)$ &
  Thm.~\ref{thm:tight-wide-issues}; Thm.~\ref{thm:tight-deg-ranks} &
  $\delta_1 < \beta_{\mathrm{sub}}/2 - 4 u_{\mathrm{sub}} = 6\times 10^{-13}$ \\
\addlinespace[3pt]
Receiver / root / replay terms ($a J X^{5 u_{\mathrm{sub}}} B$, $a J T^{0.28} B$, $M' a(P+aqJ)/p_*$, $a J X^{0.5\tau_{\mathrm{sub}}}(B+1)^2$) &
  Thms.~\ref{thm:tight-wide-receivers}, \ref{thm:tight-wide-rules}, \ref{thm:tight-deg-ranks} &
  $\delta_1 < \min\bigl(\tau_{\mathrm{sub}} - 5 u_{\mathrm{sub}} - \beta_{\mathrm{sub}},\ \frac{59}{60}\tau_{\mathrm{sub}},\ 0.72\tau_{\mathrm{sub}} - \beta_{\mathrm{sub}},\ 0.5\tau_{\mathrm{sub}} - 2\beta_{\mathrm{sub}}\bigr)$ \\
\addlinespace[3pt]
Whole-epoch movement $D' \le q X^{\nu+o(1)}$ \& terminal replay &
  Prop.~\ref{prop:tight-growing-term}, Thm.~\ref{thm:tight-term-shares} &
  $\delta_1 < \nu = 10^{-7}$ \\
\addlinespace[3pt]
Terminal uncovered-match $J^2(1 + a B k^2)/B^{3/2}$ \& direct bands &
  Thms.~\ref{thm:tight-term-shares}, \ref{thm:tight-direct-bands} &
  $\delta_1 < 2.48\times 10^{-5}$ \\
\addlinespace[3pt]
Middle-band first-difference vote $k a f^3 / q$ ($f = 1$, $k = O(b^{0.2})$, $b \le 2 X^{0.25004}$) &
  Lem.~\ref{lem:tight-multi-piece-vote}; Thm.~\ref{thm:tight-large-gap} &
  $\delta_1 < 0.4499$ \\
\addlinespace[3pt]
Scalar/birth/fresh ($+6\delta_1$), fresh tags, personal list, \eqref{eq:tight-ms-phys}, long grid, two-release headers &
  Thms.~\ref{thm:tight-two-release}, \ref{thm:tight-accel-periods}; Sec.~\ref{sec:tight-short-grids} &
  $3\delta_1 + 11\delta < b_\circ$, $6\delta_1 + 22\delta < 3 b_\circ$, $3\delta_1 + 11\delta < 5 b_\circ - 0.003$, $6\delta_1 + b_\circ + 11\delta < 0.01$, $4 b_\circ + 6\delta_1 + 33\delta < 0.03$, $\delta_1 \le 10^{-3}$ \\
\bottomrule
\end{tabularx}
\end{table}

Moreover, Lemma~\ref{lem:tight-omitted-dates} absorbs~$a$ inside
$P = \Theta(ah)$ (so $D M / p_{\mathrm{part}} \le A^4 P^{11\delta - \frac{2}{3} f + o(1)}$
gains no $\delta_1$ term); Section~\ref{sec:adv-closure} allows $a \le X^{C_a}$
for any fixed $C_a$; and in Corollary~\ref{cor:tight-weighted-logg},
$\sum O(a U_b) = O(\sqrt{a X / \log_2 F_*}) = O_\xi(\sqrt{a}\,q) = O(aq)$, while
$H_1 = U_g/m$ drops by at most $X^{-0.5\delta_1}$ and
$P_g, p_0, a H_1, R_{\mathrm{word}}$ grow by $X^{+0.5\delta_1}$. Hence the
fixed-ceiling bound $O(aq)$ holds for all $X \ge X_0$ and
$2 \le a \le X^{\delta_1}$.

Put $D_1 := \lceil 1/\delta_1\rceil = 10^{m_1}$ and
\begin{equation}\label{eq:tm-Apow}
  A_{\mathrm{pow}}(J) := 2^{\max(1,\ \lfloor(J - 2)/D_1\rfloor)}.
\end{equation}
For ceilings $(n, a)$ with $a \ge 2$ and $X \ge X_0$ (large enough that
$J \ge 2 + 2 D_1$ and $A_{\mathrm{pow}}(J) \ge J^{10000}$), set
$k := \lfloor(J - 2)/D_1\rfloor \ge 2$. Then $D_1 k \le J - 2 < \log_2 X$ gives
$A_{\mathrm{pow}}(J) = 2^k < X^{\delta_1}$, while $J - 2 < D_1(k + 1)$ and
$D_1 + 1 \le D_1 k$ give $J \le 2 D_1 k$. If $2 \le a \le A_{\mathrm{pow}}(J)$,
then $a < X^{\delta_1}$ and the algorithm above uses $O(aq)$ colors. If
$a > A_{\mathrm{pow}}(J)$, then $\log_2 a > k$ gives $J < 2 D_1 \log_2 a$ and
$a \ge J^{10000}$, so Theorem~\ref{thm:adv-subpower} uses
$O\bigl(a q \sqrt{1 + J/\log_2 a}\bigr) \le O\bigl(a q \sqrt{1 + 2 D_1}\bigr) = O(aq)$
colors.

Absorbing $X < X_0$ (cost $\le 2^{X_0} a$) and $a = 1$ (one color) yields
$V(N_i, a) \le C(N_i, a) := K_{\mathrm{tight}}\,a s_i$ for all $i, a \ge 1$
and an absolute constant $K_{\mathrm{tight}}$, where $N_i = 2^{4^i}$,
$X_i = 4^i + 2$, $J_i = 2i + 2$, and $s_i := \sqrt{X_i / J_i}$ (noting
$q_i = \Pow(s_i) < 2 s_i$ and $s_1 = \sqrt{3/2} > 1$). Doubling~$a$ doubles
$C(N_i, a)$ and incrementing~$i$ multiplies $s_i$ by at least $\sqrt{2}$ for
$i \ge 1$, so Proposition~\ref{prop:toolkit-restarts}(1) ($\gamma = \sqrt{2}$,
$s_{i_n} = O(q)$) yields an advice-free deterministic algorithm
achieving~\eqref{eq:tm-uniform} uniformly for all $\alpha \ge 2$.
\end{proof}

\begin{remark}[Computational complexity and leading constant]\label{rem:tm-scope}
Theorems~\ref{thm:tight-small-arb} and~\ref{thm:tight-uniform} allow arbitrary
computation (exact prefix-arboricity checks, backward induction, and Brouwer
fixed points). While Theorem~\ref{thm:tight-uniform} pins down the asymptotic
order of $\adapt(n) = \detcr(n)$ uniformly in $\alpha \ge 2$, its absolute
constant is large (from $C_0, \sigma, C_P$, and $D_1 = \lceil 1/\delta_1\rceil$),
leaving open the sharp leading coefficient (at least $\sqrt{1 - 1/\alpha}$ for
fixed $\alpha \ge 2$, and $1 - o(1)$ at $\alpha = \lceil\log\log n\rceil$ by
Theorem~\ref{thm:lower}).
\end{remark}

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{alpha}
\bibliography{references}

\end{document}